\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{XCharter}
\usepackage[english,french]{babel}
\DeclareUnicodeCharacter{2124}{\ensuremath{\mathbb{Z}}}
\DeclareUnicodeCharacter{2192}{\ensuremath{\to}}
\DeclareUnicodeCharacter{0393}{\ensuremath{\Gamma}}
\DeclareUnicodeCharacter{03B1}{\ensuremath{\alpha}}
\DeclareUnicodeCharacter{03BD}{\ensuremath{\nu}}
\DeclareUnicodeCharacter{0398}{\ensuremath{\Theta}}
\DeclareUnicodeCharacter{2080}{\ensuremath{{}_0}}
\DeclareUnicodeCharacter{2082}{\ensuremath{{}_2}}
\DeclareUnicodeCharacter{03B9}{\ensuremath{\iota}}
\DeclareUnicodeCharacter{22A3}{\ensuremath{\dashv}}
\usepackage{microtype}
\usepackage[most]{tcolorbox}
\usepackage{marginnote}% \nonverifie, dans les encadrés
\usepackage{etoolbox}
\usepackage{titlesec}
\titleformat{\part}[display]{\normalfont\bfseries}{\large Partie~\arabic{part}}{0.4em}{\huge}
\titlespacing*{\part}{0pt}{0pt}{2em}
\pretocmd{\part}{\clearpage}{}{}
\newtcolorbox{encadre}{enhanced, breakable, colback=white, colframe=black!55, boxrule=0.6pt, arc=0pt, left=6pt, right=6pt, top=2pt, bottom=2pt, before skip=8pt, after skip=8pt, before upper={\addtolength{\marginparsep}{-9.41pt}}}% la marge d'un encadré est décalée : \nonverifie s'aligne ainsi sur celle du texte
\usepackage[a4paper,margin=27mm,headsep=8mm]{geometry}
\usepackage{booktabs,longtable,array}
\usepackage{pdflscape}% le tableau récapitulatif, en paysage
\usepackage{setspace}
\usepackage{xcolor}
\usepackage[hidelinks]{hyperref}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{tikz-cd}
\usetikzlibrary{decorations.pathreplacing,babel}

\newcommand{\q}[1]{«\,#1\,»}
\DeclareRobustCommand{\lot}[3]{{\edef\lotpage{\the\numexpr#3+1\relax}\href{https://grothendieck.umontpellier.fr/#1.pdf\#page=\lotpage}{#1, lot #2, p.~#3}}}
\newcommand{\leanblob}{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck}
\newcommand{\general}[1]{\par{\raggedright\noindent\textit{Résultat général, démontré en Lean dans}\newline\href{\leanblob/#1.lean}{\texttt{Grothendieck/\allowbreak\detokenize{#1}.lean}}\textit{ ; la démonstration n'est pas reprise ici.}\par}}
\newcommand{\leanblobmain}{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck}
\newcommand{\rubrique}[1]{\par\medskip\noindent\textbf{#1.}\enspace\ignorespaces}
\newcommand{\leanpoolblob}{https://github.com/LeanPool/lean-pool/blob/84d51a262167ea55ac5e999dba244842617a380a}
\newcommand{\generalpool}[2]{\par{\raggedright\noindent\textit{Résultat général, démontré en Lean dans}\newline\href{\leanpoolblob/LeanPool/#1/#2.lean}{\texttt{LeanPool/\allowbreak\detokenize{#1}/\allowbreak\detokenize{#2}.lean}}\textit{ ; la démonstration n'est pas reprise ici.}\par}}
\newcommand{\verifie}[2][\leanblob]{\footnote{Preuve vérifiée : \href{#1/#2.lean}{\texttt{Grothendieck/\detokenize{#2}.lean}}.}}
\definecolor{frise}{HTML}{2F4DA8}
\definecolor{piste}{HTML}{B53D1D}
\newcommand{\piste}[1]{\,\textcolor{piste}{\ensuremath{\blacklozenge}}}
\definecolor{pisteresolue}{gray}{0.55}
\newcommand{\pisteresolue}[1]{\,\textcolor{pisteresolue}{\ensuremath{\blacklozenge}}}
\newcounter{nonverif}
\newcommand{\nonverifie}{\stepcounter{nonverif}\label{nv:\arabic{nonverif}}\marginnote{\normalfont\raggedright\footnotesize\textcolor{piste}{\ensuremath{\lozenge}}~non vérifié en Lean}}
\newenvironment{demopage}[1][]{\par\smallskip\noindent\marginpar{\raggedright\footnotesize\textcolor{piste}{\ensuremath{\lozenge}}~non vérifiée en Lean}\textit{Démonstration de la page}\if\relax\detokenize{#1}\relax\else{} (#1)\fi.~}{\par\smallskip}
\newcommand{\lettres}[1]{{\small #1\par}\medskip}
\newcommand{\ailleurs}[1]{{\small\textit{Ailleurs} : #1\par}\medskip}
\newcommand{\domainevide}[2]{\noindent\textit{Aucun énoncé de ce thème n'est démontré ici.} #1\par\smallskip\noindent{\small Cotes rangées sous ce thème par la carte : #2.\par}\medskip}
\newcommand{\lie}[1]{\,\textcolor{frise}{\ensuremath{\blacklozenge}\,\textup{#1}}}
\theoremstyle{plain}
\newtheorem*{enonce}{Énoncé}
\newtheorem{lemme}{Lemme}[section]
\newtheorem{theoreme}[lemme]{Théorème}
\newtheorem{contrexemple}[lemme]{Contre-exemple}

\newtheorem*{conjecture*}{Conjecture}
\newtheorem{corollaire}[lemme]{Corollaire}
\newtheorem*{corollaire*}{Corollaire}
\theoremstyle{definition}
\newtheorem{exemple}[lemme]{Exemple}
\newtheorem*{exemple*}{Exemple}

\newtheorem*{methode*}{Méthode}
\newtheorem*{definition*}{Définition}
\theoremstyle{plain}
\newtheorem*{theoreme*}{Théorème}
\newtheorem*{contrexemple*}{Contre-exemple}
\theoremstyle{definition}
\newtheorem*{definition}{Définition}
\theoremstyle{remark}
\newtheorem*{remarque}{Remarque}
\let\bkunderscore\_
\renewcommand{\_}{\bkunderscore\allowbreak}

\usepackage{fancyhdr}
\def\partiecourante{}
\fancypagestyle{plain}{\fancyhf{}\fancyhead[R]{\small\thepage}}
\let\partorigine\part
\RenewDocumentCommand{\part}{s o m}{\clearpage\gdef\partiecourante{#3}\IfBooleanTF{#1}{\partorigine*{#3}}{\IfValueTF{#2}{\partorigine[#2]{#3}}{\partorigine{#3}}}}
\title{\Large Énoncés des notes de travail de Grothendieck\\ démontrés en Lean~4, et questions ouvertes}
\author{Michel Hua\\ \small Chercheur indépendant, Paris\\ \small \texttt{michel@commutator.io}}
\date{\small Décembre 2026}

\usepackage{enumitem}\usepackage{xurl}\usetikzlibrary{calc,babel}
\newcommand{\fac}[1]{\href{https://grothendieck.umontpellier.fr/#1.pdf}{folder~#1}}
\newcommand{\cd}{\operatorname{cd}}
\newcommand{\Ext}{\operatorname{Ext}}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\Top}{\operatorname{Top}}

\newcommand{\Gal}{\operatorname{Gal}}
\theoremstyle{definition}
\newtheorem{problem}{Problem}
\theoremstyle{plain}\newtheorem*{proposition}{Proposition}\theoremstyle{definition}
\tcolorboxenvironment{problem}{enhanced, breakable, colback=white, colframe=black!55, boxrule=0.6pt, arc=0pt, left=7pt, right=7pt, top=4pt, bottom=4pt, before skip=14pt, after skip=8pt}
\newtheorem{bigconj}{Conjecture}
\tcolorboxenvironment{bigconj}{enhanced, breakable, colback=black!3, colframe=black!35, boxrule=0.4pt, arc=0pt, left=7pt, right=7pt, top=4pt, bottom=4pt, before skip=14pt, after skip=8pt}
\newcommand{\entry}[1]{\par\medskip\noindent\textbf{#1}\enspace}
\newcommand{\src}[1]{\entry{Source.}#1}
\newcommand{\ctx}{\entry{Context.}}
\newcommand{\known}{\entry{What is known.}}
\newcommand{\ideas}{\entry{Ideas.}}
\newcommand{\leanst}{\entry{Lean.}}
\newcommand{\settle}{\entry{What would settle it.}}

\newcommand{\leanop}[1]{\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/OpenProblems/#1.lean}{\nolinkurl{OpenProblems/#1.lean}}}
\def\nbpreuvesstacks{trente-sept}%
\def\nbpreuves{deux cent treize}%
\begin{document}
\maketitle

\begin{abstract}
\noindent Les lectures modernisées du fonds Grothendieck de Montpellier reformulent les notes de travail en langage actuel. Elles dérivent de la transcription et peuvent se tromper. Ce texte démontre des énoncés de ces lectures dans quatre-vingt-six cotes, en algèbre commutative, géométrie algébrique, géométrie affine plane, topologie générale, topologie modérée, théorie des catégories et des groupes, algèbre homotopique, théorie des ordres, algèbre et combinatoire finie. Chaque démonstration suit une preuve vérifiée dans l'assistant de preuve Lean~4 \cite{lean4}, avec sa bibliothèque mathlib \cite{mathlib2020} et la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}. Pour chaque énoncé, l'annexe donne le contexte du feuillet, la démonstration, les hypothèses superflues ou nécessaires et les corrections apportées à la lecture ou à la page. Il se clôt sur la liste des énoncés que les sections rapportent sans vérification en Lean. Une seconde partie, en anglais, rassemble treize questions ouvertes tirées des mêmes notes.
\end{abstract}

\tableofcontents

\section*{Introduction}\addcontentsline{toc}{section}{Introduction}

Ce texte réunit, pour quatre-vingt-six dossiers (cotes) du fonds Grothendieck de Montpellier, des énoncés de leurs lectures modernisées démontrés en Lean~4. Il se lit seul. Les renvois de la forme « cote, lot $n$, p.~$k$ » ouvrent la page correspondante du PDF du dossier, sur le site de l'université de Montpellier.

Les lectures modernisées du fonds Grothendieck de Montpellier restituent en notation actuelle le contenu de la transcription. Ce texte en démontre des énoncés, dans quatre-vingt-six cotes. Chaque démonstration suit une preuve vérifiée mécaniquement en Lean~4, avec mathlib et, pour \nbpreuvesstacks{} des \nbpreuves{} preuves qu'elle cite, la bibliothèque Stacks d'AxiomMath \cite{axiomstacks} (le décompte est donné au mode d'emploi) ; le fichier de la preuve est cité en note au titre de la section. Cette preuve établit que l'énoncé tient sous les hypothèses écrites. Elle ne dit pas que la lecture est fidèle à la page.

Les quatre-vingt-six cotes sont celles où une lecture énonce un résultat net dans un domaine élémentaire. L'énoncé démontré y est le plus souvent une piste de l'onglet Findings, parfois un énoncé détaché d'une théorie plus vaste (comonades et topos, catégories localement présentables, conjectures standard, localisation homotopique), un lemme de la lecture ou une correction. Dans vingt-deux cotes (16, 19, 29, 63, 72, 78, 80, 81, 90, 93, 118, 150, 156-3, 156-4, 156-5, 156-6, 156-7, 156-8, 156-9, 158, 160 et 161-6), plus une page de notes pour SGA~6 du fonds Grothendieck--Illusie (IHÉS SGA~6 2/5), un contre-exemple réfute une affirmation ou une présomption du feuillet ; ce sont les lignes \emph{faux sur la page} et \emph{conjecture de la page réfutée} du tableau récapitulatif. Motifs, catégories tannakiennes, schémas abéliens, dérivateurs et cohomologie étale sont exclus en tant que théories : un énoncé qui s'y rattache n'est retenu que s'il se ramène à de l'algèbre locale ou à un calcul en coordonnées, comme le lemme de platitude de la cote~49, énoncé pour la variété abélienne duale et démontré sous sa forme locale. Les énoncés de l'annexe sont élémentaires, le plus souvent classiques, et aucun n'est une conjecture de Grothendieck.

Le tableau récapitulatif qui suit donne le verdict de chaque section. Les sections sont rangées par thème, une partie par thème, et les thèmes vont dans l'ordre chronologique. Toutes suivent le même plan, que décrit le mode d'emploi placé après le tableau, avec le sens des encadrés et des losanges. La section~\ref{sec:reste} fait le bilan des erreurs trouvées et des pistes démontrées ; l'annexe des énoncés non vérifiés clôt le document.

Ce texte laisse au lecteur trois questions : si l'énoncé démontré est juste tel qu'il est écrit (Lean n'établit que sa validité sous les hypothèses écrites) ; s'il lui manque une hypothèse ou s'il en porte une de trop ; s'il figure déjà dans la littérature, et où. Pour les pistes, seule la troisième se pose. La fidélité de la lecture au feuillet demande le fac-similé et relève d'un autre travail.

% Engendré par recapitulatif.mjs : ne pas modifier à la main.
\section*{Tableau récapitulatif}\addcontentsline{toc}{section}{Tableau récapitulatif}

Une ligne par section, dans l'ordre des parties : la cote, l'énoncé démontré en quelques mots, le verdict, le fichier Lean et la section. \emph{Confirmé tel que lu} : l'énoncé tient sous les hypothèses que la lecture écrit ; \emph{plus général} : il tient sous des hypothèses plus faibles ; \emph{partiel} : une partie seulement est démontrée, ou dans un modèle, ce que la section précise ; \emph{correction de la lecture} : la lecture omettait une hypothèse de la page ou glosait faussement un énoncé juste ; \emph{faux sur la page} : un contre-exemple réfute une affirmation du feuillet ; \emph{conjecture de la page réfutée} : de même pour ce que le feuillet présume sans l'affirmer ; \emph{déjà dans mathlib} : l'énoncé y figure, et le fichier Lean ne fait que l'y rapporter. Une section qui démontre plusieurs énoncés peut porter plusieurs verdicts.

\begin{landscape}
{\small\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{1.8cm}>{\raggedright\arraybackslash}p{12cm}>{\raggedright\arraybackslash}p{3.4cm}p{3.4cm}r@{}}
\toprule
Cote & Énoncé & Verdict & Fichier Lean & \S\\
\midrule
\endhead
\multicolumn{5}{@{}l}{\textit{Cycles algébriques et conjectures standard}}\\[1pt]
11 & La sous-algèbre tautologique des puissances de X, un modèle algébrique & partiel & \href{\leanblob/AlgebraicGeometry/Folder11.lean}{\texttt{\detokenize{Folder11}}} & \ref{sec:11}\\
16 & Le pseudo-inverse de l'opérateur de Lefschetz, la normalisation de sl(2) et les algèbres de Hodge & partiel ; correction de la lecture (glose fausse) ; confirmé tel que lu ; faux sur la page (contre-exemple) & \href{\leanblob/AlgebraicGeometry/Folder16.lean}{\texttt{\detokenize{Folder16}}} & \ref{sec:16}\\
98 & Une théorie axiomatique des normes, le modèle des G-ensembles ; classes de faisceaux & partiel & \href{\leanblob/CategoryTheory/Folder98.lean}{\texttt{\detokenize{Folder98}}} & \ref{sec:98}\\
\multicolumn{5}{@{}l}{\textit{Théorie de Hodge}}\\[1pt]
13 & La question du double réseau et le cas de Tate & partiel & \href{\leanblobmain/AlgebraicGeometry/Folder13.lean}{\texttt{\detokenize{Folder13}}} & \ref{sec:13}\\
\multicolumn{5}{@{}l}{\textit{Algèbre universelle et théories}}\\[1pt]
161-2 & Monadicité, caractérisation de Gabriel--Ulmer & partiel ; confirmé tel que lu & \href{\leanblob/CategoryTheory/Folder161_2.lean}{\texttt{\detokenize{Folder161_2}}} & \ref{sec:161-2}\\
\multicolumn{5}{@{}l}{\textit{Analyse fonctionnelle}}\\[1pt]
1 & Le système d'inégalités des valeurs singulières, coefficients de Fredholm & partiel ; confirmé tel que lu & \href{\leanblob/LinearAlgebra/Folder1.lean}{\texttt{\detokenize{Folder1}}} & \ref{sec:1}\\
113 & L'enveloppe de Karoubi et l'invariance de Morita & partiel ; confirmé tel que lu & \href{\leanblob/CategoryTheory/Folder113.lean}{\texttt{\detokenize{Folder113}}} & \ref{sec:113}\\
\multicolumn{5}{@{}l}{\textit{Théorie de la dualité}}\\[1pt]
43 & Polynômes additifs modulo $F - 1$ et perfection, cohomologie locale de $\mathbb G_a$ & partiel & \href{\leanblob/RingTheory/Folder43.lean}{\texttt{\detokenize{Folder43}}} & \ref{sec:43}\\
101 & La dualité locale en dimension un pour tous les triplets & confirmé tel que lu & \href{\leanblob/AlgebraicGeometry/Folder101.lean}{\texttt{\detokenize{Folder101}}} & \ref{sec:101}\\
125 & La carte des équivalences et le lemme du feuillet III-18 & partiel & \href{\leanblob/AlgebraicGeometry/Folder125.lean}{\texttt{\detokenize{Folder125}}} & \ref{sec:125}\\
115 & La dualité d'Isbell par le calcul des noyaux & confirmé tel que lu & \href{\leanblob/CategoryTheory/Folder115.lean}{\texttt{\detokenize{Folder115}}} & \ref{sec:115}\\
\multicolumn{5}{@{}l}{\textit{Descente}}\\[1pt]
128 & Descente le long d'un conducteur nilpotent, idéaux d'équivalence de rang deux & partiel ; plus général & \href{\leanblob/AlgebraicGeometry/Folder128.lean}{\texttt{\detokenize{Folder128}}} & \ref{sec:128}\\
Buffalo 1973 & Une relation d'équivalence finie non effective (Venken, 1971) & plus général & \href{\leanblobmain/AlgebraicGeometry/EffectiveVenken.lean}{\texttt{\detokenize{EffectiveVenken}}} & \ref{sec:venken}\\
\multicolumn{5}{@{}l}{\textit{Topos et sites}}\\[1pt]
161-3 & Le topos d'un produit d'espaces & partiel ; confirmé tel que lu & \href{\leanblobmain/CategoryTheory/Folder161_3.lean}{\texttt{\detokenize{Folder161_3}}} & \ref{sec:161-3}\\
37 & Le contre-exemple à EGA I 10.10.5 & plus général & \href{\leanblob/AlgebraicGeometry/Folder37.lean}{\texttt{\detokenize{Folder37}}} & \ref{sec:37}\\
\multicolumn{5}{@{}l}{\textit{Variétés abéliennes et schémas de Picard}}\\[1pt]
44 & L'intégralité des nombres de Cartan à partir des axiomes & correction de la lecture (glose fausse) & \href{\leanblob/RepresentationTheory/Folder44.lean}{\texttt{\detokenize{Folder44}}} & \ref{sec:44}\\
50 & La formule des traces dans le cadre axiomatique & correction de la lecture (hypothèse omise) & \href{\leanblob/AlgebraicGeometry/Folder50.lean}{\texttt{\detokenize{Folder50}}} & \ref{sec:50}\\
63 & Les quatre composantes de $j = 0$ ont quatre tangentes en $p = 2$ & faux sur la page (contre-exemple) ; correction de la lecture (glose fausse) & \href{\leanblob/AlgebraicGeometry/Folder63.lean}{\texttt{\detokenize{Folder63}}} & \ref{sec:63}\\
100 & Un point de dimension un hors d'une famille dénombrable de diviseurs & partiel ; confirmé tel que lu & \href{\leanblob/RingTheory/Folder100.lean}{\texttt{\detokenize{Folder100}}} & \ref{sec:100}\\
49 & Un critère de platitude par injection dans des fibres plates & partiel & \href{\leanblobmain/AlgebraicGeometry/Folder49Flatness.lean}{\texttt{\detokenize{Folder49Flatness}}} & \ref{sec:49}\\
\multicolumn{5}{@{}l}{\textit{Catégories tensorielles et dualité tannakienne}}\\[1pt]
155 & Le produit de Takeuchi comme quotient d'un idéalisateur & partiel & \href{\leanblob/RingTheory/Folder155.lean}{\texttt{\detokenize{Folder155}}} & \ref{sec:155}\\
IHÉS 2ILL5 & Objets \q{sereins} et objets dualisables & confirmé tel que lu & \href{\leanblobmain/CategoryTheory/Ihes2ILL5.lean}{\texttt{\detokenize{Ihes2ILL5}}} & \ref{sec:ihes-2ill5}\\
\multicolumn{5}{@{}l}{\textit{Algèbre commutative}}\\[1pt]
21 & Injectifs de $I$-torsion, critère ponctuel pour un champ & partiel & \href{\leanblob/RingTheory/Folder21.lean}{\texttt{\detokenize{Folder21}}} & \ref{sec:21}\\
22 & Produits de modules plats (lemme 3.3, corollaires 3.4 et 3.5), l'obstruction sur {$k[[t]]$}, un noyau de différentielles & partiel ; plus général & \href{\leanblob/RingTheory/Folder22.lean}{\texttt{\detokenize{Folder22}}} & \ref{sec:22}\\
IHÉS SGA\,6 1/5 & Modules à $n$-présentation finie & confirmé tel que lu ; plus général & \href{\leanblobmain/CategoryTheory/IhesSGA6_1_5.lean}{\texttt{\detokenize{IhesSGA6_1_5}}} & \ref{sec:ihes-sga6-1-5}\\
67 & Modules à involution et triples (P, Q, m) & plus général & \href{\leanblob/RingTheory/Folder67.lean}{\texttt{\detokenize{Folder67}}} & \ref{sec:67}\\
\multicolumn{5}{@{}l}{\textit{Catégories et foncteurs}}\\[1pt]
19 & Le théorème de comonadicité 1.12, la comonade sur une base produit le théorème de Gabriel--Popescu et les chaînes d'adjoints & partiel ; faux sur la page (contre-exemple) ; confirmé tel que lu & \href{\leanblob/CategoryTheory/Folder19.lean}{\texttt{\detokenize{Folder19}}} & \ref{sec:19}\\
IHÉS SGA\,4 1/4 & Les invariants d'une catégorie de Picard & confirmé tel que lu ; plus général & \href{\leanblobmain/CategoryTheory/IhesSGA4_1_4.lean}{\texttt{\detokenize{IhesSGA4_1_4}}} & \ref{sec:ihes-sga4-1-4}\\
133 & Le centre et le groupe dérivé vus par deux modules croisés & partiel & \href{\leanblob/GroupTheory/Folder133.lean}{\texttt{\detokenize{Folder133}}} & \ref{sec:133}\\
161-1 & La partie fixe d'une adjonction, les adjonctions idempotentes, les objets locaux & plus général ; confirmé tel que lu & \href{\leanblob/CategoryTheory/Folder161_1.lean}{\texttt{\detokenize{Folder161_1}}} & \ref{sec:161-1}\\
\multicolumn{5}{@{}l}{\textit{Géométrie formelle, modules et représentabilité}}\\[1pt]
39 & Le théorème de préparation « formel » ; fonctions implicites dans une classe de séries & plus général & \href{\leanblob/RingTheory/Folder39.lean}{\texttt{\detokenize{Folder39}}} & \ref{sec:39}\\
41 & Continuité de la section générique et ouverture (proposition 1) & plus général & \href{\leanblob/AlgebraicGeometry/Folder41.lean}{\texttt{\detokenize{Folder41}}} & \ref{sec:41}\\
42 & Familles cohérentes de germes, le lemme 1 et le lemme 2 & plus général & \href{\leanblob/Topology/Folder42.lean}{\texttt{\detokenize{Folder42}}} & \ref{sec:42}\\
\multicolumn{5}{@{}l}{\textit{K-théorie, classes de Chern et Riemann--Roch}}\\[1pt]
2 & Une classe non nulle de classe de Chern totale triviale & partiel & \href{\leanblob/AlgebraicGeometry/Folder2.lean}{\texttt{\detokenize{Folder2}}} & \ref{sec:2}\\
IHÉS SGA\,6 2/3 & Le groupe $K$ d'une catégorie triangulée, la formule d'Euler & confirmé tel que lu ; partiel & \href{\leanblobmain/CategoryTheory/IhesSGA6_2_3.lean}{\texttt{\detokenize{IhesSGA6_2_3}}} & \ref{sec:ihes-sga6-2-3}\\
IHÉS SGA\,6 2/5 & Une sous-catégorie abélienne pleine et le groupe $\mathrm{Ext}^1$ & faux sur la page (contre-exemple) & \href{\leanblobmain/CategoryTheory/IhesSGA6_2_5.lean}{\texttt{\detokenize{IhesSGA6_2_5}}} & \ref{sec:ihes-sga6-2-5}\\
153 & Polynômes à valeurs entières, co-opérations, analyseurs & plus général ; partiel & \href{\leanblob/RingTheory/Folder153.lean}{\texttt{\detokenize{Folder153}}} & \ref{sec:153}\\
\multicolumn{5}{@{}l}{\textit{Cohomologie cristalline et de de Rham}}\\[1pt]
5 & L'algèbre artinienne universelle à puissances divisées & partiel ; plus général ; confirmé tel que lu & \href{\leanblob/RingTheory/Folder5.lean}{\texttt{\detokenize{Folder5}}} & \ref{sec:5}\\
\multicolumn{5}{@{}l}{\textit{Schémas en groupes et groupes algébriques}}\\[1pt]
10 & Les indécomposables de $\mathbb G_a \rtimes \mathbb G_m$ & partiel & \href{\leanblob/RepresentationTheory/Folder10.lean}{\texttt{\detokenize{Folder10}}} & \ref{sec:10}\\
90 & Un groupe plat irréductible dont un saturé n'est pas de type fini & faux sur la page (contre-exemple) ; partiel & \href{\leanblob/AlgebraicGeometry/Folder90.lean}{\texttt{\detokenize{Folder90}}} & \ref{sec:90}\\
40 & La régularité des torseurs sous α\_p ne passe pas à la somme & plus général & \href{\leanblob/AlgebraicGeometry/Folder40.lean}{\texttt{\detokenize{Folder40}}} & \ref{sec:40}\\
46 & Relever un cocycle à travers la réduction modulo $\mathfrak m$ & partiel & \href{\leanblob/RingTheory/Folder46.lean}{\texttt{\detokenize{Folder46}}} & \ref{sec:46}\\
53 & Un monoïde simplifiable est un groupe & partiel ; confirmé tel que lu & \href{\leanblob/AlgebraicGeometry/Folder53.lean}{\texttt{\detokenize{Folder53}}} & \ref{sec:53}\\
78 & Le critère de fermeture des polygones réguliers sur un anneau, et les 2p-gones en bande & plus général ; faux sur la page (contre-exemple) & \href{\leanblob/NumberTheory/Folder78.lean}{\texttt{\detokenize{Folder78}}} & \ref{sec:78}\\
75 & Orientation d'une somme directe indexée par un ensemble sans ordre & partiel & \href{\leanblobmain/LinearAlgebra/Folder75.lean}{\texttt{\detokenize{Folder75}}} & \ref{sec:75}\\
64 & La configuration octaédrale en caractéristique 5 & plus général ; partiel & \href{\leanblob/AlgebraicGeometry/Folder64.lean}{\texttt{\detokenize{Folder64}}} & \ref{sec:64}\\
80 & Un contre-exemple au théorème des arrangements cruciaux & faux sur la page (contre-exemple) ; confirmé tel que lu ; partiel ; plus général & \href{\leanblob/Combinatorics/Folder80.lean}{\texttt{\detokenize{Folder80}}} & \ref{sec:80}\\
82 & $\mathfrak{sl}(2)$ et la conique en caractéristique 2, cas déployé & partiel & \href{\leanblob/AlgebraicGeometry/Folder82.lean}{\texttt{\detokenize{Folder82}}} & \ref{sec:82}\\
83 & La droite des twists et son lieu dégénéré & partiel ; confirmé tel que lu & \href{\leanblobmain/AlgebraicGeometry/Folder83.lean}{\texttt{\detokenize{Folder83}}} & \ref{sec:83}\\
84 & Le produit des algèbres quadratiques, en coordonnées & partiel & \href{\leanblob/RingTheory/Folder84.lean}{\texttt{\detokenize{Folder84}}} & \ref{sec:84}\\
160 & Le déterminant de Moore et les coefficients de Dickson & confirmé tel que lu ; faux sur la page (contre-exemple) & \href{\leanblob/RingTheory/Folder160.lean}{\texttt{\detokenize{Folder160}}} & \ref{sec:160}\\
69 & Les automorphismes du graphe des vingt-sept droites qui fixent un triangle & partiel ; confirmé tel que lu & \href{\leanblob/Geometry/Folder69.lean}{\texttt{\detokenize{Folder69}}} & \ref{sec:69}\\
89 & La relation fondamentale en rang deux & plus général & \href{\leanblobmain/Combinatorics/Folder89.lean}{\texttt{\detokenize{Folder89}}} & \ref{sec:89}\\
\multicolumn{5}{@{}l}{\textit{Surfaces de Riemann, uniformisation et modules des courbes}}\\[1pt]
93 & La différence schwarzienne en dérivées divisées & partiel ; faux sur la page (contre-exemple) & \href{\leanblob/AlgebraicGeometry/Folder93.lean}{\texttt{\detokenize{Folder93}}} & \ref{sec:93}\\
\multicolumn{5}{@{}l}{\textit{Champs, gerbes et catégories fibrées}}\\[1pt]
62 & L'invariant $j$ d'une conique munie d'une trisection étale & partiel & \href{\leanblob/AlgebraicGeometry/Folder62.lean}{\texttt{\detokenize{Folder62}}} & \ref{sec:62}\\
\multicolumn{5}{@{}l}{\textit{Topologie combinatoire, surfaces et cartes}}\\[1pt]
152 & Le dictionnaire des graphes circularisés et des contours & partiel & \href{\leanblob/Combinatorics/Folder152.lean}{\texttt{\detokenize{Folder152}}} & \ref{sec:152}\\
88 & L'ordre $2\nu$ et la trichotomie des cartes standard & partiel & \href{\leanblob/Combinatorics/Folder88.lean}{\texttt{\detokenize{Folder88}}} & \ref{sec:88}\\
161-6 & Le nombre d'or et les six axes de l'icosaèdre & confirmé tel que lu ; faux sur la page (contre-exemple) & \href{\leanblobmain/Geometry/Folder161_6.lean}{\texttt{\detokenize{Folder161_6}}} & \ref{sec:161-6}\\
73 & Les aires des oreilles d'un polygone plan & confirmé tel que lu & \href{\leanblob/Geometry/Folder73.lean}{\texttt{\detokenize{Folder73}}} & \ref{sec:73}\\
74 & Complexes cubiques généralisés, la réduction à un carré latin et à ses revêtements doubles & correction de la lecture (hypothèse omise) & \href{\leanblob/Combinatorics/Folder74.lean}{\texttt{\detokenize{Folder74}}} & \ref{sec:74}\\
76 & L'ordre des sommets ; drapeaux de type H, le lemme de surjectivité & confirmé tel que lu & \href{\leanblob/Combinatorics/Folder76.lean}{\texttt{\detokenize{Folder76}}} & \ref{sec:76}\\
77 & Le discriminant universel modulo 2 et modulo 4, la sphère, la symétrie canonique & plus général & \href{\leanblob/RingTheory/Folder77.lean}{\texttt{\detokenize{Folder77}}} & \ref{sec:77}\\
79 & Graphes à homothéties, commutant et étoiles sur $(\mathbf Z/n)^2$ & plus général ; partiel & \href{\leanblob/Combinatorics/Folder79.lean}{\texttt{\detokenize{Folder79}}} & \ref{sec:79}\\
81 & Trois cordes autour d'un triangle & confirmé tel que lu ; faux sur la page (contre-exemple) & \href{\leanblobmain/Combinatorics/Folder81.lean}{\texttt{\detokenize{Folder81}}} & \ref{sec:81}\\
154 & Pseudo-droites, générisations et balayages & plus général ; confirmé tel que lu & \href{\leanblob/Combinatorics/Folder154.lean}{\texttt{\detokenize{Folder154}}} & \ref{sec:154}\\
85 & Représentations de $G_2$ et de $\mathbb D_\infty$ dans $\mathrm{PGL}_2$, rotation d'ordre 5 & partiel & \href{\leanblob/Geometry/Folder85.lean}{\texttt{\detokenize{Folder85}}} & \ref{sec:85}\\
\multicolumn{5}{@{}l}{\textit{Jeux et combinatoire}}\\[1pt]
68 & Les théories de l'orientation et leurs applications de Stokes & confirmé tel que lu ; plus général & \href{\leanblob/AlgebraicTopology/Folder68.lean}{\texttt{\detokenize{Folder68}}} & \ref{sec:68}\\
\multicolumn{5}{@{}l}{\textit{Groupes fondamentaux et théorie de Galois}}\\[1pt]
29 & Le critère du déterminant sur l'inertie modérée & confirmé tel que lu ; faux sur la page (contre-exemple) ; partiel & \href{\leanblob/AlgebraicGeometry/Folder29.lean}{\texttt{\detokenize{Folder29}}} & \ref{sec:29}\\
145 & L'exposant unité dans le groupe profini libre & plus général & \href{\leanblob/NumberTheory/Folder145.lean}{\texttt{\detokenize{Folder145}}} & \ref{sec:145}\\
\multicolumn{5}{@{}l}{\textit{Polyèdres et géométrie convexe}}\\[1pt]
70 & L'icosaèdre en coordonnées universelles, fidèle en toute caractéristique, et sa conique modulo 5 & partiel ; plus général & \href{\leanblob/Geometry/Folder70.lean}{\texttt{\detokenize{Folder70}}} & \ref{sec:70}\\
86 & Les cinq trièdres de l'icosaèdre et l'icosaèdre gauche & confirmé tel que lu & \href{\leanblob/Geometry/Folder86.lean}{\texttt{\detokenize{Folder86}}} & \ref{sec:86}\\
72 & Réalisations par pseudo-réflexions d'un polytope régulier & partiel ; faux sur la page (contre-exemple) & \href{\leanblob/Geometry/Folder72.lean}{\texttt{\detokenize{Folder72}}} & \ref{sec:72}\\
\multicolumn{5}{@{}l}{\textit{Théorie de l'homotopie et catégories tests}}\\[1pt]
136 & Le lemme binomial des ombres & plus général ; partiel ; confirmé tel que lu & \href{\leanblob/RingTheory/Folder136.lean}{\texttt{\detokenize{Folder136}}} & \ref{sec:136}\\
106 & Catégories à cofibrations, factorisation de Brown et critère $(\star\star)$ & plus général & \href{\leanblob/CategoryTheory/Folder106.lean}{\texttt{\detokenize{Folder106}}} & \ref{sec:106}\\
114 & Les localisateurs fondamentaux et la proposition 4 & correction de la lecture (hypothèse omise) & \href{\leanblob/CategoryTheory/Folder114.lean}{\texttt{\detokenize{Folder114}}} & \ref{sec:114}\\
118 & Produits stables sans asphéricité & confirmé tel que lu ; faux sur la page (contre-exemple) & \href{\leanblob/CategoryTheory/Folder118.lean}{\texttt{\detokenize{Folder118}}} & \ref{sec:118}\\
158 & Monoïdes finis, monoïdes à élément minimal, catégories finies & correction de la lecture (glose fausse) ; faux sur la page (contre-exemple) & \href{\leanblob/CategoryTheory/Folder158.lean}{\texttt{\detokenize{Folder158}}} & \ref{sec:158}\\
104 & Catégories de modèles, trois exemples, épinglages, un complexe globulaire & partiel & \href{\leanblob/CategoryTheory/Folder104.lean}{\texttt{\detokenize{Folder104}}} & \ref{sec:104}\\
\multicolumn{5}{@{}l}{\textit{Topologie modérée et espaces stratifiés}}\\[1pt]
121 & La décomposition cellulaire admissible la plus grossière & confirmé tel que lu & \href{\leanblob/Topology/Folder121.lean}{\texttt{\detokenize{Folder121}}} & \ref{sec:121}\\
120 & Sommes amalgamées, écraser une partie modérée sur un corps & plus général & \href{\leanblob/Topology/Folder120.lean}{\texttt{\detokenize{Folder120}}} & \ref{sec:120}\\
150 & Voisinages coniques, un contre-exemple sur {[0, 1]} & faux sur la page (contre-exemple) ; partiel & \href{\leanblob/Topology/Folder150.lean}{\texttt{\detokenize{Folder150}}} & \ref{sec:150}\\
\multicolumn{5}{@{}l}{\textit{Géométrie anabélienne et dessins}}\\[1pt]
146 & Les exposants trivialisants de $L_i$ et de $L$ sur $M_{0,n}$ & partiel & \href{\leanblob/AlgebraicGeometry/Folder146.lean}{\texttt{\detokenize{Folder146}}} & \ref{sec:146}\\
140-1 & Le groupe $H^1(U_{0,3}, \mathfrak S_3; \mathbf G_m)$ & partiel & \href{\leanblob/AlgebraicGeometry/Folder140_1.lean}{\texttt{\detokenize{Folder140_1}}} & \ref{sec:140-1}\\
\multicolumn{5}{@{}l}{\textit{Ordres et géométrie des formes}}\\[1pt]
156-1 & Le modèle-segment est un biordre & confirmé tel que lu & \href{\leanblob/Order/Folder156_1.lean}{\texttt{\detokenize{Folder156_1}}} & \ref{sec:156-1}\\
156-2 & Les rives d'une partie fermée & partiel & \href{\leanblob/Order/Folder156_2.lean}{\texttt{\detokenize{Folder156_2}}} & \ref{sec:156-2}\\
156-3 & L'intermédiarité se lit sur les découpages & confirmé tel que lu ; faux sur la page (contre-exemple) & \href{\leanblob/Order/Folder156_3.lean}{\texttt{\detokenize{Folder156_3}}} & \ref{sec:156-3}\\
156-4 & Les parties saturées ne forment pas une algèbre de Boole & conjecture de la page réfutée ; confirmé tel que lu ; faux sur la page (contre-exemple) & \href{\leanblob/Order/Folder156_4.lean}{\texttt{\detokenize{Folder156_4}}} & \ref{sec:156-4}\\
156-5 & Le recollement des ultra-topologies & confirmé tel que lu ; faux sur la page (contre-exemple) & \href{\leanblobmain/Order/Folder156_5.lean}{\texttt{\detokenize{Folder156_5}}} & \ref{sec:156-5}\\
156-6 & Le lemme des images réciproques, et les ateliers triviaux & confirmé tel que lu ; faux sur la page (contre-exemple) & \href{\leanblobmain/Order/Folder156_6.lean}{\texttt{\detokenize{Folder156_6}}} & \ref{sec:156-6}\\
156-7 & Supports ponctuels, ficelle à deux brins, loi orthomodulaire & confirmé tel que lu ; correction de la lecture (hypothèse omise) ; faux sur la page (contre-exemple) & \href{\leanblobmain/Order/Folder156_7.lean}{\texttt{\detokenize{Folder156_7}}} & \ref{sec:156-7}\\
156-8 & Les axiomes d'un magasin et le « canular » de la page 102 & confirmé tel que lu ; faux sur la page (contre-exemple) & \href{\leanblobmain/Order/Folder156_8.lean}{\texttt{\detokenize{Folder156_8}}} & \ref{sec:156-8}\\
156-9 & Un spatios fini qui n'est pas orthomodulaire & confirmé tel que lu ; faux sur la page (contre-exemple) & \href{\leanblobmain/Order/Folder156_9.lean}{\texttt{\detokenize{Folder156_9}}} & \ref{sec:156-9}\\
\bottomrule
\end{longtable}}
\end{landscape}

\section*{Mode d'emploi}\addcontentsline{toc}{section}{Mode d'emploi}\label{sec:mode}

\rubrique{Le plan d'une section} Chaque section suit les mêmes rubriques, dans cet ordre, chacune quand elle a lieu. \emph{Le feuillet} : le contenu des pages. \emph{Contexte} : l'histoire du dossier et la littérature. \emph{Conventions} : les définitions que la lecture laisse implicites et le cadre de la formalisation. \emph{Énoncés} : les énoncés tels que la lecture les donne, leurs démonstrations et des remarques, sur les hypothèses superflues ou nécessaires, les contre-exemples, les corrections de la lecture ou de la page. \emph{La preuve en Lean} : la portée de la preuve vérifiée. \emph{Non démontré ici} : les énoncés de la cote qui restent.

\rubrique{Le rangement} Chaque cote a sa section, et les sections suivent l'ordre chronologique des thèmes. Les thèmes sont ceux de la carte des mathématiques du fonds que publie le site (\q{A map of the mathematics in the fonds}), qui classe les mots-clés des lectures sous une trentaine de sujets. Une cote est rangée sous le sujet qui porte le plus de ses mots-clés et, à égalité, sous celui dont relève l'énoncé démontré. La date d'un thème est celle de la carte : la moyenne, sur ses cotes, du milieu de leur datation par l'inventaire. Cette moyenne indique une tendance. Dans un thème, les cotes suivent leur propre datation, et les cotes non datées viennent en dernier. Le rangement suit le vocabulaire de la carte : l'invariance de Morita de la cote~113 relève par exemple de l'analyse fonctionnelle, par le produit tensoriel des catégories linéaires. Cinq pièces du fonds Grothendieck--Illusie de l'IHÉS, qui n'ont pas de lecture modernisée, ont leur section : un tapuscrit sur les modules à $n$-présentation finie en algèbre commutative (§\,\ref{sec:ihes-sga6-1-5}), des notes sur le groupe $K$ d'une catégorie triangulée et de son quotient de Verdier en K-théorie (§\,\ref{sec:ihes-sga6-2-3}), dont les énoncés sont lus sur la transcription, une page isolée de notes pour SGA~6 sur les sous-catégories abéliennes pleines et les catégories dérivées, rangée à leur suite (§\,\ref{sec:ihes-sga6-2-5}), une lettre à Verdier sur les invariants des catégories de Picard en catégories et foncteurs (§\,\ref{sec:ihes-sga4-1-4}), dont les énoncés sont ceux des fiches de l'onglet Findings, et la définition des objets \q{sereins} du manuscrit \q{Motifs} en catégories tensorielles (§\,\ref{sec:ihes-2ill5}).

Trois thèmes de la carte n'ont pas de section de cote ici ; deux n'ont aucun énoncé vérifié, le troisième, les motifs, un énoncé démontré en partie (cote~12). Chacun garde sa partie, à sa place chronologique : elle le dit, nomme les théories qui manquent à la bibliothèque, donne les cotes du thème et la liste de leurs pistes ouvertes.

\rubrique{Les encadrés} Les résultats principaux sont encadrés. Un énoncé démontré par piste de l'onglet Findings entièrement démontrée y est appelé théorème. Il porte le nom de Grothendieck quand les feuillets l'énoncent ; quand la démonstration établit davantage que la page, la remarque qui suit le dit, et si l'énoncé encadré est la forme générale, son étiquette renvoie à la page sans le nom de Grothendieck. Un énoncé que les feuillets ne font pas, trouvé par l'édition (extension, lemme, reconstruction), ne porte jamais son nom et se dit énoncé de l'édition ; un énoncé qui établit qu'une affirmation de la page ou de la lecture est fausse y est appelé contre-exemple. Les autres énoncés de la lecture gardent le nom d'énoncé.

Une piste restante que les feuillets conjecturent ou demandent est encadrée comme une conjecture de Grothendieck ; une question que pose seulement l'édition ne porte pas son nom. Une piste restante que les feuillets affirment, avec ou sans démonstration, est encadrée comme un théorème de Grothendieck, avec en marge la mention \textcolor{piste}{\ensuremath{\lozenge}}~\emph{non vérifié en Lean} : l'énoncé est rapporté, sa démonstration n'est pas vérifiée.

\rubrique{Les losanges} Le losange \lie{$n$} marque un énoncé lié au théorème numéroté~$n$ de la frise des œuvres du site (\q{The works, on the same years}), qui place ses principaux théorèmes à l'année de l'article ou de l'exposé qui les démontre. Trois énoncés le portent. Le feuillet~2 de la cote~125 enchaîne cohomologie locale, complétion formelle et dualité. Il relève de la dualité cohérente et de la géométrie formelle (théorème~6, Séminaire Bourbaki n\textsuperscript{o}\,149 et 195, EGA~III\textsubscript{1}) et des théorèmes de Lefschetz par la cohomologie locale (SGA~2, théorème~9). La proposition~2.15 de la cote~21 invoque le critère de Baer sous le nom de \q{Tohoku}, et l'énoncé des pages~14 et~15 de la cote~19 porte sur une catégorie de Grothendieck à générateur ; tous deux relèvent de l'article de Tôhoku (théorème~4). Le lien porte sur le sujet ; aucun de ces énoncés n'est un théorème de la frise.

Le losange rouge \textcolor{piste}{\ensuremath{\blacklozenge}} marque les énoncés, démontrés ou non, que l'onglet Findings du site retient comme pistes. Ce sont des énoncés du dossier, ou de la pièce de l'IHÉS, qui pourraient manquer à la littérature publiée, soit que la recherche n'en ait rien trouvé dans les sources lues (\q{candidate}), soit qu'elle reste à faire (\q{unsearched}). Une piste n'est ni un résultat établi ni une affirmation de priorité. Le losange gris \textcolor{pisteresolue}{\ensuremath{\blacklozenge}} marque une piste réglée depuis : la recherche a retrouvé l'énoncé dans la littérature, ou il a été confirmé par l'auteur de la source citée (cote~118). Le recensement des cartes sphériques de la cote~138 garde le losange rouge : l'auteur de l'édition l'a vérifié sur la preuve en Lean, mais aucune correspondance n'a été trouvée dans la littérature. Démontrer une piste ne dit pas que l'énoncé manque à la littérature : sur ce point, la piste reste ouverte. Les autres énoncés démontrés sont des résultats classiques, des lemmes ou des corrections de la lecture.

\rubrique{Les lettres} Sous le titre de chaque partie, quand le fonds en conserve, un paragraphe donne les lettres datées qui situent la partie dans le temps, chacune avec sa cote, son lot et sa page, d'après les registres du site. Dans deux parties, une ligne \textit{Ailleurs} signale des formalisations extérieures au projet qui touchent leur thème.

\rubrique{Les bibliothèques} Les preuves sont comptées comme l'onglet Findings du site les présente, une fiche par preuve en Lean. L'annexe cite le fichier Lean de \nbpreuves{} fiches ; pour \nbpreuvesstacks{} d'entre elles, ce fichier importe la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}, directement ou par un autre fichier du dépôt des preuves. C'est une formalisation en Lean du Stacks Project \cite{stacks}. Elle a ce qui manque à mathlib pour ces énoncés : complexes de Koszul, platitude générique, cohomologie locale, morphismes de topos, lissité formelle pour une topologie adique, différentielles à puissances divisées, coordonnées de Frobenius, critère local de platitude et théorème de Chase, homotopies simpliciales, groupe $K'_0$ des modules de type fini, cohomologies de Weil classiques, lissité formelle et régularité géométrique, anneaux de Nagata et excellents, lemme d'Abhyankar, théorème des fonctions formelles, théorème de structure de Cohen, algèbres finies sur un anneau strictement hensélien, platitude le long d'un idéal nilpotent, invariance topologique du site étale, voisinages étales qui découpent un morphisme quasi-fini, descente des morphismes séparés et quasi-finis, complexe d'Amitsur et descente fidèlement plate des modules, sections à support et leur suite exacte longue, faisceaux de modules de type fini. Le dépôt des preuves, \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs}{Commutator-IO/GrothendieckArchivesProofs}, dépend à la fois de mathlib et de cette bibliothèque, épinglée au commit \texttt{ea58435}, avec la version de mathlib qu'elle utilise ; la plupart viennent de sa partie \texttt{StacksFrontier}, écrite par des agents et pas encore relue par ses mainteneurs. Une preuve qui en dépend cite l'étiquette du Stacks Project de l'énoncé qu'elle emprunte.

\rubrique{Travaux voisins} Ces preuves sont modestes à côté d'autres travaux récents. Depuis le 6 octobre 2026, OpenAI publie des manuscrits produits par un modèle interne, non relus par des pairs, dont une partie s'accompagne de formalisations en Lean~4 ; le catalogue en comptait 756 le 20 décembre\footnote{\url{https://github.com/openai/math}, consulté le 20 décembre 2026. La portée des formalisations citées ici est celle que décrivent ses pages \texttt{lean/docs/008.md}, \texttt{032.md}, \texttt{312.md}, \texttt{382.md} et \texttt{386.md}.}. Plusieurs annoncent des énoncés issus du programme de Grothendieck, ou qui en sont proches.

Trois d'entre eux sont formalisés, en tout ou en partie. Pour la conjecture de Deligne--Drinfeld sur l'algèbre de Lie de Grothendieck--Teichmüller, la formalisation établit la liberté de l'algèbre de Lie des solutions rationnelles de l'antisymétrie, de la relation à trois termes et du pentagone à quatre brins, munie du crochet d'Ihara, avec un générateur en chaque poids impair au moins égal à~3, et l'isomorphisme continu après complétion par le poids ; les conséquences pour le complexe des graphes n'y sont pas. La conjecture de Hodge rationnelle pour les variétés abéliennes à multiplication complexe est formalisée depuis le 26 octobre, sans les conséquences que le manuscrit en tire par des théorèmes de Milne : la conjecture de Tate pour les variétés abéliennes sur les corps finis et la conjecture standard de type Hodge pour les variétés abéliennes. Pour l'hypothèse d'homotopie, la formalisation se borne à un théorème intermédiaire, rappelé dans la partie sur l'homotopie.

La conjecture des sections $p$-adique locale, et celle sur $\mathbb{Q}$ pour les courbes modulaires $X_0(N)$ et $X_1(N)$ de genre au moins deux, sont annoncées sans formalisation. Il en va de même de la conjecture de Mumford--Tate pour les variétés abéliennes, ajoutée le 12 décembre : le manuscrit en déduit que le degré de transcendance des périodes du $H^1$ d'une variété abélienne sur un corps de nombres est la dimension de son groupe de Mumford--Tate, comme le prévoit la conjecture des périodes de Grothendieck. Le 19 décembre s'y est jointe la conjecture de Tate pour les diviseurs en caractéristique positive ; la formalisation couvre les variétés projectives lisses de dimension au plus deux sur un corps fini.

Le projet n'a ni compilé ni vérifié ce code ; ce qui en est dit vient de ses pages de description. Les énoncés de l'annexe sont élémentaires, le plus souvent classiques, et aucun n'est une conjecture de Grothendieck.

D'autres textes de décembre 2026 portent sur les notes elles-mêmes. Des prépublications et des notes produites par des IA, qu'aucun humain n'a vérifiées, annoncent des réponses à sept des questions ouvertes que l'édition y avait relevées. Quand un de leurs lemmes a été démontré ici, la section de la cote le dit et les cite.

\part{Cycles algébriques et conjectures standard}
\lettres{Le 27 août 1965, il énonce pour Serre les conjectures standard A, A$'$, A$''$ et B (\lot{14}{3}{43}). La cote 16 garde deux lettres à John Coates, datées de sa main du 6.1.1966 et du 4.1.1967 (\lot{16}{3}{47}, \lot{16}{3}{43}). La première donne des formes équivalentes de la conjecture C ; la seconde situe la conjecture de l'indice et l'indépendance des conjectures à l'égard de la polarisation. Les anneaux gradués étudiés ici sont rangés dans le même dossier.}
\ailleurs{le dépôt d'OpenAI cité au mode d'emploi annonce la conjecture de Hodge rationnelle pour les variétés abéliennes à multiplication complexe. Il en tire, par des théorèmes de Milne, la conjecture standard de type Hodge pour les variétés abéliennes en toute caractéristique, qui est la conjecture~B de la lettre à Serre, celle de positivité (\lot{14}{3}{44}). L'énoncé sur la conjecture de Hodge est formalisé, ses conséquences ne le sont pas, et rien n'est relu par des pairs ; trois manuscrits voisins, sur les classes de Weil et les surfaces K3, ont été retirés le 7 octobre 2026. La cote~16 ne donne lieu ici qu'à des énoncés d'algèbre, sur l'opérateur $\Lambda$ et sur les algèbres de Hodge d'ordre~2, sans lien de démonstration avec ces conjectures.}
\section[Cote 11 : la sous-algèbre tautologique des puissances de X, un modèle algébrique]{Cote 11 : la sous-algèbre tautologique de $H^*(X^k)$, un modèle algébrique\protect\verifie{AlgebraicGeometry/Folder11}}\label{sec:11}

\rubrique{Le feuillet} La cote 11, \emph{Formalisme des correspondances}, cinquante-sept pages que l'inventaire date \q{à partir de 1961}, se clôt sur la sous-algèbre de $H^*(X^k)$ engendrée par les images inverses $y_i$ de la classe d'un point et par les classes des diagonales partielles (pages~50 à~56). La page~50 en donne les relations pour $k = 2$ et $k = 3$ (\lot{11}{3}{50}) ; la page~56 encadre la borne $s + s' \leqslant k + 1$ pour deux polydiagonales à $s$ et $s'$ blocs qui se coupent suivant la petite diagonale, trouve la petite diagonale dans le cas d'égalité, la nullité \q{pour raison de degrés} si $k > s + s'$, et laisse le cas $k = s + s'$ sur un $\chi$ repassé à l'encre forte, biffé ou seulement renforcé, suivi d'un point d'interrogation (\lot{11}{3}{56}) ; la révision du 24 novembre 2026 sur le fac-similé, passage machine non relu par un lecteur, ne tranche pas entre les deux. La lecture donne $\chi$ par la formule d'intersection en excès et énonce la table de multiplication complète ; cette table est de l'édition. Aucune géométrie n'est formalisée ici : tout se déduit de quelques identités que vérifie la classe de la diagonale.

\rubrique{Conventions} On se donne un anneau commutatif $k$, une $k$-algèbre commutative $A$, un élément $\Delta \in A \otimes A$, une classe $y \in A$, un scalaire $\chi$ et une forme linéaire $\int$ sur $A$, avec
\[
(a \otimes 1)\Delta = (1 \otimes a)\Delta, \quad \Delta \text{ symétrique}, \quad m(\Delta) = \chi\, y, \quad (y \otimes 1)\Delta = y \otimes y, \quad y^2 = 0,
\]
et, pour les images directes, $\int y = 1$, $\int 1 = 0$, $(\mathrm{id} \otimes \textstyle\int)\Delta = 1$. Dans une $k$-algèbre commutative $B$ munie de morphismes $\iota_1, \dots, \iota_k : A \to B$ (par exemple $A^{\otimes k}$), on pose $y_i = \iota_i(y)$ et $\delta_{ij} = (\iota_i, \iota_j)(\Delta)$ ; ainsi $\delta_{ii} = \chi\, y_i$. Pour une partie $V$ et une racine $r \in V$, la petite diagonale est $\delta_V = \prod_{v \in V \smallsetminus \{r\}} \delta_{rv}$ ; elle ne dépend pas de $r$.

\rubrique{Énoncés}
\begin{enonce}[Le modèle]
Soient $k$ un corps, $A$ une $k$-algèbre commutative de dimension finie, $(b_i)$ et $(b'_i)$ deux bases duales pour $(a, b) \mapsto \int ab$, $\varepsilon : A \to k$ une augmentation de noyau nilpotent, et $y$ tel que $ay = \varepsilon(a)\,y$, $\int y = 1$, $\int 1 = 0$, $\varepsilon(y) = 0$. Alors $\Delta = \sum_i b_i \otimes b'_i$ vérifie les identités ci-dessus, avec $\chi = \dim A$.
\end{enonce}

C'est le cas pair d'une algèbre à dualité de Poincaré, où $\chi = \dim H^*(X)$ ; le cas des classes de degré impair, avec signes, n'est pas formalisé (Lean : \texttt{model}) ; l'étape de la page~33 l'est dans le cas gradué (fin de la section).

\begin{enonce}[Grothendieck, page 50]
Pour $k = 2$ : $y_1\delta = y_2\delta = y_1y_2$ et $\delta^2 = \chi\, y_1y_2$. Pour $k = 3$, avec $\delta = \delta_{\{1,2,3\}}$ : $\delta_{12}\delta_{23} = \delta_{12}\delta_{13} = \delta_{23}\delta_{13} = \delta$, $\delta_{ij}^2 = \chi\, y_iy_j$, $\delta_{ij}\,y_i = y_iy_j$, $\delta\, y_i = y_1y_2y_3$, $\delta^2 = 0$ et $\delta_{ij}\,\delta = \chi\, y_1y_2y_3$.
\end{enonce}

Lean : \texttt{table\_two}, \texttt{table\_three}.

\noindent\emph{L'idée.} Sur une arête $(i, j)$, la diagonale $\delta_{ij}$ identifie les facteurs $i$ et $j$ : multiplié par $\delta_{ij}$, un produit de classes ne change pas quand on remplace l'indice $j$ par $i$. On contracte ainsi les arêtes une à une ; une arête en surplus devient une boucle, qui vaut $\chi\, y_i$, et une seconde boucle donne $0$ puisque $y_i^2 = 0$.

\begin{encadre}
\begin{theoreme}[D'après les pages 54 et 56, règle des multigraphes, énoncé de l'édition\piste{11-tautological-diagonal-product-rule}]\label{thm:11-graphes}
Soit $E$ une famille finie d'arêtes, boucles et arêtes multiples permises, sur un ensemble fini $V$ qu'elle rend connexe, et $\delta_E = \prod_{(i,j) \in E} \delta_{ij}$. Alors $|V| \leqslant |E| + 1$, et $\delta_E$ vaut $\delta_V$ si $|E| = |V| - 1$, $\chi \prod_{v \in V} y_v$ si $|E| = |V|$, et $0$ si $|E| > |V|$.
\end{theoreme}
\end{encadre}

\begin{proof}
Par récurrence sur $|E|$. Sans arête, $V$ est un point et $\delta_E = 1 = \delta_V$. Une boucle en $i$ vaut $\chi\, y_i$ ; on la retire sans rompre la connexité, et l'on conclut par $y_i\,\delta_V = \prod_{v \in V} y_v$ et $y_i^2 = 0$. Une arête $(i, j)$ avec $i \neq j$ autorise le transfert : la première identité donne $\delta_{ij}\,\iota_j(a) = \delta_{ij}\,\iota_i(a)$, donc, multiplié par $\delta_{ij}$, tout produit de classes reste le même quand on y remplace l'indice $j$ par $i$. On contracte ainsi l'arête : le reste devient un multigraphe connexe sur $V \smallsetminus \{j\}$, avec une arête et un sommet de moins, des arêtes parallèles à $(i,j)$ devenant des boucles. Il reste à voir que $\delta_{ij}$ fait repasser de $V \smallsetminus \{j\}$ à $V$ dans chacun des trois cas, ce que donnent le transfert, la symétrie de $\Delta$ et $y_i\,\delta_{ij} = y_iy_j$.
\end{proof}

Pour $k = 3$, trois relations de la page~50 se lisent sur trois multigraphes connexes à trois sommets, avec deux, trois et quatre arêtes :
\begin{center}
\begin{tikzpicture}[x=1cm, y=1cm, every node/.style={font=\small}]
\tikzset{pt/.style={circle, fill, inner sep=1.4pt}}
\begin{scope}
\node[pt, label=below:$1$] (1) at (0,0) {}; \node[pt, label=below:$2$] (2) at (1.6,0) {}; \node[pt, label=above:$3$] (3) at (0.8,1.3) {};
\draw (1)--(2) (2)--(3);
\node at (0.8,-1) {$\delta_{12}\delta_{23} = \delta$};
\end{scope}
\begin{scope}[xshift=4.2cm]
\node[pt, label=below:$1$] (1) at (0,0) {}; \node[pt, label=below:$2$] (2) at (1.6,0) {}; \node[pt, label=above:$3$] (3) at (0.8,1.3) {};
\draw (1)--(2) (2)--(3) (1)--(3);
\node at (0.8,-1) {$\delta_{13}\,\delta = \chi\, y_1y_2y_3$};
\end{scope}
\begin{scope}[xshift=8.4cm]
\node[pt, label=below:$1$] (1) at (0,0) {}; \node[pt, label=below:$2$] (2) at (1.6,0) {}; \node[pt, label=above:$3$] (3) at (0.8,1.3) {};
\draw (1) to[bend left=15] (2); \draw (1) to[bend right=15] (2);
\draw (2) to[bend left=15] (3); \draw (2) to[bend right=15] (3);
\node at (0.8,-1) {$\delta^2 = 0$};
\end{scope}
\end{tikzpicture}
\end{center}

\begin{corollaire*}[Grothendieck, page 56, et la table de l'édition]
Soient $R$ et $R'$ deux partitions des $k$ indices, à $s$ et $s'$ blocs, dont la borne supérieure est la partition grossière, et $\delta_R = \prod_{P \in R} \delta_P$. Alors $s + s' \leqslant k + 1$, et $\delta_R\,\delta_{R'}$ vaut la petite diagonale si $s + s' = k + 1$, $\chi\, y_1 \cdots y_k$ si $s + s' = k$, et $0$ si $s + s' < k$. Avec un bloc marqué d'un point, $y_j\,\delta_R\,\delta_{R'}$ vaut $y_1 \cdots y_k$ si $s + s' = k + 1$ et $0$ sinon ; avec deux, le produit est nul.
\end{corollaire*}

Les arêtes de $R$ et $R'$ joignant chaque bloc à son plus petit élément sont au nombre de $2k - s - s'$, et forment un multigraphe connexe : le théorème~\ref{thm:11-graphes} donne tout (Lean : \texttt{graph\_rule}, \texttt{product\_rule}, \texttt{product\_rule\_pointed}).

\begin{enonce}[D'après la page 54, réduction aux blocs de $R''$, énoncé de l'édition]
Soient $R$ et $R'$ deux partitions des indices, et $R''$ une partition moins fine que l'une et l'autre dont chaque bloc est connexe pour la relation \q{être dans un même bloc de $R$ ou de $R'$} (c'est la borne supérieure de $R$ et $R'$). Pour un bloc $C$ de $R''$, soient $b$ et $b'$ les nombres de blocs de $R$ et de $R'$ contenus dans $C$. Alors $b + b' \leqslant |C| + 1$, et $\delta_R\,\delta_{R'} = \prod_{C \in R''} c_C$, où $c_C$ vaut $\delta_C$ si $b + b' = |C| + 1$, $\chi \prod_{v \in C} y_v$ si $b + b' = |C|$, et $0$ si $b + b' < |C|$. Plus généralement, pour toute partie $M$ d'indices marqués, $\prod_{m \in M} y_m \cdot \delta_R\,\delta_{R'}$ est le produit sur les blocs $C$ de : $c_C$ si $C$ ne contient aucune marque ; $\prod_{v \in C} y_v$ s'il en contient une et si $b + b' = |C| + 1$ ; $0$ sinon. En particulier, deux marques dans un même bloc de $R''$ donnent $0$.
\end{enonce}

Les classes $\varepsilon_{R,J}$ de la lecture sont les $y_j\,\delta_R$ pour $j \in J$, puisque $y_j\,\delta_J = \prod_{i \in J} y_i$ ; l'énoncé, avec $M = \{j, j'\}$, donne donc la proposition de la lecture tout entière, pour des partitions quelconques. On regroupe les blocs de $R$ et de $R'$ selon le bloc de $R''$ qui les contient : les arêtes en étoile de ceux qui tombent dans $C$ sont au nombre de $2|C| - b - b'$ et rendent $C$ connexe (une chaîne de la relation ne sort pas du bloc de son origine), et le théorème~\ref{thm:11-graphes} s'applique bloc par bloc ; une marque $y_m$ se range dans le facteur de son bloc, où $y_m\,\delta_C = \prod_{v \in C} y_v$, $y_m^2 = 0$ et $y_m \prod_{v \in C} y_v = 0$ concluent (Lean : \texttt{join\_rule}, \texttt{join\_rule\_marked}, \texttt{join\_rule\_two\_marks}). La borne supérieure $R''$ est donnée par ses propriétés, non construite.

\begin{enonce}[Page 56, stabilités, en un facteur]
Dans $B \otimes A$, l'image directe $\mathrm{id} \otimes \int$ par la projection qui oublie le dernier facteur $\ast$ annule les classes qui ne le font pas intervenir, et envoie $x\,y_\ast$ et $x\,\delta_{i\ast}$ sur $x$ ; l'image inverse envoie $\delta_{ij}$ sur $\delta_{ij}$ et $y_i$ sur $y_i$.
\end{enonce}

Lean : \texttt{push\_old}, \texttt{push\_point}, \texttt{push\_diag}, \texttt{pull\_d}.

\paragraph{Remarques.} La règle tient plus généralement que la table de la lecture : pour tout multigraphe connexe, dans toute algèbre où vivent une classe de la diagonale et une classe de point. Le coefficient $\chi$ du cas $s + s' = k$, biffé ou seulement repassé à l'encre sur la page, est bien celui que la lecture donne. La nullité de l'image directe d'une classe qui n'implique pas le facteur oublié demande $\int 1 = 0$, ce que donne en géométrie la raison de degré.

\rubrique{Non démontré ici} Le cadre géométrique et la formule d'intersection en excès ; l'engendrement par $\boxtimes$ de la conclusion encadrée ; la catégorie des correspondances d'une théorie bivariante (pages~2 à~18), les sous-foncteurs stables (pages~20 à~24), les signes de Koszul des pages~26 à~30 et la Proposition de la page~39, la seconde mouture (pages~41 à~47) hors de l'équivalence de la sous-section suivante.

\subsection*{Algèbres bivariantes simpliciales et algèbres de Poincaré (pages 37 et 41)}

La page~33 définit la catégorie $\mathcal{C}$ des algèbres bivariantes : une $k$-algèbre $A$ munie d'une forme $\kappa_A : A \to k$ (sa \emph{jauge}), un morphisme $A \to B$ étant un couple $(f_*, f^*)$ d'un homomorphisme d'algèbres $f^* : B \to A$ et d'une application linéaire $f_* : A \to B$ qui vérifie la formule de projection $f_*(f^*(y)\,x) = y\,f_*(x)$ et $\kappa_B f_* = \kappa_A$. Une \emph{algèbre de Poincaré} est une telle algèbre, de dimension finie sur le corps $k$, où $(x, y) \mapsto \kappa(xy)$ est non dégénérée. Une \emph{algèbre bivariante simpliciale} est un foncteur contravariant $I \mapsto A(I)$ des ensembles finis non vides, avec toutes les applications, vers $\mathcal{C}$ : pour $\alpha : I \to J$, une image inverse $\alpha^* : A(I) \to A(J)$ et une image directe $\alpha_* : A(J) \to A(I)$, fonctorielles, avec la formule de projection et la conservation des jauges. Les pages~37 et~41 affirment, sans démonstration et avec \q{à vérifier}, que l'évaluation en un point est une équivalence avec les algèbres de Poincaré. La lecture restreint l'énoncé aux objets \emph{spéciaux}, sans quoi il est faux (l'objet constant $I \mapsto P$ a la même valeur en un point que $I \mapsto P^{\otimes I}$). On le démontre sous cette forme, dans le cas commutatif : algèbres commutatives sans graduation, c'est-à-dire, pour la cohomologie, le cas où tous les degrés sont pairs et où il n'y a pas de signe de Koszul.

\noindent\emph{L'idée.} Dans une algèbre de Poincaré, la forme $\kappa(xy)$ identifie l'algèbre à son dual, et l'image directe est l'adjointe de l'image inverse : un morphisme est déterminé par son image inverse. La condition de Künneth fait de $A(I)$ la puissance tensorielle de $A(\mathrm{pt})$, engendrée par les images inverses le long des points de $I$ ; tout se lit donc en un point.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 37 et 41, forme de l'édition, cas commutatif\piste{11-simplicial-bivariant-poincare-equivalence}]
Soit $k$ un corps. Disons qu'une algèbre bivariante simpliciale $A$ est \emph{spéciale} si $A(\mathrm{pt})$ est une algèbre de Poincaré, si, pour tout $I$, les deux images inverses définissent un isomorphisme de Künneth $A(I) \otimes A(\mathrm{pt}) \xrightarrow{\sim} A(I \sqcup \mathrm{pt})$, et si les jauges sont multiplicatives : $\kappa_{A(I \sqcup \mathrm{pt})}(a \otimes b) = \kappa_{A(I)}(a)\,\kappa_{A(\mathrm{pt})}(b)$. Alors l'évaluation $A \mapsto A(\mathrm{pt})$ est une équivalence entre la catégorie des algèbres bivariantes simpliciales spéciales, avec les transformations naturelles, et la sous-catégorie pleine de $\mathcal{C}$ formée des algèbres de Poincaré, d'inverse $P \mapsto (I \mapsto P^{\otimes I})$. Plus précisément :
\begin{enumerate}
\item dès que $B$ est spéciale, une transformation naturelle $A \to B$ est déterminée par son image inverse en un point, et tout morphisme $A(\mathrm{pt}) \to B(\mathrm{pt})$ de $\mathcal{C}$ est la valeur en un point d'une transformation naturelle $A \to B$, sans hypothèse sur $A$ ;
\item pour toute algèbre de Poincaré $P$, $I \mapsto P^{\otimes I}$, avec pour images inverses les multiplications le long des fibres et pour images directes leurs adjointes, est spéciale et vaut $P$ en un point, à un isomorphisme d'algèbres près qui respecte les jauges.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
\emph{L'image directe est l'adjointe de l'image inverse} (page~33). Si $D$ est de Poincaré, la forme $\kappa_D(xy)$ identifie $D$ à son dual ; pour un homomorphisme $h : D \to E$, il existe donc une unique application linéaire $h_* : E \to D$ telle que $\kappa_D(y\,h_*(x)) = \kappa_E(h(y)\,x)$, et elle vérifie la formule de projection et $\kappa_D h_* = \kappa_E$ (faire $y = 1$). Réciproquement, tout couple $(f_*, f^*)$ de $\mathcal{C}$ vérifie cette identité : $\kappa_B(y\,f_*(x)) = \kappa_B(f_*(f^*(y)\,x)) = \kappa_A(f^*(y)\,x)$. Dans la sous-catégorie pleine des algèbres de Poincaré, $f_*$ est donc déterminé par~$f^*$.

\emph{Les $A(I)$ d'un objet spécial sont de Poincaré.} Si $B$ et $C$ sont de Poincaré, $B \otimes C$ l'est pour la jauge produit : l'application $z \mapsto \kappa(z\,\cdot)$ de $B \otimes C$ dans son dual est le composé de l'isomorphisme $B \otimes C \to B^\vee \otimes C^\vee$ que donnent les deux dualités et de l'isomorphisme $B^\vee \otimes C^\vee \simeq (B \otimes C)^\vee$ de la dimension finie, comme on le voit sur les tenseurs purs. L'isomorphisme de Künneth, multiplicatif et compatible aux jauges, transporte la non-dégénérescence ; on conclut par récurrence sur le cardinal de~$I$.

\emph{Engendrement.} Par la même récurrence, deux homomorphismes de $A(I)$ dans une algèbre qui coïncident sur les images inverses $i^*$ de $A(\mathrm{pt})$ le long des points $i : \mathrm{pt} \to I$ sont égaux : sur $A(I) \otimes A(\mathrm{pt})$, on teste séparément les deux facteurs, et un point de $I$ composé avec l'inclusion $I \to I \sqcup \mathrm{pt}$ est un point de $I \sqcup \mathrm{pt}$.

\emph{Fidélité.} Si $\varphi$ et $\psi$ sont deux transformations naturelles $A \to B$ égales en un point, la naturalité donne $\varphi_I^* \circ i^* = i^* \circ \varphi_{\mathrm{pt}}^* = \psi_I^* \circ i^*$ pour chaque point $i$, d'où $\varphi_I^* = \psi_I^*$ par engendrement, puis $\varphi_{I*} = \psi_{I*}$ puisque $B(I)$ est de Poincaré.

\emph{Plénitude.} Soit $g = (g_*, g^*)$ un morphisme de $A(\mathrm{pt})$ vers $B(\mathrm{pt})$. On construit par récurrence $h_I : B(I) \to A(I)$ avec $h_I \circ i^* = i^* \circ g^*$ pour chaque point : $h_{I \sqcup \mathrm{pt}}$ est le composé de l'inverse de l'isomorphisme de Künneth de $B$, de $h_I \otimes g^*$ et de l'homomorphisme de Künneth de $A$ (qui n'a pas à être bijectif). L'engendrement donne la naturalité pour toute application $\alpha : I \to J$, puisque $\alpha \circ i$ est le point $\alpha(i)$. On prend pour $\varphi_{I*}$ l'adjointe de $h_I$ ; la naturalité des images directes se vérifie en accouplant avec un $y \in B(I)$, ce qui la ramène à celle des images inverses ; en un point, $h_{\mathrm{pt}} = g^*$ et l'adjointe est~$g_*$.

\emph{Surjectivité essentielle.} Pour $P$ de Poincaré, on pose $A(I) = P^{\otimes I}$ et, pour $\alpha : I \to J$, $\alpha^*(\otimes_i x_i) = \prod_i \iota_{\alpha(i)}(x_i)$, où $\iota_j$ place un facteur en position~$j$ : c'est la multiplication le long des fibres, avec $1$ hors de l'image. Cet homomorphisme envoie $\iota_i(a)$ sur $\iota_{\alpha(i)}(a)$, ce qui donne la fonctorialité par engendrement. La jauge est $\kappa(\otimes_i x_i) = \prod_i \kappa(x_i)$ ; l'homomorphisme de Künneth envoie $(\otimes_{i \in I} x_i) \otimes y$ sur le tenseur pur prolongé par $y$, et coïncide avec l'isomorphisme canonique $P^{\otimes I} \otimes P \simeq P^{\otimes (I \sqcup \mathrm{pt})}$ ; les jauges sont multiplicatives. Les $P^{\otimes I}$ sont alors de Poincaré, les images directes sont les adjointes, fonctorielles par unicité de l'adjointe, et $a \mapsto \iota_0(a)$ est un isomorphisme $P \simeq P^{\otimes \mathrm{pt}}$ qui respecte les jauges, donc un \q{bon} isomorphisme de $\mathcal{C}$ au sens de la page~33.
\end{proof}

Lean : \texttt{adj}, \texttt{adj\_unique}, \texttt{poincare\_tensor}, \texttt{Special.\allowbreak{}poincare\_all}, \texttt{Special.\allowbreak{}gen}, \texttt{faithful}, \texttt{full}, \texttt{powFun}, \texttt{powFun\_special}, \texttt{essSurj}, \texttt{GHom.\allowbreak{}ofEquiv}, et l'énoncé réuni \texttt{evaluation\_equivalence} (espace de noms \texttt{Folder11.\allowbreak{}Simplicial}).

\begin{corollaire}[Grothendieck, page 41, images directes d'une somme\piste{11-simplicial-bivariant-poincare-equivalence}]
Soient $D$, $D'$ des algèbres de Poincaré, $E$, $E'$ des algèbres jaugées et $h : D \to E$, $h' : D' \to E'$ des homomorphismes. Pour les jauges produits, l'adjointe de $h \otimes h'$ est $h_* \otimes h'_*$. En particulier, si $A$ est spéciale et $\alpha : I \to J$, l'image directe par $\alpha \sqcup \mathrm{id}_{\mathrm{pt}} : I \sqcup \mathrm{pt} \to J \sqcup \mathrm{pt}$, lue à travers les isomorphismes de Künneth, est $\alpha_* \otimes \mathrm{id}$ ; il en va de même de l'image inverse, $(\alpha \sqcup \mathrm{id})^* = \alpha^* \otimes \mathrm{id}$.
\end{corollaire}

\begin{proof}
Sur les tenseurs purs, $\kappa\bigl((y \otimes y')(h_*x \otimes h'_*x')\bigr) = \kappa_D(y\,h_*x)\,\kappa_{D'}(y'\,h'_*x') = \kappa_E(h(y)\,x)\,\kappa_{E'}(h'(y')\,x')$, et l'on conclut par bilinéarité et unicité de l'adjointe, $D \otimes D'$ étant de Poincaré. Dans l'objet spécial, $(\alpha \sqcup \mathrm{id})^*$ envoie $a \otimes b$ sur $\alpha^*(a) \otimes b$, parce que $(\alpha \sqcup \mathrm{id}) \circ \mathrm{incl}_I = \mathrm{incl}_J \circ \alpha$ et que le point ajouté va sur le point ajouté. Pour l'image directe, on accouple avec $w \in A(I) \otimes A(\mathrm{pt})$, ce qui est licite puisque $A(I \sqcup \mathrm{pt})$ est de Poincaré et que l'homomorphisme de Künneth est surjectif ; la formule de projection, la multiplicativité des jauges et l'identité $\kappa(\alpha^*(a)\,c) = \kappa(a\,\alpha_*(c))$ ramènent l'égalité aux tenseurs purs.
\end{proof}

Lean : \texttt{adj\_tensor}, \texttt{SFun.\allowbreak{}sumPt}, \texttt{SFun.\allowbreak{}pull\_sumPt}, \texttt{Special.\allowbreak{}gauge\_kun}, \texttt{push\_sumPt}. Le cas général $\alpha \sqcup \beta$ s'en déduit par récurrence, puisque toute somme $I' \sqcup I''$ s'obtient en ajoutant des points un à un ; cette récurrence, lourde dans le squelette, n'est pas écrite.

\noindent\emph{L'idée.} Dans l'objet constant, les deux points de $\{0, 1\}$ ont la même image inverse, l'identité de $P$, alors que dans $P \otimes P$ ils donnent $a \otimes 1$ et $1 \otimes a$, qui diffèrent pour un $a$ convenable. Une transformation naturelle de $I \mapsto P^{\otimes I}$ vers $C$ doit respecter cette coïncidence, et son image inverse en un point ne peut atteindre un tel~$a$.

\begin{encadre}
\begin{contrexemple}[l'objet constant, de l'édition\piste{11-simplicial-bivariant-poincare-equivalence}]
Soit $P$ une algèbre de Poincaré différente de $k$ (l'application $k \to P$ n'est pas surjective). L'objet constant $C : I \mapsto P$, où toutes les images inverses et directes sont l'identité et toutes les jauges $\kappa$, est une algèbre bivariante simpliciale de valeur $P$ en un point. Elle n'est pas spéciale, et aucune transformation naturelle de $I \mapsto P^{\otimes I}$ vers $C$ n'est surjective en un point. En particulier les deux objets ne sont pas isomorphes, bien qu'ils aient la même valeur, et l'isomorphisme $P^{\otimes \mathrm{pt}} \simeq P$ n'est la valeur d'aucune transformation naturelle : sans le mot \q{spéciale}, l'énoncé des pages~37 et~41 est faux, et la plénitude ci-dessus demande que le but soit spécial.
\end{contrexemple}
\end{encadre}

\begin{proof}
Il existe $a \in P$ avec $\kappa(1)\,a \neq \kappa(a)\cdot 1$ : si $\kappa(1) \neq 0$, tout $a$ hors de $k$ convient ; sinon, la non-dégénérescence appliquée à $1 \neq 0$ donne $a$ avec $\kappa(a) \neq 0$. L'homomorphisme de Künneth de $C$ est la multiplication $P \otimes P \to P$, qui identifie $a \otimes 1$ et $1 \otimes a$ ; or $(\mathrm{id} \otimes \kappa)$ les sépare. Si $\varphi$ est une transformation naturelle de $I \mapsto P^{\otimes I}$ vers $C$, la naturalité pour les deux points $0, 1$ de $\{0, 1\}$ donne $\iota_0 \circ \varphi^*_{\mathrm{pt}} = \varphi^*_{\{0,1\}} = \iota_1 \circ \varphi^*_{\mathrm{pt}}$ ; si $\varphi^*_{\mathrm{pt}}$ est surjective, $\iota_0(a) = \iota_1(a)$ dans $P \otimes P$, ce que contredit la forme linéaire $x_0 \otimes x_1 \mapsto \kappa(x_1)\,x_0$.
\end{proof}

Lean : \texttt{constFun}, \texttt{exists\_ne\_of\_poincare}, \texttt{constFun\_not\_special}, \texttt{constFun\_not\_full} (espace de noms \texttt{Folder11.\allowbreak{}Simplicial}).

\paragraph{Remarques.} La pleine fidélité ne demande que la spécialité du but : la source est une algèbre bivariante simpliciale quelconque. La catégorie des ensembles finis non vides est remplacée par son squelette, les ensembles $\{0, \dots, n\}$, et la spécialité par la seule décomposition $I \sqcup \mathrm{pt}$, dont les autres se déduisent par récurrence. La condition $(\alpha \sqcup \beta)_* = \alpha_* \otimes \beta_*$ de la page~41 n'est pas dans la définition : les images directes étant déterminées par les images inverses, elle en découle (corollaire ci-dessous). La multiplicativité des jauges est une hypothèse de l'édition, que vérifie le modèle $H^*(X^I)$ ; sans elle, rien n'assure que $A(I)$ soit de Poincaré. Ne sont pas formalisés : le cas gradué, avec les signes de Koszul des pages~28 et~30 ; et la seconde assertion de la page~41, ci-dessous.

\begin{encadre}
\begin{conjecture*}[Grothendieck, page 41, la classe de la diagonale]
Le foncteur $A(\cdot) \mapsto (A(\mathrm{pt}), \Delta)$, avec $\Delta = \delta_*(1)$ de degré $d(A)$, est pleinement fidèle vers les algèbres jaugées munies d'un tel~$\Delta$.
\end{conjecture*}
\end{encadre}
{\small La page laisse \q{à préciser} les axiomes sur $\Delta$ ; la lecture les identifie aux identités en zigzag d'une algèbre de Frobenius. Faute d'axiomes écrits, l'énoncé n'est pas démontré ici. On se reportera aux notes de Grothendieck (\lot{11}{3}{41}).\par}

\begin{enonce}[Page 33, dans le cas gradué, avec les signes de Koszul]\verifie[\leanblobmain]{AlgebraicGeometry/Folder11GradedPoincare}
Soit $A$ une algèbre $\mathbf Z$-graduée commutative au sens gradué sur un corps $F$, munie d'une classe diagonale $\Delta = \sum_t e_t \otimes f_t$ de degré $n$ pair, avec $e_t \in A^{a_t}$, $\Delta \cdot p_1(a) = \Delta \cdot p_2(a)$ pour tout $a$, et d'une jauge $\lambda$ nulle hors du degré $n$ avec $\sum_t \lambda(f_t)\, e_t = 1$. Soient $E$ une $F$-algèbre, $\kappa_E$ une forme linéaire sur $E$ et $h : A \to E$ un morphisme d'algèbres. Alors
\[h_*(x) = \sum_t (-1)^{a_t}\, \kappa_E\bigl(h(e_t)\, x\bigr)\, f_t\]
vérifie $\lambda(y \cdot h_* x) = \kappa_E(h(y)\, x)$, la formule de projection $h_*(h(y)\, x) = y\, h_*(x)$ et $\lambda \circ h_* = \kappa_E$, et c'est la seule application linéaire $E \to A$ qui ait les deux dernières propriétés. La jauge $\lambda$ est déterminée par $\Delta$.
\end{enonce}

\noindent C'est l'étape de la page~33 qui porte la pleine fidélité dans le cas commutatif : une image directe est l'adjointe de l'image inverse, donc un morphisme est déterminé par son image inverse. Le signe $(-1)^{a_t}$ est le signe de Koszul, que le cas commutatif ne voit pas. Les deux conditions sur $\Delta$ sont proposées comme axiomes pour le $\Delta$ de la page~41 ; elles ne sont pas lues sur la page. La forme $\lambda(yx)$ est alors parfaite en degrés complémentaires (Stacks, lemme 0FIJ et remarque 0FIK, dans la bibliothèque d'AxiomMath \cite{axiomstacks}). Voir \texttt{push}, \texttt{trace\_mul\_push}, \texttt{push\_proj}, \texttt{push\_unique} et \texttt{gauge\_unique} dans \href{\leanblobmain/AlgebraicGeometry/Folder11GradedPoincare.lean}{\texttt{Folder11GradedPoincare.\allowbreak{}lean}}. Ne sont pas formalisées les algèbres bivariantes simpliciales graduées elles-mêmes, donc l'équivalence graduée des pages~37 et~41.
\section[Cote 16 : le pseudo-inverse de l'opérateur de Lefschetz, la normalisation de sl(2) et les algèbres de Hodge]{Cote 16 : le pseudo-inverse de l'opérateur de Lefschetz, la normalisation de $\mathfrak{sl}_2$ et les algèbres de Hodge\protect\verifie{AlgebraicGeometry/Folder16}}\label{sec:16}

\rubrique{Le feuillet} La cote 16, \emph{Formalisme algébrique des correspondances et algèbres de Poincaré-Hodge (cf conjectures standard) : notes manuscrites (s.d.), tapuscrit annoté (s.d.), lettres (1966-1967)}, compte cinquante-cinq pages datées \q{1966-1967}. Elle s'ouvre sur un cahier, « Sur certains anneaux gradués » (pages~2 à~17), qui cherche à quelles conditions l'opérateur $\Lambda$ et les projecteurs de la décomposition primitive appartiennent à un anneau gradué $\mathcal E$ muni d'un $L$ de degré~$2$. La page~9 fixe $\Lambda$ par les relations~(6.7) (\lot{16}{1}{9}), que la page~13 reprend sous le numéro~(6.15). La même page pose sur une algèbre extérieure le modèle $L_0 x = \xi_0 x$, $\Lambda_0 x = \xi_0^* \lrcorner\, x$, et écrit que \q{$\Lambda_{0}$ est l'opérateur associé défini par (6.15)} (\lot{16}{1}{13}). Le dossier ne mentionne jamais $\mathfrak{sl}_2$. La lecture compare les deux normalisations de $\Lambda$ ; cette comparaison, purement algébrique, est démontrée ici.

\rubrique{Conventions} Les relations~(6.7) sont
\[
L\Lambda = 1 - \sum_{0 \leqslant i \leqslant n} \pi_{i,0}, \qquad \Lambda L = 1 - \sum_{n \leqslant i \leqslant 2n} \pi_{i,0},
\]
où $\pi_{i,0}$ est la projection de $M^i$ sur sa partie primitive (pour $i \leqslant n$) ou sur le sommet de chaîne correspondant (pour $i \geqslant n$). Pour la normalisation de Hodge, on se donne un anneau commutatif $R$, une algèbre de Lie sur $R$ contenant un triplet $(H, \Lambda, L)$ tel que $[H, \Lambda] = 2\Lambda$, $[H, L] = -2L$ et $[\Lambda, L] = H$, et une représentation $M$ ; on note $\Lambda y$, $Ly$, $Hy$ l'action. Un vecteur $x \neq 0$ est \emph{primitif de poids $\mu$} si $\Lambda x = 0$ et $Hx = \mu x$. Avec la convention $[L, \Lambda] = H$ de la lecture, une classe de degré $i$ a pour poids $i - n$ ; on a pris ici l'opposé, de sorte qu'une classe primitive de degré $i$ a pour poids $\mu = n - i$.

\rubrique{Énoncés}

\begin{enonce}[Page 9, la comparaison de la lecture]
Le $\Lambda$ de~(6.7) n'est pas celui de la théorie de Hodge, qui agit sur $L^k P^i$ par des scalaires entiers non triviaux : sur une classe primitive $x$ de degré $i$, on a $\Lambda L x = (n - i)\,x$, et non $x$.
\end{enonce}

\begin{enonce}[Énoncé de l'édition, le commutateur, d'après (6.7)]
Avec un $\Lambda$ normalisé en pseudo-inverse par~(6.7), le commutateur vaut
\[
[L, \Lambda] = \sum_{n \leqslant i \leqslant 2n} \pi_{i,0} - \sum_{0 \leqslant i \leqslant n} \pi_{i,0}
\]
et ne retient que les extrémités des chaînes.
\end{enonce}

\begin{enonce}[Page 13, le modèle extérieur]
Soient $M_0$ libre de base $e_1, \dots, e_{2n}$ sur $R$, $\xi_0 = \sum_{j=1}^{n} e_{2j-1} \wedge e_{2j}$ et $\xi_0^* = \sum_{j=1}^{n} e^*_{2j-1} \wedge e^*_{2j}$. Sur l'algèbre extérieure $\Lambda M_0$, $\Lambda_0 L_0(1) = \langle \xi_0^*, \xi_0 \rangle = n$, alors que~(6.15) exige~$1$ ; l'identification des deux $\Lambda_0$ ne vaut donc que pour $n = 1$.
\end{enonce}

\begin{lemme}\label{lem:16-sl2}
Soit $x$ un vecteur primitif de poids $\mu$ et $x_k = L^k x$. Pour tout $k \geqslant 0$,
\[
H x_k = (\mu - 2k)\, x_k, \qquad \Lambda x_{k+1} = (k+1)(\mu - k)\, x_k ;
\]
en particulier $\Lambda L x = \mu x$.
\end{lemme}

\begin{proof}
La relation $[H, L] = -2L$ donne $H(Ly) = L(Hy) - 2Ly$ pour tout $y$, d'où la première formule par récurrence sur $k$, à partir de $Hx = \mu x$. La relation $[\Lambda, L] = H$ donne $\Lambda(Ly) = L(\Lambda y) + Hy$. Montrons par récurrence que $\Lambda x_k = k(\mu - k + 1)\, x_{k-1}$ pour $k \geqslant 1$, et $\Lambda x_0 = 0$. C'est vrai pour $k = 0$ par primitivité. Si c'est vrai pour $k$, alors
\[
\Lambda x_{k+1} = L(\Lambda x_k) + H x_k = \bigl(k(\mu - k + 1) + \mu - 2k\bigr)\, x_k = (k+1)(\mu - k)\, x_k .
\]
Pour $k = 0$, c'est $\Lambda L x = \mu x$.
\end{proof}

\begin{proof}[Démonstration de la comparaison de la page 9]
Pour une classe primitive $x$ de degré $i$, de poids $\mu = n - i$, le lemme~\ref{lem:16-sl2} donne $\Lambda L x = (n - i)\,x$ et, plus généralement, $\Lambda$ agit sur $L^{k+1} x$ par l'entier $(k+1)(n - i - k)$. Supposons de plus $R$ intègre, $M$ sans torsion, et $\Lambda L x = x$, comme~(6.7) le demande au bas d'une chaîne. Alors $(\mu - 1)\,x = \Lambda L x - x = 0$ avec $x \neq 0$, donc $\mu = 1$, c'est-à-dire $i = n - 1$.
\end{proof}

\begin{proof}[Démonstration de la formule du commutateur]
Dans tout anneau où $L$ et $\Lambda$ vérifient~(6.7), on soustrait les deux relations : $L\Lambda - \Lambda L = \sum_{n \leqslant i \leqslant 2n} \pi_{i,0} - \sum_{0 \leqslant i \leqslant n} \pi_{i,0}$.
\end{proof}

\begin{proof}[Démonstration de la formule du modèle extérieur]
Notons $\iota_\alpha$ la contraction par une forme linéaire $\alpha$, antidérivation de $\Lambda M_0$ telle que $\iota_\alpha(v) = \alpha(v)$ pour $v \in M_0$, et convenons que la contraction par $\alpha \wedge \beta$ est $\iota_\beta \circ \iota_\alpha$. Alors $L_0(1) = \xi_0$ et
\[
\Lambda_0 L_0(1) = \sum_{j, l = 1}^{n} \iota_{e^*_{2j}}\, \iota_{e^*_{2j-1}} \bigl(e_{2l-1} \wedge e_{2l}\bigr).
\]
On a $\iota_{e^*_{2j-1}}(e_{2l-1} \wedge e_{2l}) = e^*_{2j-1}(e_{2l-1})\, e_{2l} - e^*_{2j-1}(e_{2l})\, e_{2l-1} = \delta_{jl}\, e_{2l}$, puis $\iota_{e^*_{2j}}(\delta_{jl}\, e_{2l}) = \delta_{jl}$. La somme vaut donc $n$, c'est-à-dire $n \cdot 1 \in \Lambda^0 M_0 = R$. Si $R$ est de caractéristique nulle et $n \neq 1$, $n \cdot 1 \neq 1$, et $\Lambda_0 L_0(1) \neq 1$.
\end{proof}

\begin{remarque}
Le $\Lambda$ de $\mathfrak{sl}_2$ ne vérifie la relation $\Lambda L x = x$ de~(6.7) que sur les classes primitives de degré $n - 1$ ; ailleurs les deux normalisations diffèrent d'un facteur entier. Le pseudo-inverse évite ce facteur, et le dossier peut ainsi rester sur $\mathbb Z$.
\end{remarque}

\begin{remarque}
Le calcul confirme la correction que la lecture apporte à la page~13 : la contraction $\xi_0^* \lrcorner -$ n'est pas l'opérateur que caractérisent les relations~(6.15) dès que $n \geqslant 2$. L'erreur est sur la page ; elle est sans effet sur la Proposition qui suit, qui n'utilise que~(6.15).
\end{remarque}

Le n\textsuperscript{o}~4 remplace les conditions sur le module par la condition interne~$(4.4)_i$ (\lot{16}{1}{6}) ; le n\textsuperscript{o}~5, écrit sur un feuillet \q{5 bis}, en tire que les $\pi_i$ sont dans $\mathcal E$ (\lot{16}{1}{7}) ; la page~8 spécialise à $v_i = L^{n-i}$ sous le numéro~$(6.3)_i$ (\lot{16}{1}{8}).

\noindent\emph{Conventions.} On se donne un anneau $E$ (le sur-anneau $\mathcal F$ de la lecture), une famille $(\pi_a)_{a \in \mathbb Z}$ d'idempotents orthogonaux de $E$, nuls hors de $[0, 2n]$, de somme~$1$, et un sous-anneau $\mathcal E \subset E$. Un élément $x$ est \emph{homogène de degré $d$} si $\pi_b\, x\, \pi_a = 0$ dès que $b \neq a + d$. Aucun module n'intervient, et $\mathcal E$ n'est qu'un anneau : tout se passe sur~$\mathbb Z$.

\begin{enonce}[Pages 6 à 8, les projecteurs de la graduation\piste{16-graded-ring-lefschetz-criterion}]
Supposons que, pour tout $i \leqslant n$, il existe $v_i \in \mathcal E$ homogène de degré $2n - 2i$ et $w_i \in \mathcal E$ homogène de degré $-(2n-2i)$ tels que $(w_i v_i - 1)\,\pi_i = 0$ et $(v_i w_i - 1)\,\pi_{2n-i} = 0$. Alors tous les $\pi_a$ sont dans $\mathcal E$. En particulier, si $L \in \mathcal E$ est homogène de degré~$2$ et si $L^{n-i}$ admet dans $\mathcal E$ des inverses $w_i$ au sens de~$(6.3)_i$, les $\pi_a$ sont dans $\mathcal E$.
\end{enonce}

\begin{lemme}\label{lem:16-homogene}
Si $x$ est homogène de degré $d$, alors $x\,\pi_a = \pi_{a+d}\, x\, \pi_a$ pour tout $a$. Si $A$ et $B$ sont des parties finies de $\mathbb Z$, $a_0 \in A$, $a_0 + d \in B$, et si $a_0$ est le seul $a \in A$ tel que $a + d \in B$, alors
\[
\Bigl(\sum_{b \in B} \pi_b\Bigr)\, x \Bigl(\sum_{a \in A} \pi_a\Bigr) = \pi_{a_0 + d}\, x\, \pi_{a_0}.
\]
Un produit d'homogènes de degrés $d$ et $e$ est homogène de degré $d + e$, et $L^k$ est de degré $2k$ si $L$ est de degré~$2$.
\end{lemme}

\begin{proof}
On écrit $x\,\pi_a = \bigl(\sum_b \pi_b\bigr) x\, \pi_a = \sum_b \pi_b\, x\, \pi_a$, où seul le terme $b = a + d$ subsiste (s'il sort de $[0, 2n]$, $\pi_{a+d} = 0$ et les deux membres sont nuls). Le second énoncé se développe en une double somme dont seul le terme $(a_0 + d, a_0)$ subsiste. Pour le produit, $\pi_b\, xy\, \pi_a = \pi_b\, x\, \pi_{a+e}\, y\, \pi_a$, nul si $b \neq a + e + d$ ; $1$ est de degré~$0$ par orthogonalité, d'où les puissances par récurrence.
\end{proof}

\begin{proof}[Démonstration]
Montrons par récurrence sur $i \leqslant n + 1$ que $\pi_a \in \mathcal E$ dès que $a < i$ ou $a > 2n - i$. Pour $i = 0$, ces $\pi_a$ sont nuls. Supposons-le pour un $i \leqslant n$. Alors
\[
\varphi_i = \sum_{i \leqslant a \leqslant 2n} \pi_a = 1 - \sum_{0 \leqslant a < i} \pi_a,
\qquad
\psi_{2n-i} = \sum_{0 \leqslant a \leqslant 2n-i} \pi_a = 1 - \sum_{2n-i < a \leqslant 2n} \pi_a
\]
sont dans $\mathcal E$. Le lemme~\ref{lem:16-homogene}, appliqué à $v_i$ (le seul $a \geqslant i$ tel que $a + 2n - 2i \leqslant 2n - i$ est $a = i$) puis à $w_i$, donne
\[
v'_i = \psi_{2n-i}\, v_i\, \varphi_i = \pi_{2n-i}\, v_i\, \pi_i \in \mathcal E,
\qquad
w'_i = \varphi_i\, w_i\, \psi_{2n-i} = \pi_i\, w_i\, \pi_{2n-i} \in \mathcal E.
\]
Comme $\pi_{2n-i}\, v_i\, \pi_i = v_i\, \pi_i$ et $\pi_i\, w_i\, \pi_{2n-i} = w_i\, \pi_{2n-i}$ (même lemme),
\[
w'_i v'_i = \pi_i\, w_i\, \pi_{2n-i}^2\, v_i\, \pi_i = \pi_i\, (w_i v_i \pi_i) = \pi_i^2 = \pi_i,
\qquad
v'_i w'_i = \pi_{2n-i}\, (v_i w_i \pi_{2n-i}) = \pi_{2n-i},
\]
donc $\pi_i$ et $\pi_{2n-i}$ sont dans $\mathcal E$, ce qui est l'hypothèse au rang $i+1$. Au rang $n + 1$, tout $a$ vérifie $a < n + 1$ ou $a > n - 1$. Le cas $v_i = L^{n-i}$ suit, $L^{n-i}$ étant dans $\mathcal E$ et de degré $2n - 2i$.
\end{proof}

\begin{remarque}
L'argument de la page~7 vaut tel qu'il est écrit, sans hypothèse de réalisation : il suffit que $\mathcal E$ soit un sous-anneau et que les $\pi_i$ existent dans le sur-anneau. Cela démontre la première partie de la piste, l'appartenance des projecteurs de la graduation. Celle de $\Lambda$ et des projecteurs primitifs $\pi_{i,\alpha}$ n'est pas démontrée ici. Les formules des pages~10 à~12 les écrivent comme produits d'éléments de $\mathcal E$, et leur appartenance est immédiate ; il resterait à vérifier qu'elles satisfont~(6.7) et donnent les projecteurs de la décomposition primitive, ce qui demande la décomposition elle-même.
\end{remarque}

La lecture garde $\Phi_0 = \mathbb Z[L_0, \Lambda_0] \subset \operatorname{End}(\Lambda M_0)$, avec $M_0$ un $\mathbb Z$-module libre et $\Lambda_0$ \emph{au sens de~(6.15)}, pour réparer l'identification de la page~13. Sur $\mathbb Z$, ce $\Lambda_0$ n'existe pas.

\noindent\emph{L'idée.} Dans $\xi_0 \wedge \xi_0$, les carrés $a_k \wedge a_k$ sont nuls et chaque produit croisé apparaît deux fois, car deux produits de deux vecteurs commutent : pour $n \geqslant 2$, tout produit $\xi_0^n \wedge y$ est le double d'un élément. Le volume, qui ne l'est pas, n'est donc pas atteint, et $L_0^n$ n'a pas d'inverse sur $\mathbb Z$, inverse qu'un $\Lambda_0$ au sens de~(6.15) fournirait.

\begin{encadre}
\begin{contrexemple}[Page 13, sur $\mathbb Z$\piste{16-universal-lefschetz-ring}]
Soient $M_0 = \mathbb Z^{2n}$, $n \geqslant 2$, $\xi_0 = \sum_{k=1}^{n} e_{2k-1} \wedge e_{2k}$ et $\mathrm{vol} = e_1 \wedge \dots \wedge e_{2n}$. Il n'existe aucun $y \in \Lambda M_0$ tel que $\xi_0^n \wedge y = \mathrm{vol}$. En particulier, pour toute application $w$ de $\Lambda M_0$ dans lui-même, $L_0^n\bigl(w(\mathrm{vol})\bigr) \neq \mathrm{vol}$ : la condition~$(6.3)_0$ est fausse dans le modèle extérieur sur $\mathbb Z$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Posons $a_k = e_{2k-1} \wedge e_{2k}$. Deux produits de deux vecteurs commutent dans $\Lambda M_0$ (chaque vecteur traverse l'autre paire avec deux changements de signe), et $a_k \wedge a_k = 0$. Par récurrence sur le nombre de termes, $\xi_0 \wedge \xi_0 = c + c$ pour un $c \in \Lambda M_0$ : si $S$ est une somme partielle avec $S \wedge S = c + c$, alors $(a + S)^2 = a^2 + aS + Sa + S^2 = (aS + c) + (aS + c)$. Donc $\xi_0^n \wedge y = \xi_0^{n-2} \wedge (c + c) \wedge y = z + z$ avec $z = \xi_0^{n-2} c\, y$. Soit $\phi$ la forme linéaire sur $\Lambda M_0$ qui prend la composante de degré $2n$ et la lit sur la base $\mathrm{vol}$ de $\Lambda^{2n} M_0$ ; $\phi(\mathrm{vol}) = 1$. Si $\xi_0^n \wedge y = \mathrm{vol}$, alors $1 = \phi(z + z) = 2\,\phi(z)$ dans $\mathbb Z$, ce qui est impossible. Enfin $L_0^n(x) = \xi_0^n \wedge x$, et l'on prend $y = w(\mathrm{vol})$.
\end{proof}

\begin{remarque}
En fait $\xi_0^n = n!\,\mathrm{vol}$, et $L_0^n \colon \Lambda^0 M_0 \to \Lambda^{2n} M_0$ est la multiplication par $n!$ ; seule la parité est démontrée ici, et elle suffit. D'après la Remarque de la page~12, un $\Lambda_0$ vérifiant~(6.15) donne $(L_0^n \Lambda_0^n - 1)\,\pi_{2n} = 0$, c'est-à-dire $L_0^n(\Lambda_0^n\, \mathrm{vol}) = \mathrm{vol}$, ce que l'énoncé exclut. Pour $n \geqslant 2$, l'anneau $\Phi_0 = \mathbb Z[L_0, \Lambda_0]$ de la lecture ne peut donc pas être pris dans $\operatorname{End}_{\mathbb Z}(\Lambda M_0)$, et la décomposition primitive y fait défaut. Pour $n = 2$, $e_1 \wedge e_2 \wedge \xi_0 = \mathrm{vol}$ et $\xi_0 \wedge \xi_0 = 2\,\mathrm{vol}$, de sorte que la composante de $e_1 \wedge e_2$ sur $\mathbb Q\,\xi_0$ le long de $P^2$ vaut $\tfrac12\,\xi_0$ (calcul fait à la main). L'obstacle disparaît sur~$\mathbb Q$. La correction que la lecture apporte à la page~13 vaut pour l'identification des deux $\Lambda_0$, mais le choix de $\mathbb Z$ comme anneau de base du modèle ne convient pas.
\end{remarque}

\begin{lemme}[Pages 14 et 15, l'étape algébrique de l'unicité]\label{lem:16-pseudo}
Dans un anneau, si $\Lambda L \Lambda = \Lambda$, $\Lambda' L \Lambda' = \Lambda'$, $\Lambda L = \Lambda' L$ et $L\Lambda = L \Lambda'$, alors $\Lambda = \Lambda'$.
\end{lemme}

\begin{proof}
$\Lambda = (\Lambda L)\Lambda = \Lambda'(L\Lambda) = \Lambda'(L\Lambda') = \Lambda'$.
\end{proof}

\noindent Le lemme~\ref{lem:16-pseudo} dit qu'un pseudo-inverse est déterminé par les deux idempotents $\Lambda L$ et $L\Lambda$ ; ni l'existence de l'homomorphisme $\Phi_0 \to \mathcal E$ ni son unicité ne sont démontrées ici.

Les pages~24 à~28, sous le titre \q{Algèbres de Hodge d'ordre 2} (\lot{16}{2}{24}), dégagent l'ossature d'un anneau de cohomologie de surface à partir de trois données ; la page~26 la reformule en faisant de la polarisation un paramètre (\lot{16}{2}{26}).

\noindent\emph{Conventions.} Soient $k$ un anneau commutatif, $V$ et $W$ des $k$-modules, $\check V = \operatorname{Hom}_k(V, k)$, $\varphi$ une forme bilinéaire alternée sur $V$, $\psi \colon V \times V \to W$ bilinéaire alternée (c'est-à-dire $\psi \colon \Lambda^2 V \to W$) et $Q$ une forme bilinéaire symétrique sur $W$. Soit $A = k \oplus V \oplus (k\xi \oplus W) \oplus \check V \oplus k\xi^2$, de composantes $H^0, \dots, H^4$, muni du produit de la page~24 : $1$ est unité ; $xy = \varphi(x,y)\,\xi + \psi(x,y)$ pour $x, y \in V$ ; $x(c\xi + w) = (c\xi + w)x$ est la forme $t \mapsto c\,\varphi(t,x) + Q(\psi(t,x), w)$, soit $x\xi = \tilde\varphi(x)$ et $xw = \rho(w,x)$ dans les notations de la page ; $xy' = -y'x = y'(x)\,\xi^2$ pour $y' \in \check V$ ; $\xi\cdot\xi = \xi^2$, $\xi w = w\xi = 0$ et $ww' = Q(w,w')\,\xi^2$ ; les produits de degré total supérieur à~$4$ sont nuls, et l'on étend par bilinéarité. Un élément est \emph{pair} s'il est dans $H^0 \oplus H^2 \oplus H^4$, \emph{impair} s'il est dans $H^1 \oplus H^3$. On pose
\[
\chi(x,y,z,t) = \varphi(x,y)\,\varphi(z,t) + Q\bigl(\psi(x,y), \psi(z,t)\bigr),
\]
de sorte que $(xy)(zt) = \chi(x,y,z,t)\,\xi^2$ ; $\chi(x,y,z,t) = \chi(z,t,x,y)$ par symétrie de $Q$, et $\chi$ change de signe quand on échange $x$ et $y$, ou $z$ et $t$.

\noindent\emph{L'idée.} On peut y lire l'anneau de cohomologie d'une surface, reconstruit à partir de son degré~$1$ : le produit de deux classes de $H^1$ donne $\varphi$ et $\psi$, $Q$ donne le produit dans $H^2$, et la dualité fixe le reste. L'associativité ne contraint plus que le produit de trois classes de degré~$1$, d'où l'identité sur $\varphi$ et $\psi$ ; les conditions de Lefschetz et de Poincaré se lisent sur la non-dégénérescence de $\varphi$ et de $Q$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 24 à 28, algèbres de Hodge d'ordre~2\piste{16-hodge-algebras-order-2}]\label{thm:16-hodge}\leavevmode
\begin{enumerate}
\item Quels que soient $\varphi$, $\psi$, $Q$, le produit est bilinéaire, admet $1$ pour unité et est anticommutatif au sens gradué : les éléments pairs sont centraux, deux éléments impairs anticommutent, et le carré d'un élément impair est nul. Le produit $H^1 \times H^2 \to H^3$ est le seul pour lequel $t(xh) = (tx)h$ quels que soient $t, x \in V$ et $h \in H^2$.
\item Le produit est associatif si et seulement si, pour tous $x, y, z, t \in V$,
\[
\varphi(x,y)\varphi(t,z) + Q\bigl(\psi(x,y), \psi(t,z)\bigr) = \varphi(t,x)\varphi(y,z) + Q\bigl(\psi(t,x), \psi(y,z)\bigr).
\]
\item Si $k$ est un corps et $V$ de dimension finie, $\xi^2 \colon H^0 \to H^4$ est toujours un isomorphisme, et $\xi \colon H^1 \to H^3$ en est un si et seulement si $\varphi$ est non dégénérée : la condition de Lefschetz équivaut à la non-dégénérescence de~$\varphi$.
\item Si $k$ est un corps, les accouplements $H^0 \times H^4 \to H^4$ et $H^1 \times H^3 \to H^4$ sont toujours non dégénérés, et $H^2 \times H^2 \to H^4$ l'est si et seulement si $Q$ l'est : la condition de Poincaré équivaut à la non-dégénérescence de~$Q$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
(1) Chaque composante du produit est bilinéaire, et l'unité se lit sur la définition. Si $a$ est pair, les seuls termes de $ab$ où l'ordre compte sont $Q(w, w')$, symétrique, et les produits $xh$ et $hx$, égaux par définition. Si $a = x + y'$ et $b = z + u'$ sont impairs, $ab = \varphi(x,z)\,\xi + \psi(x,z) + \bigl(u'(x) - y'(z)\bigr)\xi^2$, qui change de signe quand on échange $a$ et $b$, $\varphi$ et $\psi$ étant alternées, et qui s'annule pour $a = b$. Enfin $t(xh) = (xh)(t)\,\xi^2$, et pour $h = c\xi + w$,
\[
(tx)h = \bigl(\varphi(t,x)\,\xi + \psi(t,x)\bigr)(c\xi + w) = \bigl(c\,\varphi(t,x) + Q(\psi(t,x), w)\bigr)\xi^2 ;
\]
l'égalité pour tout $t$ détermine la forme $xh$, qui est celle de la définition.

(2) Par bilinéarité, il suffit de vérifier l'associativité sur des éléments homogènes. Les triples où figure un élément de $H^0$ sont associatifs par l'unité, et ceux de degré total supérieur à~$4$ donnent~$0$ des deux côtés. Restent le triple $H^1 \times H^1 \times H^1$, à valeurs dans $H^3$, et les trois triples formés de deux éléments de $V$ et d'un de $H^2$, à valeurs dans $H^4$. Ces derniers sont associatifs quelles que soient les données : pour $t, x \in V$ et $h \in H^2$, $t(xh) = (tx)h$ par~(1) ; $(xh)t = -t(xh) = -(tx)h = (xt)h$, puisque $tx = -xt$ ; $x(ht) = x(th) = (xt)h$ ; et $(hx)t = (xh)t$, $h(xt) = (xt)h$ par symétrie de $Q$. Pour $x, y, z \in V$, $(xy)z$ et $x(yz)$ sont des formes sur $V$, que l'on évalue en $t$ par~(1) : $\langle t, (xy)z \rangle = \langle t, z(xy) \rangle = \chi(t,z,x,y)$ et $\langle t, x(yz) \rangle = \chi(t,x,y,z)$. L'associativité équivaut donc à $\chi(t,z,x,y) = \chi(t,x,y,z)$ pour tous $x, y, z, t$ ; comme $\chi(t,z,x,y) = \chi(x,y,t,z)$, c'est l'identité de l'énoncé.

(3) On a $\xi^2 \cdot c = c\,\xi^2$, et $\xi x = x\xi = \tilde\varphi(x)$ est la forme $t \mapsto \varphi(t,x)$. L'application linéaire $\tilde\varphi \colon V \to \check V$ est injective si et seulement si $\varphi$ sépare à droite, ce qui, $\varphi$ étant antisymétrique, revient à la non-dégénérescence. Comme $\dim \check V = \dim V$, injective équivaut à bijective.

(4) On a $c \cdot d\xi^2 = cd\,\xi^2$ et $x \cdot y' = y'(x)\,\xi^2$ ; sur un corps, un vecteur annulé par toutes les formes linéaires est nul, sans hypothèse de dimension, et une forme nulle sur tout $V$ est nulle. Enfin $(c\xi + w)(c'\xi + w') = \bigl(cc' + Q(w,w')\bigr)\xi^2$. Si $Q$ est non dégénérée et si $cc' + Q(w,w') = 0$ pour tous $c'$ et $w'$, le choix $c' = 1$, $w' = 0$ donne $c = 0$, puis $Q(w, w') = 0$ pour tout $w'$ donne $w = 0$. Inversement, si l'accouplement est non dégénéré, un $w$ tel que $Q(w, \cdot) = 0$ est orthogonal à tout $H^2$, donc nul. Les deux formes étant symétriques, séparer d'un côté suffit.
\end{proof}

\begin{enonce}[Page 26, la forme $\chi$ et la reformulation]\leavevmode
\begin{enumerate}
\item Pour tous $x, y, z, t \in V$, $((xy)z)t = \chi(x,y,z,t)\,\xi^2$, que le produit soit associatif ou non.
\item L'identité d'associativité équivaut à $\chi(x,y,y,t) = 0$ pour tous $x, y, t$, et entraîne que $\chi$ s'annule dès que deux de ses arguments sont égaux : la forme $\chi$ est alternée.
\item Soient $k$ un corps, $V$ de dimension finie, $\tilde W$ un $k$-espace muni d'une forme bilinéaire symétrique $\tilde Q$, $\alpha \colon \Lambda^2 V \to \tilde W$ linéaire et $\xi \in \tilde W$ tel que $\tilde Q(\xi,\xi) = 1$. Posons $W = \xi^{\perp}$, $\varphi(x,y) = \tilde Q(\alpha(x \wedge y), \xi)$, $\psi = \alpha - \varphi\,\xi$ et $Q = \tilde Q|_W$. Alors $\psi$ est à valeurs dans $W$, $\alpha = \varphi\,\xi + \psi$ et $\tilde Q(\alpha(x \wedge y), \alpha(z \wedge t)) = \chi(x,y,z,t)$. L'algèbre de Hodge de $(\varphi, \psi, Q)$ est associative si et seulement si $\tilde Q(\alpha(x \wedge y), \alpha(y \wedge t)) = 0$ pour tous $x, y, t$ ; elle vérifie la condition de Lefschetz si et seulement si $\varphi$ est non dégénérée, et la condition de Poincaré si et seulement si $\tilde Q$ est non dégénérée.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Par~(1) du théorème~\ref{thm:16-hodge}, $(xy)z = z(xy)$ est la forme $s \mapsto \chi(s,z,x,y)$, donc $((xy)z)t = -t((xy)z) = -\chi(t,z,x,y)\,\xi^2 = \chi(z,t,x,y)\,\xi^2 = \chi(x,y,z,t)\,\xi^2$.

(2) Écrivons l'identité $\chi(x,y,t,z) = \chi(t,x,y,z)$. Pour $z = y$, elle donne $\chi(x,y,t,y) = \chi(t,x,y,y) = 0$, d'où $\chi(x,y,y,t) = -\chi(x,y,t,y) = 0$. Pour $t = x$, elle donne $\chi(x,y,x,z) = \chi(x,x,y,z) = 0$, d'où aussi $\chi(x,y,z,x) = 0$ ; avec $(t,z)$ remplacé par $(z,y)$, elle donne $\chi(x,y,z,y) = \chi(z,x,y,y) = 0$. Les cas $\chi(x,x,z,t)$ et $\chi(x,y,z,z)$ sont nuls par alternance de $\varphi$ et $\psi$. Réciproquement, si $\chi(x,y,y,t) = 0$ pour tous $x, y, t$, le développement de $\chi(x, y+z, y+z, t) = 0$ donne $\chi(x,y,z,t) = -\chi(x,z,y,t)$, et alors
\[
\chi(x,y,t,z) = -\chi(x,t,y,z) = \chi(t,x,y,z).
\]

(3) $\tilde Q\bigl(\xi, \alpha - \tilde Q(\xi,\alpha)\,\xi\bigr) = \tilde Q(\xi,\alpha)\bigl(1 - \tilde Q(\xi,\xi)\bigr) = 0$, donc $\psi$ est à valeurs dans $W$, et $\alpha = \varphi\,\xi + \psi$ par définition. Comme $\psi(x,y)$ et $\psi(z,t)$ sont orthogonaux à $\xi$ et $\tilde Q(\xi,\xi) = 1$, le développement de $\tilde Q(\varphi(x,y)\,\xi + \psi(x,y), \varphi(z,t)\,\xi + \psi(z,t))$ donne $\chi(x,y,z,t)$. L'associativité suit alors de~(2) du théorème et de~(2) ci-dessus, la condition de Lefschetz de~(3). Pour la condition de Poincaré, il reste par~(4) à voir que $\tilde Q$ est non dégénérée si et seulement si $Q$ l'est. Tout $v \in \tilde W$ s'écrit $v = \tilde Q(\xi,v)\,\xi + v'$ avec $v' = v - \tilde Q(\xi,v)\,\xi \in W$. Si $w \in W$ est orthogonal à $W$, alors $\tilde Q(w, v) = \tilde Q(\xi,v)\,\tilde Q(w,\xi) + \tilde Q(w, v') = 0$ pour tout $v$, et $w = 0$ si $\tilde Q$ est non dégénérée. Si $v \in \tilde W$ est orthogonal à $\tilde W$, alors $\tilde Q(\xi, v) = 0$, donc $v \in W$ est orthogonal à $W$, et $v = 0$ si $Q$ est non dégénérée.
\end{proof}

\begin{remarque}
Les énoncés tiennent tels que la page les écrit, et la formalisation dit d'où vient chacun. L'associativité ne contraint que le triple $H^1 \times H^1 \times H^1$ : les autres sont associatifs parce que la dualité impose le produit $H^1 \times H^2 \to H^3$. C'est le sens précis de la phrase de la page selon laquelle $V$, $W$, $\varphi$, $\psi$, $Q$ permettent de \q{reconstituer $H^*$ à isom.\ canonique près}. La construction et l'associativité valent sur tout anneau commutatif. Seule la condition de Lefschetz demande que $V$ soit de dimension finie, pour passer de l'injectivité de $\tilde\varphi$ à sa bijectivité ; la condition de Poincaré n'en demande aucune. L'identité d'associativité est exactement l'alternance de la forme $\chi$ que la page~26 dit alternée ; la note marginale de la page~24, en partie illisible, rattache déjà l'identité à la forme $xyzt$. Dans la reformulation, c'est $\tilde Q(\xi,\xi) = 1$ qui scinde $\tilde W$ en somme orthogonale $k\xi \oplus \xi^{\perp}$ et rend équivalentes les non-dégénérescences de $\tilde Q$ et de~$Q$.
\end{remarque}

\begin{remarque}
Le modèle de ces algèbres est la cohomologie rationnelle d'une surface kählérienne compacte $X$, ou d'une surface projective lisse en cohomologie $\ell$-adique, avec $\xi$ la classe d'une polarisation normalisée par $\int_X \xi^2 = 1$ : $V = H^1$, $W$ est la partie primitive $\xi^\perp$ de $H^2$, $\varphi(x, y) = \int_X \xi x y$ et $Q(w, w') = \int_X w w'$. La condition de Lefschetz du théorème~\ref{thm:16-hodge} est alors le théorème de Lefschetz difficile en degré~$1$, et la condition de Poincaré la dualité de Poincaré en degré~$2$ ; sur $\mathbf R$, les relations bilinéaires de Hodge--Riemann fixent en outre la signature de $Q$ selon les types de Hodge, donnée que l'algèbre abstraite ne retient pas. Ce dictionnaire est de l'édition. La preuve vérifiée établit le théorème~\ref{thm:16-hodge} et l'énoncé de la page~26 pour des données $(\varphi, \psi, Q)$ quelconques, sur tout anneau commutatif pour la construction et l'associativité, sur un corps pour les deux non-dégénérescences ; elle ne parle ni de surfaces ni de cohomologie. Les périodes et les structures de Hodge de la même époque sont dans la partie \q{Théorie de Hodge} (cotes~13 et~18), la borne de poids et de niveau de la cote~12 dans la partie \q{Motifs}.
\end{remarque}

La lettre datée de sa main \q{6.1.1966}, sans doute par lapsus pour janvier 1967 puisqu'elle suit celle du \q{4.1.67} (\lot{16}{3}{43}), montre que $C(X)$ suit de $D(X)$ et de l'existence d'isomorphismes algébriques $H^{2n-i}(X) \to H^i(X)$ quelconques (\lot{16}{3}{47}).

\noindent\emph{Conventions.} Soient $K$ un corps ($\mathbb Q_\ell$), $F \subset K$ un sous-corps ($\mathbb Q$), $V = H^i(X)$ et $W = H^{2n-i}(X)$ des $K$-espaces, $V$ de dimension finie. \q{Algébrique} est lu comme l'appartenance à des ensembles donnés d'applications : un sous-anneau $\mathcal A_V$ de $\operatorname{End}_K(V)$, stable par multiplication par les éléments de $F$, et des parties $\mathcal A_{WV}$ de $\operatorname{Hom}(W, V)$ et $\mathcal A_{VW}$ de $\operatorname{Hom}(V, W)$, telles que $g \circ h \in \mathcal A_{WV}$ pour $g \in \mathcal A_V$, $h \in \mathcal A_{WV}$, et $h \circ k \in \mathcal A_V$ pour $h \in \mathcal A_{WV}$, $k \in \mathcal A_{VW}$. L'hypothèse $D(X)$ est lue comme : les coefficients du polynôme caractéristique de tout $g \in \mathcal A_V$ sont dans $F$.

\noindent\emph{L'idée.} Par Cayley--Hamilton, l'inverse d'un endomorphisme inversible est un polynôme en lui, à coefficients ceux de son polynôme caractéristique ; si ceux-ci sont dans $F$, l'inverse reste algébrique. On l'applique à $w = u \circ v$, endomorphisme algébrique et inversible de $V$, puis on recompose avec $u$ pour inverser $v$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 47 et 48, \emph{proposition}, b) $\Rightarrow$ $C$\pisteresolue{16-algebraic-iso-suffices}]
Si $u \in \mathcal A_{WV}$ est un isomorphisme quelconque et si $v \in \mathcal A_{VW}$ (l'application induite par $L^{n-i}$) est un isomorphisme, alors il existe $v' \in \mathcal A_{WV}$ avec $v' \circ v = \mathrm{id}_V$ et $v \circ v' = \mathrm{id}_W$ : l'inverse de $L^{n-i}$ est algébrique.
\end{theoreme}
\end{encadre}

\begin{lemme}[Cayley--Hamilton]\label{lem:16-ch}
Si $w \in \mathcal A_V$ est inversible, son inverse est dans $\mathcal A_V$.
\end{lemme}

\begin{proof}
Le polynôme caractéristique $P$ de $w$ est à coefficients dans $F$ par l'hypothèse $D(X)$, et il annule $w$ par Cayley--Hamilton. Son terme constant $c_0$ est, au signe près, le déterminant de $w$ ; il n'est pas nul. Écrivons $P = XQ + c_0$. Alors $Q(w)\,w = w\,Q(w) = -c_0$, et $w^{-1} = -c_0^{-1}Q(w)$. Cet élément est dans $\mathcal A_V$, qui est un sous-anneau stable par multiplication par $F$, puisque $Q$ est à coefficients dans $F$.
\end{proof}

\begin{proof}[Démonstration]
$w = u \circ v$ est dans $\mathcal A_V$, et inversible comme composé de deux bijections. Le lemme~\ref{lem:16-ch} donne $g \in \mathcal A_V$ avec $g \circ w = \mathrm{id}_V$ ; on pose $v' = g \circ u \in \mathcal A_{WV}$. Alors $v' \circ v = g \circ w = \mathrm{id}_V$, et pour $y = v(x)$, $v(v'(y)) = v\bigl((v' \circ v)(x)\bigr) = y$ : $v'$ est aussi inverse à droite, $v$ étant surjective.
\end{proof}

\begin{remarque}
L'argument de la lettre vaut tel quel, avec la relation de Cayley--Hamilton écrite en $w = uv$, comme la lecture la rétablit ; le tapuscrit l'écrit en $u$ avec les coefficients de $w$. L'hypothèse que $u$ soit un isomorphisme sert seulement à rendre $w$ inversible. Que $v$, induit par $L^{n-i}$, en soit un aussi est l'axiome de Lefschetz de la cohomologie, que la lettre suppose.
\end{remarque}

\noindent\emph{Conventions.} On lit la décomposition primitive dans l'anneau $E$ lui-même, sans module : $p_{j,\beta}$ est le projecteur sur $L^\beta P^j \subset M^{j+2\beta}$, pour $0 \leqslant j \leqslant n$ et $0 \leqslant \beta \leqslant n - j$, de sorte que le $\pi_{i,\alpha}$ de la lecture est $p_{i-2\alpha,\alpha}$ si $i \leqslant n$, et que $\pi_{2n-i,\alpha}$ est $p_{i-2\alpha,\,n-i+\alpha}$. On demande : les $p_{j,\beta}$ sont des idempotents orthogonaux de somme~$1$ ; $\pi_a p_{j,\beta} = p_{j,\beta}\pi_a$ vaut $p_{j,\beta}$ si $a = j + 2\beta$ et $0$ sinon ; $L p_{j,\beta} = p_{j,\beta+1} L$ pour $\beta < n - j$ et $L p_{j,n-j} = 0$ ; enfin $p_{j,\beta} \in L^\beta p_{j,0} E$, ce qui dit que l'image est $L^\beta P^j$ et non un supplémentaire quelconque. C'est la décomposition que le dossier \q{admet} (structure \texttt{DecompositionPrimitive}).

\noindent\emph{L'idée.} Une fois les projecteurs de la graduation acquis, tout repose sur un calcul de bloc : sur $L^\beta P^j$, l'élément $L^\beta w_j L^{n-j-\beta}$ agit comme l'identité, puisque $w_j$ inverse $L^{n-j}$ sur $P^j$. Les projecteurs primitifs et $\Lambda$ s'écrivent ainsi comme produits de $L$, des $w_j$ et des $\pi_a$, tous dans $\mathcal E$, sans aucune division.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 4 à 17, critère de Lefschetz dans un anneau gradué\piste{16-graded-ring-lefschetz-criterion}]
Soient $E$ un anneau gradué par des idempotents orthogonaux $\pi_a$ de somme~$1$ ($0 \leqslant a \leqslant 2n$), $\mathcal E \subset E$ un sous-anneau, $L \in \mathcal E$ de degré~$2$, et, pour $i \leqslant n$, $w_i \in \mathcal E$ de degré $-(2n-2i)$ avec $(w_i L^{n-i} - 1)\pi_i = 0$ et $(L^{n-i} w_i - 1)\pi_{2n-i} = 0$, c'est-à-dire $(6.3)_i$. Alors, sans module sous-jacent et sur~$\mathbf Z$ :
\begin{enumerate}
\item les projecteurs $\pi_a$ de la graduation sont dans $\mathcal E$ ;
\item tous les projecteurs $p_{j,\beta}$ de la décomposition primitive sont dans $\mathcal E$ ;
\item $\Lambda = \sum_{j}\sum_{\beta < n-j} L^{\beta} w_j L^{n-j-\beta-1} p_{j,\beta+1}$ est dans $\mathcal E$, de degré $-2$, et vérifie~(6.7) : $L\Lambda = 1 - \sum_j p_{j,0}$ et $\Lambda L = 1 - \sum_j p_{j,n-j}$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{demopage}[pages 4 à 12]
Le n\textsuperscript{o}~4 remplace les conditions portant sur un module par la condition interne $(4.4)_i$ (pp.~4 à~6) ; le n\textsuperscript{o}~5, sur le feuillet \q{5 bis} (p.~7), en tire $\pi_i \in \mathcal E$ par $v'_i = \pi_{2n-i}v_i\pi_i$ et $w'_i = \pi_i w_i \pi_{2n-i}$, dont les produits sont $\pi_i$ et $\pi_{2n-i}$. Le n\textsuperscript{o}~6 prend $v_i = L^{n-i}$ et obtient les $\pi_{i,\alpha}$ et $\pi_{2n-i,\alpha}$ par une double récurrence descendante, formules (6.9) et (6.10) (p.~11), puis $\Lambda$ par (6.11) à (6.13) (pp.~11 et~12) ; la décomposition primitive y est admise. La liste d'énoncés de la page~9 est biffée et renumérotée, et l'implication marquée \q{Démonstration à fournir} (p.~12) est hors des clauses encadrées.
\end{demopage}

\begin{proof}
(1) est le n\textsuperscript{o}~5 (\texttt{projecteurs\_mem}, \texttt{projecteurs\_mem\_lefschetz}). Tout le reste repose sur un calcul de bloc : pour $\beta \leqslant n - j$,
\[
L^{\beta}\, w_j\, L^{n-j-\beta}\, p_{j,\beta} = p_{j,\beta}.
\]
En effet $p_{j,\beta} = L^\beta p_{j,0}\, y$, donc $L^{n-j-\beta} p_{j,\beta} = L^{n-j}\pi_j\, p_{j,0}\, y$, puis $w_j L^{n-j} \pi_j = \pi_j$ ramène à $p_{j,0}\,y$, et $L^\beta$ redonne $p_{j,\beta}$ (\texttt{inverse\_bloc}). Par ailleurs $L^k p_{j,\beta}$ vaut $p_{j,\beta+k} L^k$ tant que $\beta + k \leqslant n - j$ et $0$ au-delà (\texttt{pow\_mul\_of\_le}, \texttt{pow\_mul\_eq\_zero}) ; en particulier $L^{n-j+1} p_{j,0} = 0$, les $p_{j,0}$ projettent sur des classes primitives.

(2) Récurrence sur le degré primitif $j$, qui est la récurrence descendante du dossier sur~$\alpha$. Si $a = j + 2\beta \leqslant n$, posons $S_j = \sum_{j' < j}\sum_{\beta'} p_{j',\beta'}$, dans $\mathcal E$ par récurrence. Dans $\pi_a(1 - S_j)$ ne restent que les blocs de degré~$a$ et de degré primitif $j' \geqslant j$ ; pour $j' > j$, l'exposant $n - j - \beta$ dépasse la longueur restante de la chaîne et $L^{n-j-\beta}$ les tue. Le calcul de bloc donne alors la formule~(6.9)
\[
p_{j,\beta} = L^{\beta}\, w_j\, L^{n-j-\beta}\, \pi_a\, (1 - S_j) \in \mathcal E \qquad (\texttt{formule\_bas}).
\]
Si $a \geqslant n$, soit $i = 2n - a = j + 2\beta''$ avec $\beta'' = n - j - \beta$ ; alors $L^{a-n}p_{j,\beta''} = p_{j,\beta}L^{a-n}$ et $L^{a-n} w_i \pi_a = \pi_a$, d'où la formule~(6.10)
\[
p_{j,\beta} = L^{a-n}\, p_{j,\beta''}\, w_i\, \pi_a \in \mathcal E \qquad (\texttt{formule\_haut}),
\]
avec $p_{j,\beta''}$ déjà obtenu, puisque $i \leqslant n$ (\texttt{projecteurs\_primitifs\_mem}).

(3) Chaque terme de $\Lambda$ est un produit d'éléments de $\mathcal E$, de degré $2\beta - 2(n-j) + 2(n-j-\beta-1) = -2$ (\texttt{homogene\_pseudoInverse}). Par le calcul de bloc, $L \cdot L^{\beta} w_j L^{n-j-\beta-1} p_{j,\beta+1} = p_{j,\beta+1}$ : $L\Lambda$ est la somme des blocs qui ne sont pas en bas de chaîne, soit $1 - \sum_j p_{j,0}$ (\texttt{mul\_pseudoInverse}). De même $p_{j,\beta+1} L = L p_{j,\beta}$ donne $L^{\beta} w_j L^{n-j-\beta-1} p_{j,\beta+1} L = p_{j,\beta}$ pour $\beta < n - j$ : $\Lambda L$ est la somme des blocs qui ne sont pas en haut de chaîne, soit $1 - \sum_j p_{j,n-j}$ (\texttt{pseudoInverse\_mul}). Le tout est rassemblé dans \texttt{critere\_lefschetz}.
\end{proof}

\begin{remarque}
L'énoncé tient sur~$\mathbf Z$ et pour un sous-anneau quelconque, sans module, et sans que les relations $(L^{n-i}w_i - 1)\pi_{2n-i} = 0$ servent au-delà du n\textsuperscript{o}~5 et de la formule~(6.10). La récurrence double du dossier se réduit à une récurrence simple, une fois les $\pi_a$ connus. Pour $\Lambda$ sur un bloc du bas, la formule juste est $\Lambda\pi_{i,\alpha} = L^{\alpha-1} w_{i-2\alpha} L^{n-i+\alpha}\pi_{i,\alpha}$, de degré $-2$ ; c'est celle que la page écrit en~(6.12), lue ainsi par la révision du 28~novembre 2026 sur le fac-similé et confirmée depuis sur le fac-similé par le lecteur (Michel Hua, \#267). La première transcription voyait là un $L$ biffé, et la lecture en tirait la formule sans le facteur $L^{\alpha-1}$, de degré $-2\alpha$, qu'elle a corrigée depuis ; la formule pour les blocs du haut est juste telle quelle. L'existence de la décomposition primitive à partir de~$(6.3)$, que le dossier admet, et la réciproque (2)~$\Rightarrow$~(1) du théorème de la page~9 sont démontrées dans l'énoncé suivant. N'est pas démontrée : la caractérisation de la \emph{Remarque} en $L$ et $\Lambda$ seuls ($\pi_{i,\alpha} = L^{\alpha}\Lambda^{n-i+2\alpha}L^{n-i+\alpha}(\cdots)$). La réciproque (3)~$\Rightarrow$~(1) est traitée ci-dessous.
\end{remarque}

\begin{enonce}[Pages 8 et 9, la décomposition primitive et la réciproque (2) $\Rightarrow$ (1)\piste{16-graded-ring-lefschetz-criterion}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder16Primitive}\leavevmode
Soient $E$, $(\pi_a)$ et $L$ comme dans le théorème.
\begin{enumerate}
\item (Page 8) Si des $w_i \in E$ vérifient $(6.3)_i$ pour tout $i \leqslant n$, la décomposition primitive existe : $p_j = \pi_j - L w_{j-2} L^{n-j+1}\pi_j$ ($p_j = \pi_j$ pour $j < 2$) est le projecteur sur $P^j$ parallèlement à $L M^{j-2}$, et $p_{j,\beta} = L^\beta p_j w_j L^{n-j-\beta}\pi_{j+2\beta}$, $\beta \leqslant n - j$, en sont les blocs.
\item Deux décompositions primitives d'un même $(\pi, L)$ coïncident quand les $w_i$ existent dans $E$ ; le théorème vaut donc sans supposer la décomposition donnée : sous $(6.3)_i$ dans $\mathcal E$, les $\pi_a$, les projecteurs primitifs et un $\Lambda$ vérifiant~(6.7) sont dans $\mathcal E$.
\item (Page 9, (2) $\Rightarrow$ (1)) Si un $\Lambda \in \mathcal E$ de degré $-2$ vérifie~(6.7) pour une décomposition primitive, alors $w_i = \Lambda^{n-i}$ vérifie $(6.3)_i$ pour tout $i \leqslant n$. Avec le théorème, (1) $\Leftrightarrow$ (2).
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Pour $x \in M^j$, l'élément $y \in M^{j-2}$ tel que $L^{n-j+1}x = L^{n-j+2}y$ est $w_{j-2}L^{n-j+1}x$ ; d'où $p_j$. Tout repose sur la relation de descente $w_j L^{n-j-\beta}\pi_{j+2\beta} L^\beta p_j = p_j$ ; la somme $S = \sum p_{j,\beta}$ vérifie $SLS = LS$, et $S = 1$ s'obtient par récurrence sur le degré, à travers $\pi_j = p_j + L w_{j-2}L^{n-j+1}\pi_j$ sous le milieu et $\pi_{2n-i} = L^{n-i}w_i\pi_{2n-i}$ au-dessus. (2) Par les formules~(6.9) et~(6.10), qui déterminent les blocs à partir des $w_i$. (3) Par la seconde relation de~(6.7), $\Lambda L$ est l'identité sur tous les blocs sauf ceux du haut, d'où $\Lambda^m L^m p_{j,\beta} = p_{j,\beta}$ pour $\beta + m \leqslant n - j$, et $\pi_i$ ($i \leqslant n$) est une somme de tels blocs ; par les deux relations, $\Lambda$ envoie $p_{j,\gamma}$ ($\gamma \geqslant 1$) dans $p_{j,\gamma-1}$ et $L^m\Lambda^m p_{j,\gamma} = p_{j,\gamma}$ pour $m \leqslant \gamma$, et $\pi_{2n-i}$ est une somme de tels blocs.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{decomposition\_primitive\_existe}, \texttt{decomposition\_primitive\_unique}, \texttt{critere\_lefschetz\_decomposition}, \texttt{lefschetz\_of\_pseudoInverse} et \texttt{lefschetz\_iff\_pseudoInverse} dans \href{\leanblobmain/AlgebraicGeometry/Folder16Primitive.lean}{\texttt{Folder16Primitive.\allowbreak{}lean}}. Les deux énoncés tiennent tels que les pages les donnent, sur~$\mathbf Z$, dans un anneau quelconque, sans module. Les formules de $p_j$ et $p_{j,\beta}$ sont de l'édition : les pages ne donnent que~(6.9) et~(6.10), qui calculent une décomposition déjà connue. Pour~(3), la page dit seulement \q{en prenant $w_i = \Lambda^{n-i}$}.\par\endgroup

La page~9 annonce aussi la réciproque (3)~$\Rightarrow$~(1) : si tous les projecteurs $\pi_{i,\alpha}$ de la décomposition primitive sont dans $\mathcal E$, les conditions de Lefschetz $(6.1)_i$ et $(6.2)_i$ valent, l'inverse de $L^{n-i}$ étant dans $\mathcal E$, et les $\pi_i$ sont dans $\mathcal E$. La page~12 marque une implication \q{Démonstration à fournir}. De celle-ci, seule la moitié qui porte sur les projecteurs tient.

\begin{enonce}[Page 9, (3) $\Rightarrow$ (1), les projecteurs\piste{16-graded-ring-lefschetz-criterion}]
Avec les conventions précédentes, si tous les $p_{j,\beta}$ sont dans le sous-anneau $\mathcal E$, tous les $\pi_a$ y sont aussi.
\end{enonce}

\begin{proof}
On a $\pi_a = \pi_a \sum_{j,\beta} p_{j,\beta} = \sum_{j + 2\beta = a} p_{j,\beta}$, puisque $\pi_a p_{j,\beta}$ vaut $p_{j,\beta}$ si $a = j + 2\beta$ et $0$ sinon (\texttt{DecompositionPrimitive.\allowbreak{}proj\_eq\_sum}, \texttt{projecteurs\_mem\_of\_primitifs}).
\end{proof}

\noindent\emph{L'idée.} Les projecteurs sont de degré~$0$ et ne disent rien des éléments de degré négatif de $\mathcal E$. Dans les matrices triangulaires inférieures, $L = e_{21}$ envoie $M^0$ sur $M^2$, mais aucun élément ne va de $M^2$ vers $M^0$ : l'inverse de $L$, qui existe dans $E$, manque à $\mathcal E$.

\begin{encadre}
\begin{contrexemple}[page 9, (3) n'entraîne ni (1) ni (2)\piste{16-graded-ring-lefschetz-criterion}]
Soient $R$ un anneau commutatif non nul ($\mathbf Z$ par exemple), $E = M_2(R)$ et $n = 1$, avec $M^0 = R e_1$, $M^1 = 0$, $M^2 = R e_2$, soit $\pi_0 = e_{11}$, $\pi_2 = e_{22}$, $\pi_1 = 0$, et $L = e_{21}$, de degré~$2$. La décomposition primitive est $P^0 = R e_1$, $L P^0 = R e_2$, $P^1 = 0$, soit $p_{0,0} = e_{11}$, $p_{0,1} = e_{22}$, $p_{1,0} = 0$. Dans $E$, $L \colon M^0 \to M^2$ a pour inverse $w_0 = e_{12}$, de degré $-2$, et $(6.3)$ vaut. Soit $\mathcal E$ le sous-anneau des matrices triangulaires inférieures. Il contient $L$, tous les $\pi_a$ et tous les $p_{j,\beta}$ : (3) est satisfaite. Mais aucun $w \in \mathcal E$ ne vérifie $w L \pi_0 = \pi_0$, et aucun $\Lambda \in \mathcal E$ ne vérifie $L\Lambda = 1 - p_{0,0} - p_{1,0}$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Le coefficient $(1,1)$ de $w L \pi_0 = w\, e_{21}\, e_{11}$ est $w_{12}$, qui est nul dans $\mathcal E$, alors qu'il vaut $1$ dans $\pi_0$. De même, le coefficient $(2,2)$ de $L\Lambda = e_{21}\Lambda$ est $\Lambda_{12} = 0$, alors qu'il vaut $1$ dans $1 - e_{11} = e_{22}$. Les vérifications de \texttt{Graduation} et de \texttt{DecompositionPrimitive} se font coefficient par coefficient (\texttt{graduation\_c}, \texttt{decomposition\_c}, \texttt{reciproque\_trois\_un\_fausse}).
\end{proof}

\begin{remarque}
Les projecteurs ne voient pas l'inverse de $L$. L'hypothèse (3) ne dit rien des éléments de degré négatif de $\mathcal E$, alors que (1) et (2) en exigent. L'échec ne tient ni à $\mathbf Z$ ni aux dénominateurs : le contre-exemple vaut sur un corps. La réciproque (3)~$\Rightarrow$~(1) n'est donc vraie que pour sa partie \q{les $\pi_i$ sont dans $\mathcal E$}. Pour obtenir (1), il faut ajouter à (3) l'appartenance à $\mathcal E$ d'un inverse de $L^{n-j}$ sur chaque $P^j$, c'est-à-dire, à peu de chose près, $(6.3)$ elle-même.
\end{remarque}

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 49, variantes en dimension critique\piste{16-weak-variants-imply-strong}]\nonverifie
Les deux variantes $A'^0$ et $A''^0$ de la condition $A^0$ en dimension critique, qui portent sur les classes devenant algébriques sur une section hyperplane, entraînent ensemble $A^0$. Ainsi $C(X)$ équivaut à $C(Y) + A'^0(X \times X) + A''^0(X \times X)$ et, par descente le long d'une chaîne de sections hyperplanes $Y$, $Z$, et ainsi de suite, à ces deux seules conditions sur $X \times X$, $Y \times Y$, $Z \times Z$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (page 49). Elle factorise l'opérateur de la dimension critique à travers la section hyperplane, selon la parité de la dimension, sans achever l'argument.\par}
{\small Dans une théorie cohomologique de Weil classique (étiquette 0FGV du Stacks Project, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}), les classes algébriques étant engendrées par l'image de l'application classe de cycle, et le Lefschetz difficile et faible, l'identité $L = \varphi_*\varphi^*$ et la formule de projection étant pris pour hypothèses, Lean établit ceci. Pour $n$ impair, $A^0 \Leftrightarrow A'^0 + A''^0$ en degré~$i$ si les classes algébriques du degré médian de $Y$ se scindent selon $H^{2i}(Y) = \operatorname{Im}\varphi^* \oplus \operatorname{Ker}\varphi_*$ ; un modèle sur $\mathbf Q$ où $L = \varphi_*\varphi^*$ est bijectif, $\varphi^*$ injectif et $\varphi_*$ surjectif vérifie $A'^0$ et $A''^0$ sans vérifier $A^0$, si bien que la factorisation seule ne donne pas le pas. Pour $n$ pair, $A'^0 + A''^0$ et le Lefschetz faible ne donnent que la première moitié, $L : Z^i(X) \to Z^{i+1}(X)$ surjectif ; $A'^0(X)$, le cas suivant de $A''(X)$ et $A^0(Y)$ donnent $A^0(X)$, par $L^2 = \varphi_* L_Y \varphi^*$. Voir \texttt{aZero\_odd\_iff}, \texttt{odd\_step\_fails\_without\_splitting}, \texttt{lefschetz\_surj\_of\_aPrimeZero\_even} et \texttt{aZero\_even\_of} dans \href{\leanblobmain/AlgebraicGeometry/Folder16Problem5.lean}{\texttt{Folder16Problem5.\allowbreak{}lean}}. Ne sont pas formalisés : les sections hyperplanes elles-mêmes et les hypothèses ci-dessus comme théorèmes, la condition $A(X)$ complète, $C(X)$, l'équivalence $C(X) \Leftrightarrow C(Y) + A'^0(X \times X) + A''^0(X \times X)$ et sa descente, ni la question de savoir si le scindage vaut dans une vraie cohomologie de Weil.\par}

\begin{enonce}[Énoncé de l'édition, page 49, le dédoublement de la condition critique]
Soient des $k$-modules et des sous-modules de classes algébriques. En dimension paire, si $\varphi^*$ est surjectif, $L_Y$ un isomorphisme, toute classe algébrique de $H^{2m+2}(X)$ l'image par $\varphi_*$ d'une classe algébrique ($A''^0$), $L_Y^{-1}$ conserve les classes algébriques ($A^0(Y)$) et $x$ est algébrique dès que $\varphi^*x$ l'est ($A'^0$), alors toute classe algébrique de $H^{2m+2}(X)$ est $L^2 = \varphi_* L_Y \varphi^*$ d'une classe algébrique. En dimension impaire, la même conclusion pour $L$ inversible demande que la projection $\varphi^* L^{-1} \varphi_*$ conserve les classes algébriques, ce qui découle déjà de $A^0(X)$.
\end{enonce}
{\small L'idée est simple : on remonte une classe algébrique de $H^{2m+2}(X)$ en une classe de $Y$ par $A''^0$, on l'abaisse de deux degrés par $L_Y^{-1}$ (c'est là que sert $A^0(Y)$), on la relève sur $X$ par $\varphi^*$ et l'on conclut par $A'^0$. En dimension impaire, il n'y a pas de $L_Y$ à inverser, et la seule façon de revenir est l'inverse de $L$ lui-même : la réduction tourne en rond. Le point ouvert du problème~5 de l'article sur les problèmes est de savoir si $A^0(Y_T)$, pour une section hyperplane de $X \times X$, est fourni par la récurrence. Lean : \texttt{split\_even}, \texttt{split\_odd}, \texttt{split\_odd\_circular}.\par}

\rubrique{Non démontré ici} Le théorème de Lefschetz difficile par $\mathfrak{sl}_2$ et la représentation de $\mathfrak{sl}_2$ engendrée par $(L_0, \Lambda_0)$ ; dans le théorème du n\textsuperscript{o}~6, les énoncés sur un module, $(6.1)$ et $(6.2)$ eux-mêmes (le modèle est l'anneau $E$, qu'ils sont pour $E = \mathrm{End}(M)$), et la Remarque de la page~12, qui détermine $\Lambda$ et les $\pi_{i,\alpha}$ à partir de $L$ et des $\pi_i$ par les formules~(6.14) et sa variante~(6.15), la réciproque (3)~$\Rightarrow$~(1) étant réfutée pour l'inverse de $L$ ; l'existence et l'unicité de l'homomorphisme $\Phi_0 \to \mathcal E$ et le corollaire de la page~16\piste{16-universal-lefschetz-ring} ; le contre-exemple de la page~21 ; dans les algèbres de Hodge, l'exemple $\chi = \varphi^2$ de la page~28 et la question, restée sans réponse, de la finitude d'une orbite sous $u$ ; les pages~2 à~5, 29 à~46 et~48 à~54, dont les sections hyperplanes, le corollaire de la page~48, les variantes de la page~49 et le lemme.
\section[Cote 98 : une théorie axiomatique des normes, le modèle des G-ensembles ; classes de faisceaux]{Cote 98 : une théorie axiomatique des normes, le modèle des $G$-ensembles ; classes de faisceaux\protect\verifie{CategoryTheory/Folder98}}\label{sec:98}

\rubrique{Le feuillet} La cote 98, \emph{Schémas de Hilbert. Normes : notes manuscrites (s.d.)}, que l'inventaire date \q{[à partir de 1966-1967]}, pose aux pages~10 et~11 une axiomatique des normes dans une catégorie à sommes finies : une classe $\mathcal N$ de morphismes stable par identités, composition, changement de base, sommes et quotients $(X^n_Y)/H$, $H \subset \mathfrak S_n$ ((i) à (v)) ; un degré multiplicatif, invariant par changement de base, additif, avec $\deg\bigl((X^n_Y)/H \to Y\bigr) = \mathrm{card}(E^n/H)$ si $\deg u = r$ et $E = \{1, \ldots, r\}$ ((i bis) à (v bis)) ; des sections canoniques $\mathrm{Con}_{X/Y} : Y \to \mathrm{Sym}^r_Y(X)$ avec $\mathrm{Con}_{X/X} = \mathrm{id}$, le diagramme de transitivité de la page~11, le changement de base et l'additivité ((i ter) à (iv ter)) (\lot{98}{1}{10}, \lot{98}{1}{11}). Dans l'exemple~I, les $G$-ensembles, $u$ est de degré $r$ si toutes ses fibres ont $r$ éléments, et $\mathrm{Con}_{X/Y}(y)$ est la classe de la \q{suite de ses éléments rangés dans un ordre quelconque} ; la page dit (i) à (v) et (i bis) à (v bis) \q{trivialement vérifiées}, ajoute qu'\q{on vérifie aussitôt} (i ter) à (iv ter), et aucun exemple n'est vérifié pour (ii ter).

\rubrique{Énoncés} \emph{L'idée.} Pour des ensembles, le degré se lit fibre à fibre, et les axiomes deviennent des dénombrements. La section canonique choisit dans chaque fibre le seul multi-ensemble de $r$ points qui ne dépende d'aucun choix, la fibre tout entière ; la transitivité (ii ter) vient de ce que la fibre de $vu$ est la réunion disjointe des fibres de $u$ au-dessus des points de la fibre de $v$.

\begin{encadre}
\begin{theoreme}[D'après les pages 10 à 12, exemple I\piste{98-axiomatic-norms-can-section}]
Les applications dont toutes les fibres sont finies de même cardinal $r$, munies de ce cardinal comme degré, satisfont (i) à (v) et (i bis) à (v bis) ; la fibre de $(X^n_Y)/H \to Y$ en $y$ est en bijection avec $E^n/H$. Avec $\mathrm{Sym}^r_Y(X)$ formé des couples $(y, m)$, $m$ multi-ensemble de $r$ points de $u^{-1}(y)$, et $\mathrm{Con}_{X/Y}(y)$ le multi-ensemble des points de la fibre, (i ter) à (iv ter) sont satisfaits, et $\mathrm{Con}$ est compatible à l'action de $G$ quand $u$ est équivariant.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient : voir \texttt{hasDeg\_comp}, \texttt{hasDeg\_quotPow}, \texttt{can\_comp}, \texttt{can\_pullback}, \texttt{can\_sum} et \texttt{can\_smul} dans \href{\leanblob/CategoryTheory/Folder98.lean}{\texttt{Folder98.\allowbreak{}lean}}. Pour (ii ter), la fibre de $vu$ au-dessus de $z$ est la réunion disjointe des fibres de $u$ au-dessus des $s$ points de la fibre de $v$. Le groupe ne joue aucun rôle au-delà de l'équivariance de $\mathrm{Con}$. Ne sont pas démontrés : l'exemple~II (morphismes finis localement libres et norme de la page~2) et la transitivité des normes des pages~6 à~8 ; l'exemple~III est traité ci-dessous.

La page~13 précise l'exemple~III. Un groupe $\Gamma$ opère sur un espace $X$ ; pour $E$ un $\Gamma$-ensemble, $\Phi(E) = X \times^\Gamma E$ est le quotient de $X \times E$ par l'action diagonale. La page affirme, sans le démontrer, que $\Phi$ transforme les morphismes de degré $r$ en morphismes de degré $r$ (\q{on sait de plus que}), puis qu'il transforme les connexions en connexions, et s'interrompt. Ces mots sont ceux de la révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, \q{sait} et \q{connexions} douteux ; la première transcription lisait \q{on suppose que} et \q{canoniques en canoniques}, et l'insertion \q{à droite} au-dessus de la ligne y était lue \q{discret}. On lit \q{non ramifié} comme dans la lecture : tout point de $X$ a un voisinage $U$ tel que $gU \cap U = \varnothing$ pour $g \neq 1$.

\noindent\emph{L'idée.} Comme $U$ est disjoint de ses translatés, $\Phi(E)$ ressemble, au-dessus de l'image de $U$, au produit $U \times E$, et $\Phi(f)$ à l'application $\mathrm{id}_U \times f$. C'est donc un revêtement dont les fibres sont celles de $f$, et les sommes, les multi-ensembles de points d'une fibre et la section canonique passent tels quels de $E \to F$ à $\Phi(E) \to \Phi(F)$.

\begin{encadre}
\begin{theoreme}[D'après la page 13, exemple III\piste{98-axiomatic-norms-can-section}]
Soit $\Gamma$ opérant sur $X$ par homéomorphismes, tout point ayant un voisinage disjoint de ses translatés, et $f : E \to F$ une application $\Gamma$-équivariante entre $\Gamma$-ensembles discrets. Alors \textup{(a)} $\Phi(f) : \Phi(E) \to \Phi(F)$ est un revêtement, et si toutes les fibres de $f$ ont $r$ éléments, toutes celles de $\Phi(f)$ aussi (il suffit pour cela que l'action sur $X$ soit libre) ; \textup{(b)} $\Phi(E \sqcup F) \simeq \Phi(E) \sqcup \Phi(F)$ ; \textup{(c)} $\mathrm{Sym}^r_F(E)$ est un $\Gamma$-ensemble, $\mathrm{Con}_{E/F}$ est équivariant, l'application $[x, (e', m)] \mapsto ([x, e'], [x, m])$ est une bijection $\Phi(\mathrm{Sym}^r_F(E)) \to \mathrm{Sym}^r_{\Phi(F)}(\Phi(E))$, et elle envoie $\Phi(\mathrm{Con}_{E/F})$ sur $\mathrm{Con}_{\Phi(E)/\Phi(F)}$.
\end{theoreme}
\end{encadre}

\begin{proof}
(a) Les points de $\Phi(E)$ au-dessus de $[x, e']$ sont les $[x, i]$ avec $f(i) = e'$, et $i \mapsto [x, i]$ est injective si l'action est libre : $[x, i] = [x, j]$ donne $g$ avec $gx = x$ et $gj = i$, donc $g = 1$. Pour le revêtement, on prend $U$ ouvert autour de $x$, disjoint de ses translatés. L'application $y \mapsto [y, e']$ est ouverte, puisque le quotient par un groupe l'est, et son image $V$ de $U$ est un voisinage ouvert de $[x, e']$. L'image réciproque de $V$ est la réunion disjointe des $U_i = \{[y, i] : y \in U\}$, $f(i) = e'$, et $\Phi(f)$ envoie chaque $U_i$ bijectivement sur $V$. La fibre vide, $f^{-1}(e') = \varnothing$, donne une image réciproque vide. (b) On envoie $[x, e]$ dans le facteur où tombe $e$. (c) L'application est bien définie car $[gx, ge] = [x, e]$ ; elle est injective par la liberté, surjective parce que tout point au-dessus de $[x, e']$ s'écrit $[x, i]$, et $\Phi(\mathrm{Con})([x, e'])$ a pour image le multi-ensemble des $[x, i]$, $f(i) = e'$, qui est la fibre de $\Phi(f)$.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{hasDeg\_phi}, \texttt{isCoveringMap\_phi}, \texttt{Phi.sumEquiv}, \texttt{can\_smul'}, \texttt{Phi.symComp\_bijective} et \texttt{phi\_can} dans \href{\leanblob/CategoryTheory/Folder98.lean}{\texttt{Folder98.\allowbreak{}lean}}. La conservation des degrés, que la page affirme sans démonstration (et qu'elle passait pour supposer avant la révision du 5~décembre 2026), est démontrée ; elle n'exige que la liberté de l'action, et le revêtement vaut pour toute application équivariante, de degré constant ou non. N'est pas démontré : que $X/H' \to X/H$ soit un revêtement de groupe $H/H'$, c'est-à-dire l'identification $X/H \simeq \Phi(\Gamma/H)$ par laquelle ce revêtement devient $\Phi(\Gamma/H' \to \Gamma/H)$, ni que l'image de $\Phi$ satisfasse les axiomes dans la catégorie des espaces.\par\endgroup

\subsection*{Classes de faisceaux sur les extensions du corps de base (pages 28 à 30)}

Plus loin, la cote se demande quand deux faisceaux, définis sur $X$ après deux extensions différentes du corps de base $k$, doivent être tenus pour le même. La définition~1 de la page~28 dit $F_1$ sur $X \otimes_k K_1$ et $F_2$ sur $X \otimes_k K_2$ \emph{$k$-équivalents} s'il existe une extension $K'$ de $k$ et des $k$-plongements $u_i : K_i \to K'$ tels que $F_1 \otimes_{K_1} K'$ et $F_2 \otimes_{K_2} K'$ soient isomorphes. C'est une relation d'équivalence, dit la page, \q{en vertu de la transitivité de l'extension des scalaires} et parce que deux extensions de $k$ peuvent toujours être \q{dominées} par une troisième (\lot{98}{2}{28}). La proposition~1, pour $X$ de type fini, ramène tout aux extensions de type fini : un faisceau est équivalent à un faisceau défini sur une sous-extension de type fini, et deux faisceaux cohérents équivalents ainsi définis le deviennent déjà sur une extension de type fini. Les classes forment un ensemble $\mathfrak F(X/k)$, qui est, pour $k$ fixé, un \q{foncteur contravariant en $X$} (\lot{98}{2}{29}). Le corollaire~5 prend enfin une extension $\widetilde K$ algébriquement close de degré de transcendance infini : $\mathfrak F(X/k)$ est l'ensemble des classes de faisceaux cohérents sur $X \otimes_k \widetilde K$ modulo l'action de $\mathrm{Aut}(\widetilde K/k)$ (\lot{98}{2}{30}).

\noindent\emph{Conventions.} On ne manipule ni schémas ni faisceaux. Les extensions de $k$ et leurs $k$-plongements forment une catégorie $C$ ; à chaque $K$ est attaché l'ensemble $\Phi(K)$ des classes d'isomorphisme de faisceaux sur $X \otimes_k K$, et à chaque plongement $u : K \to K'$ l'extension des scalaires $\Phi(K) \to \Phi(K')$, compatible à la composition. Dans ce cadre, la définition~1 se lit telle quelle.

\noindent\emph{L'idée.} Par la proposition~1, tout se joue sur des extensions de type fini, et celles-ci se plongent toutes dans $\widetilde K$, de façon unique à un automorphisme près : $\widetilde K$ voit donc toutes les classes, à l'action de $\mathrm{Aut}(\widetilde K/k)$ près. Pour la transitivité, deux réalisations de l'équivalence s'amalgament au-dessus de l'extension $K_2$ qu'elles partagent, et non seulement au-dessus de $k$, de sorte que les deux images de $F_2$ coïncident.

\begin{encadre}
\begin{theoreme}[D'après les pages 28 à 30]
\textup{(a)} Si deux plongements $A \to B$, $A \to B'$ se prolongent toujours en des plongements $B \to D$, $B' \to D$ qui coïncident sur $A$, la $k$-équivalence est une relation d'équivalence. \textup{(b)} Une image inverse $\Phi \to \Psi$ compatible à l'extension des scalaires respecte la $k$-équivalence. \textup{(c)} Supposons les deux moitiés de la proposition~1, que toute extension de type fini se plonge dans $\widetilde K$ et que deux plongements d'une même extension de type fini dans $\widetilde K$ diffèrent d'un automorphisme de $\widetilde K$. Alors toute classe a un représentant sur $\widetilde K$, et deux faisceaux $F$, $G$ sur $X \otimes_k \widetilde K$ sont $k$-équivalents si et seulement si $F \simeq \sigma(G)$ pour un $\sigma \in \mathrm{Aut}(\widetilde K/k)$.
\end{theoreme}
\end{encadre}

\begin{proof}
(a) Supposons $(K_1, F_1) \sim (K_2, F_2)$ réalisé dans $K'$ et $(K_2, F_2) \sim (K_3, F_3)$ réalisé dans $K''$. Les deux plongements de $K_2$ dans $K'$ et $K''$ se prolongent en $K' \to D$, $K'' \to D$ qui coïncident sur $K_2$. Dans $D$, l'image de $F_1$ est celle de $F_2$ par le premier chemin, celle-ci est l'image de $F_2$ par le second, et c'est l'image de $F_3$. (b) On applique l'image inverse à l'isomorphisme sur $K'$. (c) Pour un faisceau $F$ sur $K$, défini sur $K_0 \subset K$ de type fini, on plonge $K_0$ dans $\widetilde K$ et l'on amalgame $K$ et $\widetilde K$ au-dessus de $K_0$. Si $F$ et $G$ sur $\widetilde K$ sont équivalents, on les descend sur $K_1$ et $K_2$ de type fini, on les rend isomorphes sur $K''$ de type fini, et l'on plonge $K''$ dans $\widetilde K$. Les deux plongements de $K_1$ dans $\widetilde K$, le donné et celui qui passe par $K''$, diffèrent d'un automorphisme $\sigma_1$ ; de même pour $K_2$ avec $\sigma_2$. On obtient $F \simeq \sigma_1 \sigma_2^{-1}(G)$. La réciproque prend $K' = \widetilde K$, avec l'identité et $\sigma$.
\end{proof}

\begin{remarque}
La raison donnée par la page ne suffit pas telle quelle. Que deux extensions de $k$ soient dominées par une troisième ne donne pas la transitivité : il faut dominer les deux extensions $K'$ et $K''$ de $K_2$ par une extension de $K_2$, de façon que les deux plongements de $K_2$ coïncident, faute de quoi les deux images de $F_2$ dans $D$ n'ont pas de raison d'être isomorphes. Pour des corps, un quotient de $K' \otimes_{K_2} K''$ par un idéal maximal convient, comme le note la lecture. Au corollaire~5, la surjectivité n'utilise que la première moitié de la proposition~1 et le plongement dans $\widetilde K$ ; l'injectivité utilise les deux moitiés et l'homogénéité de $\widetilde K$, qui n'est vraie que pour les extensions de type fini et explique le détour par la proposition~1.
\end{remarque}

La figure~\ref{fig:98-amalgame} reprend la démonstration de (a). Le losange central doit commuter : $D$ est une extension de $K_2$, et non seulement de $k$.

\begin{figure}[htbp]
\centering
\begin{tikzcd}[column sep=small, row sep=normal]
& & D & & \\
& K' \arrow[ur, dashed] & & K'' \arrow[ul, dashed] & \\
K_1 \arrow[ur] & & K_2 \arrow[ul] \arrow[ur] & & K_3 \arrow[ul] \\
& & k \arrow[ull, no head] \arrow[u, no head] \arrow[urr, no head] & &
\end{tikzcd}
\caption{Transitivité de la $k$-équivalence. $F_1 \sim F_2$ est réalisée dans $K'$, $F_2 \sim F_3$ dans $K''$ ; les plongements en tirets de $K'$ et $K''$ dans $D$ coïncident sur $K_2$, de sorte que les deux images de $F_2$ dans $D$ sont la même. Deux plongements quelconques de $K'$ et $K''$ dans une extension commune de $k$ ne le garantissent pas.}
\label{fig:98-amalgame}
\end{figure}

\begin{sloppypar}\noindent Voir \texttt{kEquiv\_equivalence}, \texttt{kEquiv\_map}, \texttt{corollaire5\_surj} et \texttt{corollaire5\_iff} dans \href{\leanblob/CategoryTheory/Folder98.lean}{\texttt{Folder98.\allowbreak{}lean}}. Ne sont pas démontrés : la proposition~1, renvoyée par la page à un \q{Chap.~V, §~1} qu'on n'identifie pas, ni les deux propriétés de $\widetilde K$, classiques (prolongement à des bases de transcendance de même cardinal infini, puis aux clôtures algébriques) et prises ici pour hypothèses.\end{sloppypar}
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[D'après les pages 9 à 16, forme corrigée par l'édition, théorème de Griffiths par voie $\ell$-adique\pisteresolue{36-griffiths-conditional-l-adic}]\nonverifie
En toute caractéristique, soient $X$ projective lisse de dimension $2n$ et un pinceau de Lefschetz, de section hyperplane générique $Y$. Supposons a) un scindage de type Lefschetz de l'inclusion de $Y$ par une correspondance algébrique, et b) qu'aucune pièce de $\mathrm{Coker}(H^{2n-1}(X) \to H^{2n-1}(Y))$ ne soit de coniveau $n-1$. Alors un cycle de $X$ dont la restriction à $Y$ est algébriquement équivalente à zéro est homologiquement nul à torsion près, et $\mathrm{Grif}(Y) \otimes \mathbf Q$ a un sous-quotient qui s'envoie sur les classes algébriques primitives de~$X$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 9 à 15) : le n°\,4 renvoie à des \q{calculs explicites essentiellement triviaux}, et l'argument est de la lecture. La page dit \q{sous-espace} là où l'argument ne donne qu'un sous-quotient. L'hypothèse a) est un cas des conjectures standard, et b) n'est démontrée qu'en caractéristique nulle. Mathlib n'a pas la cohomologie $\ell$-adique ni l'application d'Abel--Jacobi. On se reportera aux notes de Grothendieck (\lot{36}{1}{9}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 60 à 70, défaut des cycles invariants en $H^1$\piste{36-h1-invariant-cycle-defect}]\nonverifie
Soient $X$ projectif et régulier sur un trait strictement hensélien $S$, avec $\mathcal O_S \simeq f_*\mathcal O_X$, et $n$ premier à $p$. On a une suite exacte $0 \to {}_n\Gamma \to H^1(X, \mu_n) \to H^1(X_{\bar\eta}, \mu_n)^I \to \mathrm{Ker}(w_n) \to 0$, où $\Gamma$ est le groupe des diviseurs portés par la fibre spéciale modulo $X_0$ et $w : \Gamma \to \mathrm{NS}(X_0)$. À la limite, $H^1(X, \mathbf Z_\ell(1)) \to H^1(X_{\bar\eta}, \mathbf Z_\ell(1))^I$ est injectif de conoyau $R \otimes \mathbf Z_\ell$, où $R = \mathrm{Ker}\,w$ est cyclique d'ordre divisant le pgcd des multiplicités $d_i$ des composantes de $X_0$, et c'est un isomorphisme quand $X_\eta$ a un $0$-cycle de degré~$1$.
\end{theoreme*}
\end{encadre}
{\small Le tapuscrit des pages 60 à 63 l'énonce ; le manuscrit des pages 64 à 70 le démontre, la torsion de $\mathrm{Ker}\,w$ étant renvoyée à Raynaud, \q{du moins sous hyp.\ projective} (lecture douteuse de la révision du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur), et tenue \q{au moins modulo résolution des singularités}. Celle-ci est démontrée en caractéristique nulle (Hironaka) et en dimension au plus trois sur un corps parfait de caractéristique positive (Cossart--Piltant), et reste ouverte en caractéristique positive à partir de la dimension quatre ; ces trois énoncés figurent, sans démonstration, dans le dépôt Formal Conjectures \cite{formalconjectures}. Mathlib n'a pas la cohomologie étale ni le groupe de Néron--Severi. On se reportera aux notes de Grothendieck (\lot{36}{3}{60}). La chasse au diagramme des pages~64 à~70 est démontrée dans l'encadré suivant, pour des groupes abéliens ; les identifications de Kummer et les énoncés géométriques y sont des hypothèses.\par}

\begin{encadre}
\begin{enonce}[D'après les pages 64 à 70, la chasse au diagramme\piste{36-h1-invariant-cycle-defect}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder36InvariantCycleH1}
Pour un groupe abélien $A$ et $n \geq 1$, soient ${}_nA = \{x \mid nx = 0\}$ et $A_n = A/nA$. Soit $0 \to G \xrightarrow{i} P \xrightarrow{v} Q \to 0$ une suite exacte de groupes abéliens.
\begin{enumerate}
\item La suite $0 \to {}_nG \to {}_nP \to {}_nQ \xrightarrow{\partial} G_n \to P_n \to Q_n \to 0$ est exacte.
\item Soient $r : P \to P_0$ tel que $r_n$ soit injectif, $s : P_0 \to N$ surjectif de noyau $n$-divisible, et $u : H \to H'$ avec des isomorphismes $H \simeq {}_nP$, $H' \simeq {}_nQ$ qui portent $u$ sur ${}_nv$. Alors $0 \to {}_nG \to H \xrightarrow{u} H' \to \mathrm{Ker}\,k_n \to 0$ est exacte, où $k = s \circ r \circ i$.
\item Si $0 \to G \to N \to C \to 0$ est exacte, $\mathrm{Ker}(G_n \to N_n) \simeq {}_nC/{}_nN$, et ${}_nN \to {}_nC$ est injectif quand $G$ n'a pas de $n$-torsion.
\item Le pgcd des $d_i$ divise $\sum d_i m_i$ ; il vaut donc~$1$ si l'une de ces sommes vaut~$1$.
\item Pour $k : T \times \Gamma' \to N$ nul sur $T$, $(t, g)$ est dans $\mathrm{Ker}\,k_n$ si et seulement si $g$ est dans le noyau de $(k|_{\Gamma'})_n$.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) Pour $q \in {}_nQ$, on relève $q$ en $p \in P$, et $np = i(\gamma)$ ; la classe de $\gamma$ dans $G_n$ ne dépend pas des relèvements et définit $\partial$ (\texttt{delta}) ; l'exactitude en chaque terme est la chasse au diagramme du lemme du serpent pour la multiplication par~$n$ (\texttt{torsMap\_injective}, \texttt{exact\_torsMap}, \texttt{exact\_torsMap\_delta}, \texttt{exact\_delta\_modMap}, \texttt{exact\_modMap}, \texttt{modMap\_surjective}). (2) Le noyau de $(r \circ i)_n$ est celui de $i_n$ quand $r_n$ est injectif, et $s_n$ est injectif quand le noyau de $s$ est $n$-divisible (\texttt{ker\_modMap\_comp}, \texttt{modMap\_injective\_of\_divisible}) ; on transporte~(1) par les isomorphismes (\texttt{exact\_sequence\_six}). (3) L'image de $\partial$ est le noyau de $G_n \to N_n$ et son noyau l'image de ${}_nN$ (\texttt{kerModMapEquiv}, \texttt{torsMap\_injective\_of\_torsionFree}). (4) Chaque $d_i m_i$ est un multiple du pgcd (\texttt{gcd\_dvd\_sum\_mul}, \texttt{gcd\_eq\_one\_of\_sum\_mul\_eq\_one}). (5) $k(t, g) = k(0, g)$ (\texttt{mk\_mem\_ker\_modMap\_prod}).

$G$, $P$, $Q$, $P_0$ et $N$ tiennent lieu de $\Gamma$, $\mathrm{Pic}\,X$, $\mathrm{Pic}\,X_\eta$, $\mathrm{Pic}\,X_0$ et $\mathrm{NS}(X_0)$, et $H$, $H'$ de $H^1(X, \mu_n)$ et $H^1(X_{\bar\eta}, \mu_n)^I$ : (2) est la suite~(6) de la page~61, que la page~70 reprend (la page~64, sous l'hypothèse d'un $0$-cycle de degré~$1$, l'écrit sans ${}_n\Gamma$, d'après la révision du 4 décembre 2026 sur le fac-similé, vérifiée sur ce point par le lecteur, Michel Hua, \#35), (3) le calcul de $\mathrm{Ker}\,k_n$ de la page~66, (4) l'argument de la page~68 qui donne $d = 1$ quand $X_\eta$ a un $0$-cycle de degré~$1$, et (5) le scindage $\Gamma \simeq T \times \Gamma'$ de la page~70 ; la page n'y suppose pas $k$ nul sur tout $T$, mais dit, lecture douteuse de la même révision, que le noyau contient \q{tout au moins} la partie de $\operatorname{Tors}\Gamma$ première à~$p$, ce que la page tient pour suffisant quand $n$ est premier à~$p$ ; l'exemple d'Enriques de la boîte suivante montre que ce n'est pas le cas en général. La chasse au diagramme passe avec les hypothèses nommées. Sont des hypothèses les identifications de Kummer, la suite exacte $0 \to \Gamma \to \mathrm{Pic}\,X \to \mathrm{Pic}\,X_\eta \to 0$, le lemme $\mathrm{Pic}(X)_n \hookrightarrow \mathrm{Pic}(X_0)_n$ ($S$ complet) et la $n$-divisibilité de $\mathrm{Pic}^0(X_0)$ ; ne sont pas formalisés les schémas, $\mathrm{Pic}$, $\mathrm{NS}$, la cohomologie étale, les assertions a), b) et d), le passage à la limite sur les $\ell^\nu$ et $R \otimes \mathbf Z_\ell$, les corollaires 9, 10 et~15, le cas $p \mid n$ ni le pas de la page~70 sur $\mathrm{Br}(K)$. L'énoncé encadré plus haut reste non démontré.\par}

\begin{encadre}
\begin{enonce}[D'après la page 70, le scindage : dimension relative~$1$ et ombre du contre-exemple\piste{36-h1-invariant-cycle-defect}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder36InvariantCycleH1}
Soient $T$, $\Gamma'$ et $N$ des groupes abéliens, $k : T \times \Gamma' \to N$ un homomorphisme et $n \geq 1$.
\begin{enumerate}
\item Un homomorphisme dans un groupe abélien sans torsion annule tout élément d'ordre fini. Si $N$ est sans torsion et $T$ de torsion, $(t, g)$ est donc dans $\mathrm{Ker}\,k_n$ si et seulement si $g$ est dans le noyau de $(k|_{\Gamma'})_n$.
\item Sans l'hypothèse sur $N$, l'équivalence tombe : pour $T = N = \mathbf Z/2$, $\Gamma' = 0$, $k$ l'identité et $n = 2$, la classe de $(1, 0)$ n'est pas dans $\mathrm{Ker}\,k_2$, alors que le noyau de $(k|_{\Gamma'})_2$ est tout.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) Si $mt = 0$ avec $m \geq 1$, alors $m\,k(t) = 0$, donc $k(t) = 0$ (\texttt{map\_eq\_zero\_of\_isOfFinAddOrder}) ; $k$ est nul sur $T$, et l'on applique le point~(5) de l'encadré précédent (\texttt{mk\_mem\_ker\_modMap\_prod\_of\_isTorsion}). (2) Un calcul dans $\mathbf Z/2$ (\texttt{not\_mk\_mem\_ker\_modMap\_prod\_zmod\_two}).

Ajouté le 5 décembre 2026. Le point~(1) décharge l'hypothèse \q{$k$ nul sur $T$} du point~(5) précédent quand $\mathrm{NS}(X_0)$ est sans torsion, le cas de la dimension relative~$1$ ; cette absence de torsion, le scindage et la géométrie restent des hypothèses. Le point~(2) est l'ombre abstraite du contre-exemple de l'édition en dimension relative~$2$, un quotient d'Enriques de $\mathrm{K3} \times \mathbf C[[t]]$ où $\operatorname{Tors}\Gamma = \mathbf Z/2$ s'envoie isomorphiquement sur un sous-groupe de $2$-torsion de $\mathrm{NS}(X_0)$, de sorte que $R = 0$ (fiche de la piste réfutée). La parenthèse de la page~70, selon laquelle le noyau contient la partie de $\operatorname{Tors}\Gamma$ première à~$p$, ne vaut donc pas en dimension relative au moins~$2$, et ne peut y tenir lieu de l'hypothèse \q{$k$ nul sur $T$}, contrairement à ce que dit l'alinéa qui précède : la formule du scindage n'est établie qu'en dimension relative~$1$. L'exemple d'Enriques lui-même n'est pas formalisé, non plus que les schémas, $\mathrm{Pic}$ et $\mathrm{NS}$ ; il est de l'édition et aucun spécialiste ne l'a vérifié (\lot{36}{4}{70}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 73 à 76, orthogonalité sur une base adique régulière\piste{36-orthogonality-regular-adic-base}]\nonverifie
Soient $X = \operatorname{Spec} A$ une base noethérienne régulière complète pour la topologie $J$-adique, $Y = V(J)$ et $U = X - Y$. Soient $G$, $G'$ des schémas en groupes commutatifs plats sur $X$ dont les restrictions $A_U$, $A'_U$ à $U$ sont des schémas abéliens, $\xi$ une correspondance divisorielle sur $A_U \times A'_U$, $H \subset G_Y$ un sous-groupe plat à torsion $\ell^\nu$ finie et $T' \subset G'_Y$ un tore. Alors $\varphi_\xi(T_\ell(\tilde H)|_U, T_\ell(\tilde T')|_U) = 0$ en tout point de $U$ : l'orthogonalité de la partie torique et de la partie de torsion finie pour l'accouplement de Weil ne demande pas un anneau de valuation discrète.
\end{theoreme*}
\end{encadre}
{\small La réduction à un anneau de valuation discrète à corps résiduel fini et l'argument des poids de Frobenius (pages 74 à 76) sont lus en grande partie à travers des mots incertains ou illisibles ; la révision du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, a lu la plupart des mots illisibles des pages~74 et~75, presque tous sous réserve, la page~76, très pâle, restant douteuse. L'équivariance galoisienne du lemme sur les corps finis est ajoutée par l'édition ; d'après la même révision, la page~74 dit pourtant, juste avant le lemme, que l'homomorphisme envisagé \q{correspond alors à un homom.\ de modules sur $\pi = \mathrm{Gal}(\bar K/K)$}, extension de $\pi_0$ par le groupe d'inertie, ligne non biffée (lecture vérifiée sur le fac-similé par le lecteur, Michel Hua, \#35, 5 décembre 2026) : l'équivariance est dans le contexte de la page, non dans l'énoncé du lemme. D'après la révision du 28 novembre 2026 sur le fac-similé, passe machine non contrôlée par un lecteur, l'énoncé de la page~73 s'arrête à $= 0$, les mots \q{en chaque pt $x \in U$} ouvrant la démonstration (\q{Il suffit de le prouver en chaque pt $x \in U$}), et la page demande $G$, $G'$ séparés, peut-être de type fini (lecture douteuse), ce que l'énoncé encadré ne reprend pas. SGA~7, IX, donne l'orthogonal exact sur un trait. Mathlib n'a pas les schémas abéliens ni l'accouplement de Weil. On se reportera aux notes de Grothendieck (\lot{36}{4}{73}).\par}

\part{Motifs}
\noindent\textit{Un seul énoncé de ce thème est démontré ici, et en partie : le décompte des pages~115 à~119 de la cote~12.} Les cotes de ce thème supposent les correspondances algébriques et une catégorie de motifs, que mathlib ne définit pas.\par\smallskip\noindent{\small Cotes rangées sous ce thème par la carte : 12, 162-6.\par}\medskip

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 115 à 119, poids et niveau d'une immersion\piste{12-immersion-level-bound}]\nonverifie
Soient $f : X \to Y$ une immersion de source régulière et $n$ la dimension de l'adhérence de $f(X)$. Les constituants de $R^i f_*\mathbb Q_\ell$ sont de poids $\leq 2\inf(i, n)$ et de niveau $\leq \inf(i, n-1)$. Le dossier tient l'énoncé sous réserve de la résolution, de la pureté et des conjectures de Weil.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 115, 117 et 119). Un constituant de poids $w$ est de niveau $\leq \nu$ quand ses valeurs propres de Frobenius sont divisibles par $q^{(w-\nu)/2}$, ou, côté Hodge, quand ses types $(p, q)$ vérifient $p, q \geq (w - \nu)/2$ ; la borne $\inf(i, n-1)$ est inférieure d'une unité au niveau $2n - i$ que permet $H^i$ d'une variété lisse de dimension~$n$ quand $i \geq n$. Les tableaux qui mènent à l'encadré sont écrits vite et surchargés, et l'énoncé repose sur l'encadré seul ; le passage des termes $E_2$ à l'aboutissement (proposition~4.2~a) de la page~112) n'est pas écrit. Les structures de Hodge et les périodes sont l'objet de la partie \q{Théorie de Hodge} (cotes~13 et~18). Mathlib n'a pas les poids des faisceaux $\ell$-adiques. On se reportera aux notes de Grothendieck (\lot{12}{6}{115}). Le décompte qui mène des bornes de la page~115 à l'encadré de la page~119 est démontré dans le dernier encadré de cette partie ; la géométrie y est une hypothèse.\par}

{\small Sur $\mathbf C$, pour une immersion ouverte $j : X \to Y$, l'édition démontre l'énoncé, sous une forme plus précise, par un argument qui n'est pas sur les feuillets et que Lean ne vérifie pas. Soient $y \notin X$, $\pi : \tilde Y \to Y$ une résolution qui est un isomorphisme au-dessus de $X$, $D = \pi^{-1}(Y - X)$ à croisements normaux simples, $F = \pi^{-1}(y)$ et $F_q = F \cap D^{(q)}$ ; alors $\dim F_0 \leq n - 1$ et $\dim F_q \leq n - q$. La suite spectrale des poids, $E_1 = H^{k-q}(F_q)(-q) \Rightarrow H^k(X \cap B_y)$ (celle de Durfee \cite{durfee1983} quand $(Y - X) \cap B_y = \{y\}$ ; dans le cas général la structure de Hodge mixte vient des modules de Hodge mixtes de Saito \cite{saito1990}, et la forme de la suite spectrale n'est pas vérifiée ici), où $B_y$ est une petite boule autour de $y$, et le théorème~8.2.4 (i), (ii) de Hodge~III \cite{deligne1974} pour les $F_q$ compacts placent les types de Hodge de $(R^i j_*\mathbf Q)_y = H^i(X \cap B_y)$ dans la boîte $p, q \in [\max(0, i - n + 1), \min(i, n)]$. On retrouve les poids de la page, et le niveau est au plus $\min(i, 2n - 1 - i) \leq \min(i, n - 1)$ pour $i \leq 2n - 1$ (au-delà, $H^i$ est nul) ; c'est l'analogue local de 8.2.4 (ii). La majoration $\inf(p, 2n - 2q - p)$ des termes $E_2^{pq}$, prise en $q = 0$, laisserait passer le niveau $n$ en $E_2^{n,0} = H^n(\pi^{-1}(y))$ ; la page écrit pour $E_2^{p0}$ la borne $\inf(p, 2n - 2 - p)$, que justifie la dimension $n - 1$ de la fibre. La borne est atteinte : le cône sur une variété projective lisse $V$ de dimension $n - 1$ telle que $h^{i,0}(V) \neq 0$ (une surface K3 pour $n = 3$) a le niveau $i$ pour $i \leq n - 1$ et le niveau $n - 1$ en $i = n$ ; pour $n = 2$ et $V$ une courbe de genre $\geq 1$, la fibre de $R^2 j_*$ au sommet est $H^1(V)(-1)$, de poids~$3$ et de niveau~$1$. Cette boîte n'a été trouvée imprimée que pour les singularités isolées, où elle découle de la semi-pureté et de la dualité (Friedman et Laza, théorème~2.6 et définition~2.7 \cite{friedmanlaza}). Pour un morphisme propre de fibres de dimension $d$, le gain d'une unité disparaît : une famille lisse de courbes a déjà un $H^1$ de niveau $1 = d$ ; la version relative que la page esquisse avec $n = d_y(f)$, suivie d'un point d'interrogation, ne peut donc pas garder $n - 1$ si $d_y(f)$ est la dimension de la fibre.\par}

\begin{encadre}
\begin{enonce}[D'après les pages 115 à 119, le décompte des poids et des niveaux\piste{12-immersion-level-bound}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder12ImmersionLevel}
Soient $n$ un entier et, pour $p, q \geq 0$, des termes $E_2^{pq}$ de poids $w_{pq}$ et de niveau $\nu_{pq}$, tels que $E_2^{pq} \neq 0$ seulement si $p + 2q \leq 2n$, et qu'alors $w_{pq} \leq p + 2q$, $\nu_{p0} \leq \inf(p, 2n - 2 - p)$ et $\nu_{pq} \leq \inf(p, 2n - 2q - p)$ pour $q \geq 1$ : ce sont les bornes de la page~115.
\begin{enumerate}
\item Tout $E_2^{pq} \neq 0$ avec $p + q = i$ est de poids $\leq 2\inf(i, n)$ et de niveau $\leq \inf(i, 2n - 1 - i) \leq \inf(i, n - 1)$ : c'est l'encadré de la page~119.
\item Pour $i \leq 2n - 1$, les deux bornes sont atteintes par celles de la page~115 ; $\inf(i, 2n - 1 - i)$ est la ligne des niveaux $0, 1, \ldots, n - 1, n - 1, \ldots, 0$ du tableau encadré de la page~119, et le poids $2n$ n'est atteint qu'en $E_2^{2(i-n), 2n-i}$, de borne de niveau~$0$.
\item La ligne de résumé de la page~115, \q{niveau $\leq \mathrm{Inf}(i, 2n - 2 - i)$}, ne suit pas de ces bornes : pour $n = 2$, $E_2^{1,1}$ vérifie $p + 2q \leq 2n$ et a la borne de niveau $\inf(1, 1) = 1$, alors que $\inf(i, 2n - 2 - i) = 0$ pour $i = 2$.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) Le poids $p + 2q = i + q$ est au plus $2i$, et au plus $2n$ par $p + 2q \leq 2n$. Pour $q = 0$, la borne de niveau est $\inf(i, 2n - 2 - i)$ ; pour $q \geq 1$, $\inf(p, 2n - 2q - p) \leq \inf(i, 2n - 1 - i)$, car $p \leq i$ et $2n - 2q - p = 2n - q - i$ (\texttt{weight\_le}, \texttt{level\_le\_sharp}, \texttt{level\_le}, \texttt{boxed}). (2) Le poids $2\inf(i, n)$ est atteint en $E_2^{0,i}$ pour $i \leq n$ et en $E_2^{2(i-n), 2n-i}$ pour $i \geq n$, le niveau en $E_2^{i,0}$ pour $i \leq n - 1$ et en $E_2^{i-1,1}$ pour $i \geq n$ (\texttt{exists\_weight\_eq}, \texttt{exists\_level\_eq}, \texttt{weight\_eq\_two\_mul}). (3) Le calcul en $n = 2$, $p = q = 1$ (\texttt{not\_summary\_bound}). Tout est de l'arithmétique des entiers naturels.

La forme générale $\inf(p, 2n - 2q - p)$, prise en $q = 0$, laisserait passer le niveau $n$ en $E_2^{n,0}$ ; c'est la borne $\inf(p, 2n - 2 - p)$ que la page écrit pour $E_2^{p0}$ qui donne $n - 1$ (\texttt{level\_zero\_general}). Pour $n \leq i < 2n$, la borne $2n - 1 - i$ est inférieure d'une unité à $2n - i$ (\texttt{level\_add\_one\_eq}). L'écart de la ligne de résumé de la page~115 ne touche pas l'énoncé, qui cite l'encadré de la page~119. Sont des hypothèses la cohomologie étale, les poids et les niveaux, la factorisation $f = h \circ g$, qui repose sur la résolution, la pureté, la suite spectrale et le passage des bornes des termes $E_2$ à l'aboutissement ; ne sont pas formalisés les minorations des poids et l'appariement colonne par colonne des tableaux des pages~117 et~119, ni les cas \q{$+\,j$ ?} et relatif de la page~119. L'énoncé encadré plus haut reste non démontré.\par}

\part{Théorie de Hodge}
\section[Cote 13 : la question du double réseau et le cas de Tate]{Cote 13 : la question du double réseau et le cas de Tate\protect\verifie[\leanblobmain]{AlgebraicGeometry/Folder13}}\label{sec:13}

\rubrique{Le feuillet} La cote 13, \emph{Groupe de Galois motivique}, est datée de 1965. Aux pages~45 à~49, Grothendieck passe en revue les foncteurs de réalisation des motifs et demande de chacun s'il est pleinement fidèle. La question centrale est celle de la page~47 : sur une extension algébrique $k$ de $\mathbf Q$, le foncteur qui envoie un motif $M$ sur sa réalisation de de Rham $T_{DR}(M)$, sa réalisation de Betti $T_B(M)$ et l'isomorphisme de comparaison $\varphi$ entre elles, sans filtration ni structure de Hodge, est-il pleinement fidèle ?

\rubrique{Contexte} C'est la forme de de Rham--Betti de ce qu'on appelle aujourd'hui la conjecture des périodes de Grothendieck (Bost et Charles 2016, §~2.2 \cite{bostcharles2016}). Elle est ouverte.

\noindent\emph{L'image à garder.} Dans $V \otimes \mathbf C$ cohabitent deux structures rationnelles : le réseau de Betti $V$, rationnel sur $\mathbf Q$, et le réseau de de Rham, rationnel sur $\overline{\mathbf Q}$. La page traduit le second dans le groupe de Galois motivique $G$ : il s'écrit $g(V_{\overline{\mathbf Q}})$ pour un élément $g \in G(\mathbf C)$, la position relative des deux réseaux. Un élément de $V$ invariant par tout $G$ est dans les deux réseaux à la fois ; la question est de savoir si ce sont les seuls. Elle s'écrit
\[
V^G \;\subset\; V \cap g(\overline V) \qquad \text{une égalité pour tout } V \,?
\]
Les rationnels communs aux deux réseaux mesurent les relations algébriques entre périodes : plus les périodes sont transcendantes, moins il y en a.

\rubrique{Énoncés} La page fait deux affirmations sans les démontrer. L'inclusion vaut toujours : la note de la lecture insiste sur son sens. Et le rang un marche : \q{s'il est de dim.\ $1$, c'est une puissance de Tate, et ça marche} (\lot{13}{3}{47}). Les deux sont démontrées ici, dans des modèles choisis par l'édition.

\begin{enonce}[Grothendieck, page 47, l'inclusion $V^G \subset V \cap g(\overline V)$]
Soient un groupe $\Gamma$ agissant sur un ensemble $M$, deux parties $B \subseteq \Lambda$ de $M$ et $g \in \Gamma$. Un élément de $B$ fixé par tout $\Gamma$ appartient à $B \cap g \cdot \Lambda$.
\end{enonce}
Ici $B$ joue le réseau de Betti $V$, $\Lambda$ l'espace $\overline V = V \otimes \overline{\mathbf Q}$ et $g \cdot \Lambda$ le réseau de de Rham. La démonstration tient en une ligne : si $x$ est fixé par tout le groupe, $g^{-1}x = x$, qui est dans $B \subseteq \Lambda$, donc $x \in g \cdot \Lambda$. Elle passe par la description de $V \cap T'(V)$ que donne la page~33 : $x$ appartient à $B \cap g \cdot \Lambda$ si et seulement si $x \in B$ et $g^{-1}x \in \Lambda$ (\texttt{mem\_inter\_smul\_iff}). Lean : \texttt{invariants\_subset\_inter\_smul}.

\begin{enonce}[Grothendieck, page 47, le cas de Tate (forme reconstituée par l'édition)]
Supposons $\pi$ transcendant. Pour tout entier $n$, les rationnels $q$ tels que $q = (2\pi i)^n \alpha$ pour un $\alpha \in \mathbf C$ algébrique sont tous les rationnels si $n = 0$, et le seul $0$ si $n \neq 0$.
\end{enonce}
\emph{Pourquoi c'est le cas de Tate.} Le motif de Tate $\mathbf Q(n)$ a pour réseau de Betti la droite $\mathbf Q \subset \mathbf C$ et pour réseau de de Rham la droite $(2\pi i)^n\, \overline{\mathbf Q}$ : sa seule période est $(2\pi i)^n$. Son groupe de Galois motivique est $\mathbf G_m$, qui agit par la puissance $n$-ième ; les invariants $V^G$ sont donc toute la droite si $n = 0$ et zéro sinon. L'énoncé dit que $V \cap g(\overline V)$, l'ensemble des rationnels qui sont aussi dans la droite de de Rham, est exactement cela : l'égalité $V^G = V \cap g(\overline V)$ vaut en rang un. Cette traduction est le modèle de l'édition ; la page n'écrit ni les deux droites ni le groupe.

\emph{Démonstration.} Pour $n = 0$, tout rationnel $q$ s'écrit $q = 1 \cdot q$, et $q$ est algébrique. Pour $n \neq 0$, supposons $q = (2\pi i)^n \alpha$ avec $q \neq 0$. Alors $\alpha \neq 0$ et $(2\pi i)^n = q\,\alpha^{-1}$ est algébrique, comme produit d'algébriques. Si une puissance entière non nulle de $z$ est algébrique, $z$ l'est : pour un exposant positif, $z$ est racine de $X^n - z^n$ au-dessus d'un corps de nombres ; pour un exposant négatif, on passe à l'inverse (\texttt{isAlgebraic\_of\_zpow}). Donc $2\pi i$ est algébrique, et $\pi = 2\pi i \cdot (2i)^{-1}$ aussi, puisque $i$ est racine de $X^2 + 1$ (\texttt{isAlgebraic\_I}). C'est contraire à l'hypothèse. Lean : \texttt{tate}.

\rubrique{La preuve en Lean} {\small La transcendance de $\pi$ (Lindemann, 1882) est une hypothèse explicite du théorème : mathlib, à la révision épinglée, a la partie analytique du théorème de Lindemann--Weierstrass et l'irrationalité de $\pi$, mais pas sa transcendance. Le reste est démontré sans hypothèse. Le cas de rang un est donc celui qui \q{marche} parce que la seule période est $(2\pi i)^n$, dont on connaît la transcendance ; dès le rang deux, pour une courbe elliptique, les périodes et quasi-périodes donnent un degré de transcendance attendu égal à~$4$ sans multiplication complexe, ce qui reste ouvert (Chudnovsky établit le cas à multiplication complexe, de degré~$2$, en 1980 : §~2~A, théorèmes~1 et~3 \cite{chudnovsky1980}). Ne sont pas formalisés : l'identification de $\mathbf Q(n)$ aux deux droites, le groupe $H$ des pages~33 et~34, que la partie \q{Théorie de Hodge} encadre plus bas, et la question générale de la page~47, qui est la conjecture des périodes. On se reportera aux notes de Grothendieck (\lot{13}{2}{33}, \lot{13}{3}{47}).\par}
\bigskip
\noindent\emph{Périodes et groupe de Galois motivique.} Les cotes~13 et~18 lisent une catégorie de motifs par ses foncteurs fibres. D'après la lecture de la cote~13, la lettre à Mumford du 1\textsuperscript{er} novembre 1965 (pages~13 à~19) construit l'espace $\mathcal J$ des structures de Hodge de groupe $G$ donné, réunion d'orbites ouvertes de $G(\mathbf R)$, qu'on appelle aujourd'hui un domaine de Mumford--Tate ; la page~16 note qu'il n'est pas en général riemannien symétrique, mais fibré au-dessus d'un tel espace en espaces homogènes projectifs complexes, donc simplement connexe. Les pages~26 à~31 posent, pour $k \subset \mathbf C$, $G = \mathrm{Aut}^\otimes(T_B)$ et le torseur $P = \mathrm{Isom}^\otimes(T_B \otimes_{\mathbf Q} k, T_{DR})$ sous $G_k$, dont l'isomorphisme de comparaison est un point complexe, la matrice des périodes : c'est le torseur des périodes, et $G$ le groupe de Galois motivique quand la catégorie est tannakienne, hypothèse que le dossier fait sans l'écrire. La cote~18 compare les réseaux de Betti entiers en plusieurs places archimédiennes. Sur le même axe, la section~\ref{sec:16} démontre les énoncés algébriques des algèbres de Hodge d'ordre~$2$, et la partie \q{Motifs} encadre la borne de poids et de niveau de la cote~12.
\noindent Pistes de l'onglet Findings pour ces cotes, hors de portée de Lean pour l'instant :
\begin{itemize}\small\setlength{\itemsep}{0pt}
\item Cote~18 : pour un motif sur $k \simeq \mathbb C$ défini sur un corps de type fini $k_0$, la comparaison des réseaux de Betti entiers en différentes places archimédiennes donne un 1-cocycle de $\mathrm{Gal}(k/k_0)$ dans $G(k)$, dont la classe ne dépend pas de la place. En détail : pour $M$ défini sur $k_0$ de type fini, $k \simeq \mathbf C$, et deux topologies archimédiennes $v$, $w$ de $k$, la comparaison des réseaux $M^{\mathbf Z}_v$, $M^{\mathbf Z}_w$ dans $\prod_{\ell \leq \infty} M(\ell)$ donne un élément de $G(\mathbb A_{\mathbf C})/G(\hat{\mathbf Z})$ dont la composante archimédienne est dans $G(k)$, et $\sigma \mapsto \varphi_{v,\infty}(\sigma)$ un $1$-cocycle de $\mathrm{Gal}(k/k_0)$ dans $G(k)$, d'où un $G$-torseur sur $k_0$ ; la lecture borne aussi par $(n-1)\dim G$ le degré de transcendance de la configuration de $n$ places. La comparaison n'est pas triviale parce que deux variétés conjuguées peuvent ne pas être homéomorphes (Serre 1964 \cite{serre1964}). La page~61 encadre la formule de cobord elle-même, $\varphi_w(\sigma) = g_\infty^{\sigma}\,\varphi_v(\sigma)\,g_\infty^{-1}$ : la révision du 4 décembre 2026 sur le fac-similé lit l'exposant $\sigma$ dans le cadre, lecture vérifiée sur le fac-similé par le lecteur, Michel Hua (\#35, 5 décembre 2026), là où la première transcription lisait une conjugaison ; la formule de l'édition est donc celle de la page. Mathlib n'a pas les motifs, les réseaux de Betti ni la cohomologie galoisienne non abélienne. L'algèbre de la formule encadrée, et elle seule, est démontrée en Lean dans l'encadré qui suit cette liste. On se reportera aux notes de Grothendieck (\lot{18}{3}{46}).\piste{18-archimedean-lattice-cocycle}
\item Cote~18, pages~35 et~37 : la page tient qu'un motif sur $\mathbf R$ de Frobenius réel trivial est engendré par les twists pairs $\mathbf Q(-2n)$. L'édition relève que c'est faux tel quel : $H^2$ de $\mathbf P^1_{\mathbf C}$ vu comme $\mathbf R$-schéma contient $\mathbf Q(-1) \otimes \varepsilon$, $\varepsilon$ le motif d'Artin de signe de $\mathbf C/\mathbf R$, où $F_\infty$ agit par $+1$. Reste vrai que $F_\infty = 1$ équivaut à la réalité des périodes ; la classe corrigée est celle des motifs engendrés par les $\mathbf Q(-n) \otimes \varepsilon^n$. On se reportera aux notes de Grothendieck (\lot{18}{2}{35}).
\end{itemize}

\begin{encadre}
\begin{enonce}[D'après les pages 56 et 61, la formule encadrée est un cobord\piste{18-archimedean-lattice-cocycle}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder18Coboundary}
Soit $A$ un groupe sur lequel un monoïde $G$ agit par automorphismes, $a \mapsto {}^\tau a$. Disons qu'une application $\varphi : G \to A$ est un cocycle si $\varphi(\tau\sigma) = {}^\tau\varphi(\sigma)\,\varphi(\tau)$, l'identité qu'écrit la page~56.
\begin{enumerate}
\item Si $\varphi$ est un cocycle, $\sigma \mapsto {}^\sigma g\,\varphi(\sigma)\,g^{-1}$ en est un pour tout $g \in A$, et \q{$\varphi'(\sigma) = {}^\sigma g\,\varphi(\sigma)\,g^{-1}$ pour un $g$} est une relation d'équivalence.
\item $\varphi$ est un cocycle si et seulement si $\psi = \varphi^{-1}$ vérifie l'identité usuelle $\psi(\tau\sigma) = \psi(\tau)\,{}^\tau\psi(\sigma)$, et la formule de~(1) devient pour $\psi$ le cobord usuel $g\,\psi(\sigma)\,({}^\sigma g)^{-1}$.
\item La conjugaison $\sigma \mapsto g\,\varphi(\sigma)\,g^{-1}$ ne conserve pas les cocycles en général, et la formule de~(1) ne conserve pas l'identité usuelle : $\mathfrak S_4$ agissant sur lui-même par conjugaison. Les deux formules coïncident quand $g$ est fixe par~$G$.
\item Si un groupe $E$ agit sur un ensemble, $L_w = g L_v$ et $\dot\sigma L_v = s L_v$, alors $\dot\sigma L_w = (\dot\sigma g \dot\sigma^{-1})\,s\,g^{-1} L_w$.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) ${}^{\tau\sigma} g\,{}^\tau\varphi(\sigma)\,\varphi(\tau)\,g^{-1} = {}^\tau\bigl({}^\sigma g\,\varphi(\sigma)\,g^{-1}\bigr)\cdot{}^\tau g\,\varphi(\tau)\,g^{-1}$ (\texttt{isCocycle\_coboundary}) ; la relation est réflexive par $g = 1$, symétrique par $g^{-1}$, transitive par le produit $g'g$ (\texttt{cohomologous\_equivalence}). (2) On inverse les deux membres (\texttt{isCocycle\_iff\_inv}, \texttt{inv\_coboundary}). (3) Avec $g = h = (2\,3)$, $\varphi(\sigma) = {}^\sigma h\,h^{-1}$, $\tau = (1\,2)$ et $\sigma = (0\,1\,2)$ pour la première assertion, $\varphi = 1$ et les mêmes $g$, $\tau$, $\sigma$ pour la seconde (\texttt{not\_isCocycle\_conj}, \texttt{not\_isCocycleStd\_coboundary}, \texttt{coboundary\_eq\_conj}). (4) $\dot\sigma g L_v = (\dot\sigma g \dot\sigma^{-1})\,\dot\sigma L_v$ (\texttt{smul\_eq\_of\_lattice}).

Ajouté le 5 décembre 2026. $A$ et $G$ tiennent lieu de $G(k)$ et de $\mathrm{Gal}(k/k_0)$ ; (4) est le calcul de la page~61, $\sigma'_\infty = \dot\sigma_\infty g_\infty \dot\sigma_\infty^{-1} \sigma_\infty g_\infty^{-1}$, avec $s = \varphi_v(\sigma)$ et ${}^\sigma g = \dot\sigma g \dot\sigma^{-1}$. La formule encadrée de la page~61, lue avec l'exposant $\sigma$ dans le cadre (révision du 4 décembre 2026 sur le fac-similé, vérifiée sur le fac-similé par le lecteur, Michel Hua, \#35), est donc un cobord pour la convention de la page~56, et non pour la convention usuelle, à laquelle la page passe par $\psi_v = \varphi_v^{-1}$ ; la conjugaison que lisait la première transcription n'en est pas un. Sont des hypothèses que $\varphi_v$ vérifie l'identité (\q{On vérifie aussitôt}, page~56) et que $g_\infty$ existe ($v$ et $w$ $M$-équivalentes, page~61). Ne sont pas formalisés les motifs, les réseaux de Betti et leur comparaison adélique, l'appartenance de la composante archimédienne à $G(k)$, le $G$-torseur sur $k_0$ ni la borne $(n-1)\dim G$ (\lot{18}{3}{56}, \lot{18}{4}{61}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 33 et 34, invariants d'un double réseau\piste{13-double-lattice-invariants}]\nonverifie
Soient une catégorie tensorielle munie d'un foncteur fibre $T$ sur $k$, d'un foncteur fibre $T'$ sur une extension $K$ et d'un $\otimes$-isomorphisme $\varphi$ entre eux sur une extension commune $L$. Les éléments de $V$ qui sont dans la $K$-structure $T'(V)$ sont exactement les invariants $V^H$ du sous-groupe $k$-algébrique $H$ de $G = \mathrm{Aut}^\otimes(T)$ engendré par l'adhérence de l'image dans $G$ de l'image fermée $R \subset G_K$ de $\operatorname{Spec}(L \otimes_K L) \to P \times_K P \to G_K$, $(s, u) \mapsto s^{-1}u$, sans point base sur le torseur $P = \mathrm{Isom}^\otimes(T_K, T')$.
\end{theoreme*}
\end{encadre}
Le sous-groupe $H$ se lit sur la suite de flèches
\[
\begin{tikzcd}
\operatorname{Spec}(L \otimes_K L) \arrow[r] & P \times_K P \arrow[r, "{(s, u) \mapsto s^{-1}u}"] & G_K \arrow[r] & G ,
\end{tikzcd}
\]
où $R$ est l'image fermée du composé des deux premières et $H$ le sous-groupe de $G$ engendré par $S = \overline{p(R_K)}$, adhérence de l'image de~$R$. La page écrit $P \times_{\operatorname{Spec} K} P$ et la barre sur $p(R_K)$ ; c'est la lecture de la révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, la première transcription ayant $P \times_{\operatorname{Spec} k} P$ et $S = p(R_K)$. L'adhérence ne change pas $H$ comme sous-groupe fermé.

{\small Les feuillets en esquissent une démonstration incomplète (pages 33 et 34). La lecture écrit $T_K \times T_K$ où la page a $T_k \times T_k$. Pour $k = \mathbf Q$, $T = T_B$, $T' = T_{DR}$ et $K = L = \overline{\mathbf Q}$, $P$ est le torseur des périodes, et le cas correspondant est publié : le torseur des périodes $\Omega_M$ de Bost et Charles (2016, définition~2.3 \cite{bostcharles2016}) est le torseur engendré par l'adhérence de Zariski du point des périodes dans $\mathrm{Iso}(M_{dR}, M_B \otimes \overline{\mathbf Q})$, contenu dans le torseur tannakien découpé par les classes de Grothendieck (lemme~2.5) ; Kreutz, Shen et Vial (prépublication \cite{kreutzshenvial}, proposition~3.1) montrent que, sur $\overline{\mathbf Q}$, $\Omega_M$ est le torseur de de Rham--Betti de $M$, dont le groupe a pour invariants les classes de de Rham--Betti, et que l'égalité tombe pour un corps de définition $K \neq \overline{\mathbf Q}$ (remarque~3.2). La forme de la page, pour une tour $k \subset K \subset L$ quelconque et une catégorie tensorielle quelconque, avec les invariants pris dans $V$ lui-même, n'a pas été trouvée dans les sources lues.

Le corollaire de la page~34, \q{pleinement fidèle si et seulement si $V^H = V^G$ pour tout $V$} (la page écrit \q{pl.\ fid.}, d'après la même révision ; la première transcription lisait \q{fid.\ plat}), dit que $H$ est un sous-groupe épimorphique de $G$ au sens de Bien et Borel (1992) \cite{bienborel1992}, et non que $H = G$ : un sous-groupe parabolique vérifie déjà $V^H = V^G$ pour toute représentation. Cette remarque est de l'édition.

La question des pages~47 et~48, si $M \mapsto (T_{DR}(M), T_B(M), \varphi)$, sans filtration ni structure de Hodge, est pleinement fidèle sur une extension algébrique de $\mathbf Q$, réduite par la page à $\overline{\mathbf Q}$, est la pleine fidélité de la réalisation de de Rham--Betti (Kreutz, Shen et Vial, conjecture~4.1 \cite{kreutzshenvial}). Elle est démontrée pour les variétés abéliennes : c'est le théorème~5.4 de Kreutz, Shen et Vial, qu'ils attribuent à André, Bost et Wüstholz. Bost et Charles énoncent la conjecture des périodes de Grothendieck sous une autre forme : l'isomorphisme de comparaison est Zariski-dense dans le torseur des périodes motiviques. On ne sait pas si les deux formes sont équivalentes. En admettant les conjectures standard, la leur entraîne la pleine fidélité (Bost et Charles 2016, conjecture~2.12 et proposition~2.13 \cite{bostcharles2016}). La forme $V^G = V \cap g(\overline V)$ de la page~48, qui identifie le groupe au $H$ des pages~33 et~34, est de la lecture. Mathlib n'a pas les catégories tannakiennes ni les torseurs de foncteurs fibres. On se reportera aux notes de Grothendieck (\lot{13}{2}{33}, \lot{13}{3}{47}).\par}

\noindent\emph{Le cas elliptique, énoncé en Lean.} La page~12 de la cote~18 demande, pour une courbe elliptique sur $\overline{\mathbf Q}$, si le corps engendré par le point de comparaison est de degré de transcendance~$4$ ou seulement~$2$ (\lot{18}{1}{12}). Le fichier \href{\leanblobmain/AlgebraicGeometry/Folder18.lean}{\texttt{Grothendieck/AlgebraicGeometry/Folder18.lean}} énonce, sans la démontrer, la réponse attendue, qui est le cas elliptique de la conjecture des périodes (Bost et Charles 2016, conjecture~2.12 \cite{bostcharles2016}). Pour un réseau d'invariants $g_2$, $g_3$ algébriques et sans multiplication complexe, les périodes $\omega_1$, $\omega_2$ et les quasi-périodes $\eta_i = 2\zeta(\omega_i/2)$ seraient algébriquement indépendantes sur $\mathbf Q$ (\texttt{EllipticPeriodConjecture}). La fonction $\zeta$ y est définie par sa série, comme mathlib définit $\wp$, sans que soient démontrées sa convergence ni la relation $\zeta' = -\wp$. Avec multiplication complexe, le degré vaut~$2$ (Chudnovsky 1980, §~2~A, théorèmes~1 et~3 \cite{chudnovsky1980}) ; sans, la question reste ouverte. L'énoncé est une proposition et non un axiome, de sorte qu'aucune preuve n'en dépend.

\part{Cohomologie étale et $\ell$-adique}
\domainevide{Les cotes de ce thème supposent le site étale d'un schéma et sa cohomologie, que mathlib ne contient pas.}{31, 33, 60}
\begin{encadre}
\begin{exemple*}[Grothendieck, pages 38 à 58, moyenne sur l'inertie et dualité\piste{60-inertia-average-duality}]\nonverifie
Soit $E_\eta$ un faisceau $\ell$-adique au point générique d'une courbe sur $\mathbf F_p$. En remplaçant chaque fibre ramifiée $E^{I_x}$ par la moyenne de $E$ sur l'inertie modulo un sous-groupe ouvert qui agit de façon unipotente, on obtient un faisceau virtuel $E_\eta^\natural$ dont la fonction $L$ est additive et locale en $(E, x)$. Son dual de Verdier est $\check E_\eta^\natural(1)[2]$ augmenté des termes locaux $\mu_x(E) = \alpha_x(E_\eta)^\vee - \alpha_x(\check E_\eta)(1)$ ; la page~52 demande si $\delta^\natural(E_\eta)^2 = q^{\chi^\natural(E_\eta)}$ pour $E_\eta$ autodual de poids~$\rho$.
\end{exemple*}
\end{encadre}
{\small En termes actuels, la fibre moyennée $E^{\natural(x)}$ est l'espace des invariants de l'inertie dans la représentation de Weil--Deligne de $E$ restreinte au groupe de décomposition en $x$, l'opérateur de monodromie $N$ étant oublié, c'est-à-dire dans sa semi-simplifiée ; cette traduction est de la lecture. La lecture montre aussi, par le théorème de monodromie $\ell$-adique que la page suppose sans le nommer, que $\mu_x(E) = 0$ pour tout $E_\eta$ : les termes correctifs de la page s'annulent, et la question de la page~52 reçoit la réponse oui. Cet argument est de l'édition et n'est pas vérifié en Lean ; l'équation fonctionnelle de la fonction $L$ ainsi formée n'a pas été cherchée dans la littérature sur les constantes locales. Les connexions et la monodromie en caractéristique~$0$ sont l'objet de la section~\ref{sec:93} (connexions projectives) et des énoncés de la cote~162-5 (partie \q{Catégories et foncteurs}). Mathlib n'a pas les faisceaux $\ell$-adiques, leurs fonctions $L$ ni la dualité de Verdier. On se reportera aux notes de Grothendieck (\lot{60}{2}{38}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 64 à 70, majoration de la dimension cohomologique ; voir M.~Artin, SGA~4, exposé~X, théorème~4.1 (1973)\pisteresolue{31-phi-specialisation-criterion}]\nonverifie
Soit $\varphi$ une fonction sur les points d'un schéma noethérien $X$ telle que $\varphi(x) \geq \mathrm{cd}_\ell(k(x))$ en tout point et $\varphi(y) < \varphi(x) - \mathrm{cd}_\ell(\mathcal O_{X,\bar y} \otimes k(x))$ pour toute spécialisation stricte $y$ de~$x$. Alors $H^i(X, F) = 0$ pour tout faisceau de $\ell$-torsion $F$ et tout $i$ supérieur au supremum de $\varphi$ sur le support de~$F$.
\end{theoreme*}
\end{encadre}
\begin{demopage}[pages 64 à 67]
Le résultat est publié par M.~Artin dans SGA~4, exposé~X, théorème~4.1 (1973) \cite{sga4-3} ; l'inventaire date la cote [1963--1973]. Par récurrence noethérienne sur $X$ (p.~66), une suite de composition par des faisceaux élémentaires (p.~64) ramène au cas $F = g_*(G)$, $g : \operatorname{Spec} k(x) \to X$, $G$ fini, où $\varphi(F) = \varphi(x)$ ; la prose de cette réduction est en grande partie illisible. La suite spectrale de Leray de $g$ et la fibre $(R^q g_*G)_{\bar y} = H^q(\mathcal O_{X,\bar y} \otimes k(x), G)$ donnent, par l'hypothèse sur les spécialisations, l'estimation encadrée $\varphi(R^q g_*G) \leq \varphi(x) - q$, et pour $q > 0$ l'hypothèse de récurrence tue $H^p(X, R^q g_*G)$ (p.~67). La page conclut sur un croquis du plan $(p, q)$, sans écrire le dernier pas.
\end{demopage}

\begin{encadre}
\begin{conjecture*}[Grothendieck, page 84, dimension cohomologique et degré d'imperfection\piste{31-imperfection-bound-conjectures}]
En la caractéristique résiduelle $\ell$, la borne de la dimension cohomologique d'un schéma affine est gouvernée par le degré d'imperfection $\nu(k)$, défini par $\ell^{\nu(k)} = [k : k^\ell]$, plutôt que par la dimension : $\mathrm{cd}_\ell(X) \leq \sup(\mathrm{cd}_\ell\, k(x), \nu(V(\ell)) + 3)$, et $\mathrm{cd}_\ell(U) \leq \dim A + \nu(k) + \mathrm{cd}_\ell(k)$ pour $U$ ouvert du spectre d'un anneau local hensélien intègre $A$ de caractéristique résiduelle $\ell$ dont le corps des fractions est de caractéristique~$0$.
\end{conjecture*}
\end{encadre}
{\small La seconde borne tient, sous une forme plus précise, pour $A$ hensélien, excellent et intègre, de corps résiduel de caractéristique~$\ell$ et de corps des fractions de caractéristique nulle, et $U$ ouvert affine non vide de $\operatorname{Spec} A[1/\ell]$ : Gabber et Orgogozo (2008, théorème~6.1) \cite{gabberorgogozo2008} montrent $\mathrm{cd}_\ell(U) = \dim A + \dim_\ell(k)$, où $\dim_\ell$ est la $\ell$-dimension de Kato, et $\dim_\ell(k) \leq \nu(k) + \mathrm{cd}_\ell(k)$ découle de leur définition~1.1 ; la page porte \q{un ouvert affine}, où \q{un} et \q{affine} sont tous deux douteux (lecture de la révision du 24 novembre 2026 sur le fac-similé, passage machine non relu par un lecteur), et rien n'est connu ici pour un $U$ qui rencontre $V(\ell)$. Le rôle de $[k : k^\ell]$ est annoncé, sans borne, dans SGA~4, exposé~X, §~3.0 \cite{sga4-3}. La première borne, $\sup(\mathrm{cd}_\ell\, k(x), \nu(V(\ell)) + 3)$, n'a été trouvée dans aucune source lue. Les résultats les plus proches sont locaux ou relatifs : Mathew (2021, démonstration de la proposition~4.5) \cite{mathew2021} obtient la même forme, $\mathrm{cd}_\ell \leq d + 1$ pour les ouverts affines de $\operatorname{Spec} R[1/\ell]$ quand $\dim R_{\mathfrak p} + \log_\ell [\kappa(\mathfrak p) : \kappa(\mathfrak p)^\ell] \leq d$ le long de $V(\ell)$, mais pour $R$ intègre, normal et excellent, hensélien le long d'un idéal contenant~$\ell$ ; Gabber et Zavyalov (2026, théorème~1.7) \cite{gabberzavyalov2026} traitent les algèbres affinoïdes, où $\ell$ est inversible. Les bornes globales imprimées sont plus grossières : SGA~4 donne $\mathrm{cd}_\ell X \leq 2 \dim X + 1$ pour $X$ de type fini sur $\mathbf Z$ (exposé~X, 6.2 \cite{sga4-3}), et Clausen et Mathew $\mathrm{cd}_\ell(X) \leq \dim X + \sup_x \mathrm{cd}_\ell\, k(x)$ pour $X$ qcqs de dimension de Krull finie (corollaire~3.29 \cite{clausenmathew2021}), plus grossière d'un $\dim X$. Le $+2$ de la proposition~5.4.5 de Gabber et Orgogozo porte sur $\dim_\ell(k)$, qui vaut $\nu(k)$ ou $\nu(k) + 1$, et ne se compare pas au $+3$ de la page. La constante $3$ paraît être la bonne : pour $\operatorname{Spec}\mathbf Z$ et $\ell$ impair, $\nu(V(\ell)) = 0$ et $\mathrm{cd}_\ell\,\mathbf Q = 2$, tandis que $\mathrm{cd}_\ell(\operatorname{Spec}\mathbf Z) = 3$ (SGA~4, exposé~X, 6.1 \cite{sga4-3} ; la dualité d'Artin--Verdier donne $H^3(\operatorname{Spec}\mathbf Z, j_!\mu_\ell) \simeq \mathbf Z/\ell$, Milne, II.3.2 et 3.3 \cite{milne2006}) ; la comparaison avec la constante de la page est de l'édition. Mathlib n'a pas la dimension cohomologique étale. On se reportera aux notes de Grothendieck (\lot{31}{5}{84}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 22, minoration de la dimension cohomologique\piste{31-local-ring-cd-lower-bound}]\nonverifie
Soit $A$ un anneau local noethérien intègre, de corps des fractions $K$ et de corps résiduel $k$. Pour tout premier $r$, $\mathrm{cd}_r(K) \geq \mathrm{cd}_r(k) + \dim A$, sauf peut-être si $r$ est la caractéristique de $K$, ou si $r = 2$ et qu'un point $x$ de $\operatorname{Spec} A$ a un corps résiduel ordonnable avec $\mathrm{cd}_2\, k(x)(\sqrt{-1})$ fini ; la seconde exception disparaît quand $A$ est régulier.
\end{theoreme*}
\end{encadre}
{\small Quand $r$ est inversible dans $A$, l'inégalité est le corollaire~2.4 de SGA~4, exposé~X \cite{sga4-3}, avec l'exception plus grossière \q{un corps résiduel ordonnable} ; l'exemple de la marge, $\mathbf R[X,Y]/(X^2+Y^2)$ à l'origine, est celui qui suit le théorème~2.3 du même exposé ; quand $r$ est la caractéristique résiduelle et $K$ de caractéristique nulle, elle suit, pour $A$ excellent hensélien, du §~3 de Gabber et Orgogozo (2008) \cite{gabberorgogozo2008}. L'exception plus fine de la page et sa disparition pour $A$ régulier n'ont pas été trouvées ; le livre de Scheiderer \cite{scheiderer1994}, qui traite la dimension cohomologique en présence d'ordres, reste à lire ; la marge demande si la restriction est essentielle. Mathlib n'a pas la dimension cohomologique galoisienne. On se reportera aux notes de Grothendieck (\lot{31}{2}{22}).\par}

\part{Groupes $p$-divisibles et groupes formels}
\domainevide{Les cotes de ce thème supposent les groupes de Barsotti--Tate et la théorie de Dieudonné, absents de mathlib.}{129}

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 95, annulation de $\mathrm{Ext}^2$\piste{129-ext2-vanishing-p-odd}]\nonverifie
Si $2$ est inversible, le faisceau $\mathrm{Ext}^2_{\mathbf Z}(G, M)$ est nul pour tout schéma en groupes commutatif fini localement libre $G$ et tout module quasi-cohérent $M$, ce qui simplifie la théorie des déformations des groupes de Barsotti--Tate pour $p \neq 2$.
\end{theoreme*}
\end{encadre}
{\small Breen démontre en 1975 que $\mathcal Ext^i(G, H) = 0$ pour $1 < i < 2p - 2$, $G$ fini et plat, $H$ commutatif lisse quasi-projectif, quand les caractéristiques résiduelles sont au moins $p$ et que la multiplication par tout premier $q < p$ est un automorphisme de $G$ ; il note aussi que $\mathcal Ext^{2p-2}(\alpha_p, H) \neq 0$ en caractéristique $p$ pour $H = \mathbf G_a, \mathbf G_m$ \cite{breen1975}. Avec $p = 3$, cela donne l'énoncé de la page pour des coefficients lisses, en particulier les fibrés vectoriels, dès que $2$ est inversible ; avec $p = 2$, $\mathcal Ext^2(\alpha_2, \mathbf G_a) \neq 0$, ce qui va dans le sens de la lecture \q{si 2 inv.}, que la révision du 24 novembre 2026 sur le fac-similé, passage machine non relu par un lecteur, ne donne plus pour incertaine. Le cas d'un module quasi-cohérent quelconque se ramène, par un argument propre à l'édition (28 novembre 2026), au théorème de Breen sur les corps résiduels ; la nullité étale de Breen entraîne la nullité fppf. Mathlib n'a pas les Ext de schémas en groupes finis localement libres. On se reportera aux notes de Grothendieck (\lot{129}{5}{95}).\par}

\part{Algèbre universelle et théories}
\section[Cote 161-2 : monadicité, caractérisation de Gabriel--Ulmer]{Cote 161-2 : monadicité, caractérisation de Gabriel--Ulmer\protect\verifie{CategoryTheory/Folder161_2}}\label{sec:161-2}

\rubrique{Le feuillet} La cote 161-2, \emph{Algèbre universelle [ou catégories] : notes manuscrites (s.d.)}, cent onze pages que l'inventaire date \q{[vers 1963-1973]}, cherche ce qu'est une espèce de structure algébrique dans une catégorie et comment les modèles déterminent la théorie. Deux feuilles de travail, pages~33 et~34, notent le critère de reconnaissance d'un foncteur \q{tripleable}, avec trois noms que la transcription lit avec doute, \q{Beck, Barr, Linton} (\lot{161-2}{2}{33}), puis le critère de descente pour un morphisme de topos, conclu par \q{$B_\pi \xrightarrow{\ \simeq\ } B$ (th)} (\lot{161-2}{2}{34}). La page~60 énonce un corollaire sur les catégories cocomplètes, \q{Ce sont ces $E$ qu'il faudrait appeler « accessibles »} (\lot{161-2}{3}{60}), que la page~61 démontre (\lot{161-2}{4}{61}). La page~77 établit, pour les théories définies par limites finies, le lemme $\mathrm{Ind}(\Sigma) \simeq S$ (\lot{161-2}{4}{77}).

\rubrique{Conventions} Les notations de la section~\ref{sec:19} valent ici : pour une adjonction $f \dashv g$, $f : A \to B$, $h : A \to \varphi\text{-}\mathbf{Coalg}$ est le foncteur de comparaison vers les coalgèbres de $\varphi = fg$ ; dualement, pour $F \dashv U$, $U : A \to B$, le foncteur de comparaison va de $A$ dans les algèbres de la monade $\mathbb T = UF$. Une double flèche est \emph{réflexive} si ses deux flèches ont une section commune, \emph{coréflexive} si elles ont une rétraction commune.

\rubrique{Énoncés}

\begin{enonce}[Théorème de monadicité, page 33 ; théorème de Beck]
Un foncteur $U : A \to B$ admettant un adjoint à gauche $F$ est monadique ($A \simeq \mathrm{Alg}(\mathbb T)$, $\mathbb T = UF$) si $U$ est conservatif et si $A$ a et $U$ préserve les coégalisateurs des paires réflexives.
\end{enonce}

\begin{lemme}\label{lem:161-2-grossier}
Soit $f \dashv g$ une adjonction, $f : A \to B$. Si $f$ est conservatif, si $A$ a les noyaux des doubles flèches coréflexives et si $f$ y commute, le foncteur de comparaison $h$ est une équivalence.
\end{lemme}

\begin{proof}
Pour toute coalgèbre $(X, a)$, la double flèche $(\eta_{gX}, g(a))$ est coréflexive (lemme~\ref{lem:19-paire}) ; elle a donc un noyau, auquel $f$ commute. Le lemme~\ref{lem:19-comp}\,(3) conclut. C'est le dual du théorème de monadicité « grossier » de Beck (Mac~Lane 1998, §~VI.7 \cite{maclane1998}).
\end{proof}

\begin{proof}[Démonstration du théorème de monadicité]
C'est l'énoncé dual. Le foncteur $U^\circ : A^\circ \to B^\circ$ est adjoint à gauche de $F^\circ$ ; la monade $UF$ sur $B$ devient la comonade $U^\circ F^\circ$ sur $B^\circ$, dont les coalgèbres sont les opposées des $\mathbb T$-algèbres, et le foncteur de comparaison devient celui du lemme~\ref{lem:161-2-grossier}. Les coégalisateurs de paires réflexives de $A$ sont les noyaux de paires coréflexives de $A^\circ$, et $U^\circ$ est conservatif. Le lemme~\ref{lem:161-2-grossier} s'applique.
\end{proof}

Le diagramme place au-dessus de $B$ le foncteur de comparaison $K$, $KX = (UX, U\varepsilon_X)$ où $\varepsilon$ est la coünité de $F \dashv U$ ; le théorème dit quand $K$ est une équivalence.
\[
\begin{tikzcd}[column sep=large]
A \arrow[r, "K"] \arrow[d, shift right=1ex, "U"'] & \mathrm{Alg}(\mathbb T) \arrow[dl, "\text{oubli}"] \\
B \arrow[u, shift right=1ex, "F"'] &
\end{tikzcd}
\qquad \mathbb T = UF, \quad \text{oubli} \circ K = U.
\]

\begin{definition}
Soient $E$ une catégorie localement petite et $\kappa$ un cardinal régulier. Un objet $X$ de $E$ est \emph{$\kappa$-présentable} si $\operatorname{Hom}_E(X, -)$ commute aux limites inductives $\kappa$-filtrantes, et \emph{présentable} s'il l'est pour un $\kappa$ ; c'est l'\q{accessible} de la page. Une sous-catégorie pleine $\mathcal C$ de $E$ est \emph{dense} si, pour tout $X$, la flèche canonique $\varinjlim_{\mathcal C_{/X}} Y \to X$ est un isomorphisme ; c'est la condition~a) par laquelle la page~56 définit une sous-catégorie \q{strictement génératrice}. La catégorie $E$ est \emph{localement présentable} si elle est cocomplète et s'il existe un cardinal régulier $\kappa$ et un petit ensemble d'objets $\kappa$-présentables dont tout objet est limite inductive $\kappa$-filtrante ; c'est le sens de \q{$E$ est équivalente à un $\mathrm{Ind}_\pi(\mathcal C)$, $\mathcal C$ petite}.
\end{definition}

\begin{enonce}[Corollaire, pages 60 et 61 ; théorème de Gabriel--Ulmer]
Une catégorie localement petite et cocomplète $E$ est localement présentable si et seulement si elle admet une petite sous-catégorie pleine dense formée d'objets présentables.
\end{enonce}

\begin{proof}
Supposons $E$ localement $\kappa$-présentable. La sous-catégorie pleine $P$ des objets $\kappa$-présentables est essentiellement petite et dense : c'est classique (Gabriel et Ulmer \cite{gabrielulmer1971} ; Adámek et Rosický \cite{adamekrosicky1994}). Soit $Q \subseteq P$ une petite sous-catégorie pleine contenant un représentant de chaque classe d'isomorphisme ; l'inclusion $Q \to P$ est une équivalence, et le composé d'une équivalence et d'un foncteur dense est dense, donc $Q$ est dense dans $E$. Ses objets sont $\kappa$-présentables, donc présentables.

Réciproquement, soit $P$ une petite sous-catégorie pleine dense dont chaque objet $X$ est $\kappa_X$-présentable pour un cardinal régulier $\kappa_X$. Comme $P$ est petite, la famille des $\kappa_X$ est majorée par un cardinal $c$. Soit $\kappa_0$ le successeur de $\max(c, \aleph_0)$ ; c'est un cardinal régulier, comme tout successeur d'un cardinal infini. Toute limite inductive $\kappa_0$-filtrante étant $\kappa_X$-filtrante, chaque $X \in P$ est $\kappa_0$-présentable. Une sous-catégorie dense est fortement génératrice (classique). Or une catégorie cocomplète qui admet un petit ensemble fortement générateur d'objets $\kappa_0$-présentables est localement $\kappa_0$-présentable : c'est le théorème~1.20 d'Adámek et Rosický \cite{adamekrosicky1994}. Donc $E$ est localement présentable.
\end{proof}

\begin{enonce}[Lemme, page 77]
Soient $R$ une petite catégorie à limites finies, $S = \underline{\mathrm{Hom}}_{\mathrm{lex}}(R, \mathrm{Ens})$ et $\Sigma \simeq R^\circ \subset S$ la sous-catégorie pleine des structures représentables. Le foncteur d'inclusion $\Sigma \to S$ induit une équivalence $\mathrm{Ind}(\Sigma) \simeq S$.
\end{enonce}

\begin{proof}
On identifie $S$ aux préfaisceaux $X : \Sigma^\circ \to \mathrm{Ens}$ exacts à gauche, la catégorie $\Sigma = R^\circ$ ayant les limites inductives finies, et $\mathrm{Ind}(\Sigma)$ à la sous-catégorie pleine des préfaisceaux sur $\Sigma$ qui sont limites inductives filtrantes de représentables. Il suffit de montrer que ces deux sous-catégories pleines ont les mêmes objets. Un représentable est exact à gauche, et les limites inductives filtrantes commutent aux limites projectives finies dans $\mathrm{Ens}$ ; tout ind-objet est donc exact à gauche. Réciproquement, soit $X$ exact à gauche. Tout préfaisceau est la limite inductive des représentables sur sa catégorie des éléments $\Sigma_{/X}$, et celle-ci est filtrante : elle est non vide, car $X$ envoie l'objet initial de $\Sigma$ sur un point ; deux éléments $x \in X(a)$, $y \in X(b)$ proviennent de $X(a \sqcup b) = X(a) \times X(b)$ ; deux flèches $u, v : (a, x) \rightrightarrows (b, y)$ sont égalisées par la flèche vers le coégalisateur $c$ de $u, v$, puisque $X(c)$ est le noyau de $X(u), X(v) : X(b) \rightrightarrows X(a)$, qui contient $y$. C'est le fait classique que les ind-objets d'une petite catégorie à limites inductives finies sont ses préfaisceaux exacts à gauche (Grothendieck et Verdier, SGA~4, exposé~I, §~8 \cite{sga4-1}), que la preuve vérifiée invoque.
\end{proof}

\begin{remarque}
Le corollaire est le théorème de caractérisation des catégories localement présentables de Gabriel et Ulmer, publié en 1971 \cite{gabrielulmer1971}, dans l'intervalle où l'inventaire date la cote. Il est démontré ici pour la notion moderne ; le $\mathrm{Ind}_\pi(\mathcal C)$ de SGA~4 que la page emploie n'est pas formalisé. Le lemme de la page~77 est le cas des limites finies de la dualité de Gabriel--Ulmer.
\end{remarque}

\begin{remarque}
Les deux feuilles de travail des pages~33 et~34 se lisent ensemble : le lemme~\ref{lem:161-2-grossier}, appliqué à l'image inverse $u^*$ d'un morphisme de topos surjectif, conservative et exacte à gauche, présente le topos de base comme catégorie de coalgèbres de $u^*u_*$ (voir la dernière remarque de la section~\ref{sec:19}) ; c'est une lecture possible du critère de descente de la page~34, que la transcription ne permet pas de reconstituer. Les énoncés encadrés ci-dessous portent sur la logique des topos classifiants : une théorie géométrique a un topos classifiant, ses sous-topos correspondent à ses quotients, et la cohérence du topos traduit la finitude des axiomes. Les sous-catégories réflexives de la section~\ref{sec:161-1} en sont le cadre : un sous-topos est une sous-catégorie réflexive à réflecteur exact à gauche.
\end{remarque}

\rubrique{Non démontré ici} L'adjonction entre théories de Lawvere et monades (page~33) ; le théorème de la page~54 et le corollaire de la page~55 ; le lemme de la page~59, sur $\mathrm{Ind}_\pi$ et les filtrations cardinales ; le corollaire de la page~77 ; la liste de la page~56 ; la $\Delta$-enveloppe (pages~3 à~31) ; les topos classifiants (pages~17 à~24 et~36 à~52), sauf la page~42, le cœur ordinal du lemme de recollement de la page~48 et un lemme de recollement de morphismes qui sert aux pages~41 à~43 (encadrés ci-dessous) ; les pages~62 à~76 et~78 à~111, dont le corps universel (pages~92 à~95), dont une forme est dans le même encadré.

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 39, 41 et 42, deux topos classifiants non cohérents\piste{161-2-irreducible-and-zero-dimensional-not-coherent}]\nonverifie
Les sous-topos classifiants des anneaux à spectre irréductible (nilradical premier) et des anneaux à spectre de dimension zéro ne sont pas cohérents : les topologies qui les présentent sur les schémas affines de type fini sur $\mathbf Z$ ne sont pas quasi-compactes, bien que chacun soit un sous-topos du topos classifiant cohérent des anneaux. La page demande s'ils ont assez de points.
\end{theoreme*}
\end{encadre}
{\small La page l'affirme sans argument. Lean démontre la partie du premier ordre : ni les anneaux à nilradical premier, ni ceux de dimension de Krull $\leq 0$, ni ceux de dimension~$0$ ne sont exactement les modèles, parmi les anneaux commutatifs, d'une théorie du premier ordre dans le langage des anneaux. Les anneaux finis $D_n = \{(a, b) \in (\mathbf Z/2^{n+1})^2 \mid a \equiv b \bmod 2\}$ ont un nilradical premier, maximal, et sont de dimension~$0$ ; dans leur ultraproduit suivant un ultrafiltre non principal, les classes $X$, $Y$ des suites $(2, 0)$ et $(0, 2)$ vérifient $XY = 0$ sans être nilpotentes, et $X$ est dans le radical de Jacobson sans être nilpotent ; le théorème de Łoś conclut. Une théorie cohérente étant du premier ordre, aucun quotient cohérent de la théorie des anneaux n'a ces modèles ensemblistes. Voir \texttt{not\_isAxiomatizable\_nilradical\_isPrime}, \texttt{not\_isAxiomatizable\_krullDimLE\_zero} et \texttt{not\_isAxiomatizable\_ringKrullDim\_eq\_zero} dans \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/OpenProblems/TopoiStacksNoncoh.lean}{\texttt{OpenProblems/TopoiStacksNoncoh.\allowbreak{}lean}}. La non-cohérence des topos classifiants pour toute présentation et la question des points ne sont pas formalisées, mathlib n'ayant ni théories géométriques ni topos classifiants ; c'est le problème \texttt{p:noncoh} de l'article des problèmes ouverts. La question des points a une réponse, de l'édition : les deux théories sont géométriques et dénombrables, leurs topos classifiants sont des topos de faisceaux sur des sites syntaxiques dénombrables à limites finies, pour des topologies engendrées par une famille dénombrable de cribles, et ils ont assez de points par le théorème de Makkai et Reyes (\emph{First Order Categorical Logic}, LNM~611, 1977, théorème~6.2.4) ; de même pour toute intersection dénombrable des sous-topos de la liste.\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 47 à 49, anneaux de caractéristique définie\piste{161-2-definite-characteristic-join-of-subtopoi}]\nonverifie
Les anneaux localement de caractéristique $p$ pour un nombre premier $p$ ou de caractéristique~$0$ sont classifiés par un sous-topos du topos classifiant des anneaux qui n'est pas cohérent et n'est pas défini par une condition ouverte : c'est la réunion du sous-topos ouvert $X_{\mathrm{car} > 0} = \bigcup_p X_{\mathbf Z/p}$ et du sous-topos non ouvert $X_{\mathbf Q} = \bigcap_n X_{\mathbf Z[1/n]}$. La réunion de deux sous-topos $V$, $W$ d'un topos s'obtient par recollement le long d'un ouvert dès qu'il existe des ouverts $Z'$ de $V$ et $Z''$ de $W$ tels que $Z'' \wedge V$ soit ouvert dans $V$, $Z' \wedge W$ ouvert dans $W$, $V = \sup(Z', Z'' \wedge V)$ et $W = \sup(Z'', Z' \wedge W)$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 47 et 48). Le critère de recollement y est un brouillon, mis en forme par l'édition. L'énoncé est faux tel qu'il est lu, et la fiche le tient pour réfuté, par un argument de l'édition qu'aucun spécialiste n'a relu et que Lean ne vérifie pas. Le critère, mis en forme, est juste (encadré suivant), mais il ne s'applique pas ici : un sous-terminal $U$ du topos classifiant des anneaux avec $X_{\mathbf Q} \leq o(U)$ contient un anneau de présentation finie qui s'envoie dans $\mathbf Q$, donc dans un $\mathbf F_p$, et le point $\mathbf F_p$, qui est dans $X_{\mathrm{car} > 0}$ et non dans $X_{\mathbf Q}$, contredit alors la condition. Aucun sous-topos ne classifie donc les anneaux de caractéristique définie, et le \q{Donc OK} de la page~48, comme son N.B., selon lequel il suffirait que $V \wedge W$ soit ouvert dans $V$ et dans $W$, sont faux. C'est un cas immédiat d'un fait connu : être de caractéristique~$0$ n'est pas définissable par une formule géométrique dans la théorie des corps (Caramello, arXiv:1404.4610, §\,8.2 ; Caramello et Johnstone, arXiv:0808.1972, qui l'attribuent à Johnstone), alors que l'ouvert d'un sous-topos classifiant en fournirait une. Le topos des préfaisceaux sur $R_{\mathrm{car}}$ de la page~49 est bien le recollement de $V$ et de $W$ le long du point $V \wedge W$, mais son morphisme vers le topos classifiant des anneaux n'est pas un plongement : l'identification $X_{\mathrm{car}} \simeq \widehat{R_{\mathrm{car}}}$ vaut pour le topos recollé, non pour un sous-topos. L'argument est rédigé dans la note de ponts du site (\texttt{docs/bridges}, section sur les anneaux de caractéristique définie).\par}

\noindent\emph{L'idée.} Couvrir $Z = V \vee W$ par $o' \vee o''$ revient à couvrir $V$ et $W$, et la distributivité scinde chaque trace : $Z \wedge o' = (V \wedge o') \vee (W \wedge o')$. Demander que la trace de $o'$ sur $Z$ reste dans $V$ revient donc à le demander pour le seul morceau $W \wedge o'$, et de même pour $o''$ : c'est (iii).

\begin{encadre}
\begin{enonce}[D'après la page 48, le lemme de recollement dans un treillis distributif, forme de l'édition\piste{161-2-definite-characteristic-join-of-subtopoi}]\verifie[\leanblobmain]{Order/Folder161_2Join}
Soient $V$, $W$, $o'$, $o''$ des éléments d'un treillis distributif, $Z = V \vee W$, $Z' = V \wedge o'$ et $Z'' = W \wedge o''$. Les conditions suivantes sont équivalentes :
\begin{enumerate}
\item[(ii)] $Z = (Z \wedge o') \vee (Z \wedge o'')$, avec $Z \wedge o' \leq V$ et $Z \wedge o'' \leq W$ ;
\item[(iii)] $W \wedge o' \leq V$, $V \wedge o'' \leq W$, $V \leq o' \vee o''$ et $W \leq o' \vee o''$.
\end{enumerate}
Elles entraînent $Z \wedge o' = Z'$, $Z \wedge o'' = Z''$, et la forme de la page, $V = Z' \vee (Z'' \wedge V)$ et $W = Z'' \vee (Z' \wedge W)$.
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} De (ii), $V \vee W \leq o' \vee o''$, et $W \wedge o' \leq Z \wedge o' \leq V$, de même pour $o''$. Réciproquement, sous (iii), $Z \wedge (o' \vee o'') = Z$ se distribue en $(Z \wedge o') \vee (Z \wedge o'')$, et $Z \wedge o' = (V \wedge o') \vee (W \wedge o') \leq V$, de même pour $o''$. Enfin $V = V \wedge (o' \vee o'') = (V \wedge o') \vee (V \wedge o'')$, et $V \wedge o'' \leq W$ donne $V \wedge o'' = Z'' \wedge V$ ; de même pour $W$. Voir \texttt{recollement\_iff}, \texttt{recollement}, \texttt{recollement\_left}, \texttt{recollement\_right}, \texttt{inf\_left\_eq\_of\_recollement} et \texttt{inf\_right\_eq\_of\_recollement} dans \href{\leanblobmain/Order/Folder161_2Join.lean}{\texttt{Order/\allowbreak{}Folder161\_2Join.\allowbreak{}lean}}, avec mathlib seule.

L'énoncé s'applique au treillis des sous-topos d'un topos, qui est une co-algèbre de Heyting, donc distributif, avec $o' = o(U')$ et $o'' = o(U'')$ les sous-topos ouverts de deux sous-terminaux : (iii) est alors la condition sous laquelle la réunion $V \vee W$ résout le problème de recollement de la page. Le caractère ouvert de $o'$ et $o''$ ne sert pas, et la distributivité ne sert qu'à scinder les traces. Ne sont pas formalisés : l'instance sur les sous-topos, mathlib n'ayant ni la distributivité du treillis des topologies d'un site, ni le sous-topos ouvert $o(U)$ d'un sous-terminal, ni l'égalité $o(U') \vee o(U'') = o(U' \vee U'')$ ; l'équivalence de (iii) avec l'existence d'une solution du problème de recollement, qui demande que la factorisation par un sous-topos soit locale ; la réfutation du cas de la caractéristique.\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 92 à 95, le corps universel, forme complétée par l'édition\pisteresolue{161-2-field-classifier-absolutely-flat-site}]\nonverifie
Le topos classifiant des corps est le topos des faisceaux sur l'opposée de la catégorie des anneaux commutatifs absolument plats de présentation finie, pour la topologie engendrée par les recouvrements $\operatorname{Spec} A_f \sqcup \operatorname{Spec} A/f \to \operatorname{Spec} A$, le faisceau structural étant le corps générique.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 41, 42 et 92 à 95). L'identification des pseudo-corps aux anneaux absolument plats est de l'édition.\par}

\noindent\emph{L'idée.} Le quasi-inverse d'un élément d'un anneau absolument plat est unique : l'existentielle de la définition devient une opération $q$, et la théorie s'écrit avec des équations seules. Une théorie équationnelle est de type préfaisceaux, et les corps s'obtiennent en ajoutant deux axiomes, qui se traduisent par une topologie sur la même catégorie.

\begin{encadre}
\begin{enonce}[D'après les pages 42 et 94, les anneaux absolument plats et les corps, forme de l'édition\pisteresolue{161-2-vn-regular-cartesian-presheaf-classifier}]\verifie[\leanblobmain]{CategoryTheory/Folder161_2Classifying}
Un anneau commutatif est absolument plat (régulier au sens de von Neumann) si et seulement s'il a une opération $q$ telle que $a^2 q(a) = a$ et $q(a)^2 a = q(a)$ pour tout $a$ ; elle est alors unique, et $e = a\,q(a)$ est l'idempotent de la page~42. La théorie équationnelle de ces anneaux, dans le langage des anneaux muni de $q$, est de type préfaisceaux. La théorie des corps s'en déduit en ajoutant les axiomes $\top \vdash x = 0 \vee x\,q(x) = 1$ et $0 = 1 \vdash \bot$, et elle est classifiée par la même catégorie, munie d'une topologie plus fine que la topologie triviale, avec la structure faisceautisée ; ses modèles parmi les anneaux sont les corps, munis de leur inverse.
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} L'unicité du quasi-inverse permet de remplacer l'existentielle de la page par une opération : la théorie s'écrit avec des équations seules. Une théorie équationnelle est de Horn, et une théorie de Horn est de type préfaisceaux, le topos des préfaisceaux sur sa catégorie de Horn la classifiant. Pour les corps, la topologie est la plus petite pour laquelle les deux axiomes valent après faisceautisation. Voir \texttt{existsUnique\_quasiInverse\_iff}, \texttt{mul\_quasiInverse\_idempotent}, \texttt{vnrTheory\_isOfPresheafType}, \texttt{fieldTheory\_classifyingSite} et \texttt{isField\_iff\_exists\_isSetModel} dans \href{\leanblobmain/CategoryTheory/Folder161_2Classifying.lean}{\texttt{Folder161\_2Classifying.\allowbreak{}lean}}, sur la bibliothèque de topos classifiants de \href{https://github.com/LeanPool/lean-pool}{lean-pool}, dont le dépôt des preuves dépend.

Ne sont pas formalisés : l'identification de la catégorie classifiante, catégorie de Horn de la théorie, à l'opposée des anneaux absolument plats de présentation finie, le $\widehat{R_{\mathrm{cons}}}$ de la page~42 et le $R'$ de la page~94 ; que la topologie des corps soit engendrée par les recouvrements $\operatorname{Spec} A_x \sqcup \operatorname{Spec} A/x \to \operatorname{Spec} A$, alors qu'elle est caractérisée par ses faisceaux ; que tout modèle ensembliste des deux théories soit un anneau commutatif. L'encadré précédent reste donc non vérifié.\par}

\begin{encadre}
\begin{enonce}[D'après les pages 41 à 43, un morphisme vers un anneau absolument plat se recolle à partir de ses corps résiduels, forme de l'édition\piste{161-2-pseudofield-opens-by-residue-fields}]\verifie[\leanblobmain]{RingTheory/Folder161_2Pseudofield}
Soient $A$ un anneau de présentation finie sur $\mathbf Z$ et $R$ un anneau absolument plat. Si, pour tout idéal maximal $\mathfrak m$ de $R$, il existe un morphisme d'anneaux $A \to R/\mathfrak m$, alors il existe un morphisme d'anneaux $A \to R$.
\end{enonce}
\end{encadre}
{\small \emph{Idée.} Un anneau absolument plat est un faisceau de corps sur un espace booléen, son spectre, et un morphisme qui existe en chaque point existe sur un voisinage ouvert et fermé de ce point ; il reste à recoller. \emph{Démonstration.} Un morphisme $A \to R/\mathfrak m$ ne fait intervenir qu'un nombre fini de relations, puisque $A$ est de présentation finie : il se relève en $A \to R/K$ pour un idéal $K \subseteq \mathfrak m$ de type fini. Dans $R$ tout idéal est idempotent, et un idéal de type fini idempotent est engendré par un idempotent $g$ : $K = (g)$. Les éléments $1 - g$ ainsi obtenus, un par idéal maximal, engendrent l'idéal unité, donc un nombre fini d'entre eux suffit ; c'est la quasi-compacité du spectre. On recolle alors les morphismes un idempotent à la fois, par le lemme chinois le long des idéaux comaximaux $(g)$ et $J + (1 - g)$. L'idéal $J$ final est contenu dans tous les idéaux premiers, donc dans le nilradical, qui est nul puisque $R$ est réduit. Voir \texttt{exists\_fg\_le\_of\_ringHom}, \texttt{exists\_ringHom\_of\_forall\_isMaximal} et \texttt{ringHomOfResidueFields} dans \href{\leanblobmain/RingTheory/Folder161_2Pseudofield.lean}{\texttt{Folder161\_2Pseudofield.\allowbreak{}lean}}.

Le lemme sert à décrire les ouverts du topos des pseudo-corps de la page~42 par des classes de corps : un morphisme $T(A) \to T(B)$ entre enveloppes absolument plates existe si et seulement si chaque corps résiduel de $B$ reçoit un morphisme de $A$. Ne sont pas formalisés : cette conséquence, qui passe par la description du spectre de $T(B)$ due à Olivier ; la description des ouverts qui s'en déduit ; le contre-exemple qui montre qu'on ne peut pas remplacer « de présentation finie » par « de présentation dénombrable ».\par}

\part{Analyse fonctionnelle}
\section[Cote 1 : le système d'inégalités des valeurs singulières, coefficients de Fredholm]{Cote 1 : le système d'inégalités des valeurs singulières, coefficients de Fredholm\protect\verifie{LinearAlgebra/Folder1}}\label{sec:1}

\rubrique{Le feuillet} La cote 1, \emph{Analyse fonctionnelle : notes manuscrites (s.d.), lettre (1953)}, compte cent quarante-neuf pages, que l'inventaire date de 1953. Les pages~70 à~73 sont une mise au net sur les puissances extérieures des opérateurs à trace. La page~71 démontre, pour $u$, $v$ à trace, l'inégalité $\alpha_n(|u+v|) \leq \sum_{p} \alpha_p(|u|)\,\alpha_{n-p}(|v|)$ (corollaire~2, formule~(14), encadrée), par le développement de $\Lambda^n(u+v)$ en produits $(\Lambda^p u) \wedge (\Lambda^{n-p} v)$. Elle énonce ensuite le théorème~2 pour $u$, $v$ compacts : la forme produit~(15), encadrée\footnote{La borne supérieure des trois produits de~(15) est surchargée ; elle se lit $n$, ce que demandent~(16) et~(17), où la somme porte sur $i_m \leq n$, et c'est la lecture suivie ici. Si l'on y lisait $m$, (15) porterait sur les $m$ premières valeurs singulières, et les énoncés ci-dessous, écrits pour un entier quelconque, s'appliquent avec $m$ à la place de $n$.}, puis le système~(16), encadré lui aussi, présenté comme ce qu'il \q{faut donc prouver} pour l'obtenir, \q{majoration coefficients par coefficients} (mots lus avec doute), pour \q{$0 \leq m \leq n$} :
\[
  \sigma_n^m(u+v) \leq \sum_{p=0}^{m} \sigma_n^p(u)\,\sigma_n^{m-p}(v), \qquad 0 \leq m \leq n,
\]
où $\sigma_n^m(w)$ est la fonction symétrique élémentaire de degré $m$ des $n$ premières valeurs singulières de $w$ (formule~(17)). La marge gauche porte \q{à réviser} le long du théorème (\lot{1}{4}{71}). La page~72 démontre~(16) par la proposition~3, $\sigma_n^m(u) = \sup |\alpha_m(v_n u)|$ sur les contractions $v_n$ de rang $\leq n$, pour \q{$0 \leq m \leq n$}, dont elle montre que la borne supérieure est atteinte, et par~(14) appliquée à $wu$ et $wv$ (\lot{1}{4}{72}). Selon la page~73, \q{le système des inégalités (17)} (numéro cerclé sur la page ; le système est~(16), $\sigma_n^m$ étant défini en~(17)) \q{et la conséquence (15) semblent les inégalités les plus fortes possibles} majorant les $\rho_i(u+v)$ en fonction des $\rho_i(u)$ et des $\rho_i(v)$ ; elle ajoute qu'on pourrait démontrer directement~(15) à partir de l'inégalité~(12) \q{qu'elle généralise} (\lot{1}{4}{73}).

\rubrique{Contexte} Les $\alpha_n$ sont les coefficients du développement de Fredholm, $\det(1+u) = \sum_n \alpha_n(u)$. Grothendieck les avait définis comme des formes $n$-linéaires symétriques dans son exposé de mai 1954 au Séminaire Bourbaki sur la théorie de Fredholm \cite{sb91}, où il ne les majore que par l'inégalité de Hadamard ; les pages~70 à~73 les comparent au contraire terme à terme pour une somme $u+v$.

\rubrique{Conventions} Les espaces $E$ et $F$ sont des espaces préhilbertiens de dimension finie sur $\mathbb R$ ou $\mathbb C$, et $d = \dim E$. Pour $T : E \to F$ linéaire, les valeurs singulières $s_0(T) \geq s_1(T) \geq \cdots$ sont les racines carrées des valeurs propres de $T^*T$, rangées par ordre décroissant et répétées selon leur multiplicité, prolongées par $0$ au-delà de l'indice $d - 1$. C'est la définition de la bibliothèque, qui indexe à partir de $0$ ; les $\rho_1, \ldots, \rho_n$ de la page sont $s_0, \ldots, s_{n-1}$. On note $(e_j)_{j < d}$ une base orthonormée de vecteurs propres de $T^*T$, rangée dans le même ordre, de sorte que $T^*T e_j = s_j(T)^2 e_j$, et l'on pose $f_j = s_j(T)^{-1}\, T e_j$, avec $f_j = 0$ lorsque $s_j(T) = 0$. Enfin
\[
  \sigma_n^m(T) = \sum_{\substack{t \subseteq \{0, \ldots, n-1\} \\ |t| = m}} \ \prod_{i \in t} s_i(T).
\]

\rubrique{Énoncés} La piste porte sur le système~(16) tout entier. On le démontre d'abord en dimension finie pour $m \leq 2$ et pour tout $n$, sur $\mathbb R$ comme sur $\mathbb C$ : pour $m = 0$ les deux membres valent~$1$, pour $m = 1$ c'est l'inégalité de Ky Fan, et le cas $m = 2$ suit la voie de la page par $\Lambda^2$, écrite avec des mineurs d'ordre~$2$. On démontre aussi que le système, s'il vaut pour tous les $m \leq n$, entraîne la forme produit~(15). Le dernier encadré de la section démontre le système pour tous $m$ et $n$, en dimension finie complexe, d'où~(15) pour tout~$n$ et la sous-additivité de $S_p$ des pages~128 et~129 ; deux encadrés le suivent, qui l'étendent à la dimension finie réelle et démontrent la proposition~3 comme borne supérieure atteinte.

\begin{enonce}[Pages 71 et 72, le système (16) pour $m \leq 1$\pisteresolue{1-sigma-nm-system}]
Soient $u, v : E \to F$ linéaires et $n \geq 0$.
\begin{enumerate}
\item (Ky Fan) $\displaystyle\sum_{j < n} s_j(u+v) \leq \sum_{j < n} s_j(u) + \sum_{j < n} s_j(v)$.
\item Pour $m \in \{0, 1\}$, $\sigma_n^m(u+v) \leq \sum_{p=0}^{m} \sigma_n^p(u)\,\sigma_n^{m-p}(v)$.
\end{enumerate}
\end{enonce}

\begin{enonce}[Page 71, du système (16) à la forme produit (15)]
Soient $u, v : E \to F$ linéaires et $n \geq 0$. Si $\sigma_n^m(u+v) \leq \sum_{p=0}^{m} \sigma_n^p(u)\,\sigma_n^{m-p}(v)$ pour tout $m \leq n$, alors pour tout $r \geq 0$
\[
  \prod_{i < n} \bigl(1 + r\,s_i(u+v)\bigr) \leq \prod_{i < n} \bigl(1 + r\,s_i(u)\bigr) \prod_{i < n} \bigl(1 + r\,s_i(v)\bigr).
\]
En particulier $1 + r\,s_0(u+v) \leq (1 + r\,s_0(u))(1 + r\,s_0(v))$.
\end{enonce}

\begin{lemme}\label{lem:1-bessel}
Soient $(y_i)_{i \in I}$ une famille finie de vecteurs deux à deux orthogonaux, de normes $\leq 1$, et $z$ un vecteur. Alors $\sum_i |\langle y_i, z\rangle|^2 \leq \|z\|^2$.
\end{lemme}

\begin{proof}
Posons $c_i = \langle y_i, z\rangle$, $p = \sum_i c_i y_i$ et $S = \sum_i |c_i|^2$. On a $\langle p, z\rangle = \sum_i \bar c_i c_i = S$. Par l'orthogonalité, $\langle y_i, p\rangle = c_i \|y_i\|^2$, d'où $\|p\|^2 = \sum_i |c_i|^2 \|y_i\|^2 \leq S$. L'inégalité de Cauchy-Schwarz donne $S \leq \|p\|\,\|z\|$, donc $S^2 \leq \|p\|^2 \|z\|^2 \leq S\,\|z\|^2$. Si $S > 0$, on divise par $S$ ; si $S = 0$, il n'y a rien à démontrer.
\end{proof}

\begin{lemme}\label{lem:1-poids}
Soient $(s_j)_{j \geq 0}$ une suite réelle positive et décroissante, et $c_0, \ldots, c_{d-1}$ des réels de $[0,1]$ de somme $\leq n$. Alors $\sum_{j < d} s_j c_j \leq \sum_{j < n} s_j$.
\end{lemme}

\begin{proof}
Posons $\varepsilon_j = 1$ si $j < n$ et $\varepsilon_j = 0$ sinon. Pour tout $j < d$, on a $s_j c_j \leq \varepsilon_j s_j + s_n(c_j - \varepsilon_j)$. Si $j < n$, cela s'écrit $s_j(c_j - 1) \leq s_n(c_j - 1)$, qui vient de $s_j \geq s_n$ et $c_j \leq 1$ ; si $j \geq n$, cela s'écrit $s_j c_j \leq s_n c_j$, qui vient de $s_j \leq s_n$ et $c_j \geq 0$. En sommant, $\sum_j s_j c_j \leq \sum_{j < \min(n,d)} s_j + s_n\bigl(\sum_j c_j - \min(n,d)\bigr)$. La somme des $c_j$ est $\leq n$ par hypothèse et $\leq d$ puisque chaque $c_j$ est $\leq 1$ ; le second terme est donc $\leq 0$, et le premier est $\leq \sum_{j<n} s_j$ puisque les $s_j$ sont positifs.
\end{proof}

\begin{lemme}\label{lem:1-schmidt}
Soit $T : E \to F$ linéaire. Pour tous $j$, $k < d$, $\langle Te_j, Te_k\rangle = s_k(T)^2 \langle e_j, e_k\rangle$. En conséquence $\|Te_j\| = s_j(T)$, $Te_j = s_j(T)\, f_j$, les $f_j$ sont deux à deux orthogonaux et de normes $\leq 1$, et $\langle f_j, Te_j\rangle = s_j(T)$.
\end{lemme}

\begin{proof}
On a $\langle Te_j, Te_k\rangle = \langle e_j, T^*Te_k\rangle = s_k(T)^2 \langle e_j, e_k\rangle$. Pour $j = k$, cela donne $\|Te_j\|^2 = s_j(T)^2$. Si $s_j(T) = 0$, alors $Te_j = 0 = s_j(T) f_j$ ; sinon $s_j(T) f_j = Te_j$ par définition. Pour $j \neq k$, $\langle f_j, f_k\rangle$ est un multiple de $\langle Te_j, Te_k\rangle = 0$. La norme de $f_j$ vaut $s_j(T)^{-1} s_j(T)$, c'est-à-dire $1$, ou $0$ si $s_j(T) = 0$. Enfin $\langle f_j, Te_j\rangle = s_j(T)^{-1} \|Te_j\|^2 = s_j(T)$, les deux membres étant nuls si $s_j(T) = 0$.
\end{proof}

\begin{lemme}[principe de Ky Fan, majoration]\label{lem:1-kyfan}
Soient $T : E \to F$ linéaire, $I$ un ensemble fini à au plus $n$ éléments, $(x_i)_{i \in I}$ dans $E$ et $(y_i)_{i \in I}$ dans $F$ deux familles chacune formée de vecteurs deux à deux orthogonaux de normes $\leq 1$. Alors
\[
  \Bigl| \sum_{i \in I} \langle y_i, T x_i\rangle \Bigr| \leq \sum_{j < n} s_j(T).
\]
\end{lemme}

\generalpool{LinearAlgebraCombinatoricsAndAnalysis}{SingularValuesSigmaTwo}

\begin{proof}[Démonstration du premier énoncé]
(1) Appliquons le lemme~\ref{lem:1-schmidt} à $w = u + v$, et soit $I$ l'ensemble des $j < d$ tels que $j < n$ ; il a $\min(n, d)$ éléments. Comme $s_j(w) = 0$ pour $j \geq d$, $\sum_{j < n} s_j(w) = \sum_{j \in I} s_j(w) = \sum_{j \in I} \langle f_j, w e_j\rangle$, et cette somme est égale à
\[
  \sum_{j \in I} \langle f_j, u e_j\rangle + \sum_{j \in I} \langle f_j, v e_j\rangle .
\]
Les familles $(e_j)$ et $(f_j)$, indexées par $I$, vérifient les hypothèses du lemme~\ref{lem:1-kyfan}. Appliqué à $T = u$ puis à $T = v$, il majore les deux sommes en module par $\sum_{j<n} s_j(u)$ et $\sum_{j<n} s_j(v)$.

(2) On a $\sigma_n^0 = 1$, la seule partie à $0$ élément étant vide, et $\sigma_n^1(T) = \sum_{j<n} s_j(T)$. Pour $m = 0$, l'inégalité est $1 \leq 1$. Pour $m = 1$, son second membre est $\sigma_n^1(v) + \sigma_n^1(u)$, et c'est~(1).
\end{proof}

\begin{proof}[Démonstration du second énoncé]
En développant le produit,
\[ \textstyle\prod_{i<n}(1 + r a_i) = \sum_{m=0}^{n} r^m e_m(a_0, \ldots, a_{n-1}), \]
où $e_m$ est la fonction symétrique élémentaire de degré $m$ ; appliqué aux valeurs singulières, cela donne $\prod_{i<n}(1 + r s_i(T)) = \sum_{m \leq n} r^m \sigma_n^m(T)$. Posons $A_m = \sigma_n^m(u)$, $B_m = \sigma_n^m(v)$ et $C_m = \sigma_n^m(u+v)$, tous positifs. L'hypothèse donne
\[
  \sum_{m \leq n} r^m C_m \leq \sum_{m \leq n} \ \sum_{p \leq m} r^p A_p\, r^{m-p} B_{m-p} .
\]
En échangeant les sommations et en posant $k = m - p$, le second membre est la somme des $r^p A_p\, r^k B_k$ sur les couples $(p, k)$ tels que $p + k \leq n$. Les termes étant positifs, elle est au plus la somme sur tous les couples $p, k \leq n$, qui vaut $\bigl(\sum_{p \leq n} r^p A_p\bigr)\bigl(\sum_{k \leq n} r^k B_k\bigr)$. Pour $n = 1$, l'hypothèse porte sur $m \in \{0, 1\}$ et c'est le premier énoncé.
\end{proof}

\begin{remarque}
Pour $m = 1$, le système~(16) est l'inégalité de Ky Fan, publiée en 1951 \cite{fan1951} ; l'inventaire date la cote de 1953. L'inégalité est démontrée ici par la voie classique du principe du maximum, et non par celle des pages~71 et~72, qui passe par les puissances extérieures, le corollaire~2 et la proposition~3 ; pour $m = 1$, la démonstration de la page revient d'ailleurs au même principe : $\alpha_1(|wu|) = \operatorname{Tr}|wu|$ avec $w$ de rang $\leq n$ et de norme $\leq 1$. La bibliothèque utilisée définit les valeurs singulières d'une application linéaire entre espaces de dimension finie et en démontre la décroissance, mais elle ne contient ni le principe de Ky Fan ni son inégalité (voir aussi \cite{bhatia1997}). Le lemme~\ref{lem:1-kyfan} ne demande pas que les familles soient orthonormées : il suffit qu'elles soient orthogonales et de normes $\leq 1$, et l'on peut donc y prendre la famille $(f_j)$, dont certains termes peuvent être nuls.
\end{remarque}

\begin{remarque}
Le second énoncé est la réduction que la page annonce en lisant~(15) comme une \q{majoration coefficients par coefficients} (lecture en partie incertaine) : le système~(16) donne~(15) coefficient par coefficient, sans autre hypothèse que la positivité des valeurs singulières. La réciproque n'est pas démontrée ici ; la piste affirme que le système est strictement plus fort que~(15), et ce point n'est pas vérifié. Pour $n = 1$, (15) se réduit à $s_0(u+v) \leq s_0(u) + s_0(v)$, qui est l'inégalité triangulaire pour la norme d'opérateur. La ligne coupée au bas de la page~71 dit que la formule~(16), pour $n = 1$, \q{signifie (18)} ; la suite manque\footnote{La lettre devant \q{$= 1$} se lit $n$ ; une question au lecteur demande si c'est $n$, $m$ ou $r$. Si c'est $m$, la ligne porte sur le cas $m = 1$ de~(16), l'inégalité de Ky Fan du premier énoncé, et non sur la norme d'opérateur.}.
\end{remarque}

\noindent\emph{L'idée.} On comprime $u + v$ sur ses propres vecteurs de Schmidt : la somme $B$ des mineurs principaux d'ordre~$2$ de la matrice obtenue, prise sur les couples ordonnés d'indices, vaut alors $2\sigma_n^2(u+v)$. Cette somme est bilinéaire et se coupe en deux termes purs, en $u$ seul et en $v$ seul, et deux termes mixtes ; chacun se majore en développant ses mineurs sur les vecteurs de Schmidt de $u$ et de $v$, comme dans le principe de Ky Fan.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 71 et 72, le système (16) pour $m = 2$\pisteresolue{1-sigma-nm-system}]
Soient $u, v : E \to F$ linéaires et $n \geq 0$. Alors
\[
  \sigma_n^2(u+v) \leq \sigma_n^2(u) + \sigma_n^1(u)\,\sigma_n^1(v) + \sigma_n^2(v).
\]
Le système~(16) vaut donc pour $m \leq 2$ et tout $n$, et la forme produit~(15) pour $n \leq 2$.
\end{theoreme}
\end{encadre}

\noindent Pour une partie finie $I$, des familles $(x_i)_{i \in I}$ dans $E$, $(y_i)_{i \in I}$ dans $F$ et $T, T' : E \to F$, on pose
\[
  B(T, T') = \sum_{i, j \in I} \bigl( \langle y_i, Tx_i\rangle \langle y_j, T'x_j\rangle - \langle y_i, Tx_j\rangle \langle y_j, T'x_i\rangle \bigr),
\]
somme des mineurs principaux mixtes d'ordre~$2$ des matrices $(\langle y_i, Tx_j\rangle)$ et $(\langle y_i, T'x_j\rangle)$, prise sur les couples ordonnés. Pour des familles $(g_k)$, $(g'_l)$, $(h_i)$ d'un même espace, on pose $M_{kl,ij} = \langle g_k, h_i\rangle \langle g'_l, h_j\rangle - \langle g_k, h_j\rangle \langle g'_l, h_i\rangle$, qui est $\langle g_k \wedge g'_l, h_i \wedge h_j\rangle$ au sens de $\Lambda^2$, puis $\Lambda_{kl} = \sum_{i,j \in I} |M_{kl,ij}|^2$ et $p_k = \sum_{i \in I} |\langle g_k, h_i\rangle|^2$.

\begin{lemme}[Lagrange]\label{lem:1-lagrange}
Pour des scalaires $a_i$, $b_i$ indexés par un ensemble fini $I$, $\sum_{i,j \in I} |a_i b_j - a_j b_i|^2 \leq 2 \sum_i |a_i|^2 \sum_i |b_i|^2$. En particulier $\Lambda_{kl} \leq 2\,p_k\,p'_l$, où $p'_l$ est formé avec $(g'_l)$.
\end{lemme}

\generalpool{LinearAlgebraCombinatoricsAndAnalysis}{SingularValuesSigmaTwo}

\begin{lemme}[poids pour $\sigma^2$]\label{lem:1-poids2}
Soient $K$ un ensemble fini, $G \subseteq K$, des réels $s_k \geq 0$ et $\theta \geq 0$ avec $s_k \geq \theta$ pour $k \in G$ et $s_k \leq \theta$ pour $k \notin G$. Soient $(\alpha_{kl})$ symétrique, à coefficients dans $[0,1]$, de diagonale nulle, et $p_k \in [0,1]$ avec $\sum_k p_k \leq |G|$ et $\sum_l \alpha_{kl} \leq (|G| - 1)\,p_k$ pour tout~$k$. Alors
\[
  \sum_{k,l} \alpha_{kl}\, s_k s_l \leq \Bigl(\sum_{k \in G} s_k\Bigr)^2 - \sum_{k \in G} s_k^2 .
\]
\end{lemme}

\begin{proof}
Posons $g = |G|$, $m_k = \min(s_k, \theta)$ et $d_k = s_k - m_k$. On a $0 \leq m_k \leq \theta$, $d_k \geq 0$, $m_k = \theta$ sur $G$ et $d_k = 0$ hors de $G$ ; soit $D = \sum_{k \in G} d_k$. On développe $s_k s_l = m_km_l + m_kd_l + d_km_l + d_kd_l$ et l'on majore les quatre sommes. D'abord $\sum \alpha_{kl} m_k m_l \leq \theta^2 \sum_k (g-1)p_k \leq \theta^2 (g-1) g$ ; si $g = 0$, la somme des $p_k$ est nulle. Ensuite $\sum \alpha_{kl} m_k d_l \leq \theta \sum_l d_l \sum_k \alpha_{lk} \leq \theta \sum_l d_l (g-1) p_l \leq \theta (g-1) D$, car $d_l = 0$ hors de $G$ et $g \geq 1$ dès que $G$ a un élément ; de même pour $\sum \alpha_{kl} d_k m_l$. Enfin $\sum \alpha_{kl} d_k d_l \leq \sum_{k \neq l} d_k d_l = D^2 - \sum_{k \in G} d_k^2$. Le total vaut $g(g-1)\theta^2 + 2(g-1)\theta D + D^2 - \sum_G d_k^2$, et c'est $(g\theta + D)^2 - \sum_G (\theta + d_k)^2$, le second membre.
\end{proof}

\begin{lemme}[Cauchy--Binet pour les mineurs d'ordre $2$]\label{lem:1-binet}
Dans un anneau commutatif, si $A_{ij} = \sum_k s_k P_{ik} Q_{kj}$ et $C_{ij} = \sum_l t_l P'_{il} Q'_{lj}$, alors
\[
  2 \sum_{i,j} (A_{ii}C_{jj} - A_{ij}C_{ji}) = \sum_{k,l} s_k t_l \sum_{i,j} (P_{ik}P'_{jl} - P_{jk}P'_{il})(Q_{ki}Q'_{lj} - Q_{kj}Q'_{li}).
\]
\end{lemme}

\begin{proof}
On développe le produit de droite en quatre termes ; l'échange de $i$ et $j$ identifie le quatrième au premier et le troisième au deuxième. Le membre de gauche, développé par bilinéarité, donne les mêmes termes.
\end{proof}

\begin{proof}[Démonstration du troisième énoncé]
Si $n = 0$, les deux membres sont nuls. Sinon, soient $w = u + v$, $I$ l'ensemble des $j < d$ tels que $j < n$, $x_i = e_i(w)$ et $y_i = f_i(w)$ pour $i \in I$ ; ces familles sont orthogonales et de normes $\leq 1$ (lemme~\ref{lem:1-schmidt}), et $|I| \leq n$.

\emph{Le cas $T = T' = w$.} On a $\langle f_i(w), w e_j(w)\rangle = s_i(w)$ si $i = j$ et $0$ sinon. Donc $B(w, w) = \sum_{i,j \in I} s_is_j - \sum_{i \in I} s_i^2 = (\sum_I s_i)^2 - \sum_I s_i^2$, avec $s_i = s_i(w)$. Comme $s_i(w) = 0$ pour $i \geq d$, cette quantité est $(\sum_{i<n} s_i)^2 - \sum_{i<n} s_i^2 = 2\sigma_n^2(w)$.

\emph{Bilinéarité.} $B(w, w) = B(u,u) + B(u,v) + B(v,u) + B(v,v)$.

\emph{Majoration générale.} Pour $T$, écrivons $s_k = s_k(T)$, $e_k = e_k(T)$, $f_k = f_k(T)$, et de même $t_l$, $e'_l$, $f'_l$ pour $T'$. Le développement de $x$ sur $(e_k)$ donne $\langle y, Tx\rangle = \sum_k s_k\, \overline{\langle f_k, y\rangle}\, \langle e_k, x\rangle$. Le lemme~\ref{lem:1-binet}, avec $P_{ik} = \overline{\langle f_k, y_i\rangle}$ et $Q_{kj} = \langle e_k, x_j\rangle$, donne
\[
  2B(T, T') = \sum_{k,l} s_k t_l \sum_{i,j \in I} \overline{M^f_{kl,ij}}\; M^e_{kl,ij},
\]
où $M^f$ est formé avec $(f_k)$, $(f'_l)$, $(y_i)$ et $M^e$ avec $(e_k)$, $(e'_l)$, $(x_i)$. Par $|ab| \leq (|a|^2 + |b|^2)/2$, on obtient $|B(T, T')| \leq \frac14 \sum_{k,l} s_k t_l (\Lambda^f_{kl} + \Lambda^e_{kl})$.

\emph{Le terme mixte.} Le lemme~\ref{lem:1-lagrange} donne $\Lambda^f_{kl} \leq 2 q_k q'_l$ et $\Lambda^e_{kl} \leq 2 p_k p'_l$, où $q_k$, $q'_l$, $p_k$, $p'_l$ sont formés avec les familles correspondantes. D'où $|B(T, T')| \leq \frac12 \bigl[ (\sum_k s_k q_k)(\sum_l t_l q'_l) + (\sum_k s_k p_k)(\sum_l t_l p'_l) \bigr]$. Comme dans la démonstration du lemme~\ref{lem:1-kyfan}, les poids $p_k$, $q_k$ sont dans $[0,1]$ et de somme $\leq |I| \leq n$, et le lemme~\ref{lem:1-poids} donne $\sum_k s_k p_k \leq \sigma_n^1(T)$, et de même pour les trois autres sommes. Donc $|B(T, T')| \leq \sigma_n^1(T)\,\sigma_n^1(T')$.

\emph{Le terme pur.} Prenons $T' = T$ et $\alpha_{kl} = \Lambda^e_{kl}/2$. La matrice $(\alpha_{kl})$ est symétrique ($M^e_{lk,ij} = -M^e_{kl,ij}$), de diagonale nulle ($M^e_{kk,ij} = 0$) et à coefficients dans $[0, 1]$ par le lemme~\ref{lem:1-lagrange}. Pour ses lignes, on écrit $M^e_{kl,ij} = \langle e_l, z\rangle$ avec $z = \langle e_k, x_i\rangle x_j - \langle e_k, x_j\rangle x_i$ ; le lemme~\ref{lem:1-bessel} appliqué à la famille $(e_l)$ donne $\sum_l |M^e_{kl,ij}|^2 \leq \|z\|^2$, et $\|z\|^2 \leq |\langle e_k, x_i\rangle|^2 + |\langle e_k, x_j\rangle|^2$ si $i \neq j$, tandis que $z = 0$ si $i = j$. En sommant sur $i \neq j$, $\sum_l \alpha_{kl} \leq (|I| - 1)\,p_k$. Le lemme~\ref{lem:1-poids2}, appliqué avec $G = I$ et $\theta = s_{n-1}(T)$ (la suite est décroissante, donc $s_k \geq \theta$ pour $k < n$ et $s_k \leq \theta$ pour $k \geq n$), donne $\sum_{k,l} \alpha_{kl} s_k s_l \leq (\sum_I s_k)^2 - \sum_I s_k^2 = 2\sigma_n^2(T)$. Le même raisonnement vaut pour $\Lambda^f/2$, avec la famille $(f_l)$ dans le lemme~\ref{lem:1-bessel}. Donc $|B(T, T)| \leq \frac12 (2\sigma_n^2(T) + 2\sigma_n^2(T)) = 2\sigma_n^2(T)$.

\emph{Conclusion.} $2\sigma_n^2(w) = |B(w,w)| \leq 2\sigma_n^2(u) + 2\sigma_n^1(u)\sigma_n^1(v) + 2\sigma_n^2(v)$. Avec le premier énoncé, cela donne~(16) pour $m \leq 2$, et le second énoncé donne~(15) pour $n \leq 2$, l'hypothèse portant sur $m \leq n \leq 2$.
\end{proof}

\begin{remarque}
La démonstration suit la voie de la page~71 par $\Lambda^2$ sans construire l'espace hilbertien $\Lambda^2 E$ : le produit scalaire $\langle a \wedge b, c \wedge d\rangle = \langle a, c\rangle\langle b, d\rangle - \langle a, d\rangle\langle b, c\rangle$ y est remplacé par les mineurs $M_{kl,ij}$, et la formule de Cauchy--Binet et l'identité de Lagrange tiennent lieu de structure hilbertienne. Le terme mixte $B(u, v) + B(v, u)$ correspond à $u \wedge v + v \wedge u$, et sa borne $2\,\sigma_n^1(u)\sigma_n^1(v)$ est celle que donne la constante $p!\,q!/(p+q)! = 1/2$ de la page pour $p = q = 1$. Le terme pur $|B(T, T)| \leq 2\sigma_n^2(T)$ est la majoration de la proposition~3 pour $m = 2$, restreinte aux contractions de la forme $\sum_i x_i \langle y_i, \cdot\rangle$ à familles orthogonales. L'inégalité de Ky Fan appliquée à $\Lambda^2 T$ n'y suffirait pas : elle majore par la somme des $\binom n2$ plus grands produits $s_is_j$, qui peut dépasser $\sigma_n^2(T)$ (pour $n = 3$ et $s = (2, 1, 1, 1)$, elle vaut $6$ et $\sigma_3^2 = 5$). La majoration des lignes $\sum_l \alpha_{kl} \leq (|I| - 1)\,p_k$, propre aux vecteurs décomposables, rend possible le lemme~\ref{lem:1-poids2}. L'énoncé vaut tel que la page l'écrit pour $m = 2$, sans hypothèse supplémentaire.
\end{remarque}

\paragraph{Coefficients de Fredholm (pages 123 et 124).} Pour un opérateur $T$, $\alpha_k(T)$ désigne le coefficient de $X^k$ dans $\det(1 + XT)$, c'est-à-dire la trace de $\Lambda^k T$ ; $|A| = (A^*A)^{1/2}$ et $|A^*| = (AA^*)^{1/2}$. La page~123 encadre le corollaire~2, la page~124 le corollaire~3, pour des opérateurs nucléaires (\lot{1}{7}{123}, \lot{1}{7}{124}).

\noindent\emph{L'idée.} La matrice par blocs $\left(\begin{smallmatrix} |A| & A^* \\ A & |A^*| \end{smallmatrix}\right)$ est positive, et la somme de celles de $A$ et de $B$ l'est encore. Restreinte aux mêmes indices $S$ dans les deux blocs, cette positivité donne $|\det (A+B)_S|^2 \leq \det(|A| + |B|)_S \det(|A^*| + |B^*|)_S$ ; comme $\alpha_k$ est la somme des mineurs principaux d'ordre~$k$, l'inégalité de Cauchy--Schwarz sur cette somme conclut.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 123 et 124, corollaires 2 et 3, en dimension finie\pisteresolue{1-mixed-schwarz-fredholm-coefficients}]
Soient $A, B$ des matrices carrées complexes. Pour tout $k$,
\[ |\alpha_k(A + B)|^2 \leq \alpha_k(|A| + |B|)\, \alpha_k(|A^*| + |B^*|), \]
et $|\det(1 + A + B)| \leq \frac12 \big[\det(1 + |A| + |B|) + \det(1 + |A^*| + |B^*|)\big]$.
\end{theoreme}
\end{encadre}
L'énoncé tient tel que la page l'écrit (Lean : \href{\leanblob/LinearAlgebra/Folder1.lean}{\texttt{corollaire2}, \texttt{corollaire3}}). La même démonstration donne la forme géométrique, énoncé de l'édition : $|\det(1 + A + B)|^2 \leq \det(1 + |A| + |B|) \det(1 + |A^*| + |B^*|)$.

\begin{remarque}
La démonstration n'est pas le développement multilinéaire de la page. La matrice par blocs $\left(\begin{smallmatrix} |A| & A^* \\ A & |A^*| \end{smallmatrix}\right)$ est $|H| + H$ pour $H = \left(\begin{smallmatrix} 0 & A^* \\ A & 0 \end{smallmatrix}\right)$, donc positive ; on ajoute celles de $A$ et de $B$, on restreint aux mineurs principaux, où le complément de Schur et la croissance du déterminant donnent $|\det T_S|^2 \leq \det P_S \det Q_S$, puis on applique l'inégalité de Cauchy--Schwarz à la somme des mineurs. Le cas des opérateurs nucléaires n'est pas formalisé.
\end{remarque}

\paragraph{La sous-additivité de $S_p$ par le déterminant (pages 126 à 139).} Pour $0 < p < 1$, on note $S_p(u) = \sum_i s_i(u)^p$ la somme des puissances $p$-ièmes des valeurs singulières. Ce n'est pas une norme, et l'inégalité $S_p(u + v) \leq S_p(u) + S_p(v)$, la formule~(4) de la page~126, n'a rien d'évident. La démonstration de la page~128 par la dualité \q{n'est plus praticable pour $p < 1$} : \q{nous démontrons la formule (4) par voie analytique}\footnote{La page~129 ouvre son point~2) par \q{Pour prouver la formule (5), je ne connais qu'une méthode analytique} ; le chiffre se lit~5, et la phrase porte alors sur la majoration $\sum |\alpha_i|^p \leq S_p(A)$ des valeurs propres, non sur~(4). Une question au lecteur demande si c'est bien un~5. Si l'on y lisait~4, la page~129 dirait en outre, de la sous-additivité elle-même, qu'il n'en connaît pas d'autre démonstration.}. Pour un réel $s \geq 0$, $s^p$ s'écrit comme une intégrale de $\log(1 + vs)$ contre la mesure $v^{-1-p}\,dv$ sur $]0, \infty[$ (le lemme~1 de la page~128 l'écrit pour une suite $(\alpha_i)$, sous la forme~(8))\footnote{La variable de~(8) et~(9) se lit $v$ ; une question au lecteur demande si c'est $r$, comme à la page~130. Seule la notation change.}. En sommant sur les valeurs propres de $|u|$, $S_p(u)$ devient l'intégrale de $\log\det(1 + v|u|)$ (corollaire de la page~129, formule~(9)), et l'inégalité de déterminants $\det(1 + v|A+B|) \leq \det(1 + v|A|)\det(1 + v|B|)$, dont le numéro de renvoi est illisible, passe sous l'intégrale (formule~(10), \lot{1}{7}{129}) ; en dimension finie, c'est la forme produit~(15), et l'édition l'applique aux $n$ premières valeurs singulières. Ainsi la page déduit la sous-additivité de~(15), démontrée plus haut pour $n \leq 2$ et, en dimension finie complexe, pour tout $n$ dans le dernier encadré de la section.

\noindent\emph{L'idée.} À la constante $K_p$ près, $s^p$ est l'intégrale des fonctions $\log(1 + vs)$ contre la mesure positive $v^{-1-p}\,dv$. Pour chaque $v$, la somme des $\log(1 + v a_i)$ est le logarithme du premier produit de l'hypothèse, que majore la somme des deux autres logarithmes ; l'intégration conserve l'inégalité et donne la sous-additivité des puissances $p$-ièmes.

\begin{encadre}
\begin{theoreme}[D'après les pages 128 et 129, en dimension finie\piste{1-schatten-p-via-fredholm-determinant}]
Soit $0 < p < 1$ et $K_p = \int_0^\infty \log(1 + t)\, t^{-1-p}\,dt$. Alors $K_p > 0$ et $s^p K_p = \int_0^\infty \log(1 + vs)\, v^{-1-p}\,dv$ pour tout $s \geq 0$. Si des réels positifs vérifient $\prod_{i<n}(1 + r a_i) \leq \prod_{i<n}(1 + r b_i) \prod_{i<n}(1 + r c_i)$ pour tout $r \geq 0$, alors $\sum_{i<n} a_i^p \leq \sum_{i<n} b_i^p + \sum_{i<n} c_i^p$. En particulier $\sum_{i<n} s_i(u+v)^p \leq \sum_{i<n} s_i(u)^p + \sum_{i<n} s_i(v)^p$ dès que~(15) vaut pour cet~$n$, donc pour $n \leq 2$.
\end{theoreme}
\end{encadre}

\noindent La déduction de la page est juste. Lean vérifie la représentation intégrale par changement de variable $t = vs$, sans calculer $K_p$, qui vaut $\pi/(p \sin \pi p)$ ; la sous-additivité de $S_p$ en dimension finie complexe, pour tout $n$, découle du dernier encadré (théorèmes \texttt{integral\_kernel}, \texttt{sum\_rpow\_le\_of\_prod\_le}, \texttt{sum\_singularValues\_rpow\_add\_le}).

\noindent\emph{L'idée.} Comprimée sur ses propres vecteurs de Schmidt, $u + v$ devient la matrice diagonale des $s_j(u+v)$, dont le coefficient $\alpha_m$ vaut $\sigma_n^m(u+v)$. Cette matrice se factorise à travers $\mathbb C^{2d}$ en rangeant $u$ et $v$ dans deux blocs ; l'inégalité de Cauchy--Schwarz sur les mineurs, puis celle de Fischer, séparent les deux blocs, et l'entrelacement des valeurs propres majore chacun par les $\sigma_n^p$ de $u$ ou de~$v$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 71 à 73, le système (16), en dimension finie\pisteresolue{1-sigma-nm-system}]
Soient $E$, $F$ des espaces hilbertiens complexes de dimension finie et $u, v : E \to F$ linéaires. Pour tous entiers $n$ et $m$,
\[
  \sigma_n^m(u+v) \leq \sum_{p=0}^{m} \sigma_n^p(u)\,\sigma_n^{m-p}(v).
\]
Par conséquent, pour tout $n$ et tout $r \geq 0$, $\prod_{i<n}(1 + r s_i(u+v)) \leq \prod_{i<n}(1 + r s_i(u)) \prod_{i<n}(1 + r s_i(v))$, et, pour $0 < p < 1$, $\sum_{i<n} s_i(u+v)^p \leq \sum_{i<n} s_i(u)^p + \sum_{i<n} s_i(v)^p$.
\end{theoreme}
\end{encadre}
L'énoncé tient tel que la page l'écrit, pour tout $m$, en dimension finie (Lean : \href{\leanblob/LinearAlgebra/Folder1.lean}{\texttt{sigma\_system}, \texttt{prod\_one\_add\_singularValues\_add\_le}, \texttt{sum\_singularValues\_rpow\_add\_le}}). Pour $m > n$, le premier membre est nul. La démonstration utilise les coefficients $\alpha_m(M) = \sum_{|K| = m} \det M_K$ du paragraphe précédent, pour des matrices carrées quelconques, et quatre lemmes de matrices.

\begin{lemme}\label{lem:1-matrices}\leavevmode
\begin{enumerate}
\item (Sylvester) Pour $X$ de taille $k \times l$ et $Y$ de taille $l \times k$, $\alpha_m(XY) = \alpha_m(YX)$.
\item Pour des matrices carrées $A$ et $D$, $\alpha_m\bigl(\begin{smallmatrix} A & 0 \\ 0 & D\end{smallmatrix}\bigr) = \sum_{p \leq m} \alpha_p(A)\,\alpha_{m-p}(D)$.
\item (Fischer) Si $M = \bigl(\begin{smallmatrix} A & B \\ B^* & D\end{smallmatrix}\bigr)$ est positive, $\det M \leq \det A \det D$.
\item (Cauchy--Schwarz) Pour $X$ de taille $k \times l$ et $Y$ de taille $l \times k$, on a $|\det XY|^2 \leq \det(XX^*) \det(Y^*Y)$.
\end{enumerate}
\end{lemme}

\begin{proof}
(1) Par définition, $\alpha_m(M)$ est le coefficient de $X^m$ dans $\det(1 + XM)$, et $\det(1 + X\,XY) = \det(1 + YX\,X)$ (identité de Sylvester, sur l'anneau des polynômes). (2) Le déterminant d'une matrice diagonale par blocs est le produit des déterminants des blocs : $\det(1 + XM)$ est le produit de $\det(1 + XA)$ et de $\det(1 + XD)$, dont on compare les coefficients. (3) Si $\det A = 0$, un vecteur $z \neq 0$ vérifie $Az = 0$ ; la positivité de $M$ donne alors $M(z, 0) = 0$, et $\det M = 0$. Sinon $A$ est définie positive, $\det M = \det A \det(D - B^*A^{-1}B)$ (complément de Schur), et $D - B^*A^{-1}B$, $B^*A^{-1}B$ sont positives ; la croissance du déterminant (démonstration des corollaires~2 et~3) donne $\det(D - B^*A^{-1}B) \leq \det D$. (4) La matrice $\bigl(\begin{smallmatrix} X \\ Y^* \end{smallmatrix}\bigr)\bigl(\begin{smallmatrix} X^* & Y \end{smallmatrix}\bigr) = \bigl(\begin{smallmatrix} XX^* & XY \\ Y^*X^* & Y^*Y \end{smallmatrix}\bigr)$ est positive, et l'inégalité $|\det T|^2 \leq \det P \det Q$ de la démonstration des corollaires~2 et~3 s'applique.
\end{proof}

\begin{lemme}[entrelacement]\label{lem:1-entrelacement}
Soient $s_0 \geq s_1 \geq \cdots \geq 0$, $S = \operatorname{diag}(s_0, \ldots, s_{d-1})$ et $\Psi$ une matrice $d \times d$ telle que $\|\Psi z\|^2 \leq \sum_{j<n} |z_j|^2$ pour tout $z \in \mathbb C^d$. Alors
\[
  \alpha_p(\Psi^* S \Psi) \leq \sum_{\substack{t \subseteq \{0, \ldots, n-1\} \\ |t| = p}} \ \prod_{i \in t} s_i .
\]
\end{lemme}

\begin{proof}
La matrice $N = \Psi^* S \Psi$ est hermitienne positive ; soient $\lambda_0 \geq \cdots \geq \lambda_{d-1} \geq 0$ ses valeurs propres et $(b_l)$ une base orthonormée de vecteurs propres associés. En diagonalisant $N$ par une matrice unitaire $U$, le lemme~\ref{lem:1-matrices}~(1) donne $\alpha_p(N) = \alpha_p(\operatorname{diag}(\lambda))$, c'est-à-dire la fonction symétrique élémentaire de degré $p$ des $\lambda_i$. Celle-ci croît avec chacune de ses variables positives ; il suffit donc de montrer que $\lambda_i \leq s_i$ si $i < n$ et que $\lambda_i = 0$ si $i \geq n$. C'est l'argument de dimension du principe du min-max. Fixons $i$ et imposons à $z \in \mathbb C^d$ les conditions $\langle b_l, z\rangle = 0$ pour $l > i$, et $(\Psi z)_k = 0$ pour $k < i$ si $i < n$, ou $z_k = 0$ pour $k < i$ si $i \geq n$. Cela fait $(d - 1 - i) + i < d$ équations linéaires : il existe $z \neq 0$ qui les vérifie. D'une part, $\langle z, Nz\rangle = \sum_l \lambda_l |\langle b_l, z\rangle|^2$, où seuls les $l \leq i$ comptent et $\lambda_l \geq \lambda_i$, d'où $\langle z, Nz\rangle \geq \lambda_i \|z\|^2$. D'autre part, $\langle z, Nz\rangle = \sum_k s_k |(\Psi z)_k|^2$. Si $i < n$, les termes $k < i$ sont nuls et $s_k \leq s_i$ pour $k \geq i$, d'où $\langle z, Nz\rangle \leq s_i \|\Psi z\|^2 \leq s_i \|z\|^2$. Si $i \geq n$, les $z_j$ d'indice $j < n \leq i$ sont nuls, donc $\Psi z = 0$ par l'hypothèse, et $\langle z, Nz\rangle = 0$. On divise par $\|z\|^2 > 0$.
\end{proof}

\begin{proof}[Démonstration du théorème]
Posons $T = u + v$ ; soient $(e_j, f_j)$ ses vecteurs de Schmidt (conventions du début de la section), et $x_j = e_j$, $y_j = f_j$ pour $j < n$, $x_j = y_j = 0$ pour $n \leq j < d$. Pour $w : E \to F$ linéaire, notons $C_w$ la matrice $d \times d$ de coefficients $\langle y_i, w x_j\rangle$.

\emph{Le premier membre.} Le lemme~\ref{lem:1-schmidt} montre que $C_T$ est diagonale, de coefficients $s_j(T)$ pour $j < n$ et $0$ ensuite. Ses mineurs principaux sont des produits de coefficients diagonaux, et $\sigma_n^m(T) = \alpha_m(C_T)$, les $s_j(T)$ d'indice $j \geq d$ étant nuls.

\emph{Factorisation.} Soient $w \in \{u, v\}$, $(e_k(w), f_k(w))$ ses vecteurs de Schmidt et $S_w = \operatorname{diag}(s_k(w))$. En écrivant $x_j = \sum_k \langle e_k(w), x_j\rangle\, e_k(w)$ et $w\,e_k(w) = s_k(w) f_k(w)$, on obtient $\langle y_i, w x_j\rangle = \sum_k \langle y_i, f_k(w)\rangle\, s_k(w)\, \langle e_k(w), x_j\rangle$, c'est-à-dire
\[
  C_w = (S_w^{1/2} \Phi_w)^* (S_w^{1/2} \Psi_w), \qquad \Phi_w = \bigl(\langle f_k(w), y_j\rangle\bigr)_{k,j}, \quad \Psi_w = \bigl(\langle e_k(w), x_j\rangle\bigr)_{k,j}.
\]
Comme $C_T = C_u + C_v$, on a $C_T = G^* H$, où $H$ (resp.\ $G$) est la matrice $2d \times d$ formée des blocs $S_u^{1/2}\Psi_u$ et $S_v^{1/2}\Psi_v$ (resp.\ $S_u^{1/2}\Phi_u$ et $S_v^{1/2}\Phi_v$) placés l'un sous l'autre.

\emph{Cauchy--Schwarz et Fischer.} Par le lemme~\ref{lem:1-matrices}~(1),
\[ \alpha_m(C_T) = \alpha_m(HG^*) = \sum_K \det(H_K G_K^*), \]
où $K$ parcourt les parties à $m$ éléments des deux copies de $\{0, \ldots, d-1\}$ et $H_K$ désigne les lignes de $H$ d'indices dans $K$. Par~(4), $|\det(H_K G_K^*)|^2 \leq \det(HH^*)_K \det(GG^*)_K$. La matrice $(HH^*)_K$ est positive, et ses lignes se répartissent entre les deux copies ; par~(3), $\det(HH^*)_K \leq \det(P_H)_K$, où $P_H$ est la partie diagonale par blocs de $HH^*$, de blocs $S_u^{1/2}\Psi_u\Psi_u^*S_u^{1/2}$ et $S_v^{1/2}\Psi_v\Psi_v^*S_v^{1/2}$. De même pour $G$. L'inégalité de Cauchy--Schwarz sur la somme en $K$ donne
\[
  \sigma_n^m(T) \leq \alpha_m(P_H)^{1/2}\, \alpha_m(P_G)^{1/2}.
\]

\emph{Entrelacement.} Par~(2), $\alpha_m(P_H) = \sum_p \alpha_p(S_u^{1/2}\Psi_u\Psi_u^*S_u^{1/2})\, \alpha_{m-p}(S_v^{1/2}\Psi_v\Psi_v^*S_v^{1/2})$, et par~(1), $\alpha_p(S_w^{1/2}\Psi_w\Psi_w^*S_w^{1/2}) = \alpha_p(\Psi_w^* S_w \Psi_w)$. Pour $z \in \mathbb C^d$, $(\Psi_w z)_k = \langle e_k(w), \sum_j z_j x_j\rangle$ ; le lemme~\ref{lem:1-bessel} et l'orthogonalité des $x_j$, de normes $\leq 1$ et nuls pour $j \geq n$, donnent $\|\Psi_w z\|^2 \leq \|\sum_j z_j x_j\|^2 \leq \sum_{j<n} |z_j|^2$. Le lemme~\ref{lem:1-entrelacement} donne alors $\alpha_p(\Psi_w^* S_w \Psi_w) \leq \sigma_n^p(w)$. Les $f_k(w)$ et les $y_j$ vérifient les mêmes hypothèses, et le même raisonnement vaut pour $G$. Les deux facteurs sont donc majorés par $\sum_p \sigma_n^p(u)\,\sigma_n^{m-p}(v)$, d'où~(16). La forme produit s'en déduit par l'énoncé \q{du système~(16) à la forme produit~(15)}, et la sous-additivité de $S_p$ par le théorème des pages~128 et~129.
\end{proof}

\begin{remarque}
La page majore $\|(\Lambda^p u) \wedge (\Lambda^q v)\|_1$ par $p!\,q!\,\|\Lambda^p u\|_1\|\Lambda^q v\|_1/(p+q)!$, en déduit la formule encadrée~(14), $\alpha_n(|u+v|) \leq \sum_p \alpha_p(|u|)\,\alpha_{n-p}(|v|)$, puis~(16) par la proposition~3. La démonstration ci-dessus garde le développement de $\Lambda^m(u+v)$, écrit avec des mineurs principaux, mais ne sépare jamais les termes mixtes : la factorisation de $C_T$ à travers $\mathbb C^{2d}$ range $u$ et $v$ dans deux blocs, et c'est l'inégalité de Fischer qui les sépare ; la constante $p!\,q!/(p+q)!$ n'apparaît pas. Le lemme~\ref{lem:1-entrelacement} est la moitié de la proposition~3 qui sert, la majoration de $|\alpha_m|$ d'une compression de $w$ par $\sigma_n^m(w)$, pour des compressions par des familles orthogonales de normes $\leq 1$. Lean écrit $C_w$ (\texttt{compr}), sa factorisation (\texttt{compr\_eq}), $\sigma_n^m(T) \leq \operatorname{Re} \alpha_m(C_T)$ (\texttt{sigma\_le\_alpha\_compr}), les points~(1) à~(4) du lemme~\ref{lem:1-matrices} (\texttt{alpha\_mul\_comm}, \texttt{alpha\_fromBlocks\_zero}, \texttt{det\_fromBlocks\_le} et sa forme \texttt{det\_le\_det\_blockMask}, \texttt{norm\_det\_mul\_sq\_le}), l'étape de Cauchy--Schwarz et Fischer (\texttt{norm\_alpha\_mul\_conjTranspose\_le}) et l'entrelacement (\texttt{eigenvalues}$_0$\texttt{\_le\_of\_conj\_diagonal}, \texttt{alpha\_conj\_diagonal\_le}, avec l'hypothèse de Bessel \texttt{gramMat\_bound}). Les lemmes de matrices sont écrits sur $\mathbb C$ ; le cas réel s'en déduit par complexification (énoncé suivant), et la proposition~3 comme borne supérieure fait l'objet de l'énoncé d'après. Ne sont pas formalisés la formule~(14) pour des opérateurs à trace et le passage aux opérateurs compacts, énoncé plus bas.
\end{remarque}

\noindent\emph{L'idée.} Une application réelle et sa complexifiée ont la même matrice ; $u^*u$ et $u_{\mathbb C}^* u_{\mathbb C}$ ont donc le même polynôme caractéristique, donc les mêmes valeurs singulières, et le système réel se lit sur le système complexe.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 71 à 73, le système (16) sur $\mathbb R$\pisteresolue{1-sigma-nm-system}]
Soient $E$, $F$ des espaces euclidiens réels de dimension finie et $u, v : E \to F$ linéaires. Pour tous entiers $n$ et $m$, $\sigma_n^m(u+v) \leq \sum_{p=0}^{m} \sigma_n^p(u)\,\sigma_n^{m-p}(v)$ ; par conséquent la forme produit~(15) vaut pour tout $n$ et tout $r \geq 0$, et $\sum_{i<n} s_i(u+v)^p \leq \sum_{i<n} s_i(u)^p + \sum_{i<n} s_i(v)^p$ pour $0 < p < 1$.
\end{theoreme}
\end{encadre}
L'énoncé tient tel que la page l'écrit (Lean : \href{\leanblob/LinearAlgebra/Folder1.lean}{\texttt{sigma\_system\_real}, \texttt{prod\_one\_add\_singularValues\_add\_le\_real}, \texttt{sum\_singularValues\_rpow\_add\_le\_real}}).
\begin{proof}
On complexifie. Soient $M$ la matrice réelle de $u$ dans des bases orthonormées de $E$ et de $F$, et $u_{\mathbb C} : \mathbb C^{\dim E} \to \mathbb C^{\dim F}$ l'application de matrice $M$ lue sur $\mathbb C$. La matrice de $u^*u$ dans la base orthonormée de $E$ est $M^{\mathsf T} M$, celle de $u_{\mathbb C}^* u_{\mathbb C}$ est $M^* M = M^{\mathsf T} M$ lue sur $\mathbb C$ : les deux opérateurs ont le même polynôme caractéristique, à l'inclusion $\mathbb R \subset \mathbb C$ près. Les valeurs propres d'un opérateur autoadjoint, rangées par ordre décroissant, sont les racines de ce polynôme ainsi rangées ; le polynôme réel est scindé sur $\mathbb R$, et ses racines dans $\mathbb C$ sont les mêmes. Donc $u^*u$ et $u_{\mathbb C}^*u_{\mathbb C}$ ont les mêmes valeurs propres, et $s_i(u_{\mathbb C}) = s_i(u)$ pour tout $i$. Comme $(u+v)_{\mathbb C} = u_{\mathbb C} + v_{\mathbb C}$, le théorème complexe appliqué à $u_{\mathbb C}$ et $v_{\mathbb C}$ donne~(16) ; (15) et la sous-additivité s'en déduisent comme sur $\mathbb C$.
\end{proof}

\noindent\emph{L'idée.} Composer $u$ avec une contraction $w$ de rang au plus $n$ revient à comprimer $u$ sur deux familles orthogonales de normes $\leq 1$, nulles à partir de l'indice $n$ ; l'inégalité de Cauchy--Schwarz sur les mineurs et l'entrelacement bornent alors $|\alpha_m(wu)|$ par $\sigma_n^m(u)$. La borne est atteinte par la contraction $w_0$ qui envoie $f_j$ sur $e_j$ pour $j < n$, $(e_j, f_j)$ étant les vecteurs de Schmidt de $u$ : $w_0 u$ a alors pour matrice la diagonale des $s_j(u)$, $j < n$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 72, la proposition~3 en dimension finie\pisteresolue{1-sigma-nm-system}]
Soient $E$, $F$ des espaces hilbertiens complexes de dimension finie, $u : E \to F$ linéaire et $m, n$ des entiers. Alors
\[
  \sigma_n^m(u) = \max\bigl\{ |\alpha_m(w u)| : w : F \to E \text{ linéaire},\ \|w\| \leq 1,\ \operatorname{rang} w \leq n \bigr\},
\]
où $\alpha_m(wu)$ est le coefficient de $X^m$ dans $\det(1 + X\,wu)$, calculé dans une base quelconque de $E$.
\end{theoreme}
\end{encadre}
L'énoncé tient tel que la page l'écrit, sous la forme de la première égalité ; la page le pose pour $0 \leq m \leq n$, et il vaut pour tous $m$, $n$, les deux membres étant nuls si $m > n$. La borne supérieure est atteinte, comme la page le montre avec $v_n = \sum_1^n \bar f_i \otimes e_i$, le $w_0$ de la démonstration ci-dessous (Lean : \href{\leanblob/LinearAlgebra/Folder1.lean}{\texttt{isGreatest\_norm\_alpha\_comp}, \texttt{norm\_alpha\_comp\_le}}). La seconde forme, $\sup_w \alpha_m(|wu|)$, n'est pas formalisée.
\begin{proof}
Le coefficient $\alpha_m$ de la matrice d'un endomorphisme ne dépend pas de la base : un changement de base conjugue la matrice, et le lemme~\ref{lem:1-matrices}~(1) s'applique. \emph{Majoration.} Soit $w$ comme dans l'énoncé, et $w^* : E \to F$ son adjoint, contraction de même rang. Soient $(e_i, f_i)$ les vecteurs de Schmidt de $w^*$ et $t_i = s_i(w^*)$ ; alors $t_i \leq 1$, $t_i = 0$ pour $i \geq n$, et $w^* e_i = t_i f_i$. Dans la base $(e_i)$, la matrice de $wu$ a pour coefficients $\langle e_i, wu\,e_j\rangle = \langle w^* e_i, u e_j\rangle = t_i \langle f_i, u e_j\rangle$ ; elle s'écrit $DN$ avec $D = \operatorname{diag}(\sqrt{t_i})$ et $N_{ij} = \sqrt{t_i}\langle f_i, u e_j\rangle$, et $\alpha_m(DN) = \alpha_m(ND)$, où $(ND)_{ij} = \langle y_i, u x_j\rangle$ pour $x_j = \sqrt{t_j}\, e_j$ et $y_i = \sqrt{t_i}\, f_i$. Ces deux familles sont orthogonales, de normes $\leq 1$ et nulles à partir de l'indice $n$. Comme dans la démonstration du théorème complexe, la compression $(\langle y_i, u x_j\rangle)$ se factorise en $(S_u^{1/2}\Phi)^*(S_u^{1/2}\Psi)$ ; l'inégalité de Cauchy--Schwarz sur les mineurs (lemme~\ref{lem:1-matrices}~(4), sommée sur les parties $K$) et le lemme~\ref{lem:1-entrelacement} appliqué à chaque facteur donnent $|\alpha_m(ND)| \leq \sigma_n^m(u)^{1/2}\,\sigma_n^m(u)^{1/2}$. \emph{Égalité.} Soient $(e_j, f_j)$ les vecteurs de Schmidt de $u$ et $w_0 = \sum_{j<n} e_j \langle f_j, \cdot\rangle$ ; c'est une contraction par l'inégalité de Bessel, de rang $\leq n$, et la matrice de $w_0 u$ dans la base $(e_j)$ est la compression $C_u$, diagonale de coefficients $s_j(u)$ pour $j < n$ ; donc $\alpha_m(w_0 u) = \sigma_n^m(u)$.
\end{proof}

\begin{enonce}[Pages 71 et 72, opérateurs compacts\pisteresolue{1-sigma-nm-system}]\nonverifie
Soient $u, v$ des opérateurs compacts entre espaces de Hilbert. Pour $0 \leq m \leq n$, $\sigma_n^m(u+v) \leq \sum_{p=0}^{m} \sigma_n^p(u)\,\sigma_n^{m-p}(v)$, coefficient par coefficient ; ce système entraîne $\prod_{i \leq n}(1 + r s_i(u+v)) \leq \prod_{i \leq n}(1 + r s_i(u)) \prod_{i \leq n}(1 + r s_i(v))$ pour tout $r \geq 0$.
\end{enonce}
\begin{demopage}[pages 71 et 72]
La page majore $\|(\Lambda^p u) \wedge (\Lambda^q v)\|_1$ par
\[
  \frac{p!\,q!}{(p+q)!}\,\|\Lambda^p u\|_1\,\|\Lambda^q v\|_1
\]
et, en développant $\Lambda^n(u+v)$, obtient la formule encadrée~(14),
\[
  \alpha_n(|u+v|) \leq \sum_p \alpha_p(|u|)\,\alpha_{n-p}(|v|)
\]
(p.~71). La proposition~3 écrit $\sigma_n^m(u)$ comme borne supérieure de $|\alpha_m(wu)|$ sur les $w$ de norme $\leq 1$ et de rang $\leq n$ (p.~72). La formule~(14) appliquée à $wu + wv$, puis la proposition~3, donnent~(16), d'où~(15) coefficient par coefficient. La prose de la page~72 n'est lue, pour l'essentiel, qu'avec doute, et la page~71 porte en marge \q{à réviser}. En dimension finie complexe, l'énoncé est le théorème précédent ; pour des opérateurs compacts, il s'en déduirait en approchant $u$ et $v$ par des opérateurs de rang fini, ce que Lean ne fait pas.
\end{demopage}

\rubrique{Non démontré ici} La borne $p!\,q!/(p+q)!$ de la page~71 sur $\|(\Lambda^p u) \wedge (\Lambda^q v)\|_1$ et la formule~(14) pour des opérateurs à trace ; la seconde forme de la proposition~3, $\sup \alpha_m(|v_n u|)$, et la proposition~3 sur $\mathbb R$ (sur $\mathbb C$ en dimension finie, voir plus haut) ; le passage de la dimension finie aux opérateurs compacts entre espaces de Hilbert ; l'assertion de la page~73 sur l'optimalité du système ; la proposition~4 ; les pages~74 et~75, sur la sous-additivité des fonctions concaves des valeurs singulières ; les corollaires~2 et~3 des pages~123 et~124 pour des opérateurs nucléaires ; l'inégalité de Weyl, formule~(5) de la page~126, $\sum |\alpha_i|^p \leq S_p$ pour les valeurs propres $\alpha_i$, par la formule de Jensen et l'inégalité de Hölder des pages~130 à~139.
\section[Cote 113 : l'enveloppe de Karoubi et l'invariance de Morita]{Cote 113 : l'enveloppe de Karoubi et l'invariance de Morita\protect\verifie{CategoryTheory/Folder113}}\label{sec:113}

\rubrique{Le feuillet} La cote 113, \emph{Abelianization : notes manuscrites (s.d.)}, douze pages que l'inventaire date \q{[à partir de 1982]}, construit sous le titre \q{$\otimes$ dans Cat} le produit tensoriel de petites catégories $k$-linéaires, et montre qu'il calcule celui de leurs catégories de modules. Sur la page~3, pour $P$ petite catégorie $k$-additive, $P^k$ est \emph{défini} comme $\operatorname{Hom}_{\mathbf Z}(P^\circ, Ab)$, identifié à $\operatorname{Hom}_k(P^\circ, Ab_k)$ avec la parenthèse \q{ne dépend pas du choix de la str.\ $k$-additive}. Le plongement $P \hookrightarrow P^k$ est une \q{inclusion additive pl.\ fid.}, d'où \q{$\operatorname{Kar} P \approx \mathrm{Ul}\operatorname{Proj}(P^{k})$}, les deux lettres devant \q{Proj} n'étant pas identifiées. Une note en marge ajoute \q{$P \to \operatorname{Kar} P$ induit $(\operatorname{Kar} P)^{k} \overset{\sim}{\to} P^{k}$} (\lot{113}{1}{3}). La lecture modernisée comprend la première équivalence comme $\operatorname{Kar}(P) \simeq \operatorname{Proj}_{\mathrm{tf}}(P^k)$, les projectifs de type fini, et nomme l'ensemble invariance de Morita.

\rubrique{Conventions}
\begin{definition}
Soit $P$ une catégorie. Son \emph{enveloppe de Karoubi} $\operatorname{Kar} P$ a pour objets les couples $(X, e)$ formés d'un objet $X$ de $P$ et d'un idempotent $e = e^2$ de $\operatorname{End}(X)$, et pour flèches $(X, e) \to (Y, e')$ les $f : X \to Y$ tels que $e' f = f = f e$ ; la composition est celle de $P$, et l'identité de $(X, e)$ est $e$. Le foncteur $\iota : P \to \operatorname{Kar} P$ envoie $X$ sur $(X, \mathrm{id}_X)$. Une catégorie est \emph{karoubienne} si tout idempotent s'y scinde. Si $P$ est préadditive, $\operatorname{Kar} P$ l'est aussi, ses groupes de flèches étant des sous-groupes de ceux de $P$.
\end{definition}

\rubrique{Énoncés}
\begin{enonce}[Page 3, la note marginale]
Soient $P$ une catégorie préadditive et $\mathcal D$ une catégorie préadditive karoubienne, par exemple $Ab$ ou la catégorie des $k$-modules. La restriction le long de $\iota^\circ : P^\circ \to (\operatorname{Kar} P)^\circ$ est une équivalence de la catégorie des foncteurs additifs $(\operatorname{Kar} P)^\circ \to \mathcal D$ sur celle des foncteurs additifs $P^\circ \to \mathcal D$. Pour $\mathcal D = Ab$, c'est l'équivalence $(\operatorname{Kar} P)^k \simeq P^k$, avec la définition $P^k = \operatorname{Hom}_{\mathbf Z}(P^\circ, Ab)$ de la page.
\end{enonce}

\begin{lemme}\label{lem:113-univ}
Soient $P$ une catégorie et $\mathcal D$ une catégorie karoubienne. La restriction le long de $\iota : P \to \operatorname{Kar} P$ est une équivalence de la catégorie des foncteurs $\operatorname{Kar} P \to \mathcal D$ sur celle des foncteurs $P \to \mathcal D$.
\end{lemme}

\begin{proof}
C'est la propriété universelle classique de l'enveloppe de Karoubi, complétion libre par les rétractes : un foncteur $G : P \to \mathcal D$ se prolonge en envoyant $(X, e)$ sur l'objet par lequel se scinde l'idempotent $G(e)$, et ce prolongement est unique à isomorphisme unique près. On ne la redémontre pas ici.
\end{proof}

\[
\begin{tikzcd}
P \arrow[r, "\iota"] \arrow[rd, "G"'] & \operatorname{Kar} P \arrow[d, dashed, "\overline G"] \\
& \mathcal D
\end{tikzcd}
\qquad \overline G \circ \iota \simeq G,\quad \overline G(X, e) = \text{l'objet par lequel se scinde } G(e).
\]

\begin{lemme}\label{lem:113-op}
Il existe un isomorphisme de catégories $\operatorname{Kar}(P^\circ) \to (\operatorname{Kar} P)^\circ$, bijectif sur les objets, qui fait commuter les plongements : le composé $P^\circ \xrightarrow{\iota_{P^\circ}} \operatorname{Kar}(P^\circ) \to (\operatorname{Kar} P)^\circ$ est $\iota_P^\circ$.
\end{lemme}

\begin{proof}
Un objet de $\operatorname{Kar}(P^\circ)$ est un couple $(X, e)$ où $e$ est un idempotent de $\operatorname{End}_{P^\circ}(X) = \operatorname{End}_P(X)$ ; on l'envoie sur l'objet $(X, e)$ de $(\operatorname{Kar} P)^\circ$. Une flèche $(X, e) \to (Y, e')$ de $\operatorname{Kar}(P^\circ)$ est une flèche $f : Y \to X$ de $P$ telle que $f e' = f = e f$, c'est-à-dire exactement une flèche $(Y, e') \to (X, e)$ de $\operatorname{Kar} P$, ou encore une flèche $(X, e) \to (Y, e')$ de $(\operatorname{Kar} P)^\circ$ ; on l'envoie sur elle-même. Ce foncteur respecte identités et compositions, il est bijectif sur les objets et sur chaque ensemble de flèches. Sur $X \in P$, les deux composés donnent $(X, \mathrm{id}_X)$, et sur les flèches l'identité.
\end{proof}

\begin{lemme}\label{lem:113-restr}
Pour $\mathcal D$ karoubienne, la restriction le long de $\iota_P^\circ : P^\circ \to (\operatorname{Kar} P)^\circ$ est une équivalence de la catégorie des foncteurs $(\operatorname{Kar} P)^\circ \to \mathcal D$ sur celle des foncteurs $P^\circ \to \mathcal D$.
\end{lemme}

\begin{proof}
Par le lemme~\ref{lem:113-op}, cette restriction est la composée de la restriction le long de l'isomorphisme $\operatorname{Kar}(P^\circ) \to (\operatorname{Kar} P)^\circ$, qui est une équivalence, et de la restriction le long de $\iota_{P^\circ}$, qui en est une par le lemme~\ref{lem:113-univ} appliqué à $P^\circ$.
\end{proof}

\begin{lemme}\label{lem:113-decomp}
Toute flèche $f : (X, e) \to (Y, e')$ de $\operatorname{Kar} P$ s'écrit $f = p' \circ \iota(f) \circ j$, où $j : (X, e) \to (X, \mathrm{id})$ et $p' : (Y, \mathrm{id}) \to (Y, e')$ sont les flèches données par $e$ et par $e'$.
\end{lemme}

\generalpool{CategoryTheoryToolkit}{KaroubiAdditiveFunctors}

\begin{lemme}\label{lem:113-add}
Soient $P$ et $\mathcal D$ préadditives et $F : (\operatorname{Kar} P)^\circ \to \mathcal D$ un foncteur. Si $F \circ \iota^\circ$ est additif, $F$ l'est.
\end{lemme}

\begin{proof}
Par le lemme~\ref{lem:113-decomp}, pour toute flèche $h : (X, e) \to (Y, e')$ de $\operatorname{Kar} P$, on a $F(h) = F(j) \circ (F \circ \iota^\circ)(h) \circ F(p')$, les flèches $j$ et $p'$ ne dépendant que de la source et du but de $h$, et $h$ étant regardée à droite comme une flèche $Y \to X$ de $P^\circ$. Pour deux flèches $h_1, h_2$ de même source et de même but, la somme dans $\operatorname{Kar} P$ est la somme dans $P$ ; l'additivité de $F \circ \iota^\circ$ et la bilinéarité de la composition dans $\mathcal D$ donnent alors $F(h_1 + h_2) = F(h_1) + F(h_2)$.
\end{proof}

\begin{proof}[Démonstration de l'énoncé]
Les foncteurs additifs forment une sous-catégorie pleine de celle de tous les foncteurs. La restriction le long de $\iota^\circ$ étant pleinement fidèle sur tous les foncteurs par le lemme~\ref{lem:113-restr}, elle l'est sur les foncteurs additifs, et elle envoie un foncteur additif sur un foncteur additif. Elle est essentiellement surjective : soit $G : P^\circ \to \mathcal D$ additif ; par le lemme~\ref{lem:113-restr}, il existe $F : (\operatorname{Kar} P)^\circ \to \mathcal D$ et un isomorphisme $F \circ \iota^\circ \simeq G$ ; un foncteur isomorphe à un foncteur additif est additif, donc $F \circ \iota^\circ$ l'est, et $F$ est additif par le lemme~\ref{lem:113-add}. Les catégories $Ab$ et des $k$-modules sont préadditives et karoubiennes, tout idempotent y ayant une image.
\end{proof}

\begin{remarque}
L'énoncé ne demande ni que $P$ soit petite, ni que le but soit abélien. Il suffit que $P$ soit préadditive et $\mathcal D$ préadditive et karoubienne ; l'énoncé vaut en particulier pour les foncteurs additifs à valeurs dans les $k$-modules.
\end{remarque}

\begin{remarque}
L'enveloppe porte le nom de Karoubi, qui l'emploie en K-théorie en 1968 \cite{karoubi1968}. L'énoncé est l'invariance de la catégorie des modules par passage à cette enveloppe, déduite de sa propriété universelle. Le nom d'invariance de Morita renvoie à la caractérisation par Morita, en 1958, des anneaux dont les catégories de modules sont équivalentes \cite{morita1958}.
\end{remarque}

\begin{enonce}[Page 3, l'invariance de Morita sous sa forme $k$-linéaire]\verifie[\leanblobmain]{CategoryTheory/Folder113Linear}
Soient $k$ un anneau commutatif, $P$ une catégorie $k$-linéaire et $\mathcal D$ une catégorie $k$-linéaire karoubienne. La restriction le long de $\iota^\circ : P^\circ \to (\operatorname{Kar} P)^\circ$ est une équivalence de la catégorie des foncteurs additifs et $k$-linéaires $(\operatorname{Kar} P)^\circ \to \mathcal D$ sur celle des foncteurs additifs et $k$-linéaires $P^\circ \to \mathcal D$. Pour $\mathcal D$ la catégorie des $k$-modules, c'est l'énoncé $(\operatorname{Kar} P)^k \simeq P^k$ de la lecture.
\end{enonce}

\begin{proof}
L'enveloppe est $k$-linéaire : sur $\mathrm{Hom}((X, e), (Y, e'))$, on pose $r \cdot f = r f$, calculé dans $P$, et les idempotents l'absorbent, $e'(rf)e = r(e'fe) = rf$. La démonstration de l'énoncé additif s'applique alors mot pour mot. La seule étape nouvelle est l'analogue du lemme~\ref{lem:113-add} : par la décomposition $F(h) = F(j) \circ (F \circ \iota^\circ)(h) \circ F(p')$, si $F \circ \iota^\circ$ est $k$-linéaire, $F$ l'est aussi.
\end{proof}

\noindent La structure $k$-linéaire de l'enveloppe de Karoubi est celle de la bibliothèque d'AxiomMath \cite{axiomstacks}, dans le fichier des motifs de Chow (Stacks, étiquette 0FGA). Voir \texttt{linear\_of\_toKaroubi\_op}, \texttt{morita\_linear} et \texttt{morita\_linear\_module} dans \href{\leanblobmain/CategoryTheory/Folder113Linear.lean}{\texttt{Folder113Linear.\allowbreak{}lean}}.

\rubrique{Non démontré ici} L'indépendance de la structure $k$-additive ; l'équivalence $\mathrm{Kar}\,P \simeq \mathrm{Proj}_{\mathrm{tf}}(P^k)$ ; le théorème de Freyd--Mitchell ; l'énoncé 2-fonctoriel ; les pages~5 à~12 (produit tensoriel, contre-exemple~($\circledast$), produit dérivé).

\part{Théorie de la dualité}
\lettres{Aucune lettre du fonds ne porte sur la cote 125, que l'inventaire date \q{[avant 1970]}. Deux lettres situent la dualité dans ces années. Le 10 décembre 1965, il envoie à Deligne une démonstration plus simple de la dualité en cohomologie $p$-adique et sa forme relative (\lot{5}{3}{49}). Le 4 août 1969, Hartshorne lui écrit sur les notes de Jouanolou destinées à SGA~5 (\lot{37}{3}{53}).}
\section[Cote 43 : polynômes additifs modulo $F - 1$ et perfection, cohomologie locale de $\mathbb G_a$]{Cote 43 : polynômes additifs modulo $F - 1$ et perfection, cohomologie locale de $\mathbb G_a$\protect\verifie{RingTheory/Folder43}}\label{sec:43}

\rubrique{Le feuillet} La cote 43, \emph{Dualité des groupes. Jacobiennes généralisées etc}, réunit des liasses sur le corps de classes, les jacobiennes généralisées de Rosenlicht, la dualité de Cartier et les accouplements de Tate et de Lang ; la carte la date de 1964--1965. Aux pages~165 à~169, un lemme identifie $\mathrm{Ext}^1_{S\text{-gr}}(G, \Gamma)$ aux classes primitives de $H^1(G, \Gamma)$, puis la page~169 écrit, pour une base $S$ de caractéristique~$p$ (\lot{43}{9}{165}) :
\[
\mathrm{Ext}^1_{S\text{-gr}}(\mathbb G_a, \mathbb Z/p\mathbb Z) \simeq \Gamma(S, \mathcal O^{p^{-\infty}}), \qquad \mathcal O^{p^{-\infty}} = \varinjlim\bigl(\mathcal O \xrightarrow{x \mapsto x^p} \mathcal O \xrightarrow{x \mapsto x^p} \cdots\bigr).
\]
Pour voir d'où vient la perfection, on observe qu'une extension de $\mathbb G_a$ par $\mathbb Z/p\mathbb Z$ sur $S = \mathrm{Spec}\,R$ est un revêtement d'Artin--Schreier $x^p - x = f(t)$, et elle est compatible à l'addition quand $f$ est un \emph{polynôme additif}, $f(t) = \sum_i a_i t^{p^i}$ ; deux tels $f$ donnent la même classe quand ils diffèrent d'un $g^p - g$, $g$ additif. La lecture remarque que, modulo ces $g^p - g$, tout polynôme additif se ramène à un seul terme $a\,t$ avec $a$ dans la perfection. On démontre ici ce cœur algébrique, sur une base affine quelconque.

\rubrique{Conventions} Soient $p$ premier et $R$ un anneau commutatif de caractéristique~$p$. On note $R\{F\}$ le groupe des polynômes additifs $\sum_i a_i t^{p^i}$, suites presque nulles $(a_i)$ d'éléments de $R$. La composition à gauche par $F : t \mapsto t^p$ envoie $\sum a_i t^{p^i}$ sur $\sum a_i^p t^{p^{i+1}}$, qui est $(\sum a_i t^{p^i})^p$ en caractéristique~$p$ ; on pose $D = F - 1$, de sorte que $D(f) = f^p - f$. La perfection $R^{p^{-\infty}}$ est l'ensemble des classes de couples $(i, a)$, où $(i, a)$ représente $a^{p^{-i}}$ et $(i + 1, a^p)$ s'identifie à $(i, a)$ ; on note $[a]_i$ cette classe.

\rubrique{Énoncés} \emph{L'idée.} Composer par $F$ ne change pas la classe modulo $F - 1$ : $a\,t^{p^N}$ est congru à $a^p\,t^{p^{N+1}}$, et en montant assez haut tout polynôme additif se ramène à un seul terme $c\,t^{p^M}$. Monter d'un cran remplace $c$ par $c^p$, comme l'identification de $(i, a)$ à $(i + 1, a^p)$ dans la perfection ; un terme dont le coefficient s'annule après quelques puissances de Frobenius est donc absorbé par $F - 1$.

\begin{encadre}
\begin{theoreme*}[D'après la lecture des pages 165 à 169, $S$ affine\piste{43-ext-ga-zp-perfection}]
L'application $\Phi : R\{F\} \to R^{p^{-\infty}}$, $\sum_i a_i t^{p^i} \mapsto \sum_i [a_i]_i$, est un homomorphisme surjectif de groupes, de noyau exactement l'image de $D = F - 1$. Elle induit un isomorphisme de groupes
\[
R\{F\}/(F - 1)R\{F\} \;\simeq\; R^{p^{-\infty}}.
\]
De plus, modulo l'image de $D$, tout polynôme additif est égal à un seul terme $c\,t^{p^M}$, pour tout $M$ assez grand.
\end{theoreme*}
\end{encadre}

\begin{proof}
L'application $a \mapsto [a]_i$ est additive : $[a]_i + [b]_i = [a^{p^i} + b^{p^i}]_{2i} = [(a + b)^{p^i}]_{2i} = [a + b]_i$, par la règle de somme de la perfection et l'additivité de Frobenius. Donc $\Phi$ est additive. Elle tue l'image de $D$ : $\Phi(F(a\,t^{p^i})) = [a^p]_{i+1} = [a]_i$, d'où $\Phi \circ F = \Phi$ et $\Phi \circ D = 0$. Elle est surjective, puisque $[a]_n = \Phi(a\,t^{p^n})$.

Pour le noyau, on monte d'un cran : $a\,t^{p^N} - a^p\,t^{p^{N+1}} = -D(a\,t^{p^N})$, et par récurrence $a\,t^{p^N} \equiv a^{p^z}\,t^{p^{N+z}}$ modulo l'image de $D$ pour tout $z$. Un polynôme $\sum_{i \leq N} a_i t^{p^i}$ est donc congru à $c\,t^{p^M}$ pour tout $M \geq N$, avec $c = \sum_i a_i^{p^{M-i}}$ : c'est la dernière assertion. Si $\Phi(f) = 0$ et $f \equiv c\,t^{p^M}$, alors $[c]_M = 0$ dans la perfection, ce qui signifie $c^{p^z} = 0$ pour un $z$. Alors $c\,t^{p^M} \equiv c^{p^z} t^{p^{M+z}} = 0$, et $f$ est dans l'image de $D$. L'isomorphisme s'en déduit par passage au quotient.
\end{proof}

\begin{remarque}
Aucune hypothèse de réduction ni de noethérianité n'intervient : les éléments $x$ tels que $x^{p^z} = 0$, qui forment le noyau de $R \to R^{p^{-\infty}}$, sont absorbés par $F - 1$. La parenthèse de la page qui semble évoquer \q{l'hypothèse noethérienne} n'a donc pas lieu d'être pour ce cœur algébrique. En Lean, $R\{F\}$ est représenté par les suites presque nulles, et l'identification $D(f) = f^p - f$ avec le polynôme est vérifiée dans $R[t]$.
\end{remarque}

\subsection*{La cohomologie locale de $\mathbb G_a$ sur un anneau local régulier\protect\verifie[\leanblobmain]{RingTheory/Folder43LocalCohomology}}

Aux pages~70 à~74 (\lot{43}{4}{70}), pour un anneau local régulier $A$ de dimension~$d$ contenant un corps algébriquement clos~$k$, de point fermé~$\mathfrak a$, et un groupe algébrique commutatif $G$ sur~$k$, Grothendieck montre que la cohomologie locale $H^i_{\mathfrak a}(\operatorname{Spec} A, G)$ est nulle pour $i \neq d$. L'argument dévisse $G$ : le quotient abélien donne sur $\operatorname{Spec} A - \mathfrak a$ un faisceau constant, donc flasque ; $\mathbb G_m$ ne contribue pas, $A$ étant factoriel ; la partie unipotente se dévisse en copies de $\mathbb G_a$. Pour $\mathbb G_a$, la page~72 (\lot{43}{4}{72}) écrit, dans une prose de lecture incertaine, que les $H^1(\operatorname{Spec} A - \mathfrak a, \mathbb G_a)$ sont nuls si $\dim A > 2$ et non si $\dim A = 2$ ; la page~73 écrit $H^i(\operatorname{Spec} A - \mathfrak a, \mathbb G_a) = 0$ pour $i \neq \dim A - 1$, et la page~74 $H^i_A(G) = H^{i-1}(\operatorname{Spec} A - \mathfrak m_A, G)$ pour $A$ de dimension $\geq 2$. Pour $G = \mathbb G_a$ et $i \geq 1$, c'est dire, dans les termes de l'édition, que $H^{i+1}_{\mathfrak m}(A)$ est nul hors de $i = d - 1$ ; les feuillets n'écrivent pas cette identification. C'est sur ce point que repose le dévissage, et on le démontre ici pour tout anneau local régulier, sans corps de base.

\noindent\emph{Conventions.} Soient $A$ un anneau noethérien et $I$ un idéal de~$A$. Les \emph{sections à support dans $V(I)$} d'un $A$-module $M$ sont les $x \in M$ annulés par une puissance de~$I$ ; on note $H^i_I(M)$ les foncteurs dérivés à droite de ce foncteur, évalués en~$M$. Une seconde définition (Stacks, Tag~0A6Q) prend pour $R\Gamma_I$ l'adjoint à droite de l'inclusion, dans la catégorie dérivée $D(A)$, des complexes dont la cohomologie est à support dans $V(I)$. Sur un anneau noethérien, les deux définitions donnent les mêmes modules (Tag~0955). La \emph{profondeur} de $M$ le long de $I$ est la longueur maximale d'une suite $M$-régulière formée d'éléments de~$I$. Pour $A$ local, d'idéal maximal $\mathfrak m$, on écrit $H^i_{\mathfrak m}(A)$.

\noindent\emph{L'idée.} Un anneau local régulier est de Cohen--Macaulay : $\mathfrak m$ contient une suite régulière de longueur~$d$, et la cohomologie locale s'annule au-dessous de cette profondeur, car un élément régulier agit injectivement sur des modules dont chaque élément est tué par une de ses puissances. Au-dessus, $\mathfrak m$ est le radical d'un idéal à $d$ générateurs, et le complexe de Čech de ces générateurs, qui calcule la cohomologie locale, s'arrête en degré~$d$.

\begin{encadre}
\begin{theoreme}[d'après la page 72, le cas $G = \mathbb G_a$\piste{43-local-cohomology-concentration}]\label{thm:43-ga}
Soit $A$ un anneau local régulier de dimension de Krull $d$, d'idéal maximal $\mathfrak m$. Pour tout entier $i \neq d$, on a $H^i_{\mathfrak m}(A) = 0$, dans l'une et l'autre des deux définitions.
\end{theoreme}
\end{encadre}

\begin{proof}
Un anneau local régulier est de Cohen--Macaulay (EGA~$0_{\mathrm{IV}}$, 17.1.3) : sa profondeur le long de $\mathfrak m$ est égale à sa dimension~$d$.

Pour $i < d$, on utilise l'annulation au-dessous de la profondeur (Tag~0AVZ) : si $\mathfrak m$ contient une suite $M$-régulière de longueur~$r$, $H^i_{\mathfrak m}(M) = 0$ pour $i < r$. On le voit par récurrence sur~$r$. Si $f \in \mathfrak m$ est $M$-régulier, un élément de $M$ annulé par une puissance de $\mathfrak m$ l'est par une puissance de~$f$, donc est nul : $H^0_{\mathfrak m}(M) = 0$. La suite exacte $0 \to M \xrightarrow{f} M \to M/fM \to 0$ donne la suite exacte $H^{i-1}_{\mathfrak m}(M/fM) \to H^i_{\mathfrak m}(M) \xrightarrow{f} H^i_{\mathfrak m}(M)$, et $M/fM$ a une suite régulière de longueur $r - 1$ dans~$\mathfrak m$. Par récurrence, la multiplication par $f$ est injective sur $H^i_{\mathfrak m}(M)$ pour $i < r$. Or tout élément de $H^i_{\mathfrak m}(M)$ est annulé par une puissance de $\mathfrak m$, donc par une puissance de~$f$ : ce module est nul. Avec $M = A$ et $r = d$, $H^i_{\mathfrak m}(A) = 0$ pour $i < d$.

Pour $i > d$, on utilise la dimension. Par le théorème des idéaux principaux de Krull, $\mathfrak m$ est le radical d'un idéal $(x_1, \ldots, x_d)$ engendré par $d$ éléments, un système de paramètres. Les sections à support ne dépendent que de $V(I)$, de sorte que $H^i_{\mathfrak m} = H^i_{(x_1, \ldots, x_d)}$, et la cohomologie locale le long d'un idéal engendré par $d$ éléments se calcule par le complexe de Čech de $x_1, \ldots, x_d$, nul en degré $> d$. Donc $H^i_{\mathfrak m}(A) = 0$ pour $i > d$. Les deux annulations sont établies dans deux définitions différentes, la première pour les foncteurs dérivés, la seconde pour l'adjoint ; la comparaison (Tag~0955) les transporte de l'une à l'autre.
\end{proof}

\begin{remarque}
L'hypothèse d'un corps algébriquement clos, que l'édition ajoute au théorème des pages~70 à~73, ne sert qu'au dévissage de $G$ ; elle n'intervient pas pour $\mathbb G_a$, et le corps résiduel est quelconque. Le module $H^i_{\mathfrak m}(A)$ est la cohomologie locale du module~$A$. La page écrit $H^i_{\mathfrak a}(\operatorname{Spec} A, \mathbb G_a)$, la cohomologie de Zariski à support dans $\{\mathfrak a\}$ du faisceau $\mathcal O_X$, $X = \operatorname{Spec} A$. Les deux coïncident pour les faisceaux quasi-cohérents, mais les bibliothèques n'ont cette comparaison que sous l'hypothèse que $M \mapsto \widetilde M$ envoie les modules injectifs sur des faisceaux injectifs, ou pour $d \leq 1$ ; l'énoncé démontré est celui du module.
\end{remarque}

\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Lean démontre le théorème~\ref{thm:43-ga} dans \href{\leanblobmain/RingTheory/Folder43LocalCohomology.lean}{\texttt{Folder43LocalCohomology.\allowbreak{}lean}}, espace \texttt{Grothendieck.\allowbreak{}Folder43}, sur la bibliothèque Stacks : \texttt{isZero\_localCohomology\_of\_ne} pour la définition par adjonction (Tag~0A6Q), \texttt{isZero\_localCohomologyWithSupportIn\_of\_ne} pour les foncteurs dérivés des sections à support dans $V(\mathfrak m)$. La démonstration suit celle qui est donnée ici : Cohen--Macaulay, annulation au-dessous de la profondeur, annulation au-dessus de la dimension par le théorème de Krull, comparaison des deux définitions. Seuls les axiomes \texttt{propext}, \texttt{Classical.choice} et \texttt{Quot.sound} interviennent.\par\endgroup

La première note marginale de la page~74 rattache la représentabilité de la jacobienne locale à l'annulation de la cohomologie locale en bas degré : \q{fait pour $H^j_A(G) = 0$ si $j < i$ lorsque $A$ est régulier}, chaque mot de lecture incertaine (révision du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; \lot{43}{4}{74}). La raison est que cette annulation rend $G \mapsto H^i_A(G)$ exact à gauche.

\noindent\emph{L'idée.} Dans la suite exacte longue d'une suite exacte courte $0 \to G' \to G \to G'' \to 0$, le terme qui précède $H^d(G')$ est $H^{d-1}(G'')$ ; s'il est nul, $H^d(G') \to H^d(G)$ est injectif.

\begin{encadre}
\begin{enonce}[D'après la marge de la page 74, l'exactitude à gauche de $H^d$\piste{43-local-cohomology-concentration}]\verifie[\leanblobmain]{RingTheory/Folder43LeftExact}
Soient $\mathcal C$ et $\mathcal D$ des catégories abéliennes et $(H^i)_{i \in \mathbf Z}$ des foncteurs $\mathcal C \to \mathcal D$ munis d'une suite exacte longue : pour toute suite exacte courte $0 \to G' \to G \to G'' \to 0$ et tout~$i$, la suite $H^i(G') \to H^i(G) \to H^i(G'')$ est exacte, et il existe $\delta : H^i(G'') \to H^{i+1}(G')$ tel que $H^i(G'') \xrightarrow{\delta} H^{i+1}(G') \to H^{i+1}(G)$ soit exacte. Si $H^{d-1}(G'') = 0$, la suite $0 \to H^d(G') \to H^d(G) \to H^d(G'')$ est exacte. Si $H^j = 0$ pour tout $j < d$, le foncteur $H^d$ est donc exact à gauche sur toute suite exacte courte.
\end{enonce}
\end{encadre}

\begingroup\raggedright
\noindent Voir \texttt{LongExact}, \texttt{mono\_map\_of\_isZero}, \texttt{exact\_map\_of\_isZero} et \texttt{leftExact\_of\_vanishing} dans \href{\leanblobmain/RingTheory/Folder43LeftExact.lean}{\texttt{Folder43LeftExact.\allowbreak{}lean}}, ajouté le 5 décembre 2026, sur mathlib seul. Les foncteurs, leur suite exacte longue et l'annulation sont des hypothèses. L'annulation du théorème~\ref{thm:43-ga}, le cas $G = \mathbb G_a$, n'y est pas branchée : le fichier qui la démontre repose sur la partie \texttt{StacksFrontier} de la bibliothèque Stacks et n'est pas importé ; celle des autres groupes n'est pas formalisée. Ne sont pas formalisés non plus la cohomologie locale $H^i_A(G)$ d'un groupe algébrique commutatif et sa suite exacte longue, ni la représentabilité que la marge en tire.\par\endgroup

\rubrique{Non démontré ici} Le théorème des pages~70 à~73 pour un groupe $G$ autre que $\mathbb G_a$, dont le dévissage demande le théorème de structure de Chevalley et une suite de composition de la partie unipotente par des $\mathbb G_a$, absents des deux bibliothèques ; l'annulation de $H^i(\operatorname{Spec} A - \mathfrak a, \mathbb G_m)$ ; les formules $H^1_{\mathfrak a}(G) = G(K)/G(A)$ pour $d = 1$ et $H^d_{\mathfrak a}(G) = H^{d-1}(\operatorname{Spec} A - \mathfrak a, U)$ pour $d \geq 2$ ; la non-nullité de $H^d_{\mathfrak m}(A)$ ; l'exactitude de $G \mapsto H^d_{\mathfrak a}(G)$ et la jacobienne locale de la page~74 ; la comparaison avec la cohomologie de Zariski à support du faisceau $\mathcal O_X$.

\subsection*{Énoncés non démontrés}

Ne sont pas démontrés ici les deux énoncés suivants de la cote. Le premier est la formule de la page~169 telle qu'elle est écrite : il y faut en outre le lemme des pages~166 à~168 sur les classes primitives, son invariance par homéomorphisme universel, le passage à une base non affine et la représentabilité par des préschémas parfaits. Le second est le théorème des pages~70 à~74 pour un groupe algébrique commutatif quelconque, dont seul le cas $G = \mathbb G_a$ est démontré plus haut.

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 165 à 169, $\mathrm{Ext}^1(\mathbf G_a, \mathbf Z/p\mathbf Z)$ et perfection\piste{43-ext-ga-zp-perfection}]\nonverifie
Sur une base quelconque $S$ de caractéristique~$p$, $\mathrm{Ext}^1_{S\text{-gr}}(\mathbf G_a, \mathbf Z/p\mathbf Z) \simeq \Gamma(S, \mathcal O^{p^{-\infty}})$, sections globales de la perfection $\varinjlim(\mathcal O \to \mathcal O \to \cdots)$ pour $x \mapsto x^p$. Le foncteur $\mathrm{Ext}^1(\mathbf G_a, \mathbf Z/p\mathbf Z)$ est donc représentable dans la catégorie des préschémas parfaits sur~$S$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 166 à 168) : ils démontrent le lemme des classes primitives et son invariance par homéomorphisme universel, mais pas la formule elle-même, et la page écrit \q{préschémas parfaits}, lecture de la relecture du 5 décembre 2026, vérifiée sur le fac-similé par le lecteur, Michel Hua (\#35, 5 décembre 2026), que l'énoncé encadré reprend (il suivait la lecture antérieure, \q{pro-schémas}) ; l'objet représentant, la perfection de $\mathbf G_a$, est un schéma parfait, et aussi une limite projective de copies de $\mathbf G_a$. Mathlib n'a pas les $\mathrm{Ext}$ de schémas en groupes. On se reportera aux notes de Grothendieck (\lot{43}{9}{165}).\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 70 à 74, forme corrigée par l'édition, concentration de la cohomologie locale\piste{43-local-cohomology-concentration}]\nonverifie
Soient $A$ un anneau local régulier de dimension $d$ contenant un corps algébriquement clos $k$, et $G$ un groupe algébrique commutatif sur $k$. La cohomologie locale de Zariski $H^i_{\mathfrak a}(\operatorname{Spec} A, G)$ au point fermé est nulle pour $i \neq d$ ; elle vaut $G(K)/G(A)$ pour $d = 1$ et $H^{d-1}(\operatorname{Spec} A - \mathfrak a, U)$ pour $d \geq 2$, où $U$ est la partie unipotente de $G$. Le foncteur $G \mapsto H^d_{\mathfrak a}(G)$ est donc exact sur les suites localement triviales ; cette exactitude sert à définir la jacobienne locale $J_{A/k}$ de la page~74.
\end{theoreme*}
\end{encadre}
{\small La clôture algébrique de $k$ est ajoutée par l'édition, et presque tous les mots de la prose sont de lecture incertaine. Seul le cas $G = \mathbb G_a$, pour le module~$A$, est démontré (théorème~\ref{thm:43-ga}) ; ni mathlib ni la bibliothèque Stacks n'ont la cohomologie locale à valeurs dans un groupe algébrique ni la structure des groupes algébriques commutatifs. On se reportera aux notes de Grothendieck (\lot{43}{4}{70}).\par}
\section[Cote 101 : la dualité locale en dimension un pour tous les triplets]{Cote 101 : la dualité locale en dimension un pour tous les triplets $(M_0, M_1, u)$\protect\verifie{AlgebraicGeometry/Folder101}}\label{sec:101}

\rubrique{Le feuillet} La cote 101, \emph{Cohomologie locale : notes manuscrites (s.d.)}, quarante-deux pages que l'inventaire date \q{[à partir de 1967-1968]}, énonce page~10, pour $A$ local régulier complet de dimension $n$, $X = \operatorname{Spec} A$ et $I = H^n_x(\mathcal O_X)$, que les applications de dualité $\varphi^i_F : \mathrm{Ext}^{n-i}(X; F, \mathcal O_X) \to \mathrm{Hom}(H^i_x(F), I)$ sont des isomorphismes pour tout $\mathcal O_X$-module $F$, \q{pas nécessairement quasi-cohérent}, et cela \q{à peu de choses près} (\lot{101}{1}{10}) ; ces derniers mots, qui font de l'énoncé un énoncé sous réserve, sont la lecture de la révision du 24 novembre 2026 sur le fac-similé, passage machine non relu par un lecteur. Pour $n = 1$, les pages~10 et~11 le démontrent. Un $\mathcal O_X$-module est un triplet $(M_0, M_1, u)$ : un $A$-module $M_0$, un $K$-espace vectoriel $M_1$ et une application $A$-linéaire $u : M_0 \to M_1$, avec $H^0_x(F) = \mathrm{Ker}\, u$ et $H^1_x(F) = \mathrm{Coker}\, u$. La résolution injective $\mathcal O_X \to \underline K_X \to \underline K_X/\mathcal O_X$ donne $\mathrm{Ext}^\bullet(X; F, \mathcal O_X)$ comme cohomologie du complexe $\mathrm{Hom}_K(M_1, K) \to \mathrm{Hom}_A(M_0, K/A)$, $g \mapsto g \circ u \bmod A$. La page conclut par trois faits : a) un homomorphisme d'un $K$-espace vectoriel dans $A$ est nul ; b) $\mathrm{Ext}^1_A(K, A) = 0$, parce que $A$ est complet ; c) $K/A$ est injectif.

\rubrique{Conventions} On travaille dans le modèle de la page, dont on admet la réduction : l'équivalence entre $\mathcal O_X$-modules et triplets, et le calcul des $\mathrm{Ext}$ par la résolution. $\mathrm{Ext}^0$ est le noyau et $\mathrm{Ext}^1$ le conoyau de $g \mapsto g \circ u \bmod A$.

Le diagramme suivant montre le complexe et les deux applications de dualité du théorème ci-dessous ; la flèche horizontale du milieu est $g \mapsto g \circ u \bmod A$ :
\[
\begin{tikzcd}[column sep=small]
\mathrm{Ext}^0 \arrow[r, hook] \arrow[d] & \mathrm{Hom}_K(M_1, K) \arrow[r] & \mathrm{Hom}_A(M_0, K/A) \arrow[r, two heads] & \mathrm{Ext}^1 \arrow[d] \\
\mathrm{Hom}_A(\mathrm{Coker}\, u, K/A) & & & \mathrm{Hom}_A(\mathrm{Ker}\, u, K/A)
\end{tikzcd}
\]

\rubrique{Énoncés} \emph{L'idée.} Tout repose sur les trois faits de la page : un $K$-espace vectoriel n'a pas d'application $A$-linéaire non nulle vers $A$, toute application $A$-linéaire de $M_1$ dans $K/A$ se relève dans $K$ quand $A$ est complet, et $K/A$ est injectif. Le premier donne l'injectivité sur $\mathrm{Ext}^0$ ; les deux autres servent à étendre puis à relever les applications vers $K/A$, d'où les surjectivités et l'injectivité sur $\mathrm{Ext}^1$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 10 et 11, dimension un\piste{101-sheaf-duality-dim-one}]\label{thm:101-dualite}
Soit $A$ un anneau de valuation discrète complet, de corps des fractions $K$. Pour tout triplet $(M_0, M_1, u)$, les applications $\mathrm{Ext}^0 \to \mathrm{Hom}_A(\mathrm{Coker}\, u, K/A)$, $g \mapsto (g \bmod A)$, et $\mathrm{Ext}^1 \to \mathrm{Hom}_A(\mathrm{Ker}\, u, K/A)$, restriction, sont bijectives.
\end{theoreme}
\end{encadre}

\begin{proof}
Soit $\varpi$ une uniformisante. Fait a) : si $g(m) = y \neq 0$, alors $g((\varpi y)^{-1} m) = \varpi^{-1} \in A$, absurde. Fait b) : soit $f : K \to K/A$ linéaire et $c_n \in K$ avec $f(\varpi^{-n}) = c_n \bmod A$. Comme $\varpi f(\varpi^{-n-1}) = f(\varpi^{-n})$, les $d_n = \varpi^n c_n$ vérifient $d_{n+1} - d_n \in \varpi^n A$ ; par complétude, $d_n - d_0$ converge vers $e \in A$, avec $d_0 + e - d_n \in \varpi^n A$. Pour $c = d_0 + e$, on a $c\,\varpi^{-n} - c_n \in A$ pour tout $n$, donc $f(x) = cx \bmod A$ pour tout $x = a \varpi^{-n}$. Sur une base de $M_1$, tout $h : M_1 \to K/A$ se relève ainsi en une application $K$-linéaire $M_1 \to K$. Fait c) : $A$ est principal et $K/A$ divisible, d'où le critère de Baer.

L'injectivité sur $\mathrm{Ext}^0$ est a) appliqué à une différence. Pour la surjectivité, un $\psi : \mathrm{Coker}\, u \to K/A$ donne $h : M_1 \to K/A$ nul sur $u(M_0)$, qui se relève par b) en $g$, et $g \circ u$ est à valeurs dans~$A$. La surjectivité sur $\mathrm{Ext}^1$ est c). Pour l'injectivité, un $h : M_0 \to K/A$ nul sur $\mathrm{Ker}\, u$ se factorise par $u(M_0) \subset M_1$, s'étend à $M_1$ par c), se relève par b) en $g : M_1 \to K$, et $h = g \circ u \bmod A$.
\end{proof}

\begin{remarque}
L'énoncé tient tel que la page le démontre ; la complétude ne sert qu'en b). La fin de l'argument d'injectivité est sur la page : l'extension à $M_1$ \q{qui on vient de voir se remonte en $M_1 \to K$, donc $\varphi^1$ est injectif}, c'est-à-dire se relève par b). La première transcription la laissait en partie illisible et la lecture l'avait rétablie dans cet ordre ; la révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur (\q{remonte} douteux), la lit en entier. Lean la confirme. Les deux pages ne numérotent pas les applications de la même façon. La page~10 les indexe par le degré de cohomologie locale, si bien que $\varphi^1$ part de $\mathrm{Ext}^0$ ; la page~11 écrit au contraire $E^0 \xrightarrow{\varphi^0} \mathrm{Hom}(\mathrm{Coker}\, u, K/A)$. Les noms \texttt{phi0} et \texttt{phi1} du code Lean suivent la page~11.
\end{remarque}

La note de la lecture qui cite de mémoire l'équivalence entre $\mathrm{Ext}^1_A(K, A) = 0$ et la complétude est exacte ; c'est la réciproque de b).

\begin{enonce}[Réciproque du fait b), note de la lecture\piste{101-sheaf-duality-dim-one}]\label{thm:101-reciproque}
Soit $A$ un anneau de valuation discrète, de corps des fractions $K$. Alors $A$ est complet si et seulement si toute application $A$-linéaire $K \to K/A$ se relève en une application $A$-linéaire $K \to K$, autrement dit si et seulement si $\mathrm{Hom}_A(K, K) \to \mathrm{Hom}_A(K, K/A)$ est surjective, ce qui équivaut à $\mathrm{Ext}^1_A(K, A) = 0$ puisque $K$ est injectif.
\end{enonce}

\begin{proof}
Le sens direct est b). Réciproquement, $A$ est séparé pour la topologie $\mathfrak m$-adique (Krull). Soit $(e_n)$ une suite de Cauchy, $e_m - e_n \in \varpi^n A$ pour $n \leqslant m$. Pour $x \in K$ et $n$ tel que $\varpi^n x \in A$, la classe de $e_n x$ modulo $A$ ne dépend pas de $n$, car $(e_m - e_n) x \in \varpi^n x A \subset A$ ; elle définit une application $A$-linéaire $f : K \to K/A$. Un relèvement $g$ de $f$ vérifie $g(1) \equiv e_0 \bmod A$, donc $g(1) \in A$, et $g(1) - e_n = \varpi^n \bigl(g(\varpi^{-n}) - e_n \varpi^{-n}\bigr) \in \varpi^n A$ : la suite converge vers $g(1)$.
\end{proof}

\noindent\emph{Les $\mathrm{Ext}$ de mathlib.} L'équivalence avec $\mathrm{Ext}^1_A(K, A) = 0$ est démontrée pour le groupe $\mathrm{Ext}$ de mathlib dans la catégorie des $A$-modules. Le module $K$ est injectif par le critère de Baer, $A$ étant principal, donc $\mathrm{Ext}^1_A(K, K) = 0$. La suite exacte longue de $\mathrm{Ext}_A(K, -)$ pour $0 \to A \to K \to K/A \to 0$ contient alors le segment
\[\mathrm{Hom}_A(K, K) \to \mathrm{Hom}_A(K, K/A) \to \mathrm{Ext}^1_A(K, A) \to 0,\]
qui identifie $\mathrm{Ext}^1_A(K, A)$ au conoyau de la première flèche. Voir \texttt{baer\_K}, \texttt{ext\_one\_eq\_zero\_iff\_lift} et \texttt{isAdicComplete\_iff\_ext\_one} dans \href{\leanblobmain/AlgebraicGeometry/Folder101Ext.lean}{\texttt{Folder101Ext.\allowbreak{}lean}}.

\begin{enonce}[Page 10, la cohomologie locale en degrés $0$ et~$1$\piste{101-sheaf-duality-dim-one}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder101LocalCohomology}
Soient $A$ un anneau de valuation discrète, d'idéal maximal $\mathfrak m = (\varpi)$, et $M$ un $A$-module. La cohomologie locale $H^i_x(M)$ au point fermé, cohomologie du foncteur dérivé $R\Gamma_{V(\mathfrak m)}$, est celle du complexe de Čech étendu $M \to M_\varpi$, placé en degrés $0$ et~$1$. Elle est nulle hors de ces deux degrés.
\end{enonce}

\noindent Le foncteur $R\Gamma_{V(\mathfrak m)}$ est l'adjoint à droite de l'inclusion des complexes à cohomologie de $\mathfrak m^\infty$-torsion (Stacks, étiquette 0A6Q), et son calcul par le complexe de Čech étendu d'une famille génératrice de $\mathfrak m$ est l'étiquette 0A6R ; tous deux viennent de la bibliothèque d'AxiomMath \cite{axiomstacks}. Ici la famille n'a qu'un élément, $\varpi$, et le complexe a deux termes. C'est le modèle à deux termes de la page, pour un faisceau quasi-cohérent. Voir \texttt{localCohomologyIsoCech} et \texttt{isZero\_localCohomology} dans \href{\leanblobmain/AlgebraicGeometry/Folder101LocalCohomology.lean}{\texttt{Folder101LocalCohomology.\allowbreak{}lean}}.

Du côté des faisceaux, la page traite aussi les $\mathcal O_X$-modules qui ne sont pas quasi-cohérents. La cohomologie locale y est le foncteur dérivé à droite des sections à support dans le point fermé $x$ (étiquette 0G71 du Stacks Project).

\begin{enonce}[Page 10, cohomologie locale de tout $\mathcal O_X$-module\piste{101-sheaf-duality-dim-one}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder101Sheaf}
Soient $A$ un anneau local, $X = \operatorname{Spec} A$, $x$ le point fermé et $M$ un $\mathcal O_X$-module quelconque. Alors $H^n(X, M) = 0$ pour $n > 0$, $H^0_x(M)$ et $H^1_x(M)$ sont le noyau et le conoyau de $u : \Gamma(X, M) \to \Gamma(X \setminus x, M)$, et $H^{n+1}_x(M) \simeq H^n(X \setminus x, M)$ pour $n \geq 1$. Pour $f \in \mathfrak m$, $U = X_f$ et $F = j_!\mathcal O_U$, on a $\mathrm{Ext}^0(X; F, \mathcal O_X) = \mathrm{Hom}(F, \mathcal O_X) \simeq A_f$, comme groupes abéliens, et $\Gamma(X, F) = 0$. Si $A$ est un anneau de valuation discrète, $H^i_x(M) = 0$ pour $i \geq 2$.
\end{enonce}

\noindent Le seul ouvert qui contient $x$ est $X$ : un épimorphisme de $\mathcal O_X$-modules, localement surjectif, est donc surjectif sur les sections globales, et $\Gamma(X, -)$ est exact, sans dérivés supérieurs. La suite exacte longue des sections à support donne alors $H^1_x$ comme conoyau de $u$ et $H^{n+1}_x(M) \simeq H^n(X \setminus x, M)$. Sur un anneau de valuation discrète, $X \setminus x$ est le point générique, et tout voisinage de ce point le contient, si bien que les sections sur $X \setminus x$ sont exactes elles aussi. Voir \texttt{isZero\_cohomology}, \texttt{nonempty\_iso\_cokernel}, \texttt{localCohomology\_eq\_punctured}, \texttt{homEquivLocalization}, \texttt{localCohomology\_jO} et \texttt{isZero\_localCohomology\_of\_two\_le} dans \href{\leanblobmain/AlgebraicGeometry/Folder101Sheaf.lean}{\texttt{Folder101Sheaf.\allowbreak{}lean}}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}.

\rubrique{Non démontré ici} L'équivalence entre $\mathcal O_X$-modules et triplets ; l'identification de $H^0_x(M)$ et $H^1_x(M)$ au noyau et au conoyau de $M \to K \otimes_A M$ pour un faisceau quasi-cohérent, car $\Gamma(X \setminus x, \tilde M) = M_\varpi$ n'est pas établi ; l'identification des $H^n(X \setminus x, -)$, foncteurs dérivés des sections sur $X \setminus x$, à la cohomologie du sous-schéma ouvert. En dimension~$2$ la dualité échoue, et la page~14 le découvre (piste \texttt{101-sheaf-duality-dim-two-fails}, ci-dessous) :

\begin{encadre}
\begin{contrexemple*}[pages 10, 14 et 15, dualité locale en dimension deux\piste{101-sheaf-duality-dim-two-fails}]\nonverifie
La première phrase de la page~10 avance les isomorphismes de dualité locale en toute dimension, \q{à peu de choses près} ; ils tombent en défaut en dimension~$2$. Soient $A$ un anneau local régulier complet de dimension~$2$, $f \in \mathfrak m$ non nul, $U = X_f$ et $F = j_!\mathcal O_U$ sur $X = \operatorname{Spec} A$. L'application $A_f = \mathrm{Ext}^0(X; F, \mathcal O_X) \to \mathrm{Hom}_A(H^2_x(F), E(k))$ est injective et non surjective : la dualité locale à duaux de Matlis algébriques ne vaut pas pour les $\mathcal O_X$-modules non quasi-cohérents.
\end{contrexemple*}
\end{encadre}
{\small La page~14 conclut \q{$\varphi$ n'est pas surjective}, souligné deux fois, sans démonstration ; la phrase qui la porte se lit \q{Cependant l'image de $d$ est $\subsetneq \operatorname{Ker} \alpha^{0*}$} (révision du 5~décembre 2026, passe machine non vérifiée par un lecteur, \q{Cependant} douteux). Une phrase commencée page~14, achevée page~15, dit qu'il faut des duaux topologiques, avec un \emph{N.B.} lu à la même révision : $A$ est un sous-espace complet du produit, \q{donc le quotient $\prod \mathcal O_{x_i}/A$ est séparé}. Mathlib n'a pas la cohomologie locale ni la dualité de Matlis.\par}
{\small La non-surjectivité est démontrée du côté des modules. Pour $A = k[[x]][[y]]$ et $f = x$, le $A$-module $A_x$ n'est isomorphe à aucun dual $\mathrm{Hom}_A(H, E)$ avec $E$ injectif, quel que soit~$H$ : un tel dual vérifie, pour tout $y$, que toute suite $(a_i)$ s'écrit $a_i = n_i - y\,n_{i+1}$, et $A_x$ ne le vérifie pas sur la suite $a_i = x^{-i}$. Toute application $A$-linéaire injective $A_x \to \mathrm{Hom}_A(H, E)$ est donc non surjective ; le résultat vaut pour $A = R[[y]]$, $R$ intègre et $x \in R$ non nul et non inversible. Voir \texttt{not\_nonempty\_linearEquiv\_dual} et \texttt{not\_surjective\_of\_injective} dans \href{\leanblobmain/AlgebraicGeometry/Folder101DimTwo.lean}{\texttt{Folder101DimTwo.\allowbreak{}lean}}. Du côté des faisceaux, $j_!\mathcal O_U$, $\mathrm{Ext}^0(X; F, \mathcal O_X) = A_f$ et la réduction de $H^{i}_x(F)$ à la cohomologie du spectre épointé sont démontrés dans \href{\leanblobmain/AlgebraicGeometry/Folder101Sheaf.lean}{\texttt{Folder101Sheaf.\allowbreak{}lean}} (encadré précédent). Ne sont pas formalisés : le calcul de $H^1(X \setminus x, F)$ en dimension~$2$, donc la suite exacte $0 \to A \to \prod \mathcal O_{x_i} \to H^2_x(F) \to E(k) \to 0$ des pages 14 et~15, et l'application $\varphi$ elle-même, donc son injectivité ; le cas d'un anneau local régulier complet de dimension~2 et d'un $f$ quelconques, et la réparation par les duaux topologiques de la page~15.\par}
\section[Cote 125 : la carte des équivalences et le lemme du feuillet III-18]{Cote 125 : la carte des équivalences et le lemme du feuillet III-18\protect\verifie{AlgebraicGeometry/Folder125}}\label{sec:125}

\rubrique{Le feuillet} La cote 125, \emph{Dualité projective : notes manuscrites (s.d.)}, datée par l'inventaire \q{[avant 1970]}, compte huit feuillets, dont une chemise titrée de sa main \q{Dualité locale et dualité \dots\ projective}. Le feuillet~2 est une carte : six énoncés encadrés, reliés par des doubles flèches verticales, pour $\mathbf P^n \supset X^r \supset Y^m$, $r > m > 0$. Le premier énoncé est la suite exacte de cohomologie locale, marquée d'une astérisque ; la flèche du deuxième encadré au troisième porte le seul mot écrit sur une flèche, \q{dualité}, entouré (\lot{125}{1}{2}). Le feuillet~3 est une page de tapuscrit numérotée III-18, annotée d'une autre main. Elle établit qu'un homomorphisme $u : A^n \to B$ bijectif sur les germes en un point l'est sur un voisinage, avec en marge la justification \q{puisque $Y$ est noethérien et $B$ de type fini par hypothèse} (\lot{125}{1}{3}). La lecture modernisée donne les trois premiers étages de la carte et ce lemme, seules parties du dossier qui ne dépendent ni de la dualité de Serre ni du complété formel ; on les démontre ici.

\rubrique{Énoncés}

\begin{enonce}[Feuillet 2, trois premiers étages\lie{6}\lie{9}]
Soient $X$ une variété projective de dimension $r$, $Y \subset X$ un fermé de dimension $m$, $F$ un faisceau cohérent sur $X$. Les énoncés suivants sont équivalents :
\begin{enumerate}
\item (premier étage) $H^p(X - Y, F) = 0$ pour $p \geqslant m$ ;
\item (deuxième étage) $H^p_Y(X, F) \to H^p(X, F)$ est bijectif pour $p > m$ et surjectif pour $p = m$ ;
\item (troisième étage) $\mathrm{Ext}^q_{\mathcal O_X}(F, \Omega^r_{X/k}) \to \mathrm{Ext}^q_{\mathcal O_{\widehat X}}(\widehat F, \widehat\Omega^r_{X/k})$ est bijectif pour $q < r - m$ et injectif pour $q = r - m$.
\end{enumerate}
Le deuxième étage est \q{le premier étage lu à travers la suite exacte} ; le troisième lui est équivalent par la dualité, qui met $H^p$ et $\mathrm{Ext}^{r-p}(-, \Omega^r)$ en accouplement parfait, et \q{les bornes se répondent comme il faut : $p \geqslant m$ d'un côté, $q < r - m$ de l'autre, et $p + q = r$}.
\end{enonce}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm, boite/.style={draw, rounded corners=2pt, inner sep=5pt, align=center, font=\small}]
\node[boite] (A) at (0,0) {$H^p(X - Y, F) = 0$\\ pour $p \geqslant m$};
\node[boite] (B) at (0,-2.1) {$H^p_Y(X, F) \to H^p(X, F)$\\ bijectif pour $p > m$, surjectif pour $p = m$};
\node[boite] (C) at (0,-4.2) {$\mathrm{Ext}^q(F, \Omega^r) \to \mathrm{Ext}^q(\widehat F, \widehat\Omega^r)$\\ bijectif pour $q < r - m$, injectif pour $q = r - m$};
\draw[{Implies}-{Implies}, double, double distance=2pt] (A) -- node[right=4pt] {\small suite exacte (lemme~\ref{lem:125-etage12})} (B);
\draw[{Implies}-{Implies}, double, double distance=2pt] (B) -- node[right=4pt] {\small dualité, $p + q = r$ (lemme~\ref{lem:125-etage23})} (C);
\end{tikzpicture}
\end{center}
{\small Les trois premiers étages de la carte du feuillet~2. La dualité renverse les flèches : surjectif en $p = m$ devient injectif en $q = r - m$.\par}
\medskip

\noindent On démontre ici la forme abstraite de ces deux passages. Pour le premier, on se donne une suite exacte longue quelconque indexée par les entiers naturels,
\[
  \cdots \to L^p \xrightarrow{\ a_p\ } G^p \xrightarrow{\ b_p\ } C^p \xrightarrow{\ \delta_p\ } L^{p+1} \xrightarrow{\ a_{p+1}\ } \cdots
\]
de groupes abéliens, exacte en chaque terme ; $L^p$ tient lieu de $H^p_Y(X,F)$, $G^p$ de $H^p(X,F)$, $C^p$ de $H^p(X-Y,F)$. Pour le second, la dualité de Serre n'est pas démontrée : on l'admet sous la forme que lui prête la lecture : sur le corps $k$, la flèche de comparaison des $\mathrm{Ext}$ en degré $q = r - p$ s'identifie à la transposée ${}^t a_p : (G^p)^\vee \to (L^p)^\vee$ de $a_p$.

\begin{lemme}\label{lem:125-etage12}
Soit $m \in \mathbb N$. On a $C^p = 0$ pour tout $p \geqslant m$ si et seulement si $a_p$ est bijectif pour tout $p > m$ et $a_m$ est surjectif.
\end{lemme}

\begin{proof}
Supposons $C^p = 0$ pour $p \geqslant m$. Pour $p \geqslant m$, $b_p$ est nul, donc son noyau, qui est l'image de $a_p$ par exactitude en $G^p$, est $G^p$ tout entier : $a_p$ est surjectif, en particulier pour $p = m$. Soit $p > m$ ; écrivons $p = q + 1$ avec $q \geqslant m$. Par exactitude en $L^{q+1}$, le noyau de $a_{q+1}$ est l'image de $\delta_q$, qui est nulle puisque $C^q = 0$ : $a_p$ est injectif, donc bijectif.

Réciproquement, supposons $a_p$ bijectif pour $p > m$ et $a_m$ surjectif, et soient $p \geqslant m$ et $c \in C^p$. D'abord $a_p$ est surjectif : si $p > m$ parce qu'il est bijectif, si $p = m$ par hypothèse. Par exactitude en $L^{p+1}$, $a_{p+1}(\delta_p(c)) = 0$ ; comme $p + 1 > m$, $a_{p+1}$ est injectif et $\delta_p(c) = 0$. Par exactitude en $C^p$, il existe $y \in G^p$ avec $c = b_p(y)$, puis, $a_p$ étant surjectif, $x \in L^p$ avec $y = a_p(x)$. Alors $c = b_p(a_p(x)) = 0$ par exactitude en $G^p$.
\end{proof}

\begin{lemme}\label{lem:125-etage23}
Soient $k$ un corps, $(a_p : L^p \to G^p)_{p \in \mathbb N}$ des applications $k$-linéaires, et $m \leqslant r$ des entiers. Les conditions suivantes sont équivalentes :
\begin{enumerate}
\item $a_p$ est bijectif pour $m < p \leqslant r$ et $a_m$ est surjectif ;
\item ${}^t a_{r-q}$ est bijectif pour $q < r - m$ et ${}^t a_{m}$ est injectif.
\end{enumerate}
De plus, si $p + q = r$, on a $p \geqslant m \Leftrightarrow q \leqslant r - m$ et $p > m \Leftrightarrow q < r - m$.
\end{lemme}

\begin{proof}
On utilise deux faits classiques d'algèbre linéaire sur un corps, valables en dimension quelconque : une application linéaire $a$ est surjective si et seulement si sa transposée ${}^t a$ est injective, et elle est bijective si et seulement si ${}^t a$ l'est. (Le premier est immédiat dans un sens, et dans l'autre repose sur le fait qu'un sous-espace strict est contenu dans le noyau d'une forme linéaire non nulle ; le second en découle, avec l'énoncé dual : $a$ injective si et seulement si ${}^t a$ surjective, par prolongement des formes linéaires à partir d'un sous-espace.)

Les deux conditions sur $a_m$ se correspondent donc. Pour les autres : si $q < r - m$, l'entier $p = r - q$ vérifie $m < p \leqslant r$, et ${}^t a_{r-q}$ est bijectif puisque $a_p$ l'est ; si inversement $m < p \leqslant r$, l'entier $q = r - p$ vérifie $q < r - m$ et $r - q = p$, et $a_p$ est bijectif puisque ${}^t a_p$ l'est. L'assertion sur les bornes est de l'arithmétique : sous $p + q = r$, $p \geqslant m$ équivaut à $r - q \geqslant m$, soit $q \leqslant r - m$, et de même avec des inégalités strictes.
\end{proof}

Le lemme du feuillet~3 est démontré ici sous sa forme affine : $Y = \operatorname{Spec} R$ et le voisinage cherché est un ouvert $D(f)$.

\begin{enonce}[Feuillet 3, III-18, forme affine]
Soient $R$ un anneau noethérien, $\mathfrak p$ un idéal premier de $R$, $B$ un $R$-module de type fini et $u : R^n \to B$ une application $R$-linéaire telle que $u_{\mathfrak p} : R^n_{\mathfrak p} \to B_{\mathfrak p}$ soit bijective. Il existe $f \in R \setminus \mathfrak p$ tel que $u_f : R^n_f \to B_f$ soit bijective.
\end{enonce}

\begin{proof}
Le module $B$, de type fini sur un anneau noethérien, est de présentation finie : le noyau d'une surjection $R^s \to B$ est un sous-module de $R^s$, donc de type fini. Il suffit alors de démontrer l'énoncé classique suivant, où l'anneau commutatif $R$ est quelconque : \emph{si $M$ est de type fini, $B$ de présentation finie et $u : M \to B$ bijective en $\mathfrak p$, alors $u_f$ est bijective pour un $f \notin \mathfrak p$.}

Le conoyau $Q$ de $u$ est de type fini, quotient de $B$, et $Q_{\mathfrak p} = 0$ puisque la localisation est exacte. Chacun de ses générateurs $y_1, \dots, y_t$ est donc annulé par un $g_i \notin \mathfrak p$, et $g = g_1 \cdots g_t \notin \mathfrak p$ annule $Q$ : $Q_g = 0$, c'est-à-dire que $u_g : M_g \to B_g$ est surjective. Son noyau $K$ est de type fini : $M_g$ est de type fini sur $R_g$, $B_g$ de présentation finie, et le noyau d'une surjection d'un module de type fini sur un module de présentation finie est de type fini (fait classique : si $0 \to K \to M' \xrightarrow{\ \pi'\ } B' \to 0$ est exacte, avec $M'$ de type fini et $B'$ de présentation finie, choisissons une surjection $\pi : R^s \to B'$ de noyau $N$ de type fini et relevons-la en $\varphi : R^s \to M'$ avec $\pi' \varphi = \pi$ ; chaque générateur de $M'$ s'écrit $\varphi(x_j) + k_j$ avec $k_j \in K$, et tout $k \in K$ s'écrit $\varphi(x) + \sum c_j k_j$ où $\pi(x) = \pi'(k) = 0$, de sorte que $K = \varphi(N) + \sum_j R k_j$). Comme $K_{\mathfrak p}$ est le noyau de $u_{\mathfrak p}$, il est nul ; le même argument donne $h \notin \mathfrak p$ tel que $K_h = 0$. Avec $f = gh \notin \mathfrak p$, $u_f$ est surjective et injective.
\end{proof}

\begin{remarque}
Le passage du premier au deuxième étage vaut pour toute suite exacte longue, avec les bornes du feuillet ; il n'utilise rien de $X$, de $Y$ ni de $F$. La dualité étant admise sous la forme d'une transposition, les trois étages encadrés sont cohérents entre eux. La comparaison, sous une borne sur la dimension cohomologique de $X - Y$, de la cohomologie de $X$ à celle de son complété formel le long de $Y$, qui fait la suite de la carte, a été publiée par Hartshorne en 1970, au chapitre~III d'\emph{Ample Subvarieties of Algebraic Varieties} \cite{hartshorne1970} ; l'inventaire date le dossier \q{[avant 1970]}.
\end{remarque}

\begin{remarque}
Le commentaire de la lecture apparie $p \geqslant m$ avec $q < r - m$. Sous $p + q = r$, $p \geqslant m$ équivaut à $q \leqslant r - m$, de sorte que la plage $p \geqslant m$ répond à toute celle du troisième étage, cas limite injectif compris. L'écart est dans le commentaire ; la carte est juste.
\end{remarque}

\begin{remarque}
Le lemme III-18 est un fait classique : il vaut sur tout anneau commutatif pour une source de type fini et un but de présentation finie. La noethérianité de $Y$ et la finitude de $B$ qu'invoque la marge servent seulement à rendre $B$ de présentation finie.
\end{remarque}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 2, 4 et 7, dimension cohomologique du complémentaire ; voir aussi Hartshorne~\cite{hartshorne1970}\pisteresolue{125-cd-complement-formal-comparison}]\nonverifie
Soient $P \supset X \supset Y$ de dimensions $n$, $r$ et $m$, avec $r > m > 0$. L'annulation de $H^p(X - Y, F)$ pour $p \geq m$ et tout $F$ cohérent équivaut, par une dualité avec $\mathrm{Ext}^q(-, \Omega^r)$ sur $X$ et sur son complété formel $\hat X$ le long de $Y$, à ce que $H^q(X, F) \to H^q(\hat X, \hat F)$ soit bijectif pour $q < r - m$ et injectif pour $q = r - m$, pour tout $F$ localement libre.
\end{theoreme*}
\end{encadre}

\rubrique{Non démontré ici} La profondeur le long d'un fermé et le prolongement de type Hartogs ; la dualité de Serre, admise ; les étages~4 et~5 de la carte, qui passent par la complétion formelle ; les annulations pour $\mathcal O(n)$ ; la dimension cohomologique de $P - X$ ; les Ext des pages~4 et~5 ; le feuillet III-5 (Koszul) ; le lemme III-18 pour les faisceaux.
\section[Cote 115 : la dualité d'Isbell par le calcul des noyaux]{Cote 115 : la dualité d'Isbell par le calcul des noyaux\protect\verifie{CategoryTheory/Folder115}}\label{sec:115}

\rubrique{Le feuillet} La cote 115, \emph{\q{Correspondances} fonctorielles. Dualité des topos}, quatorze pages que l'inventaire date \q{[à partir de 1982]}, attache, aux pages~3 à~5, à un noyau $X \in (A \times B)^\wedge$, préfaisceau contravariant en ses deux variables sur deux petites catégories, deux transformées ${}^sX : \widehat A^{\mathrm{op}} \to \widehat B$ et ${}^dX : \widehat B^{\mathrm{op}} \to \widehat A$, reliées par $\mathrm{Hom}_{\widehat A}(L, {}^dX(M)) \simeq X(L, M) \simeq \mathrm{Hom}_{\widehat B}(M, {}^sX(L))$. La page~7 prend $B = A^{\mathrm{op}}$ et pour noyau le hom de $A$, que la marge de la page~3 désigne comme l'élément canonique de $(A \times A^{\mathrm{op}})^\wedge$ (\lot{115}{1}{3}).

\rubrique{Conventions} La lecture modernisée note $\mathcal O$ et $\mathrm{Spec}$ les foncteurs que le manuscrit écrit $\varphi_A$ et $\Psi_A$.

\rubrique{Énoncés} \emph{L'idée.} Les deux transformées d'un noyau sont adjointes par construction, puisque les morphismes $L \to {}^dX(M)$ et $M \to {}^sX(L)$ correspondent tous deux aux éléments de $X(L, M)$. La dualité d'Isbell est le cas du noyau le plus simple, le hom de $A$ : un préfaisceau $\Phi$ y est envoyé sur ses morphismes vers les représentables, $a \mapsto \mathrm{Hom}(\Phi, ya)$, comme un espace sur l'anneau de ses fonctions.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 3 à 7, la dualité (dite d'Isbell) comme cas particulier\pisteresolue{115-isbell-duality-derived-from-kernels}]
Pour tout noyau $K$ sur $A \times B$, ${}^sK$, vu comme foncteur $\widehat A \to (\widehat B)^{\mathrm{op}}$, est adjoint à gauche de ${}^dK$. Pour $B = A^{\mathrm{op}}$ et $K = \mathrm{Hom}_A$, les deux transformées sont exactement $\mathcal O(\Phi)(a) = \mathrm{Hom}(\Phi, y a)$ et $\mathrm{Spec}(\Psi)(a) = \mathrm{Hom}(\Psi, \mathrm{Hom}_A(a, -))$, et l'adjonction est $\mathcal O \dashv \mathrm{Spec} : \widehat A \rightleftarrows (A^\vee)^{\mathrm{op}}$. On a $\mathcal O(y a) \simeq \mathrm{Hom}_A(a, -)$, $\mathrm{Spec}(\mathrm{Hom}_A(a, -)) \simeq y a$, et $\mathcal O$ transforme les colimites de $\widehat A$ en limites de $A^\vee$.
\end{theoreme}
\end{encadre}

Le diagramme montre l'adjonction et ses valeurs sur les représentables ; le triangle commute à isomorphisme près :
\[
\begin{tikzcd}[column sep=huge, row sep=large]
\widehat A \arrow[r, shift left=1.2ex, "\mathcal O"] & (A^\vee)^{\mathrm{op}} \arrow[l, shift left=1.2ex, "\mathrm{Spec}"] \\
A \arrow[u, "y"] \arrow[ur, "{a \,\mapsto\, \mathrm{Hom}_A(a, -)}"'] &
\end{tikzcd}
\qquad \mathcal O(ya) \simeq \mathrm{Hom}_A(a, -), \quad \mathrm{Spec}(\mathrm{Hom}_A(a, -)) \simeq ya.
\]

L'énoncé tient tel que la lecture le donne. En Lean, le noyau est un foncteur $K : A^{\mathrm{op}} \to [C, \mathbf{Ens}]$, le cas de la page étant $C = B^{\mathrm{op}}$ ; l'adjonction générale est \texttt{kernelAdj}, la dualité \texttt{isbell}, obtenue en posant $K$ égal au foncteur de co-Yoneda, et les deux formules de la page~7 valent par définition (\texttt{isbellO\_obj\_obj}, \texttt{isbellSpec\_obj\_obj}). La question de la piste, savoir si une démonstration publiée obtient ainsi la dualité, relève de la littérature et reste ouverte.

\noindent\emph{L'idée.} Tout préfaisceau est colimite canonique de représentables ; un foncteur qui commute aux colimites est donc connu dès qu'on le connaît sur les $ya$. Comme $\mathcal O$ est adjoint à gauche et envoie $ya$ sur $\mathrm{Hom}_A(a, -)$, il est le seul à le faire, et l'argument passe à $\mathrm{Spec}$ en renversant les flèches.

\begin{encadre}
\begin{theoreme}[caractérisation de $\mathcal O$ et de $\mathrm{Spec}$ par leur restriction le long de $y$]
Le foncteur $\mathcal O$ est l'extension de Kan à gauche le long de $y$ du foncteur $a \mapsto \mathrm{Hom}_A(a, -)$ de $A$ dans $(A^\vee)^{\mathrm{op}}$ : tout foncteur $L : \widehat A \to (A^\vee)^{\mathrm{op}}$ qui transforme colimites en colimites, c'est-à-dire colimites de $\widehat A$ en limites de $A^\vee$, et tel que $L(ya) \simeq \mathrm{Hom}_A(a, -)$ naturellement en $a$, est isomorphe à $\mathcal O$. Dualement, tout foncteur $G : (A^\vee)^{\mathrm{op}} \to \widehat A$ qui commute aux limites et vérifie $G(\mathrm{Hom}_A(a, -)) \simeq ya$ naturellement en $a$ est isomorphe à $\mathrm{Spec}$.
\end{theoreme}
\end{encadre}

\begin{proof}[Esquisse]
Tout préfaisceau est colimite canonique de représentables, si bien qu'un foncteur commutant aux colimites est déterminé, à isomorphisme près, par sa restriction le long de $y$ ; c'est le théorème de densité de mathlib (\texttt{Presheaf.uniqueExtensionAlongULiftYoneda}), repris ici sous la forme \texttt{isoOfRestrict}. Il s'applique à $\mathcal O$, adjoint à gauche, dont la restriction est $a \mapsto \mathrm{Hom}_A(a, -)$ par le lemme de Yoneda (\texttt{isbellO\_restrict}, \texttt{isbellO\_isLeftKanExtension}, \texttt{isbellO\_unique}). Pour $\mathrm{Spec}$, on passe aux opposés : $G^{\mathrm{op}} : A^\vee \to \widehat A^{\mathrm{op}}$ commute aux colimites, $A^\vee$ est la catégorie des préfaisceaux sur $A^{\mathrm{op}}$, dont les représentables sont les $\mathrm{Hom}_A(a, -)$ (\texttt{yonedaOpIso}), et l'on conclut de même (\texttt{isbellSpec\_unique}).
\end{proof}

\begin{remarque}
L'adjonction $\mathcal O \dashv \mathrm{Spec}$ relève de la section~\ref{sec:161-1} : ses parties fixes $E_0 \subset \widehat A$ et $F_0 \subset (A^\vee)^{\mathrm{op}}$, où l'unité et la coünité sont inversibles, sont les objets réflexifs de la dualité d'Isbell, et l'énoncé sur les points fixes de la page~4 de la cote~161-1 les met en équivalence. Le lemme~\texttt{isbellO\_yoneda} et son dual disent que les représentables sont dans ces parties fixes. La page~7 demande si ce sont les seuls et répond \q{sans doute pas} ; la réponse est juste dès que $A$ n'est pas karoubienne : l'unité d'un rétracte est un rétracte de l'unité, donc un rétracte d'un représentable est réflexif, et un tel rétracte n'est pas toujours représentable. La lecture place de même l'enveloppe de Karoubi de $A$ parmi les objets réflexifs, comme inclusion et non comme égalité. Ces deux points sont de l'édition et ne sont pas vérifiés en Lean. La dualité entre topos et sites des pages suivantes rejoint les sections~\ref{sec:19}, \ref{sec:161-1} et~\ref{sec:161-2}.
\end{remarque}

\rubrique{Non démontré ici} La roue des onze catégories de foncteurs de la page~5, l'extension aux familles finies $(A_i)$ et la dualité des topos des pages suivantes.
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 10 et 11, noyau de l'image réciproque et indice\piste{32-pullback-kernel-index}]\nonverifie
Soient $f : X \to Y$ propre sur un corps $k$, $Y$ irréductible et lisse de point générique $\eta$, $X_\eta$ non vide, et $N$ le pgcd des degrés des $0$-cycles de $X_\eta$. Il existe une application $H^*(X, G_X) \to H^*(Y, G)$, fonctorielle en le complexe de coefficients étale $G$, dont le composé avec $f^*$ est $N \cdot \mathrm{id}$. Le noyau de $f^*$ est donc tué par l'indice de la fibre générique, sans hypothèse sur la dimension relative.
\end{theoreme*}
\end{encadre}
{\small Le calcul de la page~10 suppose le formalisme de Gysin du \S\,4 pour des $Z_i$ éventuellement singuliers, que le dossier énonce sans le démontrer. Mathlib n'a pas la cohomologie étale. On se reportera aux notes de Grothendieck (\lot{32}{1}{10}). Le passage des $n_i$ à leur pgcd est démontré dans l'encadré suivant ; la cohomologie étale, les applications de Gysin et l'identité $f_{i*}f_i^* = n_i$ y sont des hypothèses. Un troisième encadré démontre cette identité pour les composantes finies étales.\par}

\begin{encadre}
\begin{enonce}[D'après les pages 10 et 11, le cœur algébrique du calcul\piste{32-pullback-kernel-index}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder32PullbackKernelIndex}
Soient $R$ un anneau, $p : A \to B$ et $t_i : B \to A$ ($i \in I$) des applications $R$-linéaires et $n_i$ des entiers tels que $t_i \circ p = n_i \cdot \mathrm{id}_A$ pour tout~$i$.
\begin{enumerate}
\item Pour tout $m$ du sous-groupe de $\mathbf Z$ engendré par les $n_i$, il existe $u$ dans le sous-groupe engendré par les $t_i$ tel que $u \circ p = m \cdot \mathrm{id}_A$ ; en particulier $m$ annule $\operatorname{Ker} p$.
\item Si $I$ est fini et $N = \operatorname{pgcd}(n_i)$, il existe des entiers $d_i$ tels que $\bigl(\sum_i d_i t_i\bigr) \circ p = N \cdot \mathrm{id}_A$ ; en particulier $N$ annule $\operatorname{Ker} p$.
\end{enumerate}
Les deux énoncés valent dans une catégorie préadditive, pour des morphismes $p : X \to Y$ et $t_i : Y \to X$, l'identité $\mathrm{id}_A$ étant remplacée par $\mathrm{id}_X$.
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) Les $m$ atteints par une combinaison entière des $t_i$ forment un sous-groupe de $\mathbf Z$ qui contient les $n_i$ (\texttt{exists\_mem\_closure\_comp\_eq\_smul}, \texttt{smul\_eq\_zero\_of\_mem\_closure}). (2) Par Bézout dans $\mathbf Z$, $N = \sum_i d_i n_i$, et $\bigl(\sum_i d_i t_i\bigr)(p(a)) = \sum_i d_i n_i\, a = N a$ (\texttt{exists\_comp\_eq\_gcd\_smul}, \texttt{gcd\_smul\_eq\_zero}). Le cas préadditif se démontre de même (\texttt{exists\_mem\_closure\_comp\_eq\_zsmul\_id}, \texttt{exists\_comp\_eq\_gcd\_zsmul\_id}).

Les $t_i$ sont les $f_{i*}u_i^*$ de la page, et les identités $t_i \circ p = n_i$ ses $f_{i*}f_i^* = n_i$ ; les $d_i$ sont ceux de $\sum_i d_i f_{i*}u_i^*$. Dans la catégorie des foncteurs des coefficients vers les modules, dont les morphismes sont les transformations naturelles, le cas préadditif dit qu'une combinaison entière d'applications naturelles en $G$ l'est encore : c'est la fonctorialité en $G$ de l'application de la page, une fois connue celle des $f_{i*}u_i^*$. Ne sont pas formalisés la cohomologie étale, les adhérences $Z_i$ des points fermés de $X_\eta$, les applications de Gysin $f_{i*}$ et l'identité $f_{i*}f_i^* = n_i$, qui sont des hypothèses ; l'énoncé encadré plus haut reste non démontré.\par}

\begin{encadre}
\begin{enonce}[D'après les pages 10 et 11, les composantes finies étales\piste{32-pullback-kernel-index}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder32FiniteEtaleTrace}
Soient $\Lambda$ un anneau et $n \geq 0$.
\begin{enumerate}
\item Soient $f : T \to S$ fini étale de degré constant $d$ et $G$ un faisceau de $\Lambda$-modules sur $S_{\text{ét}}$, et $f^* : H^n(S, G) \to H^n(S, f_*f^{-1}G)$ l'application induite par l'unité $G \to f_*f^{-1}G$. Il existe $t : H^n(S, f_*f^{-1}G) \to H^n(S, G)$ tel que $t \circ f^* = d \cdot \mathrm{id}$.
\item Soient $p : H^n(Y, G) \to A$ une application $\Lambda$-linéaire, $f_i : Z_i \to Y$ ($i \in I$) finis étales de degrés $n_i$ et $q_i : A \to H^n(Y, f_{i*}f_i^{-1}G)$ tels que $q_i \circ p = f_i^*$, et $t'_k : A \to H^n(Y, G)$ ($k \in K$) tels que $t'_k \circ p = m_k \cdot \mathrm{id}$, avec $I$ et $K$ finis. Si $N$ est le pgcd des $n_i$ et des $m_k$, il existe $v$ tel que $v \circ p = N \cdot \mathrm{id}$ ; en particulier $N$ annule $\operatorname{Ker} p$.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) La trace d'un morphisme fini étale de degré $d$ donne, sur les faisceaux, $r : f_*f^{-1}G \to G$ dont le composé avec l'unité est $d$ (étiquette 03SH du Stacks Project, \texttt{etalePullback}, \texttt{exists\_etalePullback\_comp\_eq\_nsmul}). Les foncteurs dérivés à droite d'un foncteur additif sont additifs (\texttt{injectiveResolutions\_additive}, \texttt{rightDerived\_additive}, que mathlib n'a pas), si bien que $H^n(r) \circ H^n(\text{unité}) = d$. (2) Les $q_i$ suivis des traces de~(1) et les $t'_k$ vérifient les hypothèses de l'encadré précédent, sur l'ensemble d'indices $I \sqcup K$ (\texttt{exists\_comp\_eq\_gcd\_zsmul\_id\_of\_finiteEtale}, \texttt{gcd\_smul\_eq\_zero\_of\_finiteEtale}).

L'identité $f_{i*}f_i^* = n_i$ de la page est ainsi démontrée pour les composantes finies étales. Restent des hypothèses $A$, $p$, les $q_i$ et $q_i \circ p = f_i^*$, faute d'image réciproque le long d'un $f$ propre quelconque, ainsi que les applications de Gysin des composantes qui ne sont pas finies étales. La trace n'est pas démontrée naturelle en $G$. La cohomologie de $Z_i$ intervient comme $H^n(Y, f_{i*}-)$ ; son identification à $H^n(Z_i, -)$ (étiquette 03QP) n'est pas utilisée, le module qui la contient ne compilant pas, avec ses dépendances, dans 15~Go de mémoire. L'énoncé encadré plus haut reste non démontré.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 40 à 43, permanence de la condition de Lefschetz\piste{58-lef-permanence-projective-flat}]\nonverifie
Soient $X$ quasi-projectif sur un anneau noethérien et $Y$ un fermé de $X$ tels que la paire $(X, Y)$ vérifie $(\mathrm{LG})_n$ : $H^i(X, F) \to H^i(X_{/Y}, F_{/Y})$ est bijectif pour $i \leq n$ et injectif pour $i = n+1$ pour tout $F$ localement libre. Alors pour tout $f : W \to X$ projectif et plat, la paire $(W, f^{-1}(Y))$ vérifie $(\mathrm{LG})_n$ ; de même pour la condition $\mathrm{Lef}$ de SGA~2, X. Rien n'est demandé aux fibres de~$f$.
\end{theoreme*}
\end{encadre}
{\small Démonstration donnée par l'édition, non vérifiée en Lean.\par}
{\small SGA~2 (exposés X et XII) obtient ces conditions par des hypothèses de profondeur sur les fibres. Mathlib n'a pas les complétions formelles ni leur cohomologie. On se reportera aux notes de Grothendieck (\lot{58}{2}{40}).\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 33 et 42, corollaire~1 pour $(\mathrm{LG})_n$ sur une base complète\piste{58-lef-permanence-projective-flat}]
Soient $A$ un anneau noethérien complet pour la topologie $J$-adique, $X$ propre sur $\operatorname{Spec} A$ et $Y = X \times_A V(J)$, la cible de $H^i(X, F) \to H^i(X_{/Y}, F_{/Y})$ étant lue comme $\varprojlim_k H^i(X, F/J^{k+1}F)$. Pour tout $n$, la paire $(X, Y)$ vérifie $(\mathrm{LG})_n$ et, pour tout morphisme propre $g : W \to X$, la paire $(W, g^{-1}(Y))$ la vérifie aussi.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} C'est le théorème des fonctions formelles (étiquette 087U du Stacks Project, EGA~III~4.1.5) : pour $X$ propre sur une base complète, l'application est bijective en tout degré et pour tout $F$ cohérent. Le schéma $W$ est propre sur $A$ et $g^{-1}(Y)$ est découpé par $J\mathcal O_W$. Voir \texttt{lgN\_of\_isProper\_of\_isAdicComplete} et \texttt{lgN\_permanence\_of\_isProper\_of\_isAdicComplete} dans \href{\leanblobmain/AlgebraicGeometry/Folder58LefPermanence.lean}{\texttt{Folder58LefPermanence.\allowbreak{}lean}}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}.

Sur une base complète, la conclusion vaut sans que $g$ soit projectif ni plat ; mais ce n'est pas l'énoncé de la page, où $(\mathrm{LG})_n$ pour $(X, Y)$ est une hypothèse et non une conséquence de la complétude. Ce cas, que la lecture traite par un complexe parfait représentant $Rg_*F$, le théorème de comparaison et le lemme des cinq, n'est pas formalisé, non plus que les conditions LG et LG stricte (les conditions Lef et Leff de SGA~2, X) et le corollaire~1 pour elles. La limite $\varprojlim_k$ reçoit $H^i(X_{/Y}, F_{/Y})$ et lui est égale quand le système des $H^{i-1}(X, F/J^kF)$ est de Mittag-Leffler, en particulier dans le cas propre.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 45 à 51, comparaison des Hom hors de $Y$\pisteresolue{58-local-hom-comparison-depth-off-y}]\nonverifie
Soient $A$ un anneau local noethérien, quotient d'un anneau régulier et $t$-adiquement complet, $X'$ son spectre épointé et $Y' = V(t) \cap X'$. Pour $F$ et $G$ cohérents sur $X'$, $\mathrm{Hom}(F, G) \simeq \mathrm{Hom}(\hat F, \hat G)$ le long de $Y'$ dès que $G$ est de profondeur $\geq 2$ aux points fermés de $X' - Y'$. Aucune profondeur n'est demandée aux points de $Y'$, alors que SGA~2, X, exemple~2.1~(i), la demande en tout point fermé de~$X'$.
\end{theoreme*}
\end{encadre}
{\small Deux lectures machine de l'hypothèse de la page~45 se contredisent, sans qu'un lecteur ait tranché : celle du 18 octobre 2026 lisait \q{$G'$ de prof $\geq 2$ en les pts fermés de $X' - Y'$}, celle de la révision du 28 novembre 2026 sur le fac-similé lit \q{$F'$, $G'$ coh.\ sur $X'$ sont de prof $\geq 2$ en les pts fermés $x$ de $X' - Y'$}, la profondeur étant alors demandée à $F$ et à $G$. Si cette seconde lecture est confirmée, ne la demander qu'à $G$, comme l'énoncé ci-dessus, est le fait de la lecture, par la réduction de la page à $\underline{\mathrm{Hom}}(F, G)$ ; rien n'est demandé aux points de $Y'$ dans les deux cas. Les feuillets en esquissent une démonstration incomplète (pages 45 à 51) : la page~47 marque d'un \q{?} le pas $t$-régulier et s'arrête. Mathlib n'a pas les faisceaux cohérents sur un spectre épointé ni leur complétion formelle. La bibliothèque Stacks d'AxiomMath \cite{axiomstacks} ramène l'énoncé au cas $I = (t)$, $\mathfrak a = \mathfrak m$, $d = 1$ de l'étiquette 0EJ7 du Stacks Project, sous trois hypothèses : la profondeur $\geq 2$ aux points de $X'$ dont l'adhérence ne rencontre $V(t)$ qu'en $\mathfrak m$, qui équivaut à la condition de la page par le théorème de l'idéal principal (non formalisé) ; l'existence d'un complexe dualisant, que donne l'hypothèse \q{quotient d'un anneau régulier} ; les inégalités strictes de l'étiquette 0EJ3 pour $\hat G$ le long de $Y'$. Voir \texttt{hom\_bijective\_of\_depth\_two\_off\_V\_t} dans \href{\leanblobmain/AlgebraicGeometry/Folder58DepthComparison.lean}{\texttt{Folder58DepthComparison.\allowbreak{}lean}}. Ces inégalités portent sur les points de $Y'$, là où la page ne demande rien, et ne sont pas déduites de ses hypothèses : l'énoncé est ramené à 0EJ7, non démontré. On se reportera aux notes de Grothendieck (\lot{58}{3}{45}).\par}

\part{Descente}
\section[Cote 128 : descente le long d'un conducteur nilpotent, idéaux d'équivalence de rang deux]{Cote 128 : descente le long d'un conducteur nilpotent, idéaux d'équivalence de rang deux\protect\verifie{AlgebraicGeometry/Folder128}}\label{sec:128}

\rubrique{Le feuillet} La cote 128, \emph{Descente non plate. Modules formels}, trente et une pages non datées, compare le complexe d'Amitsur d'une extension $A \subset A'$ à celui de sa réduction modulo un idéal nilpotent. Sept pages (12 à 18) y traitent de \q{résultats auxiliaires sur les relations d'équivalence}. La proposition~1 de la page~12 affirme que, si $A'/A$ est isomorphe au corps résiduel $k = A/\mathfrak m$, il n'y a sur $\operatorname{Spec} A'$, au-dessus de $\operatorname{Spec} A$, que deux relations d'équivalence : la plus fine et la moins fine (\lot{128}{1}{12}). La page~13 ramène l'énoncé au cas où $A = k$ est un corps et $A'$ une $k$-algèbre de rang~$2$, traite $k \times k$ et s'arrête sur \q{$A' \simeq k[\varepsilon]$} (\lot{128}{1}{13}). On démontre ici ce cas d'un corps et la réduction qui y ramène le cas local, puis, à la fin de la section, le résultat de descente des pages 4 à~9 : la descente plate effective se remonte le long d'un idéal nilpotent contenu dans le conducteur.

\rubrique{Conventions} \emph{Idéaux d'équivalence.} Sur un ensemble $X$, une relation d'équivalence est une partie $R \subset X \times X$ qui contient la diagonale, est stable par l'échange $(x, y) \mapsto (y, x)$ et vérifie : si $(x, y)$ et $(y, z)$ sont dans $R$, $(x, z)$ aussi. Pour $X = \operatorname{Spec} A$ au-dessus d'un corps $k$, le produit $X \times_k X$ est $\operatorname{Spec}(A \otimes_k A)$, et un sous-schéma fermé de ce produit est donné par un idéal $J$ de $A \otimes_k A$, d'autant plus petit que le sous-schéma est gros. Les trois axiomes se traduisent alors ainsi (la lecture les énonce après la proposition~3 du n\textsuperscript{o}~1, pages 9 à~11) :
\begin{itemize}
\item réflexivité : $R$ contient la diagonale, c'est-à-dire $J \subset \Delta = \operatorname{Ker}(A \otimes_k A \to A, \ a \otimes b \mapsto ab)$ ;
\item symétrie : $J$ est stable par l'échange $a \otimes b \mapsto b \otimes a$ ;
\item transitivité : $p_{13}(J) \subset p_{12}(J) + p_{23}(J)$ dans $A \otimes_k A \otimes_k A$, où $p_{12}(a \otimes b) = a \otimes b \otimes 1$, $p_{13}(a \otimes b) = a \otimes 1 \otimes b$ et $p_{23}(a \otimes b) = 1 \otimes a \otimes b$ engendrent des idéaux.
\end{itemize}
La dernière condition dit que le sous-schéma de $X^3$ formé des $(x, y, z)$ avec $(x, y) \in R$ et $(y, z) \in R$ s'envoie dans $R$ par $(x, y, z) \mapsto (x, z)$. Les deux idéaux extrêmes sont $J = \Delta$, la diagonale, relation la plus fine, et $J = 0$, le produit tout entier, relation la moins fine.

\rubrique{Énoncés} \emph{L'intuition.} Une $k$-algèbre de rang~$2$ est un \q{schéma à deux points}, au sens géométrique : deux points distincts ($k \times k$), un point double ($k[\varepsilon]$, $\varepsilon^2 = 0$), ou un seul point de degré~$2$ (une extension quadratique de $k$). Pour deux points, la question est celle des relations d'équivalence sur un ensemble à deux éléments, et il y en a deux. Pour le point double, on pourrait craindre une relation intermédiaire, qui identifierait le point à lui-même \q{à l'ordre un} sans l'identifier à son vecteur tangent ; la transitivité l'interdit (figure~\ref{fig:128-rang-deux}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=stealth, every node/.style={font=\small}]
% Spec(k x k) : deux points, le carré a quatre points
\draw[black!35] (0,-0.5) -- (2.6,-0.5) (-0.5,0) -- (-0.5,2.6);
\foreach \x/\l in {0.6/x, 2/y} { \fill (\x,-0.5) circle (1.6pt); \node[below] at (\x,-0.5) {$\l$}; \fill (-0.5,\x) circle (1.6pt); \node[left] at (-0.5,\x) {$\l$}; }
\draw[frise, thick, dashed] (0.2,0.2) -- (2.4,2.4) node[above right=-2pt] {$\Delta$};
\foreach \x in {0.6, 2} \foreach \y in {0.6, 2} \draw[fill=white] (\x,\y) circle (2.2pt);
\fill[frise] (0.6,0.6) circle (2.2pt) (2,2) circle (2.2pt);
\node[align=center] at (1.05,-1.55) {$\operatorname{Spec}(k \times k)$ : \\ $0$ garde les quatre points, \\ $\Delta$ les deux de la diagonale};
% Spec(k[eps]) : un point double ; trois sous-schémas du carré
\begin{scope}[xshift=5.2cm]
\foreach \c/\t/\col/\q/\ds/\dd in {0/{$J = 0$}/black/1/1/0, 3.2/{$J = k\,\varepsilon_1\varepsilon_2$}/piste/0/1/0, 6.4/{$J = \Delta$}/frise/0/0/1} {
  \begin{scope}[xshift=\c cm]
  \ifnum\q=1 \fill[black!15] (0,0) rectangle (1.1,1.1); \fi
  \ifnum\ds=1 \draw[->, thick, \col] (0,0) -- (1.5,0) node[below] {$\varepsilon_1$}; \draw[->, thick, \col] (0,0) -- (0,1.5) node[left] {$\varepsilon_2$}; \fi
  \ifnum\dd=1 \draw[->, thick, \col] (0,0) -- (1.2,1.2) node[above right=-2pt] {$\varepsilon_1 = \varepsilon_2$}; \fi
  \fill (0,0) circle (2pt);
  \node[\col] at (0.75,-0.75) {\t};
  \end{scope}
}
\node[align=center] at (4,-1.55) {$\operatorname{Spec}(k[\varepsilon] \otimes_k k[\varepsilon]) = \operatorname{Spec} k[\varepsilon_1, \varepsilon_2]/(\varepsilon_1^2, \varepsilon_2^2)$ : un seul point, \\ avec ses directions tangentes $\varepsilon_1$, $\varepsilon_2$ et le terme croisé $\varepsilon_1 \varepsilon_2$ (en gris)};
\end{scope}
\end{tikzpicture}
\caption{Les sous-schémas du carré $\operatorname{Spec}(A \otimes_k A)$ pour les deux modèles de rang~$2$. Pour $k \times k$, deux points, les relations $0$ et $\Delta$ sont le carré entier et sa diagonale. Pour $k[\varepsilon]$, un point double, le carré est un seul point épaissi ; $\Delta$ ne garde que la direction diagonale, et l'idéal intermédiaire $k\,\varepsilon_1\varepsilon_2$ ôte le seul terme croisé. Il n'est pas transitif : dans $A^{\otimes 3}$, placer le point du milieu à l'origine annule $\varepsilon_1\varepsilon_2$ et $\varepsilon_2\varepsilon_3$, mais pas $\varepsilon_1\varepsilon_3$.}
\label{fig:128-rang-deux}
\end{figure}

\begin{encadre}
\begin{theoreme}[Grothendieck, page 12, proposition~1 (i), cas d'un corps]\label{thm:128-deux}
Soient $k$ un corps et $A$ une $k$-algèbre commutative de dimension~$2$. Les idéaux d'équivalence de $A \otimes_k A$ sont exactement $0$ et~$\Delta$.
\end{theoreme}
\end{encadre}

\begin{proof}
Les deux idéaux $0$ et $\Delta$ sont d'équivalence : pour $\Delta$, la symétrie vient de la commutativité de $A$, et la transitivité de l'identité $p_{13}(\delta s) = p_{12}(\delta s) + p_{23}(\delta s)$, où $\delta s = 1 \otimes s - s \otimes 1$, ces éléments engendrant~$\Delta$.

Réciproquement, soit $J$ un idéal d'équivalence. Pour $x \in A$ hors de $k$, $(1, x)$ est une base de $A$, et $\Delta = A \cdot \delta x$ : le $A$-module $\Delta$ est engendré par les $\delta s$, et $\delta(c + dx) = d\,\delta x$. Tout élément de $J$ s'écrit donc $a \cdot \delta x = a \otimes x - ax \otimes 1$, et il suffit de montrer que $J = 0$ ou que $\delta x \in J$ pour un tel~$x$.

Si tout élément non nul de $A$ est inversible, un élément non nul $a \cdot \delta x$ de $J$ donne $\delta x = a^{-1} \cdot (a \cdot \delta x) \in J$. Sinon, soit $e$ non nul et non inversible ; il n'est pas dans $k$, et $e^2 = s + re$ avec $s, r \in k$. Si $s \neq 0$, $e \cdot s^{-1}(e - r) = 1$ ; donc $s = 0$ et $e^2 = re$.

Si $r \neq 0$, $f = e/r$ est un idempotent hors de $k$ (c'est le cas $k \times k$). Un élément de $J$ s'écrit $t = c\,(1 \otimes f) + d\,(f \otimes f) - (c + d)(f \otimes 1)$. On calcule $(f \otimes 1)\,t = (c + d)\,w_1$ et $(1 \otimes 1 - f \otimes 1)\,t = c\,w_2$, avec $w_1 = f \otimes f - f \otimes 1$ et $w_2 = 1 \otimes f - f \otimes f$. Si $t \neq 0$, l'un des scalaires $c + d$, $c$ est non nul, donc $w_1$ ou $w_2$ est dans~$J$. Or $w - \sigma(w) = \delta f$ pour $w = w_1$ comme pour $w = w_2$, où $\sigma$ est l'échange, et la symétrie donne $\delta f \in J$.

Si $r = 0$, $e^2 = 0$ (c'est le cas $k[\varepsilon]$). Un élément de $J$ s'écrit $t = c\,\delta e + d\,(e \otimes e)$, et $(e \otimes 1)\,t = c\,(e \otimes e)$. Supposons $\delta e \notin J$. Si $c \neq 0$, $e \otimes e \in J$, puis $c\,\delta e = t - d\,(e \otimes e) \in J$, contradiction ; donc $J \subset k\,(e \otimes e)$. Si de plus $J \neq 0$, $e \otimes e \in J$. Soit $\chi : A \to k$ le caractère $c + de \mapsto c$, et $\varphi : A^{\otimes 3} \to A^{\otimes 2}$ le morphisme d'algèbres $a \otimes b \otimes c \mapsto \chi(b)\, a \otimes c$, qui \q{oublie le point du milieu}. Il annule $p_{12}(e \otimes e) = e \otimes e \otimes 1$ et $p_{23}(e \otimes e) = 1 \otimes e \otimes e$, donc les idéaux $p_{12}(J)$ et $p_{23}(J)$, mais envoie $p_{13}(e \otimes e) = e \otimes 1 \otimes e$ sur $e \otimes e \neq 0$. La transitivité est en défaut ; donc $J = 0$.

Dans tous les cas, $J = 0$ ou $\delta x \in J$ pour un $x \notin k$, et alors $\Delta = A \cdot \delta x \subset J \subset \Delta$.
\end{proof}

\begin{remarque}
La démonstration n'utilise ni la clôture algébrique de $k$, que la page s'accorde en interligne, ni la classification des algèbres de rang~$2$ : elle couvre d'un coup les extensions quadratiques, séparables ou non. Le cas $k[\varepsilon]$, que la page laisse après \q{$\varepsilon^2 = 0$}, est celui de la lecture : l'idéal $k\,\varepsilon_1\varepsilon_2$ est réflexif et symétrique, mais pas transitif. Le cas $k \times k$ se règle, lui, par la seule symétrie : les idéaux $k\,(f \otimes (1 - f))$ et $k\,((1 - f) \otimes f)$, réflexifs et transitifs, correspondent aux deux relations non symétriques d'un ensemble à deux éléments.
\end{remarque}

\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Lean formalise la définition des idéaux d'équivalence par les trois conditions ci-dessus, pour $A$ commutative de dimension~$2$ sur un corps quelconque, et démontre le théorème~\ref{thm:128-deux} dans les deux sens. L'idéal $\Delta$ y est le noyau de la multiplication \texttt{Algebra.\allowbreak{}TensorProduct.\allowbreak{}lmul'}, et les $\delta s$ l'engendrent comme $A$-module par un résultat de mathlib qui sert à définir les différentielles de Kähler.\par\endgroup

La partie difficile de la proposition~1 (i) est la réduction du cas général au cas d'un corps. Elle passe par la proposition~3 du n\textsuperscript{o}~1 et son corollaire~2 (pages 9 à~11) : la réduction modulo $\mathfrak m$ induit une bijection entre les idéaux d'équivalence de $A' \otimes_A A'$ et ceux de $A'_0 \otimes_k A'_0$, parce que l'idéal d'augmentation se réduit isomorphiquement (lemme du serpent). Cette réduction est démontrée plus bas, pour $I = \mathfrak m$ et dans le sens qui sert (théorème~\ref{thm:128-prop1}) ; ni la traduction entre idéaux et sous-schémas fermés, ni les points (ii) et (iii) de la proposition ne sont formalisés.

\noindent\emph{Le critère sur un corps.} Prenons $A = k$ et notons, comme dans le théorème~\ref{thm:128-deux}, $A$ l'algèbre finie (le $A'$ de la page). L'hypothèse \q{$\delta(x)$ engendre l'idéal $\Delta$ de $A'' = (A \otimes_k A)/J$} se lit dans $A \otimes_k A$ : $\Delta \subset (\delta x) + J$. L'exactitude de $k \to A \rightrightarrows A''$ dit que $\delta x \in J$ seulement pour $x \in k$. Les feuillets distinguent deux cas : $A$ non radiciel, ramené à $k^n$ où un décompte donne $n = 2$, et $A$ radiciel, ramené à $k \oplus V$ avec $V^2 = 0$, où la page~18 s'arrête sur \q{il faut prouver} $\dim V = 1$. La démonstration ci-dessous évite cette distinction : elle regarde $J$ point par point.

\noindent\emph{L'idée.} Fixer le premier point en un point $\chi$ transporte l'hypothèse sur $\Delta$ dans l'idéal maximal $\mathfrak m_\chi$ de $A$ : modulo $\varphi_\chi(J)$, il est engendré par n'importe lequel de ses éléments non nuls. Si $\varphi_\chi(J) = 0$ en un point, cet idéal est donc de dimension au plus~$1$ et $\dim_k A \leq 2$ ; sinon, en chaque point, le lemme de Nakayama donne $\Delta \subset J$, et l'exactitude force $A = k$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 14 à 18, proposition~2, cas d'un corps]\label{thm:128-colongueur}
Soient $k$ un corps, $A$ une $k$-algèbre commutative de dimension finie dont tous les corps résiduels sont $k$, et $J \subset \Delta$ un idéal de $A \otimes_k A$. On suppose que $\delta x \in J$ entraîne $x \in k$, et que $\Delta \subset (\delta x) + J$ pour tout $x \notin k$. Alors $\dim_k A \leq 2$, c'est-à-dire $\mathrm{long}(A/k) \leq 1$. Si de plus $J$ est un idéal d'équivalence et $\dim_k A = 2$, alors $J = 0$, c'est-à-dire $A'' = A \otimes_k A$.
\end{theoreme}
\end{encadre}

\begin{proof}
Un point $\chi : A \to k$ (un morphisme de $k$-algèbres, d'idéal $\mathfrak m_\chi = \operatorname{Ker} \chi$) donne le morphisme $\varphi_\chi : A \otimes_k A \to A$, $a \otimes b \mapsto \chi(a)\, b$, qui \q{fixe le premier point en $\chi$}. Il envoie $\delta x$ sur $x - \chi(x)$, et $\Delta$ dans $\mathfrak m_\chi$. Pour $0 \neq z \in \mathfrak m_\chi$ (donc $z \notin k$) et $y \in \mathfrak m_\chi$, écrivons $\delta y = u\, \delta z + j$ avec $j \in J$ ; en appliquant $\varphi_\chi$, $y = \varphi_\chi(u)\, z + \varphi_\chi(j)$. Ainsi $\mathfrak m_\chi \subset A z + \varphi_\chi(J)$.

Premier cas : $\varphi_\chi(J) = 0$ pour un point $\chi$. Alors tout $z \neq 0$ de $\mathfrak m_\chi$ l'engendre. Si $\mathfrak m_\chi = 0$, $A = k$. Sinon, soit $z \neq 0$ dans $\mathfrak m_\chi$ et $\mathfrak n$ un idéal maximal contenant l'annulateur de $z$ ; c'est le noyau d'un point $\chi'$. Pour $w \in \mathfrak n$, si $wz \neq 0$, il engendre $\mathfrak m_\chi$ : $z = bwz$, donc $1 - bw$ annule $z$ et serait dans $\mathfrak n$ avec $bw$, absurde. Donc $\mathfrak n z = 0$, et $bz = \chi'(b)\, z$ pour tout $b$ : $\mathfrak m_\chi = kz$ et $A = k \oplus kz$.

Second cas : $\mathfrak m_\chi \subset \varphi_\chi(J)$ pour tout $\chi$ (si $\varphi_\chi(J)$ contient $y_0 \neq 0$, on prend $z = y_0$ ci-dessus). Pour $f \in \Delta$, $f \equiv \delta(\varphi_\chi f)$ modulo $\mathfrak m_\chi \Delta$ (où $A$ agit sur le premier facteur) : c'est vrai pour $f = \delta s$, car $\delta$ s'annule sur $k$, et le passage à $a \cdot f$ ajoute $(a - \chi(a)) \cdot f \in \mathfrak m_\chi \Delta$. Pour $x \in A$, choisissons $f \in J$ avec $\varphi_\chi(f) = x - \chi(x)$ ; alors $\delta x = \delta(\varphi_\chi f) \in J + \mathfrak m_\chi \Delta$. Ainsi $\Delta \subset J + \mathfrak m \Delta$ pour tout idéal maximal $\mathfrak m$, puisque tous sont des $\mathfrak m_\chi$. Par le lemme de Nakayama, appliqué en chaque idéal maximal au $A$-module de type fini $(\Delta + J)/J$, $\Delta \subset J$ ; l'exactitude donne alors $x \in k$ pour tout $x$, soit $A = k$.

Enfin, si $\dim_k A = 2$ et si $J$ est un idéal d'équivalence, le théorème~\ref{thm:128-deux} donne $J = 0$ ou $J = \Delta$, et $J = \Delta$ contredirait l'exactitude.
\end{proof}

\begin{remarque}
La première assertion n'utilise de $J$ que l'inclusion $J \subset \Delta$ : ni la symétrie, ni la transitivité, ni la nilpotence de $J$ que la page souligne sans la justifier. Le décompte \q{$2(n-1) = n^2 - n$} du cas non radiciel et le calcul de $\dim V$ de la page~18 sont deux instances du premier cas, $\varphi_\chi(J) = 0$ ; le second cas est celui où la relation ne relie $\chi$ à aucun autre point, ni infinitésimalement.
\end{remarque}

\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Lean démontre le théorème~\ref{thm:128-colongueur} sous ces hypothèses (\texttt{Colength.\allowbreak{}finrank\_le\_two}, \texttt{Colength.\allowbreak{}eq\_bot\_of\_finrank\_eq\_two}, réunis dans \texttt{Colength.\allowbreak{}prop2}) ; l'hypothèse sur les corps résiduels y est écrite \q{tout idéal maximal est le noyau d'un morphisme $A \to k$}, et le lemme de Nakayama en tout idéal maximal y est \texttt{Colength.\allowbreak{}le\_of\_forall\_le\_sup\_smul}. La réduction du cas local au cas d'un corps fait l'objet du théorème suivant.\par\endgroup

\noindent\emph{Du cas local au cas d'un corps.} Revenons à l'énoncé de la page~14 : $A$ local artinien d'idéal maximal $\mathfrak m$, $k = A/\mathfrak m$, et $A'$ une $A$-algèbre finie. Les idéaux d'équivalence de $A' \otimes_A A'$ se définissent comme plus haut, $\otimes_k$ devenant $\otimes_A$, et $\delta x = 1 \otimes x - x \otimes 1$. La page obtient $\mathfrak m A' = \mathfrak m$ par sa distinction radiciel / non radiciel, en s'appuyant sur la nilpotence de $J$, puis réduit modulo $\mathfrak m$ par la proposition~3 du n\textsuperscript{o}~1 et son corollaire~2 (pages 9 à~11), qui identifient l'idéal d'augmentation $\Delta$ à celui de $A'_0 = A'/\mathfrak m A'$ et transportent les idéaux d'équivalence. On suit ici la même réduction, mais $\mathfrak m A' = \mathfrak m$ se lit directement sur l'hypothèse, et l'argument point par point du théorème~\ref{thm:128-colongueur} se fait dans $A'_0$ sans passer par $A'_0 \otimes_k A'_0$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 14 à 18, proposition~2\piste{128-colength-one-equivalence-criterion}]\label{thm:128-local}
Soient $A$ un anneau noethérien, $\mathfrak m$ un idéal maximal de $A$, $k = A/\mathfrak m$, et $A'$ une $A$-algèbre finie dont tout idéal maximal est le noyau d'un morphisme de $A$-algèbres $A' \to k$ (c'est le cas si $A$ est local artinien d'idéal maximal $\mathfrak m$ et si les extensions résiduelles de $A'$ sont triviales). Soit $J \subset \Delta$ un idéal de $A' \otimes_A A'$ ; on suppose que $\delta x \in J$ entraîne $x \in A$ (exactitude de $A \to A' \rightrightarrows (A' \otimes_A A')/J$), et que $\Delta \subset (\delta x) + J$ pour tout $x \notin A$. Alors :
\begin{enumerate}
\item $\mathfrak m A'$ est contenu dans l'image de $A$ ; si $A \to A'$ est injectif, $\mathfrak m A' = \mathfrak m$ ;
\item $A'/A$ est de longueur au plus~$1$ ;
\item si de plus $J$ est un idéal d'équivalence et si $A'/A$ est de longueur~$1$, alors $J = 0$, c'est-à-dire $(A' \otimes_A A')/J = A' \otimes_A A'$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}[Esquisse]
Point~1. Tout idéal maximal $\mathfrak n$ de $A'$ est le noyau d'un point $\chi : A' \to k$, donc contient $\mathfrak m A'$. Si $x \in \mathfrak m A'$ n'était pas dans $A$, on aurait $\delta x \in \mathfrak m \Delta \subset \mathfrak n \Delta$ (car $\delta$ est $A$-linéaire et nul sur $A$), où $A'$ agit sur le premier facteur ; l'hypothèse donnerait $\Delta \subset (\delta x) + J \subset J + \mathfrak n \Delta$ pour tout $\mathfrak n$, donc $\Delta \subset J$ par le lemme de Nakayama en chaque idéal maximal de $A'$ ($\Delta$ est de type fini, $A'$ étant noethérien), et l'exactitude mettrait $x$ dans $A$.

Point~2. Pour un point $\chi$, le morphisme $\varphi_\chi : A' \otimes_A A' \to A'_0$, $a \otimes b \mapsto \chi(a)\, \bar b$, envoie $\delta x$ sur $\bar x - \chi(x)$, et l'on refait la démonstration du théorème~\ref{thm:128-colongueur} dans la $k$-algèbre finie $A'_0$, dont les corps résiduels sont $k$. Ou bien $\varphi_\chi(J) = 0$ pour un $\chi$, et l'idéal maximal de $\chi$ dans $A'_0$ est simple, d'où $\dim_k A'_0 \leq 2$. Ou bien, pour tout $\chi$, cet idéal est contenu dans $\varphi_\chi(J)$ ; la congruence $f \equiv \delta(\varphi_\chi f)$ du cas d'un corps est remplacée par : tout $t \in \Delta$ est congru à un $\delta s$ modulo $\mathfrak n_\chi \Delta$ (on écrit $a = \lambda + (a - \lambda)$ avec $\lambda \in A$ relevant $\chi(a)$). Pour $x \in A'$, prenons $f \in J$ avec $\varphi_\chi(f) = \bar x - \chi(x)$ et $s$ avec $f \equiv \delta s$ ; comme $\varphi_\chi$ annule $\mathfrak n_\chi \Delta$, $\bar x - \bar s \in k$, donc $x - s \in A + \mathfrak m A'$ et $\delta x \equiv \delta s \equiv f$ modulo $\mathfrak n_\chi \Delta$. Ainsi $\Delta \subset J + \mathfrak n \Delta$ pour tout $\mathfrak n$, puis $\Delta \subset J$ et $A' = A$. Dans le premier cas, soit $z \notin A$ : par le point~1, $1$ et $\bar z$ sont libres dans $A'_0$, donc en forment une base, et $A' = A + Az + \mathfrak m A' = A + Az$ ; tout élément non nul de $A'/A$ l'engendre, et la longueur vaut au plus~$1$.

Point~3. Soit $\Theta : A' \otimes_A A' \to A'_0 \otimes_k A'_0$ la réduction modulo $\mathfrak m$. Son noyau est contenu dans $\mathfrak m (A' \otimes_A A')$ (exactitude à droite du produit tensoriel) ; et comme $\mathfrak m A' \subset A$, $\mu (a \otimes b) = (\mu a) \otimes b = 1 \otimes \mu a b$ pour $\mu \in \mathfrak m$, de sorte que tout élément $t$ de $\mathfrak m(A' \otimes_A A')$ vaut $1 \otimes t'$ où $t'$ est son image par la multiplication : il est nul s'il est dans $\Delta$. Ainsi $\Theta$ est injectif sur $\Delta$ ; c'est la proposition~3 du n\textsuperscript{o}~1 pour $I = \mathfrak m$. Comme $\Theta$ commute à l'échange, à la multiplication et aux $p_{ij}$, $\Theta(J)$ est un idéal d'équivalence (corollaire~2, dans le sens qui sert). La longueur~$1$ fournit $z \notin A$, et le point~2 donne $\dim_k A'_0 = 2$. Par le théorème~\ref{thm:128-deux}, $\Theta(J) = 0$, d'où $J = 0$ par injectivité, ou $\Theta(J) = \Delta_0$ ; dans ce cas $\Theta(\delta z) = \Theta(j)$ pour un $j \in J$, donc $\delta z = j \in J$, contre l'exactitude.
\end{proof}

\noindent\emph{L'idée.} Quand $\mathfrak m$ annule $A'/A$, la réduction modulo $\mathfrak m$ ne perd rien sur l'idéal d'augmentation : un élément de $\mathfrak m(A' \otimes_A A')$ s'écrit $1 \otimes t'$, et il est nul s'il est dans $\Delta$. Les idéaux d'équivalence de $A' \otimes_A A'$ se lisent donc dans $A'_0 \otimes_k A'_0$, avec $\dim_k A'_0 = 2$, où le théorème~\ref{thm:128-deux} ne laisse que $0$ et~$\Delta$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 12 et 13, proposition~1 (i)\piste{128-colength-one-equivalence-criterion}]\label{thm:128-prop1}
Soient $A$ un anneau, $\mathfrak m$ un idéal maximal, $k = A/\mathfrak m$, et $A \subset A'$ une $A$-algèbre telle que $A'/A \simeq k$ comme $A$-modules. Les idéaux d'équivalence de $A' \otimes_A A'$ sont exactement $0$ et $\Delta$.
\end{theoreme}
\end{encadre}

\begin{proof}[Esquisse]
Comme $\mathfrak m$ annule $A'/A$, $\mathfrak m A' \subset A$. Soit $z$ relevant $1 \in k$ : tout $y$ s'écrit $\lambda + \nu z$ avec $\lambda, \nu \in A$, donc $1, \bar z$ engendrent $A'_0$, et ils sont libres puisque $z \notin A + \mathfrak m A'$ ; $\dim_k A'_0 = 2$. Pour un idéal d'équivalence $J$, $\Theta(J)$ est un idéal d'équivalence de $A'_0 \otimes_k A'_0$, donc $0$ ou $\Delta_0$ (théorème~\ref{thm:128-deux}). Dans le premier cas $J = 0$ par injectivité de $\Theta$ sur $\Delta$. Dans le second, tout $d \in \Delta$ a son image dans $\Delta_0 = \Theta(J)$, donc $d - j \in \Delta$ est d'image nulle pour un $j \in J$, et $d = j$ : $J = \Delta$. Réciproquement $0$ et $\Delta$ sont des idéaux d'équivalence, comme sur un corps.
\end{proof}

\begin{remarque}
Ni la nilpotence de $J$, que la page souligne sans la justifier, ni la distinction radiciel / non radiciel, ni la différentielle $d : A' \to \Delta/\Delta^2$ ne servent ; les points~1 et~2 n'utilisent de $J$ que l'inclusion $J \subset \Delta$. L'anneau de base n'a pas à être local ni artinien : il suffit qu'il soit noethérien et que tous les points de $A'$ soient rationnels au-dessus d'un même idéal maximal. La proposition~1 (i) vaut sur un anneau quelconque, sans finitude ; c'est l'énoncé de la page~12, que la page~13 ramène au cas d'un corps sans plus de détail.
\end{remarque}

\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Lean démontre le théorème~\ref{thm:128-local} sous ces hypothèses (\texttt{ColengthLocal.\allowbreak{}map\_le\_range} pour le point~1, \texttt{ColengthLocal.\allowbreak{}colength\_le\_one} pour les points 1 et~2, \texttt{ColengthLocal.\allowbreak{}eq\_bot\_of\_length\_eq\_one} pour le point~3, réunis pour $A$ local noethérien dans \texttt{ColengthLocal.\allowbreak{}prop2}), la longueur étant \texttt{Module.\allowbreak{}length} ; l'alternative du point~2 est \texttt{ColengthLocal.\allowbreak{}finrank\_le\_two\_or}, la congruence modulo $\mathfrak n \Delta$ \texttt{ColengthLocal.\allowbreak{}exists\_sub\_dl\_mem}, la réduction $\Theta$ \texttt{ColengthLocal.\allowbreak{}theta}, son injectivité sur $\Delta$ \texttt{ColengthLocal.\allowbreak{}eq\_zero\_of\_theta}, et le transport des idéaux d'équivalence \texttt{ColengthLocal.\allowbreak{}isEquivalenceIdeal\_map}. Il démontre le théorème~\ref{thm:128-prop1} (\texttt{ColengthLocal.\allowbreak{}prop1\_i}, avec \texttt{ColengthLocal.\allowbreak{}isEquivIdeal\_bot} et \texttt{ColengthLocal.\allowbreak{}isEquivIdeal\_diag}). Ne sont pas formalisés : la proposition~3 du n\textsuperscript{o}~1 et son corollaire~2 pour un idéal nilpotent $I$ quelconque du conducteur (seul le cas $I = \mathfrak m$, $\mathfrak m A' \subset A$, et le sens de $A'$ vers $A'_0$ le sont), les points (ii) et (iii) de la proposition~1, et la traduction entre idéaux et sous-schémas fermés.\par\endgroup

\noindent\emph{Descente le long d'un conducteur nilpotent.} Revenons aux pages 4 à~9 (\lot{128}{1}{4}). Soient $A \to A'$ un morphisme d'anneaux commutatifs et $I$ un idéal de $A$ que $\lambda \mapsto \lambda \cdot 1$ envoie injectivement sur un idéal de $A'$ : $I$ est contenu dans le conducteur, et le carré formé de $A$, $A'$, $A_0 = A/I$, $A'_0 = A'/IA'$ est cartésien (un carré de Milnor). Une \emph{donnée de descente} sur un $A'$-module $E'$ relativement à $A \to A'$ est un isomorphisme $\varphi : A' \otimes_A E' \to E' \otimes_A A'$ satisfaisant la condition de cocycle ; on l'écrit ici par la coaction $\psi(e) = \varphi(1 \otimes e) = \sum b_i \otimes e_i$, application $A'$-linéaire $E' \to A' \otimes_A E'$ soumise à deux conditions : la counité $\sum b_i e_i = e$ et le cocycle $\sum b_i \otimes \psi(e_i) = \sum b_i \otimes 1 \otimes e_i$. Les invariants $E = \{e \mid \psi(e) = 1 \otimes e\}$ forment le $H^0$ du complexe de descente, et la donnée est \emph{effective} si $E$ est plat sur $A$ et si $A' \otimes_A E \to E'$ est bijectif : elle est alors celle de $A' \otimes_A E$. Un morphisme $\operatorname{Spec} A' \to \operatorname{Spec} A$ est de \emph{descente effective pour les modules plats} si $M \to H^0(A'/A, M)$ est bijectif pour tout $A$-module plat $M$ et si toute donnée de descente sur un $A'$-module plat est effective. Une donnée sur $E'$ en induit une sur $E'_0 = A'_0 \otimes_{A'} E'$ relativement à $A_0 \to A'_0$, sa réduction.

\noindent\emph{L'idée.} Comme $I$ s'envoie isomorphiquement sur un idéal de $A'$, les éléments de $IA' \cdot (A' \otimes_A E')$ s'écrivent $1 \otimes y$ ; si $\psi(e) - 1 \otimes e$ est de cette forme, la counité donne $y = e - e = 0$, et un élément est invariant dès que sa réduction l'est. Les invariants modulo $I$ se relèvent donc, le lemme de Nakayama pour l'idéal nilpotent $IA'$ donne la bijectivité, et le critère local de platitude la platitude de~$E$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 4 à 7, proposition~2 et corollaire~1\piste{128-nilpotent-conductor-flat-descent}]\label{thm:128-descente}
Soient $A \to A'$ et $I$ comme ci-dessus, avec $I$ nilpotent.
\begin{enumerate}
\item Si $E'$ est un $A'$-module plat muni d'une donnée de descente dont la réduction modulo $I$ est effective, la donnée est effective.
\item Si $\operatorname{Spec} A'_0 \to \operatorname{Spec} A_0$ est un morphisme de descente effective pour les modules plats, $\operatorname{Spec} A' \to \operatorname{Spec} A$ l'est aussi.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
On note $\pi : E' \to E'_0$ la réduction, $E$ et $E_0$ les invariants de $E'$ et de $E'_0$. Le fait de base est que, $IA'$ étant égal à l'image de $I$, on a dans $A' \otimes_A N$, pour tout $A$-module $N$, $\lambda b \otimes n = 1 \otimes \lambda_b n$ avec $\lambda_b \in I$ : tout élément de $IA' \cdot (A' \otimes_A N)$ s'écrit $1 \otimes y$ avec $y \in IN$.

Étape 1 : $e$ est invariant si et seulement si $\pi(e)$ l'est. Si $\pi(e)$ est invariant, $\psi(e) - 1 \otimes e$ s'annule modulo $I$, donc vaut $1 \otimes y$ ; en appliquant la counité, $e - e = y$, d'où $y = 0$. C'est le calcul de la page~5, qui n'utilise ni $I^2 = 0$ ni la platitude. Ainsi $E \to E_0$ est surjectif, de noyau $IE'$.

Étape 2 : par l'effectivité modulo $I$, $E'_0$ est engendré par $E_0$, donc $E' = A' E + IE'$, et $E' = A'E$ par le lemme de Nakayama pour l'idéal nilpotent $IA'$ ; on en tire aussi $IE' = IE$. L'application $A' \otimes_A E \to E'$ est donc surjective.

Étape 3 : elle est injective. Un élément $t$ de son noyau a une réduction dans $A'_0 \otimes_{A_0} E_0$ qui s'envoie sur $\pi(0) = 0$, donc est nulle par l'effectivité modulo $I$ ; $t$ est alors dans $IA' \cdot (A' \otimes_A E)$, de la forme $1 \otimes y$, et son image $y$ est nulle.

Étape 4 : $E$ est plat. D'une part $E/IE \simeq E_0$ est plat sur $A_0$. D'autre part $I \otimes_A E \simeq I \otimes_{A'} (A' \otimes_A E) \simeq I \otimes_{A'} E' \to E'$ est injectif, $E'$ étant plat sur $A'$ ; c'est le seul usage de cette platitude. Le critère local de platitude pour un idéal nilpotent conclut : si $M/IM$ est plat sur $A/I$ et $I \otimes_A M \to M$ injectif, $M$ est plat. On le démontre sans hypothèse noethérienne, en remontant une filtration $J \subset J + I^{n-1} \subset \cdots \subset A$ de chaque idéal $J$ et en ramenant chaque cran, tué par $I$, à un module libre.

Pour le point 2, l'effectivité se déduit du point 1 appliqué à la réduction de la donnée. Pour $M$ plat sur $A$, on applique l'hypothèse à $M_0 = A_0 \otimes_A M$ : si $1 \otimes m = 0$ dans $A' \otimes_A M$, alors $m \in IM$, provient de $I \otimes_A M$, qui s'injecte dans $A' \otimes_A M$ par platitude, d'où $m = 0$ ; et un invariant $x$ de $A' \otimes_A M$ a une réduction de la forme $1 \otimes m_0$, d'où $x - 1 \otimes m = 1 \otimes y$ par l'étape~1 et $x = 1 \otimes (m + y)$.
\end{proof}

\begin{remarque}
La page procède autrement : elle traite le cas $I^2 = 0$ par la suite exacte de cohomologie de $0 \to I\,C^\bullet_D \to C^\bullet_D(A'/A, E') \to C^\bullet_D(A'_0/A_0, E'_0) \to 0$, puis raisonne par récurrence sur l'ordre de nilpotence. L'étape~1 montre que cette récurrence n'est pas nécessaire. Comme le note la lecture, les hypothèses $A \simeq H^0(A'/A)$ et $H^1(A'/A) = 0$ de l'énoncé ne servent pas au point~1. Le dernier pas de la page~6, l'isomorphisme $E \otimes_A A' \to E'$, presque illisible dans la première transcription, se lit à la révision du 4 décembre 2026 sur le fac-similé (passe machine non vérifiée par un lecteur ; trois mots douteux) : \q{c'est un hom.\ de $A'$-modules plats qui […] $E \otimes_A A'$ devient un isom.\ par réduction mod $IA'$, donc est un isomorphisme} ; la page s'appuie sur la platitude, et le lemme de Nakayama n'y figure que dans un passage rayé. Ce pas est ici l'étape~3, qui ne demande pas la platitude de $E'$.
\end{remarque}

\noindent\emph{L'idée.} La condition de cocycle met $\psi(e)$ dans le noyau de $A' \otimes f$, où $f = \psi - (1 \otimes \cdot)$ a pour noyau $E$ ; si $A'$ est plat, ce noyau est $A' \otimes_A E$, et la counité fait de $\psi$ l'inverse de $A' \otimes_A E \to E'$. La fidèle platitude descend ensuite la platitude et l'injectivité, et le point~3 joint ce cas classique au théorème~\ref{thm:128-descente}.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 7, exemple du corollaire~1\piste{128-nilpotent-conductor-flat-descent}]\label{thm:128-fid-plat}\leavevmode
\begin{enumerate}
\item Si $A \to A'$ est plat, $A' \otimes_A E \to E'$ est bijectif pour toute donnée de descente sur un $A'$-module $E'$, $E$ désignant ses invariants.
\item Si $A \to A'$ est fidèlement plat, $\operatorname{Spec} A' \to \operatorname{Spec} A$ est un morphisme de descente effective pour les modules plats.
\item Soient $A \to A'$ et $I$ comme au théorème~\ref{thm:128-descente}, $I$ nilpotent. Si $A'_0$ est fidèlement plat sur $A_0$, $\operatorname{Spec} A' \to \operatorname{Spec} A$ est un morphisme de descente effective pour les modules plats.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
Point 1. Soit $f = \psi - (1 \otimes \cdot) : E' \to A' \otimes_A E'$, $A$-linéaire, de noyau $E$. Le cocycle dit que $\psi(e)$ est annulé par $A' \otimes f$ ; $A'$ étant plat, le noyau de $A' \otimes f$ est l'image de $A' \otimes_A E$, qui s'injecte dans $A' \otimes_A E'$. On écrit donc $\psi(e) = j(t)$, avec $j : A' \otimes_A E \hookrightarrow A' \otimes_A E'$, et la counité donne $\theta(t) = e$ pour $\theta : A' \otimes_A E \to E'$ : $\theta$ est surjectif. Pour $x$ invariant, $\psi(\theta(b \otimes x)) = b \psi(x) = b \otimes x = j(b \otimes x)$, donc $j = \psi \circ \theta$, et $\theta$ est injectif puisque $j$ l'est.

Point 2. Pour $M$ un $A$-module, $M \to A' \otimes_A M$ est injectif par fidèle platitude. Si $E'$ est plat sur $A'$, $A' \otimes_A E \simeq E'$ est plat sur $A'$, donc $E$ est plat sur $A$ (la platitude descend le long d'un morphisme fidèlement plat) : la donnée est effective. Enfin, pour la donnée canonique sur $A' \otimes_A M$, d'invariants $N$, l'application $\iota : M \to N$, $m \mapsto 1 \otimes m$, vérifie $\theta \circ (A' \otimes \iota) = \mathrm{id}$ ; $\theta$ étant bijectif par le point~1, $A' \otimes \iota$ est surjectif, donc $\iota$ aussi par fidèle platitude : $M \simeq H^0(A'/A, M)$.

Point 3. C'est le point~2 du théorème~\ref{thm:128-descente}, dont l'hypothèse est donnée par le point~2 appliqué à $A_0 \to A'_0$.
\end{proof}

La démonstration est la descente fidèlement plate classique, écrite directement sur les coactions : elle n'utilise pas la comonadicité de l'extension des scalaires.

\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Lean définit les données de descente par la coaction (\texttt{Descent.\allowbreak{}DescentDatum}), leurs invariants, l'effectivité (\texttt{DescentDatum.\allowbreak{}IsEffective}), la réduction (\texttt{DescentDatum.\allowbreak{}reduce}) et les morphismes de descente effective pour les modules plats (\texttt{IsEffectiveDescentFlat}), et démontre le point~1 (\texttt{DescentDatum.\allowbreak{}isEffective\_of\_reduce}), le point~2 (\texttt{isEffectiveDescentFlat\_of\_quotient}) et le critère local de platitude (\texttt{flat\_of\_isNilpotent}), pour des anneaux commutatifs quelconques. L'hypothèse sur $I$ y est \texttt{IsConductorIdeal}. Il démontre aussi le théorème~\ref{thm:128-fid-plat} : le point~1 (\texttt{DescentDatum.\allowbreak{}bijective\_of\_flat}), le point~2 (\texttt{isEffectiveDescentFlat\_of\_faithfullyFlat}, avec \texttt{surjective\_of\_section} et la descente de la platitude \texttt{Module.\allowbreak{}Flat.\allowbreak{}of\_flat\_tensorProduct} de mathlib) et le point~3 (\texttt{isEffectiveDescentFlat\_of\_quotient\_faithfullyFlat}). Ne sont pas formalisés les corollaires 2 et~3 (énoncé ci-dessous).\par\endgroup

Ne sont pas démontrés ici, de la même cote :

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 8 et 9, corollaires 2 et 3\piste{128-nilpotent-conductor-flat-descent}]\nonverifie
Soient $X$ un préschéma, $\mathcal I$ un idéal quasi-cohérent nilpotent de $\mathcal O_X$ et $X' = \operatorname{Spec} \mathcal A' \to X$ affine, $\mathcal I$ s'envoyant isomorphiquement sur un idéal de $\mathcal A'$ et $X'_0$ étant fidèlement plat sur $X_0 = V(\mathcal I)$. Alors $X' \to X$ est un morphisme de descente effective pour les modules quasi-cohérents plats, et le reste après tout changement de base plat $Y \to X$.
\end{theoreme*}
\end{encadre}
{\small Le cas affine, avec l'hypothèse plus faible que $\operatorname{Spec} A'_0 \to \operatorname{Spec} A_0$ soit de descente effective pour les modules plats, est le théorème~\ref{thm:128-descente}, et le cas affine tel qu'énoncé, avec $A'_0$ fidèlement plat sur $A_0$, est le point~3 du théorème~\ref{thm:128-fid-plat}. Reste non vérifié le recollement sur un préschéma.\par}

\noindent\emph{L'idée.} Les trois hypothèses du point~3 du théorème~\ref{thm:128-fid-plat} passent au changement de base $A \to B$ : la nilpotence de $I$ et la fidèle platitude modulo~$I$ pour tout $B$, l'injectivité de $I$ dans l'anneau du dessus grâce à la platitude de~$B$. L'énoncé n'est donc que ce point~3 appliqué au-dessus de~$B$.

\begin{encadre}
\begin{theoreme}[Pages 8 et 9, corollaire~3 dans le cas affine\piste{128-nilpotent-conductor-flat-descent}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder128FlatBaseChange}
Soient $A \to S$ un morphisme d'anneaux commutatifs et $I$ un idéal nilpotent de $A$ qui s'envoie isomorphiquement sur un idéal de $S$, avec $S/IS$ fidèlement plat sur $A/I$. Pour tout morphisme plat $A \to B$, $\operatorname{Spec}(B \otimes_A S) \to \operatorname{Spec} B$ est encore un morphisme de descente effective pour les modules plats.
\end{theoreme}
\end{encadre}

\begin{proof}
Les trois hypothèses passent au changement de base. L'idéal $IB$ est nilpotent. Le morphisme $I \otimes_A B \to B \otimes_A S$ reste injectif parce que $B$ est plat, si bien que $IB$ s'envoie isomorphiquement sur un idéal de $B \otimes_A S$ : c'est le seul endroit où la platitude de $B$ sert. Enfin $(B \otimes_A S)/IB(B \otimes_A S) \simeq B/IB \otimes_{A/I} S/IS$ est fidèlement plat sur $B/IB$, pour tout $B$. On conclut par le point~3 du théorème~\ref{thm:128-fid-plat}.
\end{proof}

\noindent\emph{L'idée.} Dans $S$, l'idempotent $(1, 0)$, absent de $A$, garde $u = (\varepsilon, 0)$ et tue $v = (0, \varepsilon)$. Dans le quotient $Q = A/(u - v)$, où $u = v$, l'image de $u$ est non nulle mais s'annule après extension à $S$ : $A \to S$ n'est pas universellement injectif, condition que la descente pour tous les modules exige.

\begin{encadre}
\begin{contrexemple}[Pages 8 et 9, la restriction aux modules plats est nécessaire]\verifie[\leanblobmain]{AlgebraicGeometry/Folder128FlatBaseChange}
Soient $k$ un corps, $S = k[\varepsilon] \times k[\varepsilon]$ avec $\varepsilon^2 = 0$, $A = \{(a + b\varepsilon, a + c\varepsilon)\} \subset S$ et $I = \{(b\varepsilon, c\varepsilon)\}$. Les hypothèses du corollaire~2 sont remplies, donc $\operatorname{Spec} S \to \operatorname{Spec} A$ est de descente effective pour les modules plats ; il ne l'est pas pour tous les modules.
\end{contrexemple}
\end{encadre}

\begin{proof}
Un morphisme est de descente effective pour tous les modules si et seulement s'il est universellement injectif (Stacks, étiquette 08XA). Or $A \to S$ ne l'est pas. Posons $u = (\varepsilon, 0)$, $v = (0, \varepsilon)$ et $Q = A/(u - v)$. L'élément $u \otimes 1$ de $A \otimes_A Q = Q$ n'est pas nul, alors que dans $S \otimes_A Q$ on a $u \otimes 1 = (1, 0) \otimes \bar u = (1, 0) \otimes \bar v = (1, 0)v \otimes 1 = 0$.
\end{proof}

\noindent Les mêmes $A$, $S$ et $Q$ donnent le contre-exemple de la lecture au corollaire~3 pour un $Y = \operatorname{Spec} A/(u - v)$ non plat. Le critère 08XA et la définition de la descente pour tous les modules (étiquette 08WY) viennent de la bibliothèque d'AxiomMath \cite{axiomstacks}. Voir \texttt{cor3\_affine}, \texttt{example\_isEffectiveDescentFlat}, \texttt{example\_not\_isEffectiveDescentMorphismForModules} et \texttt{not\_injective\_rTensor} dans \href{\leanblobmain/AlgebraicGeometry/Folder128FlatBaseChange.lean}{\texttt{Folder128FlatBaseChange.\allowbreak{}lean}}.

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 19 à 29, descente infinitésimale\piste{128-infinitesimal-descent-theorem}]\nonverifie
Soient $A$ un anneau semi-local noethérien de radical $\mathfrak m$, $A'$ une $A$-algèbre finie, $A_n = A/\mathfrak m^{n+1}$ et $A'_n = A' \otimes_A A_n$. Les trois conditions suivantes, imposées pour tout $n$, sont équivalentes : $H^1(A'_n/A_n) = 0$ ; $H^1(A'_n/A_n, \mathrm{GL}_r)$ est trivial ; la descente des modules quasi-cohérents plats le long de $\operatorname{Spec} A'_n \to \operatorname{Spec} H^0(A'_n/A_n)$ est effective. Elles entraînent la descente effective des modules plats de type fini le long de $\operatorname{Spec} A' \to \operatorname{Spec} H^0(A'/A)$.
\end{theoreme*}
\end{encadre}
{\small Le théorème lui-même reste non vérifié : mathlib n'a ni la cohomologie d'Amitsur $H^1(A'/A)$ ni le $H^1$ non abélien $H^1(A'/A, \mathrm{GL}_r)$, et sa démonstration (pages 26 à~29) repose sur le lemme~1 et ses corollaires 2 et~3, que la lecture trouve non démontrés : le cobord multiplicatif d'une unité $u$ est $u^{-1}\partial(u)$, non $\partial(u)$, et le carré de la page~20 ne commute pas. On vérifie ci-dessous les morceaux de la démonstration qui tiennent tels quels (\lot{128}{1}{19}).\par}

\noindent\emph{Rendre une matrice inversible.} Le lemme~2 fournit l'hypothèse du corollaire~2 dans la récurrence de la partie~a) : toute matrice sur $\widetilde B_0 = H^0(A'_0/A_0)$ devient inversible quand on lui ajoute une matrice venue de $B$. La page le démontre sous deux hypothèses, (i) corps résiduels infinis et (ii) extensions résiduelles radicielles ; la lecture observe que (i) est superflue sous (ii). La révision du 4 décembre 2026 sur le fac-similé (passe machine non vérifiée par un lecteur) lit toutefois la ligne d'hypothèse, de façon douteuse, \q{Supposons l'une des conditions suivantes satisfaites} : si cette lecture tient, la page énonce le lemme sous (i) ou sous (ii), et l'énoncé ci-dessous en est le cas (ii), non un renforcement.

\noindent\emph{L'idée.} Une matrice sur $C$ est inversible quand son déterminant ne s'annule dans aucun corps résiduel $k(\mathfrak n)$, et le lemme chinois laisse choisir $v$ séparément au-dessus de chaque $\mathfrak m = \mathfrak n \cap B$. Sur un corps résiduel infini, on ajoute un scalaire qui évite les racines du polynôme caractéristique ; sur un corps fini, parfait, l'extension radicielle est triviale, et l'on relève directement $1 - \bar u$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 23, lemme~2, sans l'hypothèse (i)\piste{128-infinitesimal-descent-theorem}]\label{thm:128-lemme2}
Soient $B$ un anneau et $C$ une $B$-algèbre entière n'ayant qu'un nombre fini d'idéaux maximaux. On suppose que deux idéaux maximaux distincts de $C$ induisent des idéaux distincts de $B$ et que chaque extension résiduelle $k(\mathfrak n)/k(\mathfrak m)$ est radicielle. Alors pour tout $n \geq 1$ et toute $u \in \mathbb M_n(C)$, il existe $v \in \mathbb M_n(B)$ telle que $u + \varphi(v)$ soit inversible. En particulier ($n = 1$, N.B. du lemme~1, page~19) $C = C^* + \varphi(B)$.
\end{theoreme}
\end{encadre}

\begin{proof}
Une matrice carrée sur $C$ est inversible si et seulement si son déterminant n'est dans aucun idéal maximal $\mathfrak n$ ; il suffit donc de trouver $v$ telle que $\det(u + v)$ soit non nul dans chaque corps $k(\mathfrak n) = C/\mathfrak n$. Les idéaux $\mathfrak m = \mathfrak n \cap B$ sont maximaux ($C$ est entière sur $B$) et deux à deux distincts, donc deux à deux étrangers : par le lemme chinois, appliqué coefficient par coefficient, on peut prescrire $v$ modulo chacun d'eux. On se ramène ainsi à un seul $\mathfrak n$, et à trouver $w \in \mathbb M_n(B)$ avec $\det(\bar u + \bar w) \neq 0$ dans $k(\mathfrak n)$.

Si $k(\mathfrak m)$ est infini, on prend $w = t$ scalaire : $\det(t + \bar u)$ est la valeur en $t$ du polynôme caractéristique de $-\bar u$, unitaire, donc non nul, qui n'a qu'un nombre fini de racines dans $k(\mathfrak n)$, alors que $k(\mathfrak m) \to k(\mathfrak n)$ est injectif. Si $k(\mathfrak m)$ est fini, il est parfait ; l'extension $k(\mathfrak n)/k(\mathfrak m)$, radicielle et algébrique, est alors séparable, donc triviale : $B \to k(\mathfrak n)$ est surjectif, et on relève $1 - \bar u$ en $w$, de sorte que $\bar u + \bar w = 1$.
\end{proof}

\begin{remarque}
Sur un corps résiduel infini, l'hypothèse radicielle ne sert pas, ni la finitude de $C$ : le Lean énonce aussi le lemme sous la forme \q{à chaque $\mathfrak n$, $k(\mathfrak m)$ est infini ou $B \to k(\mathfrak n)$ est surjectif}. Pour le N.B. du lemme~1, avec $C = \widetilde B_0$ et $B = \overline B$, il reste à savoir que $\operatorname{Spec} \widetilde B_0 \to \operatorname{Spec} \overline B$ est radiciel, ce que la page affirme sans le démontrer.
\end{remarque}

\noindent\emph{Descendre relativement à $A'/A$ ou à $A'/H^0$.} Les pages 26 et~27 identifient, entre crochets, la donnée de descente relativement à $A'_n/A_n$ à celle relativement à $A'_n/B^{(n)}$. C'est exact : pour $b \in H^0(A'/A)$, $b \otimes 1 = 1 \otimes b$ dans $A' \otimes_A A'$, et en multipliant par $s \otimes 1$ puis en faisant agir $A' \otimes_A A'$ sur $A' \otimes_A E$, on obtient $bs \otimes e = s \otimes be$ ; l'application canonique $A' \otimes_A E \to A' \otimes_B E$ a donc un inverse, pour tout $A'$-module $E$ et tout $B$ entre $A$ et $H^0(A'/A)$. Les complexes d'Amitsur et les données de descente relatives à $A'/A$ et à $A'/B$ coïncident, et $H^0(A'/B) = H^0(A'/A)$.

\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Lean démontre le lemme~2 sans l'hypothèse (i) (\texttt{Infinitesimal.\allowbreak{}lemme2}, sous la forme générale \texttt{Infinitesimal.\allowbreak{}exists\_isUnit\_add\_map}), le cas $n = 1$ (\texttt{Infinitesimal.\allowbreak{}exists\_isUnit\_add}), l'identification des produits tensoriels (\texttt{Infinitesimal.\allowbreak{}tensorEquiv}, \texttt{Infinitesimal.\allowbreak{}bijective\_mapOfCompatibleSMul}, \texttt{Infinitesimal.\allowbreak{}mem\_H0\_iff}, avec $H^0(A'/A)$ défini comme égaliseur, \texttt{Infinitesimal.\allowbreak{}H0}), et l'identité $p_2(u)\,p_1(u)^{-1} = 1 + p_1(u)^{-1}\,(p_2(u) - p_1(u))$ qui fait du cobord multiplicatif une dérivée logarithmique (\texttt{Infinitesimal.\allowbreak{}coboundary\_mul\_eq}). Ne sont pas formalisés : les $H^1$ d'Amitsur, additif et non abélien, le lemme~1 et ses corollaires, la récurrence sur $n$ de la partie~a), le passage à la limite de la partie~b) (Mittag-Leffler, Artin--Rees) et la partie~c) ; le théorème encadré ci-dessus reste donc non vérifié.\par\endgroup
\section[La question de Buffalo : une relation d'équivalence finie non effective (Venken, 1971)]{La question de Buffalo : une relation d'équivalence finie non effective (Venken, 1971)\protect\verifie[\leanblobmain]{AlgebraicGeometry/EffectiveVenken}}\label{sec:venken}

\rubrique{Contexte} Cette section ne porte pas sur une cote du fonds. Elle répond à une question que Grothendieck a laissée ouverte deux fois. En 1961, dans le troisième exposé sur la construction des schémas, il écrit qu'il ne sait pas si une relation d'équivalence finie, sans hypothèse de platitude, est toujours effective, même sur un corps \cite{fga3}. Le 11 juillet 1973, à la fin d'une séance de son cours de Buffalo, il la donne encore comme problème ouvert, en ajoutant qu'il attend une réponse négative et que la question est \q{très élémentaire}. La réponse était imprimée depuis deux ans : c'est le corollaire~3.1 d'une note de Jacques Venken aux \emph{Comptes rendus} \cite{venken}, dont le titre parle de descente des modules plats et qui, de ce fait, semble être passée inaperçue.

\rubrique{Conventions} \emph{L'idée.} On reprend le vocabulaire de la section~\ref{sec:128}. Soit $A$ une algèbre de dimension finie sur un anneau $k$ et $J \subset A \otimes_k A$ un idéal d'équivalence : il est contenu dans le noyau de la multiplication, stable par l'échange des facteurs, et vérifie la condition de transitivité. Le quotient de $\operatorname{Spec} A$ par la relation est le spectre de l'anneau des invariants
\[
  A^J = \{\, a \in A : a \otimes 1 - 1 \otimes a \in J \,\}.
\]
Les éléments $b \otimes 1 - 1 \otimes b$, pour $b$ invariant, engendrent un idéal $J_{A^J} \subset J$, celui de la relation \q{avoir la même image dans le quotient}. La relation est \emph{effective} quand les deux coïncident, c'est-à-dire quand elle est exactement la relation définie par son propre quotient. Pour une relation finie et plate, c'est toujours le cas (SGA~3, exposé~V \cite{sga3-1}). La question est de savoir si la platitude est nécessaire. Comme tout est de dimension finie, la réponse est une affaire d'algèbre linéaire : il suffit d'exhiber un élément de $J$ qui n'est pas dans $J_{A^J}$, et pour le montrer, une forme linéaire qui s'annule sur $J_{A^J}$ et pas sur cet élément.

\emph{L'exemple de Venken.} Soit $B$ le quotient de $k[M, N, X, Y, Z, W]$ par l'idéal engendré par
\[
  M^2,\ MN,\ N^2,\ X^3,\ Y^3,\ Z^3,\ W^3,\ YZ,\ NY,\ MZ,\ NXY,\ MYW
\]
et par tous les monômes de degré~$3$ en $X, Y, Z, W$ ; on note les classes en minuscules. C'est une algèbre locale, de base les $33$ monômes qui échappent à ces relations, tous de degré au plus~$3$. Venken considère la sous-algèbre engendrée par $m$, $n$, $mx$, $nw$ et $my - nz$, et la relation d'équivalence sur $\operatorname{Spec} B$ dont l'idéal est
\[
  I_V = \bigl(a \otimes 1 - 1 \otimes a : a = m, n, mx, nw, my - nz\bigr) + (mxy \otimes w) \subset B \otimes_k B .
\]
Les premiers générateurs disent que deux points ont les mêmes valeurs de $m, n, mx, nw, my - nz$ ; le dernier ajoute une condition qui n'est pas de cette forme.

\rubrique{Énoncés}

\begin{encadre}
\begin{enonce}[Venken 1971, corollaire~3.1, sous la forme démontrée en Lean]
Soit $k$ un anneau commutatif non nul, et $B$, $I_V$ comme ci-dessus.
\begin{enumerate}
\item $I_V$ est un idéal d'équivalence : il est contenu dans le noyau de la multiplication $B \otimes_k B \to B$, il est stable par l'échange des facteurs, et $p_{13}(I_V) \subset p_{12}(I_V) + p_{23}(I_V)$ dans $B \otimes_k (B \otimes_k B)$.
\item Ses invariants forment le sous-module engendré par les dix éléments
\[
  1,\ m,\ n,\ mx,\ nz - my,\ nw,\ mx^2,\ my^2,\ nz^2,\ nw^2 .
\]
\item $mxy \otimes w$ appartient à $I_V$ mais pas à l'idéal engendré par les $b \otimes 1 - 1 \otimes b$, $b$ invariant. La relation n'est donc pas effective.
\end{enumerate}
\end{enonce}
\end{encadre}

\noindent Le point~2 contient une petite surprise : la sous-algèbre de Venken a pour base les six éléments $1$, $m$, $n$, $mx$, $nw$ et $my - nz$, et les invariants de la relation sont plus nombreux. Les quatre éléments de degré~$3$, $mx^2$, $my^2$, $nz^2$ et $nw^2$, sont invariants sans appartenir à cette sous-algèbre. Cela ne change pas la conclusion, mais il faut les connaître pour la démontrer, puisque l'idéal $J_{A^J}$ dépend de tous les invariants.

\begin{proof}
Tout se ramène à des identités entre éléments de $B \otimes_k B$, et l'on travaille dans la base des $33 \times 33$ produits $u \otimes v$ de monômes de base. La table de multiplication de $B$ est calculée une fois, et Lean la vérifie terme à terme.

\emph{Réflexivité.} Chaque générateur de $I_V$ s'envoie sur $0$ par la multiplication : $a \cdot 1 - 1 \cdot a = 0$, et $mxy \cdot w = mxyw = 0$ puisque $MYW$ est dans l'idéal.

\emph{Symétrie et transitivité.} L'échange envoie $a \otimes 1 - 1 \otimes a$ sur son opposé, qui est dans $I_V$ ; pour l'image $w \otimes mxy$ du dernier générateur, on exhibe une combinaison explicite des générateurs de $I_V$ à coefficients dans $B \otimes_k B$ qui lui est égale (neuf termes). De même, chaque image par $p_{13}$ d'un générateur est écrite comme combinaison explicite d'images par $p_{12}$ et $p_{23}$ (vingt termes en tout). Ce sont des certificats : trouver la combinaison demande un calcul, la vérifier n'est qu'un développement.

\emph{Les invariants.} Que les dix éléments soient invariants se vérifie de la même façon, par des combinaisons explicites. L'inclusion inverse est la partie délicate : il faut montrer qu'aucun autre élément de $B$ n'est invariant. On utilise vingt-trois formes linéaires $\psi_p$ sur $B \otimes_k B$, à coefficients entiers, qui s'annulent sur $I_V$. Si $b = \sum_s c_s\, s$ est invariant, alors $\psi_p(b \otimes 1 - 1 \otimes b) = 0$ pour tout $p$, et ces vingt-trois équations linéaires en les coefficients $c_s$ forcent $b$ à être une combinaison des dix éléments. Les formes et les combinaisons sont à coefficients entiers et l'argument ne divise jamais : c'est pourquoi l'énoncé vaut sur tout anneau commutatif non nul.

\emph{La non-effectivité.} Soit $\varphi$ la forme linéaire sur $B \otimes_k B$, à seize coefficients non nuls, tous entiers, que fournit le calcul. On vérifie qu'elle s'annule sur tous les produits $(u \otimes v)(b \otimes 1 - 1 \otimes b)$, pour $u, v$ monômes de base et $b$ l'un des dix invariants ; elle s'annule donc sur l'idéal $J_{A^J}$ qu'ils engendrent. Et $\varphi(mxy \otimes w) = 1$. Donc $mxy \otimes w \notin J_{A^J}$, alors que $mxy \otimes w \in I_V$ par définition.
\end{proof}

\rubrique{La preuve en Lean} \emph{Comment la preuve a été trouvée, et ce qu'elle vérifie.} Les combinaisons et les formes linéaires ont été obtenues par une élimination de Gauss sur $\mathbf Q$, dans la base des monômes, dont tous les pivots valent $\pm 1$ ; c'est ce qui permet des certificats à coefficients entiers, valables sur tout anneau. Lean ne refait pas l'élimination : il vérifie les certificats, chacun par un calcul sur des listes d'entiers que le noyau évalue (\texttt{decide +kernel}, sans \texttt{native\_decide}). Découpées par degré, ces vérifications prennent une à deux minutes. La démonstration n'utilise que les trois axiomes standard de Lean. Venken, lui, démontre la non-effectivité par la cohomologie d'Amitsur : $mxy \otimes w$ définit une classe non nulle dans $H^1(B/A, \mathbb G_a)$. Le certificat $\varphi$ joue ici le rôle de cette classe.

\emph{Dans le langage des schémas.} La traduction entre idéaux d'équivalence et relations d'équivalence de schémas est démontrée en Lean. Soient $K$ un anneau commutatif, $B$ une $K$-algèbre et $I \subset B \otimes_K B$ un idéal contenu dans le noyau de la multiplication, stable par l'échange $\sigma$, avec $\mathrm{pr}_{13}^*(I) \subset \mathrm{pr}_{12}^*(I) + \mathrm{pr}_{23}^*(I)$. Alors $\operatorname{Spec}(B \otimes_K B)/I \to \operatorname{Spec} B \times_K \operatorname{Spec} B$ est une relation d'équivalence de $K$-schémas : c'est un monomorphisme, et il induit une relation d'équivalence sur les $T$-points pour tout $T$. Elle s'étend d'une seule façon en un schéma en groupoïdes (Stacks, étiquette 0233). La réflexivité et la symétrie sont des morphismes de schémas affines. La transitivité se vérifie sur les $T$-points par l'adjonction entre $\Gamma$ et $\operatorname{Spec}$ : deux $T$-points composables de $R$ donnent un morphisme $B \otimes B \otimes B \to \Gamma(T)$ qui tue $\mathrm{pr}_{12}^*(I) + \mathrm{pr}_{23}^*(I)$, donc $\mathrm{pr}_{13}^*(I)$. Le vocabulaire des relations et des groupoïdes est celui de la bibliothèque d'AxiomMath \cite{axiomstacks}. Appliqué à l'idéal $I_V$ de Venken, on obtient une relation d'équivalence finie de schémas, schéma des flèches d'un groupoïde. Sa non-effectivité reste démontrée sous la forme $J_{B^R} \neq I_V$ ; l'identification de cette inégalité à l'effectivité au sens des schémas n'est pas formalisée. Voir \texttt{isEquivalenceRelation\_of\_ideal}, \texttt{venken\_isEquivalenceRelation} et \texttt{venken\_existsUnique\_groupoidScheme} dans \href{\leanblobmain/AlgebraicGeometry/EffectiveVenkenRelation.lean}{\texttt{EffectiveVenkenRelation.\allowbreak{}lean}}.

\rubrique{Non démontré ici} Les dimensions des deux idéaux en degré~$4$ ($269$ et $268$ sur un corps) ne sont pas démontrées en Lean ; seule la forme qui les sépare l'est. Les énoncés de Venken sur la descente des modules plats ne le sont pas non plus. Un second exemple, de longueur~$15$ (ou $16$ en caractéristique~$2$) en deux variables, obtenu en restreignant la relation de Raicu sur le plan à un sous-schéma fini, est démontré à la main dans la note \href{https://github.com/Commutator-IO/grothendieck-project/blob/main/docs/effective/article.pdf}{\texttt{grothendieck-effective.pdf}} ; il n'est pas formalisé.
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 17 à 23, factorisation radicielle-étale\piste{126-radicial-etale-factorisation}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder126Glue}
Soit $f : X \to Y$ fini et universellement ouvert, $Y$ localement noethérien, dont toutes les fibres ont le même nombre de points géométriques. Alors $f$ se factorise en un morphisme radiciel fini surjectif $X \to X^{\text{ét}}$ suivi d'un revêtement étale fini $X^{\text{ét}} \to Y$, universel parmi les $Y$-morphismes de $X$ vers les $Y$-schémas étales.
\end{theoreme*}
\end{encadre}
{\small\raggedright Les feuillets en esquissent une démonstration incomplète : la section ouverte et fermée de la page~19 est marquée \q{[vérif]}, la prose des lemmes des pages 18, 20, 21 et~22 est illisible, et la page~23 s'arrête sur \q{À formuler}.

\emph{Démonstration.} Lean démontre l'énoncé pour un schéma $Y$ quelconque, sans l'hypothèse noethérienne, l'hypothèse sur les fibres étant que chaque fibre géométrique, au-dessus d'un corps algébriquement clos, a exactement $n$ points. La première flèche est un homéomorphisme universel, c'est-à-dire un morphisme entier, universellement injectif et surjectif (étiquette 04DF du Stacks Project) ; elle est finie, $X$ étant fini sur~$Y$. \emph{Propriété universelle et unicité.} Si $X \to Z$ est un homéomorphisme universel et $E \to Y$ étale, tout $Y$-morphisme $X \to E$ se factorise de façon unique par $Z$ : c'est l'invariance topologique du site étale (étiquette 0BTY), sous la forme dont la page a besoin, la pleine fidélité ; deux factorisations sont donc isomorphes par un unique isomorphisme. \emph{Existence, localement.} Au voisinage étale d'un point $y$, l'étiquette 02LO découpe $X$ en morceaux ouverts et fermés, finis, dont chacun rencontre la fibre en un seul point d'extension résiduelle radicielle ; on rétrécit la base à un voisinage où chaque morceau est surjectif, ce qu'assure l'ouverture universelle, et le décompte des points géométriques donne $n$ feuillets, chacun d'un seul point géométrique au-dessus de chaque point géométrique, donc homéomorphisme universel sur la base (étiquette 01S4). \emph{Descente et recollement.} Sur une base quasi-compacte et quasi-séparée, les factorisations locales se rassemblent sur un recouvrement étale affine et descendent, la donnée de descente venant de l'unicité et étant effective par l'étiquette 02W8 ; sur une base quelconque, elles se recollent le long des ouverts affines (étiquette 01LH). Voir \texttt{radicial\_etale\_factorisation} dans \href{\leanblobmain/AlgebraicGeometry/Folder126Glue.lean}{\texttt{Folder126Glue.\allowbreak{}lean}}, avec \texttt{existsUnique\_lift\_of\_integral} et \texttt{existsUnique\_iso\_of\_factorisations} dans \href{\leanblobmain/AlgebraicGeometry/Folder126RadicialEtaleGlobal.lean}{\texttt{Folder126RadicialEtaleGlobal.\allowbreak{}lean}}, \texttt{universalHomeomorphism\_of\_hasGeomDegree\_one} dans \href{\leanblobmain/AlgebraicGeometry/Folder126GeometricPoints.lean}{\texttt{Folder126GeometricPoints.\allowbreak{}lean}}, \texttt{exists\_etale\_local\_factorisation} dans \href{\leanblobmain/AlgebraicGeometry/Folder126EtaleSplitting.lean}{\texttt{Folder126EtaleSplitting.\allowbreak{}lean}} et \texttt{exists\_radicial\_etale\_factorisation} dans \href{\leanblobmain/AlgebraicGeometry/Folder126Existence.lean}{\texttt{Folder126Existence.\allowbreak{}lean}}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}. L'énoncé démontré est aussi écrit avec mathlib seule, dans la section \texttt{Folder126} de \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/1830789ec3e26f56d00135388a851f7cd8118480/Challenge.lean\#L273-L306}{\texttt{Challenge.\allowbreak{}lean}}, et \texttt{lake comparator} vérifie que la preuve établit exactement cet énoncé, avec les seuls axiomes usuels.

L'hypothèse noethérienne ne sert pas. L'ouverture universelle est prise pour hypothèse telle que la lecture la donne, la lecture de cette addition interlinéaire de la page~17 restant incertaine ; c'est elle qui rend chaque morceau surjectif au voisinage du point. L'équivalence des sites étales (étiquette 04DZ) n'est pas formalisée, la pleine fidélité suffisant à la propriété universelle.\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 17 à 23, forme locale sur un anneau strictement hensélien\piste{126-radicial-etale-factorisation}]
Soient $R$ un anneau local strictement hensélien et $A$ une $R$-algèbre finie telle que $\operatorname{Spec} A \to \operatorname{Spec} R$ soit ouverte et que le nombre de points géométriques de ses fibres soit une constante~$n$. Alors $A \simeq \prod_{i \in \iota} B_i$, avec $|\iota| = n$ et des $R$-algèbres finies $B_i$ locales et strictement henséliennes, chacune ayant exactement un point géométrique au-dessus de chaque point géométrique de $\operatorname{Spec} R$. L'application $R^\iota \to A$ est universelle : tout morphisme de $R$-algèbres $R^J \to A$, $J$ fini, se factorise de façon unique par elle.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Une algèbre finie sur un anneau local strictement hensélien est produit d'anneaux locaux (étiquette 04GJ du Stacks Project). Chaque $\operatorname{Spec} B_i$ est ouvert et fermé dans $\operatorname{Spec} A$ ; son image est ouverte et contient le point fermé, c'est donc $\operatorname{Spec} R$ tout entier, et chaque facteur a au moins un point géométrique au-dessus de tout point. La fibre fermée en a exactement $|\iota|$, et la constance du nombre en impose exactement un au-dessus de chaque point. Voir \texttt{radicial\_etale\_factorisation\_of\_strictlyHenselian} et \texttt{existsUnique\_comp\_etalePartMap\_eq} dans \href{\leanblobmain/AlgebraicGeometry/Folder126RadicialEtale.lean}{\texttt{Folder126RadicialEtale.\allowbreak{}lean}}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}.

L'énoncé est formalisé tel que la lecture le donne, avec l'ouverture universelle pour hypothèse ; la lecture de cette addition interlinéaire de la page~17 est incertaine. La forme globale, encadré précédent, ne passe pas par cette forme locale : elle découpe $X$ au voisinage étale de chaque point plutôt qu'au-dessus des hensélisés stricts.\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 4 à 7, forme complétée par l'édition, quotient d'une déformation nilpotente\piste{126-nilpotent-deformation-quotient}]\nonverifie
Soit $R \rightrightarrows X$ une relation d'équivalence plate dont la réduction $R_0 \rightrightarrows X_0$ modulo un idéal nilpotent est effective, de quotient fpqc quasi-séparé $X_0 \to Y_0$. Alors $R$ est effective, son quotient $Y$ est un épaississement nilpotent de $Y_0$ et $X \to Y$ est plat.
\end{theoreme*}
\end{encadre}
{\small La page porte la conclusion et la méthode, le relèvement par l'annulation de $\check H^0(X_0/Y_0, \mathcal H^1)$ ; les hypothèses, en grande partie illisibles, sont reconstituées par l'édition, de même que la réduction au cas $\mathcal J^2 = 0$ et la platitude.\par}

\begin{encadre}
\begin{theoreme*}[D'après la page 7, les deux derniers pas, forme affine\piste{126-nilpotent-deformation-quotient}]
Soient $A'$ un anneau, $I \subset A'$ un idéal de carré nul, $B'$ une $A'$-algèbre et $J \subset B'$ un idéal de carré nul, avec $B = B'/J$ plat sur $A'/I$ et $I \otimes_{A'} B \to J$ bijectif. Soient $C'$ une $B'$-algèbre plate et $\varphi : B' \otimes_{A'} B' \to C'$ un morphisme de $A'$-algèbres qui devient bijectif après $(A'/I) \otimes_{A'} -$. Alors $B'$ est plat sur $A'$ et $\varphi$ est bijectif.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} La platitude de $B'$ est le critère de platitude le long d'un idéal nilpotent (étiquette 063Y du Stacks Project, par le critère de Tor de 051C), et $C'$ est alors plat sur $A'$. Une application linéaire $u : M \to N$ surjective modulo un idéal nilpotent $I$ est surjective, par Nakayama pour un idéal nilpotent, sans hypothèse de finitude ; si de plus $N$ est plat et $u$ bijective modulo $I$, on a $(A/I) \otimes \operatorname{Ker} u = 0$, d'où $\operatorname{Ker} u = 0$. Voir \texttt{flat\_and\_bijective\_of\_thickening} et \texttt{bijective\_of\_lTensor\_quotient\_nilpotent\_of\_flat} dans \href{\leanblobmain/AlgebraicGeometry/Folder126NilpotentQuotient.lean}{\texttt{Folder126NilpotentQuotient.\allowbreak{}lean}}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}.

Seule la cible doit être plate. Ici $A'$ et la bijectivité de $I \otimes_{A'} B \to J$ sont donnés ; l'encadré suivant les construit dans le cas affine.\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 4 à 7, l'anneau des invariants, forme affine\piste{126-nilpotent-deformation-quotient}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder126NilpotentFlat}
Soient $X = \operatorname{Spec} B'$, $R = \operatorname{Spec} C'$ une relation d'équivalence sur $X$, de projections $s, t : B' \to C'$ avec $t$ plat, $J \subset B'$ un idéal nilpotent, et supposons que les réductions modulo $J$ de $X$, de $R$ et de $R \times_X R$ forment le nerf de Čech $B \rightrightarrows B \otimes_A B \rightrightarrows B \otimes_A B \otimes_A B$ d'un morphisme fidèlement plat $A \to B$, $B = B'/J$. Soit $A' = \operatorname{Ker}(B' \rightrightarrows C')$ l'anneau des fonctions invariantes. Alors $A' \to A$ est surjectif de noyau nilpotent $I = J \cap A'$, ce qui est l'exactitude de $0 \to \mathcal J_Y \to \mathcal O_Y \to \mathcal O_{Y_0} \to 0$ ; $J = I B'$ ; et $B'$ est plat sur $A'$. Si de plus $C''$ est une $B'$-algèbre plate et $B' \otimes_{A'} B' \to C''$ un morphisme bijectif modulo $I$, il est bijectif.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Le complexe d'Amitsur d'un morphisme fidèlement plat est exact en degrés $-1$, $0$ et~$1$ (étiquette 023M du Stacks Project). Une fonction invariante de $A$ se relève dans $B'$, et le relèvement se corrige un cran $J^k/J^{k+1}$ après l'autre par l'exactitude en degré~$1$, l'annulation de la première cohomologie de Čech : le cas nilpotent ne demande pas de réduction préalable à $J^2 = 0$. Chaque cran $J^m/J^{m+1}$ descend, par la descente fidèlement plate des modules (étiquette 023N), au module de ses classes invariantes, qui sont des classes de fonctions invariantes ; d'où $J = IB'$. La platitude se démontre par récurrence le long des voisinages infinitésimaux $X_k = \operatorname{Spec} B'/J^k$ au-dessus de $Y_k = \operatorname{Spec} A'/(J^k \cap A')$, chaque pas étant le critère de platitude pour un épaississement de carré nul (étiquette 063Y), et la bijectivité est le pas final de la page, encadré précédent. Voir \texttt{ker\_toBase\_eq\_and\_surjective} et \texttt{bijective\_fibreTensorSMulHomToKer} dans \href{\leanblobmain/AlgebraicGeometry/Folder126NilpotentDescent.lean}{\texttt{Folder126NilpotentDescent.\allowbreak{}lean}}, et \texttt{ker\_eq\_map\_comap}, \texttt{flat\_eqLocus\_of\_isNilpotent}, \texttt{isNilpotent\_ker\_toBase} et \texttt{flat\_and\_bijective\_of\_isNilpotent} dans \href{\leanblobmain/AlgebraicGeometry/Folder126NilpotentFlat.lean}{\texttt{Folder126NilpotentFlat.\allowbreak{}lean}}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}.

Ne sont pas formalisés : le cas d'un $Y_0$ quasi-séparé non affine, l'annulation $\check H^0(X_0/Y_0, \mathcal H^1(\mathcal J_Y)) = 0$ de la remarque~2 (page~3), le recollement des morceaux affines de $(Y_0, \operatorname{Ker}(\mathcal O_X \rightrightarrows \mathcal O_R))$ en un schéma et l'effectivité de $R$ ; la construction du nerf à partir de $R \rightrightarrows X$, dont $R \times_X R$ et l'identification $R_0 \simeq X_0 \times_{Y_0} X_0$ sont des hypothèses ; l'identification de la réduction de $B' \otimes_{A'} B' \to C''$ modulo $I$ à $R_0 \simeq X_0 \times_{Y_0} X_0$, si bien que la bijectivité modulo $I$ reste une hypothèse.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 26 à 29, descente générique\piste{126-generic-descent}]\nonverifie
Soient $S$ noethérien, $T \to S$ plat de type fini et $F$ une catégorie fibrée sur les $S$-schémas de type fini pour laquelle les morphismes plats surjectifs sont de $F$-descente (pleine fidélité seulement). Un isomorphisme $\varphi : p_1^*X \simeq p_2^*X$ défini sur un ouvert dense de $T \times_S T$ et vérifiant la condition de cocycle sur un ouvert dense de $T \times_S T \times_S T$ se prolonge, après restriction de $T$ à un ouvert dense, en une donnée de descente qui coïncide avec $\varphi$ là où les deux sont définies.
\end{theoreme*}
\end{encadre}
\begin{demopage}[pages 26 à 29]
On réduit $\mathcal U$ et $V$ à des ouverts, et $T$ à un ouvert dense au-dessus duquel les fibres de $\mathcal U$ et de $V$ sont denses (p.~26). Sur $W = p_{12}^{-1}(\mathcal U) \cap p_{23}^{-1}(\mathcal U)$, la page définit $\psi : \pi^*X_1 \simeq \pi^*X_2$, $\pi = p_{13}$, en composant $\varphi$ par un point médian (p.~27). Sa compatibilité avec $\pi$ se lit sur une partie $W'$ de $T^5$ par le cocycle ; elle demande que $W' \to W \times_{T \times_S T} W$ soit surjectif, et la page l'admet \q{sauf erreur} (p.~28). $W \to T \times_S T$ étant plat et surjectif, $\psi$ descend en $\varphi'$, dont le cocycle se vérifie sur une partie $W'''$ de $T^6$ (pp.~28--29), et $\varphi' = \varphi$ sur $\mathcal U$ car $V \to \mathcal U$ est surjectif (p.~29). La lecture réordonne les restrictions.
\end{demopage}

\part{Topos et sites}
\section[Cote 161-3 : le topos d'un produit d'espaces]{Cote 161-3 : le topos d'un produit d'espaces\protect\verifie[\leanblobmain]{CategoryTheory/Folder161_3}}\label{sec:161-3}

\rubrique{Le feuillet} La cote 161-3, \emph{Topos : notes manuscrites (s.d.)}, cinquante-quatre pages que l'inventaire date \q{[vers 1963-1973]}, appartient au même groupe de dossiers que les cotes 161-1 et 161-2 (sections~\ref{sec:161-1} et~\ref{sec:161-2}). C'est un dossier rassemblé : plusieurs chantiers sans lien entre eux y voisinent sous le seul mot \q{Topos}. Le premier, pages~3 à~14, porte sur les produits. Les pages~3 à~8 construisent le produit de deux topos (\lot{161-3}{1}{3}). Les pages~9 à~14 le comparent au produit de deux espaces (\lot{161-3}{1}{9}).

Pour deux espaces topologiques $X$ et $Y$, le produit est le produit cartésien $X \times Y$, dont les rectangles $U \times V$ forment une base d'ouverts. Un topos se donne par ses faisceaux, et le produit des topos $\mathrm{Top}(X)$ et $\mathrm{Top}(Y)$ est l'endroit où vivent les données à deux variables qui sont locales séparément en chacune. Un faisceau sur $X \times Y$ est une telle donnée, d'où un foncteur $\mathrm{Top}(X \times Y) \to \mathrm{Top}(X) \times \mathrm{Top}(Y)$. La question des pages~9 à~14 est de savoir quand c'est une équivalence. Elle n'a rien d'évident : savoir une chose séparément en $x$ et en $y$ n'est pas la savoir en $(x, y)$, de même qu'en algèbre linéaire les fonctions de deux variables ne sont pas toutes des combinaisons de produits $f(x)g(y)$.

\rubrique{Énoncés} \emph{L'idée.} Le produit des topos ne connaît que les recouvrements obtenus en réunissant des rectangles une variable à la fois, alors qu'un ouvert de $X \times Y$ peut être recouvert par des rectangles qui varient dans les deux variables. Le lemme du tube, au-dessus d'un compact, ramène un tel recouvrement à un nombre fini de rectangles, et des réunions successives, chacune en une seule variable, rétablissent ensuite le rectangle entier.

\begin{encadre}
\begin{methode*}[Grothendieck, pages 9 à 14, spatialité du locale produit\piste{161-3-locale-spatiality-suprema-proof}]
Pour identifier $\mathrm{Top}(X \times Y)$ et $\mathrm{Top}(X) \times_{\mathrm{top}} \mathrm{Top}(Y)$, on les voit comme faisceaux sur le même site $O_X \times O_Y$ pour deux topologies : la topologie produit $\pi$, dont les faisceaux sont les bifaisceaux, et la topologie $\pi'$ induite par $X \times Y$. On comble l'écart entre elles par trois passages à la borne supérieure dans le treillis des sous-objets, $X \times Y$ étant borne supérieure de rectangles ; la spatialité du locale produit en résulte.
\end{methode*}
\end{encadre}

Tout faisceau pour $\pi'$ l'est pour $\pi$, et le foncteur est un plongement. C'est une équivalence exactement quand les deux topologies coïncident, c'est-à-dire quand tout recouvrement ensembliste $U \times V = \bigcup_i U_i \times V_i$ fait aussi de $U \times V$ la borne supérieure des $U_i \times V_i$ dans le produit des topos. Aux pages~9 et~10, la réponse habituelle : si tout point de $X$ a un système fondamental de voisinages quasi-compacts, le lemme du tube referme l'écart. Aux pages~10 et~11 vient un énoncé plus fort, sous une hypothèse plus faible que la compacité locale.

\noindent\emph{L'idée.} On prend le plus grand ouvert $U'$ de $U$ tel que $U' \times V$ soit atteint par des réunions en une variable. S'il manquait quelque chose, la partie localement fermée $U \setminus U'$ aurait un point muni d'un voisinage relativement quasi-compact, et le lemme du tube, au-dessus de ce voisinage, agrandirait $U'$ ; la quasi-compacité n'est donc demandée qu'en un point de chacune de ces parties, et non en tout point.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 10 et 11, topos d'un produit\pisteresolue{161-3-product-converse}]\label{thm:161-3-produit}
Si toute partie localement fermée non vide de $X$ a un point qui y possède un voisinage relativement quasi-compact, $\mathrm{Top}(X \times Y) \to \mathrm{Top}(X) \times \mathrm{Top}(Y)$ est une équivalence.
\end{theoreme}
\end{encadre}

Les feuillets en esquissent une démonstration : le lemme du tube, puis un plus grand ouvert $U'$ et sa maximalité. La page~10 dit pourquoi ce plus grand ouvert existe : \q{la réunion de ces ouverts est du même type} (révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, \q{type} douteux). L'inclusion $U'' \subset U' \cup \bigcup_i U_i$ qu'elle demande n'y est pas écrite, et l'édition la rétablit.

\noindent\emph{Le langage des cadres.} Les ouverts d'un espace forment un \emph{cadre} (\emph{frame} en anglais) : un treillis complet où l'intersection se distribue sur les réunions quelconques. Un cadre qu'on regarde comme un espace sans points s'appelle un \emph{locale}. En ces termes, le $2$-produit $\mathrm{Top}(X) \times \mathrm{Top}(Y)$ est le topos des faisceaux sur le locale produit des ouverts de $X$ et de $Y$, et la flèche de l'énoncé est une équivalence exactement quand ce locale est spatial, c'est-à-dire égal au locale des ouverts de $X \times Y$. La condition habituelle est la compacité locale d'un facteur.

\noindent\emph{La démonstration, sous la forme où la page la mène.} Lean vérifie le cœur de l'argument, puis sa traduction en termes de locales. Appelons \emph{famille de rectangles} un ensemble $S$ de couples $(U, V)$, formés d'un ouvert $U$ de $X$ et d'un ouvert $V$ de $Y$, stable quand on rétrécit $U$ ou $V$ et stable par réunion quelconque en chaque variable séparément : c'est le \q{$S$} de la page, vu comme l'ensemble des rectangles situés sous la borne supérieure des $U_i \times V_i$ dans le produit des topos. Sous l'hypothèse de l'énoncé, et pour des espaces $X$ et $Y$ quelconques, Lean démontre qu'une telle famille contient tout rectangle $U \times V$ recouvert par ses propres rectangles (\texttt{covering}).

La preuve suit la page. Soit $U \times V$ recouvert par des rectangles $U_i \times V_i$ avec $(U_i, V_i) \in S$. On prend le plus grand ouvert $U'$ de $U$ avec $(U', V) \in S$ ; il existe, puisque $S$ est stable par réunion en la première variable. Si $U' \neq U$, la partie $Z = U \setminus U'$ est localement fermée et non vide : elle a donc un point $x$ muni d'un voisinage $T$ dans $Z$ qui est quasi-compact, et un ouvert $U''$ de $U$ contenant $x$ avec $U'' \cap Z \subset T$. Pour chaque $y \in V$, le lemme du tube au-dessus de $T$ donne un nombre fini d'indices $i$ avec $T \subset \bigcup_i U_i$, et l'intersection $V_y$ des $V_i$ correspondants est un voisinage ouvert de $y$. Comme $U'' \setminus U'$ est contenu dans $T$, on a $U'' \subset U' \cup \bigcup_i U_i$, et $(U' \cup U'', V_y)$ est dans $S$ ; c'est l'inclusion que la page omet, et elle n'y coûte qu'une distinction de cas. La réunion en $y$ donne $(U' \cup U'', V) \in S$, ce qui contredit la maximalité de $U'$, puisque $x \in U'' \setminus U'$.

Lean en tire que ces familles correspondent exactement aux ouverts de $X \times Y$ : à un ouvert $W$ on associe les rectangles qu'il contient, et $W$ en est la réunion (\texttt{iUnion\_rect}, \texttt{eq\_rect}).

\noindent\emph{Le coproduit des cadres.} Sans aucune hypothèse sur $X$ ni sur $Y$, ces familles sont les éléments du coproduit des treillis d'ouverts, et Lean le vérifie aussi. Elles forment un cadre : l'intersection de deux familles est leur intersection ensembliste, la réunion d'une collection est la plus petite famille qui les contient toutes, et la distributivité tient à un lemme sur la famille engendrée par un ensemble $D$ de couples stable quand on rétrécit : elle rencontre un ensemble $A$ de même nature à l'intérieur de la famille engendrée par $D \cap A$ (\texttt{CIdeal.\allowbreak{}instFrame}, \texttt{CIdeal.\allowbreak{}span\_inter}). Un ouvert $U$ de $X$ donne la famille engendrée par $(U, Y)$, un ouvert $V$ de $Y$ celle engendrée par $(X, V)$ (\texttt{CIdeal.\allowbreak{}inl}, \texttt{CIdeal.\allowbreak{}inr}).

Pour deux morphismes de cadres $f$ et $g$ à valeurs dans un même cadre $L$, l'application $S \mapsto \bigvee_{(U, V) \in S} f(U) \wedge g(V)$ est l'unique morphisme de cadres qui prolonge $f$ et $g$ (\texttt{CIdeal.\allowbreak{}lift}, \texttt{CIdeal.\allowbreak{}existsUnique\_lift}) : c'est la propriété universelle du coproduit. Pour l'existence, on vérifie que la borne supérieure ne change pas quand on remplace un ensemble de couples par la famille qu'il engendre ; c'est là que servent la compatibilité de $f$ et $g$ aux réunions et la distributivité de $L$. L'unicité vient du fait que chaque famille est la réunion de ses rectangles (\texttt{CIdeal.\allowbreak{}eq\_iSup\_rect}).

Quand $f$ et $g$ sont les images réciproques par les deux projections, ce morphisme envoie $S$ sur l'ouvert $\bigcup_{(U, V) \in S} U \times V$ de $X \times Y$ (\texttt{toOpens}, \texttt{toOpens\_comp\_inl}, \texttt{toOpens\_comp\_inr}). Il est toujours surjectif (\texttt{toOpens\_surjective}).

\noindent\emph{Les trois passages à la borne supérieure.} La méthode des pages~9 à~14 se vérifie dans le même modèle, au niveau des cadres. Disons que $X$ et $Y$ ont la \emph{propriété de recouvrement} (\texttt{Covers}) si toute famille de rectangles contient les rectangles recouverts par ses propres rectangles : c'est l'égalité des topologies $\pi$ et $\pi'$, lue sur les cadres. Si tout point de $X$ a un système fondamental de voisinages quasi-compacts, la propriété tient (\texttt{covers\_of\_locallyCompact}), et la démonstration est celle de la page. Soit $U \times V$ recouvert par des rectangles $U_i \times V_i$ d'une famille $S$. Pour $x \in U$, soit $K \subset U$ un voisinage compact de $x$ ; pour $y \in V$, le lemme du tube donne un nombre fini de rectangles de $S$ qui recouvrent $K \times \{y\}$, d'où $(\mathring K, V_{x,y}) \in S$ pour un voisinage ouvert $V_{x,y}$ de $y$ (premier passage). La borne supérieure en $y$ donne $(\mathring K, V)$ (deuxième), celle en $x$ donne $(U, V)$ (troisième). La seule égalité de la chaîne, $(\operatorname{Sup}_i U_i) \times V' = \operatorname{Sup}_i (U_i \times V')$, est la stabilité de $S$ par réunions en une variable, qui fait partie de la définition du coproduit des cadres. Sous l'hypothèse plus faible du théorème~\ref{thm:161-3-produit}, la propriété est le résultat \texttt{covering} (\texttt{covers\_of\_hypG}).

Elle rend injective la comparaison \texttt{toOpens} (\texttt{toOpens\_injective\_\allowbreak of\_covers}), qui est donc un isomorphisme de cadres (\texttt{coversEquiv}) ; sous l'hypothèse de la page, c'est l'isomorphisme \texttt{frameEquiv} (\texttt{frameEquiv\_apply}). Le cadre $\mathcal O(X \times Y)$, muni des images réciproques par les deux projections, est alors le coproduit de $\mathcal O(X)$ et $\mathcal O(Y)$ : pour deux morphismes de cadres $f$ et $g$ à valeurs dans un cadre $L$, il existe un unique morphisme de cadres $h$ de $\mathcal O(X \times Y)$ dans $L$ avec $h(U \times Y) = f(U)$ et $h(X \times V) = g(V)$ (\texttt{existsUnique\_opens\_prod}). Le locale produit est spatial.

\begin{remarque}
Isbell démontre le même énoncé sous une hypothèse voisine : toute partie fermée non vide de $X$ a un point qui y possède un voisinage quasi localement compact, c'est-à-dire dont les ouverts forment un treillis continu \cite{gierz2003}. Il procède par récurrence transfinie, et la réciproque vaut pour $X$ complètement régulier \cite[th.~1 et~4]{isbell1981}. Pour $X$ sobre, son hypothèse entraîne celle de la page, et les deux coïncident pour $X$ séparé (remarque de l'édition, qui s'appuie sur \cite[cor.~4.6]{hofmannlawson1978}). La page remplace la récurrence par un seul argument de maximalité. Plewe caractérise la spatialité des produits de locales par un jeu topologique \cite{plewe1996}.
\end{remarque}

\noindent\emph{Comparaison avec l'hypothèse d'Isbell.} Pour $X$ sobre, l'hypothèse de la page est strictement plus faible que celle d'Isbell, et Lean le vérifie sur le contre-exemple d'une réponse publiée sur MathOverflow~\cite{mo516361}.

On part de l'espace $K$ formé d'un point $\bot$, d'un point $p$ et de points isolés $d_{n,m}$ indexés par $\mathbf N \times \mathbf N$ : le seul ouvert qui contient $\bot$ est $K$ tout entier, et un ouvert contient $p$ seulement s'il contient toutes les lignes $R_n = \{d_{n,m} : m \in \mathbf N\}$ à partir d'un certain rang. Toute partie non vide de $K$ a un point isolé dans elle (\texttt{K.\allowbreak{}scattered}), et cela suffit à rendre $K$ sobre, car un point isolé d'un fermé irréductible en est le point générique (\texttt{Scattered.\allowbreak{}quasiSober}, \texttt{Scattered.\allowbreak{}t0Space}). Pourtant $K$ n'est pas quasi localement compact en $p$ (\texttt{K.\allowbreak{}not\_coreCompact}). Un ouvert $W$ de $K \setminus \{\bot\}$ qui contient $p$ contient en effet une ligne entière $R_n$. Si l'on retire de $K \setminus \{\bot\}$ les points $d_{n,m}$ avec $m \geq m_0$, on obtient des ouverts qui croissent avec $m_0$ et recouvrent $K \setminus \{\bot\}$, mais aucun ne contient $W$.

L'espace du contre-exemple est la puissance dénombrable $K^{\mathbf N}$.
\begin{itemize}
\item Il est sobre, parce qu'un produit quelconque d'espaces sobres l'est \cite{gierz2003} : le point générique d'un fermé irréductible a pour coordonnées les points génériques des adhérences de ses projections (\texttt{quasiSober\_pi}).
\item Il vérifie l'hypothèse de la page, comme tout produit d'espaces compacts où chaque partie non vide a un point isolé (\texttt{hypG\_pi}). Dans une partie localement fermée $Z = U \cap H$, avec $U$ ouvert et $H$ fermé, on fixe une à une les coordonnées, en nombre fini, d'un ouvert élémentaire contenu dans $U$, en prenant chaque fois une valeur isolée (\texttt{exists\_isolated\_pi}). La fibre au-dessus des valeurs choisies est compacte par le théorème de Tychonoff, et sa trace sur $H$ est un voisinage compact dans $Z$.
\item Il ne vérifie pas l'hypothèse d'Isbell (\texttt{not\_hypI\_pi}). Un ouvert de $K^{\mathbf N}$ laisse au moins une coordonnée libre, le long de laquelle $K$ est un rétracte de cet ouvert, et l'argument fait en $p$ vaut pour tout espace dont $K$ est un rétracte (\texttt{K.\allowbreak{}not\_coreCompact\_of\_retract}).
\end{itemize}
Le théorème \texttt{hypG\_not\_hypI} rassemble ces faits : un espace sobre peut vérifier l'hypothèse de la page sans vérifier celle d'Isbell. Avec la remarque de l'édition selon laquelle, pour $X$ sobre, l'hypothèse d'Isbell entraîne celle de la page, le théorème~\ref{thm:161-3-produit} est donc strictement plus général que le théorème~4 d'Isbell.

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 3 à 8, 2-produit de topos\pisteresolue{161-3-two-product-by-intersection}]\nonverifie
Le 2-produit des topos $\tilde C$ et $\tilde D$ existe : c'est l'intersection, dans le topos des préfaisceaux sur $C \times D$, des images réciproques des sous-topos $\tilde C \subset \hat C$ et $\tilde D \subset \hat D$. Les familles quelconques de topos ont de même un 2-produit.
\end{theoreme*}
\end{encadre}
\begin{demopage}[pages 3 à 8]
SGA~4 ne construit pas ce produit : la remarque~IV~5.13 renvoie à un §~15 qui n'a pas paru, et VI~§~8 ne traite que des limites projectives cofiltrantes \cite{sga4-1}. SGA~4 énonce en revanche (IV~9.1.2~d) et 9.1.3) que l'intersection de sous-topos est le topos des faisceaux pour la borne supérieure des topologies, ce qu'utilise la page. La construction par intersection elle-même figure chez Pitts (\emph{Cahiers} 26, 1985, preuve du théorème~2.3), qui la donne comme connue, et chez Caramello et Lafforgue (2025, lemme~III.1.9~(ii), théorème~III.1.10~(ii)) pour les produits finis. Dans $\widehat{C \times D}$, les préfaisceaux qui sont des faisceaux en la première variable, resp. la seconde, forment deux sous-topos, dont les bifaisceaux sont l'intersection (pp.~3--4). Ce sont les images réciproques de $\tilde C \subset \hat C$ et $\tilde D \subset \hat D$ par les projections, et $\widehat{C \times D}$ est le 2-produit de $\hat C$ et $\hat D$, les foncteurs exacts à gauche sur $C \times D$ correspondant aux couples de tels foncteurs sur $C$ et sur $D$ (pp.~5--6). Pour une famille, la page prend le produit restreint des $C_i$ et l'intersection des images réciproques (pp.~7--8). L'existence de l'intersection de sous-topos n'est pas énoncée.
\end{demopage}
{\small Les sous-topos sont ici les sous-catégories réflexives à réflecteur exact à gauche de la section~\ref{sec:161-1}.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 11 et 12, topos d'un produit infini\piste{161-3-infinite-product-criterion}]\nonverifie
Pour une famille quelconque d'espaces $(X_i)$, $\mathrm{Top}(\prod X_i) \to \prod \mathrm{Top}(X_i)$ est une équivalence quand tous les facteurs sauf un au plus ont des systèmes fondamentaux de voisinages quasi-compacts et que tous sauf un au plus sont quasi-compacts.
\end{theoreme*}
\end{encadre}
\begin{demopage}[pages 11 et 12]
Le cas fini se tire du cas de deux facteurs (p.~11). En général, $I$ étant réunion filtrante de parties finies $J_\alpha$, le 2-produit est le topos des faisceaux sur la catégorie $\mathcal O'_Z$ des ouverts de $Z = \prod X_i$ venus d'un $Z_\alpha = \prod_{i \in J_\alpha} X_i$, pour la topologie limite ; il reste à voir qu'elle est la topologie induite par $Z$. Pour $W = U \times Z'_\alpha$ recouvert par des $V_\lambda$, la quasi-compacité de $Z'_\alpha = \prod_{i \notin J_\alpha} X_i$ donne pour chaque $z \in U$ un voisinage $U_z$ tel que $U_z \times Z'_\alpha$ soit majoré par la borne supérieure $S$ des $V_\lambda$, d'où $S \geq W$ (p.~12). Cet argument suppose quasi-compacts tous les facteurs hors d'un nombre fini.
\end{demopage}

\noindent\emph{Le cas des cadres d'ouverts.} Comme pour deux facteurs, la page raisonne sur le produit restreint $\prod' \mathcal O_{X_i}$, au niveau des cadres d'ouverts. C'est cette forme de l'énoncé que Lean démontre, sous une hypothèse un peu plus faible que celle de la page, celle que dégage la note de la lecture.

\noindent\emph{L'idée.} Un ouvert d'un produit infini est réunion de pavés, qui ne contraignent qu'un nombre fini de coordonnées ; le coproduit des cadres se décrit donc par des ensembles de pavés, comme pour deux facteurs. Pour la spatialité, le théorème de Tychonoff fournit un lemme du tube sur les produits de compacts, et l'on passe à la borne supérieure coordonnée par coordonnée sur la partie finie qui compte, l'indice exceptionnel en dernier.

\begin{encadre}
\begin{enonce}[Grothendieck, pages 11 et 12, forme des cadres d'ouverts]\verifie[\leanblobmain]{CategoryTheory/Folder161_3}
Soit $(X_i)_{i \in I}$ une famille quelconque d'espaces topologiques. On appelle \emph{pavé} une famille $(U_i)$ d'ouverts avec $U_i = X_i$ sauf pour un nombre fini d'indices, et on note $\bigotimes_i \mathcal O(X_i)$ le cadre des ensembles de pavés stables par rétrécissement et par réunion quelconque en chaque coordonnée séparément.
\begin{enumerate}
\item[(a)] Muni des injections $U \mapsto \mathrm{pr}_i^{-1}(U)$, $\bigotimes_i \mathcal O(X_i)$ est le coproduit des cadres $\mathcal O(X_i)$.
\item[(b)] Si tous les $X_i$ sauf un au plus sont localement quasi-compacts, et si tous sauf un nombre fini sont quasi-compacts, l'application $S \mapsto \bigcup_{(U_i) \in S} \prod_i U_i$ est un isomorphisme de cadres de $\bigotimes_i \mathcal O(X_i)$ sur $\mathcal O(\prod_i X_i)$. Le cadre $\mathcal O(\prod_i X_i)$, muni des images réciproques par les projections, est alors le coproduit des $\mathcal O(X_i)$ : le locale produit est spatial.
\end{enumerate}
En particulier, l'hypothèse de la page (« tous sauf au plus un », deux fois) suffit.
\end{enonce}
\end{encadre}

\begin{proof}
(a) Un élément $S$ est la borne supérieure de ses pavés, et un pavé est la borne inférieure \emph{finie} des $\mathrm{pr}_i^{-1}(U_i)$, $U_i \neq X_i$ ; un morphisme de cadres est donc déterminé par ses composées avec les injections, et $S \mapsto \bigvee_{(U_i) \in S} \bigwedge_i f_i(U_i)$ le fournit. La loi distributive se démontre comme pour deux facteurs.

(b) L'application est surjective sans hypothèse, car tout ouvert du produit est réunion des pavés qu'il contient. Pour l'injectivité, il faut voir qu'un $S$ contient tout pavé $u$ que ses pavés recouvrent ensemblistement. D'abord un lemme du tube, sans hypothèse : un produit de parties compactes $\prod_i K_i$ recouvert par les pavés de $S$ est contenu dans un seul pavé de $S$. Par Tychonoff, un nombre fini de pavés suffisent, à supports dans une partie finie $H$, et l'on raisonne coordonnée par coordonnée sur $H$, par la récurrence des parties compactes, les autres coordonnées étant figées en un point. Soient ensuite $e$ l'indice exceptionnel et $G$ la partie finie des indices où $u_i \neq X_i$ ou bien $X_i$ n'est pas quasi-compact. On passe à la borne supérieure sur chaque coordonnée de $G$ autre que $e$, au moyen de voisinages compacts $K_i \subset u_i$. On passe enfin à la borne supérieure sur les points $y$ de la coordonnée $e$ : le compact $\prod_{i \in G \setminus \{e\}} K_i \times \{y\} \times \prod_{i \notin G \cup \{e\}} X_i$ est dans $\prod u_i$, donc dans un pavé de $S$, ce qui donne un voisinage de $y$.
\end{proof}

\noindent Lean : \href{\leanblobmain/CategoryTheory/Folder161_3.lean}{\texttt{PIdeal.\allowbreak{}existsUnique\_lift}} pour (a) ; \href{\leanblobmain/CategoryTheory/Folder161_3.lean}{\texttt{PIdeal.\allowbreak{}exists\_box\_of\_isCompact}} pour le lemme du tube, \href{\leanblobmain/CategoryTheory/Folder161_3.lean}{\texttt{piCovers}} pour la spatialité, \href{\leanblobmain/CategoryTheory/Folder161_3.lean}{\texttt{piCoversEquiv}} et \href{\leanblobmain/CategoryTheory/Folder161_3.lean}{\texttt{existsUnique\_opens\_pi}} pour (b), \href{\leanblobmain/CategoryTheory/Folder161_3.lean}{\texttt{piFrameEquiv}} pour l'hypothèse de la page.

\begin{remarque}
La démonstration de Lean ne suit pas le chemin de la page, qui passe par les produits finis $\prod_{i \in J_\alpha} X_i$ et la limite filtrante sur $\alpha$ : elle va directement au produit restreint, et les passages à la borne supérieure sont ceux des pages~9 et~10. Reste le côté des topos : l'identification des faisceaux sur le locale produit au $2$-produit $\prod^{\mathrm{top}} \mathrm{Top}(X_i)$. Mathlib n'a pas de $2$-catégorie des topos.
\end{remarque}

\begingroup\raggedright
\rubrique{La preuve en Lean} Les noms cités sont ceux de \href{\leanblobmain/CategoryTheory/Folder161_3.lean}{\texttt{Folder161\_3.\allowbreak{}lean}}, sauf \texttt{quasiSober\_pi}, \texttt{Scattered.\allowbreak{}quasiSober} et \texttt{Scattered.\allowbreak{}t0Space}, résultats généraux que la bibliothèque du projet démontre une fois pour toutes dans \href{https://github.com/LeanPool/lean-pool/blob/84d51a262167ea55ac5e999dba244842617a380a/LeanPool/LinearAlgebraCombinatoricsAndAnalysis/QuasiSoberPiCoreCompact.lean}{\texttt{LeanPool/\allowbreak LinearAlgebraCombinatoricsAndAnalysis/\allowbreak QuasiSoberPiCoreCompact.lean}}. Lean démontre l'argument de la page dans le modèle des familles de rectangles, les trois passages à la borne supérieure des pages~9 et~10, la bijection avec les ouverts de $X \times Y$, la propriété universelle du coproduit des cadres, la spatialité du locale produit sous l'une ou l'autre hypothèse, puis le contre-exemple \texttt{hypG\_not\_hypI}. Reste le côté des topos : l'égalité $\pi = \pi'$ des topologies elles-mêmes, et l'identification des faisceaux sur le locale produit au $2$-produit $\mathrm{Top}(X) \times \mathrm{Top}(Y)$. Mathlib n'a pas de $2$-catégorie des topos, et l'équivalence de l'énoncé n'est démontrée qu'au niveau des cadres. Lean ne vérifie pas non plus la remarque de l'édition selon laquelle, pour $X$ sobre, l'hypothèse d'Isbell entraîne celle de la page. Elle repose sur le théorème de Hofmann et Lawson : un espace sobre quasi localement compact est localement quasi-compact \cite[cor.~4.6]{hofmannlawson1978}.\par\endgroup

\rubrique{Non démontré ici} La construction du $2$-produit de topos (pages~3 à~8) ; le cas d'un produit infini (pages~11 et~12) au-delà des cadres d'ouverts, démontré ci-dessus ; la page~14, sur des facteurs discrets. Elle annonce que la topologie $\pi$ de $\mathcal O'_Z$ n'est pas celle que donne la topologie produit de $Z$ \q{si $I$ infini et les $X_i$ ne sont pas presque tous finis}, la négation étant une lecture douteuse de la révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; puis elle pose sur une famille de recouvrements une question qu'elle laisse sur un point d'interrogation. Le contre-exemple est annoncé, non mené. Pour $I$ non dénombrable, il est publié : le produit de locales de $\omega_1$ copies de l'espace discret $\omega$ n'est pas spatial (N.~Bannister, arXiv:2411.05967, 2024, corollaire~3.13) ; pour $I$ dénombrable et des $X_i$ discrets, le même article (corollaire~3.16) donne un produit spatial, et la parenthèse de la page va trop loin.
\section[Cote 37 : le contre-exemple à EGA I 10.10.5]{Cote 37 : le contre-exemple à EGA~I 10.10.5\protect\verifie{AlgebraicGeometry/Folder37}}\label{sec:37}

\rubrique{Le feuillet} La cote 37, \emph{Rééditions SGA, EGA [SGA 4 à SGA 7, EGA I et EGA II]}, quatre-vingt-dix-neuf pages de tapuscrits, de lettres et de notes, dont l'inventaire date les lettres \q{(1967-1971, s.d.)}, est un dossier de travail éditorial : les rééditions de SGA~1, 4, 5, 6 et~7 et d'EGA~I et~II, avec les lettres échangées et quelques morceaux de mathématiques inédits. La page~92 est une lettre dactylographiée à Dieudonné, datée à la main du 27.8.1967. Dieudonné avait tiqué sur la généralisation proposée d'EGA~I 10.10.5 hors du cas noethérien ; la lettre admet que les conditions a) et c) \q{ne son[t] pas impliquées par b)} et le montre sur $A = B[[T]]$, $A_n = B[T]/(T^{n+1})$, $M_n = A_n/J_n$ avec $J_n = (X_0, X_1T, \ldots, X_nT^n)$ et $B = k[(X_i)_{i \geq 0}]$, pour lequel les générateurs écrits de $J_n$ sont \q{en nombre minimal} (\lot{37}{5}{92}). La lettre affirme pour cela que ces générateurs sont linéairement indépendants sur $B$ dans $J_n/TJ_n$ ; c'est faux : $X_0 \cdot X_1T = T \cdot X_1X_0 \in TJ_n$. Sa réduction modulo les $X_j$, $j \neq i$, montre seulement que chaque coefficient est dans l'idéal $(X_j)_{j \geq 0}$, et cela suffit. La lecture rédige ainsi la minimalité et ajoute l'étape de Schanuel, que la lettre laisse implicite.

\rubrique{Conventions} $k$ est un corps, $B = k[X_0, X_1, \ldots]$, $P = B[T]$, $A_n = P/(T^{n+1})$ et $J_n \subset A_n$ l'idéal engendré par les classes de $X_lT^l$, $0 \leq l \leq n$. Pour $f \in P$, on note $\lambda_i(f) \in k$ le coefficient du monôme $X_iT^i$ et $\varepsilon(f) \in k$ le terme constant ; $\varepsilon$ est un homomorphisme d'anneaux, $\lambda_i$ est $k$-linéaire.

\rubrique{Énoncés}
\begin{lemme}\label{lem:37-lambda}
Pour $a \in P$ et $i, l \geq 0$, $\lambda_i(a \cdot X_lT^l)$ vaut $\varepsilon(a)$ si $l = i$ et $0$ sinon. Pour $i \leq n$, $\lambda_i(a\,T^{n+1}) = 0$.
\end{lemme}

\begin{proof}
Tout monôme de $a\,X_lT^l$ est divisible par $X_lT^l$. Le monôme $X_iT^i$ ne l'est que si $l = i$, et le coefficient de $X_iT^i$ dans $a\,X_iT^i$ est alors celui du monôme $1$ dans $a$. Tout monôme de $a\,T^{n+1}$ a un degré en $T$ au moins $n + 1 > i$.
\end{proof}

\noindent\emph{L'idée.} Les formes linéaires $\lambda_i$, qui lisent le coefficient de $X_iT^i$, ne voient d'un produit $a \cdot X_lT^l$ que le terme constant de $a$ : elles réduisent toute écriture des générateurs à des matrices sur le corps $k$. Exprimer les $n + 1$ générateurs $X_jT^j$ par une autre famille, et inversement, donne ainsi deux matrices de produit l'identité de taille $n + 1$, ce qu'une famille de moins de $n + 1$ éléments ne peut fournir.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 92, minimalité des générateurs\piste{37-ega-i-10-10-5-counterexample}]\label{thm:37-minimal}
L'idéal $J_n$ de $A_n$ est engendré par $n + 1$ éléments et ne l'est par aucune famille de moins de $n + 1$ éléments.
\end{theoreme}
\end{encadre}

\begin{proof}
Soient $g_1, \ldots, g_m$ des générateurs de $J_n$. On écrit chaque $X_jT^j$, $0 \leq j \leq n$, comme combinaison $\sum_r a_{jr}g_r$, et chaque $g_r$ comme combinaison $\sum_l b_{rl}X_lT^l$, puis on relève tout dans $P$ : les égalités y valent à un multiple de $T^{n+1}$ près. Appliquons $\lambda_i$, $i \leq n$, à la première. Par le lemme~\ref{lem:37-lambda}, le membre de gauche donne $\delta_{ij}$, le multiple de $T^{n+1}$ ne contribue pas, et chaque $a_{jr}g_r$ donne $\sum_l \lambda_i(a_{jr}b_{rl}X_lT^l) = \varepsilon(a_{jr})\,\varepsilon(b_{ri})$. Les matrices $E = (\varepsilon(a_{jr}))$, de taille $(n+1) \times m$, et $L = (\varepsilon(b_{ri}))$, de taille $m \times (n+1)$, à coefficients dans $k$, vérifient donc $EL = 1$. Le rang de l'identité, $n + 1$, est au plus celui de $E$, lui-même au plus $m$.
\end{proof}

\begin{enonce}[Page 92, compatibilité]\label{prop:37-compat}
Le $A_n$-module $M_n = A_n/J_n$ est de présentation finie, et la réduction $A_{n+1} \to A_n$ envoie $J_{n+1}$ sur $J_n$ : les $M_n$ forment un système compatible.
\end{enonce}

\begin{proof}
$M_n$ est le quotient de $A_n$ par un idéal de type fini. L'image de $J_{n+1}$ est engendrée par les classes de $X_lT^l$, $l \leq n + 1$, et $X_{n+1}T^{n+1}$ est nul dans $A_n$.
\end{proof}

\begin{lemme}[l'étape de Schanuel]\label{lem:37-schanuel}
Soient $S$ un anneau commutatif, $J$ un idéal de $S$, $F$ un $S$-module projectif, $\varphi : F \to N$ surjective et $\gamma : K \to F$ d'image le noyau de $\varphi$, où $K$ est engendré par $p$ éléments. Si $N \simeq S/J$, alors $J$ est engendré par $p + 1$ éléments.
\end{lemme}

\begin{proof}
Soit $\varphi' : F \to S/J$ le composé de $\varphi$ et de l'isomorphisme. Comme $F$ est projectif, $\varphi'$ se relève en $\psi : F \to S$ ; comme $\varphi'$ est surjective, il existe $x_0 \in F$ d'image la classe de $1$, et l'on pose $\chi(s) = s x_0$. Alors $c = 1 - \psi(x_0)$ est dans $J$, et les $\psi(\gamma(v_r))$, pour des générateurs $v_1, \ldots, v_p$ de $K$, aussi, puisque $\varphi \circ \gamma = 0$. Réciproquement, pour $x \in J$, $\varphi'(\chi(x))$ est la classe de $x$, nulle, donc $\chi(x) = \gamma(y)$ pour un $y \in K$, et $x = xc + x\,\psi(x_0) = xc + \psi(\gamma(y))$ est dans l'idéal engendré par $c$ et les $\psi(\gamma(v_r))$.
\end{proof}

\noindent\emph{L'idée.} Une présentation de $M$ par $p$ relations survit au produit tensoriel par chaque $A_n$, et l'étape de Schanuel en tire une borne uniforme, $p + 1$, sur le nombre de générateurs de chaque $J_n$. Le théorème~\ref{thm:37-minimal} en demande au contraire $n + 1$, nombre qui croît sans limite.

\begin{encadre}
\begin{theoreme}[D'après la page 92, contre-exemple à EGA~I 10.10.5, sous une forme plus générale\piste{37-ega-i-10-10-5-counterexample}]\label{thm:37-contre}
Soient $A$ un anneau commutatif quelconque et, pour tout $n$, un homomorphisme d'anneaux quelconque $A \to A_n$. Il n'existe pas de $A$-module de présentation finie $M$ tel que $A_n \otimes_A M \simeq M_n$ comme $A_n$-modules pour tout $n$. En particulier, pour $A = B[[T]]$ et ses réductions, le système compatible $(M_n)$ de modules de présentation finie ne vient d'aucun $A$-module de présentation finie : la condition b) d'EGA~I 10.10.5 n'entraîne pas a) et c) sans hypothèse noethérienne.
\end{theoreme}
\end{encadre}

\begin{proof}
Soit $A^p \xrightarrow{\gamma_0} A^q \xrightarrow{\varphi_0} M \to 0$ une présentation. Le produit tensoriel par $A_n$ est exact à droite : $A_n \otimes_A A^p \to A_n \otimes_A A^q \to A_n \otimes_A M \to 0$ est exact, le module du milieu est libre, et celui de gauche est engendré par $p$ éléments. Si $A_n \otimes_A M \simeq A_n/J_n$, le lemme~\ref{lem:37-schanuel} engendre $J_n$ par $p + 1$ éléments, et le théorème~\ref{thm:37-minimal} donne $n + 1 \leq p + 1$ pour tout $n$, ce qui est absurde pour $n = p + 1$.
\end{proof}

\begin{remarque}
Le contre-exemple tient tel que la lettre l'énonce, et plus généralement. Ni la complétude de $A$, ni la surjectivité des $A \to A_n$, ni la compatibilité des isomorphismes ne servent : une présentation de $M$ par $q$ générateurs et $p$ relations borne uniformément, par $p + 1$, le nombre de générateurs de chaque $J_n$. La borne de la lecture, $p + q$, est remplacée par $p + 1$. La minimalité est démontrée comme la lecture la rédige, par l'indépendance des $n+1$ générateurs dans $J_n/(TJ_n + \mathfrak m J_n)$, $\mathfrak m = (X_j)_{j \geq 0}$, mise en équations : les formes $\lambda_i$ sont nulles sur $TJ_n + \mathfrak m J_n$ et valent $\delta_{il}$ sur $X_lT^l$.
\end{remarque}

\rubrique{Non démontré ici} Les schémas formels et les conditions a), b), c) d'EGA~I 10.10.5 elles-mêmes, que la page ne rappelle pas ; l'implication a) $\Rightarrow$ c) sans hypothèse noethérienne, que les deux correspondants laissent ouverte ; le \q{canular} d'EGA~IV 17.1.6 (i) que signale la page~93.
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 86 à 88, finitude de la normalisation\piste{23-finite-normalisation-quotient-of-regular}]\nonverifie
Soit $A$ un anneau noethérien intègre quotient d'un anneau régulier. La clôture intégrale de $A$ est finie sur $A$ si et seulement si les premiers $\mathfrak p$ de hauteur un tels que $A_{\mathfrak p}$ n'est pas régulier sont en nombre fini et que, pour chacun, la normalisée de $A_{\mathfrak p}$ est finie sur $A_{\mathfrak p}$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète : ils construisent $C = i_*i^*\tilde B$ à travers un fermé de codimension $\geq 2$ et la montrent $(S_2)$ et $(R_1)$ par le critère de Serre ; l'universelle caténarité de $A$ vient de l'édition. La cohérence de $C$ repose sur une phrase de la page~88 que la révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, lit en entier, ses mots restant douteux : le seul cycle associé à $\mathcal B$ est $X$, $Z$ est de codimension $\geq 2$ et $A$ est quotient d'un régulier, d'où, page~87, \q{il s'ensuit que $\mathcal C$ est \emph{cohérent}} ; ce sont les hypothèses d'EGA~IV~5.11.1. La première transcription en laissait le milieu illisible.\par}

\begin{encadre}
\begin{theoreme*}[D'après la page 88, la remarque pour un quotient d'un anneau excellent\piste{23-finite-normalisation-quotient-of-regular}]
Soit $A$ un anneau noethérien intègre. Si la clôture intégrale de $A$ est finie sur $A$, les premiers $\mathfrak p$ de hauteur un tels que $A_{\mathfrak p}$ n'est pas régulier sont en nombre fini et, pour chacun, la normalisée de $A_{\mathfrak p}$ est finie sur $A_{\mathfrak p}$. Si $A$ est de type fini sur un anneau de Nagata, en particulier si $A$ est un quotient $R/\mathfrak p$ d'un anneau excellent $R$, les deux conditions équivalent à la finitude de la clôture intégrale, et toutes deux sont satisfaites.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Si la clôture intégrale $A'$ est finie, un dénominateur commun $d \neq 0$ de ses générateurs vérifie $dA' \subseteq A$. L'anneau $A_{\mathfrak q}$ est normal dès que $d \notin \mathfrak q$, donc régulier si $\mathfrak q$ est de hauteur un, un anneau local noethérien normal de dimension un étant de valuation discrète. Les premiers de la condition~a) sont donc minimaux au-dessus de $(d)$, en nombre fini, et l'inclusion $A'_{\mathfrak q} \subseteq d^{-1}A_{\mathfrak q}$ donne~b). Pour $A$ de type fini sur un anneau de Nagata, la clôture intégrale est finie (étiquette 0334 du Stacks Project), et un anneau quasi-excellent est de Nagata (07QV). Voir \texttt{normalisationCriterion\_of\_isN1}, \texttt{isN1\_iff\_normalisationCriterion\_of\_isNagataRing} et \texttt{isN1\_iff\_normalisationCriterion\_quotient} dans \href{\leanblobmain/RingTheory/Folder23Normalisation.lean}{\texttt{Folder23Normalisation.\allowbreak{}lean}}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}.

La nécessité vaut pour tout anneau noethérien intègre, sans que $A$ soit quotient d'un anneau régulier. Dans le cas excellent, la suffisance vient de la finitude de la normalisation d'un anneau de Nagata, non de la construction des pages 87 et~86. La suffisance pour un quotient d'un anneau régulier quelconque, qui n'est pas nécessairement excellent, reste non vérifiée : ni l'extension $C = i_*i^*\tilde B$ à travers un fermé de codimension $\geq 2$ et sa cohérence, ni le lemme de la page~86 sur la condition $(S_k)$ le long d'un morphisme fini ne sont formalisés.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 22, quand $\mathrm{Ind}(C)$ est un topos\piste{37-ind-topos-exercise}]\nonverifie
Pour une petite catégorie $C$ d'enveloppe de Karoubi $C'$, $\mathrm{Ind}(C)$ est un topos si et seulement si $C'$ a les limites inductives finies et que son foncteur canonique vers les faisceaux pour la topologie finitaire les respecte ; ce topos est alors parfait exactement quand $C'$ a les limites projectives finies.
\end{theoreme*}
\end{encadre}
{\small Mathlib n'a pas les conditions de SGA~4 pour que $\mathrm{Ind}(C)$ soit un topos. On se reportera aux notes de Grothendieck (\lot{37}{2}{22}).\par}

\begin{encadre}
\begin{conjecture*}[Grothendieck, pages 1 à 4, Dold--Kan hors de $\Delta$\piste{112-linearization-beyond-the-simplex}]
Pour une petite catégorie $A$, la restriction aux préfaisceaux abéliens \q{lisses}, ceux le long desquels la linéarisation ne varie pas, donne une correspondance de type Dold--Kan avec une catégorie dérivée de complexes localement constants. La page pose la question sous plusieurs formes et relève que $L_b$ porte des coefficients tordus et non constants.
\end{conjecture*}
\end{encadre}
{\small Une note oblique de la marge de la page~2, relevée sur le fac-similé le 5~décembre 2026 (passe machine non vérifiée par un lecteur, \q{alors} et le dernier mot douteux), dit quand tout est lisse : \q{NB Si $A$ est tot.\ asph., alors \emph{tout} objet de $\hat A_{\mathrm{ab}}$ est lisse}. La vérification est de l'édition : si la tranche $A/a$ est bien la catégorie d'indices, la linéarisation de $\mathbb Z(x)$ en $a$ calcule l'homologie de $A/(x \times a)$, qui est $\mathbb Z$ en degré~$0$ dès que $x \times a$ est asphérique. L'énoncé couvre $A = \Delta$, non $A = \Delta/X$, qui n'est pas totalement asphérique en général ; c'est pourquoi la page pose ce cas à part. Mathlib n'a pas les catégories dérivées de complexes localement constants. On se reportera aux notes de Grothendieck (\lot{112}{1}{1}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 6 et 7, recollement de topos de préfaisceaux\pisteresolue{116-presheaf-gluing-continuous-gluing-functor}]\nonverifie
Un topos recollé d'un sous-topos ouvert $X_0$ et de son fermé complémentaire $X_1$ le long d'un foncteur exact à gauche $\varphi$ est un topos de préfaisceaux exactement quand $X_0$ et $X_1$ sont de la forme $\mathrm{Top}(\mathcal X_0)$ et $\mathrm{Top}(\mathcal X_1)$ et que $\varphi$ commute aux limites projectives quelconques ; la donnée de recollement est alors un bifoncteur $\mathcal X_0^{\mathrm{op}} \times \mathcal X_1 \to (\mathrm{Ens})$.
\end{theoreme*}
\end{encadre}
{\small Mathlib n'a pas le recollement des topos. On se reportera aux notes de Grothendieck (\lot{116}{1}{6}).\par}

\part{Variétés abéliennes et schémas de Picard}
\section[Cote 44 : l'intégralité des nombres de Cartan à partir des axiomes]{Cote 44 : l'intégralité des nombres de Cartan à partir des axiomes\protect\verifie{RepresentationTheory/Folder44}}\label{sec:44}

\rubrique{Le feuillet} La cote 44, \emph{Jacobiennes intermédiaires : notes manuscrites (s.d.), lettre (1964)}, compte huit pages. Trois feuillets d'un programme sur les jacobiennes intermédiaires y entourent la lettre à Serre du 12 août 1964. La page~4 est étrangère au programme : c'est un feuillet barré d'une longue diagonale, qui énumère deux structures axiomatiques, un système de racines réduit et ce qu'on appelle aujourd'hui une donnée radicielle. La première est un couple $(P, \Delta)$, $P$ abélien libre de rang fini et $\Delta \subset P$ finie, soumis à trois conditions : a) $\Delta$ engendre $P$ ; b) si $a \in \Delta$, alors $-a \in \Delta$, \q{mais $na \notin \Delta$ si $n \neq 1, -1$, $n \in \mathbb Q$} ; c) pour tout $a \in \Delta$, il existe une \q{symétrie} $S_a$ qui envoie $a$ sur $-a$ et vérifie $S_a(\Delta) \subset \Delta$. Une note réalise toutes les symétries par la forme invariante $\sum_{a \in \Delta} \langle x, a\rangle\langle y, a\rangle$, écrit $S_\alpha x = x - \langle\gamma_\alpha, x\rangle\,\alpha$ avec $\gamma_\alpha \in P'^{\mathbb Q}$, puis \q{On montre que l'on a en fait $\gamma_\alpha \in P'$}, où \q{On montre} est de lecture douteuse, c'est-à-dire que les nombres de Cartan $c_{\alpha\beta} = \langle\gamma_\alpha, \beta\rangle$ sont entiers. Un crochet en donne la raison : chaque $\alpha$ serait \q{non divisible dans $P$} (lecture douteuse), du fait de faire partie d'un \q{système fondamental de racines} (\lot{44}{1}{4}). Ces lectures sont celles de la révision du 28 novembre 2026 sur le fac-similé, passe machine non contrôlée par un lecteur : l'intégralité y est annoncée comme une chose qu'on montre, et il ne reste d'illisible dans le crochet qu'un mot court devant \q{faire partie}. La lecture modernisée tient l'intégralité pour une conséquence des axiomes ; la piste de l'onglet Findings objecte que les trois axiomes seuls ne la donnent pas.

\rubrique{Conventions} Soient $V$ un espace vectoriel sur $\mathbb Q$ et $P$ un sous-groupe de $V$. Un élément $\alpha \in P$ est \emph{indivisible dans $P$} si, chaque fois que $\alpha = m y$ avec $m \in \mathbb Z$ et $y \in P$, on a $m = \pm 1$. Dans l'exemple, $P = \mathbb Z^2$, de base $(e_1, e_2)$, et les symétries sont calculées dans $\mathbb Q^2$.

\rubrique{Énoncés}

\begin{enonce}[Page 4, de l'indivisibilité à l'intégralité\piste{44-cartan-integrality-from-axioms}]
Soient $\alpha \in P$ indivisible dans $P$ et $f : V \to \mathbb Q$ une application telle que $x - f(x)\,\alpha \in P$ pour tout $x \in P$. Alors $f(x) \in \mathbb Z$ pour tout $x \in P$. En particulier, si la symétrie $S_\alpha x = x - \langle\gamma_\alpha, x\rangle\,\alpha$ envoie $P$ dans $P$ et si $\alpha$ est indivisible dans $P$, les nombres $\langle\gamma_\alpha, \beta\rangle$, $\beta \in P$, sont entiers.
\end{enonce}

\begin{proof}
Soient $x \in P$ et $q = f(x)$ ; on a $q\alpha = x - (x - q\alpha) \in P$. On conclut par l'énoncé général : si $\alpha \in P$ est indivisible dans $P$ et si $q\alpha \in P$ pour un rationnel $q$, alors $q \in \mathbb Z$.
\end{proof}
\generalpool{CommutativeAlgebraToolkit}{RatSmulMemIndivisible}

\begin{remarque}
L'argument n'utilise ni la liberté de $P$, ni la finitude de $\Delta$, ni la forme invariante : il suffit que $S_\alpha$ préserve $P$ et soit de la forme $x \mapsto x - f(x)\,\alpha$. C'est le pas que le crochet attribue à l'indivisibilité.
\end{remarque}

\noindent\emph{L'idée.} Les trois axiomes ne parlent que des droites qui portent les racines et des symétries qui les permutent ; ils ne voient pas la longueur relative des racines. On prend les huit racines de $B_2$ et l'on allonge d'un facteur~$3$ celles des axes : les réflexions de $B_2$ permutent encore $\Delta$, mais la racine $3e_1$, divisible dans $P$, échappe à l'énoncé précédent, et son nombre de Cartan avec $e_1 + e_2$ vaut $2/3$.

\begin{encadre}
\begin{contrexemple}[Page 4, les trois axiomes seuls\piste{44-cartan-integrality-from-axioms}]
Dans $P = \mathbb Z^2$, soit
\[ \Delta = \{\pm 3e_1, \pm 3e_2, \pm(e_1 + e_2), \pm(e_1 - e_2)\}. \]
\begin{enumerate}
\item $\Delta$ engendre $\mathbb Z^2$ (axiome a).
\item $\Delta = -\Delta$, et aucune racine n'est un multiple rationnel $q a$ d'une racine $a$ avec $q \neq \pm 1$ (axiome b, avec $n \in \mathbb Q$ comme sur la page).
\item Pour chaque $a \in \Delta$, il existe un automorphisme $S$ de $\mathbb Z^2$ tel que $S a = -a$ et $S(\Delta) \subset \Delta$ (axiome c).
\item Soit $f : \mathbb Z^2 \to \mathbb Q$ additive, avec $f(3e_1) = 2$, telle que $x \mapsto x - f(x) \cdot 3e_1$ envoie $\Delta$ dans $\Delta$. Alors $f(e_1 + e_2) = 2/3$. Une telle $f$ existe : $f(x_1, x_2) = 2x_1/3$.
\end{enumerate}
Le nombre de Cartan $\langle\gamma_{3e_1}, e_1 + e_2\rangle$ vaut donc $2/3$, qui n'est pas entier, et $3e_1 = 3 \cdot e_1$ est divisible dans $P$.
\end{contrexemple}
\end{encadre}

\begin{proof}
On a $e_1 = 3e_1 - (e_1 + e_2) - (e_1 - e_2)$ et $e_2 = (e_1 + e_2) - e_1$, d'où l'axiome a). Pour b), deux racines proportionnelles sont sur une même droite par l'origine, et chacune des quatre droites $\mathbb Q e_1$, $\mathbb Q e_2$, $\mathbb Q(e_1 + e_2)$, $\mathbb Q(e_1 - e_2)$ ne contient que deux racines opposées ; on vérifie les soixante-quatre couples. Pour c), les quatre réflexions du groupe de Weyl de type $B_2$, $(x_1, x_2) \mapsto (-x_1, x_2)$, $(x_1, -x_2)$, $(-x_2, -x_1)$ et $(x_2, x_1)$, permutent $\Delta$ et changent en leur opposé respectivement $\pm 3e_1$, $\pm 3e_2$, $\pm(e_1 + e_2)$ et $\pm(e_1 - e_2)$.

Pour 4), l'additivité donne $3 f(2e_1) = 2 f(3e_1) = 4$, donc $f(e_1 + e_2) + f(e_1 - e_2) = f(2e_1) = 4/3$. L'image de $e_1 + e_2$ est $(1 - 3f(e_1 + e_2),\, 1)$ ; c'est une racine de seconde coordonnée~$1$, donc $e_1 + e_2$ ou $-e_1 + e_2$, et $f(e_1 + e_2) \in \{0, 2/3\}$. De même l'image $(1 - 3f(e_1 - e_2),\, -1)$ de $e_1 - e_2$ donne $f(e_1 - e_2) \in \{0, 2/3\}$. La somme valant $4/3$, les deux valent $2/3$. Pour $f(x_1, x_2) = 2x_1/3$, l'application $x \mapsto x - f(x) \cdot 3e_1$ est la première réflexion. Enfin $3e_1 = 3 \cdot e_1$ avec $e_1 \in P$ et $3 \neq \pm 1$.
\end{proof}

\begin{remarque}
La réserve de la piste se confirme : les axiomes a) à c), même avec $n \in \mathbb Q$ dans b), ne donnent pas l'intégralité, et la symétrie de $3e_1$ y est unique, de sorte que le nombre $2/3$ ne dépend d'aucun choix. Les longueurs des racines sont dans le rapport $3/\sqrt 2$ au lieu de $\sqrt 2$ : le groupe engendré par les symétries est celui de $B_2$, mais $\Delta$ n'est pas cristallographique. La fiche ajoutait que $3e_1$ appartient encore au système simple $\{3e_1, e_2 - e_1\}$ ; c'est vrai au sens des groupes de réflexions, à coefficients rationnels positifs, mais pas au sens entier, car $e_1 + e_2 = \frac23 \cdot 3e_1 + (e_2 - e_1)$ n'est pas combinaison entière de $3e_1$ et $e_2 - e_1$ (vérifié dans le fichier). Comme un élément d'un système fondamental au sens entier fait partie d'une base de $P$, il est indivisible, et le crochet de la page n'est pas réfuté : les trois axiomes ne garantissent pas l'existence d'un tel système. Le mot qui gouverne l'assertion est lu \q{On montre} par la révision du 28 novembre 2026, passe machine non contrôlée par un lecteur, et la lecture est douteuse : la page se proposerait de démontrer l'intégralité. Reste à un lecteur à le confirmer sur le fac-similé.
\end{remarque}

\rubrique{Non démontré ici} L'unicité des symétries par la forme invariante $\sum_{a} \langle x, a\rangle\langle y, a\rangle$ dans le cas général ; l'énoncé qu'un élément d'un système fondamental au sens entier est indivisible ; les axiomes de la donnée radicielle $(P, P', \Delta, \Delta', \varphi)$ de la seconde moitié du feuillet.
\section[Cote 50 : la formule des traces dans le cadre axiomatique]{Cote 50 : la formule des traces dans le cadre axiomatique\protect\verifie{AlgebraicGeometry/Folder50}}\label{sec:50}

\rubrique{Le feuillet} La cote 50, \emph{Sur bouquin Lang : notes manuscrites}, que l'inventaire date d'après 1965, compte dix pages. Les pages~6 à~10, à lire dans l'ordre 10, 9, 8, 7, puis le haut de 8 et enfin 6, posent pour les endomorphismes des variétés abéliennes un cadre sans points ni diviseurs : une catégorie additive à dualité $D$, un groupe $N(A)$ d'éléments antisymétriques de $\mathrm{Hom}(A, D(A))$, deux cônes $N^+$ et $N^>$, une forme d'intersection $I$ $r$-linéaire à valeurs entières, strictement positive sur $N^>$, et un degré $\nu$ tel que $I(u^*\xi_1, \dots, u^*\xi_r) = \nu(u)\, I(\xi_1, \dots, \xi_r)$ (\lot{50}{1}{7}). La page~7 donne à ce dernier axiome une seconde hypothèse, que les énoncés ci-dessous ne reprennent pas : \q{($\dim A = \dim B$, $\nu(u) \neq 0$) ssi $u$ est un $\mathbf Q$-isomorphisme}, \q{ssi} douteux ; c'est la lecture de la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur. La même révision transcrit une note en marge de la positivité, au milieu raturé, selon laquelle $I(u^*D_1, \xi_2, \dots, \xi_r) > 0$ pour $D_1 \in N^>(B)$ et $\xi_2, \dots, \xi_r \in N^>(A)$, sous une condition sur $u$ qui ne se lit pas ; elle laisse en question l'exposant du cône de la positivité. La page~8 en tire les coefficients $\sigma_i(\alpha)$ de $\nu(\alpha + n)$ et la formule des traces $\mathrm{tr}(\alpha) = r\, I(\xi^{r-1}, D_\xi(\alpha))/I(\xi^r)$, où $D_\xi(\alpha) = (\alpha + 1)^*\xi - \alpha^*\xi - \xi$ ; la page~6 l'écrit pour $\alpha\beta'$ et $\alpha\alpha'$, puis s'arrête sur le mot \q{Corollaire}, que la lecture complète par la positivité de l'involution de Rosati, $\mathrm{tr}(\alpha\alpha') > 0$ pour $\alpha \neq 0$ (\lot{50}{1}{6}).

Pour une courbe elliptique $E$ et un endomorphisme $\alpha$, le degré de $\alpha + n$ est un polynôme en l'entier $n$, de la forme $n^2 + \mathrm{tr}(\alpha)\,n + \deg\alpha$ ; pour $\alpha = m$ entier, on trouve $(n + m)^2$, d'où $\mathrm{tr}(m) = 2m$. La page cherche à obtenir ce polynôme et sa trace à partir des seuls axiomes, sans géométrie ; la trace s'y lit comme un rapport de deux nombres d'intersection. Si la positivité de Rosati suivait des axiomes, elle donnerait la structure de l'algèbre $\mathrm{End}(A) \otimes \mathbf Q$. Vérification faite, la formule des traces suit des axiomes à condition que $I$ soit symétrique, et la positivité n'en suit pas.

\rubrique{Conventions} On fixe un objet $A$ et une classe $\xi$ dont le morphisme $\varphi_\xi$ est un $\mathbf Q$-isomorphisme, et l'on transporte tout dans $E = \mathrm{End}(A)$ par $\psi(\eta) = \varphi_\xi^{-1}\varphi_\eta$ : l'involution de Rosati $\alpha' = \varphi_\xi^{-1}\,{}^t\alpha\,\varphi_\xi$ est une anti-involution de $E$, et $\varphi_{\alpha^*\eta} = {}^t\alpha\,\varphi_\eta\,\alpha$ se lit $\psi(\alpha^*\eta) = \alpha'\psi(\eta)\alpha$, avec $\psi$ injectif et $\psi(\xi) = 1$. Les cônes, quand ils servent, sont stables par addition et par multiplication par $n > 0$, $N^> \subset N^+$, $N^>$ engendre $N$, $\varphi_x$ est un $\mathbf Q$-isomorphisme pour $x \in N^>$, $I > 0$ sur $(N^>)^r$, $u^*N^+ \subset N^+$ pour tout $u$ et $u^*N^> \subset N^>$ si $\nu(u) \neq 0$.

\rubrique{Énoncés}

\begin{enonce}[Pages 8 et 9, le polynôme $\nu(\alpha + n)$]
Les identités (1)--(3) de la page~9 valent : $\psi(D_\xi(\alpha, \beta)) = \alpha'\beta + \beta'\alpha$, $D_\xi(\alpha, \beta) = D_\xi(\alpha'\beta) = D_\xi(\beta'\alpha)$, $D_\xi(\alpha') = D_\xi(\alpha)$ ; de plus $(uv)^* = v^*u^*$ et $\nu(uv) = \nu(u)\nu(v)$. Il existe un unique polynôme de $\mathbf Q[X]$ qui prend en tout entier $n$ la valeur $\nu(\alpha + n)$ ; il est unitaire de degré $2r$, de terme constant $\nu(\alpha)$, et les $\sigma_i(\alpha)$ sont ses coefficients.
\end{enonce}

\noindent L'énoncé tient. Les théorèmes \texttt{nu\_mul}, \texttt{charPoly\_unique} et \texttt{charPoly\_monic} sont dans le fichier \href{\leanblob/AlgebraicGeometry/Folder50.lean}{\texttt{Folder50.\allowbreak{}lean}}.

\noindent\emph{L'idée.} La trace se lit sur le coefficient de $n^{2r-1}$ dans $\nu(\alpha + n)$. Or $(\alpha + n)^*\xi = n^2\xi + n\,D_\xi(\alpha) + \alpha^*\xi$, et l'axiome du degré donne $\nu(\alpha + n)\,I(\xi^r)$ comme l'intersection $r$-ième de cette classe ; en développant, le terme en $n^{2r-1}$ vient des $r$ façons de placer une fois $D_\xi(\alpha)$ parmi des $\xi$, termes que la symétrie de $I$ rend égaux.

\begin{encadre}
\begin{theoreme}[D'après la page 8, avec $I$ symétrique\piste{50-axiomatic-trace-formula}]
Si $I$ est symétrique, $\mathrm{tr}(\alpha)\, I(\xi^r) = r\, I(\xi^{r-1}, D_\xi(\alpha))$ pour tout $\alpha \in E$. En particulier $\mathrm{tr}(\alpha'\alpha)\, I(\xi^r) = 2r\, I(\xi^{r-1}, \alpha^*\xi)$ et $\mathrm{tr}(\alpha\alpha')\, I(\xi^r) = 2r\, I(\xi^{r-1}, \alpha'^*\xi)$.
\end{theoreme}
\end{encadre}

\begin{proof}
On a $\psi((\alpha + n)^*\xi) = (\alpha' + n)(\alpha + n) = n^2 + n(\alpha + \alpha') + \alpha'\alpha$, donc $(\alpha + n)^*\xi = n^2\xi + n\,D_\xi(\alpha) + \alpha^*\xi$ par injectivité de $\psi$. Par l'axiome du degré, $\nu(\alpha + n)\, I(\xi^r) = I\bigl((n^2\xi + n\,D_\xi(\alpha) + \alpha^*\xi)^r\bigr)$, que la multilinéarité développe en une somme sur les $f : \{1, \dots, r\} \to \{\xi, D_\xi(\alpha), \alpha^*\xi\}$, de poids $2$, $1$, $0$. Le poids total $2r$ n'est atteint que pour $f$ constante en $\xi$ ; le poids $2r - 1$ l'est pour les $r$ fonctions qui prennent une fois la valeur $D_\xi(\alpha)$, et la symétrie ramène chacun des $r$ termes à $I(\xi^{r-1}, D_\xi(\alpha))$. Enfin $\psi(D_\xi(\alpha'\alpha)) = 2\alpha'\alpha$, d'où $D_\xi(\alpha'\alpha) = 2\alpha^*\xi$.
\end{proof}

\begin{remarque}
La page~6 écrit $\alpha^*\xi$ en regard de $\mathrm{tr}(\alpha\alpha')$ ; les axiomes donnent $\alpha^*\xi$ pour $\alpha'\alpha$ et $\alpha'^*\xi$ pour $\alpha\alpha'$. L'égalité des deux formes est $\mathrm{tr}(\alpha\alpha') = \mathrm{tr}(\alpha'\alpha)$, que le cadre ne donne pas sans autre argument.
\end{remarque}

\noindent\emph{L'idée.} Sans symétrie, les $r$ termes où $D_\xi(\alpha)$ figure une fois n'ont aucune raison d'être égaux, et la trace ne voit que leur somme. Ici $r = 2$ et $I(x, y) = x_1y_2$ ne lit qu'une coordonnée de chaque argument : la somme $I(D_\xi(\alpha), \xi) + I(\xi, D_\xi(\alpha))$ vaut $2 + 0$ et donne bien la trace, mais aucun des deux termes, doublé, ne la donne.

\begin{encadre}
\begin{contrexemple}[Contre-exemple de l'édition, $I$ non symétrique]
Soient $E = N = \mathbf Z^2$, d'involution triviale, $\psi = \mathrm{id}$, $\alpha^*\eta = \alpha^2\eta$, $\xi = (1, 1)$, $r = 2$, $I(x, y) = x_1y_2$, $\nu(u) = u_1^2u_2^2$, $N^+ = \mathbf N^2$, $N^> = (\mathbf N \setminus \{0\})^2$. Tous les axiomes sont satisfaits, et pour $\alpha = (1, 0)$ on a $\mathrm{tr}(\alpha)\, I(\xi^2) = 2$, tandis que $2\, I(D_\xi(\alpha), \xi) = 4$ et $2\, I(\xi, D_\xi(\alpha)) = 0$.
\end{contrexemple}
\end{encadre}

\begin{proof}
$I(u^2x, u^2y) = u_1^2u_2^2\, x_1y_2$, $I$ est $> 0$ sur $(N^>)^2$, $(1, 1)$ et $(1, 2)$ engendrent $\mathbf Z^2$, $x\cdot(x_2, x_1) = x_1x_2(1, 1)$, et $u^*$ préserve les deux cônes. Ici $\nu(\alpha + n) = (1 + n)^2n^2 = n^4 + 2n^3 + n^2$, donc $\mathrm{tr}(\alpha) = 2$, et $D_\xi(\alpha) = (4, 1) - (1, 0) - (1, 1) = (2, 0)$.
\end{proof}

\noindent L'axiome (e) dit seulement $I$ $r$-linéaire. Dans ce modèle, la formule échoue que $D_\xi(\alpha)$ soit placé en premier ou en second.

\noindent\emph{L'idée.} La positivité de $\mathrm{tr}(\alpha'\alpha)$ viendrait de ce que $\alpha^*\xi$ est une classe positive non nulle, et aucun axiome n'interdit à $\alpha^*\xi$ d'être nul pour $\alpha \neq 0$. Dans une algèbre de quaternions dégénérée où $i^2 = 0$, l'élément $i$ est non nul mais $i'i = 0$, et le degré, qui ne voit que la partie réelle, ne le distingue pas de~$0$.

\begin{encadre}
\begin{contrexemple}[Contre-exemple de l'édition, le Corollaire de la page 6]
Soient $E = \mathbf H[\mathbf Z, 0, 0, 0]$, l'algèbre de quaternions où $i^2 = j^2 = 0$, munie de sa conjugaison, $N = \mathbf Z$, $\psi(x) = x$, $\alpha^*x = (\mathrm{re}\,\alpha)^2x$, $\xi = 1$, $r = 1$, $I(x) = x$, $\nu(\alpha) = (\mathrm{re}\,\alpha)^2$, $N^+ = \mathbf N$, $N^> = \mathbf N \setminus \{0\}$. Tous les axiomes sont satisfaits, ainsi que $I(\xi^{r-1}, \eta) > 0$ pour tout $\eta \in N^+$ non nul, mais $i \neq 0$ et $\mathrm{tr}(i'i) = 0$.
\end{contrexemple}
\end{encadre}

\begin{proof}
$\alpha'x\alpha = x\,\alpha'\alpha = (\mathrm{re}\,\alpha)^2x$, car $\alpha'\alpha = (\mathrm{re}\,\alpha)^2$ quand $i^2 = j^2 = 0$. Comme $i'i = -i^2 = 0$, $\nu(i'i + n) = n^2$ et $\mathrm{tr}(i'i) = 0$.
\end{proof}

\noindent La lecture déduit le Corollaire de ce que $\alpha^*\xi$ est dans le cône positif ; ici $i^*\xi = 0$. La piste proposait d'ajouter la positivité de $I$ sur $N^+$. Elle tient dans ce modèle, et le Corollaire y est faux.

\begin{enonce}[Énoncé de l'édition, le Corollaire sous deux axiomes de plus]
Si $I$ est symétrique, si $I(\xi^{r-1}, \eta) > 0$ pour tout $\eta \in N^+$ non nul et si $\alpha^*\xi \neq 0$ pour tout $\alpha \neq 0$, alors $\mathrm{tr}(\alpha'\alpha) > 0$ pour tout $\alpha \neq 0$.
\end{enonce}

\begingroup\raggedright
\noindent Voir \texttt{tr\_star\_mul\_self\_pos} : $\alpha^*\xi \in N^+$ est non nul, et $I(\xi^r) > 0$.\par\endgroup

\rubrique{Non démontré ici} La catégorie elle-même et la Propriété fondamentale~1 sur les produits, qui n'est \q{purement formelle} que si $N$ contient tous les éléments antisymétriques ; la première moitié du dossier (pages~2 et~4).
\section[Cote 63 : les quatre composantes de $j = 0$ ont quatre tangentes en $p = 2$]{Cote 63 : les quatre composantes de $j = 0$ ont quatre tangentes en $p = 2$\protect\verifie{AlgebraicGeometry/Folder63}}\label{sec:63}

\rubrique{Le feuillet} La cote 63, \emph{Formulaire courbes elliptiques}, rassemble des textes d'autres auteurs (la lettre de Tate à Cassels, le formulaire de Deligne d'après Tate, des tapuscrits d'Atkin) et des notes de Grothendieck ; la carte la date de 1967. Aux pages~95 à~99, il étudie le schéma $M_3$ des courbes elliptiques munies d'une base de leurs points d'ordre~$3$, au-dessus de $\mathbf Z[\frac13]$, et le lieu $j = 0$, c'est-à-dire $M'_3 = M_3 \cap V(c_4)$. Ce lieu a quatre composantes irréductibles, qui se rencontrent toutes en un point $a$ au-dessus de $\mathbf F_4$, en caractéristique~$2$. La page~97 pose la question : \q{À examiner si les 4 composantes de $M'_3$ en le point $a$ de $(M'_3)_2$ ont \q{tangentes distinctes}} (\lot{63}{5}{97}). La page~99 commence par \q{tangentes (de $M'_3$) aux composantes irréductibles sont égales} et affirme que l'espace tangent de Zariski en $a$ se scinde en $V_1 \times V_2$, stable sous le groupe $G' = \mathrm{SL}(2, \mathbf F_3)$ (\lot{63}{5}{99}). Ces citations suivent la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, qui lit aussi dans le dernier alinéa de la page~97, avec des mots douteux, un argument par l'absurde : $B'$ fixe chaque composante, donc sa tangente ; avec deux tangentes distinctes, $B'$ puis $G'$, qu'il engendre comme sous-groupe invariant, opéreraient trivialement sur l'espace tangent en $a$, contre la transitivité de $G'$ sur les tangentes. La page conclut donc elle-même que les quatre branches ont la même tangente, et la lecture le retrouve par un argument d'orbites. Elles en ont quatre.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,line cap=round,
  pt/.style={circle,fill,inner sep=1.3pt}]
% (a) page 97
\begin{scope}
\foreach \a in {-43,-14,15,42} \draw (\a:1.35) -- (\a+180:1.35);
\node[pt] (a) at (0,0) {};
\node[above=2pt] at (0,0.05) {$a$};
\draw[decorate,decoration={brace,amplitude=5pt}] (-1.55,-1.0) -- (-1.55,1.0)
  node[midway,left=6pt] {$M_3$};
\node (Mp) at (2.75,0.15) {$M'_3$};
\foreach \a in {42,15,-14}
  \draw[-{Stealth[length=1.8mm]}] (Mp.west) .. controls +(-0.3,0) and ($(\a:1.15)+(0.3,0)$) .. ($(\a:1.15)+(0.08,0)$);
\draw[densely dotted] (a) -- (0,-1.8);
\draw[very thick] (-1.5,-1.8) -- (1.6,-1.8) node[pos=0,left] {$\mu_3^{*}$};
\node[pt] (b) at (0,-1.8) {};
\node[anchor=north west,inner sep=2pt] at (0.05,-1.85) {$b = \operatorname{Spec}\mathbf{F}_4$};
\draw (-1.5,-3.0) -- (1.6,-3.0) node[pos=0,left] {$\operatorname{Spec}\mathbf{Z}$};
\node[pt,label={below:$\operatorname{Spec}\mathbf{F}_2$}] at (0,-3.0) {};
\node at (0,-4.1) {(a)};
\end{scope}
% (b) page 99
\begin{scope}[xshift=7cm]
\foreach \a in {-12,-4,5,14} \draw (\a:1.45) -- (\a+180:1.45);
\draw (0,-0.6) -- (0,0.6);
\node[pt] (a') at (0,0) {};
\node[anchor=north west,inner sep=1pt] at (0.05,-0.12) {$a$};
\draw[decorate,decoration={brace,amplitude=5pt}] (-1.6,-0.5) -- (-1.6,0.5)
  node[midway,left=6pt] {$M'_3$};
\draw[decorate,decoration={brace,amplitude=6pt,mirror}] (1.75,-0.9) -- (1.75,0.9)
  node[midway,right=7pt] (M3) {$M_3$};
\draw[very thick] (-1.5,-1.8) -- (1.6,-1.8) node[pos=0,left] {$\mu_3^{*}$};
\node[pt,label={above right:$b$}] at (0,-1.8) {};
\draw (-1.5,-3.0) -- (1.6,-3.0) node[pos=0,left] {$\mathbf{Z}$};
\node[pt,label={below:$2$}] at (0,-3.0) {};
\draw[-{Stealth[length=1.8mm]}] (2.3,-0.95) -- (2.3,-1.6);
\draw[-{Stealth[length=1.8mm]}] (2.3,-2.05) -- (2.3,-2.8);
\node at (0,-4.1) {(b)};
\end{scope}
\end{tikzpicture}
\caption{Figure de l'édition, redessinée d'après les dessins des pages 97 (a) et 99 (b). Au-dessus du point $b = \operatorname{Spec}\mathbf{F}_4$ de $\mu_3^{*}$, lui-même au-dessus de $2$, les branches de $M'_3 = M_3 \cap V(c_4)$ dans $M_3$ passent toutes par le point $a$. Les branches y sont dessinées comme des droites distinctes passant par $a$ ; la page 99 conclut pourtant qu'elles ont même tangente (voir ci-dessous).}\label{fig:63-branches}
\end{figure}

\rubrique{Conventions} On travaille sur la famille de Hesse $x^3 + y^3 + z^3 = 3t\,xyz$, de paramètre $t$, qui est le niveau~$3$ au-dessus de $\mathbf Z[\frac13, \zeta]$, $\zeta$ racine primitive cubique de l'unité. Pour cette famille, $c_4$ vaut $t(t^3 + 8)$ à une unité près (Artebani et Dolgachev) ; ce calcul et l'identification de la famille de Hesse à $M_3$ sont admis ici. Soient $R = \mathbf Z[\zeta]$, l'anneau $A = R[t]$, et l'idéal maximal $P = (2, t)$ du point $a$, de corps résiduel $A/P = R/2R = \mathbf F_4$. L'espace cotangent en $a$ est $P/P^2$, un $\mathbf F_4$-espace vectoriel de base les classes de $2$ et de~$t$. La tangente d'une branche lisse $f = 0$ passant par $a$ est la droite de $P/P^2$ engendrée par la classe de $f$.

\rubrique{Énoncés} \emph{L'idée.} L'espace cotangent $P/P^2$ est un plan sur $\mathbf F_4$, de base les classes de $2$ et de $t$, et la branche $t = -2\alpha$ y a pour tangente la droite de $t + 2\alpha$. Les quatre valeurs $0$, $1$, $\zeta$, $\zeta^2$ de $\alpha$ restent distinctes modulo~$2$, où elles donnent les quatre éléments de $\mathbf F_4$ : les quatre droites sont distinctes. L'involution de Hesse, une transvection, mêle la direction de $t$ à celle de $2$, et le scindage de la page~99 ne tient pas.

\begin{encadre}
\begin{contrexemple}[Énoncé de l'édition, pages 97 à 99]
Dans $R[t]$, $t^3 + 8 = (t + 2)(t + 2\zeta)(t + 2\zeta^2)$, de sorte que $V(c_4)$ est formé des quatre branches $t = 0$, $t = -2$, $t = -2\zeta$, $t = -2\zeta^2$, toutes dans $P$. Pour deux branches distinctes $f$ et $g$ de cette liste et tous $a, b \in R[t]$, si $af + bg \in P^2$, alors $a \in P$ et $b \in P$ : les quatre tangentes sont deux à deux distinctes. L'involution de Hesse $t \mapsto (t + 2)/(t - 1)$ fixe $a$ et agit sur $P/P^2$ par $2 \mapsto 2$, $t \mapsto t + 2$ : c'est une transvection, qui ne respecte pas le scindage de la page~99.
\end{contrexemple}
\end{encadre}

\begin{proof}
La factorisation se vérifie en développant : le produit vaut $t^3 + 2(1 + \zeta + \zeta^2)t^2 + 4(\zeta + \zeta^2 + \zeta^3)t + 8\zeta^3$, et $1 + \zeta + \zeta^2 = 0$, $\zeta^3 = 1$.

Un polynôme $h = \sum h_i t^i$ de $R[t]$ est dans $P$ si et seulement si $2$ divise $h_0$ dans $R$ ; s'il est dans $P^2$, alors $4$ divise $h_0$ et $2$ divise $h_1$, car c'est vrai des produits de deux éléments de $P$ et ces conditions définissent un idéal. Soient $f = t + 2\alpha$ et $g = t + 2\beta$ deux branches, $\alpha \neq \beta$ dans $\{0, 1, \zeta, \zeta^2\}$, et $af + bg \in P^2$. Les coefficients de degré $0$ et $1$ de $af + bg$ sont $2(\alpha a_0 + \beta b_0)$ et $a_0 + b_0 + 2(\alpha a_1 + \beta b_1)$. Le premier est divisible par $4$ ; comme $R$ est un $\mathbf Z$-module libre de base $1, \zeta$, on peut simplifier par $2$, et $2$ divise $\alpha a_0 + \beta b_0$. Le second est divisible par $2$, donc $b_0 = 2w - a_0$ pour un $w \in R$, et $(\alpha - \beta) a_0 = 2(u - \beta w)$ si $\alpha a_0 + \beta b_0 = 2u$. Or chaque différence $\alpha - \beta$ est inversible modulo $2$ : $(-1)(-1) = 1$, $(-\zeta)(-\zeta^2) = 1$, $(1 - \zeta)(1 - \zeta^2) = 3 = 1 + 2$, et $(\zeta - \zeta^2)\,\zeta^2(1 - \zeta^2) = 3$. Si $(\alpha - \beta)\varepsilon = 1 + 2m$, on obtient $a_0 = 2\bigl(\varepsilon(u - \beta w) - m a_0\bigr)$, donc $a \in P$, puis $b_0 = 2w - a_0$ est pair et $b \in P$.

Pour l'involution, $t - 1$ n'est pas dans $P$ (son terme constant $-1$ n'est pas pair, en comparant les coordonnées sur la base $1, \zeta$), donc inversible dans l'anneau local en $a$, et $(t + 2) - (t - 1)(t + 2) = 4 - t^2 \in P^2$ : modulo $P^2$, l'image $(t + 2)/(t - 1)$ de $t$ est $t + 2$. Le nombre $2$ est fixe.
\end{proof}

\begin{remarque}
L'argument de la page~99 suppose que $G'$ respecte le scindage $V_1 \times V_2$ de l'espace tangent, $V_1$ vertical et $V_2$ horizontal, et qu'il agit trivialement sur $V_2$. L'involution de Hesse, qui provient du groupe $Q_8 \subset G'$, envoie la direction horizontale $t$ sur $t + 2$ : elle ne respecte pas le scindage, et les quatre droites non verticales de $P/P^2$ forment une seule orbite de quatre éléments au lieu d'être fixées. La multiplicité~$4$ du point et la non-régularité de $M'$ en $p = 2$ (page~95) ne sont pas en cause.
\end{remarque}

\rubrique{Non démontré ici} L'identification de la famille de Hesse au schéma $M_3$ et la formule de $c_4$, admises ; la structure de $M_3[\frac16] \cap V(c_4)$ de la page~98 ; les notes des pages~65 à~76 sur les périodes et les deux décompositions de $H^1_{\mathrm{dR}}$.
\section[Cote 100 : un point de dimension un hors d'une famille dénombrable de diviseurs]{Cote 100 : un point de dimension un hors d'une famille dénombrable de diviseurs\protect\verifie{RingTheory/Folder100}}\label{sec:100}

\rubrique{Le feuillet} La cote 100, \emph{Bonne réduction des variétés abéliennes via bonne réduction de Barsotti--Tate $T_p(A)$ (base quelconque)}, cinquante-deux pages que l'inventaire date \q{[à partir de 1967-1968]}, mêle des notes manuscrites et la copie annotée d'un tapuscrit. Pour algébriser un schéma abélien formel, les pages~30 à~38 ont besoin d'un lemme d'algèbre commutative : dans le spectre d'un anneau local noethérien complet intègre, une famille dénombrable de fermés rares laisse échapper un point $x$ avec $\dim \overline{\{x\}} = 1$ (corollaire de la page~38, \lot{100}{2}{38}). Ce détour est nécessaire parce que le critère d'algébrisation que Grothendieck avait publié, exposé au Séminaire Bourbaki en mai 1959 \cite{sb182}, suppose $H^2(X_0, \mathcal O_{X_0}) = 0$ pour la fibre spéciale $X_0$ (théorème~4), hypothèse qui exclut les variétés abéliennes de dimension au moins~$2$. La page le démontre en passant à $\Theta = V[[T_1, \ldots, T_n]]$, $V$ anneau de valuation discrète complet. Un $V$-homomorphisme $\varphi : \Theta \to V$ est déterminé par les images des $T_i$, qui sont des éléments arbitraires de l'idéal maximal $\mathfrak m$ ; son noyau est un point de dimension un. Chaque fermé rare, contenu dans un $V(f)$ avec $f \neq 0$, exclut les $\varphi$ tels que $f(\varphi(T_1), \ldots, \varphi(T_n)) = 0$, partie fermée rare de l'espace métrique complet $\mathfrak m^n$, et le théorème de Baire conclut.

On démontre ici le cas $n = 1$, celui de $\Theta = V[[T]]$, anneau de dimension~$2$. Les homomorphismes $\Theta \to V$ sont alors les $\varphi_a : T \mapsto a$, $a \in \mathfrak m$, de noyau l'idéal $(T - a)$. Dans ce cas l'argument de Baire peut être remplacé par un dénombrement : chaque série $f \neq 0$ n'exclut qu'un nombre fini de valeurs de $a$, tandis que $\mathfrak m$ n'est pas dénombrable.

\rubrique{Conventions} $V$ est un anneau de valuation discrète, complet pour la topologie $\mathfrak m$-adique, d'uniformisante $\varpi$ ; $V[[T]]$ est l'anneau des séries formelles. Dire qu'un point de dimension un, le noyau de $\varphi_a$, est hors de $V(f)$ revient à dire que $f$ n'appartient pas à l'idéal $(T - a)$.

\rubrique{Énoncés} \emph{L'idée.} Par la préparation de Weierstrass, une série non nulle est, à un inversible près, un polynôme non nul, qui n'a qu'un nombre fini de racines $a$. Une famille dénombrable de séries n'exclut donc qu'un ensemble dénombrable de valeurs, alors que la complétude rend $\mathfrak m$ non dénombrable.

\begin{encadre}
\begin{theoreme}[énoncé de l'édition, cas $n = 1$ du corollaire de la page 38\piste{100-baire-dimension-one-points}]\label{thm:100-points}
Soit $V$ un anneau de valuation discrète complet. Pour $a \in \mathfrak m$, l'anneau $V[[T]]/(T - a)$ est isomorphe à $V$. Pour toute famille dénombrable $(f_i)$ de séries non nulles de $V[[T]]$, il existe $a \in \mathfrak m$ tel qu'aucune $f_i$ n'appartienne à $(T - a)$.
\end{theoreme}
\end{encadre}

\begin{proof}
Le polynôme $T - a$ est unitaire et son terme constant $-a$ est dans $\mathfrak m$ : il est distingué au sens de Weierstrass. La division de Weierstrass identifie alors $V[[T]]/(T - a)$ à $V[T]/(T - a)$, qui est $V$ par $P \mapsto P(a)$, et un polynôme $P$ est dans l'idéal $(T - a)$ de $V[[T]]$ si et seulement si $P(a) = 0$.

Soit $f \neq 0$. Le plus petit $v$ tel que $\varpi^{v+1}$ ne divise pas tous les coefficients de $f$ existe, et $f = \varpi^v g$ où $g$ a un coefficient inversible, c'est-à-dire que l'image de $g$ dans $k[[T]]$, $k$ le corps résiduel, n'est pas nulle. Le théorème de préparation de Weierstrass écrit $g = P u$, avec $P$ polynôme distingué et $u$ inversible. Donc $f = Q u$, où $Q = \varpi^v P$ est un polynôme non nul, et $f \in (T - a)$ si et seulement si $Q(a) = 0$ : seules les racines de $Q$, en nombre fini, sont exclues.

Il reste à voir que $\mathfrak m$ n'est pas dénombrable ; comme $a \mapsto \varpi a$ est une injection de $V$ dans $\mathfrak m$, il suffit que $V$ ne le soit pas. À toute suite $\varepsilon \in \{0, 1\}^{\mathbf N}$, la complétude associe une limite $L_\varepsilon$ des sommes partielles $\sum_{i < n} \varepsilon_i \varpi^i$, congrue à la $n$-ième modulo $\varpi^n$. Si $\varepsilon$ et $\varepsilon'$ diffèrent pour la première fois en $j$, les sommes partielles d'indice $j + 1$ diffèrent de $\pm\varpi^j$, et $L_\varepsilon = L_{\varepsilon'}$ forcerait $\varpi^{j+1} \mid \varpi^j$, ce qui est impossible. L'ensemble des $a \in \mathfrak m$ exclus par l'une des $f_i$ est une réunion dénombrable d'ensembles finis, donc dénombrable, et il ne peut pas contenir~$\mathfrak m$.
\end{proof}

Le dénombrement ne remplace Baire qu'en une variable. Pour $n \geq 2$, une série non nulle exclut en général une infinité non dénombrable de points de $\mathfrak m^n$, par exemple tout l'hyperplan $T_1 = 0$ pour $f = T_1$, et il faut l'argument de la page : une série non nulle ne s'annule identiquement sur aucun ouvert de $\mathfrak m^n$. Le théorème ne suppose rien sur le corps résiduel, qui peut être fini, comme pour $V = \mathbf Z_p$ : la non-dénombrabilité de $V$ vient de la complétude seule.

\noindent Vérifié tel quel (\texttt{quotEquiv}, \texttt{exists\_poly\_mul\_unit}, \texttt{finite\_bad}, \texttt{uncountable}, \texttt{exists\_avoid}), avec le théorème de préparation de Weierstrass et l'isomorphisme $V[T]/(g) \simeq V[[T]]/(g)$ de mathlib pour un polynôme distingué~$g$.

\noindent\emph{L'idée.} La complétude donne un évitement dénombrable : $\mathfrak m$ n'est pas réunion d'une famille dénombrable de premiers distincts de $\mathfrak m$, forme explicite de l'argument de Baire. On part d'un premier minimal hors de tous les fermés ; tant que son adhérence est de dimension au moins~$2$, cet évitement et le théorème de l'idéal principal fournissent un premier strictement plus grand, encore hors des fermés, et la dimension baisse jusqu'à être au plus~$1$.

\begin{encadre}
\begin{theoreme}[Pages 36 à 38, forme corrigée par l'édition, points de dimension un\piste{100-baire-dimension-one-points}]\label{thm:100-baire}
Soit $R$ un anneau local noethérien complet, d'idéal maximal $\mathfrak m$.
\begin{enumerate}
\item (Proposition, page~36.) Dans $\operatorname{Spec} R$, une famille dénombrable de fermés dont la réunion contient tous les points $x$ tels que $\dim \overline{\{x\}} \leq 1$ a une sous-famille finie qui recouvre le spectre.
\item (Corollaire, page~38.) Si $R$ est intègre et n'est pas un corps, une famille dénombrable de fermés rares de $\operatorname{Spec} R$ laisse échapper un point $x$ tel que $\dim \overline{\{x\}} = 1$.
\end{enumerate}
\end{theoreme}
\end{encadre}
{\small La page~36 porte deux lignes superposées : le premier jet, \q{anneau local noeth. complet}, est biffé, et la ligne récrite au-dessus, \q{schéma local noeth.}, est suivie d'un mot non biffé lu \q{complet}, de lecture douteuse. Selon cette lecture, celle de la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, la page garde l'hypothèse ; la première lecture la tenait pour barrée, et l'édition disait la rétablir. Sans cette hypothèse l'énoncé est faux. Les feuillets démontrent le cas de dimension $\leq 1$ et le corollaire, par Cohen et une propriété de Baire sur les $\mathfrak m^n$ ; pour le cas général de la proposition, la page~36 s'achève sur \q{Notons qu'on est ramené aussitôt à prouver} le corollaire (\q{aussitôt} de lecture douteuse, même révision), et le passage du corollaire à la proposition n'est pas écrit. Le cas d'une variable de l'argument de la page est le théorème~\ref{thm:100-points}.\par}

Un point $x$ de $\operatorname{Spec} R$ est un idéal premier $\mathfrak p$, et $\overline{\{x\}} = V(\mathfrak p) \simeq \operatorname{Spec} R/\mathfrak p$ : la dimension de $\overline{\{x\}}$ est la longueur maximale d'une chaîne de premiers commençant en $\mathfrak p$, que Lean appelle la cohauteur de $x$ dans l'ensemble ordonné $\operatorname{Spec} R$. Elle est finie, $R$ étant local noethérien. Dans $\operatorname{Spec} R$ intègre, irréductible, un fermé est rare si et seulement s'il est propre, et c'est sous cette forme, un peu plus générale, que Lean énonce le corollaire.

\begin{lemme}[dimension de l'adhérence d'un point]\label{lem:100-adherence}
Pour tout anneau commutatif $A$ et tout point $x$ de $\operatorname{Spec} A$, la dimension topologique de $\overline{\{x\}}$, longueur maximale d'une chaîne de fermés irréductibles de cet espace, est la cohauteur de $x$ dans $\operatorname{Spec} A$, et vaut $\dim A/\mathfrak p$.
\end{lemme}
\begin{proof}
On a $\overline{\{x\}} = V(\mathfrak p)$, et l'application $\operatorname{Spec} A/\mathfrak p \to \operatorname{Spec} A$ induite par la surjection $A \to A/\mathfrak p$ est un plongement fermé d'image $V(\mathfrak p)$ : c'est un homéomorphisme sur $\overline{\{x\}}$, qui a donc la dimension de $\operatorname{Spec} A/\mathfrak p$, soit $\dim A/\mathfrak p$. Les premiers de $A/\mathfrak p$ sont, dans l'ordre, ceux de $A$ qui contiennent $\mathfrak p$, et la dimension de l'ensemble ordonné des $y \geq x$ est la cohauteur de $x$.
\end{proof}

La démonstration ne passe ni par le théorème de structure de Cohen ni par Baire sur $\mathfrak m^n$. La complétude n'intervient qu'une fois, par le lemme suivant, connu sous le nom d'évitement dénombrable des idéaux premiers (on l'attribue à Burch ; voir aussi Sharp et Vámos, 1985).

\begin{lemme}[évitement dénombrable]\label{lem:100-evitement}
Si $R$ est local noethérien complet, $\mathfrak m$ n'est pas contenu dans la réunion d'une famille dénombrable $(\mathfrak p_j)_{j \in \mathbf N}$ d'idéaux premiers distincts de $\mathfrak m$.
\end{lemme}

\begin{proof}
On construit par récurrence des $x_k \in R$ et des entiers $N_0 < N_1 < \cdots$, avec $x_0 = 0$, $N_0 = 1$, tels que $x_k \notin \mathfrak p_j + \mathfrak m^{N_k}$ pour tout $j < k$ et $x_{k+1} - x_k \in \mathfrak m^{N_k}$. Si $x_k \notin \mathfrak p_k$, on garde $x' = x_k$ ; sinon, $\mathfrak m^{N_k} \not\subset \mathfrak p_k$ puisque $\mathfrak p_k$ est premier et ne contient pas $\mathfrak m$, et l'on pose $x' = x_k + y$ avec $y \in \mathfrak m^{N_k} \setminus \mathfrak p_k$. Dans les deux cas $x' \notin \mathfrak p_k$. Le théorème d'intersection de Krull dans l'anneau local noethérien $R/\mathfrak p_k$, où $\bigcap_N \mathfrak m^N = 0$, donne un $M$ tel que $x' \notin \mathfrak p_k + \mathfrak m^M$ : les premiers sont fermés pour la topologie $\mathfrak m$-adique. On pose $x_{k+1} = x'$ et $N_{k+1} = \max(N_k + 1, M)$ ; les conditions pour $j < k$ subsistent, puisque $x_{k+1} \equiv x_k \pmod{\mathfrak m^{N_k}}$.

La suite $(x_k)$ est de Cauchy, avec $x_n - x_k \in \mathfrak m^{N_k}$ pour $n \geq k$ ; comme $R$ est complet, elle a une limite $L$, et $L - x_k \in \mathfrak m^{N_k}$ pour tout $k$. En particulier $L \in x_0 + \mathfrak m = \mathfrak m$, et si $L$ était dans $\mathfrak p_j$, alors $x_{j+1} = L - (L - x_{j+1})$ serait dans $\mathfrak p_j + \mathfrak m^{N_{j+1}}$, ce que la construction exclut. C'est l'argument de Baire, rendu explicite sur l'espace complet $\mathfrak m$.
\end{proof}

\begin{proof}[Démonstration du théorème]
Écrivons $Z_i = V(I_i)$, avec $I_i$ l'idéal des fonctions nulles sur $Z_i$ : un point $\mathfrak q$ est dans $Z_i$ si et seulement si $I_i \subset \mathfrak q$.

\emph{Montée.} Soient $\mathfrak p$ un premier ne contenant aucun $I_i$, et une chaîne $\mathfrak p \subsetneq \mathfrak a \subsetneq \mathfrak b$ de premiers (c'est dire que $\dim \overline{\{\mathfrak p\}} \geq 2$). Alors il existe un premier $\mathfrak q \supsetneq \mathfrak p$ qui ne contient aucun $I_i$. Supposons le contraire, et soit $S$ l'ensemble des premiers distincts de $\mathfrak m$ minimaux sur l'un des $\mathfrak p + I_i$ : chaque $\mathfrak p + I_i$ n'a qu'un nombre fini de premiers minimaux, et $S$ est dénombrable. Le lemme~\ref{lem:100-evitement} donne $x \in \mathfrak m$ hors de tous les premiers de $S$. Si $x \in \mathfrak p$, comme $\mathfrak a$ contient un $I_i$, un premier minimal sur $\mathfrak p + I_i$ contenu dans $\mathfrak a$ est dans $S$ et contient $x$. Si $x \notin \mathfrak p$, soit $\mathfrak q$ un premier minimal sur $\mathfrak p + (x)$. Le théorème de l'idéal principal de Krull, appliqué dans $R/\mathfrak p$, dit qu'il n'y a pas de chaîne $\mathfrak p \subsetneq \mathfrak c \subsetneq \mathfrak q$ ; en particulier $\mathfrak q \neq \mathfrak m$, à cause de la chaîne $\mathfrak p \subsetneq \mathfrak a \subsetneq \mathfrak m$. Par hypothèse $\mathfrak q$ contient un $I_i$, donc un premier $\mathfrak q'$ minimal sur $\mathfrak p + I_i$ ; $\mathfrak q' \neq \mathfrak p$ puisque $I_i \not\subset \mathfrak p$, et donc $\mathfrak q' = \mathfrak q$. Ainsi $\mathfrak q \in S$ et $x \in \mathfrak q$. Les deux cas contredisent le choix de $x$.

\emph{Proposition.} Supposons qu'aucune sous-famille finie ne recouvre le spectre. Les premiers minimaux de $R$ sont en nombre fini et tout point en spécialise un ; si chacun était dans un $Z_i$, ces $Z_i$, fermés, recouvriraient le spectre. Il existe donc un premier minimal $\mathfrak p$ hors de tous les $Z_i$. Tant que $\dim \overline{\{\mathfrak p\}} \geq 2$, la montée remplace $\mathfrak p$ par un $\mathfrak q \supsetneq \mathfrak p$ hors de tous les $Z_i$, et $\dim \overline{\{\mathfrak q\}} < \dim \overline{\{\mathfrak p\}}$. On aboutit à un point de dimension $\leq 1$ hors de la réunion des $Z_i$, contre l'hypothèse.

\emph{Corollaire.} On ajoute à la famille le fermé $\{\mathfrak m\}$. Le point générique $(0)$ n'est dans aucun $Z_i$, puisqu'un fermé qui le contient est le spectre entier, ni égal à $\mathfrak m$, puisque $R$ n'est pas un corps : aucune sous-famille finie ne recouvre le spectre. La proposition donne un point $x$ de dimension $\leq 1$ hors des $Z_i$ et distinct de $\mathfrak m$, le seul point de dimension~$0$ : $\dim \overline{\{x\}} = 1$.
\end{proof}

La complétude n'est utilisée que par le lemme~\ref{lem:100-evitement}, et c'est là qu'elle est nécessaire : pour l'anneau local de $\mathbf Q[x, y]$ à l'origine, qui n'a qu'un ensemble dénombrable d'idéaux premiers, $\mathfrak m$ est la réunion des premiers de hauteur un. Le nombre de variables $\dim S$ ou $\dim S - 1$ que la page donne à $V[[T_1, \ldots, T_n]]$ n'intervient plus.

\begingroup\raggedright
\rubrique{La preuve en Lean} Lean démontre ces énoncés dans \href{\leanblob/RingTheory/Folder100.lean}{\texttt{Folder100.\allowbreak{}lean}}, espace \texttt{Baire} : \texttt{exists\_notMem\_sup\_pow} pour la fermeture des premiers, \texttt{exists\_mem\_maximalIdeal\_forall\_notMem} et \texttt{exists\_mem\_maximalIdeal\_notMem\_of\_countable} pour le lemme~\ref{lem:100-evitement}, \texttt{not\_chain\_of\_mem\_minimalPrimes} pour le théorème de l'idéal principal au-dessus de $\mathfrak p$, \texttt{exists\_isPrime\_gt} pour la montée, \texttt{exists\_coheight\_le\_one} pour la descente sur la dimension, \texttt{exists\_finite\_subcover} et \texttt{exists\_finite\_subcover\_of\_countable} pour la proposition, \texttt{exists\_coheight\_eq\_one} pour le corollaire. La dimension de $\overline{\{x\}}$ y est la cohauteur de $x$ dans $\operatorname{Spec} R$ ; le lemme~\ref{lem:100-adherence}, qui l'identifie à la dimension topologique de l'adhérence, est \texttt{topologicalKrullDim\_closure\_singleton} (par \texttt{PrimeSpectrum.\allowbreak{}closure\_singleton}, \texttt{PrimeSpectrum.\allowbreak{}topologicalKrullDim\_eq\_ringKrullDim}, \texttt{ringKrullDim\_quotient} et \texttt{Order.\allowbreak{}coheight\_eq\_krullDim\_Ici}), et le corollaire sous sa forme littérale, avec $\dim \overline{\{x\}}$ dimension topologique, est \texttt{exists\_topologicalKrullDim\_closure\_eq\_one}. La voie de la page, par le théorème de structure de Cohen, est formalisée en toute dimension dans \href{\leanblobmain/RingTheory/Folder100Cohen.lean}{\texttt{Folder100Cohen.\allowbreak{}lean}} (\texttt{exists\_coheight\_eq\_one\_of\_cohen}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}, étiquette 032D) : $R$ est fini sur $\Lambda[[T_1, \ldots, T_d]]$, le point à valeurs dans $V$ de $V[[T_1, \ldots, T_n]]$ est donné par le théorème de Baire sur $\mathfrak m^n$, et un premier de $R$ au-dessus du point obtenu est de dimension un. L'argument de Baire de la page est démontré dans \href{\leanblobmain/RingTheory/Folder100Baire.lean}{\texttt{Folder100Baire.\allowbreak{}lean}}, sur mathlib seule : un $V$-homomorphisme $\varphi : V[[T_1, \ldots, T_n]] \to V$ tel que les $\varphi(T_i)$ soient dans $\mathfrak m$ est l'évaluation en $(\varphi(T_1), \ldots, \varphi(T_n))$, de noyau $(T_1 - a_1, \ldots, T_n - a_n)$, deux points distincts donnant deux évaluations distinctes (\texttt{eq\_eval}, \texttt{eval\_injective}, \texttt{ker\_eval}) ; l'ensemble des zéros d'une série non nulle est fermé d'intérieur vide dans $\mathfrak m^n$, muni du produit des topologies $\mathfrak m$-adiques (\texttt{isClosed\_zeroSet}, \texttt{interior\_zeroSet}) ; et, $V^n$ étant complètement métrisable, une famille dénombrable de séries non nulles a un point commun de non-annulation dans $\mathfrak m^n$ (\texttt{exists\_eval\_ne\_zero}), d'où le corollaire pour un anneau intègre entier sur $V[[T_1, \ldots, T_n]]$ (\texttt{exists\_coheight\_eq\_one\_of\_isIntegral}). L'application à l'algébrisation des schémas abéliens formels reste hors de portée.\par\endgroup

La voie de la page est ainsi vérifiée en entier pour le corollaire, Baire compris. La proposition de la page~36 et le corollaire de la page~38 en toute dimension sont démontrés ci-dessus par une autre voie (théorème~\ref{thm:100-baire}). Les autres pistes de la cote restent ouvertes :

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 2, 3 et 20, pleine fidélité et composantes connexes\piste{100-full-faithfulness-connected-components}]\nonverifie
Soient $S$ un schéma localement noethérien et $U \subset S$ un ouvert tel que toutes les caractéristiques résiduelles de $S - U$ soient égales à $p$. Le foncteur $A \mapsto (A_U, A[p^\infty], \mathrm{id})$ des schémas abéliens sur $S$ vers les triplets est pleinement fidèle dès que $U$ rencontre chaque composante connexe de $S$, sans hypothèse de normalité, de réduction ni de densité schématique.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (page 3). Le lemme d'existence de $S_v$ y renvoie à \q{Invariants 1.2}. Mathlib n'a pas les schémas abéliens ni les groupes $p$-divisibles. On se reportera aux notes de Grothendieck (\lot{100}{1}{2}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 22 à 24, descente des morphismes le long d'un épimorphisme propre\piste{100-proper-epimorphism-hom-descent}]\nonverifie
Soit $f : S' \to S$ un morphisme propre de schémas localement noethériens tel que $\mathcal O_S \to f_*\mathcal O_{S'}$ soit injectif, sans hypothèse de platitude, et soit $S'' = S' \times_S S'$. Pour tout $S$-schéma $X$ formellement non ramifié, la suite $\mathrm{Hom}_S(S, X) \to \mathrm{Hom}_S(S', X) \rightrightarrows \mathrm{Hom}_S(S'', X)$ est exacte ; le changement de base le long de $f$ est donc pleinement fidèle sur les schémas abéliens.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 22 et 24) : le lemme~1 se ramène, par l'algèbre $\mathrm{Ker}(f_*\mathcal O_{S'} \rightrightarrows h_*\mathcal O_{S''})$, au cas d'un épimorphisme fini et radiciel, le corollaire~1, dont la page~24 donne la réduction au cas local, l'image schématique et la finitude de $\mathcal O_{X,x}$ sur $\mathcal O_{S,s}$. La fin du corollaire~1 (non-ramification, Nakayama) et la radicialité de la réduction sont de l'édition, comme la représentabilité et la non-ramification du schéma des homomorphismes de schémas abéliens. Mathlib n'a pas la descente des morphismes le long d'un morphisme propre. On se reportera aux notes de Grothendieck (\lot{100}{2}{22}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 30 à 38, algébrisation par les courbes\piste{100-formal-abelian-curve-criterion}]\nonverifie
Soit $R$ un anneau local noethérien complet. Un schéma abélien formel sur $\operatorname{Spf} R$ est algébrisable si et seulement si son changement de base à $\operatorname{Spf} B'$ l'est pour tout quotient intègre $B$ de dimension un de $R$, de normalisé $B'$, ou encore s'il le devient après un morphisme propre surjectif $S' \to \operatorname{Spec} R$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 32 à 38). Mathlib n'a pas l'algébrisation des schémas formels. On se reportera aux notes de Grothendieck (\lot{100}{2}{30}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 47 à 52, prolongement vers un modèle de Néron\pisteresolue{100-neron-extension-p-divisible}]\nonverifie
Sur un trait $S$, pour tout modèle de Néron $G$ et tout groupe $p$-divisible $M$ sur $S$, tout homomorphisme $M_K \to G_K$ des fibres génériques se prolonge de façon unique en $M \to G$, le théorème de pleine fidélité de Tate pour les groupes $p$-divisibles sur $S$ étant admis.
\end{theoreme*}
\end{encadre}
{\small La conclusion repose sur le théorème de Tate, et le cas où $G_K$ est extension d'une variété abélienne par un tore est traité dans le tapuscrit des pages 47 à~50, dont l'auteur n'est pas établi ; la part des feuillets manuscrits est le lemme des pages 51 et~52. Les feuillets en esquissent une démonstration incomplète : ce lemme renvoie deux fois à \q{on sait}, et la page~52 l'applique au modèle de Néron et conclut \q{On gagne !}.\par}
\section[Cote 49 : un critère de platitude par injection dans des fibres plates]{Cote 49 : un critère de platitude par injection dans des fibres plates\protect\verifie[\leanblobmain]{AlgebraicGeometry/Folder49Flatness}}\label{sec:49}

\rubrique{Le feuillet} La cote 49, \emph{Picard des schémas abéliens : notes manuscrites}, non datée, compte neuf pages, dont une de garde. Pour un schéma abélien $A$ projectif sur une base $S$ localement noethérienne, les feuillets~2 et~3 démontrent que le dual $A^\vee = \mathrm{Pic}^0_{A/S}$ est lisse sur $S$. Sur chaque fibre, la dimension de $A^\vee_0$ est encadrée par celle de $A_0$, par l'isogénie $\varphi_L : A \to A^\vee$ d'un côté et par le théorème de Hopf sur $H^*(A_0, \mathcal O_{A_0})$ de l'autre ; il reste à passer des fibres à la famille, ce qui demande la platitude. Le feuillet~3 note pour cela que, pour tout $x' \in A^\vee_0$, il existe $x \in A_0$ au-dessus et un homomorphisme \emph{injectif} $\mathcal O_{A^\vee_0, x'} \to \mathcal O_{A_0, x}$, puis énonce un lemme (\lot{49}{1}{3}) : $\varphi : X \to Y$ un $S$-morphisme de schémas de type fini, $F$ quasi-cohérent sur $X$ et plat sur $S$, $G$ cohérent sur $Y$, et un morphisme $G \to \varphi_*F$ dont la restriction à la fibre en $s$ est injective au-dessus de $y$ ; alors $G$ est plat sur $S$ en $y$. Les hypothèses sur $F$, $G$ et le morphisme sont ajoutées entre les lignes. La clause~c) retenue se lit \q{tout élément de $G_s$ dont l'image inverse en les $x \in \varphi_s^{-1}(y)$ s'annule est nulle}, \q{nulle} écrit au-dessus de la fin de la ligne barrée \q{$G_s \to \varphi_{s*}(F_s)$ est injectif en $y$} ; c'est la lecture de la révision du 28 novembre 2026 sur le fac-similé, vérifiée sur le fac-similé par le lecteur, Michel Hua (\#35, 5 décembre 2026). La ligne barrée se lit aussi ; la lecture donne maintenant la clause retenue. Un argument ou une esquisse est écrit sur la même page ; la même révision en transcrit trois lignes, sous le lemme : \q{On applique ceci avec $\varphi : A \to A'$ et un pt générique de $A'$, $F = \mathcal O_A$, $G = \mathcal O_{A'}$. Cela prouve que $A'$ est plat sur $S$ cqfd.}, \q{générique} et \q{Cela} douteux. C'est l'application de la lecture, $X = A$, $Y = A^\vee$, $\varphi = \varphi_L$, $F = \mathcal O_A$, $G = \mathcal O_{A^\vee}$ ; le feuillet l'écrit donc, sans nommer $\varphi_L$.

La piste de l'onglet Findings relevait que la cible $\varphi_*F$ n'est pas cohérente sur $Y$ : le critère local de platitude usuel, où source et cible sont finies sur un même anneau local, ne s'applique pas tel quel, et la fiche se demandait s'il fallait supposer $\varphi$ fini ou quasi-fini aux points au-dessus de $y$. On démontre ici la forme locale du lemme, sans hypothèse de finitude sur $\varphi$.

\rubrique{Conventions} L'énoncé est local en $y$. On pose $R = \mathcal O_{S,s}$ et $B = \mathcal O_{Y,y}$, anneaux locaux noethériens, l'homomorphisme $R \to B$ étant local ; $\mathfrak m$ est l'idéal maximal de $R$. On pose $N = G_y$, $B$-module de type fini, et, pour chaque point $x$ de $X$ au-dessus de $y$, $M_x = F_x$, plat sur $R$, et $u_x : N \to (\varphi_*F)_y \to M_x$, qui est $R$-linéaire. Passer à la fibre en $s$, c'est réduire modulo $\mathfrak m$ : on lit l'injectivité de la clause~c), sous sa forme ponctuelle, comme l'injectivité de $N/\mathfrak m N \to \prod_x M_x/\mathfrak m M_x$, c'est-à-dire qu'un élément de $N$ dont toutes les images $u_x(n)$ sont dans $\mathfrak m M_x$ est dans $\mathfrak m N$.

\rubrique{Énoncés} \emph{L'idée.} Sur un anneau noethérien, un produit de modules plats reste plat : la famille se remplace par une seule cible $P = \prod_x M_x$. Le critère local de platitude dit alors qu'une application d'un module de type fini vers un module plat, injective modulo $\mathfrak m$, est injective à conoyau plat, et un sous-module à quotient plat d'un module plat est plat.

\begin{encadre}
\begin{theoreme}[D'après la page 3, forme locale\piste{49-flatness-lemma-pushforward}]\label{thm:49-local}
Soient $R \to B$ un homomorphisme local d'anneaux locaux noethériens, $\mathfrak m$ l'idéal maximal de $R$, $N$ un $B$-module de type fini, $(M_x)_{x \in I}$ une famille quelconque de $R$-modules plats et $u_x : N \to M_x$ des applications $R$-linéaires. On suppose que tout $n \in N$ tel que $u_x(n) \in \mathfrak m M_x$ pour tout $x$ appartient à $\mathfrak m N$. Alors $N$ est plat sur $R$, et $(u_x)_x : N \to \prod_x M_x$ est injective. En particulier, si $u : N \to M$ est une application $R$-linéaire vers un $R$-module plat telle que $N/\mathfrak m N \to M/\mathfrak m M$ soit injective, $N$ est plat sur $R$ et $u$ est injective.
\end{theoreme}
\end{encadre}

\begin{proof}
Un anneau noethérien est cohérent (Stacks, étiquette 05CY), et sur un anneau cohérent un produit quelconque de modules plats est plat : c'est le théorème de Chase (05CZ). Le module $P = \prod_x M_x$ est donc plat sur $R$, et l'application $u = (u_x)_x : N \to P$ est $R$-linéaire. L'application $N/\mathfrak m N \to P/\mathfrak m P$ qu'elle induit est injective : si $u(n) \in \mathfrak m P$, chaque projection $u_x(n)$ est dans $\mathfrak m M_x$, puisque la projection $P \to M_x$ envoie $\mathfrak m P$ dans $\mathfrak m M_x$, et l'hypothèse donne $n \in \mathfrak m N$.

On applique alors le critère local de platitude sous la forme de l'étiquette 00ME : pour $R \to B$ local entre anneaux locaux noethériens, $N$ un $B$-module de type fini, $P$ un $R$-module plat et $u : N \to P$ une application $R$-linéaire dont la réduction modulo $\mathfrak m$ est injective, $u$ est injective et $P/u(N)$ est plat sur $R$. Le critère ne demande pas que $P$ soit de type fini sur $B$, ni que $u$ soit $B$-linéaire. On a donc une suite exacte $0 \to N \to P \to P/u(N) \to 0$ dont les deux derniers termes sont plats sur $R$ ; le premier l'est aussi (00HM), par la suite exacte des $\mathrm{Tor}$ : $\mathrm{Tor}_2^R(P/u(N), Q) \to \mathrm{Tor}_1^R(N, Q) \to \mathrm{Tor}_1^R(P, Q)$ a ses termes extrêmes nuls pour tout $R$-module $Q$. Le cas d'une seule cible est celui d'une famille à un élément.
\end{proof}

\noindent Chase, le critère local et la platitude d'un sous-module à quotient plat viennent de la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}. Voir \texttt{flat\_of\_fibre\_injective\_pi} et \texttt{flat\_of\_fibre\_injective} dans \href{\leanblobmain/AlgebraicGeometry/Folder49Flatness.lean}{\texttt{Folder49Flatness.\allowbreak{}lean}}.

\begin{remarque}
La finitude de $\varphi$ aux points au-dessus de $y$ est superflue : la cible $\prod_x F_x$ n'est pas de type fini sur $\mathcal O_{Y,y}$, et la famille des points $x$ peut être infinie. Seule sert la finitude de la source : la réduction modulo $\mathfrak m$ ne détecte l'injectivité que par Nakayama, sur un module de type fini. Cette finitude-là est nécessaire : pour $R$ un anneau de valuation discrète de corps des fractions $K$, le $R$-module $K/R$ vérifie $\mathfrak m(K/R) = K/R$, de sorte que l'application nulle vers $M = 0$ satisfait l'hypothèse, et $K/R$, de torsion, n'est pas plat (remarque de l'édition, non formalisée). La platitude des $M_x$ l'est aussi, comme le montre $N = M = R/\mathfrak m$ avec $u = \mathrm{id}$. Les $u_x$ n'ont pas à être $B$-linéaires.
\end{remarque}

\begin{remarque}
Le cas d'une seule cible couvre exactement la ligne qui précède le lemme sur la page. Pour $N = \mathcal O_{A^\vee, x'}$ et $M = \mathcal O_{A, x}$, plat sur $\mathcal O_{S,s}$ parce que $A$ est plat sur $S$, les réductions modulo $\mathfrak m$ sont les anneaux locaux des fibres, $\mathcal O_{A^\vee_0, x'}$ et $\mathcal O_{A_0, x}$ ; l'homomorphisme injectif que la page écrit entre eux donne donc, si c'est la réduction d'un homomorphisme $\mathcal O_{A^\vee, x'} \to \mathcal O_{A, x}$ (celui que $\varphi_L$ induit), la platitude de $A^\vee$ sur $S$ en $x'$, sans passer par le faisceau $\varphi_*F$.
\end{remarque}

\begin{remarque}
La lecture dit que la clause~c) retenue dit ponctuellement ce que disait la ligne barrée. Cela vaut lorsque $\varphi$ est fermé, par exemple propre. Un germe de $(\varphi_*F)_y$ dont toutes les images dans les $F_x$, $x \in \varphi^{-1}(y)$, sont nulles est une section nulle sur un ouvert $U$ contenant $\varphi^{-1}(y)$ ; si $\varphi$ est fermé, $V = Y \setminus \varphi(X \setminus U)$ est un voisinage ouvert de $y$ avec $\varphi^{-1}(V) \subset U$, et le germe est nul. Sinon, $(\varphi_*F)_y \to \prod_x F_x$ peut ne pas être injectif (pour l'immersion ouverte $\mathbf A^1 \setminus \{0\} \to \mathbf A^1$ et $y = 0$, le produit est vide et $(\varphi_*\mathcal O_X)_0$ ne l'est pas), et l'injectivité de $G_s \to \varphi_{s*}(F_s)$ au-dessus de $y$, celle de la ligne barrée, est plus faible que la forme ponctuelle démontrée ici. Dans l'application de la lecture, $\varphi_L$ est une isogénie, finie, et les deux formes coïncident.
\end{remarque}

\begin{encadre}
\begin{theoreme*}[D'après la page 3, forme reconstituée par l'édition, critère de platitude\piste{49-flatness-lemma-pushforward}]\nonverifie
Soient $S$ localement noethérien, $\varphi : X \to Y$ un morphisme de $S$-schémas de type fini, $F$ quasi-cohérent sur $X$ et plat sur $S$, $G$ cohérent sur $Y$ et $G \to \varphi_*F$. Si $G \to \varphi_*F$ est injectif sur la fibre en $s$ aux points au-dessus de $y$, $G$ est plat sur $S$ en $y$.
\end{theoreme*}
\end{encadre}
{\small L'édition donne maintenant la clause~c) conservée, que la révision du 28 novembre 2026 lit en entier (\q{s'annule est nulle}, lecture vérifiée sur le fac-similé par le lecteur, Michel Hua, \#35, 5 décembre 2026) : c'est la forme ponctuelle de la ligne barrée, celle que démontre la forme locale. Sous la forme ponctuelle, l'énoncé se ramène au théorème~\ref{thm:49-local} une fois les germes pris ; ce passage n'est pas vérifié en Lean, et la forme barrée ne s'y ramène que si $\varphi$ est propre. On se reportera aux notes de Grothendieck (\lot{49}{1}{3}).\par}

\begin{sloppypar}
\begingroup\raggedright
\rubrique{La preuve en Lean} Lean démontre le théorème~\ref{thm:49-local} sur des modules, dans \href{\leanblobmain/AlgebraicGeometry/Folder49Flatness.lean}{\texttt{Folder49Flatness.\allowbreak{}lean}}. Le passage des faisceaux aux germes n'est pas formalisé : le germe $G_y$, les applications $G_y \to (\varphi_*F)_y \to F_x$ et l'homomorphisme local $\mathcal O_{S,s} \to \mathcal O_{Y,y}$ sont des données de l'énoncé, et non construits à partir d'un morphisme de schémas. La forme barrée de la clause~c), avec l'injectivité dans $(\varphi_{s*}F_s)_y$, n'est pas couverte quand $\varphi$ n'est pas propre ; on n'a pas décidé si le lemme vaut sous cette forme.
\end{sloppypar}\par\endgroup

\rubrique{Non démontré ici} La lissité de $A^\vee$ sur $S$ et l'encadrement $\dim A_0 \leqslant \dim A^\vee_0 \leqslant \dim H^1(A_0, \mathcal O_{A_0}) \leqslant \dim A_0$ des feuillets~2 et~3 ; l'isomorphisme $\Lambda^*(R^1f_*\mathcal O_A) \simeq R^*f_*\mathcal O_A$ et la liberté de $R^1f_*\mathcal O_A$ (feuillets~4 et~5) ; l'accouplement $\mathrm{Pic} \times A \to A^\vee$ et la description de son noyau (feuillets~6 à~9).
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 93 et 94, amplitude par la caractéristique d'Euler\pisteresolue{14-nakai-euler-characteristic-criterion}]\nonverifie
Un faisceau inversible $L$ sur un schéma projectif est ample dès que $\chi(\mathcal O_Z \otimes L^{\otimes n}) \to +\infty$ pour tout sous-schéma fermé intègre $Z$ de dimension $\geq 1$, et de même avec $\dim H^0$ à la place de $\chi$. La page attribue l'énoncé à Mumford et Nakai.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (page 94). Ses deux lemmes y sont renvoyés à une \q{lettre de Mumford}. Mathlib n'a pas la caractéristique d'Euler des faisceaux cohérents ni l'amplitude. On se reportera aux notes de Grothendieck (\lot{14}{5}{93}).\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 1 à 22, forme corrigée par l'édition, section canonique par le déterminant\piste{59-determinant-canonical-section}]\nonverifie
Soient $X/S$ propre et plat, avec $\mathrm{Pic}^0_{X/S} = B$ schéma abélien de dual $A$, et $\delta$ une section de $\mathrm{NS}_{X/S}$. Le déterminant de la cohomologie du faisceau de Poincaré donne une trivialisation canonique du $A$-torseur $\mathrm{Alb}^{\chi(\delta)}_{X/S} \times^A \mathrm{Pic}^{\varphi(\delta)}_{B/S} \times^A (\widetilde{\varphi(\delta)}_*\mathrm{Pic}^\delta_{X/S})^{(-1)}$, où $\varphi : \mathrm{NS}_{X/S} \to \mathrm{NS}_{B/S}$ est une application polynomiale de degré $n - 1$, non additive.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 1 à 4 et 16 à 19). La descente y est marquée \q{détailler}, la propriété universelle de $\mathrm{Alb}^1$ annoncée page~22 sans preuve, et l'inverse sur le torseur poussé est de l'édition. Mathlib n'a pas le déterminant de la cohomologie ni le faisceau de Poincaré. On se reportera aux notes de Grothendieck (\lot{59}{1}{1}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 39 à 48, faisceau des quasi-fonctions\piste{130-quasi-function-sheaf}]\nonverifie
Les fonctions de Weil forment un faisceau de Zariski $QF_X$, somme amalgamée du faisceau $\Phi_X$ des fonctions admissibles et de $\mathcal R^*_X$ au-dessus de $\mathcal O^*_X$, dans une suite exacte $0 \to \Phi_X \to QF_X \to \mathrm{Div}_X \to 0$. Pour $X$ quasi-projectif, tout diviseur de Cartier est le diviseur d'une quasi-fonction globale.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 41 à 48). La page s'arrête avant le cas de $\mathbf P^r$. Mathlib n'a pas les fonctions de Weil ni les diviseurs de Cartier. On se reportera aux notes de Grothendieck (\lot{130}{2}{39}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 22 à 28, déterminants des parties étales\piste{9-det-etale-tate-iso}]\nonverifie
Pour un schéma abélien $A$ ordinaire localement polarisable sur une base connexe de caractéristique~$p$, $\alpha_A = \det T_p(\tilde\varphi)_{\text{ét}}/\sqrt{\deg\tilde\varphi}$ ne dépend pas de la polarisation $\varphi$ et est un isomorphisme de réseaux $\det T_p(A)_{\text{ét}} \simeq \det T_p(A^*)_{\text{ét}}$, compatible au changement de base ; pour une isogénie $u$, on a seulement $\det T_p(u)_{\text{ét}} \cdot \det T_p(u^*)_{\text{ét}} = \deg u$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète : définitions, énoncés a) et b) et leurs arguments sont sur les pages, mais l'identité $\Delta(u)\Delta(u^*) = \deg u$ y est introduite par \q{Or par Serre on a}, nom lu avec doute et sans énoncé nommé (la page~25, qui l'attribuait à un théorème $p$-adique, est annulée), les points c) et d) sont laissés \q{à vérifier}, et les hypothèses de polarisabilité locale et de base connexe sont de l'édition.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 24 et 26, déterminant et racine du degré\piste{9-symmetric-positive-det-sqrt-degree}]\nonverifie
Pour une variété abélienne ordinaire polarisée $A$ et $u \in \mathrm{End}(A) \otimes \mathbf Q$ symétrique et positif pour l'involution de Rosati, le déterminant de $u$ sur la partie étale du module de Tate $p$-adique vaut $+\sqrt{\deg u}$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète : la page~24 ramène l'énoncé au signe, et la page~26 l'obtient par positivité, $u = v^2$ sur le cône positif, la racine $v$ y étant dite \q{hermitien}, c'est-à-dire symétrique (lecture de la révision du 4 décembre 2026 sur le fac-similé, vérifiée sur le fac-similé par le lecteur, Michel Hua, \#268, 5 décembre 2026) ; l'identité $\Delta(u)\Delta(u^*) = \deg u$ y repose sur \q{Or par Serre on a}, nom lu avec doute et sans énoncé nommé, et la restriction de l'argument de rationalité aux éléments symétriques est de l'édition. Mathlib n'a pas les variétés abéliennes ni leurs modules de Tate. On se reportera aux notes de Grothendieck (\lot{9}{2}{24}). L'argument des pages~24 et~26 est démontré dans l'encadré suivant ; l'identité $\Delta(u)\Delta(u^*) = \deg u$ y est une hypothèse, et les variétés abéliennes, l'involution de Rosati et la partie étale de $T_p$ n'y figurent pas.\par}

\begin{encadre}
\begin{enonce}[D'après les pages 24 et 26, le signe du déterminant d'un élément symétrique positif\piste{9-symmetric-positive-det-sqrt-degree}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder9SymmetricDeterminant}
Soient $M$ un monoïde muni d'une involution $x \mapsto x^*$ telle que $(xy)^* = y^*x^*$, $K$ un anneau commutatif, $\Delta : M \to K$, $u \in M$ et $d \in K$ tels que $\Delta(u)\,\Delta(u^*) = d$.
\begin{enumerate}
\item Si $u^* = u$, alors $\Delta(u)^2 = d$.
\item Si $K$ est un anneau ordonné, $\Delta$ un morphisme de monoïdes et $u = v^2$ avec $v^* = v$, alors $\Delta(u) \geq 0$ et $\Delta(u)^2 = d$ ; si $K = \mathbf R$, $\Delta(u) = \sqrt d$.
\item Toute matrice réelle symétrique positive $A$ est le carré d'une matrice symétrique, et $\det A = \sqrt{\det A \cdot \det {}^t\!A}$.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) On remplace $u^*$ par $u$ (\texttt{sq\_eq\_of\_star\_eq}). (2) $u^* = v^* v^* = v^2 = u$, d'où $\Delta(u)^2 = d$ par~(1), et $\Delta(u) = \Delta(v)^2 \geq 0$ ; dans $\mathbf R$, la racine carrée positive de $d$ est donc $\Delta(u)$ (\texttt{nonneg\_and\_sq\_eq\_of\_eq\_mul\_self}, \texttt{eq\_sqrt\_of\_eq\_mul\_self}). (3) La racine carrée de $A$ par le calcul fonctionnel continu est symétrique et de carré $A$ (\texttt{exists\_star\_eq\_mul\_self\_eq}) ; on applique~(2) au déterminant, la transposition étant l'involution (\texttt{det\_eq\_sqrt\_det\_mul\_det\_transpose}).

L'énoncé~(1) est le pas de la page~24, (2) celui de la page~26, qui règle le signe que la page~24 laisse ouvert (\q{Il faut encore exorciser le signe}), et (3) le cas modèle des matrices symétriques que la page a en vue ; le degré n'intervient que par la valeur $d$ de $\Delta(u)\Delta(u^*)$. Ne sont pas formalisés les variétés abéliennes, l'involution de Rosati, le module $T_p$ et sa partie étale, le degré et l'identité $\Delta(u)\Delta(u^*) = \deg u$, qui est une hypothèse, ni le passage de $\mathrm{End}(A) \otimes \mathbf Q$ à $\mathrm{End}(A) \otimes \mathbf R$ : la rationalité de $\Delta$ sur la partie symétrique, la multiplicativité de son prolongement et les racines carrées symétriques du cône positif ; le cas $u = ww^*$ n'est pas traité. L'énoncé encadré plus haut reste non démontré.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 23 à 29 et 33, équivalence d'Albanese\piste{14-albanese-equivalence-ring}]\nonverifie
Sur les cycles de toute codimension, posons $z \sim 0$ quand $z = Z_*(t)$ pour un cycle $Z$ sur $X \times T$, $T$ projective lisse connexe, et un $0$-cycle $t$ de degré~$0$ sur $T$ tel que $\mathrm{alb}_T(t) = 0$. Cette relation est comprise entre les équivalences rationnelle et algébrique, passe aux produits, aux images réciproques et aux images directes propres, coïncide avec l'équivalence rationnelle sur les diviseurs et avec le degré et la somme d'Albanese sur les $0$-cycles ; dans l'anneau quotient, le produit de deux classes algébriquement triviales est nul.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète : les théorèmes~1.4 et~1.6 sont démontrés (pages 28 et~29), mais la proposition~1.2~(iii) est laissée \q{à vérifier} (page~27), le~(iv) est fait \q{par l'AQT}, abréviation non reconstituée, et le corollaire~2.4 (page~33) est sans démonstration. Mathlib n'a pas les cycles algébriques ni la variété d'Albanese. On se reportera aux notes de Grothendieck (\lot{14}{2}{29}). Le calcul de la page~29 est démontré dans l'encadré suivant ; l'identification $\mathrm{Alb}(T \times T') = \mathrm{Alb}(T) \times \mathrm{Alb}(T')$ y est une hypothèse.\par}

\begin{encadre}
\begin{enonce}[D'après la page 29, le produit de deux cycles de degré nul\piste{14-albanese-equivalence-ring}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder14AlbaneseProduct}
Soient $X$, $X'$ des ensembles, $a : X \to A$ et $a' : X' \to A'$ des applications vers des groupes abéliens, et $z = \sum n_p (p)$, $z' = \sum n'_{p'} (p')$ des $0$-cycles à coefficients entiers. Le produit extérieur $z \times z' = \sum n_p n'_{p'} (p, p')$ est de degré $\deg z \cdot \deg z'$, et sa somme d'Albanese pour $(p, p') \mapsto (a(p), a'(p'))$ est $\bigl(\deg z' \cdot \sum n_p\, a(p),\ \deg z \cdot \sum n'_{p'}\, a'(p')\bigr)$. En particulier le produit de deux cycles de degré~$0$ est de somme d'Albanese nulle, et $((x) - (y)) \times ((x') - (y')) = (x, x') - (x, y') - (y, x') + (y, y')$ est de degré~$0$ et de somme d'Albanese nulle.
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} Les deux formules sont additives en $z$ et en $z'$ ; sur les cycles $n(p)$ et $n'(p')$ elles se réduisent à $nn'\,(a(p), a'(p')) = (n' \cdot n\,a(p),\ n \cdot n'\,a'(p'))$ (\texttt{deg\_extProd}, \texttt{albSum\_extProd}). Des degrés nuls annulent les deux composantes (\texttt{albSum\_extProd\_eq\_zero}), et le développement du produit est la biadditivité (\texttt{extProd\_sub\_single}, \texttt{deg\_extProd\_sub\_single}, \texttt{albSum\_extProd\_sub\_single}).

C'est le calcul par lequel le théorème~1.6 de la page~29 annule le produit de deux classes algébriquement triviales. L'identification $\mathrm{Alb}(T \times T') = \mathrm{Alb}(T) \times \mathrm{Alb}(T')$ est une hypothèse, inscrite dans l'application d'Albanese $(p, p') \mapsto (a(p), a'(p'))$ du produit. Ne sont pas formalisés les variétés, les cycles de codimension positive, les correspondances et leur composition, l'anneau quotient, la variété et l'application d'Albanese, ni le reste des pages~23 à~29 et~33. Le théorème encadré plus haut reste non démontré.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 9 et 10, Riemann--Roch et transformation de Fourier sur une base\pisteresolue{47-chow-fourier-todd-over-base}]\nonverifie
Sur une base $S$, Grothendieck--Riemann--Roch pour $m_A$ et $\mathrm{pr}_2$ donne $\mathrm{ch}(x * y) = (\mathrm{ch}\,x * \mathrm{ch}\,y)\cdot\mathrm{Todd}(t_A)$ sur un schéma abélien $A$ et, pour $\Psi_D = \mathrm{pr}_{2*}(\mathrm{pr}_1^*(-)\cdot\exp D)$, $\Psi_D(a * b) = \Psi_D(a)\,\Psi_D(b)$ sans correction ; la formule qui échange cup-produit et produit de Pontrjagin prend un facteur venu de~$S$.
\end{theoreme*}
\end{encadre}
{\small La page~9 affirme $(\ast)$ par Riemann--Roch (\q{On vérifie}) sans le calcul, et la page~10 dérive la seconde formule avec le seul facteur $\mathrm{Todd}(t_A)$. Comme la seconde application de $(\ast)$ se fait sur $B$, l'édition corrige ce facteur en $\mathrm{Todd}(t_A)\,\mathrm{Todd}(t_B)\,\mathrm{ch}(\omega_A)$ : c'est le facteur venu de $S$ de l'encadré. Le théorème de Riemann--Roch de Grothendieck, appliqué ici à $m_A$ et à $\mathrm{pr}_2$, n'est vérifié en Lean nulle part dans l'annexe ; la partie \q{K-théorie, classes de Chern et Riemann--Roch} (section~\ref{sec:2}) n'en contrôle que quelques calculs. Les pages~3 à~7 qui précèdent établissent l'inversion de Fourier relative, $\Phi_{{}^sL} \circ \Phi_L \simeq s_A^*(-) \otimes \tau_A[-n]$ sur les complexes parfaits, $\tau_A$ le déterminant de l'algèbre de Lie de $A$ : c'est le théorème~1.1 de Mukai (1987) \cite{mukai1987}, pour un schéma abélien sur une base quelconque, avec la torsion par le dual du fibré canonique relatif. Deninger et Murre (1991) \cite{deningermurre1991} étudient la transformation de Fourier sur l'anneau de Chow rationnel d'un schéma abélien ; la comparaison de leurs formules avec le facteur corrigé n'a pas été faite.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 16, 17 et 20, bonne réduction de l'Albanese\pisteresolue{51-albanese-good-reduction-codim-two}]\nonverifie
Si $X$ est projectif et plat sur un anneau de valuation discrète $V$, à fibres lisses hors d'un fermé de codimension $\geq 2$, de fibre générique géométriquement intègre et normale, $\mathrm{Alb}(X_K)$ et $(\mathrm{Pic}^0_{X_K})_{\mathrm{red}}$ ont bonne réduction.
\end{theoreme*}
\end{encadre}
{\small L'hypothèse que la fibre générique est normale est de l'édition. Les feuillets en esquissent une démonstration incomplète : une courbe $C$ lisse sur $V$ qui engendre la variété abélienne, puis Koizumi--Shimura ; l'existence de $C$ et le fait qu'elle engendre sont affirmés (\q{on sait}) sans démonstration.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 98 et 99, section hyperplane générique\piste{57-generic-hyperplane-h1-injective}]\nonverifie
Soient $X \subset \mathbf P^r$ normal intègre de dimension $\geq 2$ sur un corps algébriquement clos et $Y_{\bar K}$ sa section hyperplane générique sur la clôture algébrique de $k(t_1, \ldots, t_r)$. Alors $H^1(X, G) \to H^1(Y_{\bar K}, G)$ est injectif pour $G = \mathbf G_a$ et pour $G$ fini commutatif, $\mu_p$ et $\alpha_p$ compris ; le noyau de $\mathrm{Pic}^\tau_{X_{\bar K}} \to \mathrm{Pic}^\tau_{Y_{\bar K}}$ est un $p$-groupe unipotent fini.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète : la page~98 ramène le théorème aux corollaires 1 à~4, et la page~99 plonge $H^1(X, \alpha_p)$ et $\mathrm{Pic}(X)[p]$ dans $H^0(X, \tilde\Omega^1)$ par Cartier ; l'injectivité de la restriction sur $H^0(\tilde\Omega^1)$, dite \q{presque triviale}, n'est pas faite, et le corollaire~1 n'est pas achevé : la page~98 le tire, en caractéristique $p > 0$, des corollaires 2 et~3, et renvoie la caractéristique~$0$ à un argument de spécialisation qui n'est pas écrit (\q{En car.\ $p = 0$}, lecture de la révision du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, où l'on lisait \q{$p > 0$}). La même révision lit la description de $G$ \q{affine sans composantes $\mathbf G_m$}, et non plus \q{sans composantes conn.}, lecture vérifiée sur le fac-similé par le lecteur, Michel Hua (\#35, 5 décembre 2026).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 226 à 228 et 247 à 271, Picard analytique et complété\piste{57-analytic-pic-completion-criterion}]\nonverifie
Soient $f : X \to Y$ un morphisme propre d'espaces analytiques complexes et $y \in Y$. L'application $(R^1f_*\mathcal O^*_X)_y \to \varprojlim \mathrm{Pic}(X_n)$ est un isomorphisme si et seulement si $(R^1f_*\mathcal O_X)_y$ est de longueur finie ; le système $(\mathrm{Pic}(X_n))$ est de Mittag-Leffler ; $X$ est projectif au voisinage de $y$ si et seulement si tous les $X_n$ sont projectifs.
\end{theoreme*}
\end{encadre}
\begin{demopage}[pages 226 à 228 et 247 à 261]
La lettre à Hironaka du 6~juillet 1962 (pp.~226--228) énonce le théorème et en annonce la démonstration par les théorèmes de Grauert et la suite exponentielle ; le brouillon la donne. Par Grauert (lemme~1.3), $(H^i(X_n, \mathcal O_{X_n}))_n$ est de Mittag-Leffler, de limite $(R^if_*\mathcal O_X)^\wedge_y$ ; la suite exponentielle, où $H^i(X_n, \mathbf Z) = H^i(X_0, \mathbf Z)$ est de type fini, en tire la même condition pour $(H^i(X_n, \mathcal O^*_{X_n}))_n$ et une suite exacte (proposition~1.5). Le lemme des cinq, qui compare celle-ci à la suite des tiges, rend la flèche de $(R^if_*\mathcal O^*_X)_y$ vers la limite injective, et bijective si et seulement si $(R^if_*\mathcal O_X)_y$ est de longueur finie : c'est le théorème pour $i = 1$ (remarque~1.7, et corollaire~1.8 pour la projectivité).
\end{demopage}

\begin{encadre}
\begin{exemple*}[Grothendieck, pages 11 à 13, torseur de Picard en dimension 2\piste{59-surface-even-chi-torsor}]\nonverifie
Pour un schéma abélien $A/S$ de dimension relative~$2$ et une section $\delta$ de $\mathrm{NS}_{A/S}$ avec $\chi(\delta)$ pair, le torseur $\mathrm{Pic}^\delta_{A/S}$ sous le dual est trivial.
\end{exemple*}
\end{encadre}
{\small La page le tire d'un calcul, avant d'en venir à l'exemple $n = 2$ (\q{Exemple}, page~13). Les feuillets en esquissent une démonstration incomplète : la page~13 déduit la trivialité des puissances $\chi^{n-2}(\chi - 1)$ et $2\chi^{n-2}$ du torseur, puis celle de la puissance $\chi^{n-2}$ si $\chi$ est pair, formule nette qui donne l'énoncé pour $n = 2$. Sa dernière ligne, l'exemple $n = 2$, serrée contre le bord, écrit dans cet ordre \q{$\mathrm{Pic}^\delta$ trivial et $(\mathrm{Pic}^\delta_{B/S})^{\otimes 2}$ trivial, si $\chi(\delta)$ pair}, ordre que le lecteur, Michel Hua, a vérifié sur le fac-similé (\#35, 5 décembre 2026) ; le carré y peut remplacer le petit \q{$\mathrm{Pic}^\delta$ trivial}, que barre un trait, et la ligne ne dit alors que la trivialité du carré ; \q{si $n = 2$} y est net ; les compatibilités des trivialisations que les marges demandent ne sont pas démontrées. Mathlib n'a pas les schémas abéliens ni leurs torseurs de Picard. On se reportera aux notes de Grothendieck (\lot{59}{1}{13}). L'arithmétique de la page~13 est démontrée dans l'encadré suivant ; les identités entre les classes y sont des hypothèses.\par}

\begin{encadre}
\begin{enonce}[D'après la page 13, l'arithmétique du torseur de Picard\piste{59-surface-even-chi-torsor}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder59SurfaceTorsor}
Soient $G$, $G'$ des groupes abéliens, $\chi \in \mathbf Z$, $n \geq 2$ et $c \in G$.
\begin{enumerate}
\item Si $\chi^{n-2}(\chi - 1)\,c = 0$ et $2\chi^{n-2}c = 0$, alors $\chi^{n-2}\,\mathrm{pgcd}(\chi - 1, 2)\,c = 0$ ; si $\chi$ est pair, $\chi^{n-2}c = 0$, et $c = 0$ pour $n = 2$.
\item Soient $f' : G \to G'$ et $f'' : G' \to G$ des homomorphismes tels que $f'' \circ f' = \chi^{n-1}$, et $c' = f'(c)$, $c'' = f''(c')$ avec $c'' = \chi^{n-2}c$. Alors $\chi^{n-2}(\chi - 1)\,c = 0$ ; pour $n = 2$, si $2c = 0$ et si $\chi$ est pair, $c = 0$.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) Par Bézout, $\mathrm{pgcd}(\chi - 1, 2) = u(\chi - 1) + 2v$, et $\chi^{n-2}\,\mathrm{pgcd}(\chi - 1, 2)\,c$ est la combinaison $u\,\chi^{n-2}(\chi - 1)c + v\,2\chi^{n-2}c$ (\texttt{zsmul\_eq\_zero\_of\_gcd}) ; pour $\chi$ pair, $\chi - 1$ est impair et le pgcd vaut~$1$ (\texttt{pow\_zsmul\_eq\_zero\_of\_even}, \texttt{eq\_zero\_of\_even}). (2) $\chi^{n-2}(\chi - 1)c = \chi^{n-1}c - \chi^{n-2}c = f''(f'(c)) - c'' = 0$, ce qui demande $n \geq 2$ (\texttt{zsmul\_sub\_one\_eq\_zero\_of\_comp}) ; pour $n = 2$ on conclut par~(1) (\texttt{eq\_zero\_of\_comp\_of\_even}).

$G$ et $G'$ tiennent lieu de $H^1(S, B)$ et $H^1(S, A)$, $f'$ et $f''$ des applications induites par $\tilde\delta'$ et $\tilde\delta''$, et $c$, $c'$, $c''$ des classes de $\mathrm{Pic}^\delta_{A/S}$, $\mathrm{Pic}^{\delta'}_{B/S}$ et $\mathrm{Pic}^{\delta''}_{A/S}$. L'arithmétique de la page~13 tombe juste pour $n \geq 2$. Ne sont pas formalisés les schémas abéliens, leurs duaux, $\mathrm{NS}$, $\mathrm{Pic}^\delta$, $\chi(\delta)$, $H^1(S, -)$ et sa fonctorialité ; l'isomorphisme $(\ast)$, les identités $\delta'' = \chi(\delta)^{n-2}\delta$ et $\tilde\delta''\tilde\delta' = \chi(\delta)^{n-1}$ et la nullité de $2\chi(\delta)^{n-2}c$ sont des hypothèses. L'exemple encadré plus haut reste non démontré.\par}

\begin{encadre}
\begin{conjecture*}[Grothendieck, pages 7 et 8, intégralité sur une variété abélienne\piste{47-dual-polarisation-divisibility}]
Sur une variété abélienne, pour un fibré en droites $L$ de classe de Néron--Severi $\delta$ avec $\chi = \chi(\delta) \neq 0$ et $\delta'$ la classe déterminée par $\det \Phi_L(L)$, les classes $\binom{\chi}{k}\delta'^k/\chi^m$ sont entières, comme conséquences de $c(\Phi_L(\mathrm{cl}\,L)) = (1 - D'/\chi)^\chi$.
\end{conjecture*}
\end{encadre}
{\small La lecture prend $m = k$, que la ligne du caractère de Chern de la page impose, et en donne une démonstration sur un corps algébriquement clos par l'image réciproque le long de l'isogénie $\varphi_L$, injective sur l'anneau de Chow rationnel ; la page écrit $m = k - 1$, d'accord avec son propre développement de la classe de Chern totale, ce qui donne un énoncé plus faible, vrai si celui de la lecture l'est. C'est la lecture de la révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur : le facteur $\chi$ du numérateur est biffé ; la première transcription le gardait et lisait $m = k - 2$. Cette démonstration est de l'édition et n'est pas vérifiée en Lean ; l'argument surchargé de $\varphi_L$ reste à relire sur le fac-similé. Mathlib n'a pas les classes de Chern sur les variétés abéliennes. On se reportera aux notes de Grothendieck (\lot{47}{1}{7}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 42 à 49, rigidité des sous-groupes\piste{57-rigid-subgroups-one-fibre}]\nonverifie
Soient $S$ localement noethérien connexe et $G$ un schéma en groupes commutatif de type fini sur $S$. Deux sous-schémas en groupes fermés \q{rigides} de $G$, c'est-à-dire commutatifs, plats, et dont chaque fibre géométrique est l'adhérence schématique de sa torsion d'ordre premier à la caractéristique résiduelle, qui coïncident sur une fibre, sont égaux.
\end{theoreme*}
\end{encadre}
{\small Dans la définition de la page~42, \q{plat} est biffé et remplacé par un mot que la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, lit avec doute \q{simple}, le mot d'alors pour \q{lisse} ; l'énoncé garde \q{plats}. Sur la page~45, le mot ajouté après \q{schéma en groupes} est lu \q{comm.}, avec doute, par la révision du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; la piste et l'énoncé ci-dessus prennent $G$ commutatif, hypothèse sans laquelle il tombe (dans $\mathrm{GL}_2$ sur la droite affine, le tore diagonal et son conjugué par $\bigl(\begin{smallmatrix} 1 & t \\ 0 & 1 \end{smallmatrix}\bigr)$ sont rigides, égaux en $t = 0$ et distincts ailleurs). Mathlib n'a pas les schémas en groupes sur une base noethérienne. On se reportera aux notes de Grothendieck (\lot{57}{3}{42}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 3 à 5, symbole local de Néron\pisteresolue{130-neron-symbol-component-correction}]\nonverifie
Pour une variété abélienne $A$ sur le corps des fractions $K$ d'un anneau de valuation discrète, le symbole local de Néron $(X, a)_v$ est la somme d'un nombre d'intersection $i(\bar X, \bar a)$ sur le modèle de Néron et d'une correction $v(X, a)$ caractérisée par quatre axiomes (bilinéarité, invariance par translation, normalisation par la partie verticale de $\mathrm{div}\,\bar f$, bornitude), avec $m\,v(X, a) \in \mathbf Z$ pour $m$ l'ordre du groupe des composantes ; d'où un accouplement $A^\vee(K) \times A(K) \to \mathbf Z/m\mathbf Z$.
\end{theoreme*}
\end{encadre}
{\small Mathlib n'a pas les modèles de Néron ni les symboles locaux. On se reportera aux notes de Grothendieck (\lot{130}{1}{3}).\par}

\part{Catégories tensorielles et dualité tannakienne}
\section[Cote 155 : le produit de Takeuchi comme quotient d'un idéalisateur]{Cote 155 : le produit de Takeuchi comme quotient d'un idéalisateur\protect\verifie{RingTheory/Folder155}}\label{sec:155}

\rubrique{Le feuillet} La cote 155 porte sur les catégories tannakiennes dont le foncteur fibre n'existe que sur une extension $k'$ du corps de base $k$. La page~1 traduit une telle catégorie en une algèbre $A$ sur laquelle $k'$ agit de deux façons, et demande que la comultiplication de $A$ soit un morphisme d'anneaux (\lot{155}{1}{1}). Elle l'écrit d'abord à valeurs dans $A \mathbin{\hat\otimes}_{k'} A$, puis se corrige : les valeurs sont dans $\tilde{\mathcal J}/\mathcal J$, où $J = \mathrm{Ker}(k' \otimes_k k' \to k')$, $\mathcal J = J \cdot (A \mathbin{\hat\otimes}_k A)$ et $\tilde{\mathcal J} = \{\lambda \mid \lambda\mathcal J \subset \mathcal J\}$.

La correction est nécessaire : quand $k'$ n'est pas central dans $A$, le produit $(a \otimes b)(c \otimes d) = ac \otimes bd$ n'est pas bien défini sur $A \otimes_{k'} A$ : on peut faire passer un scalaire d'un facteur à l'autre avant de multiplier, et le résultat change. Le quotient $(A \otimes_k A)/\mathcal J$ est seulement un groupe abélien. On garde les éléments $\lambda$ qui préservent $\mathcal J$ par multiplication à gauche ; sur eux, le produit passe au quotient.

\rubrique{Contexte} La lecture reconnaît là le produit de Takeuchi $A \times_{k'} A$, formé des $\sum a_i \otimes b_i$ tels que $\sum a_i x \otimes b_i = \sum a_i \otimes b_i x$ pour tout $x \in k'$. La piste note que la littérature lue ne présente pas ce produit comme un quotient d'idéalisateur.

\rubrique{Conventions} On travaille sans complétion. $k$ est un anneau commutatif, $K$ une $k$-algèbre commutative (le $k'$ de la page), $A$ un anneau muni d'un morphisme de $k$-algèbres $\iota : K \to A$ dont l'image n'est pas supposée centrale, et $A$ est un $K$-module par $x \cdot a = \iota(x)a$. Pour un sous-groupe $L$ d'un anneau $S$, on note $\mathbb I(L) = \{\lambda \in S \mid \lambda L \subset L\}$ son idéalisateur.

\rubrique{Énoncés}

\begin{enonce}[Énoncé de l'édition, l'idéalisateur]
Si $L$ est un idéal à droite de $S$, $\mathbb I(L)$ est un sous-anneau de $S$ qui contient $L$, $L$ y est un idéal bilatère, et $\mathbb I(L)/L$ est un anneau. C'est le plus grand sous-anneau de $S$ où $L$ est un idéal bilatère.
\end{enonce}

\begingroup\raggedright
\noindent Voir \texttt{idealiser}, \texttt{ringCon} et \texttt{le\_idealiser\_of}. La seule vérification est $ac - bd = a(c - d) + (a - b)d \in L$ pour $a, b \in \mathbb I(L)$, $a - b$ et $c - d$ dans $L$.\par\endgroup

\noindent\emph{L'idée.} Les éléments $\iota(x) \otimes 1 - 1 \otimes \iota(x)$ font passer un scalaire d'un facteur à l'autre ; le quotient de $A \otimes_k A$ par l'idéal à droite qu'ils engendrent est donc $A \otimes_K A$. Un élément $\lambda$ préserve cet idéal quand $\lambda$, multiplié à droite par chacun d'eux, y retombe ; dans $A \otimes_K A$, cela dit qu'un scalaire placé à droite du premier facteur ou à droite du second donne le même résultat, et c'est la condition de Takeuchi.

\begin{encadre}
\begin{theoreme}[D'après la page 1, sans complétion\pisteresolue{155-takeuchi-idealiser}]
Soit $S = A \otimes_k A$ et $\mathcal J$ l'idéal à droite engendré par les $\iota(x) \otimes 1 - 1 \otimes \iota(x)$, $x \in K$ ; c'est $J \cdot S$, pour $J$ le noyau de la multiplication $K \otimes_k K \to K$. L'application $a \otimes b \mapsto a \otimes b$ de $S$ vers $A \otimes_K A$ est surjective, de noyau $\mathcal J$. Un élément $\lambda$ de $S$ est dans $\tilde{\mathcal J}$ si et seulement si son image $\sum a_i \otimes b_i$ vérifie $\sum a_i\iota(x) \otimes b_i = \sum a_i \otimes b_i\iota(x)$ dans $A \otimes_K A$ pour tout $x \in K$. Ainsi $\tilde{\mathcal J}/\mathcal J$ s'identifie au produit de Takeuchi $A \times_K A$.
\end{theoreme}
\end{encadre}

\begin{proof}
Comme $J$ est engendré par les $x \otimes 1 - 1 \otimes x$ et que l'image de $K \otimes_k K$ dans $S$ est commutative, $J \cdot S$ est l'idéal à droite engendré par les $g_x = \iota(x) \otimes 1 - 1 \otimes \iota(x)$. L'application $a \otimes b \mapsto [a \otimes b]$ de $A \otimes_K A$ vers $S/\mathcal J$ est bien définie, car $\iota(x)a \otimes b - a \otimes \iota(x)b = g_x(a \otimes b)$ ; elle est inverse de la projection, d'où le noyau. Enfin $\lambda \in \tilde{\mathcal J}$ équivaut à $\lambda g_x \in \mathcal J$ pour tout $x$, puisque $\mathcal J$ est engendré à droite par les $g_x$, et l'image de $\lambda g_x$ dans $A \otimes_K A$ est $\sum a_i\iota(x) \otimes b_i - \sum a_i \otimes b_i\iota(x)$.
\end{proof}

\rubrique{La preuve en Lean} La présentation de la page est donc juste dans ce cadre. La preuve n'utilise pas l'isomorphisme $\mathbb I(L)/L \simeq \mathrm{End}_S(S/L)$ que la piste invoquait. Lean ne vérifie ni le cas des produits tensoriels complétés de pro-objets, que mathlib n'a pas, ni la comultiplication elle-même.
\section[IHÉS 2ILL5 : objets \q{sereins} et objets dualisables]{IHÉS 2ILL5 : objets \q{sereins} et objets dualisables\protect\verifie[\leanblobmain]{CategoryTheory/Ihes2ILL5}}\label{sec:ihes-2ill5}

\rubrique{Le feuillet} Comme les sections~\ref{sec:ihes-sga6-1-5} et~\ref{sec:ihes-sga6-2-3}, cette section porte sur une pièce du fonds Grothendieck--Illusie de l'IHÉS, \texttt{2ILL5} (\href{https://repo-archives.ihes.fr/FONDS_GROTHENDIECK_ILLUSIE/}{vue~2}). C'est un manuscrit au crayon de dix pages, sans date, intitulé \q{Motifs} : le plan d'une théorie des systèmes de coefficients comme cadre des motifs, avec une liste de conjectures. Il n'a pas de pendant dans le fonds de Montpellier, et aucune lecture modernisée n'en a été faite : seul l'énoncé de la définition des pages~2 et~3 est repris ici.

\rubrique{Contexte} \emph{L'idée.} Dans une catégorie tensorielle, un objet $F$ a un dual faible, le hom interne $F^\vee = \underline{\mathrm{Hom}}(F, \mathbf 1)$, et une flèche canonique $F^\vee \otimes F \to \underline{\mathrm{End}}(F)$. Pour les espaces vectoriels, c'est la flèche $V^* \otimes V \to \mathrm{End}(V)$, $\varphi \otimes v \mapsto (w \mapsto \varphi(w)\,v)$, qui est un isomorphisme exactement quand $V$ est de dimension finie. Les pages~2--3 appellent \q{serein} un objet $F$ tel que $F^\vee \otimes F \simeq \underline{\mathrm{End}}(F)$. C'est la caractérisation usuelle des objets \emph{dualisables} : ceux qui ont un dual $Y$, avec une coévaluation $\eta : \mathbf 1 \to Y \otimes F$ et une évaluation $\varepsilon : F \otimes Y \to \mathbf 1$ qui vérifient les deux identités triangulaires (Dold--Puppe \cite{doldpuppe1980}, Lewis--May--Steinberger \cite{lms1986}, III.1.3).

\rubrique{Énoncés}

\begin{encadre}
\begin{enonce}[Manuscrit, pp.~2--3\pisteresolue{2ILL5-p2-serein-dualizable}]
Soient $\mathcal C$ une catégorie monoïdale et $F$ un objet qui a un hom interne. Posons $F^\vee = \underline{\mathrm{Hom}}(F, \mathbf 1)$, notons $\mathrm{ev} : F \otimes F^\vee \to \mathbf 1$ l'évaluation, et $\nu_X : F^\vee \otimes X \to \underline{\mathrm{Hom}}(F, X)$ la transposée de $\mathrm{ev} \otimes X$. Alors $F$ a un dual si et seulement si $\nu_F : F^\vee \otimes F \to \underline{\mathrm{End}}(F)$ est un isomorphisme. Dans ce cas tous les $\nu_X$ sont des isomorphismes, et $F^\vee$ est lui-même le dual de $F$, d'évaluation $\mathrm{ev}$.
\end{enonce}
\end{encadre}

\begin{proof}
Si $F$ a un dual $Y$, la flèche $Y \otimes X \to \underline{\mathrm{Hom}}(F, X)$ transposée de $\varepsilon \otimes X$ est inversible : son inverse est la transposée de $\underline{\mathrm{Hom}}(F,X) \to Y \otimes F \otimes \underline{\mathrm{Hom}}(F,X) \to Y \otimes X$, faite de $\eta$ et de l'évaluation, et les identités triangulaires donnent les deux composées. Pour $X = \mathbf 1$, elle identifie $Y$ à $F^\vee$ en envoyant $\varepsilon$ sur $\mathrm{ev}$, et $\nu_X$ s'en déduit. Réciproquement, si $\nu_F$ est inversible, on pose $\eta : \mathbf 1 \to \underline{\mathrm{End}}(F) \xrightarrow{\nu_F^{-1}} F^\vee \otimes F$, l'identité suivie de $\nu_F^{-1}$. La première identité triangulaire, pour $F$, est la définition même de $\nu_F$. La seconde, pour $F^\vee$, est le seul point non formel : on la ramène à la première en comparant les transposées, par la propriété universelle de $F^\vee$.
\end{proof}

\noindent Aucune tresse n'est nécessaire. Dans une catégorie tressée, un dual à gauche est aussi un dual à droite, de sorte que \q{serein}, dualisable à gauche et dualisable à droite y coïncident. L'énoncé lit le \q{$\simeq$} de la page comme \q{la flèche canonique est un isomorphisme} : un isomorphisme abstrait $F^\vee \otimes F \simeq \underline{\mathrm{End}}(F)$ serait en général plus faible, et la page ne dit pas lequel est visé.

\rubrique{La preuve en Lean} La catégorie est monoïdale au sens de mathlib, et $F$ est fermé (\texttt{Closed F}) ; \texttt{MonoidalClosed C} n'est pas supposé. Avec la convention de mathlib, \texttt{tensorLeft F}~$\dashv$~\texttt{ihom F}, le dual interne $F^\vee$ est un dual \emph{à gauche}, et un dual est un \texttt{ExactPairing Y F}. Les objets sont \texttt{dual}, \texttt{ev}, \texttt{canonicalMap} et \texttt{endMap}, pour $F^\vee$, $\mathrm{ev}$, $\nu_X$ et $\nu_F$. L'équivalence encadrée est \texttt{exists\_exactPairing\_iff\_isIso\_endMap}, et \texttt{nonempty\_hasLeftDual\_iff\_isIso\_endMap} sous la forme \texttt{HasLeftDual} ; \texttt{isIso\_endMap\_iff\_forall} dit que tous les $\nu_X$ sont alors inversibles, et \texttt{isIso\_canonicalMap\_of\_exactPairing} donne le sens direct pour un dual quelconque, avec \texttt{whiskerLeft\_comparison\_ev} pour l'identification de $Y$ à $F^\vee$. Le dual construit est \texttt{exactPairingOfIsIso}, à partir de \texttt{triangle\_one} et \texttt{triangle\_two}. Le cas tressé est \texttt{exists\_exactPairing\_right\_iff\_isIso\_endMap}. Un exemple vérifie que tout espace vectoriel de dimension finie sur un corps (\texttt{FGModuleCat K}) est serein. Les noms sont ceux de \href{\leanblobmain/CategoryTheory/Ihes2ILL5.lean}{\texttt{Ihes2ILL5.\allowbreak{}lean}}.

\rubrique{Non démontré ici} Que le \q{$\simeq$} des pages~2--3 désigne la flèche canonique ; les modules libres de type fini sur un anneau commutatif quelconque, l'exemple ne portant que sur les espaces vectoriels ; et le reste du manuscrit.

\part{Algèbre commutative}
\lettres{Ces cotes sont contemporaines de la rédaction d'EGA avec Dieudonné. Le 29 septembre 1965, il lui envoie le plan des paragraphes 20 à 27 du chapitre IV (\lot{25}{7}{134}). Le 27 août 1967, il lui envoie un contre-exemple à EGA I 10.10.5 sans hypothèse noethérienne ; Dieudonné répond le 11 septembre qu'il n'est pas convaincu pour les modules de présentation finie (\lot{37}{5}{92}, \lot{37}{5}{95}). La cote 22 est elle-même un tapuscrit de travail pour EGA IV.}
\section[Cote 21 : injectifs de $I$-torsion, critère ponctuel pour un champ]{Cote 21 : injectifs de $I$-torsion, critère ponctuel pour un champ\protect\verifie{RingTheory/Folder21}}\label{sec:21}

\rubrique{Le feuillet} La cote 21, \emph{[Chapitre] 0 III : tapuscrit et copies de tapuscrit annotés (s.d.), notes manuscrites (s.d.)}, datée par l'inventaire \q{[vers 1960-1967]}, s'ouvre sur un tapuscrit corrigé à la main. Pour un anneau noethérien $A$ et un idéal $I$, il étudie les foncteurs contravariants sur la catégorie $\underline{C}$ des $A$-modules de type fini annulés par une puissance de $I$, et les représente par des modules $H$ dont tout élément est annulé par une puissance de $I$ (2.9 à 2.14). La proposition~2.15, énoncée page~11, caractérise ceux de ces modules qui sont injectifs. Sa démonstration, page~13, invoque le critère de Baer sous le nom de \q{Tohoku}. Pour l'étape décisive, elle écrit \q{En vertu de \emph{Krull}, $I^n N$ contient une intersection $N \cap I^m N$}, avec $N$ là où la ligne suivante et l'argument demandent $M$ (\lot{21}{1}{13}). Le corollaire~2.16 suit, puis une ligne biffée à la machine : \q{Si on rejette tout ce numéro (comme il me semble raisonnable)}.

\rubrique{Conventions} On explicite deux notions que la lecture prend dans les numéros précédents.

\begin{definition}
Un $A$-module $H$ est \emph{de $I$-torsion} si tout élément de $H$ est annulé par une puissance de $I$. Le foncteur $\operatorname{Hom}(-, H)$ est \emph{exact à droite sur $\underline{C}$} si, pour tout $M \in \underline{C}$ et tout sous-module $N \subseteq M$, tout homomorphisme $N \to H$ se prolonge en un homomorphisme $M \to H$. Pour un $A$-module $K$, on note $H^0_I(K)$ le sous-module des éléments de $K$ annulés par une puissance de $I$.
\end{definition}

\rubrique{Énoncés}
\begin{enonce}[Proposition 2.15\lie{4}]
Soient $A$ un anneau noethérien, $I$ un idéal de $A$ et $H$ un $A$-module de $I$-torsion. Pour que $H$ soit un $A$-module injectif, il faut et il suffit que le foncteur $T_H(M) = \operatorname{Hom}(M, H)$ sur la catégorie $\underline{C}$ des $A$-modules de type fini annulés par une puissance de $I$ soit exact à droite, donc exact.
\end{enonce}

\begin{enonce}[Corollaire 2.16]
Soit $K$ un $A$-module. Si $K$ est injectif, $H^0_I(K)$ l'est aussi.
\end{enonce}
\generalpool{CommutativeAlgebraToolkit}{PrimaryComponentInjective}

\begin{lemme}\label{lem:21-puissance}
Soient $H$ un module de $I$-torsion, $M$ un module de type fini et $g : M \to H$ un homomorphisme. Il existe $n$ tel que $a\,g(x) = 0$ pour tout $a \in I^n$ et tout $x \in M$.
\end{lemme}

\begin{proof}
Soient $s_1, \dots, s_k$ des générateurs de $M$, et $e_i$ tel que $I^{e_i}$ annule $g(s_i)$. Posons $n = \max_i e_i$ ; comme $I^n \subseteq I^{e_i}$, $I^n$ annule chaque $g(s_i)$. L'ensemble des $x \in M$ tels que $I^n$ annule $g(x)$ est un sous-module (il contient $0$, est stable par somme, et par multiplication par $c \in A$ puisque $a\,g(cx) = c\,(a\,g(x))$) ; il contient les générateurs, donc c'est $M$. C'est la phrase du feuillet : l'image de $u$ est \q{un sous-module de type fini de $H$, donc annulé par une puissance de $I$}.
\end{proof}

\begin{proof}[Démonstration de la proposition 2.15]
\emph{Nécessité.} Si $H$ est injectif, tout homomorphisme d'un sous-module $N$ de $M$ vers $H$ se prolonge à $M$, pour tout $M$, a fortiori pour $M \in \underline{C}$.

\emph{Suffisance.} Supposons $\operatorname{Hom}(-, H)$ exact à droite sur $\underline{C}$. Par le critère de Baer \cite{baer1940}, il suffit de montrer que, pour tout idéal $J$ de $A$, tout homomorphisme $g : J \to H$ se prolonge à $A$. L'idéal $J$ est de type fini ($A$ est noethérien) ; par le lemme~\ref{lem:21-puissance}, il existe $n$ tel que $I^n$ annule $g(J)$, et donc $g$ est nul sur $I^n J$, qui est engendré par les produits $a y$ avec $a \in I^n$, $y \in J$, sur lesquels $g(ay) = a\,g(y) = 0$.

Appliquons le lemme d'Artin--Rees au module $A$, à son sous-module $J$ et à l'idéal $I$ (lemme établi indépendamment par E.~Artin et par D.~Rees, qui l'a publié en 1956 \cite{rees1956}) : il existe $k$ tel que $J \cap I^{p} = I^{p-k}(J \cap I^{k})$ pour tout $p \geqslant k$. Posons $m = n + k$ ; alors
\[
  J \cap I^m = I^n (J \cap I^k) \subseteq I^n J .
\]
C'est l'inclusion $N \cap I^m M \subseteq I^n N$ de la lecture, pour $M = A$ et $N = J$.

Soit $\varphi : J \to A/I^m$ la composée de l'inclusion et de la projection. Son noyau est $J \cap I^m$, contenu dans $I^n J$, sur lequel $g$ est nul. Donc $g$ se factorise par l'image de $\varphi$ : il existe $u' : \varphi(J) \to H$ avec $u'(\varphi(x)) = g(x)$ pour $x \in J$. Le module $A/I^m$ est de type fini et annulé par $I^m$, donc dans $\underline{C}$, et $\varphi(J) \simeq J/(J \cap I^m)$ en est un sous-module. Par hypothèse, $u'$ se prolonge en $w : A/I^m \to H$. La composée de la projection $A \to A/I^m$ et de $w$ prolonge $g$ : pour $x \in J$, elle envoie $x$ sur $w(\varphi(x)) = u'(\varphi(x)) = g(x)$.
\end{proof}

Les flèches de la démonstration, où le prolongement cherché est $w$ composé avec la projection :
\[
\begin{tikzcd}[column sep=large]
J \arrow[r, hook] \arrow[d, two heads, "\varphi"] \arrow[dd, bend right=60, "g"'] & A \arrow[d, two heads] \\
\varphi(J) \arrow[r, hook] \arrow[d, "u'"] & A/I^m \arrow[dl, dashed, "w"] \\
H &
\end{tikzcd}
\qquad \ker\varphi = J \cap I^m \subseteq I^n J, \quad g = u' \circ \varphi.
\]

\begin{remarque}
La démonstration a besoin de l'inclusion d'Artin--Rees $N \cap I^m M \subseteq I^n N$, avec le module ambiant dans l'intersection, comme la lecture le rétablit. Celle de la page, $N \cap I^m N \subseteq I^n N$, est triviale pour $m \geqslant n$ et ne sert pas. L'inclusion utile résulte du lemme d'Artin--Rees ; le théorème d'intersection de Krull (1938) qu'invoque la page ne la donne pas.
\end{remarque}

\begin{remarque}
Dans~2.15, la finitude des objets de $\underline{C}$ n'intervient qu'à travers les modules monogènes $A/I^m$ : pour l'injectivité, il suffit que les homomorphismes vers $H$ se prolongent le long des inclusions $J/(J \cap I^m) \hookrightarrow A/I^m$.
\end{remarque}

\begin{remarque}
Le corollaire~2.16 se déduit de~2.15 : si $K$ est injectif, le prolongement à $K$ d'un homomorphisme vers $H^0_I(K)$ défini sur un sous-module d'un module annulé par $I^n$ prend encore ses valeurs dans $H^0_I(K)$. Aucune finitude n'y sert, et la noethérianité n'intervient qu'à travers~2.15.
\end{remarque}

\begin{remarque}
L'énoncé selon lequel la composante $I$-primaire d'un module injectif sur un anneau noethérien est injective est le lemme 08XW de \cite{stacks}.
\end{remarque}

\noindent\emph{Catégories fibrées (pages 21 à 26).} Soient $Y$ un fermé de $X$ et $\mathcal F$ une catégorie fibrée sur les ouverts de $X$. La définition~6 (page~21) dit que $\mathcal F$ satisfait $(P_1)$, resp. $(P_2)$, resp. $(P_3)$, relativement à $Y$ si, pour tout ouvert $V$, la restriction $\mathcal F(V) \to \mathcal F(V \smallsetminus Y)$ est fidèle, resp. pleinement fidèle, resp. une équivalence, et qu'elle les satisfait en $x$ si le foncteur $\mathrm{Pseudolim}_W \mathcal F(W) \to \mathrm{Pseudolim}_W \mathcal F(W \smallsetminus \overline{\{x\}})$, $W$ parcourant les voisinages ouverts de $x$, l'est. La proposition~7 (page~24) affirme l'équivalence des deux formes sur un espace \q{loc.\ noeth.\ spectral}, lecture de la relecture du 5 décembre 2026 sur le fac-similé, vérifiée sur le fac-similé par le lecteur, Michel Hua (\#35, 5 décembre 2026 ; la première lecture donnait \q{top.\ noeth.\ spectral}, la révision du 4 décembre 2026 \q{loc.\ noeth.\ spécial}) ; l'énoncé encadré, qui suppose $X$ noethérien, suppose donc plus que la page, qui ramène elle-même la question à ce cas à la page~26 (\q{la question est locale sur $X$, on peut supposer $X$ noethérien}). Le recollement de la page~26 demande que $\mathcal F$ soit un champ, hypothèse que la lecture ajoute.

\noindent\emph{L'idée.} Un fermé noethérien s'épuise point générique par point générique. Près du point générique $x$ d'une composante maximale, le fermé se confond avec $\overline{\{x\}}$ : la condition en $x$ prolonge la donnée à un voisinage de $x$, on recolle avec la donnée déjà connue hors du fermé, et il reste un fermé plus petit, que traite la récurrence noethérienne. Recoller des flèches demande un préchamp, recoller des objets, pour $(P_3)$, un champ.

\begin{encadre}
\begin{theoreme}[D'après les pages 21 à 26, forme complétée par l'édition\piste{21-stack-p3-pointwise}]
Soient $X$ un espace noethérien quasi-sobre (par exemple noethérien spectral), $Y$ une partie fermée et $\mathcal F$ une catégorie fibrée scindée sur les ouverts de $X$ qui est un champ pour les recouvrements par deux ouverts. Pour chacune des conditions $(P_1)$, $(P_2)$, $(P_3)$, $\mathcal F$ la satisfait relativement à $Y$ si et seulement si elle la satisfait en tout point de $Y$. Pour $(P_1)$ et $(P_2)$, il suffit que $\mathcal F$ soit un préchamp pour ces recouvrements.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient (\href{\leanblob/RingTheory/Folder21.lean}{\texttt{proposition7\_P1}}, \texttt{\_P2}, \texttt{\_P3} ; corollaire~8 : \texttt{corollaire8\_P3}).

\begin{proof}[Esquisse]
(i)~$\Rightarrow$~(ii) est formel : le corollaire~8, qui vaut pour toute partie $Y' \subseteq Y$, appliqué à $\overline{\{x\}}$. Pour (ii)~$\Rightarrow$~(i), récurrence noethérienne sur les fermés $Y' \subseteq Y$. Un fermé non vide $Y'$ a un point $x$ et un voisinage ouvert $W_0$ de $x$ tels que $W_0 \cap Y' \subseteq \overline{\{x\}}$ : le point générique d'une composante irréductible maximale, $W_0$ étant le complémentaire des autres composantes. Si $x \notin V$, alors $V \cap \overline{\{x\}} = \emptyset$ et l'hypothèse de récurrence pour $Y' \smallsetminus W_0$ conclut. Sinon, sur $W = V \cap W_0$, on a $W \smallsetminus \overline{\{x\}} = W \smallsetminus Y'$ ; la condition en $x$ donne, sur un voisinage $W' \subseteq W$ de $x$, une flèche (resp. un objet) qui coïncide hors de $\overline{\{x\}}$ avec la donnée. On recolle sur $(V \smallsetminus Y') \cup W' = V \smallsetminus (Y' \smallsetminus W')$, et la récurrence pour $Y' \smallsetminus W'$ conclut.
\end{proof}

\begin{remarque}
Les pseudo-limites ne sont pas construites : la condition en $x$ est écrite dépliée, en germes de flèches et d'objets. Une catégorie fibrée y est un foncteur $(\mathrm{Ouv}\,X)^{\mathrm{op}} \to \mathrm{Cat}$ ; le champ n'est demandé que pour deux ouverts, sans compatibilité de l'objet recollé à l'isomorphisme. Dans (ii)~$\Rightarrow$~(i), les trois propriétés se démontrent séparément : la surjectivité essentielle en chaque point donne à elle seule la surjectivité essentielle, sans les conditions $(P_1)$ et $(P_2)$ que la page suppose acquises (\q{Reste le cas $P_3$, quand $P_1$, $P_2$ sont déjà vérifiés}).
\end{remarque}

\rubrique{Non démontré ici} La profondeur le long d'un fermé et le prolongement de type Hartogs ; les numéros~2.1 à~2.14 (Eilenberg--Watts, module représentant, premiers associés) ; la proposition~2.15 comme équivalence de catégories ; le numéro~2.17 ; les faisceaux des pages~15 à~20 ; l'identification de la page~23 à $\mathcal F_{(x)}$ sur le localisé $X_{(x)}$ ; le corollaire~10 et les torseurs des pages~27 et~28.
\section[Cote 22 : produits de modules plats (lemme 3.3, corollaires 3.4 et 3.5), l'obstruction sur {$k[[t]]$}, un noyau de différentielles]{Cote 22 : produits de modules plats (lemme 3.3, corollaires 3.4 et 3.5), l'obstruction sur $k[[t]]$, un noyau de différentielles\protect\verifie{RingTheory/Folder22}}\label{sec:22}

\rubrique{Le feuillet} La cote 22, \emph{[EGA IV]. [Chapitre] 0 IV. Cohen, différentielles, algèbres formellement simples (Compléments)}, datée par l'inventaire \q{1963-[vers 1967]}, réunit des tirés à part, un tapuscrit annoté et des notes manuscrites. Les pages~9 à~17 sont un tapuscrit paginé de sa main 24 à 32 et corrigé à l'encre : le numéro~3 d'un chapitre adressé à un correspondant qu'il tutoie. Avant le théorème central du numéro, la page~10 (sa page~25) place trois énoncés et en donne la fonction : \q{il nous sera commode d'avoir un critère permettant de déduire de la propriété P une propriété de platitude} (\lot{22}{1}{10}). Dans la démonstration du lemme~3.3, les mots \q{de type fini}, qui qualifient les modules libres de la présentation, sont une addition d'interligne, frappée à la machine et appelée par un signe à la plume (relecture du 27 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur). Dans l'énoncé du corollaire~3.5, un passage biffé portait \q{de $A$-modules projectifs de type fini}. Les pages manuscrites~22 et~24 prennent $k = \mathbf Q((x_i))$ et $A = k[[t]]$, écrivent $\Omega_k \otimes_k A \simeq A^{(I)} \subsetneq \prod_i A\,dx_i$ et cherchent une dérivation $D : A \to \Omega_k \otimes_k A$ qui prolonge $d_k$ ; la page~22 présume que $A$ \q{n'est jamais formellement lisse sur $k$ pour la topologie discrète} (\lot{22}{2}{22}). La page~23 énonce le cas général : si $\Omega_{K/k}$ est de dimension infinie sur $K$, $A = K[[t_1, \ldots, t_n]]$, muni de la topologie discrète, n'est pas formellement lisse sur $K$ (\lot{22}{2}{23}). La page~24 choisit des indices $i_0, i_1, \ldots$, commence la série $\sum_n a_n t^n$ et s'arrête.

\rubrique{Énoncés}

\begin{enonce}[Lemme 3.3]
Soient $A$ un anneau, $(P_i)_{i \in I}$ une famille de $A$-modules, $P = \prod_i P_i$ leur produit, et $M$ un $A$-module de présentation finie. Alors l'homomorphisme canonique $M \otimes_A P \to \prod_i (M \otimes_A P_i)$ est un isomorphisme.
\end{enonce}

\begin{enonce}[Corollaire 3.4 ; cas noethérien du théorème de Chase]
Supposons que tout $A$-module de type fini soit de présentation finie (par exemple $A$ noethérien). Alors tout produit de $A$-modules plats est plat.
\end{enonce}

\begin{enonce}[Corollaire 3.5]
Supposons $A$ comme en 3.4, par exemple noethérien. Soit $P$ un $A$-module isomorphe à la limite projective d'un système projectif strict, admettant un système cofinal dénombrable, de $A$-modules projectifs. Alors $P$ est un $A$-module plat.
\end{enonce}

\noindent Le corollaire~3.5 est démontré ici tel qu'il est énoncé, en deux temps : d'abord sous la forme à laquelle la lecture le ramène, puis la réduction elle-même. La forme réduite est un système $(P_n)_{n \in \mathbb N}$ dont les applications de transition $\pi_n : P_{n+1} \to P_n$ sont surjectives ; sa limite est le sous-module de $\prod_n P_n$ formé des suites $(x_n)$ telles que $\pi_n(x_{n+1}) = x_n$ pour tout $n$.

Pour un homomorphisme $g : M \to N$, notons $c_M : M \otimes P \to \prod_i (M \otimes P_i)$ l'homomorphisme canonique, $m \otimes (p_i)_i \mapsto (m \otimes p_i)_i$. Il est naturel en $M$ : $c_N \circ (g \otimes P) = \bigl(\prod_i (g \otimes P_i)\bigr) \circ c_M$, comme on le voit sur les tenseurs purs.

\begin{lemme}\label{lem:22-libre}
Pour tout entier $n$, $c_{A^n}$ est bijectif.
\end{lemme}

\generalpool{CommutativeAlgebraToolkit}{FinitePresentationPiRightHomBijective}

\begin{proof}[Démonstration du lemme 3.3]
C'est celle du feuillet. Le module $M$ étant de présentation finie, il existe une suite exacte $A^m \xrightarrow{f} A^n \xrightarrow{g} M \to 0$ de modules libres \emph{de type fini}. Comme le produit tensoriel est exact à droite, on obtient deux suites exactes
\[
\begin{tikzcd}
A^m \otimes P \arrow[r] \arrow[d, "c_{A^m}"'] & A^n \otimes P \arrow[r] \arrow[d, "c_{A^n}"'] & M \otimes P \arrow[r] \arrow[d, "c_M"'] & 0 \\
\prod_i (A^m \otimes P_i) \arrow[r] & \prod_i (A^n \otimes P_i) \arrow[r] & \prod_i (M \otimes P_i) \arrow[r] & 0
\end{tikzcd}
\]
la seconde parce qu'un produit de suites exactes est exact (on choisit un antécédent composante par composante). Les homomorphismes $c_{A^m}$, $c_{A^n}$, $c_M$ forment un morphisme de la première suite dans la seconde, par naturalité de $c$. Les deux premiers sont bijectifs par le lemme~\ref{lem:22-libre}. Le lemme des cinq, sous sa forme pour des suites exactes à droite (surjectivité à gauche, bijectivité au milieu), montre que $c_M$ est bijectif.
\end{proof}

\begin{proof}[Démonstration du corollaire 3.4]
On démontre en fait davantage : il suffit que tout idéal de type fini de $A$ soit de présentation finie. Soient $(P_i)$ des modules plats et $P = \prod_i P_i$. Par le critère classique de platitude par les idéaux, il suffit de voir que, pour tout idéal $J$ de type fini de $A$, l'application $J \otimes P \to A \otimes P$ induite par l'inclusion $\iota : J \to A$ est injective. Par naturalité,
\[
  \Bigl(\prod_i (\iota \otimes P_i)\Bigr) \circ c_J = c_A \circ (\iota \otimes P).
\]
Le membre de gauche est injectif : $c_J$ l'est par le lemme~3.3, $J$ étant de présentation finie, et chaque $\iota \otimes P_i$ l'est parce que $P_i$ est plat. Donc $\iota \otimes P$ est injectif. Sous l'hypothèse de 3.4, tout idéal de type fini, module de type fini, est de présentation finie, et l'on conclut.
\end{proof}

\begin{lemme}\label{lem:22-hyp}
Tout $A$-module de type fini est de présentation finie si et seulement si $A$ est noethérien.
\end{lemme}

\generalpool{CommutativeAlgebraToolkit}{IsNoetherianRingIffFinitePresentation}

\begin{lemme}\label{lem:22-prod2}
Le produit de deux modules plats est plat.
\end{lemme}

\generalpool{CommutativeAlgebraToolkit}{FlatProdPi}

\begin{proof}[Démonstration du corollaire 3.5, pour un système indexé par $\mathbb N$]
Chaque $\pi_n : P_{n+1} \to P_n$ est surjective et $P_n$ est projectif, donc $\pi_n$ admet une section $s_n : P_n \to P_{n+1}$, $\pi_n \circ s_n = \mathrm{id}$. Le noyau $K_n$ de $\pi_n$ est un facteur direct de $P_{n+1}$ (un projecteur sur $K_n$ est $\mathrm{id} - s_n \circ \pi_n$), donc projectif, en particulier plat. Soit $\Phi : \varprojlim_n P_n \to P_0 \times \prod_n K_n$ l'application
\[
  (x_n)_n \longmapsto \bigl(x_0,\ (x_{n+1} - s_n(x_n))_n\bigr),
\]
bien définie car $\pi_n(x_{n+1} - s_n(x_n)) = x_n - x_n = 0$, et linéaire. Elle est injective : si deux suites ont même image, elles ont même terme d'indice $0$ et, comme $x_{n+1} = s_n(x_n) + k_n$ détermine $x_{n+1}$ à partir de $x_n$, mêmes termes à tout indice par récurrence. Elle est surjective : étant donnés $y \in P_0$ et $(k_n) \in \prod_n K_n$, la suite définie par $x_0 = y$ et $x_{n+1} = s_n(x_n) + k_n$ vérifie $\pi_n(x_{n+1}) = x_n + 0$, est donc dans la limite, et a pour image $(y, (k_n))$. Ainsi $\varprojlim P_n \simeq P_0 \times \prod_n K_n$. Par le corollaire~3.4, $\prod_n K_n$ est plat ; par le lemme~\ref{lem:22-prod2}, $P_0 \times \prod_n K_n$ l'est, et la platitude passe à un module isomorphe.
\end{proof}

\begin{proof}[Démonstration du corollaire 3.5 tel qu'il est énoncé]
Un système projectif est ici indexé par un préordre filtrant $I$, avec des transitions $f_{ij} : P_j \to P_i$ pour $i \leq j$ ; il est strict si elles sont surjectives, et sa limite est le sous-module des familles compatibles de $\prod_i P_i$. Un système cofinal dénombrable est une partie dénombrable $S \subset I$ telle que tout $i$ soit majoré par un élément de $S$. Si $I$ est vide, la limite est nulle, donc plate. Sinon, $S = \{s_0, s_1, \ldots\}$ étant énuméré, posons $u_0 = s_0$ et choisissons $u_{n+1}$ majorant $u_n$ et $s_{n+1}$ : la suite $(u_n)$ est croissante et cofinale. La restriction $(x_i)_i \mapsto (x_{u_n})_n$ est une bijection linéaire $\varprojlim_I P \simeq \varprojlim_n P_{u_n}$ : son inverse envoie $(y_n)$ sur la famille $i \mapsto f_{i u_n}(y_n)$ pour un $n$ quelconque tel que $i \leq u_n$, qui ne dépend pas de $n$ par compatibilité. Le système $(P_{u_n})_n$ est strict et indexé par $\mathbb N$, et la démonstration précédente s'applique.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{exists\_monotone\_cofinal\_seq}, \texttt{corollaire3\_5\_cofinal} et \texttt{corollaire3\_5\_of\_linearEquiv} dans \href{\leanblob/RingTheory/Folder22Cofinal.lean}{\texttt{Folder22Cofinal.\allowbreak{}lean}}.\par\endgroup

\begin{remarque}
Le lemme~3.3 vaut sur tout anneau commutatif. Sa réciproque, qu'un module pour lequel ces flèches sont bijectives pour toute famille $(P_i)$ est de présentation finie, est due à Lenzing (1969) \cite{lenzing1969}. Avec l'addition manuscrite \q{de type fini}, la démonstration du feuillet se ramène aux modules $A^n$.
\end{remarque}

\begin{remarque}
L'hypothèse de~3.4, que tout module de type fini soit de présentation finie, équivaut à la noethérianité (lemme~\ref{lem:22-hyp}). Le \q{par exemple $A$ noethérien} de la page ne désigne donc pas une classe plus large.
\end{remarque}

\begin{remarque}
Le corollaire~3.4 est un cas du théorème de Chase, publié en 1960 \cite{chase1960}, avant les dates que l'inventaire donne au dossier : sur un anneau cohérent, tout produit de modules plats est plat. La démonstration ci-dessus n'applique le lemme~3.3 qu'aux idéaux de type fini.
\end{remarque}

\noindent\emph{L'obstruction des pages~22 et~24.} On note $A = k[[t]]$ et, pour un $k$-module $M$, $A \otimes_k M$ le $A$-module obtenu par extension des scalaires. Une dérivation est prise sur une base quelconque $R$ (pour la page, $R = \mathbf Q$) ; seules servent l'additivité et la règle de Leibniz. \q{Formellement lisse pour la topologie discrète} est la lissité formelle de mathlib, $\mathtt{Algebra.FormallySmooth}$ : $\Omega_{A/k}$ projectif et $H_1(L_{A/k}) = 0$, condition équivalente au relèvement des morphismes à travers les idéaux de carré nul.

\begin{lemme}\label{lem:22-obstruction}
Soient $k$ un anneau commutatif non nul, $M$ un $k$-module libre de base $(b_i)_{i \in I}$, $(i_n)_{n \in \mathbb N}$ une suite injective d'indices et $(a_n)$ une suite d'éléments de $k$. Il n'existe pas de dérivation $D : A \to A \otimes_k M$ telle que $D(a_n) = 1 \otimes b_{i_n}$ pour tout $n$.
\end{lemme}

\begin{proof}
Pour $j \in I$, soit $p_j : A \otimes_k M \to A$ l'application $A$-linéaire $f \otimes m \mapsto b_j^*(m)\, f$, où $b_j^*$ est la coordonnée d'indice $j$. Un élément de $A \otimes_k M$ est une somme finie de tenseurs purs, donc n'a qu'un nombre fini de coordonnées $p_j$ non nulles. Soit $f = \sum_n a_n t^n$. Il existe donc $n$ tel que $p_{i_n}(D(f)) = 0$ et $p_{i_n}(D(t)) = 0$. L'application $E = p_{i_n} \circ D : A \to A$ est une dérivation, puisque $p_{i_n}$ est $A$-linéaire ; elle vérifie $E(t) = 0$, donc $E(t^m) = 0$ et $E(t^m g) = t^m E(g)$ pour tout $m$ et tout $g \in A$, et $E(a_m) = b_{i_n}^*(b_{i_m}) = \delta_{mn}$, l'application $m \mapsto i_m$ étant injective. Écrivons $f = \sum_{m \leq n} a_m t^m + t^{n+1} g$. Alors
\[ E(f) = \sum_{m \leq n} \delta_{mn}\, t^m + t^{n+1} E(g), \]
dont le coefficient de $t^n$ est $1$. Or $E(f) = 0$, et $1 \neq 0$ dans $k$.
\end{proof}

\noindent\emph{L'idée.} Une série formelle peut faire intervenir une infinité de constantes $x_{i_n}$, alors qu'un élément de $A \otimes_k \Omega_{k/\mathbf Q} \simeq A^{(I)}$ n'a qu'un nombre fini de coordonnées non nulles. Une dérivation qui prolonge $d$ devrait envoyer $\sum_n x_{i_n} t^n$ sur un élément qui a une coordonnée non nulle selon une infinité de $dx_{i_n}$. La lissité formelle, qui fournirait une telle dérivation par une rétraction, tombe avec elle.

\begin{encadre}
\begin{theoreme}[D'après les pages 22 et 24, obstruction différentielle sur {$k[[t]]$}, topologie discrète, forme complétée par l'édition\pisteresolue{22-power-series-discrete-obstruction}]
Soient $k = \mathbf Q(x_i : i \in I)$, avec $I$ infini, et $A = k[[t]]$. Les $dx_i$ forment une base de $\Omega_{k/\mathbf Q}$, si bien que $A \otimes_k \Omega_{k/\mathbf Q} \simeq A^{(I)}$ ; aucune dérivation $D : A \to A \otimes_k \Omega_{k/\mathbf Q}$ ne vérifie $D(c) = 1 \otimes dc$ pour tout $c \in k$, et $A$ n'est pas formellement lisse sur $k$ pour la topologie discrète.
\end{theoreme}
\end{encadre}

\begin{proof}
Les $dx_i$ forment une base de $\Omega_{P/\mathbf Q}$, pour $P = \mathbf Q[x_i : i \in I]$. Le corps $k$ est un localisé de $P$, donc formellement étale sur $P$, et $k \otimes_P \Omega_{P/\mathbf Q} \to \Omega_{k/\mathbf Q}$ est un isomorphisme ; les $dx_i$ forment donc une base de $\Omega_{k/\mathbf Q}$. Si $D$ existait, on choisirait une suite injective $(i_n)$ dans $I$ et $a_n = x_{i_n}$ : le lemme~\ref{lem:22-obstruction} interdit $D(x_{i_n}) = 1 \otimes dx_{i_n}$.

Supposons $A$ formellement lisse sur $k$. La suite de Jacobi--Zariski
\[ H_1(L_{A/k}) \xrightarrow{\ \delta\ } A \otimes_k \Omega_{k/\mathbf Q} \xrightarrow{\ \iota\ } \Omega_{A/\mathbf Q} \longrightarrow \Omega_{A/k} \longrightarrow 0 \]
est exacte. Comme $H_1(L_{A/k}) = 0$ et que $\Omega_{A/k}$ est projectif, elle est scindée, et $\iota$ a une rétraction $A$-linéaire $r$ : c'est l'énoncé général rappelé à la suite de la démonstration. Alors $D = r \circ d_A$ est une dérivation de $A$ dans $A \otimes_k \Omega_{k/\mathbf Q}$, et $D(c) = r(\iota(1 \otimes dc)) = 1 \otimes dc$ pour $c \in k$ : c'est le cas exclu au paragraphe précédent.
\end{proof}
\general{RingTheory/Folder22}

La page~23 dit la même chose pour tout corps : sous l'hypothèse \q{de dimension infinie}, elle conclut par la négative. C'est l'énoncé que l'édition avait démontré en partant de l'exemple.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 23, pour une seule variable]\label{prop:22-corps}
Soient $k$ un anneau commutatif et $K$ un corps qui est une $k$-algèbre, avec $\Omega_{K/k}$ de dimension infinie sur $K$. Aucune dérivation $D : K[[t]] \to K[[t]] \otimes_K \Omega_{K/k}$ ne vérifie $D(c) = 1 \otimes dc$ pour tout $c \in K$, et $K[[t]]$ n'est pas formellement lisse sur $K$ pour la topologie discrète.
\end{theoreme}
\end{encadre}

\begin{proof}
Les $da$, $a \in K$, engendrent $\Omega_{K/k}$ ; on en extrait une base, infinie par hypothèse, et une suite injective $da_0, da_1, \ldots$ de vecteurs de cette base. Le lemme~\ref{lem:22-obstruction} exclut alors $D$, et la seconde moitié de la démonstration précédente, où $\mathbf Q$ est remplacé par $k$, montre que la lissité formelle donnerait une telle $D$.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{no\_derivation\_of\_field} et \texttt{not\_formallySmooth\_of\_field} dans \href{\leanblob/RingTheory/Folder22.lean}{\texttt{Folder22.\allowbreak{}lean}}. La page prend $n > 0$ variables $t_1, \ldots, t_n$ ; l'énoncé suivant ramène ce cas à une seule variable. Elle conclut que $A$ \q{n'est pas f.\ lisse sur $K$ relativement à $k$, et a fortiori n'est pas f.\ lisse sur $k$} : le \q{relativement à $k$} nomme vraisemblablement l'obstruction ci-dessus, et le \q{a fortiori} suppose une notion relative que le dossier ne définit pas ; il n'est pas démontré ici. Pour $k = \mathbf Q$ et $K = \mathbf Q(x_i : i \in I)$, c'est l'exemple des pages~22 et~24.\par\endgroup

\noindent\emph{L'idée.} Les séries en une variable se plongent dans $A$ par $t \mapsto t_1$, et $A$ s'y projette en annulant $t_2, \ldots, t_n$. Une dérivation sur $A$ donnerait donc, par composition, une dérivation sur $K[[t]]$ qui prolonge encore $d$, ce que le cas d'une variable exclut.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 23, en $n$ variables\piste{22-p23-proposition-reconstruction}]
Soient $k$ un anneau commutatif, $K$ un corps qui est une $k$-algèbre, avec $\Omega_{K/k}$ de dimension infinie sur $K$, et $A = K[[t_1, \ldots, t_n]]$, $n \geq 1$. Aucune dérivation $D : A \to A \otimes_K \Omega_{K/k}$ ne vérifie $D(c) = 1 \otimes dc$ pour tout $c \in K$, et $A$ n'est pas formellement lisse sur $K$ pour la topologie discrète.
\end{theoreme}
\end{encadre}

\begin{proof}
Soit $\iota : K[[t]] \to A$ le morphisme de $K$-algèbres $f(t) \mapsto f(t_1)$, et $\pi : A \to K[[t]]$ celui qui envoie $t_1$ sur $t$ et les autres $t_i$ sur $0$ ; ce sont des substitutions de séries sans terme constant, et $\pi \circ \iota$ est l'identité. Soit $\varphi = \pi \otimes \mathrm{id} : A \otimes_K \Omega_{K/k} \to K[[t]] \otimes_K \Omega_{K/k}$ ; il vérifie $\varphi(a \cdot \tau) = \pi(a) \cdot \varphi(\tau)$, puisque c'est vrai des tenseurs purs $\tau = b \otimes \omega$. Si $D$ existait, $D' = \varphi \circ D \circ \iota$ serait une dérivation de $K[[t]]$ : $D'(fg) = \varphi\bigl(\iota(f) D(\iota g) + \iota(g) D(\iota f)\bigr) = f\,D'(g) + g\,D'(f)$, puisque $\pi(\iota f) = f$. Et $D'(c) = \varphi(1 \otimes dc) = 1 \otimes dc$ pour $c \in K$. Le théorème~\ref{prop:22-corps} l'exclut.

Supposons enfin $A$ formellement lisse sur $K$. Comme pour une variable, la suite de Jacobi--Zariski, avec $H_1(L_{A/K}) = 0$ et $\Omega_{A/K}$ projectif, fournit une rétraction $A$-linéaire $r$ de $\iota : A \otimes_K \Omega_{K/k} \to \Omega_{A/k}$, et $r \circ d_A$ est une dérivation de $A$ dans $A \otimes_K \Omega_{K/k}$ qui envoie $c \in K$ sur $r(\iota(1 \otimes dc)) = 1 \otimes dc$ : c'est ce que l'on vient d'exclure.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{incl}, \texttt{proj}, \texttt{no\_derivation\_mv} et \texttt{not\_formallySmooth\_mv} (qui applique \texttt{retraction\_of\_formallySmooth}) dans \href{\leanblob/RingTheory/Folder22.lean}{\texttt{Folder22.\allowbreak{}lean}}, où les variables sont indexées par un ensemble fini non vide quelconque.\par\endgroup

\begin{remarque}
La conclusion de l'exemple est de la lecture : la page~24 s'arrête sur la construction de la série. Les pages~22 et~23 se ramènent d'abord au cas $D(t) = 0$ : $D(t)$ est une combinaison linéaire finie de $dx_i$, $i \in J$, et l'on remplace $\mathbf Q$ par le sous-corps $k_0$ engendré par les $x_i$, $i \in J$ (à la page~23, $k$ par une extension de type fini $K'$). Ce pas n'est pas nécessaire : il suffit de prendre $n$ assez grand pour que la coordonnée d'indice $i_n$ de $D(t)$ soit déjà nulle. La page~24 choisit ensuite $a_n$ tel que $d_{K/k}\,a_n \neq 0$, après avoir biffé $D_{i_n}(a_n) \neq 0$. La condition retenue ne suffit pas : si tous les $a_n$ sont égaux et $D(t) = 0$, $D(\sum a_n t^n)$ n'a qu'une coordonnée non nulle. C'est la condition biffée, une coordonnée d'indice $i_n$ non nulle, dont se sert le lemme~\ref{lem:22-obstruction}. La caractéristique~$0$ ne sert pas : le théorème~\ref{prop:22-corps} vaut en caractéristique $p$, par exemple pour $\mathbb F_p(x_i : i \in I)$, $I$ infini. La piste demande si l'exemple figure dans EGA~$0_{\mathrm{IV}}$ ou chez Matsumura ; le projet Stacks n'énonce la lissité formelle de $K[[x]]$ que pour la topologie $(x)$-adique \cite[tags 07EL et 07EM]{stacks}.
\end{remarque}

\paragraph{Différentielles en caractéristique $p$ (pages 25 à 28).} La page~26 dessine le carré $k \subset K$, $k \cap K^p \subset K^p$, énonce que $\Omega^1_{k/k \cap K^p} \otimes_k K \to \Omega^1_K$ peut ne pas être injective, ou, ce qui revient au même, que le noyau $N_{K/k}$ de $\Omega^1_k \otimes_k K \to \Omega^1_K$ peut ne pas être engendré par les $dx \otimes 1$, $x \in k \cap K^p$, et annonce \q{Voici un contre-exemple} ; la page~28 établit par l'absurde la $p$-liberté de $(x, y)$ sur $k \cap K^p$ et propose la spécialisation $a_i = 0$ pour $2 \leq i \leq p - 1$ (\lot{22}{2}{26}, \lot{22}{2}{28}).

Le carré de la page~26, où les traits sont des inclusions de corps :
\[
\begin{tikzcd}
k' = k \cap K^p \arrow[r, no head] \arrow[d, no head] & K^p \arrow[d, no head] \\
k \arrow[r, no head] & K
\end{tikzcd}
\]

\noindent\emph{L'idée.} En caractéristique $p$, toute dérivation tue les puissances $p$-ièmes. Dans $K$, où $a_0$ et $a_1$ en sont, on a donc $dy = a_1\,dx$, relation que $k$ ne voit pas, puisque $a_1 \notin k$. L'élément $1 \otimes dy - a_1 \otimes dx$ meurt ainsi dans $\Omega_{K/k'}$, alors que la dérivation $\partial/\partial y$ de $k$, qui tue $k'$, le détecte avant l'extension des scalaires.

\begin{encadre}
\begin{contrexemple}[Grothendieck, pages 26 et 28, noyau des différentielles, dans la spécialisation de la page 28\piste{22-differentials-kernel-counterexample}]\label{thm:22-differentielles}
Soient $p$ un nombre premier, $K = \mathbb F_p(x, b_0, b_1)$ le corps des fractions rationnelles en trois indéterminées, $a_i = b_i^p$, $y = a_0 + a_1 x$, $k = \mathbb F_p(x, y) \subset K$ et $k' = k \cap K^p$. L'application $K \otimes_k \Omega_{k/k'} \to \Omega_{K/k'}$ n'est pas injective : $1 \otimes dy - a_1 \otimes dx$ est un élément non nul de son noyau.
\end{contrexemple}
\end{encadre}

\begin{proof}
Toute dérivation de $K$ tue les puissances $p$-ièmes, donc $dy = a_1\,dx$ dans $\Omega_{K/k'}$, et l'élément est dans le noyau. Pour voir qu'il n'est pas nul, il suffit d'une $k'$-dérivation $\delta : k \to K$ avec $\delta(x) = 0$ et $\delta(y) = 1$ : elle donne une forme $K$-linéaire sur $K \otimes_k \Omega_{k/k'}$ qui vaut $1$ sur l'élément. On prend $\delta = \partial/\partial y$, les dérivées partielles de $k = \mathbb F_p(x, y)$ venant de la base $(dx, dy)$ de $\Omega_{k/\mathbb F_p}$, et il reste à voir que $\partial c/\partial y = 0$ pour $c \in k'$. Soit $\partial_x$ la dérivée partielle de $K$ par rapport à $x$, qui tue $b_0$, $b_1$ et $K^p$. Par la règle de dérivation des fonctions composées, $0 = \partial_x c = \partial c/\partial x + a_1\, \partial c/\partial y$. Si $\partial c/\partial y$ n'était pas nul, $a_1$ serait dans $k$. Or $x, y, a_1$ sont algébriquement indépendants sur $\mathbb F_p$ : la substitution $(T_0, T_1, T_2) \mapsto (x, y, a_1)$ est l'automorphisme triangulaire $(T_0, T_1 + T_2 T_0, T_2)$ suivi de $(T_0, T_1^p, T_2^p)$, que la substitution $T_0 \mapsto T_0^p$ rend égal au morphisme injectif $f \mapsto f(T^p)$. Une égalité $a_1 g(x, y) = f(x, y)$ donnerait $T_2\, g = f$ dans $\mathbb F_p[T_0, T_1, T_2]$, d'où $f = 0$ en faisant $T_2 = 0$, puis $g = 0$ (Lean : \texttt{contre\_exemple\_page26}, \texttt{a1\_not\_mem}, \texttt{triple\_injective}).
\end{proof}

\begin{remarque}
La démonstration ne calcule pas $k'$ : elle établit seulement que $\partial/\partial y$ le tue, c'est-à-dire la $p$-liberté de $(x, y)$ sur $k'$ que la page~28 démontre par l'absurde. Le but est $\Omega_{K/k'}$, qui est le $\Omega^1_K$ de la page puisque $k'$ est formé de puissances $p$-ièmes (lemme~\ref{thm:22-identification} ci-dessous). Pour $p = 2$ la spécialisation est l'exemple entier ; le cas général est le contre-exemple~\ref{thm:22-differentielles-general}.
\end{remarque}

\noindent\emph{L'idée.} En caractéristique $p$, $d(w^p) = p\,w^{p-1}\,dw = 0$ : toute dérivation tue les puissances $p$-ièmes. Déclarer constants les éléments de $S$ n'impose donc à $\Omega_{B/R}$ aucune relation nouvelle.

\begin{encadre}
\begin{lemme}[identification $\Omega_{K/k'} = \Omega_K$]\label{thm:22-identification}
Soient $R \to S \to B$ des homomorphismes d'anneaux commutatifs, $B$ de caractéristique $p$, tels que l'image de $S$ dans $B$ soit formée de puissances $p$-ièmes. Alors $\Omega_{B/R} \to \Omega_{B/S}$ est bijective. En particulier $\Omega_K = \Omega_{K/\mathbb F_p} \to \Omega_{K/k'}$ est un isomorphisme pour tout $k' \subset K^p$.
\end{lemme}
\end{encadre}

\begin{proof}
La suite $B \otimes_S \Omega_{S/R} \to \Omega_{B/R} \to \Omega_{B/S} \to 0$ est exacte, et sa première flèche envoie $b \otimes ds$ sur $b\, d(w^p) = p\, b\, w^{p-1}\, dw = 0$ si $s$ a pour image $w^p$ ; elle est donc nulle (Lean : \texttt{map\_bijective\_of\_pow}, \texttt{omega\_kPrimeOf\_bijective}).
\end{proof}

\noindent\emph{L'idée.} Le mécanisme est celui de la spécialisation, avec $y' = \sum_i i\, a_i x^{i-1}$ à la place de $a_1$ : $dy = y'\,dx$ dans $K$, et tout revient à voir que $y' \notin k$. On s'y ramène au cas précédent en envoyant $b_i$ sur $0$ pour $i \geq 2$.

\begin{encadre}
\begin{contrexemple}[Grothendieck, pages 26 et 28, noyau des différentielles, l'exemple général\piste{22-differentials-kernel-counterexample}]\label{thm:22-differentielles-general}
Soient $p$ un nombre premier, $K = \mathbb F_p(x, b_0, \ldots, b_{p-1})$, $a_i = b_i^p$, $y = \sum_{i=0}^{p-1} a_i x^i$, $k = \mathbb F_p(x, y) \subset K$ et $k' = k \cap K^p$. Alors $\Omega_{k/k'} \otimes_k K \to \Omega_K$ n'est pas injective ; de façon équivalente, $dy - y'\,dx$, où $y' = \sum_i i\, a_i x^{i-1}$, est dans le noyau de $\Omega_k \otimes_k K \to \Omega_K$ sans être dans le sous-$K$-espace engendré par les $dc \otimes 1$, $c \in k'$.
\end{contrexemple}
\end{encadre}

\begin{proof}
C'est l'argument de la spécialisation. Il vaut pour tout plongement $k \to K$, où $k = \mathbb F_p(x, y)$, avec $dy = y'\,dx$ pour toute dérivation de $K$ et $y' \notin k$ : si $c = w^p \in k'$, la règle de dérivation des fonctions composées pour $\partial_x$ donne $0 = \partial c/\partial x + y'\, \partial c/\partial y$, donc $\partial c/\partial y = 0$, et $\partial/\partial y$ fournit une forme linéaire qui tue les $dc \otimes 1$, $c \in k'$, et vaut $1$ sur $dy - y'\,dx$. Ici $dy = y'\,dx$ car les $a_i$ sont des puissances $p$-ièmes. Reste $y' \notin k$, conséquence de l'indépendance algébrique de $x, y, y'$ : la spécialisation $b_0 \mapsto T_1$, $b_1 \mapsto T_2$, $b_i \mapsto 0$ pour $i \geq 2$ envoie $(x, y, y')$ sur $(T_0, T_1^p + T_2^p T_0, T_2^p)$, le triplet de la spécialisation, dont l'indépendance est démontrée plus haut. On conclut comme pour $a_1$ (Lean : \texttt{contre\_exemple\_general}, \texttt{contre\_exemple\_general\_span}, \texttt{not\_injective\_to\_omega}, \texttt{ker\_not\_span}, \texttt{tripleG\_injective}).
\end{proof}

\noindent\emph{L'idée.} Pour la topologie $t$-adique, on ne relève que des morphismes qui annulent une puissance de $t$. L'image relevée de $t$ est alors nilpotente, et une série s'y évalue comme une somme finie ; rien n'est demandé à $k$.

\begin{encadre}
\begin{theoreme}[Pages 22 et 24, la moitié $t$-adique\pisteresolue{22-power-series-discrete-obstruction}]\verifie[\leanblobmain]{RingTheory/Folder22Adic}
Soit $k$ un anneau commutatif. Alors $k \to k[[t]]$ est formellement lisse pour la topologie $t$-adique : pour toute $k$-algèbre $C$, tout idéal $J$ de $C$ de carré nul et tout morphisme de $k$-algèbres $\psi : k[[t]] \to C/J$ qui annule une puissance de $t$, il existe un morphisme de $k$-algèbres $k[[t]] \to C$ qui relève $\psi$. En particulier, pour $k = \mathbf Q(x_i : i \in I)$ avec $I$ infini, $k[[t]]$ est formellement lisse sur $k$ pour la topologie $t$-adique, et ne l'est pas pour la topologie discrète (théorème précédent).
\end{theoreme}
\end{encadre}

\begin{proof}
Soit $c \in C$ un relèvement de $\psi(t)$. Si $\psi(t^m) = 0$, alors $c^m \in J$, donc $c^{2m} = 0$ : $c$ est nilpotent. Une série $\sum a_n t^n$ évaluée en $c$ est alors une somme finie, et $f \mapsto f(c)$ est un morphisme de $k$-algèbres $k[[t]] \to C$. Composé avec $C \to C/J$, il coïncide avec $\psi$ sur $k$ et en $t$. Deux tels morphismes sont égaux : on écrit $f = \sum_{n < m} a_n t^n + t^m g$, et $t^m$ s'envoie sur $0$ par les deux.
\end{proof}

\noindent La notion est celle de l'étiquette 07NI du Stacks Project, sous la forme élémentaire de 07EC (EGA~$0_{\mathrm{IV}}$~19.3.1), prise dans la bibliothèque d'AxiomMath \cite{axiomstacks}. Voir \texttt{formallySmoothNAdic\_C\_X} et \texttt{adic\_not\_discrete} dans \href{\leanblobmain/RingTheory/Folder22Adic.lean}{\texttt{Folder22Adic.\allowbreak{}lean}}. La démonstration ne demande rien sur $k$ : le contraste de la page tient tout entier à la topologie. Le théorème de la page sur les corps, qui passe par les anneaux de Cohen, n'est pas repris ici.

\noindent\emph{L'idée.} Le critère sépare les deux directions de $f$ : la platitude règle la direction de $A$, et la fibre spéciale $k \otimes_A B$, algèbre sur un corps, porte le reste. Sur un corps, la lissité formelle $\mathfrak m$-adique est la régularité géométrique, celle qui résiste à toute extension finie du corps de base ; aucune hypothèse sur l'extension résiduelle n'intervient.

\begin{encadre}
\begin{theoreme}[Pages 12 à 18, corollaire~3.13 sans hypothèse sur l'extension résiduelle, et question~1]\verifie[\leanblobmain]{RingTheory/Folder22CohenAlgebras}
Soit $f : A \to B$ un homomorphisme local d'anneaux locaux noethériens, de corps résiduel $k = A/\mathfrak m_A$. Alors $f$ est formellement lisse pour la topologie $\mathfrak m_B$-adique si et seulement si $B$ est plat sur $A$ et la fibre spéciale $k \otimes_A B$ est géométriquement régulière sur~$k$. Sur un corps $k$, une $k$-algèbre locale noethérienne est formellement lisse pour sa topologie $\mathfrak m$-adique si et seulement si elle est géométriquement régulière, et elle est alors régulière.
\end{theoreme}
\end{encadre}

\noindent C'est l'étiquette 07NQ du Stacks Project, avec 07EL et 07EI pour le cas d'un corps, prises dans la bibliothèque d'AxiomMath \cite{axiomstacks}. Voir \texttt{corollaire3\_13}, \texttt{question1}, \texttt{isRegularLocalRing\_of\_formallySmoothNAdic} et \texttt{corollaire3\_9} dans \href{\leanblobmain/RingTheory/Folder22CohenAlgebras.lean}{\texttt{Folder22CohenAlgebras.\allowbreak{}lean}}. L'hypothèse de multiplicité radicielle finie, ou $\mathfrak m_B = \mathfrak m_A B$, tombe : le N.B. de la page~14 la dit \q{très probablement inutile}. La question~1 de la page~18 reçoit une réponse affirmative, sans hypothèse de finitude. Le même fichier démontre l'existence dans le corollaire~3.10 pour $A$ complet, sans séparabilité, et celle du corollaire~3.12 (\texttt{corollaire3\_10}, \texttt{corollaire3\_12\_existence}, étiquette 07NR).

\begin{encadre}
\begin{theoreme}[Pages 15 à 17, unicité dans les corollaires~3.10 et~3.12, et 3.12 1)~$\Leftrightarrow$~2)]\verifie[\leanblobmain]{RingTheory/Folder22Uniqueness}
Soient $A$ un anneau local de corps résiduel $k$, $B$ une $A$-algèbre locale noethérienne complète, formellement lisse sur $A$ pour sa topologie $\mathfrak m_B$-adique, $B'$ une $A$-algèbre locale noethérienne complète et plate sur $A$, et $e_0 : k \otimes_A B \simeq k \otimes_A B'$ un isomorphisme de $k$-algèbres. Il existe un isomorphisme de $A$-algèbres $B \simeq B'$ qui induit $e_0$. En particulier, deux $A$-algèbres locales noethériennes complètes, plates et formellement lisses, dont les fibres spéciales sont identifiées à une même $k$-algèbre $K$, sont isomorphes sur $A$, de façon compatible aux identifications. Si $f : A \to B$ est un homomorphisme local d'anneaux locaux noethériens avec $\mathfrak m_B = \mathfrak m_A B$, alors $f$ est formellement lisse pour la topologie $\mathfrak m_B$-adique si et seulement si $B$ est plat sur $A$ et l'extension résiduelle est séparable.
\end{theoreme}
\end{encadre}

\noindent La lissité formelle relève $B \to k \otimes_A B \simeq k \otimes_A B' = B'/\mathfrak m_A B'$ en $\varphi : B \to B'$, pas à pas le long des $B'/J^{n+1} \to B'/J^n$, $J = \mathfrak m_A B'$, puis par passage à la limite. Comme $\varphi$ est surjectif modulo $J$, que $B$ est complet et $B'$ séparé, $\varphi$ est surjectif ; il est injectif par le critère local de platitude (étiquette 00MK du Stacks Project), $B'$ étant plat et $\varphi$ injectif modulo $\mathfrak m_A$. Pour 3.12, le corollaire~3.9 ramène la lissité formelle à celle de la fibre spéciale, qui est ici le corps résiduel de~$B$, et la lissité formelle d'une extension de corps est sa séparabilité. Voir \texttt{exists\_algHom\_lift}, \texttt{bijective\_of\_lift}, \texttt{corollaire3\_10\_uniqueness}, \texttt{corollaire3\_12\_uniqueness} et \texttt{corollaire3\_12} dans \href{\leanblobmain/RingTheory/Folder22Uniqueness.lean}{\texttt{Folder22Uniqueness.\allowbreak{}lean}}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}. L'unicité demande moins que la page : seule la source doit être formellement lisse et seul le but plat, et $A$ n'a besoin d'être ni complet ni noethérien. L'isomorphisme n'est pas unique, un anneau de Cohen ayant des automorphismes qui induisent l'identité sur $K$, et la page ne le prétend pas.

\rubrique{Non démontré ici} La non-ramification et l'étalitude formelles pour des topologies préadiques, et leurs critères de relèvement ; les algèbres de Cohen et les numéros~3.2, 3.6, 3.8 et~3.11, l'existence dans le corollaire~3.10 pour $A$ non complet, les questions~3) et~4) des pages 19 et~20 ; le \q{a fortiori \ldots\ sur $k$} de la page~23 ; la seconde variante de la page~28, avec $a_1$ algébrique sur $\mathbb F$ ; les pages~1 à~8, 18 à~21, 25 et~27.
\section[IHÉS SGA\,6 1/5 : modules à $n$-présentation finie]{IHÉS SGA\,6 1/5 : modules à $n$-présentation finie, extensions, noyaux et facteurs directs\protect\verifie[\leanblobmain]{CategoryTheory/IhesSGA6_1_5}}\label{sec:ihes-sga6-1-5}

\rubrique{Le feuillet} Cette section ne porte pas sur une cote du fonds de Montpellier, mais sur une pièce du fonds Grothendieck--Illusie de l'IHÉS, \texttt{FG\_IL\_5\_SGA6\_1\_5}, que le site montre à l'onglet Illusie (\href{https://repo-archives.ihes.fr/FONDS_GROTHENDIECK_ILLUSIE/}{vue~1}). C'est un tapuscrit de treize feuillets, numérotés 22 à 34, écrit à la première personne ; des corrections à l'encre brune, noire et bleue y sont d'une main que les pages ne permettent pas d'identifier. Il contient les numéros 4 à 7 d'un texte plus long sur les $n$-présentations finies, et le catalogue de l'IHÉS le range parmi les pièces de SGA~6, avec la date \q{1966 ?}. Aucune lecture modernisée n'en a été faite : les énoncés ci-dessous sont lus sur la transcription des vues~1 à~5.

\rubrique{Conventions} \emph{L'idée.} Un module $M$ de type fini est un quotient d'un module libre de type fini : il y a une suite exacte $L_0 \to M \to 0$ avec $L_0 = A^k$. Il est de présentation finie si l'on peut, de plus, prolonger la suite en $L_1 \to L_0 \to M \to 0$ avec $L_1$ libre de type fini : un nombre fini de générateurs, et un nombre fini de relations entre eux. Rien n'empêche de continuer, avec un nombre fini de relations entre les relations, et ainsi de suite. Le tapuscrit appelle \emph{$n$-présentation finie} de $M$ une suite exacte
\[
  L_n \to L_{n-1} \to \cdots \to L_1 \to L_0 \to M \to 0
\]
de modules libres de type fini (définition~4.1). Il note $\underline C_n$ la classe des modules qui en ont une, et convient que $\underline C_n$ contient tous les modules si $n < 0$. Ainsi $\underline C_0$ est la classe des modules de type fini, $\underline C_1$ celle des modules de présentation finie, et
\[
  \underline C_0 \supset \underline C_1 \supset \underline C_2 \supset \cdots .
\]
Sur un anneau noethérien, la suite est constante à partir de $n = 0$, puisqu'un sous-module d'un module de type fini y est de type fini. Le tapuscrit en tire lui-même la remarque que ces classes ne servent que pour des anneaux non noethériens, qui interviennent en théorie de la descente même quand on part d'anneaux noethériens.

Le n\textsuperscript{o}\,4 se place dans une catégorie abélienne, avec une classe d'objets projectifs stable par sommes finies à la place des modules libres de type fini ; le n\textsuperscript{o}\,5 l'applique aux modules à gauche sur un anneau non nécessairement commutatif. On lit ici les énoncés du n\textsuperscript{o}\,4 dans le cas des modules.

\rubrique{Énoncés}
\begin{encadre}
\begin{enonce}[Tapuscrit, vues 1 à 5, énoncés 4.2 à 4.7~bis et n\textsuperscript{o}\,5, pour les modules\pisteresolue{FG_IL_5_SGA6_1_5-n-presentation-modules}]
Soient $A$ un anneau et $n \geq 0$ un entier.
\begin{itemize}
\item[(4.2)] Si $0 \to M' \to M \to M'' \to 0$ est une suite exacte avec $M'$ et $M''$ dans $\underline C_n$, alors $M$ est dans $\underline C_n$.
\item[(4.3)] Une somme directe finie de modules de $\underline C_n$ est dans $\underline C_n$.
\item[(4.4)] Si $0 \to R \to M_0 \to X \to 0$ est une suite exacte avec $M_0$ dans $\underline C_n$, alors $X$ est dans $\underline C_n$ si et seulement si $R$ est dans $\underline C_{n-1}$.
\item[(4.7~bis)] Un facteur direct d'un module de $\underline C_n$ est dans $\underline C_n$.
\item[(n\textsuperscript{o}\,5)] Les classes $\underline C_n$ ne changent pas si l'on demande seulement aux $L_i$ d'être projectifs de type fini.
\end{itemize}
\end{enonce}
\end{encadre}

\emph{Pourquoi le décalage d'indice dans 4.4.} Si $X$ est le quotient de $M_0$ par $R$, des générateurs de $M_0$ engendrent $X$, et les relations de $X$ sont celles de $M_0$ augmentées des éléments de $R$. Pour présenter $X$ jusqu'à l'étage $n$, il suffit donc de présenter $R$ jusqu'à l'étage $n - 1$ : chaque étage de $R$ fournit un étage de plus pour $X$. Dans le cas $n = 1$ avec $M_0 = A^k$, on retrouve un fait classique : $X$ est de présentation finie si et seulement si le noyau d'une surjection $A^k \to X$ est de type fini, et alors le noyau de toute surjection de ce genre l'est.

\emph{La démonstration.} Le tapuscrit démontre 4.2 par la construction \q{en fer à cheval} de Cartan et Eilenberg (chapitre~V, 2.2, de \cite{cartaneilenberg1956}), qui résout une extension à partir des résolutions des deux termes extrêmes. Il démontre 4.4 par récurrence sur $n$, en modifiant une présentation de $X$ jusqu'à ce qu'elle se relève en une surjection sur $M_0$ ; ce passage du feuillet~23 (vue~2) est encadré au crayon et barré, avec des mots biffés puis soulignés de tirets, et sa forme finale n'est pas sûre. La preuve vérifiée suit une autre route, qui tient en une seule construction.

\begin{lemme}\label{lem:ihes-sga6-1-5-coprod}
Soient $p : N \to M$ une surjection et $u : F \to M$ une surjection depuis un module projectif $F$. Il existe une surjection $g : \ker p \times F \to N$ dont le noyau est isomorphe à $\ker u$.
\end{lemme}

\begin{proof}
Comme $F$ est projectif, $u$ se relève en $h : F \to N$ avec $p \circ h = u$. On pose $g(a, b) = a + h(b)$. Pour $y \in N$, on choisit $b \in F$ tel que $u(b) = p(y)$ ; alors $a = y - h(b)$ est dans $\ker p$, et $g(a, b) = y$. Si $g(a, b) = 0$, on applique $p$ et l'on trouve $u(b) = 0$ ; de plus $a = -h(b)$ est déterminé par $b$. Inversement, pour $b \in \ker u$, le couple $(-h(b), b)$ est dans $\ker g$. L'application $(a, b) \mapsto b$ est donc un isomorphisme de $\ker g$ sur $\ker u$.
\end{proof}

\noindent On démontre alors, par récurrence sur $n$, les énoncés dans l'ordre suivant.

\emph{Le sens \q{il suffit} de 4.4 au rang $n + 1$, à partir de 4.2 au rang $n$.} Soient $0 \to R \to M_0 \to X \to 0$ exacte, $M_0 \in \underline C_{n+1}$ et $R \in \underline C_n$. On choisit une surjection $u : L_0 \to M_0$, avec $L_0$ libre de type fini et $\ker u \in \underline C_n$. Le noyau $S$ de la surjection composée $L_0 \to X$ est une extension de $R$ par $\ker u$ : la suite $0 \to \ker u \to S \to R \to 0$ est exacte. Par 4.2 au rang $n$, $S$ est dans $\underline C_n$, donc $X$ est dans $\underline C_{n+1}$. C'est le raisonnement de la vue~3.

\emph{4.2 au rang $n$.} Soit $0 \to M' \to M \to M'' \to 0$ exacte, avec $M'$ et $M''$ dans $\underline C_n$. On choisit une surjection $u : L_0 \to M''$ dont le noyau est dans $\underline C_{n-1}$. Le lemme~\ref{lem:ihes-sga6-1-5-coprod} donne une suite exacte $0 \to \ker u \to M' \times L_0 \to M \to 0$. Le produit $M' \times L_0$ est dans $\underline C_n$ (pour deux facteurs, on fait le produit des deux présentations, étage par étage). Le sens \q{il suffit} de 4.4 au rang $n$ conclut. Pour $n = 0$, $M$ est un quotient du module de type fini $M' \times L_0$.

\emph{4.7~bis.} Si $M$ est un facteur direct de $N \in \underline C_n$, la suite $0 \to M_1 \to N \to M \to 0$ est scindée, et le facteur complémentaire $M_1$ est lui aussi un facteur direct de $N$. Par récurrence, $M_1$ est dans $\underline C_{n-1}$, et le sens \q{il suffit} de 4.4 donne $M \in \underline C_n$. C'est l'argument de la vue~4, que le tapuscrit écrit en une ligne.

\emph{Le sens \q{il faut} de 4.4, sous une hypothèse plus faible.} Soit $0 \to R \to M_0 \to X \to 0$ exacte, avec $M_0 \in \underline C_{n-1}$ et $X \in \underline C_n$. On choisit une surjection $u : L_0 \to X$ dont le noyau est dans $\underline C_{n-1}$. Le lemme donne $0 \to \ker u \to R \times L_0 \to M_0 \to 0$. Par 4.2 au rang $n - 1$, $R \times L_0$ est dans $\underline C_{n-1}$, et $R$, qui en est un facteur direct, aussi, par 4.7~bis.

\emph{Le n\textsuperscript{o}\,5.} Un module projectif de type fini $P$ est un facteur direct d'un $A^k$, donc il est dans tous les $\underline C_n$ par 4.7~bis. Si $P \to M$ est une surjection de noyau dans $\underline C_n$, le sens \q{il suffit} de 4.4 donne $M \in \underline C_{n+1}$.

\begin{remarque}
Le sens \q{il faut} de 4.4 demande seulement $M_0 \in \underline C_{n-1}$, au lieu de $M_0 \in \underline C_n$. C'est la forme des trois énoncés \q{deux sur trois} pour une suite exacte courte $0 \to M' \to M \to M'' \to 0$ (Stacks, \href{https://stacks.math.columbia.edu/tag/064R}{064R} \cite{stacks}) : si $M'$ et $M''$ sont dans $\underline C_n$, $M$ aussi ; si $M \in \underline C_{n+1}$ et $M' \in \underline C_n$, alors $M'' \in \underline C_{n+1}$ ; si $M \in \underline C_n$ et $M'' \in \underline C_{n+1}$, alors $M' \in \underline C_n$. Les trois sont démontrés.
\end{remarque}

\rubrique{La preuve en Lean} La définition est faite par récurrence, ce qui est un choix de l'édition, le tapuscrit écrivant la suite exacte : \texttt{IsNPresented R n M} dit pour $n = 0$ que $M$ est de type fini, et au rang $n + 1$ qu'une surjection $R^k \to M$ a son noyau dans le rang $n$. L'anneau $R$ est quelconque, non nécessairement commutatif, comme au n\textsuperscript{o}\,5, et les modules sont pris dans l'univers de $R$, pour que les noyaux y restent. Aux rangs $0$ et $1$, la notion est celle de mathlib : \texttt{isNPresented\_zero\_iff} (\texttt{Module.Finite}) et \texttt{isNPresented\_one\_iff} (\texttt{Module.FinitePresentation}). Le lemme~\ref{lem:ihes-sga6-1-5-coprod} est \texttt{exists\_coprod}. La proposition~4.2 est \texttt{IsNPresented.of\_exact} ; le corollaire~4.3, pour deux facteurs, \texttt{IsNPresented.prod} ; la proposition~4.4, telle que la page l'énonce, \texttt{IsNPresented.iff\_of\_exact} ; les trois énoncés de la remarque, \texttt{IsNPresented.of\_exact}, \texttt{IsNPresented.of\_exact\_right} et \texttt{IsNPresented.of\_exact\_left} ; le corollaire~4.7~bis, \texttt{IsNPresented.of\_retract} ; le n\textsuperscript{o}\,5, \texttt{IsNPresented.of\_projective} et \texttt{IsNPresented.succ\_of\_projective}. Avec $M_0$ libre de type fini, \texttt{isNPresented\_succ\_iff\_forall} et \texttt{isNPresented\_succ\_iff\_exists} disent qu'un module est dans $\underline C_{n+1}$ si et seulement s'il est de type fini et que le noyau d'une, ou de toute, surjection depuis un module libre de type fini est dans $\underline C_n$ (Stacks \href{https://stacks.math.columbia.edu/tag/064U}{064U} et \href{https://stacks.math.columbia.edu/tag/064X}{064X}). Les noms sont ceux de \href{\leanblobmain/CategoryTheory/IhesSGA6_1_5.lean}{\texttt{IhesSGA6\_1\_5.\allowbreak{}lean}}.

\rubrique{Non démontré ici} Le cadre d'une catégorie abélienne du n\textsuperscript{o}\,4 ; les $\infty$-présentations et le corollaire~4.7 ; les corollaires~4.5 et~4.6, sur des suites exactes plus longues ; la proposition~4.8 et le corollaire~4.9, sur les foncteurs exacts et les foncteurs dérivés ; la suite du n\textsuperscript{o}\,5 (changement de base plat, localisation, résolutions finies, immersions régulières) et les n\textsuperscript{os}\,6 et~7 (présentation relative sur une algèbre, préschémas).
\section[Cote 67 : modules à involution et triples (P, Q, m)]{Cote 67 : modules à involution et triples $(P, Q, m)$\protect\verifie{RingTheory/Folder67}}\label{sec:67}

\rubrique{Le feuillet} La cote 67, \emph{Chirurgie des surfaces conformes : notes manuscrites (s.d., 1983-1984), lettres (1984)}, compte cent pages. Elle s'achève sur des notes consacrées aux courbes elliptiques réelles (pages~90 à~100). Une courbe elliptique réelle y revient à un réseau $\Pi$ de rang~$2$ muni d'une involution qui renverse l'orientation (page~92). Pour classer ces involutions, la page~90, datée \q{Déc 83}, fait un détour d'algèbre linéaire sur un anneau quelconque, \q{pas néc.}\ commutatif (mots lus avec doute par la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, là où l'on lisait \q{par exemple} ; \lot{67}{5}{90}). Elle considère les $k$-modules $M$ munis d'un automorphisme $\sigma$ tel que $\sigma^2 = \mathrm{id}$ et sur lesquels la multiplication par~$2$ est injective, et leur associe les triples $(P, Q, m)$. Elle établit $M_+ \cap M_- = 0$, $2M \subset M_+ \oplus M_-$, $M' \cap P = 2P$ et $M' \cap Q = 2Q$ pour $M' = 2M$, reconstitue $(M, \sigma)$ à partir du triple par l'isomorphisme $2\,\mathrm{id}_M : M \to M'$, et énonce la proposition. La page~91 en est le brouillon ; la page~99 en tire le cas du rang~$2$ sur un anneau principal (\lot{67}{5}{99}).

\rubrique{Conventions} Soit $k$ un anneau, non nécessairement commutatif. Un $k$-module $M$ est \emph{$2$-régulier} si $2x = 0$ entraîne $x = 0$ dans $M$ ; on note $2M$ l'image de la multiplication par~$2$, qui est un sous-module puisque $2$ est central. La catégorie $\mathcal I$ a pour objets les couples $(M, \sigma)$ d'un $k$-module $2$-régulier et d'un endomorphisme $k$-linéaire $\sigma$ tel que $\sigma^2 = \mathrm{id}$, et pour morphismes $(M, \sigma) \to (M', \sigma')$ les applications $k$-linéaires $f$ telles que $f\sigma = \sigma' f$. On pose $M_+ = \operatorname{Ker}(1 - \sigma)$ et $M_- = \operatorname{Ker}(1 + \sigma)$. La catégorie $\mathcal T$ a pour objets les triples $(P, Q, m)$ de deux $k$-modules $2$-réguliers et d'un sous-module $m$ de $P/2P \times Q/2Q$ tel que $(p, 0) \in m$ entraîne $p = 0$ et $(0, q) \in m$ entraîne $q = 0$ ; ses morphismes $(P, Q, m) \to (P', Q', m')$ sont les couples $(f, g)$ d'applications linéaires $P \to P'$, $Q \to Q'$ telles que $(\bar f \times \bar g)(m) \subset m'$, où $\bar f$, $\bar g$ sont les applications induites, qui existent puisque $f(2P) \subset 2P'$. Un sous-$k$-module de $P/2P \times Q/2Q$ est la même chose qu'un sous-$k/2k$-module, puisque $2$ annule ce produit. Pour un triple $T = (P, Q, m)$, on note $N_T \subset P \times Q$ l'image réciproque de $m$ : $(p, q) \in N_T$ si et seulement si $(\bar p, \bar q) \in m$.

\rubrique{Énoncés} \emph{L'idée.} Faute de pouvoir diviser par~$2$, on ne décompose pas $M$ en $M_+ \oplus M_-$, mais $2M$ y entre : $2x = (x + \sigma x) + (x - \sigma x)$. Le module $M$, isomorphe à $2M$ par la multiplication par~$2$, devient ainsi un sous-module de $P \times Q$ qui contient $2P \times 2Q$, et il est déterminé par son image $m$ dans $P/2P \times Q/2Q$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 90, \emph{proposition}\piste{67-involution-modules-triples}]
Soit $(M, \sigma)$ un objet de $\mathcal I$, et $P = M_+$, $Q = M_-$.
\begin{enumerate}
\item $P \cap Q = 0$ ; $x + \sigma x \in P$ et $x - \sigma x \in Q$ pour tout $x \in M$ ; $P \cap 2M = 2P$ et $Q \cap 2M = 2Q$.
\item Soit $m$ l'image dans $P/2P \times Q/2Q$ de $\{(p, q) \in P \times Q \mid p + q \in 2M\}$. Pour $p \in P$, $q \in Q$, on a $(\bar p, \bar q) \in m$ si et seulement si $p + q \in 2M$, et $(P, Q, m)$ est un objet de $\mathcal T$.
\item Le foncteur $B : \mathcal T \to \mathcal I$, $(P, Q, m) \mapsto (N_T, \mathrm{id}_P \times (-\mathrm{id}_Q))$, est une équivalence de catégories. L'application $x \mapsto (x + \sigma x, x - \sigma x)$ est un isomorphisme de $(M, \sigma)$ sur $B(P, Q, m)$ ; un quasi-inverse de $B$ envoie donc $(M, \sigma)$ sur un triple isomorphe à $(M_+, M_-, m)$, et le foncteur $(M, \sigma) \mapsto (P, Q, m)$ de la page est une équivalence.
\end{enumerate}
Aucune hypothèse de finitude ni de projectivité n'est faite sur $M$, $P$ ou $Q$.
\end{theoreme}
\end{encadre}

\begin{proof}[Démonstration de (1)]
Si $x \in P \cap Q$, on a $\sigma x = x$ et $\sigma x = -x$, donc $2x = x + x = x - x = 0$, et $x = 0$ par $2$-régularité. Comme $\sigma^2 = \mathrm{id}$, $\sigma(x + \sigma x) = \sigma x + x$ et $\sigma(x - \sigma x) = -(x - \sigma x)$. Soit $p \in P$ avec $p = 2y$, $y \in M$ : alors $2\sigma y = \sigma(2y) = \sigma p = p = 2y$, donc $\sigma y = y$ par $2$-régularité, et $y \in P$, d'où $p \in 2P$. De même, si $q \in Q$ et $q = 2y$, alors $2\sigma y = -q = 2(-y)$, donc $\sigma y = -y$ et $y \in Q$. Les inclusions inverses $2P \subset P \cap 2M$, $2Q \subset Q \cap 2M$ sont claires.
\end{proof}

\begin{proof}[Démonstration de (2)]
Si $(\bar p, \bar q) \in m$, il existe $(p', q')$ avec $p' + q' \in 2M$, $p' - p \in 2P$ et $q' - q \in 2Q$ ; comme $2P$ et $2Q$ sont contenus dans $2M$, $p + q = (p' + q') - (p' - p) - (q' - q)$ est dans $2M$. La réciproque est la définition de $m$. Les modules $P$ et $Q$ sont $2$-réguliers comme sous-modules de $M$. Si $(\bar p, 0) \in m$, alors $(\bar p, \bar 0) \in m$, donc $p = p + 0 \in 2M$, donc $p \in 2P$ par~(1), c'est-à-dire $\bar p = 0$ ; de même pour $Q$.
\end{proof}

\begin{proof}[Démonstration de (3)]
\emph{Le foncteur.} Pour $T = (P, Q, m)$, l'application $\tau = \mathrm{id}_P \times (-\mathrm{id}_Q)$ conserve $N_T$, car $-\bar q = \bar q$ dans $Q/2Q$ (puisque $-q - q = 2(-q)$) ; on a $\tau^2 = \mathrm{id}$, et $N_T$ est $2$-régulier comme sous-module de $P \times Q$. Un morphisme $(f, g)$ envoie $N_T$ dans $N_{T'}$ par la condition $(\bar f \times \bar g)(m) \subset m'$, et $f \times g$ commute à $\tau$ ; c'est le foncteur $B$. Pour $p \in P$ et $q \in Q$, $(2p, 0)$ et $(0, 2q)$ sont dans $N_T$, car leurs classes sont nulles.

\emph{Fidélité.} Si $B(f, g) = B(f', g')$, on évalue en $(2p, 0)$ : $2f(p) = 2f'(p)$, donc $f(p) = f'(p)$ par $2$-régularité de $P'$ ; de même $g = g'$ en évaluant en $(0, 2q)$.

\emph{Plénitude.} Soit $h : B(T) \to B(T')$ un morphisme de $\mathcal I$, $T' = (P', Q', m')$. Pour $p \in P$, posons $h(2p, 0) = (a, b)$. Comme $(2p, 0)$ est fixe par $\tau$, $(a, -b) = \tau h(2p, 0) = h(2p, 0) = (a, b)$, donc $2b = b + b = b - b = 0$ et $b = 0$. Comme $(a, 0) \in N_{T'}$, $(\bar a, 0) \in m'$, donc $\bar a = 0$ et $a \in 2P'$. La multiplication par~$2$ étant un isomorphisme linéaire de $P'$ sur $2P'$, on pose $f(p) = a/2$ ; $f$ est linéaire, comme composé de $p \mapsto h(2p, 0)$, de la première projection et de cet inverse. De même, $(0, 2q)$ étant changé de signe par $\tau$, $h(0, 2q) = (0, c)$ avec $c \in 2Q'$, et l'on pose $g(q) = c/2$. Pour $(p, q) \in N_T$, on a $2(p, q) = (2p, 0) + (0, 2q)$ dans $N_T$, donc
\[
2\,h(p, q) = h(2p, 0) + h(0, 2q) = (2f(p), 0) + (0, 2g(q)) = 2\,(f(p), g(q)),
\]
et $h(p, q) = (f(p), g(q))$ par $2$-régularité de $P' \times Q'$. En particulier, si $(\bar p, \bar q) \in m$, alors $(p, q) \in N_T$ et $(f(p), g(q)) = h(p, q) \in N_{T'}$, c'est-à-dire $(\overline{f(p)}, \overline{g(q)}) \in m'$ : $(f, g)$ est un morphisme de $\mathcal T$, et $B(f, g) = h$.

\emph{Essentielle surjectivité.} Soit $(M, \sigma)$ un objet de $\mathcal I$ et $T = (M_+, M_-, m)$ le triple de~(2). L'application $\varphi(x) = (x + \sigma x, x - \sigma x)$ est linéaire de $M$ dans $M_+ \times M_-$ par~(1), à valeurs dans $N_T$ par~(2), puisque $(x + \sigma x) + (x - \sigma x) = 2x$. Elle commute aux involutions : $\varphi(\sigma x) = (\sigma x + x, \sigma x - x) = \tau \varphi(x)$. Elle est injective : si $\varphi(x) = \varphi(y)$, alors $2x = (x + \sigma x) + (x - \sigma x) = 2y$, et $x = y$. Elle est surjective : si $(p, q) \in N_T$, alors $p + q \in 2M$ par~(2), soit $p + q = 2x$ ; on a $2\sigma x = \sigma p + \sigma q = p - q$, donc $2(x + \sigma x) = 2p$ et $2(x - \sigma x) = 2q$, d'où $\varphi(x) = (p, q)$. Un morphisme de $\mathcal I$ dont l'application sous-jacente est bijective est un isomorphisme, car son inverse commute encore aux involutions ; donc $(M, \sigma) \simeq B(T)$.

Un foncteur fidèle, plein et essentiellement surjectif est une équivalence. Si $C$ en est un quasi-inverse, $B(C(M, \sigma)) \simeq (M, \sigma) \simeq B(M_+, M_-, m)$, et, comme $B$ est pleinement fidèle, $C(M, \sigma) \simeq (M_+, M_-, m)$.
\end{proof}

\begin{remarque}
L'énoncé tient tel que la piste le formule, pour un anneau quelconque, commutatif ou non, sans hypothèse de finitude ni de projectivité. Seule la $2$-régularité sert, à trois endroits : pour $P \cap Q = 0$ ; pour $P \cap 2M = 2P$ et $Q \cap 2M = 2Q$, qui font que $m$ rencontre trivialement chaque facteur ; et pour la plénitude, où un morphisme $h$ est déterminé par sa restriction à $2P \times 2Q$, parce que $2N_T \subset 2P \times 2Q$ et que le but est $2$-régulier. La démonstration suit la page. La reconstruction de $(M, \sigma)$ y est l'isomorphisme $\varphi$, multiplication par~$2$ de $M$ sur $M' = 2M$ lue dans $P \oplus Q$.
\end{remarque}

\begin{remarque}
La vérification énonce l'équivalence dans le sens $B : \mathcal T \to \mathcal I$ de la reconstruction. Elle en déduit le foncteur de la page, $(M, \sigma) \mapsto (P, Q, m)$, comme quasi-inverse, à isomorphisme près sur chaque objet. La page ne définit pas les morphismes de triples. On a pris les couples $(f, g)$ tels que $(\bar f \times \bar g)(m) \subset m'$, c'est-à-dire ceux pour lesquels $f \times g$ envoie $M'$ dans $M'$. La condition sur $m$, que la page écrit $m \cap P/2P = 0$, $m \cap Q/2Q = 0$, est prise telle quelle ; sa traduction en graphe d'un isomorphisme entre un sous-module de $P/2P$ et un sous-module de $Q/2Q$ n'est pas formalisée.
\end{remarque}

\rubrique{Non démontré ici} La description de $m$ comme graphe d'un isomorphisme $p' \simeq q'$ ; le corollaire de la page~90 ($M$ projectif de rang~$2$, $k$ connexe), en partie illisible ; le corollaire de la page~99 (deux classes d'involutions $\neq \pm 1$ dans $\mathrm{GL}_2(k)$, pour $k$ principal et $k/2k$ un corps, sous la réserve de la page que $k^* \to (k/2k)^*$ soit surjectif) et les deux types de réseaux de la page~92 ; le reste du dossier (chirurgie et métriques canoniques des surfaces conformes).

\part{Catégories et foncteurs}
\lettres{Les lettres du fonds sur les catégories monoïdales sont postérieures à la datation de la cote 19. Le 27 août 1974, il transpose pour Deligne les Gr-catégories de Hoàng Xuân Sính dans le langage des champs (\lot{103}{1}{8}). Le 5 février 1975, il écrit à Lawrence Breen sur les 2-catégories de Picard strictes, les gerbes et les liens (\lot{134-2}{2}{38}).}
\section[Cote 19 : le théorème de comonadicité 1.12, la comonade sur une base produit le théorème de Gabriel--Popescu et les chaînes d'adjoints]{Cote 19 : le théorème de comonadicité 1.12, la comonade sur une base produit, le théorème de Gabriel--Popescu et les chaînes d'adjoints\protect\verifie{CategoryTheory/Folder19}}\label{sec:19}

\rubrique{Le feuillet} La cote 19, \emph{Topos : notes manuscrites (s.d.)}, quatre-vingt-quinze pages que l'inventaire date \q{[à partir de 1958-1973]}, est un dossier de travail en neuf liasses. La première, « Tapis cartésiens » (pages~3 à~11), étudie la comonade d'une adjonction et ses coalgèbres. La page~4 énonce le \q{Théorème 1.12}, suivi d'un nom propre que la transcription lit \q{Beck} avec doute. Elle écrit \q{il faut et il suffit} pour~b), et porte en marge la restriction \q{il suffit de regarder les doubles flèches $u, v$ de $A$ telles que $\mathrm{Ker}(f(u), f(v))$ existe \quad (condition C)} (\lot{19}{1}{4}). La deuxième liasse, « Cohomologie relative », s'ouvre pages~14 et~15 sur la représentabilité. Pour une catégorie à générateur $U$, elle affirme une équivalence avec les modules sur $\mathrm{End}(U)$, \q{[détails laissés au lecteur]} (\lot{19}{1}{15}).

\rubrique{Conventions} On note, comme la lecture, $f : A \to B$ l'adjoint à gauche de $g : B \to A$, $\eta : \mathrm{id}_A \to gf$ l'unité, $\varepsilon : fg \to \mathrm{id}_B$ la coünité, et $\varphi = fg$ la comonade, de comultiplication $\delta_X = f(\eta_{gX})$. Une $\varphi$-coalgèbre est un couple $(X, a)$, $a : X \to \varphi X$, tel que $\varepsilon_X \circ a = 1_X$ et $\delta_X \circ a = \varphi(a) \circ a$ ; un morphisme $(X, a) \to (X', a')$ est une flèche $t : X \to X'$ telle que $a' \circ t = \varphi(t) \circ a$. Le foncteur de comparaison $h : A \to \varphi\text{-}\mathbf{Coalg}$ envoie $Y$ sur $(fY, f(\eta_Y))$ et $\psi$ sur $f(\psi)$. Le \emph{noyau} $\mathrm{Ker}(u, v)$ d'une double flèche est son égalisateur, et $f$ \emph{y commute} s'il envoie un noyau de $(u, v)$ sur un noyau de $(fu, fv)$. On utilise les identités triangulaires $\varepsilon_{fY} \circ f(\eta_Y) = 1$ et $g(\varepsilon_X) \circ \eta_{gX} = 1$, et la bijection d'adjonction $t \mapsto t^\flat = g(t) \circ \eta_Y$, de $\operatorname{Hom}_B(fY, X)$ sur $\operatorname{Hom}_A(Y, gX)$, d'inverse $s \mapsto \varepsilon_X \circ f(s)$.

\begin{definition}
Le foncteur $f$ vérifie la \emph{condition~C} si, pour toute double flèche $(u, v)$ de $A$ telle que $\mathrm{Ker}(fu, fv)$ existe, $\mathrm{Ker}(u, v)$ existe et $f$ y commute. Un triplet $(e, s, t)$ formé de $e : E \to Y$, $s : Y \to E$ et $t : Z \to Y$ est un \emph{noyau scindé} de $u, v : Y \rightrightarrows Z$ si $ue = ve$, $se = 1_E$, $tu = 1_Y$ et $tv = es$. Une double flèche $(u, v)$ de $A$ est \emph{$f$-scindée} si $(fu, fv)$ admet un noyau scindé.
\end{definition}

\rubrique{Énoncés}

\begin{enonce}[Théorème 1.12, page 4]
Soit $f \dashv g$ une adjonction, $\varphi = fg$, et $h$ le foncteur de comparaison.
\begin{enumerate}
\item[a)] Si les noyaux de doubles flèches existent dans $A$ et si $f$ y commute, alors $h$ est essentiellement surjectif.
\item[b)] $h$ est une équivalence si et seulement si $f$ est conservatif et si, pour toute double flèche $(u, v)$ de $A$ telle que $\mathrm{Ker}(fu, fv)$ existe, $\mathrm{Ker}(u, v)$ existe et $f$ y commute.
\end{enumerate}
La restriction portée en marge (il suffit de considérer les doubles flèches $(u, v)$ dont l'image par $f$ a un noyau) est la condition~C.
\end{enonce}

\begin{lemme}\label{lem:19-scinde}
Si $(e, s, t)$ est un noyau scindé de $(u, v)$, alors $e$ est un noyau de $(u, v)$, et l'image de $(e, s, t)$ par tout foncteur est un noyau scindé de l'image de $(u, v)$.
\end{lemme}

\begin{proof}
Soit $z : T \to Y$ avec $uz = vz$. Alors $z = tuz = tvz = e(sz)$, donc $z$ se factorise par $e$, et de façon unique, puisque $ez' = ez''$ entraîne $z' = sez' = sez'' = z''$. Les quatre conditions sont des égalités entre composés, qu'un foncteur conserve.
\end{proof}

Un noyau scindé se dessine ainsi, les flèches $s$ et $t$ allant en sens inverse :
\[
\begin{tikzcd}[column sep=huge]
E \arrow[r, "e"] & Y \arrow[l, bend left=40, "s"] \arrow[r, shift left, "u"] \arrow[r, shift right, "v"'] & Z \arrow[l, bend left=40, "t"]
\end{tikzcd}
\qquad ue = ve, \quad se = 1_E, \quad tu = 1_Y, \quad tv = es.
\]

\begin{lemme}\label{lem:19-paire}
Pour toute coalgèbre $(X, a)$, la double flèche $(\eta_{gX}, g(a)) : gX \rightrightarrows gfgX$ est $f$-scindée : $(a, \varepsilon_X, \varepsilon_{fgX})$ est un noyau scindé de $(f(\eta_{gX}), fg(a))$. Elle est de plus coréflexive : $g(\varepsilon_X)$ est une rétraction commune de $\eta_{gX}$ et de $g(a)$.
\end{lemme}

\begin{proof}
On a $f(\eta_{gX}) \circ a = \delta_X \circ a = \varphi(a) \circ a = fg(a) \circ a$ par coassociativité ; $\varepsilon_X \circ a = 1_X$ par l'axiome de coünité ; $\varepsilon_{fgX} \circ f(\eta_{gX}) = 1$ par l'identité triangulaire en $gX$ ; et $\varepsilon_{fgX} \circ fg(a) = a \circ \varepsilon_X$ par naturalité de $\varepsilon$. Enfin $g(\varepsilon_X) \circ g(a) = g(\varepsilon_X \circ a) = 1$ et $g(\varepsilon_X) \circ \eta_{gX} = 1$.
\end{proof}

\begin{lemme}\label{lem:19-comp}
Supposons que, pour toute coalgèbre $(X, a)$, la double flèche $(\eta_{gX}, g(a))$ ait un noyau $e_X : R(X, a) \to gX$ et que $f$ y commute.
\begin{enumerate}
\item Pour tout $Y \in A$, $t \mapsto t^\flat$ induit une bijection entre les morphismes de coalgèbres $hY \to (X, a)$ et les flèches $k : Y \to R(X, a)$, par $t^\flat = e_X \circ k$.
\item Pour toute coalgèbre $(X, a)$, la flèche $\theta = \varepsilon_X \circ f(e_X)$ est un isomorphisme de coalgèbres de $h(R(X, a))$ sur $(X, a)$ ; en particulier $h$ est essentiellement surjectif.
\item Si de plus $f$ est conservatif, $h$ est une équivalence.
\end{enumerate}
\end{lemme}

\begin{proof}
(1) Soit $t : fY \to X$. Les transposées des deux membres de $a \circ t = \varphi(t) \circ f(\eta_Y)$ sont $g(a) \circ t^\flat$ et, puisque $\varphi(t) \circ f(\eta_Y) = f(t^\flat)$, $gf(t^\flat) \circ \eta_Y = \eta_{gX} \circ t^\flat$ par naturalité de $\eta$. La transposition étant bijective, $t$ est un morphisme de coalgèbres si et seulement si $t^\flat$ égalise $(\eta_{gX}, g(a))$, c'est-à-dire se factorise, de façon unique, par $e_X$.

(2) Posons $E = R(X, a)$. Par~(1) appliqué à $k = 1_E$, la flèche $\theta$, de transposée $e_X$, est un morphisme de coalgèbres $hE \to (X, a)$, et $a \circ \theta = \varphi(\theta) \circ f(\eta_E) = f(\theta^\flat) = f(e_X)$. Or $a$ est un noyau de $(f(\eta_{gX}), fg(a))$ par les lemmes~\ref{lem:19-scinde} et~\ref{lem:19-paire}, et $f(e_X)$ en est un par hypothèse ; donc $\theta$ est un isomorphisme. Son inverse est un morphisme de coalgèbres :
\[
\varphi(\theta^{-1}) \circ a = \varphi(\theta^{-1}) \circ a \circ \theta \circ \theta^{-1} = \varphi(\theta^{-1}) \circ \varphi(\theta) \circ f(\eta_E) \circ \theta^{-1} = f(\eta_E) \circ \theta^{-1}.
\]

(3) Soit $Y' \in A$. La flèche $\eta_{Y'}$ égalise $(\eta_{gfY'}, gf(\eta_{Y'}))$, par naturalité de $\eta$ ; c'est la double flèche attachée à la coalgèbre $hY' = (fY', f(\eta_{Y'}))$, et l'on a donc $\eta_{Y'} = e_{hY'} \circ k_{Y'}$ pour une flèche $k_{Y'} : Y' \to R(hY')$. Appliquons $f$ : $f(\eta_{Y'})$ est un noyau de l'image de cette double flèche (lemmes~\ref{lem:19-scinde} et~\ref{lem:19-paire}, avec $a = f(\eta_{Y'})$), $f(e_{hY'})$ aussi par hypothèse, et $f(e_{hY'}) \circ f(k_{Y'}) = f(\eta_{Y'})$ ; donc $f(k_{Y'})$ est un isomorphisme, et $k_{Y'}$ aussi, $f$ étant conservatif. Pour $\psi : Y \to Y'$, la transposée de $h(\psi) = f(\psi)$ est $gf(\psi) \circ \eta_Y = \eta_{Y'} \circ \psi = e_{hY'} \circ (k_{Y'} \circ \psi)$ : dans la bijection~(1), $h(\psi)$ correspond à $k_{Y'} \circ \psi$. Comme $\psi \mapsto k_{Y'} \circ \psi$ est bijective, $h$ est pleinement fidèle ; il est essentiellement surjectif par~(2), c'est donc une équivalence.
\end{proof}

\begin{proof}[Démonstration de a) et de la suffisance de b)]
Si $f$ vérifie la condition~C, chaque double flèche $(\eta_{gX}, g(a))$ a un noyau auquel $f$ commute, puisque son image a un noyau (lemmes~\ref{lem:19-paire} et~\ref{lem:19-scinde}). Le lemme~\ref{lem:19-comp}\,(2) donne alors a) sous la forme de la marge, et la forme du texte s'en déduit, car si tous les noyaux existent dans $A$ et que $f$ y commute, la condition~C est vérifiée. Si de plus $f$ est conservatif, $h$ est une équivalence par le lemme~\ref{lem:19-comp}\,(3).
\end{proof}

\begin{proof}[La nécessité de b) est fausse]
Soit $B$ la catégorie des couples d'ensembles $(X, Y)$, et $A$ la sous-catégorie pleine des couples tels que $Y \neq \varnothing$ entraîne $X \neq \varnothing$ ; $f$ est l'inclusion. Posons $g(X, Y) = (X, Y)$ si $X \neq \varnothing$ et $g(X, Y) = (\varnothing, \varnothing)$ sinon ; $g(X, Y)$ est dans $A$. Pour $(X', Y') \in A$, une flèche $(p, q) : (X', Y') \to (X, Y)$ de $B$ se factorise de façon unique par $g(X, Y) \to (X, Y)$ : si $Y' \neq \varnothing$, alors $X' \neq \varnothing$, donc $X \neq \varnothing$ ; si $Y' = \varnothing$, $q$ est l'application vide. Ainsi $f \dashv g$, et $f$ est une inclusion coréflexive. Une telle inclusion est pleinement fidèle, donc conservative, et elle est comonadique, résultat classique : la comonade est idempotente, et ses coalgèbres sont, à isomorphisme près, les objets de $A$. Le foncteur $h$ est donc une équivalence.

Mais $f$ ne vérifie pas la condition~C. Soient $u, v : (\ast, \ast) \rightrightarrows (\{0, 1\}, \ast)$ les flèches de $A$ qui envoient le point de la première composante sur $0$ et sur $1$ et sont l'identité sur la seconde. Leur noyau dans $B$ existe, c'est $(\varnothing, \ast)$. Si $K \to (\ast, \ast)$ était un noyau de $(u, v)$ dans $A$ auquel $f$ commute, $K$ serait isomorphe à $(\varnothing, \ast)$, de seconde composante non vide ; étant dans $A$, il aurait un point $x$ dans sa première composante, et $u$ et $v$ l'enverraient sur le même élément, c'est-à-dire $0 = 1$ : c'est absurde. Le noyau de $(u, v)$ dans $A$ est $(\varnothing, \varnothing)$, et $f$ n'y commute pas.
\end{proof}

\begin{enonce}[Théorème de Beck, forme exacte]
Le foncteur $h$ est une équivalence si et seulement si $f$ est conservatif et si, pour toute double flèche $f$-scindée $(u, v)$ de $A$, $\mathrm{Ker}(u, v)$ existe et $f$ y commute.
\end{enonce}

\noindent L'équivalence est démontrée dans le fichier de la section (\texttt{beck\_iff}), à partir des deux implications que mathlib contient séparément.

\noindent\emph{Une base produit.} Les pages~7 à~11 reprennent la comonade d'une adjonction quand la base est un produit $B = \prod_{i \in I} B_i$ : $f$ est une famille $f_i : A \to B_i$, $g$ envoie $(X_i)$ sur $\prod_i g_i(X_i)$, et la page pose $\varphi_{ji} = f_j g_i$ en supposant \q{que les $f_{j}$ commutent aux produits de type $I$ (p. ex. $f_{j}$ exacts ; ou $I$ fini)} (\lot{19}{1}{7}). Les données de la comonade y deviennent (3.9) $\bar\alpha_k = \alpha_k(X_k) \circ \mathrm{pr}_k$ et $\bar\lambda_{kji} = \lambda_{kji}(X_i) \circ \mathrm{pr}_i$, avec $\lambda_{kji} : \varphi_{ki} \to \varphi_{kj}\varphi_{ji}$ venu de l'unité $\mathrm{id} \to g_j f_j$ ; la marge note que $\lambda_{iii}$ est $\lambda_i$, et le cas de deux facteurs, $g'$, $g''$ pleinement fidèles, ne laisse que $\varphi'$, $\varphi''$, $\lambda'$, $\lambda''$ (\lot{19}{1}{9}). On se donne ici des adjonctions $f_i \dashv g_i$, $f_i : A \to B_i$, et l'on suppose que $A$ a les produits indexés par $I$ ; on note $\eta_i$, $\varepsilon_i$ leurs unités et coünités, $\mathrm{pr}_i$ les projections de $\prod_i g_i(X_i)$, et $\lambda_{kji}(X) = f_k(\eta_{j, g_i X}) : f_k g_i X \to f_k g_j f_j g_i X$.

\begin{enonce}[Pages 7 et 8, la matrice de la comonade\piste{19-comonad-matrix-product-base}]\leavevmode
\begin{enumerate}
\item Le foncteur $f = (f_i) : A \to \prod_i B_i$ est adjoint à gauche de $g$, $g((X_i)) = \prod_i g_i(X_i)$ ; l'unité a pour composantes les $\eta_i$, et la coünité en $(X_i)$ a pour composante $j$ la flèche $\varepsilon_{j, X_j} \circ f_j(\mathrm{pr}_j)$.
\item Si $f_j$ commute aux produits indexés par $I$, la composante $j$ de $\varphi((X_i))$ est un produit des $\varphi_{ji}(X_i)$, de projections les $f_j(\mathrm{pr}_i)$.
\item Sans autre hypothèse, la coünité de $\varphi$ a pour composante $k$ la flèche $\varepsilon_{k, X_k} \circ f_k(\mathrm{pr}_k)$, et la composante $k$ de la comultiplication $\delta$ vérifie, pour tous $j$ et $i$,
\[
f_k g_j f_j(\mathrm{pr}_i) \circ f_k(\mathrm{pr}_j) \circ \delta_k = \lambda_{kji}(X_i) \circ f_k(\mathrm{pr}_i) :
\]
c'est (3.9). Si tous les $f_j$ commutent aux produits indexés par $I$, ces égalités caractérisent $\delta_k$.
\item Pour $i = j = k$, $\lambda_{iii}$ est la comultiplication de la comonade $\varphi_i = f_i g_i$.
\end{enumerate}
\end{enonce}

L'adjonction du point~1, et la comonade vue comme une matrice de foncteurs $\varphi_{ji} = f_j g_i : B_i \to B_j$ (ici pour $I = \{1, 2\}$) :
\[
\begin{tikzcd}[column sep=huge]
A \arrow[r, shift left=1.2ex, "{f = (f_i)}"] & \prod_i B_i \arrow[l, shift left=1.2ex, "{g = \prod_i g_i}"]
\end{tikzcd}
\qquad
\varphi \leftrightarrow \begin{pmatrix} f_1 g_1 & f_1 g_2 \\ f_2 g_1 & f_2 g_2 \end{pmatrix}.
\]

\begin{proof}
(1) La bijection $\operatorname{Hom}(fY, (X_i)) = \prod_i \operatorname{Hom}(f_i Y, X_i) \simeq \prod_i \operatorname{Hom}(Y, g_i X_i) \simeq \operatorname{Hom}(Y, \prod_i g_i X_i)$ est naturelle en $Y$ et en $(X_i)$, composante par composante ; l'unité est l'image de l'identité, c'est-à-dire la flèche de composantes $\eta_{i, Y}$, et la coünité l'image réciproque de l'identité, de composante $j$ la transposée de $\mathrm{pr}_j$, soit $\varepsilon_{j, X_j} \circ f_j(\mathrm{pr}_j)$.

(2) Le cône $(\mathrm{pr}_i)$ est un produit dans $A$, et $f_j$ envoie un produit sur un produit : le cône $(f_j(\mathrm{pr}_i))$ de sommet $f_j(\prod_i g_i X_i)$ est un produit de la famille $f_j g_i(X_i)$.

(3) La coünité de $\varphi$ est celle de l'adjonction, calculée en~(1). La composante $k$ de $\delta$ est $f_k(\eta_{gX})$, où $\eta$ est l'unité de~(1), dont la composante $j$ est $\eta_j$. Donc $\delta_k$ suivie de $f_k(\mathrm{pr}_j)$ puis de $f_k g_j f_j(\mathrm{pr}_i)$ vaut $f_k\bigl(g_j f_j(\mathrm{pr}_i) \circ \eta_{j, gX}\bigr) = f_k\bigl(\eta_{j, g_i X_i} \circ \mathrm{pr}_i\bigr)$, par naturalité de $\eta_j$, c'est-à-dire $\lambda_{kji}(X_i) \circ f_k(\mathrm{pr}_i)$. Si les $f_j$ commutent aux produits indexés par $I$, $f_k(\prod_j g_j f_j g X)$ est un produit de projections $f_k(\mathrm{pr}_j)$ ; $g_j$, adjoint à droite, commute aux produits, si bien que $f_k g_j f_j(\prod_i g_i X_i)$ est un produit de projections $f_k g_j f_j(\mathrm{pr}_i)$. Deux flèches qui ont les mêmes composées avec toutes ces projections sont égales.

(4) $\lambda_{iii}(X) = f_i(\eta_{i, g_i X})$ est, par définition, la comultiplication de $f_i g_i$.
\end{proof}

\begin{enonce}[Pages 7 à 9, les cas dégénérés et les deux facteurs\piste{19-comonad-matrix-product-base}]
Supposons les $g_i$ pleinement fidèles.
\begin{enumerate}
\item $\varepsilon_i : \varphi_{ii} \to \mathrm{id}_{B_i}$ est un isomorphisme ; $\lambda_{kki}$ et $\lambda_{kjj}$ sont des isomorphismes pour tous $i, j, k$.
\item Pour $i \neq j$, $\lambda_{iji} = \lambda' \circ \varepsilon_i$, où $\lambda' = \lambda_{iji} \circ \varepsilon_i^{-1} : \mathrm{id}_{B_i} \to \varphi_{ij}\varphi_{ji}$.
\item Pour deux facteurs, $B = B' \times B''$, $\varphi' = f' g''$, $\varphi'' = f'' g'$ : si $f'$ commute aux produits binaires, la composante $B'$ de $\varphi(X', X'')$ est un produit de $X'$ et de $\varphi'(X'')$, de projections $\varepsilon'_{X'} \circ f'(\mathrm{pr}')$ et $f'(\mathrm{pr}'')$ ; de même, si $f''$ y commute, la composante $B''$ est un produit de $\varphi''(X')$ et de $X''$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Un adjoint à droite pleinement fidèle a une coünité inversible. L'identité triangulaire $\varepsilon_{k, f_k Y} \circ f_k(\eta_{k, Y}) = 1$ montre alors que $f_k(\eta_{k, Y})$ est l'inverse de $\varepsilon_{k, f_k Y}$ ; avec $Y = g_i X$, c'est $\lambda_{kki}(X)$. L'autre identité, $g_j(\varepsilon_{j, X}) \circ \eta_{j, g_j X} = 1$, montre que $\eta_{j, g_j X}$ est l'inverse de $g_j(\varepsilon_{j, X})$, et $\lambda_{kjj}(X) = f_k(\eta_{j, g_j X})$ est inversible.

(2) C'est la définition de $\lambda'$.

(3) Par~(2) de l'énoncé précédent, la composante $B'$ de $\varphi(X', X'')$ est un produit de $f'g'(X')$ et de $f'g''(X'')$ ; remplacer la première projection par sa composée avec l'isomorphisme $\varepsilon'_{X'}$ donne encore un produit, de facteurs $X'$ et $\varphi'(X'')$. De même pour $B''$.
\end{proof}

\noindent\emph{L'idée.} Un adjoint à gauche commute aux sommes, non aux produits, même finis. Avec $f_i(Y) = \{0,1\} \times Y$, le produit des $g_i(\ast)$ est un point, dont $f_j$ fait un ensemble à deux éléments, alors que le produit des deux $\varphi_{ji}(\ast)$ en a quatre.

\begin{encadre}
\begin{contrexemple}[Page 7, « ou $I$ fini »\piste{19-comonad-matrix-product-base}]
Il existe des adjonctions $f_i \dashv g_i$, avec $I$ à deux éléments, pour lesquelles la composante $j$ de $\varphi((X_i))$ n'est isomorphe au produit des $\varphi_{ji}(X_i)$ pour aucun choix d'isomorphisme.
\end{contrexemple}
\end{encadre}

\begin{proof}
Prenons $I = \{0, 1\}$, $A = B_0 = B_1$ la catégorie des ensembles, $f_i(Y) = \{0,1\} \times Y$ et $g_i(X) = X^{\{0,1\}}$, l'adjonction étant la curryfication, et $X_0 = X_1 = \ast$. Alors $g_i(\ast) = \ast$, $\prod_i g_i(X_i) = \ast$ et la composante $j$ de $\varphi(X)$ est $\{0,1\} \times \ast$, à deux éléments, tandis que $\prod_i \varphi_{ji}(X_i) = (\{0,1\} \times \ast)^2$ en a quatre.
\end{proof}

\begin{remarque}
La page suppose que les $f_j$ commutent aux produits indexés par $I$  : c'est l'hypothèse qui sert, et elle suffit. Elle en donne deux exemples. Le premier est juste : un foncteur exact à gauche commute aux produits finis. Le second est faux : un adjoint à gauche ne commute pas en général aux produits finis, et l'exemple ci-dessus est un cas où la formule $\mathrm{pr}_j\,\varphi((X_i)) = \prod_i \varphi_{ji}(X_i)$ est fausse avec $I$ fini. La lecture reprend la parenthèse de la page (« ce qui est automatique si $I$ est fini, ou si les $f_j$ sont exacts »). Il faut l'exactitude, ou directement la commutation aux produits.
\end{remarque}

\begin{remarque}
Les formules (3.9) ne demandent aucune hypothèse : elles décrivent les composées de la coünité et de la comultiplication avec les projections. La commutation des $f_j$ aux produits sert seulement à en déduire que ces données forment une matrice, c'est-à-dire qu'elles déterminent $\varphi$ et $\delta$. Les cas \q{dégénérés} de la page~8, $i = j$ ou $j = k$, sont, pour des $g_i$ pleinement fidèles, ceux où $\lambda_{kji}$ est un isomorphisme ; il ne reste donc, pour deux facteurs, que $\lambda'$ et $\lambda''$. La formule $\varphi(X', X'') = (X' \times \varphi'(X''), \varphi''(X') \times X'')$ demande encore que $f'$ et $f''$ commutent aux produits binaires, condition que la page tire de son hypothèse générale.
\end{remarque}

\begin{enonce}[Pages 14 et 15 ; théorème de Gabriel--Popescu\lie{4}]
Soient $C$ une catégorie de Grothendieck, $U$ un générateur de $C$ et $R = \mathrm{End}_C(U)$. Le foncteur $\operatorname{Hom}_C(U, -) : C \to \mathbf{Mod}_R$, à valeurs dans les $R$-modules à droite, est pleinement fidèle, et son adjoint à gauche $- \otimes_R U$ est exact.
\end{enonce}

\begin{proof}
La fidélité de $\operatorname{Hom}_C(U, -)$ est la définition d'un générateur. La pleine fidélité et l'exactitude à gauche de $- \otimes_R U$ sont le théorème de Gabriel--Popescu, publié par Popescu et Gabriel en 1964 \cite{popescugabriel1964}, que la preuve vérifiée invoque ; l'exactitude à droite vient de ce que $- \otimes_R U$ est un adjoint à gauche.
\end{proof}

\begin{remarque}
Sous la forme de la marge, a) n'utilise que la condition~C, et non la conservativité ; la suffisance de b) est le théorème de comonadicité de Beck, dual du théorème de monadicité (Mac~Lane 1998, §~VI.7, théorème~1 \cite{maclane1998}).
\end{remarque}

\begin{remarque}
L'erreur est sur la page : elle affirme la nécessité de b) par \q{il faut et il suffit}, alors que l'exemple ci-dessus est une adjonction comonadique dont l'adjoint à gauche ne vérifie pas la condition~C. La condition~b) ne coïncide donc pas avec le théorème de Beck sous sa forme exacte, qui caractérise les adjonctions comonadiques par une condition nécessaire et suffisante.
\end{remarque}

\begin{remarque}
Toute double flèche $f$-scindée est une double flèche dont l'image a un noyau (lemme~\ref{lem:19-scinde}), et la réciproque est fausse. La condition~C est donc plus forte que celle de Beck : suffisante, elle n'est pas nécessaire.
\end{remarque}

\begin{remarque}
Pour un générateur seul, la page affirme une équivalence $C \simeq \mathbf{Mod}_R$. Seul le plongement pleinement fidèle est acquis, et la lecture retient cette forme.
\end{remarque}

\begin{remarque}
Le théorème sert en théorie des topos sous sa forme comonadique. Pour un morphisme de topos $u : E \to F$ dont l'image inverse $u^*$ est conservative (un morphisme surjectif), $u^*$ est adjoint à gauche de $u_*$, conservatif et exact à gauche, donc commute à tous les noyaux ; le théorème~1.12, sous la forme de la marge, et le lemme~\ref{lem:161-2-grossier} identifient alors $F$ à la catégorie des coalgèbres de la comonade $u^* u_*$ sur $E$. C'est la descente le long d'un morphisme surjectif, dont la page~34 de la cote~161-2 note un critère (section~\ref{sec:161-2}). Cette application est de l'édition. Elle est démontrée avec les morphismes de topos de la bibliothèque d'AxiomMath \cite{axiomstacks} : la condition~C tient parce que $F$ a des noyaux et que $u^*$ commute aux limites finies, et le théorème de la page donne l'équivalence de $F$ avec les coalgèbres de $u^* u_*$. Pour un morphisme de sites $u : C \to D$ (Stacks, étiquette 00XC) dont le foncteur $u_s$ est conservatif, on obtient de même $\mathrm{Sh}(C)$ comme coalgèbres de $u_s u^s$ sur $\mathrm{Sh}(D)$. Voir \texttt{conditionC\_inverseImage} et les deux \texttt{comparison\_isEquivalence} dans \href{\leanblobmain/CategoryTheory/Folder19Topoi.lean}{\texttt{Folder19Topoi.\allowbreak{}lean}}. L'identification des morphismes à image inverse conservative aux morphismes surjectifs, et le critère de la page~34 de la cote~161-2, ne sont pas formalisés.
\end{remarque}

\paragraph{Chaînes d'adjoints (pages 79 et 80).} La page~80 prolonge une chaîne d'adjoints vers le bas par les foncteurs $f_!, f^*, f_*, f^!, \ldots$, énonce une Proposition, puis pose une Question : \q{Peut-on trouver une suite infinie dans les deux directions ?} Dans l'ordre des archives, la phrase s'achève page~81 sur une ébauche en partie illisible (\lot{19}{4}{80}). Une lecture machine du 5~décembre 2026, qu'aucun lecteur n'a vérifiée, propose l'ordre 80, 79, 81 : la première ligne de la page~79, \q{adjoints de $f$ existent et soient isom.}, achèverait la phrase de la page~80, et la page~79 y répondrait (voir plus bas) ; la transcription et la lecture gardent l'ordre des archives. La clause \q{dont aucun n'est pl.\ fid.} est une insertion interlinéaire. Pour un foncteur $u$ entre petites catégories, $u^*$ désigne la restriction des préfaisceaux d'ensembles le long de $u$.

\noindent\emph{L'idée.} Sur l'ensemble ordonné $\mathbb Z$, la multiplication par~$2$ et la division par~$2$ arrondie par défaut, convenablement décalées, forment une chaîne de correspondances de Galois infinie dans les deux sens, et la restriction des préfaisceaux transporte ces adjonctions. L'application $x \mapsto 2x + m$ manque une classe de parité, et la restriction le long d'elle ne voit pas le point manqué : elle n'est pas fidèle. Deux copies de $\mathbb Z$ décalées d'un cran font que chaque foncteur de la chaîne agit ainsi sur l'une d'elles ; la Proposition en retient $n$ termes consécutifs.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 80, Proposition\piste{19-adjoint-chains-length-n}]\label{thm:19-chaine}
Pour tout $n$, il existe une petite catégorie $C$ et $n$ foncteurs $\widehat C \to \widehat C$, chacun adjoint à droite du précédent, dont aucun n'est pleinement fidèle.
\end{theoreme}
\end{encadre}

\begin{encadre}
\begin{theoreme}[Page 80, la Question, énoncé de l'édition\piste{19-adjoint-chains-length-n}]\label{thm:19-infinie}
Soit $C = \mathbb Z \sqcup \mathbb Z$, réunion disjointe de deux copies de l'ensemble ordonné $\mathbb Z$. Il existe des foncteurs $F_k : \widehat C \to \widehat C$, $k \in \mathbb Z$, avec $F_k \dashv F_{k+1}$ pour tout $k$, dont aucun n'est fidèle, donc aucun pleinement fidèle. La Question de la page a donc une réponse positive, pour des topos de préfaisceaux sur une petite catégorie.
\end{theoreme}
\end{encadre}

\begin{proof}
Sur $\mathbb Z$, posons $e_m(x) = 2x + m$ et $r_m(x) = \lfloor (x - m)/2 \rfloor$. On a $2x + m \leqslant y \iff x \leqslant \lfloor (y-m)/2 \rfloor$ et $\lfloor (x-m)/2 \rfloor \leqslant y \iff x \leqslant 2y + m + 1$, d'où la chaîne de correspondances de Galois $e_m \dashv r_m \dashv e_{m+1}$, infinie dans les deux sens. Sur $C$, soient $B_{2m} = e_m \sqcup r_m$ et $B_{2m+1} = r_m \sqcup e_{m+1}$ ; alors $B_k \dashv B_{k+1}$ pour tout $k$. Une adjonction $u \dashv v$ entre petites catégories donne $u^* \dashv v^*$ sur les préfaisceaux, et l'on pose $F_k = B_k^*$.

Chaque $B_k$ agit sur l'une des deux copies par un $e_m$, dont l'image évite une classe de parité. Soit $q$ un point de cette copie hors de l'image, et $p = q - 1$ : tout $B_k(c) \leqslant q$ vérifie $B_k(c) \leqslant p$, et $q \not\leqslant p$. Soient $h_q$ le préfaisceau représenté par $q$ et $G$ le préfaisceau $x \mapsto \{b \in \{0, 1\} : x \leqslant p \Rightarrow b = 0\}$, dont les restrictions remplacent $b$ par $0$ au-dessous de $p$. Les deux morphismes $h_q \to G$ de valeurs $0$ et $1$ en $q$ sont distincts, et leurs restrictions par $B_k$ coïncident, puisque ces restrictions ne voient que des points au-dessous de $p$. Donc $F_k$ n'est pas fidèle. La Proposition s'obtient en prenant $F_0, \ldots, F_{n-1}$ (Lean : \texttt{proposition\_page80}, \texttt{chain\_adj}, \texttt{chain\_not\_fullyFaithful}).
\end{proof}

Sur une copie de $\mathbb Z$, la chaîne $\cdots \dashv r_{-1} \dashv e_0 \dashv r_0 \dashv e_1 \dashv r_1 \dashv \cdots$ se lit sur la figure suivante : $e_0$ (en trait plein) envoie $x$ sur $2x$, $e_1$ (en tirets) sur $2x + 1$, et $r_0$ renvoie $2x$ et $2x + 1$ sur $x$. L'image de $e_0$ évite les impairs (cercles blancs) : c'est le point $q$ de la démonstration.
\begin{center}
\begin{tikzpicture}[x=0.8cm, y=1.5cm, >=stealth]
\foreach \x in {-2,...,2} {
  \fill (2*\x+0.5, 1) circle (1.6pt);
  \node[above] at (2*\x+0.5, 1) {\small $\x$};
  \draw[->, shorten >=2.5pt, shorten <=2.5pt] (2*\x+0.5, 1) -- (2*\x, 0);
  \draw[->, dashed, shorten >=2.5pt, shorten <=2.5pt] (2*\x+0.5, 1) -- (2*\x+1, 0);
}
\foreach \y in {-4,-2,...,4} { \fill (\y, 0) circle (1.6pt); \node[below] at (\y, 0) {\small $\y$}; }
\foreach \y in {-3,-1,...,5} { \draw[fill=white] (\y, 0) circle (1.6pt); \node[below] at (\y, 0) {\small $\y$}; }
\node[left] at (-4.6, 1) {$\mathbb Z$};
\node[left] at (-4.6, 0) {$\mathbb Z$};
\end{tikzpicture}
\end{center}
Sur $C = \mathbb Z \sqcup \mathbb Z$, les deux copies sont décalées d'un cran : $B_{2m} = e_m \sqcup r_m$ et $B_{2m+1} = r_m \sqcup e_{m+1}$, de sorte que chaque $B_k$ agit sur l'une des copies par un $e$.

\begin{remarque}
La réunion disjointe est nécessaire : sur une seule copie de $\mathbb Z$, un $e_m^*$ sur deux est pleinement fidèle, puisque $r_m e_m = \mathrm{id}$. Les deux copies décalées d'un cran font qu'aucun $F_k$ ne l'est. Une note de la lecture, à la page~81, tient une chaîne infinie dans les deux sens pour impossible \q{dans des situations très générales} ; l'exemple montre qu'elle existe entre topos de préfaisceaux. La suggestion de la page~80, un $g$ à la fois adjoint à gauche et à droite de $f$, n'est pas celle que suit la démonstration ci-dessus ; c'est celle de la moitié non barrée de la page~79, qui la réalise avec $g = f$.
\end{remarque}

La moitié inférieure de la page~79, non barrée, suit cette suggestion (\lot{19}{4}{79} ; lecture machine des 4 et 5 décembre 2026 sur le fac-similé, qu'aucun lecteur n'a vérifiée, le mot \q{nul} étant signalé) : \q{OK. On prend $C$ une catégorie ayant un objet nul $e$, mais telle que le foncteur constant $C \to C$ défini par $f(x) = e$ ne soit pas pl.\ fidèle, i.e.\ $C$ non une catégorie discrète, donc $C$ contient au moins $x \neq e$.} L'exemple minimal qui suit a deux objets $e$, $a$ et trois flèches $u : a \to e$, $v : e \to a$, $w = v \circ u$, avec $u \circ v = \mathrm{id}_e$, et la page ajoute qu'il faut dire ce qu'est $w^2$ : \q{on peut prendre $w^2 = \mathrm{id}_a$ ou $w^2 = w$ au choix}.

\noindent\emph{L'idée.} Un objet nul est à la fois initial et final : les flèches $x \to e$ et $e \to y$ sont uniques, et elles fournissent l'unité et la coünité d'une adjonction du foncteur constant $f$ avec lui-même. La restriction des préfaisceaux le long de $f$ est alors adjointe à elle-même des deux côtés. Elle oublie tout ce qui ne passe pas par $e$, et n'est donc pas fidèle dès qu'un objet n'est pas nul.

\begin{encadre}
\begin{theoreme}[D'après la page 79, le foncteur constant en un objet nul\piste{19-adjoint-chains-length-n}]\label{thm:19-nul}\verifie[\leanblobmain]{CategoryTheory/Folder19ZeroObject}\leavevmode
\begin{enumerate}
\item Soient $C$ une catégorie, $e$ un objet nul de $C$ et $f : C \to C$ le foncteur constant de valeur $e$. Alors $f$ est adjoint à gauche et à droite de lui-même ; il est plein, et il est fidèle si et seulement si tout objet de $C$ est nul.
\item Si de plus $C$ est petite et a un objet non nul, la restriction $f^*$ des préfaisceaux le long de $f$ forme une chaîne $\cdots \dashv f^* \dashv f^* \dashv \cdots$ infinie dans les deux sens, dont aucun terme n'est fidèle, donc aucun pleinement fidèle.
\item Soient $u : a \to e$ et $v : e \to a$ avec $u \circ v = \mathrm{id}_e$, et $w = v \circ u$. Alors $w^2 = w$ ; si $w^2 = \mathrm{id}_a$, alors $w = \mathrm{id}_a$, et $a$ est nul.
\item La catégorie à deux objets $e$, $a$ dont les flèches non identiques sont $u$, $v$ et $w = v \circ u \neq \mathrm{id}_a$, avec $u \circ v = \mathrm{id}_e$ et $w^2 = w$, a $e$ pour objet nul et $a$ non nul ; la chaîne de~2 existe sur ses préfaisceaux.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}[Esquisse]
1. L'unité $x \to e$ et la coünité $e \to y$ sont les flèches nulles, et les identités triangulaires valent parce que toute flèche de source $e$ est unique. Toute flèche $e \to e$ est l'identité, donc $f$ est plein. Si $f$ est fidèle, $\mathrm{id}_x$ et $x \to e \to x$, qui ont la même image, sont égales, et $x$ est nul. 2. Une adjonction $f \dashv f$ donne $f^* \dashv f^*$ sur les préfaisceaux. Pour $x$ non nul, les images par le plongement de Yoneda de $\mathrm{id}_x$ et de $x \to e \to x$ sont distinctes, mais leurs restrictions le long de $f$ coïncident, toute flèche $e \to x$ étant la flèche nulle. 3. $w^2 = v (u v) u = v u = w$ ; si $w^2 = \mathrm{id}_a$, $u$ et $v$ sont inverses l'un de l'autre et $a \simeq e$. 4. se vérifie sur la table de composition. (Lean : \href{\leanblobmain/CategoryTheory/Folder19ZeroObject.lean}{\texttt{constAdj}, \texttt{const\_full}, \texttt{const\_faithful\_iff}, \texttt{zeroChain\_adj}, \texttt{zeroChain\_not\_fullyFaithful}, \texttt{comp\_idem}, \texttt{eq\_id\_of\_sq\_eq\_id}, \texttt{isZero\_of\_sq\_eq\_id}, \texttt{ex\_isZero\_e}, \texttt{ex\_not\_isZero\_a}, \texttt{ex\_relations}, \texttt{ex\_chain}}.)
\end{proof}

\begin{remarque}
Ajouté le 5 décembre 2026. La page répond ainsi à sa propre Question, plus simplement que le théorème~\ref{thm:19-infinie}, si la lecture \q{nul} se confirme. Deux points de la page sont à corriger. La glose \q{$C$ non une catégorie discrète} est nécessaire mais ne suffit pas : une catégorie à deux objets, tous deux nuls, n'est pas discrète, et $f$ y est une équivalence ; ce qu'il faut, c'est un objet non nul, et \q{$C$ contient au moins $x \neq e$} doit se lire ainsi. Le choix \q{$w^2 = \mathrm{id}_a$} n'est pas possible : il rend $a$ nul et l'exemple s'effondre ; seul $w^2 = w$ convient. L'ordre des feuillets 80, 79, 81 que propose la piste \texttt{19-p79-continues-p80-question} n'intervient pas.
\end{remarque}

\noindent\emph{L'idée.} Quand les $f_j$ commutent aux produits, une flèche $a : X \to \varphi X$ est une matrice de flèches $u_{ki} : X_k \to \varphi_{ki}(X_i)$, et les axiomes de coalgèbre se lisent entrée par entrée, les $\lambda_{kji}$ tenant lieu de comultiplication. Si les $g_i$ sont pleinement fidèles, les coünités $\varepsilon_i$ sont inversibles et fixent les entrées diagonales ; il ne reste que les deux entrées croisées $u'$, $u''$, et la coassociativité se réduit aux deux triangles.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 7 à 11, comonade sur une base produit\piste{19-comonad-matrix-product-base}]\label{thm:19-quadruplets}
On reprend les adjonctions $f_i \dashv g_i$, $f_i : A \to B_i$, $A$ ayant les produits indexés par $I$.
\begin{enumerate}
\item Sans autre hypothèse, la matrice $(\varphi_{ji}, \varepsilon_i, \lambda_{kji})$ vérifie les relations de coünité et de coassociativité :
\[
\varphi_{ki}(\varepsilon_i) \circ \lambda_{kii} = 1, \qquad \varepsilon_k \varphi_{ki} \circ \lambda_{kki} = 1, \qquad \varphi_{lk}(\lambda_{kji}) \circ \lambda_{lki} = \lambda_{lkj}\varphi_{ji} \circ \lambda_{lji}.
\]
\item Si les $f_j$ commutent aux produits indexés par $I$, une flèche $a : X \to \varphi X$, d'entrées $u_{ki} = f_k(\mathrm{pr}_i) \circ a_k : X_k \to \varphi_{ki}(X_i)$, est une coalgèbre si et seulement si $\varepsilon_k \circ u_{kk} = 1$ et $\lambda_{kji}(X_i) \circ u_{ki} = \varphi_{kj}(u_{ji}) \circ u_{kj}$ pour tous $k, j, i$ ; une flèche $t : X \to Y$ vers une coalgèbre $(Y, b)$ d'entrées $v_{ki}$ est un morphisme de coalgèbres si et seulement si $v_{ki} \circ t_k = \varphi_{ki}(t_i) \circ u_{ki}$ pour tous $k, i$.
\item Deux facteurs, $B = B' \times B''$, $g'$ et $g''$ pleinement fidèles, $f'$ et $f''$ commutant aux produits binaires : la catégorie des $\varphi$-coalgèbres est équivalente à celle des quadruplets $(X', X'', u', u'')$, $u' : X' \to \varphi'(X'')$, $u'' : X'' \to \varphi''(X')$, tels que
\[
\lambda'(X') = \varphi'(u'') \circ u', \qquad \lambda''(X'') = \varphi''(u') \circ u'',
\]
un morphisme de quadruplets étant un couple $(t', t'')$ qui commute à $u'$ et à $u''$. Si de plus $f = (f', f'')$ est comonadique, $A$ est équivalente à la catégorie des quadruplets, par $Y \mapsto (f'Y, f''Y, f'(\eta''_Y), f''(\eta'_Y))$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
(1) Avec $\lambda_{kji}(X) = f_k(\eta_{j, g_i X})$, la première relation est $f_k$ appliqué à l'identité triangulaire $g_i(\varepsilon_{i, X}) \circ \eta_{i, g_i X} = 1$, la deuxième est l'identité triangulaire $\varepsilon_{k, f_k Y} \circ f_k(\eta_{k, Y}) = 1$ en $Y = g_i X$. Les deux membres de la troisième sont $f_l$ appliqué à $g_k f_k(\eta_{j, g_i X}) \circ \eta_{k, g_i X}$ et à $\eta_{k, g_j f_j g_i X} \circ \eta_{j, g_i X}$, égaux par naturalité de $\eta_k$ (Lean : \texttt{lam\_counit\_right}, \texttt{lam\_counit\_left}, \texttt{lam\_coassoc}).

(2) La coünité de $\varphi$ a pour composante $k$ la flèche $\varepsilon_k \circ f_k(\mathrm{pr}_k)$ (énoncé des pages~7 et~8, point~3) : la condition de coünité, composante par composante, est $\varepsilon_k \circ u_{kk} = 1$, et ceci sans hypothèse. Pour la coassociativité, on compose les deux membres de $\delta \circ a = \varphi(a) \circ a$, en la composante $k$, avec les flèches $f_k g_j f_j(\mathrm{pr}_i) \circ f_k(\mathrm{pr}_j)$. Le membre de gauche donne $\lambda_{kji}(X_i) \circ u_{ki}$ par (3.9). Celui de droite donne $\varphi_{kj}(u_{ji}) \circ u_{kj}$, puisque $\varphi(a)$ suivi de $f_k(\mathrm{pr}_j)$ vaut $f_k g_j(a_j) \circ f_k(\mathrm{pr}_j)$. Ces flèches séparent les morphismes à valeurs dans $(\varphi^2 X)_k$ quand les $f_j$ commutent aux produits (même argument que pour (3.9)). Les morphismes se traitent de même avec les seules projections $f_k(\mathrm{pr}_i)$ (Lean : \texttt{counit\_iff}, \texttt{coassoc\_iff}, \texttt{hom\_iff}).

(3) Les $g_i$ étant pleinement fidèles, $\varepsilon_i$ est inversible et la coünité impose $u_{kk} = \varepsilon_k^{-1}$ : c'est en ce sens que \q{l'axiome de coünité est automatiquement satisfait}. Il reste les deux entrées croisées $u' = u_{12}$ et $u'' = u_{21}$. Des huit relations de coassociativité, celles où $j = i$ se réduisent à $\lambda_{kii} = \varphi_{ki}(\varepsilon_i^{-1})$, conséquence de (1) ; celles où $k = j \neq i$ à $\lambda_{kki} = \varepsilon_k^{-1}\varphi_{ki}$ et à la naturalité de $\varepsilon_k^{-1}$ ; les deux qui restent, $k = i \neq j$, sont exactement les deux triangles, puisque $\lambda' = \lambda_{iji} \circ \varepsilon_i^{-1}$. Dans l'autre sens, un quadruplet donne une flèche $a$ dont la composante $k$ a pour entrées $u_{kk} = \varepsilon_k^{-1}$, $u'$, $u''$, ce qui la définit puisque $(\varphi X)_k$ est un produit des $\varphi_{ki}(X_i)$, et (2) montre que c'est une coalgèbre. Le foncteur des coalgèbres vers les quadruplets, qui retient les entrées croisées, est donc fidèle, plein (les conditions diagonales sur un morphisme sont la naturalité de $\varepsilon_k^{-1}$) et essentiellement surjectif. Si $f$ est comonadique, on le compose avec le foncteur de comparaison $h$ ; l'entrée $u'$ de $h(Y)$ est $f'(\mathrm{pr}'') \circ f'(\eta_Y) = f'(\eta''_Y)$ (Lean : \texttt{versQuadruplets\_isEquivalence}, \texttt{quadruplets}, \texttt{quadruplet\_u'}, \texttt{quadruplet\_u''}).
\end{proof}

\begin{remarque}
Le manuscrit écrit \q{il semble qu'on trouve} et biffe le calcul : il est juste, à condition d'ajouter l'hypothèse que la page tient de son cadre général, la commutation de $f'$ et $f''$ aux produits binaires, et, pour décrire $A$ elle-même et non les coalgèbres, la comonadicité de $f$, qui est le propos du théorème~1.12. Le cas dégénéré qui suit (pages~10 et~11) fait l'objet du théorème~\ref{thm:19-degenere}.
\end{remarque}

\noindent\emph{L'idée.} Pour $g'$ pleinement fidèle, $Y$ est dans l'image essentielle de $g'$ si et seulement si l'unité $\eta'_Y$ est inversible. Son image par $f'$ l'est toujours, et $f$, comonadique, est conservatif : il reste à tester $f''(\eta'_Y)$, qui est l'entrée $u''$ du quadruplet. Dans le cas dégénéré, les deux triangles comparent des flèches vers un objet final et ne disent plus rien.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 10 et 11, le cas dégénéré\piste{19-comonad-matrix-product-base}]\label{thm:19-degenere}
On se place dans la situation du point~(3) du théorème~\ref{thm:19-quadruplets}, $f = (f', f'')$ comonadique, et l'on note $\Phi : A \to \mathrm{Quad}$, $Y \mapsto (f'Y, f''Y, f'(\eta''_Y), f''(\eta'_Y))$, l'équivalence qu'il fournit.
\begin{enumerate}
\item Si $\varphi'\varphi''$ et $\varphi''\varphi'$ sont à valeurs finales, tout $(X', X'', u', u'')$ est un quadruplet : les deux triangles sont sans contenu.
\item Sans hypothèse de dégénérescence, un quadruplet $Q$ est dans l'image essentielle de $\Phi g'$ si et seulement si $u''$ est inversible, et dans celle de $\Phi g''$ si et seulement si $u'$ l'est ; de façon équivalente, $Y \in A$ est dans l'image essentielle de $g'$ si et seulement si $f''(\eta'_Y)$ est inversible. Plus généralement, pour $I$ quelconque, $g_i$ pleinement fidèle et $f = (f_j)$ conservatif, $Y$ est dans l'image essentielle de $g_i$ si et seulement si $f_j(\eta_{i, Y})$ est inversible pour tout $j \neq i$.
\item L'intersection des deux images essentielles est formée des quadruplets où $u'$ et $u''$ sont inversibles ; dans le cas dégénéré, $X'$ et $X''$ y sont finals.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
(1) Les deux membres de chaque triangle sont des flèches vers un objet final (Lean : \texttt{Quadruplet.\allowbreak{}degenere}).

(2) Pour $g_i$ pleinement fidèle, $Y$ est dans l'image essentielle de $g_i$ si et seulement si $\eta_{i, Y}$ est inversible (mathlib : \texttt{isIso\_unit\_app\_iff\_mem\_essImage}). Or $f_i(\eta_{i, Y})$ l'est toujours, par l'identité triangulaire $\varepsilon_{i, f_i Y} \circ f_i(\eta_{i, Y}) = 1$ et l'inversibilité de $\varepsilon_i$ ; un $f$ conservatif, ce qu'est tout foncteur comonadique, rend donc $\eta_{i, Y}$ inversible dès que les $f_j(\eta_{i, Y})$, $j \neq i$, le sont (Lean : \texttt{essImage\_iff}, \texttt{reflectsIso\_of\_comonadic}). Pour deux facteurs, $f''(\eta'_Y)$ est l'entrée $u''$ de $\Phi(Y)$ (\texttt{essImage\_g'\_iff}, \texttt{essImage\_g''\_iff}). Enfin $\Phi$ est pleinement fidèle et essentiellement surjective, et un isomorphisme de quadruplets $(t', t'') : P \to Q$ donne $u''_Q \circ t'' = \varphi''(t') \circ u''_P$, avec $t'$ et $t''$ inversibles, ce qui transporte l'inversibilité (Lean : \texttt{Quadruplet.\allowbreak{}isIso\_u''\_of\_iso}, \texttt{essImage\_g'\_quadruplets}, \texttt{essImage\_g''\_quadruplets}).

(3) La première assertion est la conjonction des deux précédentes (\texttt{essImage\_inter}). Si $u'$ et $u''$ sont inversibles, $\varphi'(u'') \circ u' : X' \to \varphi'\varphi''(X')$ l'est, et le but est final ; de même pour $X''$ (\texttt{final\_of\_inter}).
\end{proof}

\begin{remarque}
Le critère de la page, \q{image essentielle de $g'$ : $u''$ est un isomorphisme}, ne dépend pas de la dégénérescence : il vaut dès que $g'$, $g''$ sont pleinement fidèles et $f$ comonadique. Restent non formalisées l'équivalence de l'intersection avec la sous-catégorie pleine de $B'$ où $\lambda'$ est inversible et les trois conditions équivalentes pour que cette intersection soit ponctuelle.
\end{remarque}

\rubrique{Non démontré ici} L'énoncé de Morita (équivalence si et seulement si $U$ est petit et projectif) ; la Conclusion des pages~4 à~6 (adjonctions et comonades) ; la reconstruction de l'adjonction ; les topos de coalgèbres (page~6) ; dans le cas dégénéré des pages~10 et~11, l'équivalence de l'intersection des images essentielles de $g'$ et $g''$ avec la sous-catégorie pleine de $B'$ où $\lambda'$ est inversible, et les trois conditions équivalentes pour qu'elle soit ponctuelle ; les pages~7 à~95 (résolutions standard, cohomologie relative, SGA~4, localisation, recollement, catégories fibrées).
\section[IHÉS SGA\,4 1/4 : les invariants d'une catégorie de Picard]{IHÉS SGA\,4 1/4 : les invariants $\pi_0$ et $\pi_1$ d'une catégorie de Picard\protect\verifie[\leanblobmain]{CategoryTheory/IhesSGA4_1_4}}\label{sec:ihes-sga4-1-4}

\rubrique{Le feuillet} Comme les sections~\ref{sec:ihes-sga6-1-5} et~\ref{sec:ihes-sga6-2-3}, cette section porte sur une pièce du fonds Grothendieck--Illusie de l'IHÉS, \texttt{FG\_IL\_5\_SGA4\_1\_4} (\href{https://repo-archives.ihes.fr/FONDS_GROTHENDIECK_ILLUSIE/}{vue~2}). C'est une lettre autographe à Verdier, de cinq vues, datée du 4~mars 1966, que le catalogue de l'IHÉS range parmi les pièces de SGA~4 et dit porter sur les catégories de Picard, les déterminants et les séries caractéristiques. Aucune lecture modernisée n'en a été faite : l'énoncé ci-dessous est celui que la fiche de l'onglet Findings lit aux vues~2 et~3.

\rubrique{Contexte} \emph{L'idée.} Une \emph{catégorie de Picard} est une catégorie monoïdale symétrique dans laquelle tout morphisme est inversible et tout objet $X$ a un inverse pour le produit tensoriel, un objet $Y$ avec $X \otimes Y \simeq \mathbf 1$ ; les contraintes d'associativité, d'unité et de commutativité font partie des données. Les fibrés en droites sur un espace, avec leurs isomorphismes, en forment une. Un exemple plus petit vient d'un morphisme $d : K^{-1} \to K^0$ de groupes abéliens : les objets sont les éléments de $K^0$, et les morphismes $x \to x'$ les $y \in K^{-1}$ tels que $x' = x + d(y)$, le produit tensoriel étant l'addition. La lettre attache à une catégorie de Picard deux invariants : $\pi_0$, le groupe des classes d'isomorphie d'objets, et $\pi_1$, le groupe des automorphismes d'un objet, commutatif et canoniquement indépendant de l'objet. Dans l'exemple, $\pi_0 = \operatorname{coker} d$ et $\pi_1 = \ker d$. Selon la fiche, la lettre attend un troisième invariant, de type \q{Postnikov}, et demande si la commutativité de $\mathrm{Aut}(X)$ ne résulte pas des autres axiomes. La définition et la classification par $\pi_0$, $\pi_1$ et un homomorphisme $\pi_0 \to \pi_1$ sont publiées par Deligne (SGA~4, exposé~XVIII, §\,1.4 \cite{sga4-3}) et dans la thèse de Hoàng Xuân Sính.

\rubrique{Énoncés} \emph{L'idée.} Dans $\mathrm{End}(\mathbf 1)$, la composition et le produit tensoriel, lu à travers $\mathbf 1 \otimes \mathbf 1 \simeq \mathbf 1$, sont deux lois qui se distribuent l'une sur l'autre : par l'argument d'Eckmann--Hilton, elles coïncident et sont commutatives. Le produit tensoriel par $\mathrm{id}_X$ transporte ensuite $\mathrm{Aut}(\mathbf 1)$ sur $\mathrm{Aut}(X)$, et c'est une bijection quand $X$ est inversible, parce que $- \otimes X$ est alors une équivalence.

\begin{encadre}
\begin{enonce}[Lettre, vues 2 et 3, les invariants $\pi_0$ et $\pi_1$, et la question de la commutativité\pisteresolue{FG_IL_5_SGA4_1_4-picard-category-invariants}]
Soit $\mathcal C$ une catégorie de Picard.
\begin{itemize}
\item[(a)] Les classes d'isomorphie d'objets forment, pour $[X]\,[Y] = [X \otimes Y]$, un groupe abélien $\pi_0(\mathcal C)$, d'élément neutre $[\mathbf 1]$.
\item[(b)] Le groupe $\pi_1(\mathcal C) = \mathrm{Aut}(\mathbf 1)$ est commutatif.
\item[(c)] Pour tout objet $X$, l'application $u \mapsto \lambda_X \circ (u \otimes \mathrm{id}_X) \circ \lambda_X^{-1}$, où $\lambda_X : \mathbf 1 \otimes X \simeq X$ est la contrainte d'unité, est un isomorphisme de groupes $\mathrm{Aut}(\mathbf 1) \to \mathrm{Aut}(X)$, qui commute à tout morphisme $X \to X'$. En particulier $\mathrm{Aut}(X)$ est commutatif.
\end{itemize}
\end{enonce}
\end{encadre}

\begin{proof}
(a) Le produit tensoriel passe aux classes d'isomorphie, et la tresse le rend commutatif : les classes forment un monoïde commutatif d'élément neutre $[\mathbf 1]$. Si $X \otimes Y \simeq \mathbf 1$, la classe de $Y$ est un inverse de celle de $X$.

(b) Soient $f, g \in \mathrm{End}(\mathbf 1)$. La loi d'échange $(f \otimes \mathrm{id}) \circ (\mathrm{id} \otimes g) = (\mathrm{id} \otimes g) \circ (f \otimes \mathrm{id})$, lue à travers $\lambda_{\mathbf 1} = \rho_{\mathbf 1} : \mathbf 1 \otimes \mathbf 1 \simeq \mathbf 1$, donne $f \circ g = g \circ f$. Aucune tresse n'est nécessaire.

(c) L'application est un homomorphisme par fonctorialité de $- \otimes \mathrm{id}_X$, et elle commute aux morphismes $f : X \to X'$ par la loi d'échange et la naturalité de $\lambda$. Si $Y$ est un inverse de $X$, le foncteur $- \otimes X$ est une équivalence, de quasi-inverse $- \otimes Y$ : les isomorphismes $Z \simeq Z \otimes X \otimes Y$ et $Z \otimes Y \otimes X \simeq Z$ viennent de $X \otimes Y \simeq \mathbf 1$, et la tresse $Y \otimes X \simeq X \otimes Y$ sert au second. Un foncteur pleinement fidèle est bijectif sur les automorphismes de $\mathbf 1$, d'où la bijection $\mathrm{Aut}(\mathbf 1) \to \mathrm{Aut}(\mathbf 1 \otimes X) \simeq \mathrm{Aut}(X)$, et la commutativité de $\mathrm{Aut}(X)$ suit de~(b).
\end{proof}

\begin{remarque}
La preuve n'utilise ni la symétrie ($\beta_{Y,X} \circ \beta_{X,Y} = \mathrm{id}$), ni l'inversibilité des morphismes : (b) vaut dans toute catégorie monoïdale, (a) et (c) dans toute catégorie monoïdale tressée où tout objet est inversible. La réponse à la question de la lettre est donc oui : la commutativité de $\mathrm{Aut}(X)$ suit des autres axiomes. Cette réponse est celle de la fiche, non de la lettre.
\end{remarque}

\rubrique{La preuve en Lean} La catégorie est monoïdale au sens de mathlib, tressée ou symétrique selon les énoncés. \texttt{AllInvertible C} dit que tout objet a un inverse pour $\otimes$, et \texttt{IsPicard C}, pour une catégorie symétrique, qu'elle est de plus un groupoïde. Le groupe $\pi_0$ est le squelette \texttt{Skeleton C} de mathlib, avec sa structure de monoïde commutatif induite par $\otimes$ : \texttt{isUnit\_toSkeleton} et \texttt{pi0CommGroup} pour~(a). L'argument d'Eckmann--Hilton est \texttt{end\_unit\_comm} et \texttt{aut\_unit\_comm} pour~(b). Pour~(c), l'application est \texttt{autUnitToAut}, sa naturalité \texttt{autUnitToAut\_naturality}, l'équivalence $- \otimes X$ \texttt{tensorRightEquivalence}, l'isomorphisme \texttt{autUnitMulEquiv} et la commutativité \texttt{aut\_comm}. \texttt{IsPicard.invariants} réunit les trois énoncés pour une catégorie de Picard. Les noms sont ceux de \href{\leanblobmain/CategoryTheory/IhesSGA4_1_4.lean}{\texttt{IhesSGA4\_1\_4.\allowbreak{}lean}}.

\rubrique{Non démontré ici} L'invariant de type \q{Postnikov} que la lettre attend, l'homomorphisme $\pi_0 \to \pi_1$ donné par la symétrie de $X \otimes X$, et la classification des catégories de Picard par $\pi_0$, $\pi_1$ et cet invariant ; la suite de la lettre, sur les déterminants et les séries caractéristiques.
\section[Cote 133 : le centre et le groupe dérivé vus par deux modules croisés]{Cote 133 : le centre et le groupe dérivé vus par deux modules croisés\protect\verifie{GroupTheory/Folder133}}\label{sec:133}

\rubrique{Le feuillet} La cote 133, \emph{[Groupes de Witt et formes quadratiques, groupes formels] : notes manuscrites (s.d.), tirés à part (1974)}, que l'inventaire date \q{1974-[à partir de 1975]}, réunit sept suites distinctes. La dernière, sous une chemise titrée \q{Fourbis auxiliaires cohomologiques pour groupes formels} (page~44), occupe les pages~45 à~53, qu'il pagine de 1 à 7 ; les pages~47 et~49 ne sont pas de sa main. Elle traite en général le problème que la \q{Solution} des pages~35 et~36 pose pour un groupe formel : décrire un groupe $G$ par son centre et son groupe dérivé. La page~45 se donne deux modules croisés $\mathcal C = (N \to M)$ et $\mathcal C' = (N' \to M')$ de mêmes invariants $\pi_0$, $\pi_1$, et note $K = G/\pi_1$ (\lot{133}{3}{45}). La page~46 définit $\mathfrak Z = [\mathrm{Cent}(K)/(N'/\pi_1)] \cap \operatorname{Ker}\Theta$, construit $\varphi_G$ puis $\Psi_G$, et encadre \q{$\Psi_G$ injectif} comme équivalent à $N' = \mathrm{Cent}(G)$ (\lot{133}{3}{46}). La page~48 définit l'accouplement $c_E$ d'une extension centrale $E$ de $\pi_0$ par $\pi_1$ et écrit \q{On doit trouver, au signe près} $\Psi_{G_1} = \Psi_G + \tilde c_E\,\alpha$ (\lot{133}{3}{48}). Les pages~51 et~52 définissent $\mathcal D = (N_{\mathrm{ab}})_M$ et $\lambda_G$, et écrivent $N/DG \simeq \mathcal D/\lambda_G(\pi_0 \otimes \pi_0)$ et $\lambda_{G_1} = \lambda_G + \beta c_E$ (\lot{133}{3}{51}, \lot{133}{3}{52}). Malgré le titre, rien n'y est propre aux groupes formels, et les énoncés sont démontrés ici pour des groupes abstraits.

\rubrique{Conventions} Le commutateur est $[x, y] = xyx^{-1}y^{-1}$. Dans tout ce qui suit, $G$ est un groupe, $N$ et $N'$ deux sous-groupes distingués, avec $N' \subset \mathrm{Cent}(G)$ ; alors $[N, N'] = 1$, $\pi_1 = N \cap N'$ est central, $\pi_0 = G/NN'$, $K = G/\pi_1$, $M = G/N'$ agit sur $N$ par conjugaison, et $\Theta : M \to \mathrm{Aut}(N)$ est cette action. Le groupe $\mathfrak Z$ est pris par son image inverse $\overline{N'}$ dans $G$ : les $z \in G$ dont l'image dans $K$ est centrale et qui commutent à tout élément de $N$, c'est-à-dire tels que $[g, z] \in \pi_1$ pour tout $g \in G$ et $nz = zn$ pour tout $n \in N$. On a $N' \subset \overline{N'}$ et $\mathfrak Z = \overline{N'}/N'$.

\rubrique{Énoncés}

\begin{lemme}\label{lem:133-central}
Si $c$ est central dans un groupe, $[g, zc] = [g, z]$ et $[gc, z] = [g, z]$.
\end{lemme}

\begin{proof}
$[g, zc] = gzcg^{-1}c^{-1}z^{-1} = gzg^{-1}cc^{-1}z^{-1} = [g, z]$, en faisant passer $c$ devant $g^{-1}$. La seconde s'en déduit par $[x, y]^{-1} = [y, x]$.
\end{proof}

\noindent\emph{L'idée.} Un élément $z$ de $\overline{N'}$ commute à chaque $g$ à un élément central près, et ce défaut $[g, z]$ dépend multiplicativement de $g$ et ne voit que son image dans $\pi_0$. L'élément $z$ est central exactement quand ce défaut est trivial pour tout $g$ ; le noyau de $\Psi_G$ est donc l'image de $\mathrm{Cent}(G)$ dans $\mathfrak Z$, et l'injectivité dit que le centre se réduit à $N'$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 46, l'injectivité de $\Psi_G$\piste{133-centre-and-derived-group-from-two-crossed-modules}]
Pour $z \in \overline{N'}$, l'application $g \mapsto [g, z]$ définit un homomorphisme $\varphi_G(z) : \pi_0 \to \pi_1$, qui ne dépend que de la classe de $z$ dans $\mathfrak Z$ ; l'application $\Psi_G : \mathfrak Z \to \mathrm{Hom}(\pi_0, \pi_1)$ ainsi définie est un homomorphisme, et
\[
N' = \mathrm{Cent}(G) \iff \Psi_G \text{ est injectif.}
\]
\end{theoreme}
\end{encadre}

\begin{proof}
Soit $z \in \overline{N'}$. Par définition $[g, z] \in \pi_1$, donc $[g, z]$ est central. On a $[gh, z] = g\,[h, z]\,zg^{-1}z^{-1}$ ; comme $[h, z]$ est central, c'est $[h, z]\,[g, z] = [g, z]\,[h, z]$, et $g \mapsto [g, z]$ est un homomorphisme $G \to \pi_1$. Il est trivial sur $N$, puisque $z$ commute à $N$, et sur $N'$, qui est central ; il se factorise donc par $\pi_0 = G/NN'$, ce qui définit $\varphi_G(z)$. Si $z$ et $w$ ont même classe modulo $N'$, $w = zc$ avec $c \in N'$ central, et $[g, w] = [g, z]$ par le lemme~\ref{lem:133-central} : d'où $\Psi_G$ sur $\mathfrak Z$. Il est multiplicatif : $[g, zw] = gzg^{-1}\,[g, w]\,z^{-1} = [g, z]\,[g, w]$, puisque $[g, w]$ est central.

Supposons $\Psi_G$ injectif et soit $c \in \mathrm{Cent}(G)$. Alors $c \in \overline{N'}$, et $\Psi_G(\bar c)$ est trivial, comme $\Psi_G(1)$ : donc $\bar c = 1$ dans $\mathfrak Z$, c'est-à-dire $c \in N'$. Ainsi $\mathrm{Cent}(G) \subset N'$, et l'égalité vient de $N' \subset \mathrm{Cent}(G)$.

Réciproquement, supposons $N' = \mathrm{Cent}(G)$, et soient $z, w \in \overline{N'}$ avec $\Psi_G(\bar z) = \Psi_G(\bar w)$, c'est-à-dire $[g, z] = [g, w]$ pour tout $g$. Appliquée à $g^{-1}$, l'égalité donne $zgz^{-1} = wgw^{-1}$, d'où $g\,z^{-1}w = z^{-1}(zgz^{-1})w = z^{-1}(wgw^{-1})w = z^{-1}w\,g$ : $z^{-1}w$ est central, donc dans $N'$, et $\bar z = \bar w$.
\end{proof}

\begin{remarque}
Seule l'hypothèse $N' \subset \mathrm{Cent}(G)$ sert. L'hypothèse $[N, N'] = 1$ que la lecture ajoute en découle, et $N \supset D(G)$ n'intervient pas ici. La vérification confirme les contrôles d'additivité et de nullité que donne la lecture et que la page résume par \q{triviale sur $N'$ et sur $\mathfrak Z$}. En chemin, elle établit que $\mathrm{Cent}(G)$ est l'image inverse de $\operatorname{Ker}\Psi_G$, point que la page dit \q{clair}.
\end{remarque}

On suppose maintenant de plus $D(G) \subset N$. Soit $\mathcal D = (N_{\mathrm{ab}})_M$ ; c'est le quotient $N/[G, N]$, le sous-groupe $[G, N]$ engendré par les $[g, n]$ contenant les $[n, n']$. On note $\bar n$ la classe dans $\mathcal D$ d'un $n \in N$.

\begin{lemme}\label{lem:133-D}
Le groupe $\mathcal D$ est commutatif, $G$ y agit trivialement, et $\pi_0$ est commutatif.
\end{lemme}

\begin{proof}
Pour $a, b \in N$, $(ab)^{-1}(ba) = [b^{-1}, a^{-1}] \in [G, N]$, donc $\bar a\bar b = \bar b\bar a$. Pour $c \in N$ et $x \in G$, $(xcx^{-1})^{-1}c = [x, c^{-1}] \in [G, N]$, donc $\overline{xcx^{-1}} = \bar c$. Pour $x, y \in G$, $(xy)^{-1}(yx) = [y^{-1}, x^{-1}] \in D(G) \subset N \subset NN'$, donc $xy$ et $yx$ ont même image dans $\pi_0$.
\end{proof}

\begin{enonce}[Pages 51 et 52, la surjectivité de $\lambda_G$\piste{133-centre-and-derived-group-from-two-crossed-modules}]
Supposons $D(G) \subset N$ et $N' \subset \mathrm{Cent}(G)$. L'application $(x, y) \mapsto \overline{[x, y]}$ définit une forme $\lambda_G : \pi_0 \times \pi_0 \to \mathcal D$, multiplicative en chaque variable et alternée, et
\[
N = D(G) \iff \lambda_G \text{ est surjectif,}
\]
c'est-à-dire si et seulement si les valeurs de $\lambda_G$ engendrent $\mathcal D$.
\end{enonce}

\begin{proof}
Pour $y$ fixé, $x \mapsto \overline{[x, y]}$ est un homomorphisme $G \to \mathcal D$ : $[xx', y] = (x[x', y]x^{-1})[x, y]$, et le lemme~\ref{lem:133-D} donne $\overline{[xx', y]} = \overline{[x', y]}\;\overline{[x, y]} = \overline{[x, y]}\;\overline{[x', y]}$. Il est trivial sur $N$, car $[n, y] = [y, n]^{-1} \in [G, N]$, et sur $N'$, car $[n', y] = 1$ pour $n'$ central ; il se factorise donc par $\pi_0$. Comme $\overline{[x, y]} = \overline{[y, x]}^{-1}$, la même chose vaut pour la seconde variable, et $\lambda_G$ est bien défini sur $\pi_0 \times \pi_0$, multiplicatif en chaque variable ; $[x, x] = 1$ le rend alterné.

Si $N = D(G)$, tout $n \in N$ est produit de commutateurs et de leurs inverses ; sa classe $\bar n$ est le produit correspondant de valeurs de $\lambda_G$ et de leurs inverses, et ces valeurs engendrent $\mathcal D$. Réciproquement, les valeurs de $\lambda_G$ sont des classes d'éléments de $D(G)$, donc le sous-groupe qu'elles engendrent est contenu dans l'image de $D(G)$ dans $\mathcal D$. S'il est égal à $\mathcal D$, tout $n \in N$ s'écrit $n = m\,(m^{-1}n)$ avec $m \in D(G)$ et $m^{-1}n \in [G, N] \subset D(G)$ ; donc $N \subset D(G)$, et $N = D(G)$.
\end{proof}

\begin{remarque}
Comme $\mathcal D$ est commutatif et $\lambda_G$ bimultiplicatif, $\lambda_G$ définit une application linéaire $\pi_0 \otimes \pi_0 \to \mathcal D$, dont l'image est le sous-groupe engendré par les valeurs de $\lambda_G$ ; c'est la surjectivité de la page. L'hypothèse $N' \subset \mathrm{Cent}(G)$ est nécessaire à la définition même de $\lambda_G$ sur $\pi_0$, et la lecture la cite (\q{puisque $N'$ est central}). L'hypothèse plus faible $[N, N'] = 1$ ne suffit pas à l'équivalence. Dans le groupe des quaternions $Q_8$, avec $N = D(Q_8) = \mathrm{Cent}(Q_8)$, d'ordre~$2$, et $N' = Q_8$, on a $[N, N'] = 1$ et $\pi_0 = 1$, donc toute forme sur $\pi_0$ est nulle, alors que $\mathcal D = N/[G, N] = N$ n'est pas trivial (exemple non vérifié en Lean). La commutativité de $\pi_0$ découle de $D(G) \subset N$ (lemme~\ref{lem:133-D}) et n'est pas une hypothèse de plus. L'isomorphisme $N/D(G) \simeq \mathcal D/\lambda_G(\pi_0 \otimes \pi_0)$ de la page n'est démontré ici que sous la forme de l'équivalence.
\end{remarque}

Soient enfin $E$ un groupe, $\iota : \pi_1 \to E$ un homomorphisme injectif d'image centrale, et $q : E \to \pi_0$ un homomorphisme de noyau $\iota(\pi_1)$ : une extension centrale de $\pi_0$ par $\pi_1$, si $q$ est surjectif, ce dont on ne se sert pas. Soit $G \times_{\pi_0} E$ le produit fibré et $G_1$ son quotient par l'image antidiagonale $\{(a, \iota(a)^{-1})\}$ de $\pi_1$, centrale, prise en Lean par son sous-groupe distingué engendré.

\begin{enonce}[Pages 48 et 52, le changement de $G$ en $G_1$\piste{133-centre-and-derived-group-from-two-crossed-modules}]
Supposons $D(G) \subset N$ et $N' \subset \mathrm{Cent}(G)$.
\begin{enumerate}
\item Pour $e, f \in E$, $[e, f] = \iota(c_E(e, f))$ pour un unique $c_E(e, f) \in \pi_1$, qui ne dépend que des images de $e$ et $f$ dans $\pi_0$.
\item Dans $G_1$, le commutateur des classes de $(g, e)$ et $(z, f)$ est la classe de $([g, z]\,c_E(e, f), 1)$.
\item En particulier, si $z \in \overline{N'}$, ce commutateur est l'image de $\Psi_G(\bar z)(\bar g)\,c_E(e, f) \in \pi_1$ ; et la classe dans $\mathcal D$ de $[x, y]\,c$, pour $c \in \pi_1$, est $\lambda_G(\bar x, \bar y)\,\beta(c)$, où $\beta : \pi_1 \to \mathcal D$ est le passage au quotient.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) L'image de $[e, f]$ dans $\pi_0$ est le commutateur des images, trivial puisque $\pi_0$ est commutatif ; $[e, f]$ est donc dans $\operatorname{Ker} q = \iota(\pi_1)$, et $\iota$ est injectif. Si $e$ et $e'$ ont même image, $e' = e\,\iota(a)$, et de même $f' = f\,\iota(b)$ ; comme $\iota(a)$ et $\iota(b)$ sont centraux, le lemme~\ref{lem:133-central} donne $[e', f'] = [e, f]$.

(2) Le commutateur de $(g, e)$ et $(z, f)$ dans le produit fibré est $([g, z], [e, f]) = ([g, z], \iota(c))$, $c = c_E(e, f)$, et
\[
([g, z], \iota(c))^{-1}\,([g, z]\,c, 1) = (c, \iota(c)^{-1})
\]
est dans l'image antidiagonale de $\pi_1$ ; les deux éléments ont donc même classe dans $G_1$. L'élément $([g, z]\,c, 1)$ est bien dans le produit fibré, $[g, z]\,c$ étant dans $N$.

(3) Si $z \in \overline{N'}$, $[g, z] = \Psi_G(\bar z)(\bar g)$ par définition. La seconde assertion est $\overline{[x, y]\,c} = \overline{[x, y]}\;\bar c$.
\end{proof}

\begin{remarque}
Ce calcul donne les deux formules de la page, $\Psi_{G_1} = \Psi_G + \tilde c_E\,\alpha$ et $\lambda_{G_1} = \lambda_G + \beta c_E$, écrites additivement : dans $G_1$, un commutateur est le produit du commutateur dans $G$ et de la valeur de $c_E$. L'ordre des facteurs fixe le signe que la page laisse ouvert (\q{au signe près}). Avec $[x, y] = xyx^{-1}y^{-1}$ et $\Psi_G(\bar z)(\bar g) = [g, z]$, le terme correctif est $c_E(\bar g, \bar z)$, c'est-à-dire $\tilde c_E(\alpha(\bar z))$ évalué en $\bar g$, au signe près selon le côté où l'on curryfie. L'identification des deux modules croisés de $G_1$ avec ceux de $G$ n'est pas formalisée ; elle ferait de cette égalité d'éléments une égalité d'applications $\Psi_{G_1} = \Psi_G \cdot \tilde c_E\,\alpha$ sur un même $\mathfrak Z$.
\end{remarque}

\begin{encadre}
\begin{exemple}[Grothendieck, pages 42 et 43, quotient affine non constructible\piste{133-affine-quotient-not-constructible}]\nonverifie
Sur une base de caractéristique mixte, soit $G$ une extension d'un schéma abélien $A$ par $\mathbb G_a$, non triviale en un point $y$ de caractéristique~$0$ et triviale en une spécialisation $s$ de caractéristique~$p$. Alors $(G_y)_{\mathrm{aff}} = 1$ et $(G_s)_{\mathrm{aff}} \simeq \mathbb G_a$ : le plus grand quotient affine des fibres d'un schéma en groupes lisse à fibres connexes ne varie pas de façon constructible.
\end{exemple}
\end{encadre}

\begin{remarque}
La page~43 ne suppose pas l'extension triviale en $s$ : elle écrit \q{cependant en \emph{toute} spécialisation $s$ de $y$ de car.\ $p > 0$, on aura $(G_s)_{\mathrm{aff}} \simeq \mathbb G_a$} (\lot{133}{3}{43}), \q{en} restant douteux, d'après les révisions du 14 novembre et du 4 décembre 2026 sur le fac-similé, passes machine non vérifiées par un lecteur (la première lecture portait \q{triviale}). L'énoncé encadré en est le cas d'une extension triviale en $s$ ; la forme de la page repose sur le \q{bien connu} de la page~42, que la page ne démontre pas.
\end{remarque}

\rubrique{Non démontré ici} L'identification des modules croisés de $G_1$ avec ceux de $G$ ; l'isomorphisme $N/D(G) \simeq \mathcal D/\lambda_G(\pi_0\otimes\pi_0)$ au-delà de l'équivalence ; l'obstruction dans $H^3$ et l'indétermination dans $H^2$ (page~45) ; les conditions b) et c) des pages~50 à~53 ; la réduction aux formes alternées ; les suites de Witt, les $\lambda$-anneaux et les groupes formels (pages~34 à~39), les pages~41 à~43 sur Chevalley.
\section[Cote 161-1 : la partie fixe d'une adjonction, les adjonctions idempotentes, les objets locaux]{Cote 161-1 : la partie fixe d'une adjonction, les adjonctions idempotentes, les objets locaux\protect\verifie{CategoryTheory/Folder161_1}}\label{sec:161-1}

\rubrique{Le feuillet} La cote 161-1, \emph{Catégories : notes manuscrites (s.d.)}, dix-neuf pages sans date, appartient au groupe des dossiers rassemblés par Grothendieck sur différentes thématiques, que l'inventaire date \q{[après 1961-vers 1977]}. Les pages~3 à~7 étudient un couple de foncteurs adjoints $E \rightleftarrows F$ et les équivalences qu'il induit entre des sous-catégories des deux côtés. La page~3 s'ouvre sur \q{Foncteurs adjoints [demander Schanuel]} et écrit le critère~(1) de pleine fidélité sur une sous-catégorie pleine. Elle porte en marge \q{donner un exemple montrant que cette condition n'est pas surabondante, avec $E'$ réduit à un élément} (\lot{161-1}{1}{3}). La page~5 dresse la liste des conditions équivalentes qui définissent aujourd'hui une adjonction idempotente (\lot{161-1}{1}{5}). La page~7 se demande si une sous-catégorie réflexive est le lieu des objets locaux pour les flèches que le réflecteur inverse, et conclut \q{Or c'est vrai sauf erreur…} (\lot{161-1}{1}{7}).

\rubrique{Conventions} On note, comme la lecture, $u$ l'adjoint à gauche de $v$, $\eta : \mathrm{id}_E \to vu$ l'unité et $\varepsilon : uv \to \mathrm{id}_F$ la coünité (le manuscrit écrit $i$ et $j$).

\rubrique{Énoncés}

\begin{enonce}[(1), page 3]
Soient $E' \subset E$ une sous-catégorie pleine et $\overline{E}'$ sa clôture par isomorphie. Alors
\[
  \begin{gathered}
  u|E' \text{ est pleinement fidèle et } vu(E') \subset \overline{E}' \\
  \iff \text{pour tout } Y \in E',\ \eta_Y : Y \to vu(Y) \text{ est un isomorphisme.}
  \end{gathered}
\]
La seconde condition du membre de gauche n'est pas surabondante : la pleine fidélité de $u|E'$ ne force pas $vu$ à ramener $E'$ dans $\overline{E}'$.
\end{enonce}

\begin{enonce}[Adjonctions idempotentes, page 5]
Les conditions \q{$\eta v : v \to vuv$ est un isomorphisme} et \q{$\varepsilon u : uvu \to u$ est un isomorphisme} de la condition~2 du manuscrit sont redondantes : chacune des quatre conditions ($\eta v$, $v\varepsilon$, $\varepsilon u$, $u\eta$ inversible) implique les trois autres.
\end{enonce}
\generalpool{CategoryTheoryToolkit}{AdjunctionIdempotent}

Les identités triangulaires disent que les deux composés suivants sont des identités ; dans chaque ligne, une flèche est donc inversible si et seulement si l'autre l'est. L'énoncé ajoute le passage d'une ligne à l'autre.
\[
\begin{tikzcd}
v \arrow[r, "\eta v"] \arrow[rr, bend right=30, "\mathrm{id}_v"'] & vuv \arrow[r, "v\varepsilon"] & v
\end{tikzcd}
\qquad\qquad
\begin{tikzcd}
u \arrow[r, "u\eta"] \arrow[rr, bend right=30, "\mathrm{id}_u"'] & uvu \arrow[r, "\varepsilon u"] & u
\end{tikzcd}
\]

\begin{enonce}[Objets locaux, pages 6 et 7]
Soient $\alpha : E_1 \to E$ un foncteur pleinement fidèle admettant un adjoint à gauche $\alpha'$, et $\Sigma$ la classe des flèches de $E$ que $\alpha'$ rend inversibles. Une flèche $f : X \to Y$ est dans $\Sigma$ si et seulement si $\operatorname{Hom}_E(Y, \alpha Z_1) \to \operatorname{Hom}_E(X, \alpha Z_1)$ est bijective pour tout $Z_1 \in E_1$ ; et un objet $\xi$ de $E$ tel que $\operatorname{Hom}_E(-, \xi)$ transforme les flèches de $\Sigma$ en bijections (un objet $\Sigma$-local) est dans l'image essentielle de $\alpha$.
\end{enonce}

On rappelle que la bijection d'adjonction $\operatorname{Hom}_F(uX, P) \simeq \operatorname{Hom}_E(X, vP)$ envoie $g$ sur $\eta_X \circ v(g)$ (on compose de gauche à droite : $\eta_X$, puis $v(g)$), et qu'on a les identités triangulaires $\eta_{vP}\,;v(\varepsilon_P) = \mathrm{id}_{vP}$ et $u(\eta_X)\,;\varepsilon_{uX} = \mathrm{id}_{uX}$. Dans les démonstrations qui suivent, on écrit $f\,;g$ pour « $f$ puis $g$ ».

\begin{lemme}\label{lem:161-1-hom}
Pour $X, Y \in E$, l'application $\operatorname{Hom}_E(X, Y) \to \operatorname{Hom}_F(uX, uY)$, $f \mapsto u(f)$, est bijective si et seulement si l'application $f \mapsto f\,;\eta_Y$, de $\operatorname{Hom}_E(X, Y)$ dans $\operatorname{Hom}_E(X, vuY)$, l'est.
\end{lemme}

\begin{proof}
La seconde application est la composée de la première et de la bijection d'adjonction : celle-ci envoie $u(f)$ sur $\eta_X\,;vu(f)$, qui vaut $f\,;\eta_Y$ par naturalité de $\eta$. C'est la phrase de la page~3 : l'application \q{se déduit de l'application $i(Y) : Y \to vu(Y)$ au moyen de $\mathrm{Hom}(X, i(Y))$}.
\end{proof}

\begin{proof}[Démonstration de (1)]
Supposons que $\eta_Y$ soit un isomorphisme pour tout $Y \in E'$. Pour $X, Y \in E'$, la composition avec $\eta_Y$ est alors bijective, et $u|E'$ est pleinement fidèle par le lemme~\ref{lem:161-1-hom} ; et $vu(Y)$, isomorphe à $Y$, est dans $\overline{E}'$.

Réciproquement, soit $Y \in E'$ ; par hypothèse il existe $Z \in E'$ et un isomorphisme $e : vu(Y) \to Z$. Le lemme~\ref{lem:161-1-hom}, appliqué aux couples $(Z, Y)$ et $(Y, Y)$ d'objets de $E'$, dit que $f \mapsto f\,;\eta_Y$ est bijective de $\operatorname{Hom}(Z, Y)$ sur $\operatorname{Hom}(Z, vuY)$ et de $\operatorname{Hom}(Y, Y)$ sur $\operatorname{Hom}(Y, vuY)$. Par la surjectivité de la première, il existe $g : Z \to Y$ avec $g\,;\eta_Y = e^{-1}$. Posons $s = e\,;g : vu(Y) \to Y$. D'une part $s\,;\eta_Y = e\,;e^{-1} = \mathrm{id}_{vuY}$. D'autre part $(\eta_Y\,;s)\,;\eta_Y = \eta_Y\,;(s\,;\eta_Y) = \eta_Y = \mathrm{id}_Y\,;\eta_Y$, et l'injectivité de la seconde bijection donne $\eta_Y\,;s = \mathrm{id}_Y$. Donc $\eta_Y$ est un isomorphisme, d'inverse $s$.
\end{proof}

\begin{proof}[L'exemple demandé en marge]
Prenons pour $E$ la catégorie des ensembles, pour $F$ la catégorie ponctuelle, pour $u$ l'unique foncteur $E \to F$ et pour $v$ le foncteur qui pointe un ensemble à un élément $\{*\}$ ; on a $u \dashv v$ parce que $\{*\}$ est final. Soit $E' = \{\varnothing\}$, réduite à un objet. Alors $u|E'$ est pleinement fidèle, puisque $\operatorname{Hom}(\varnothing, \varnothing)$ et $\operatorname{Hom}(u\varnothing, u\varnothing)$ ont chacun un seul élément ; mais $vu(\varnothing) = \{*\}$ n'est pas isomorphe à $\varnothing$, et $\eta_\varnothing : \varnothing \to \{*\}$ n'est pas un isomorphisme. La condition $vu(E') \subset \overline{E}'$ est donc nécessaire à l'équivalence~(1).
\end{proof}

\begin{proof}[Démonstration de l'énoncé sur les objets locaux]
\emph{Caractérisation de $\Sigma$.} Par l'adjonction $\alpha' \dashv \alpha$, $\operatorname{Hom}_E(Y, \alpha Z_1) \simeq \operatorname{Hom}_{E_1}(\alpha' Y, Z_1)$ naturellement en $Y$, de sorte que la composition avec $f$ à la source correspond à la composition avec $\alpha'(f)$. Par le lemme de Yoneda, $\alpha'(f)$ est un isomorphisme si et seulement si $\operatorname{Hom}_{E_1}(\alpha' Y, Z_1) \to \operatorname{Hom}_{E_1}(\alpha' X, Z_1)$ est bijective pour tout $Z_1$. En particulier tout objet $\alpha Z_1$, et tout objet qui lui est isomorphe, est $\Sigma$-local.

\emph{Un objet local est dans l'image essentielle.} Soit $\xi$ un objet $\Sigma$-local et $\eta = \eta_\xi : \xi \to \alpha\alpha'\xi$ l'unité. Pour tout $Z_1$, la composition avec $\eta$, de $\operatorname{Hom}_E(\alpha\alpha'\xi, \alpha Z_1)$ dans $\operatorname{Hom}_E(\xi, \alpha Z_1)$, est bijective : c'est la bijection d'adjonction $\operatorname{Hom}_{E_1}(\alpha'\xi, Z_1) \simeq \operatorname{Hom}_E(\xi, \alpha Z_1)$ lue à travers la pleine fidélité de $\alpha$. Par la caractérisation qui précède, $\eta \in \Sigma$. Comme $\xi$ est local, la composition avec $\eta$, de $\operatorname{Hom}(\alpha\alpha'\xi, \xi)$ dans $\operatorname{Hom}(\xi, \xi)$, est bijective ; il existe donc $r : \alpha\alpha'\xi \to \xi$ avec $\eta\,;r = \mathrm{id}_\xi$. Alors $\eta\,;(r\,;\eta) = \eta = \eta\,;\mathrm{id}$, et comme la composition avec $\eta$ est injective sur les flèches à valeurs dans l'objet local $\alpha\alpha'\xi$, $r\,;\eta = \mathrm{id}$. Ainsi $\xi \simeq \alpha(\alpha'\xi)$. Avec la dernière phrase du paragraphe précédent, on obtient que les objets $\Sigma$-locaux sont exactement ceux de l'image essentielle de $\alpha$.
\end{proof}

\begin{enonce}[(2), page 3]
Soient $F' \subset F$ une sous-catégorie pleine et $\overline{F}'$ sa clôture par isomorphie. Alors
\[
  \begin{gathered}
  v|F' \text{ est pleinement fidèle et } uv(F') \subset \overline{F}' \\
  \iff \text{pour tout } P \in F',\ \varepsilon_P : uv(P) \to P \text{ est un isomorphisme.}
  \end{gathered}
\]
\end{enonce}

\begin{proof}
C'est la démonstration de~(1) retournée. Pour $P, Q \in F$, l'application $g \mapsto v(g)$, de $\operatorname{Hom}_F(P, Q)$ dans $\operatorname{Hom}_E(vP, vQ)$, suivie de la bijection d'adjonction réciproque $h \mapsto u(h)\,;\varepsilon_Q$, donne $g \mapsto uv(g)\,;\varepsilon_Q = \varepsilon_P\,;g$ par naturalité de $\varepsilon$ : c'est le \q{$\mathrm{Hom}(j(P), Q)$} de la page, et $v$ est bijective sur $\operatorname{Hom}(P, Q)$ si et seulement si $g \mapsto \varepsilon_P\,;g$ l'est. Si $\varepsilon_P$ est inversible pour tout $P \in F'$, la composition avec $\varepsilon_P$ est bijective, et $uv(P) \simeq P$. Réciproquement, soient $P \in F'$, $Z \in F'$ et $e : uv(P) \to Z$ un isomorphisme ; la surjectivité de $g \mapsto \varepsilon_P\,;g$ sur $\operatorname{Hom}(P, Z)$ donne $g$ avec $\varepsilon_P\,;g = e$. Posons $s = g\,;e^{-1}$. Alors $\varepsilon_P\,;s = \mathrm{id}$, et $\varepsilon_P\,;(s\,;\varepsilon_P) = \varepsilon_P = \varepsilon_P\,;\mathrm{id}$ ; l'injectivité sur $\operatorname{Hom}(P, P)$ donne $s\,;\varepsilon_P = \mathrm{id}$.
\end{proof}

\begin{enonce}[Les cinq conditions, page 3]
Soient $E' \subset E$ et $F' \subset F$ des sous-catégories strictement pleines ; on note $u' : E' \to F'$ et $v' : F' \to E'$ les foncteurs induits quand $u(E') \subset F'$ et $v(F') \subset E'$. Les conditions suivantes sont équivalentes :
\begin{enumerate}
\item $E'$ vérifie~(1), $F'$ vérifie~(2), et $F' = \overline{u(E')}$, $E' = \overline{v(F')}$ ;
\item $u(E') \subset F'$, $v(F') \subset E'$, et $u'$, $v'$ sont pleinement fidèles ;
\item $u(E') \subset F'$, $v(F') \subset E'$, et $u'$ est une équivalence ;
\item $u(E') \subset F'$, $v(F') \subset E'$, et $v'$ est une équivalence.
\end{enumerate}
De plus, si $E'$ strictement pleine vérifie~(1), $\alpha(E') = \overline{u(E')}$ vérifie~(2) et $\beta(\alpha(E')) = E'$ ; dualement pour $F'$.
\end{enonce}

\begin{proof}
On lit \q{$u'$ est une équivalence} comme \q{$u'$ est pleinement fidèle et tout objet de $F'$ est isomorphe à un $u(Y)$, $Y \in E'$}. On utilise deux faits : si $\eta_Y$ est inversible, $\varepsilon_{uY}$ l'est, puisque $u(\eta_Y)\,;\varepsilon_{uY} = \mathrm{id}$ ; et si $\varepsilon_P$ l'est, $\eta_{vP}$ l'est, par l'autre identité triangulaire. Les objets où $\eta$ (resp. $\varepsilon$) est inversible forment une sous-catégorie strictement pleine, par naturalité.

Si $u(E') \subset F'$, $v(F') \subset E'$, $\eta$ est inversible sur $E'$ et $\varepsilon$ sur $F'$, alors 1.\ vaut : un $P \in F'$ est isomorphe, par $\varepsilon_P$, à $u(vP)$ avec $vP \in E'$, et tout objet isomorphe à un $u(Y)$, $Y \in E'$, est dans $F'$, strictement pleine ; de même pour $E'$, par $\eta_Y^{-1}$. Réciproquement 1.\ donne $u(E') \subset F'$, $v(F') \subset E'$, et, par~(1) et~(2), la pleine fidélité de $u'$ et $v'$ et l'essentielle surjectivité de $u'$ et de $v'$ ; donc 1.\ entraîne 2., 3.\ et~4.

Sous 2., $vu(E') \subset v(F') \subset E'$, et (1) donne $\eta$ inversible sur $E'$ ; de même (2) donne $\varepsilon$ inversible sur $F'$ ; d'où 1. Sous 3., (1) donne de même $\eta$ inversible sur $E'$ ; un $P \in F'$ est isomorphe à un $u(Y)$, $Y \in E'$, où $\varepsilon$ est inversible par le premier fait ; donc $\varepsilon_P$ l'est, d'où 1. Le cas~4.\ est symétrique.

Pour la bijection : si $Y \in E'$, $Y \simeq vu(Y)$ par $\eta_Y$ et $uY \in \alpha(E')$ ; si $Y \simeq v(P)$ avec $P \simeq u(Y')$, $Y' \in E'$, alors $Y \simeq vu(Y') \simeq Y'$ et $Y \in E'$. Et $\varepsilon$ est inversible sur $\alpha(E')$ par le premier fait.
\end{proof}

\begin{enonce}[Les points fixes, page 4]
Soient $E_0 \subset E$ la sous-catégorie pleine des $Y$ où $\eta_Y$ est inversible et $F_0 \subset F$ celle des $P$ où $\varepsilon_P$ l'est. Ce sont les plus grandes sous-catégories vérifiant~(1) et~(2) ; on a $F_0 = \overline{u(E_0)}$, $E_0 = \overline{v(F_0)}$, et $u$, $v$ induisent des équivalences quasi-inverses $E_0 \simeq F_0$.
\end{enonce}

\begin{proof}
La maximalité est la forme de~(1) et~(2) démontrée plus haut : $E'$ vérifie~(1) si et seulement si $E' \subset E_0$. Par les deux faits de la démonstration précédente, $u(E_0) \subset F_0$ et $v(F_0) \subset E_0$ ; les égalités $F_0 = \overline{u(E_0)}$ et $E_0 = \overline{v(F_0)}$ en résultent comme dans le cas~1.\ ci-dessus. Les foncteurs induits $u_0 : E_0 \to F_0$ et $v_0 : F_0 \to E_0$ sont quasi-inverses, par les isomorphismes naturels $\eta_Y : Y \to v_0u_0(Y)$ et $\varepsilon_P : u_0v_0(P) \to P$.
\end{proof}

\begin{enonce}[Conditions 1), 3) et~4), page 5 ; la préservation des colimites]
La condition~1), $\operatorname{Im} v \subset E_0$ et $\operatorname{Im} u \subset F_0$ (la page écrit en~1') $\operatorname{Im} u \subset E_0$, lapsus pour $F_0$ que montre~3'), d'après la lecture de Michel Hua sur le fac-similé, \#267), est l'idempotence, et chacune de ses moitiés suffit. Si $\operatorname{Im} u \subset F_0$, l'inclusion $E_0 \subset E$ admet pour adjoint à gauche $v_0 \circ u'$, $X \mapsto vu(X)$ ; si $\operatorname{Im} v \subset E_0$, l'inclusion $F_0 \subset F$ admet pour adjoint à droite $u_0 \circ v'$, $P \mapsto uv(P)$. Ce réflecteur $E \to E_0$ commute aux limites inductives et l'inclusion $E_0 \subset E$ aux limites projectives ; $E_0$ a les limites inductives qu'a $E$ ; dualement, le coréflecteur $F \to F_0$ commute aux limites projectives, l'inclusion $F_0 \subset F$ aux limites inductives, et $F_0$ a les limites projectives qu'a $F$. Enfin, pour une adjonction idempotente, $u \simeq \beta\, u_0\, \alpha'$ et $v \simeq \alpha\, v_0\, \beta'$, avec $\alpha'$ le réflecteur, qui est un passage à la catégorie des fractions, $\beta' $ le coréflecteur, et $\alpha$, $\beta$ les inclusions ; $\beta\, u_0 : E_0 \to F$ est pleinement fidèle (condition~4)).
\end{enonce}

\begin{proof}
\emph{Condition~1).} $Y = vP$ est dans $E_0$ si et seulement si $\eta_{vP}$ est inversible, et $uX \in F_0$ si et seulement si $\varepsilon_{uX}$ l'est : c'est l'énoncé sur les adjonctions idempotentes.

\emph{Le réflecteur.} Si $\operatorname{Im} u \subset F_0$, le foncteur $X \mapsto vu(X)$ arrive dans $E_0$, et il est adjoint à gauche de l'inclusion $E_0 \subset E$, d'unité $\eta_X : X \to vu(X)$ et de coünité $\eta_Y^{-1}$ en $Y \in E_0$ ; c'est le calcul de Hom de la page~5. Dualement, si $\operatorname{Im} v \subset E_0$, le foncteur $P \mapsto uv(P)$ est adjoint à droite de l'inclusion $F_0 \subset F$, de coünité $\varepsilon_P$ ; c'est le calcul entre crochets de la page~4. Ces deux adjonctions sont démontrées en Lean dans le même fichier général que l'énoncé sur les adjonctions idempotentes.

\emph{Limites.} Un adjoint à gauche commute aux limites inductives, un adjoint à droite aux limites projectives. Une sous-catégorie réflexive a les limites inductives de la catégorie ambiante : on réfléchit la limite inductive calculée dans $E$.

\emph{Condition~4).} Pour $X \in E$, $u_0(vu(X)) = uvu(X)$, et $\varepsilon_{uX} : uvu(X) \to u(X)$ est inversible et naturel en $X$ : d'où $\beta\,u_0\,\alpha' \simeq u$. De même $\eta_{vP}^{-1} : vuv(P) \to v(P)$ donne $\alpha\,v_0\,\beta' \simeq v$. Le foncteur $\beta\,u_0$ est pleinement fidèle comme composé d'une équivalence et d'une inclusion pleine. Enfin, un adjoint à gauche dont l'adjoint à droite est pleinement fidèle est une localisation en les flèches qu'il inverse ; c'est le cas de $\alpha'$.
\end{proof}

\begin{enonce}[La descente d'adjoints, page 6]
Soient $\alpha : E_1 \to E$ pleinement fidèle d'adjoint à gauche $\alpha'$, et $\psi : E_1^{\circ} \to \mathrm{Ens}$ tel que $\psi \circ \alpha'$ soit représentable. Alors $\psi$ est représentable. Par suite, si $\beta : E_1 \to F$ est un foncteur tel que $u = \beta\alpha'$ admette un adjoint à droite, $\beta$ admet un adjoint à droite.
\end{enonce}

\begin{proof}
Soit $\xi \in E$ représentant $\psi \circ \alpha'$ : $\operatorname{Hom}_E(X, \xi) \simeq \psi(\alpha' X)$, naturellement en $X$. Si $f : X \to Y$ est dans $\Sigma$, la composition avec $f$, de $\operatorname{Hom}(Y, \xi)$ dans $\operatorname{Hom}(X, \xi)$, correspond à $\psi(\alpha' f)$, qui est bijective puisque $\alpha'(f)$ est inversible ; $\xi$ est donc $\Sigma$-local, et, par l'énoncé sur les objets locaux, il existe $\xi_1 \in E_1$ et un isomorphisme $\alpha \xi_1 \simeq \xi$. Pour $Z \in E_1$, on compose alors les bijections
\[
  \operatorname{Hom}_{E_1}(Z, \xi_1) \simeq \operatorname{Hom}_E(\alpha Z, \alpha \xi_1) \simeq \operatorname{Hom}_E(\alpha Z, \xi) \simeq \psi(\alpha'\alpha Z) \simeq \psi(Z),
\]
la première par la pleine fidélité de $\alpha$, la dernière par $\psi$ appliqué à la coünité $\alpha'\alpha Z \to Z$, inversible puisque $\alpha$ est pleinement fidèle. La naturalité en $Z$ résulte de celle de la coünité. Donc $\psi$ est représenté par $\xi_1$.

Pour la seconde assertion, $\beta$ admet un adjoint à droite si et seulement si, pour tout $P \in F$, le préfaisceau $Z \mapsto \operatorname{Hom}_F(\beta Z, P)$ sur $E_1$ est représentable. Composé avec $\alpha'$, c'est $X \mapsto \operatorname{Hom}_F(\beta\alpha' X, P)$, représentable puisque $\beta\alpha'$ a un adjoint à droite. La première assertion conclut.
\end{proof}

La situation de la descente d'adjoints, avec $\alpha' \dashv \alpha$ et $\alpha$ pleinement fidèle : si $u = \beta\alpha'$ a un adjoint à droite, $\beta$ en a un.
\[
\begin{tikzcd}[column sep=huge]
E \arrow[r, shift left=1.2ex, "\alpha'"] \arrow[rr, bend left=40, "u = \beta\alpha'"] & E_1 \arrow[l, shift left=1.2ex, "\alpha"] \arrow[r, "\beta"] & F
\end{tikzcd}
\]

\begin{remarque}
L'exemple ci-dessus répond à la question de la marge de la page~3, avec $E'$ réduit à un objet ; la réponse de la lecture, \q{Elle l'est}, est juste.
\end{remarque}

\begin{remarque}
L'énoncé des pages~6 et~7 vaut pour toute sous-catégorie réflexive. La caractérisation de $\Sigma$ est classique : Gabriel et Zisman établissent, au chapitre~I de leur livre de 1967 \cite{gabrielzisman1967}, que l'adjoint à gauche d'un foncteur pleinement fidèle est la localisation par les flèches qu'il rend inversibles. L'identification des objets $\Sigma$-locaux à l'image essentielle, le \q{Or c'est vrai} de la page~7, est un lemme de base de la théorie des localisations.
\end{remarque}

\begin{remarque}
La cinquième condition de la page~3, \q{—— et $u'$ et $v'$ pl. fid.}, répète mot pour mot la deuxième ; l'énoncé ci-dessus en retient quatre.
\end{remarque}

\begin{remarque}
La descente de la page~6 tient sans l'hypothèse que $\beta$ soit pleinement fidèle, dont la démonstration ne se sert pas. Pour une catégorie $F$ quelconque, la réduction de la page au cas $\mathrm{Ob}\,F = \mathrm{Ob}\,E_1 \cup \{a\}$ revient à traiter un objet $P$ de $F$ à la fois, comme on l'a fait. La vérification suppose que les ensembles de flèches de $E$, $E_1$ et $F$ vivent dans le même univers, comme le demande la notion de foncteur représentable.
\end{remarque}

\begin{remarque}
La page~5 construit le réflecteur de $E_0$ sous la seule hypothèse $\operatorname{Im} u \subset F_0$, et le coréflecteur de $F_0$ sous $\operatorname{Im} v \subset E_0$. Ces deux hypothèses sont équivalentes par l'énoncé sur les adjonctions idempotentes, et l'identité triangulaire du réflecteur passe par cette équivalence.
\end{remarque}

\begin{remarque}
Les conditions équivalentes qui définissent une adjonction idempotente et l'équivalence entre les parties fixes sont exposées par Borceux (1994, §§~3.4 et~4.2) \cite{borceux1994}.
\end{remarque}

\begin{remarque}
La théorie des topos se sert de ces énoncés. Un sous-topos d'un topos $E$ est une sous-catégorie pleine réflexive dont le réflecteur est exact à gauche, et le faisceau associé est ce réflecteur ; les objets locaux des pages~6 et~7 sont alors les faisceaux, et $\Sigma$ la classe des flèches bicouvrantes. La page~15 du dossier, que l'onglet Findings range parmi les pistes déjà publiées, en tire en une demi-page le critère de reconnaissance de Giraud sous sa forme de localisation exacte à gauche d'un topos de préfaisceaux (SGA~4, exposé~IV \cite{sga4-1}). Les sous-topos classifiants de la cote~161-2 (section~\ref{sec:161-2}) et le $2$-produit de topos de la cote~161-3 (section~\ref{sec:161-3}) s'écrivent dans ce langage ; l'adjonction $\mathcal O \dashv \mathrm{Spec}$ de la section~\ref{sec:115} en est un exemple.
\end{remarque}

Le calcul des contractions des pages~11 et~12 est une notation et non un énoncé ; l'édition retient comme énoncé la question que la page~12 pose et résout par ses ficelles.

\begin{encadre}
\begin{definition}[Grothendieck, pages 11 et 12, contractions\piste{161-1-contractions-string-calculus}]
La catégorie monoïdale symétrique libre $\Phi(A)$ sur $A$ est étendue par des contractions, accouplements $L'_j \otimes L''_j \to \mathbf 1$ qui évaluent chaque facteur apparié contre son partenaire. On obtient un calcul diagrammatique pour les catégories monoïdales à duaux ; les ficelles dessinées en marge de la page~12 notent quel facteur est apparié à quel autre.
\end{definition}
\end{encadre}

\noindent\emph{L'idée.} Pour un objet inversible $L$, d'inverse $L'$, il y a deux façons naturelles d'accoupler $L'$ et $L$ : échanger les facteurs puis appliquer $\varphi_{L,L'}$, ou prendre l'accouplement $\psi_{L',L}$ qu'impose l'identité triangulaire. Elles diffèrent de la façon dont la symétrie agit sur $L \otimes L$, qui est, $L \otimes L$ étant inversible, la multiplication par un scalaire de carré~$1$ ; pour une droite impaire des super-espaces vectoriels, ce scalaire vaut~$-1$.

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 12, \q{Relations entre $\varphi_{L',L}$ et $\psi_{L',L}$ ?}]\verifie[\leanblobmain]{CategoryTheory/Folder161_1}
Soient $C$ une catégorie monoïdale symétrique, de symétrie $s$, et $L$ un objet inversible, d'inverse $L'$ donné par un isomorphisme $\varphi_{L,L'} : L \otimes L' \xrightarrow{\sim} \mathbf 1$. Posons $\varphi_{L',L} = \varphi_{L,L'} \circ s_{L',L} : L' \otimes L \xrightarrow{\sim} \mathbf 1$. Il existe un unique morphisme $\psi_{L',L} : L' \otimes L \to \mathbf 1$ tel que
\[
  \varphi_{L,L'} \otimes \mathrm{id}_L = \mathrm{id}_L \otimes \psi_{L',L} \ :\ L \otimes L' \otimes L \longrightarrow L
\]
(aux contraintes d'associativité et d'unité près), et c'est un isomorphisme. Pour un scalaire $e \in \operatorname{End}(\mathbf 1)$, on a $\varphi_{L',L} = e \cdot \psi_{L',L}$ si et seulement si la symétrie $s_{L,L}$ agit sur $L \otimes L$ par $e$. En particulier
\[
  \varphi_{L',L} = \varepsilon(L) \cdot \psi_{L',L},
\]
où $\varepsilon(L) \in \operatorname{Aut}(\mathbf 1)$ est le scalaire par lequel $s_{L,L}$ agit sur $L \otimes L$ ; il ne dépend que de $L$, non de l'inverse $(L', \varphi_{L,L'})$ choisi, et $\varepsilon(L)^2 = 1$.
\end{theoreme*}
\end{encadre}

Un scalaire $e : \mathbf 1 \to \mathbf 1$ agit sur tout objet $X$ par $e \cdot \mathrm{id}_X = e \otimes \mathrm{id}_X$, lu à travers $\mathbf 1 \otimes X \simeq X$ ; cette action commute à toutes les flèches, et $e \cdot \mathrm{id}_{X \otimes Y} = (e \cdot \mathrm{id}_X) \otimes \mathrm{id}_Y$. Sur $\mathbf 1$, elle redonne $e$. Comme précédemment, on écrit $f\,;g$ pour « $f$ puis $g$ ».

\begin{proof}
\emph{Existence et unicité de $\psi$.} Comme $L' \otimes L \simeq \mathbf 1$ (par $\varphi_{L',L}$) et $L \otimes L' \simeq \mathbf 1$, le foncteur $L \otimes -$ est une équivalence de $C$, de quasi-inverse $L' \otimes -$ ; il est donc pleinement fidèle, et $\psi_{L',L}$ est l'unique antécédent de l'isomorphisme $\varphi_{L,L'} \otimes \mathrm{id}_L$, lu de $L \otimes (L' \otimes L)$ vers $L \otimes \mathbf 1$. De même $L' \otimes -$ est pleinement fidèle, et, la symétrie échangeant $f \otimes \mathrm{id}_Z$ et $\mathrm{id}_Z \otimes f$, on peut simplifier par $- \otimes L$ ou $- \otimes L'$.

\emph{Le carré de naturalité de la page.} Posons $\varepsilon = \psi_{L',L}^{-1}\,;\varphi_{L',L}$, de sorte que $\varphi_{L',L} = \psi_{L',L}\,;\varepsilon$ ; comme $s_{L,L'}\,;s_{L',L} = \mathrm{id}$, on a $\varphi_{L,L'} = \chi\,;\varepsilon$ avec $\chi = s_{L,L'}\,;\psi_{L',L}$. La naturalité de la symétrie $s_{L,-}$ appliquée à $\varphi_{L,L'} : L \otimes L' \to \mathbf 1$ donne, à l'identification $L \otimes \mathbf 1 \simeq L \simeq \mathbf 1 \otimes L$ près,
\[
  \mathrm{id}_L \otimes \varphi_{L,L'} = s_{L,\, L \otimes L'}\,;(\varphi_{L,L'} \otimes \mathrm{id}_L).
\]
L'hexagone décompose $s_{L,\,L \otimes L'} = (s_{L,L} \otimes \mathrm{id}_{L'})\,;(\mathrm{id}_L \otimes s_{L,L'})$, et l'identité triangulaire remplace $\varphi_{L,L'} \otimes \mathrm{id}_L$ par $\mathrm{id}_L \otimes \psi_{L',L}$ : le membre de droite devient $(s_{L,L} \otimes \mathrm{id}_{L'})\,;(\mathrm{id}_L \otimes \chi)$. Celui de gauche vaut $(\mathrm{id}_L \otimes \chi)\,;(\mathrm{id}_L \otimes \varepsilon)$, et $\mathrm{id}_L \otimes \varepsilon$ est l'action de $\varepsilon$ sur $L$ (encore par la symétrie, $s_{L,\mathbf 1}$ échangeant $\mathrm{id}_L \otimes \varepsilon$ et $\varepsilon \otimes \mathrm{id}_L$). Comme les scalaires commutent aux flèches, il vient
\[
  (\varepsilon \cdot \mathrm{id}_{L \otimes L \otimes L'})\,;(\mathrm{id}_L \otimes \chi) = (s_{L,L} \otimes \mathrm{id}_{L'})\,;(\mathrm{id}_L \otimes \chi),
\]
et l'isomorphisme $\mathrm{id}_L \otimes \chi$ se simplifie : $s_{L,L} \otimes \mathrm{id}_{L'} = (\varepsilon \cdot \mathrm{id}_{L \otimes L}) \otimes \mathrm{id}_{L'}$, puis $s_{L,L} = \varepsilon \cdot \mathrm{id}_{L \otimes L}$ en simplifiant par $- \otimes L'$.

\emph{Unicité du scalaire.} Si $e \cdot \mathrm{id}_{L \otimes L} = e' \cdot \mathrm{id}_{L \otimes L}$, on simplifie deux fois par $- \otimes L$ et l'on trouve $e = e'$. Ainsi $\varepsilon$ est le seul scalaire qui agisse comme $s_{L,L}$, ce qui donne l'équivalence de l'énoncé, l'indépendance de $\varepsilon(L)$ vis-à-vis de $(L', \varphi_{L,L'})$, et $\varepsilon(L)^2 = 1$ puisque $s_{L,L}\,;s_{L,L} = \mathrm{id}$. Enfin, $\psi_{L',L}\,;\varepsilon$ s'écrit $(\varepsilon \cdot \mathrm{id}_{L' \otimes L})\,;\psi_{L',L}$, la forme $\varepsilon(L) \cdot \psi_{L',L}$ de l'énoncé.
\end{proof}

\begingroup\raggedright
L'énoncé tient tel que la lecture le donne, dans toute catégorie monoïdale symétrique, sans supposer que tous les objets soient inversibles (Lean : \href{\leanblobmain/CategoryTheory/Folder161_1.lean}{\texttt{psi\_triangle}, \texttt{psi\_unique}, \texttt{braiding\_self\_eq\_scalar}, \texttt{phiSwap\_eq\_iff}, \texttt{phiSwap\_eq\_scalar\_comp}, \texttt{epsilon\_eq\_of\_inverse}, \texttt{epsilon\_mul\_self}}). La symétrie ne sert qu'à deux endroits : la naturalité de $s_{L,-}$ et l'hexagone, qui sont le carré et les trois colonnes de ficelles sur lesquels la page s'interrompt. Ne sont pas vérifiés en Lean : le calcul diagrammatique des contractions lui-même et la catégorie $\Phi(A)$ ; l'exemple des super-espaces vectoriels, où $\varepsilon(L) = -1$ pour une droite impaire et où les deux trivialisations diffèrent donc d'un signe.\par\endgroup

\rubrique{Non démontré ici} La reconstruction d'une adjonction idempotente à partir de $(E_0, F_0, E_0 \simeq F_0)$ (page~5) ; les pages~9 à~19, sauf la relation de la page~12 entre les deux trivialisations de $L' \otimes L$, démontrée ci-dessus.
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[Quillen, d'après les pages 43 à 45, universalité des correspondances de bordisme\piste{162-5-bordism-correspondences-universal}]\nonverifie
Sur les variétés fermées et les classes d'homotopie d'applications, la catégorie $\mathbf B$ dont les morphismes $X \to Y$ sont les classes de bordisme non orienté de variétés au-dessus de $X \times Y$ est universelle parmi les catégories munies d'un foncteur covariant et d'un foncteur contravariant qui coïncident sur les objets et vérifient le changement de base pour les carrés cartésiens transverses. Tout tel couple $(F'_\bullet, F'^\bullet)$ identifie les correspondances bordantes, une correspondance $Z \to X \times Y$ de composantes $p$, $q$ allant sur $F'_\bullet(q) \circ F'^\bullet(p)$. La page attribue l'énoncé à Quillen.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 43 à 45). L'esquisse finit par \q{Le reste est sans doute l'AQT}, sans rien sur la composition ni sur l'unicité, et le mot \q{fermées} est de l'édition. Mathlib n'a pas le bordisme des variétés. On se reportera aux notes de Grothendieck (\lot{162-5}{3}{43}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 27 à 30, de Rham et Hochschild pour une catégorie formelle\piste{162-5-de-rham-hochschild-flat-formal-category}]\nonverifie
Soient $X_0$ un schéma de caractéristique nulle et $\mathcal C$ une catégorie formelle sur $X_0$ de conormal $\Omega$ plat. Les données de descente sur un $\mathcal O$-module $M$ relativement à $\mathcal C$ correspondent aux $\Omega$-connexions intégrables sur $M$, et le complexe de de Rham $\Lambda^\bullet\Omega \otimes M$ est canoniquement quasi-isomorphe, dans la catégorie dérivée, au complexe de Hochschild $C^\bullet(\mathcal C, M)$.
\end{theoreme*}
\end{encadre}
{\small La page~30 l'énonce sans démonstration, \q{sous les conditions du th. de Quillen} ; le mot \q{intégrables} et la définition de $C^\bullet(\mathcal C, M)$ sont de la lecture. Deux cas particuliers sont classiques, et la lecture les identifie : pour $\mathcal C$ le complété formel de la diagonale d'un $X_0$ lisse sur $\mathbf Q$, les données de descente sont les stratifications, c'est-à-dire les connexions intégrables, et l'énoncé est la comparaison des cohomologies de de Rham et infinitésimale ; pour $X_0$ un point, c'est la comparaison de la cohomologie d'un groupe formel et de celle de son algèbre de Lie. Le cas d'une catégorie formelle quelconque, sans inverse supposé, de conormal plat non nécessairement de type fini, reste ouvert. C'est le pendant formel de la connexion de Gauss--Manin et des connexions projectives de la section~\ref{sec:93} ; la monodromie modérée correspondante, en caractéristique résiduelle $p$, est l'objet des énoncés de la cote~34 (partie \q{Groupes fondamentaux et théorie de Galois}). Mathlib n'a pas les catégories formelles ni les complexes de de Rham sur un schéma. On se reportera aux notes de Grothendieck (\lot{162-5}{2}{27}).\par}

\begin{encadre}
\begin{theoreme*}[Quillen, d'après les pages 21 à 26, catégories formelles à conormal plat\piste{162-5-formal-categories-flat-conormal-de-rham}]\nonverifie
Sur un schéma $X_0$ de caractéristique nulle, le foncteur qui envoie une catégorie formelle $I$-adique sur $X_0$ (un pro-anneau complet augmenté muni d'un $\Delta$ coassociatif et counitaire, sans inverse supposé) sur l'algèbre différentielle graduée $(\Lambda^\bullet\Omega, \delta)$ de son conormal $\Omega = I/I^2$ est une équivalence entre les catégories formelles de $\Omega$ plat et les complexes de de Rham sur $\Lambda^\bullet\Omega$ de $\Omega$ plat, sans hypothèse de finitude sur $\Omega$ ni de lissité sur~$X_0$.
\end{theoreme*}
\end{encadre}
{\small La page~26 l'énonce comme \q{Th. de Quillen}, sans démonstration ni référence, et dit qu'il contient le théorème de Cartan sur les groupes formels en caractéristique nulle. Quand $\Omega$ est localement libre de type fini, la lecture identifie la catégorie formelle à un algébroïde de Lie, de complexe de Chevalley--Eilenberg $(\Lambda^\bullet\Omega, \delta)$ ; la Remarque~1 de la page (que $\delta^2 = 0$ suit des axiomes) est fausse, et l'énoncé encadré suppose $\delta^2 = 0$ dans la définition d'un complexe de de Rham. Mathlib n'a pas les catégories formelles $I$-adiques. On se reportera aux notes de Grothendieck (\lot{162-5}{2}{21}).\par}

\part{Géométrie formelle, modules et représentabilité}
\lettres{Le 11 septembre 1967, une lettre dactylographiée systématise l'étape principale de la preuve de Matsumura de la représentabilité du schéma des automorphismes d'un schéma propre (\lot{91}{2}{30}). Le 21 octobre 1968, Deligne lui écrit qu'un espace analytique compact est un schéma si et seulement si sa réduction l'est (\lot{37}{4}{74}). Le 30 avril 1969, Jacob Murre lui envoie, pour avis, la version préliminaire des notes qu'il rédige à partir de celles de Grothendieck sur les revêtements formels modérément ramifiés (\lot{29}{4}{78}).}
\section[Cote 39 : le théorème de préparation « formel » ; fonctions implicites dans une classe de séries]{Cote 39 : le théorème de préparation « formel » ; fonctions implicites dans une classe de séries\protect\verifie{RingTheory/Folder39}}\label{sec:39}

\rubrique{Le feuillet} La cote 39, \emph{Fonctions et structures \q{élémentaires} [Schémas formels, théorème de préparation] : notes manuscrites (s.d.)}, datée par l'inventaire \q{[vers 1960-1970]}, compte dix-neuf pages en trois ensembles séparés par des intercalaires vierges. Les deux premiers sont deux rédactions successives d'une axiomatique des classes de séries formelles (pages~2 à~7, puis~9 à~16). Le troisième, pages~18 et~19, énonce et démontre un théorème sous un titre souligné de sa main, \q{Th.\ de préparation “formel”} (\lot{39}{1}{18}). La démonstration commence par une réduction, \q{Comme $A$ est séparé et complet pour sa top.\ linéaire, on est ramené aussitôt au cas où $A$ est discret}, puis précise que (i) \q{\textbf{signifie} que les $a_i$ ($0 \leq i \leq N-1$) sont top.\ nilpotents}, où \q{top.} est de lecture douteuse et ne change rien pour $A$ discret, et dit \q{(nilpotent)}, en interligne, l'idéal qu'ils engendrent ; ces lectures sont celles de la révision du 27 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur. Un premier argument, par Nakayama et le gradué associé, est encadré et barré. Le second considère l'application $\varphi : ((b_i), Q) \mapsto \sum b_i Z^i + QF$ et conclut, par le gradué de la filtration $\mathfrak m$-adique, \q{finie}, que $\varphi$ est bijective (\lot{39}{1}{19}).

\rubrique{Énoncés}

\begin{enonce}[Théorème de préparation « formel »]
Soient $A$ un anneau linéairement topologisé, séparé et complet, $Z$ une indéterminée, $F = \sum_{i \geqslant 0} a_i Z^i \in A[[Z]]$, et $N \in \mathbb N$ tel que
\begin{enumerate}
\item[(i)] $a_i$ est topologiquement nilpotent pour $0 \leqslant i \leqslant N - 1$ ;
\item[(ii)] $a_N$ est inversible.
\end{enumerate}
Alors $F$ est un élément régulier de $A[[Z]]$, et $A[[Z]]/F A[[Z]]$ est un $A$-module libre de base les images des $Z^i$, $0 \leqslant i \leqslant N-1$ : tout $G \in A[[Z]]$ s'écrit de façon unique $G = QF + \sum_{0 \leqslant i \leqslant N-1} b_i Z^i$, avec $Q \in A[[Z]]$ et $b_i \in A$.
\end{enonce}

\noindent On ne démontre ici que deux cas particuliers de cet énoncé : le cas d'un anneau complet pour une topologie $I$-adique, avec $a_i \in I$ pour $i < N$ ; et le cas discret auquel la démonstration du feuillet se ramène, avec $a_0, \dots, a_{N-1}$ nilpotents. Dans les deux cas, on écrit le reste $\sum_{i<N} b_i Z^i$ comme un polynôme $r \in A[Z]$ de degré $< N$.

On s'appuie sur le théorème classique de division de Weierstrass, sous la forme suivante : \emph{soient $A$ un anneau séparé et complet pour la topologie $I$-adique et $F \in A[[Z]]$ ; si l'image $\bar F$ de $F$ dans $(A/I)[[Z]]$ est d'ordre $N$ et si le coefficient $a_N$ de $F$ est inversible dans $A$, alors pour tout $G \in A[[Z]]$ il existe un unique couple $(Q, r)$, $Q \in A[[Z]]$, $r \in A[Z]$ de degré $< N$, tel que $G = QF + r$ ; et si $QF = r$ avec $\deg r < N$, alors $Q = 0$ et $r = 0$.}

\begin{lemme}\label{lem:39-adique}
Soient $I$ un idéal de $A$, $A$ séparé et complet pour la topologie $I$-adique, et $F = \sum a_i Z^i$ avec $a_i \in I$ pour $i < N$ et $a_N$ inversible. Alors $F$ est régulier dans $A[[Z]]$, et tout $G \in A[[Z]]$ s'écrit de façon unique $G = QF + r$ avec $Q \in A[[Z]]$ et $r \in A[Z]$ de degré $< N$.
\end{lemme}

\begin{proof}
Si $I = A$, l'anneau $A$, séparé pour la topologie $A$-adique, est nul, et tout est trivial. Supposons $I \neq A$, de sorte que $A/I$ n'est pas nul. Les coefficients de $\bar F$ d'indice $< N$ sont nuls, puisque $a_i \in I$ ; celui d'indice $N$ est l'image de l'inversible $a_N$, donc est inversible dans l'anneau non nul $A/I$, et en particulier non nul. Ainsi $\bar F$ est d'ordre exactement $N$, et, $a_N$ étant inversible, le théorème de division s'applique. Il donne l'existence et l'unicité de l'écriture $G = QF + r$. Si $FH = 0$, on a $HF = 0$ avec le reste $r = 0$ de degré $< N$, donc $H = 0$ : $F$ est régulier.
\end{proof}

\begin{lemme}\label{lem:39-nilp}
Soit $\mathfrak m$ un idéal nilpotent de $A$. Alors $A$ est séparé et complet pour la topologie $\mathfrak m$-adique. Si $a_0, \dots, a_{N-1}$ sont nilpotents, l'idéal qu'ils engendrent est nilpotent.
\end{lemme}

\begin{proof}
La première assertion est l'énoncé général rappelé à la suite de la démonstration, pour le module $A$ : la suite des $\mathfrak m^n$ est nulle à partir d'un rang $k$, et une suite de Cauchy pour la topologie $\mathfrak m$-adique est stationnaire à partir de ce rang. Pour la seconde assertion : l'idéal $\mathfrak m = (a_0, \dots, a_{N-1})$ est contenu dans le nilradical et engendré par un nombre fini d'éléments ; c'est un fait classique qu'un tel idéal est nilpotent (si $a_i^{e} = 0$ pour tout $i$, un produit de $N(e-1)+1$ éléments de $\mathfrak m$ est combinaison de monômes en les $a_i$ dont l'un au moins des exposants atteint $e$). C'est la phrase de la lecture : \q{il est de type fini et engendré par des nilpotents, donc nilpotent}.
\end{proof}
\general{RingTheory/Folder39}

\begin{proof}[Démonstration du cas discret]
Soit $A$ un anneau commutatif quelconque. Supposons que les coefficients $a_i$ d'indice $i < N$ soient nilpotents et que $a_N$ soit inversible. Soit $\mathfrak m$ l'idéal engendré par $a_0, \dots, a_{N-1}$. Par le lemme~\ref{lem:39-nilp}, $\mathfrak m$ est nilpotent et $A$ est séparé et complet pour la topologie $\mathfrak m$-adique. Comme $a_i \in \mathfrak m$ pour $i < N$, le lemme~\ref{lem:39-adique}, appliqué à $I = \mathfrak m$, donne la régularité de $F$ et l'écriture unique.
\end{proof}

\begin{remarque}
Dans le cas adique, l'idéal n'a pas à être de type fini. La lecture n'emploie cette hypothèse que pour obtenir $\mathfrak m^j A[[Z]] = \mathfrak m^j[[Z]]$ dans sa démonstration par le gradué associé.
\end{remarque}

\begin{remarque}
La démonstration ci-dessus admet la division de Weierstrass comme théorème classique, là où la page passe par le gradué associé ; le nom renvoie au théorème de préparation de Weierstrass pour les fonctions analytiques, dont l'énoncé est l'analogue formel.
\end{remarque}

\begin{remarque}
Pour la topologie $I$-adique, \q{topologiquement nilpotent} signifie $a_i \in \sqrt I$, condition plus faible que l'hypothèse $a_i \in I$ du lemme~\ref{lem:39-adique}.
\end{remarque}

\paragraph{L'axiomatique des pages 9 à 14.} Sur un anneau commutatif $k$ quelconque, pour une famille $A_n \subset S_n = k[[t_1, \ldots, t_n]]$, la seconde rédaction pose (I) $t_i \in A_n$ ; (S) si $\varphi \in A_n$ et si $f_1, \ldots, f_n \in A_m$ ont des termes constants nilpotents, $\varphi(f_1, \ldots, f_n) \in A_m$ ; (R) les $A_n$ sont des sous-anneaux unitaires ; (H) l'inverse d'un $A$-morphisme $X_n \to X_n$ qui est un isomorphisme formel est un $A$-morphisme ; (D) les coefficients de $f \in A_{n+m}$ en ses $m$ dernières variables sont dans $A_n$. La page tire de (H) le corollaire~1 (si $f \in A_n$ et si $f(0)$ est inversible dans $k$, $f^{-1} \in A_n$), le corollaire~2 (le couple $(A_n, A_n \cap \mathfrak m_n)$ est zariskien et hensélien) et le corollaire~3 (les fonctions implicites), puis de (D) l'inclusion $A_n \subset k_0[[t]]$, $k_0 = A_0$ (\lot{39}{1}{11}, \lot{39}{1}{12}, \lot{39}{1}{14}). La démonstration du corollaire~1 substitue $t_{n+1} = 1$, substitution que (S) interdit ; la lecture le démontre avec (D) et ne tient le couple pour hensélien que sous (D). On lit ici \q{isomorphisme formel} comme \q{admet un inverse pour la substitution}, et $\mathfrak m_n$ comme l'idéal des séries sans terme constant.

\noindent\emph{L'idée.} On résout $P(Z, t) = 0$ en inversant pour la substitution l'application $(Z, t) \mapsto (P, t)$, dont la dérivée en $Z$ est inversible à l'origine : l'axiome (H) met l'inverse dans la classe, et (S) autorise à y faire $Z = 0$, d'où $F$. Le lemme de Hensel pour le couple $(A_n, A_n \cap \mathfrak m_n)$ est ce cas des fonctions implicites, appliqué à $f(a_0 + Z)$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 12, corollaires 2 et 3\piste{39-inverse-function-axioms-henselian}]\label{thm:39-hensel}
Supposons (I), (S), (R), (H). Si $P \in A_{n+1}$, vu comme série en $(Z, t_1, \ldots, t_n)$, vérifie $P(0) = 0$ et si $\partial P/\partial Z\,(0)$ est inversible dans $k$, l'unique $F \in S_n$ tel que $F(0) = 0$ et $P(F(t), t) = 0$ est dans $A_n$. Le couple $(A_n, A_n \cap \mathfrak m_n)$ est hensélien, en particulier zariskien.
\end{theoreme}
\end{encadre}

\begin{proof}
\emph{Existence et unicité de $F$.} Vu dans $S_n[[Z]]$, $P$ a son terme constant $g_0$ dans l'idéal $I$ des variables, pour lequel $S_n$ est séparé et complet, et son coefficient $g_1$ de $Z$ inversible. La division de Weierstrass de $Z$ par $P$ donne $Z = qP + r$, $r \in S_n$. Le coefficient de $Z$ donne $1 = g_0 q_1 + g_1 q_0$, et $g_0 \in I$ est dans le radical, donc $q_0$ et $q$ sont inversibles ; ainsi $P = q^{-1}(Z - r)$ avec $r = -g_0 q_0 \in I$. La substitution $Z \mapsto G$, $G(0) = 0$, est un morphisme d'anneaux $S_{n+1} \to S_n$ qui envoie $q^{-1}$ sur un inversible : $P(G, t) = 0$ si et seulement si $G = r$.

\emph{Appartenance.} Appliquée à $P(W, t) - Z$, l'existence donne $\varphi(Z, t)$ avec $P(\varphi(Z, t), t) = Z$ ; appliquée à $P(W, t) - P(Z, t)$, dont $W = Z$ et $W = \varphi(P(Z, t), t)$ sont deux solutions, l'unicité donne $\varphi(P(Z, t), t) = Z$. Ainsi $(Z, t) \mapsto (\varphi, t)$ est l'inverse de l'$A$-morphisme $(Z, t) \mapsto (P, t)$ ; par (H), $\varphi \in A_{n+1}$, et par (S), $\varphi(0, t) \in A_n$. Comme $P(\varphi(0, t), t) = 0$, c'est $F$. C'est l'argument de la page.

\emph{Le couple.} Soient $f$ unitaire à coefficients dans $A_n$ et $a_0 \in A_n$ tels que $f(a_0)(0) = 0$ et que $f'(a_0)$ soit inversible modulo $A_n \cap \mathfrak m_n$, donc $f'(a_0)(0)$ inversible dans $k$. La série $P(Z, t) = f(a_0 + Z)$ est dans $A_{n+1}$ par (S), avec $P(0) = 0$ et $\partial P/\partial Z\,(0) = f'(a_0)(0)$ ; la racine $a_0 + F$ est dans $A_n$ et congrue à $a_0$ modulo $\mathfrak m_n$. Si $g \in A_n \cap \mathfrak m_n$ et $y \in A_n$, le polynôme $(1 + gy)Z - 1$ et $a_0 = 1$ donnent un inverse de $1 + gy$ dans $A_n$.
\end{proof}

\noindent Le couple est donc hensélien sous (H) seul, sans la condition (D) que la lecture ajoute : le corollaire~3 ne passe pas par le corollaire~1, et seule la forme forte du corollaire~1 demande davantage. Voir \texttt{implicit\_function}, \texttt{implicit\_mem}, \texttt{hensel\_mem} et \texttt{henselianRing} dans \href{\leanblob/RingTheory/Folder39.lean}{\texttt{Folder39.\allowbreak{}lean}}.

\noindent\emph{L'idée.} Sur $\mathbb Q$, les axiomes (I), (S), (R), (H) ne font que substituer des séries sans terme constant, opération qui conserve le terme constant, ou inverser pour la substitution des séries sans terme constant. Rien n'y oblige les termes constants à former un sous-corps de $k$ : les entiers suffisent.

\begin{encadre}
\begin{contrexemple}[énoncé de l'édition]\label{cex:39}
Sur $k = \mathbb Q$, les séries à terme constant entier, $A_n = \{ f \in S_n : f(0) \in \mathbb Z \}$, vérifient (I), (S), (R), (H), et $2 \in A_0$, inversible dans $\mathbb Q$, n'a pas d'inverse dans $A_0$. Le corollaire~1 de la page~11 ne découle pas de (I), (S), (R), (H).
\end{contrexemple}
\end{encadre}

\begin{proof}
Un nilpotent de $\mathbb Q$ est nul ; une substitution par des séries sans terme constant conserve le terme constant, et un inverse pour la substitution est sans terme constant.
\end{proof}

\noindent\emph{L'idée.} L'axiome (H) inverse l'homothétie $s \mapsto f(0)s$, et (D) extrait de cet inverse son coefficient $f(0)^{-1}$, qui tombe ainsi dans $A_0$. Il reste à résoudre $fZ - 1 = 0$ à partir de l'approximation $f(0)^{-1}$, par le lemme de Hensel du théorème~\ref{thm:39-hensel}. Pour la seconde assertion, (D) met chaque coefficient d'une série de $A_n$ dans $A_0 = k_0$.

\begin{encadre}
\begin{theoreme}[D'après les pages 11 et 14, avec (D)]
Supposons (I), (S), (R), (H), (D). Si $f \in A_n$ et si $f(0)$ est inversible dans $k$, alors $f^{-1} \in A_n$. Sous (D) seule, $A_n \subset k_0[[t_1, \ldots, t_n]]$.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient, et (D) ne sert au corollaire~1 que pour $n = 0$ : l'inverse de $s \mapsto f(0)s$ est dans $A_1$ par (H), son coefficient $f(0)^{-1}$ dans $A_0$ par (D), et le théorème~\ref{thm:39-hensel} appliqué à $fZ - 1$ en $a_0 = f(0)^{-1}$ donne $f^{-1}$. Voir \texttt{inv\_mem}, \texttt{coeff\_mem}, \texttt{intConst\_isFormalClass} et \texttt{intConst\_not\_inv\_mem}.

\rubrique{Non démontré ici} La préparation (unité $\times$ polynôme distingué) ; les séries algébriques ; le cas d'une topologie linéaire quelconque ; le cas $I$-adique sous l'hypothèse $a_i \in \sqrt I$ ; la forme jacobienne de (H) pour un morphisme quelconque, les produits fibrés transversaux, les sous-schémas formels, les parties principales, la question de fidèle platitude de la page~12, et la première rédaction (pages~2 à~7).
\section[Cote 41 : continuité de la section générique et ouverture (proposition 1)]{Cote 41 : continuité de la section générique et ouverture (proposition 1)\protect\verifie{AlgebraicGeometry/Folder41}}\label{sec:41}

\rubrique{Le feuillet} La cote 41, \emph{Construction de morphismes étales (Chap. V) : notes manuscrites (s.d.)}, datée par l'inventaire \q{[années 1960-1970]}, est une seule section de rédaction en treize pages. Page~3, elle pose la notion de section \emph{monogène}, qui choisit continûment le point générique d'une composante géométriquement irréductible de chaque fibre, et la question de la représentabilité du foncteur qu'elles forment. Elle construit ensuite, sous des conditions de spécialisation, un revêtement étale séparé qui la représente (pages~4 à~10). Page~11, elle revient au cas où les fibres elles-mêmes sont irréductibles, et écrit une \q{Prop.~1°} en trois conditions, à laquelle s'ajoute, encadrée, une condition \q{(iii bis)}. Les conditions (i), \q{$\varphi$ continue}, et (ii), \q{$f$ ouvert}, y sont équivalentes, puis vient : \q{Cela implique la condition suivante, et lui est équivalente si $Y$ est loc.\ noeth., $f$ de type fini}, qui introduit~(iii). L'hypothèse de finitude porte donc sur le retour de (iii) vers (i) et~(ii) ; dans l'en-tête de la proposition, un \q{de type fini} encadré au-dessus de la ligne est lui-même biffé (lecture vérifiée sur le fac-similé par le lecteur, Michel Hua, \#35, 5 décembre 2026), si bien que la page ne suppose pas $f$ de type fini au départ. La démonstration se lit, à quelques mots douteux près : elle passe par (iii)~$\Leftrightarrow$~(iii bis), par (iii bis)~$\Rightarrow$~(ii) \q{grâce à l'hyp.\ noeth.}, et par $\varphi^{-1}(U) = f(U)$ pour (i)~$\Leftrightarrow$~(ii) (\lot{41}{1}{11}). Ces lectures sont celles de la révision du 28 novembre 2026 sur le fac-similé, passe machine non contrôlée par un lecteur.

\rubrique{Énoncés}

\begin{enonce}[Proposition 1]
Soit $f : X \to Y$ un morphisme dont les fibres sont irréductibles et non vides, et soit $\varphi(y)$ le point générique de $X_y$. On considère les conditions :
\begin{enumerate}
\item[(i)] $\varphi : Y \to X$ est continue ;
\item[(ii)] $f$ est ouvert ;
\item[(iii)] $y \in \overline{\{y'\}} \Rightarrow \varphi(y) \in \overline{\{\varphi(y')\}}$ ;
\item[(iii bis)] pour tous $y \in \overline{\{y'\}}$ et $x$ au-dessus de $y$, il existe $x'$ au-dessus de $y'$ tel que $x \in \overline{\{x'\}}$.
\end{enumerate}
Alors (i)~$\Leftrightarrow$~(ii) sans autre hypothèse, et (ii)~$\Rightarrow$~(iii)~$\Leftrightarrow$~(iii bis) ; si $f$ est localement de présentation finie (par exemple $Y$ localement noethérien et $f$ de type fini, hypothèse que la page ne pose qu'ici), les quatre conditions sont équivalentes.
\end{enonce}

Sur les espaces sous-jacents, dire que $\varphi(y)$ est le point générique de la fibre se formule ainsi.

\begin{definition}
Soient $X$, $Y$ des espaces topologiques et $f : X \to Y$ une application quelconque. On dit que $\varphi : Y \to X$ est une \emph{section générique} de $f$ si, pour tout $y \in Y$, on a $f(\varphi(y)) = y$ et $x \in \overline{\{\varphi(y)\}}$ pour tout $x \in f^{-1}(y)$.
\end{definition}

\noindent Cela revient à dire que $\varphi(y)$ est un point générique de la fibre $f^{-1}(y)$ munie de la topologie induite, puisque l'adhérence de $\{\varphi(y)\}$ dans $f^{-1}(y)$ est la trace sur $f^{-1}(y)$ de son adhérence dans $X$ ; une fibre qui a un point générique est irréductible et non vide. Pour un morphisme de schémas, la fibre schématique $X_y$ est homéomorphe au sous-espace $f^{-1}(y)$ ; ce fait classique n'est pas démontré ici. Dans les lemmes qui suivent, $f$ est une application quelconque entre espaces topologiques, qu'on ne suppose même pas continue, et $\varphi$ une section générique de $f$.

\begin{lemme}\label{lem:41-formule}
Pour tout ouvert $U$ de $X$, $\varphi^{-1}(U) = f(U)$.
\end{lemme}

\begin{proof}
Si $\varphi(y) \in U$, alors $y = f(\varphi(y)) \in f(U)$. Inversement, soient $x \in U$ et $y = f(x)$ ; alors $x \in \overline{\{\varphi(y)\}}$, et l'ouvert $U$, qui contient un point de l'adhérence de $\{\varphi(y)\}$, contient $\varphi(y)$ : $y \in \varphi^{-1}(U)$.
\end{proof}

\begin{lemme}\label{lem:41-top}
On a (i)~$\Leftrightarrow$~(ii), (i)~$\Rightarrow$~(iii), et (iii)~$\Leftrightarrow$~(iii bis).
\end{lemme}

\begin{proof}
(i)~$\Leftrightarrow$~(ii). Par le lemme~\ref{lem:41-formule}, pour tout ouvert $U$ de $X$, l'ensemble $\varphi^{-1}(U)$ est ouvert si et seulement si $f(U)$ l'est ; or $\varphi$ est continue si et seulement si le premier l'est pour tout $U$, et $f$ est ouverte si et seulement si le second l'est pour tout $U$.

(i)~$\Rightarrow$~(iii). Une application continue $\varphi$ envoie l'adhérence de $\{y'\}$ dans l'adhérence de $\{\varphi(y')\}$.

(iii)~$\Rightarrow$~(iii bis). Soient $y \in \overline{\{y'\}}$ et $x$ au-dessus de $y$. Alors $x \in \overline{\{\varphi(y)\}}$ par définition de $\varphi$, et $\varphi(y) \in \overline{\{\varphi(y')\}}$ par (iii), donc $x \in \overline{\{\varphi(y')\}}$ ; et $x' = \varphi(y')$ est au-dessus de $y'$.

(iii bis)~$\Rightarrow$~(iii). Soit $y \in \overline{\{y'\}}$. Appliquons (iii bis) à $x = \varphi(y)$, qui est au-dessus de $y$ : il existe $x'$ au-dessus de $y'$ avec $\varphi(y) \in \overline{\{x'\}}$. Comme $x'$ est dans la fibre de $y'$, $x' \in \overline{\{\varphi(y')\}}$, et donc $\varphi(y) \in \overline{\{\varphi(y')\}}$.
\end{proof}

\begin{proof}[Démonstration de la proposition 1]
Les implications (i)~$\Leftrightarrow$~(ii), (ii)~$\Rightarrow$~(iii)~$\Leftrightarrow$~(iii bis) sont celles du lemme~\ref{lem:41-top}, (ii)~$\Rightarrow$~(iii) passant par (i). Il reste, pour $f$ un morphisme de schémas localement de présentation finie, à déduire (ii) de (iii bis). Or (iii bis) dit exactement que les générisations se relèvent le long de $f$, et un morphisme localement de présentation finie qui relève les générisations est ouvert : c'est un théorème de Grothendieck et Dieudonné (EGA~IV, 1.10.4 \cite{ega4-1}), qui repose sur le théorème de Chevalley sur les parties constructibles. Les quatre conditions sont donc équivalentes.
\end{proof}

\begin{remarque}
L'implication (iii bis)~$\Rightarrow$~(ii) ne s'obtient pas par la seule topologie. Soient $X = \mathbb N$ muni de la topologie discrète, $Y = \mathbb N$ muni de la topologie cofinie, et $f : X \to Y$ l'identité, qui est continue. Les fibres sont des points, et $\varphi = f^{-1}$ est une section générique. Les deux espaces étant séparés au sens T$_1$, $y \in \overline{\{y'\}}$ entraîne $y = y'$, et (iii bis) est triviale. Mais $f$ n'est pas ouverte : $f(\{0\}) = \{0\}$ n'est pas ouvert dans $Y$, puisque son complémentaire est infini. L'application $f$ n'est pas un morphisme de schémas, et l'exemple montre seulement qu'une hypothèse, de finitude ou autre, est indispensable à cette implication, et à elle seule.
\end{remarque}

\begin{remarque}
Les implications (i)~$\Leftrightarrow$~(ii) et (i)~$\Rightarrow$~(iii)~$\Leftrightarrow$~(iii bis) valent pour toute application entre espaces topologiques munie d'une section générique, sans que $f$ soit de type fini, ni même continue.
\end{remarque}

\begin{remarque}
Seule l'implication (iii bis)~$\Rightarrow$~(ii) emploie l'hypothèse de finitude, sous la forme de la présentation finie locale, par le critère d'ouverture par relèvement des générisations (EGA~IV, 1.10.4), admis ici comme théorème classique.
\end{remarque}

\rubrique{Non démontré ici} La constructibilité ; l'ouverture universelle ; l'irréductibilité géométrique des fibres ; le cas \q{$Y$ localement noethérien} ; la fibre schématique comme $f^{-1}(y)$ ; les définitions~2 et~3 ; la représentabilité des sections monogènes ; le théorème des pages~8 et~9.

\begin{encadre}
\begin{theoreme*}[D'après les pages 3 et 8 à 10, composantes irréductibles des fibres, forme reconstituée par l'édition\piste{41-irreducible-components-etale-criterion}]\nonverifie
Soit $f : X \to Y$ de type fini qui, en chaque point générique d'une composante d'une fibre, est localement universellement ouvert et quasi-fini sur un espace affine $Y[t_1, \ldots, t_n]$, sans platitude ni réduction géométrique des fibres. Un $Y$-schéma étale séparé $M$ dont les points géométriques au-dessus de $y$ indexent les composantes géométriquement irréductibles de $X_{\bar y}$ existe si et seulement si, au-dessus de tout trait, (i) deux composantes distinctes de la fibre générique ne se spécialisent pas en une même composante de la fibre spéciale et (ii) aucune composante de la fibre générique ne se spécialise en deux composantes distinctes de la fibre spéciale ; (i) seule donne un $M$ étale non nécessairement séparé ; $M$ est un revêtement étale si et seulement si, de plus, toute composante générique se spécialise en une composante spéciale.
\end{theoreme*}
\end{encadre}
{\small La page énonce le théorème sans démonstration. Les conditions (i), (ii) et le complément de finitude sont lus sur les pages 8 à 10 (révision du 28 novembre 2026 sur le fac-similé, passe machine non contrôlée par un lecteur) ; l'édition y reconnaît les critères valuatifs d'unicité, de séparation et d'existence.\par}
\section[Cote 42 : familles cohérentes de germes, le lemme 1 et le lemme 2]{Cote 42 : familles cohérentes de germes, le lemme 1 et le lemme 2\protect\verifie{Topology/Folder42}}\label{sec:42}

\rubrique{Le feuillet} La cote 42, \emph{Réseaux d'anneaux locaux : notes manuscrites (s.d.)}, six pages que l'inventaire date \q{[années 1960-1970]}, demande si une application entre préschémas localement noethériens est déterminée, et peut être construite, point par point, à partir des anneaux locaux reliés par les générisations. La page~3 ramène la question à une proposition sur les faisceaux : sous une condition~(H) d'injectivité des flèches de générisation entre fibres, les sections globales sont les familles cohérentes de germes. Le lemme~1 en porte le contenu, et la page le démontre en une ligne. Le lieu considéré est stable par générisation, et \q{il suffit de montrer qu'il est \emph{constructible}, donc que s'il contient $x$, il contient les pts d'un ouvert non vide de $\bar x$} (\lot{42}{1}{3}). Pour le faisceau structural, la page~4 enchaîne : \q{Il suffit de vérifier que les conditions de la prop.\ sont vérifiées}. Elle isole un fait d'algèbre commutative, le lemme~2, dont la démonstration occupe le bas de la page~4 et le haut de la page~5 (\lot{42}{1}{4}). La page glose le noyau de $A \to A_{\mathfrak p}$ comme \q{l'annulateur de $A - p$}, le premier mot étant lu avec doute. Elle traite la seconde assertion en se ramenant au cas $f = 1$, \q{car $A_p = (A_f)_{p A_f}$} (\lot{42}{1}{5}).

\rubrique{Conventions} Pour $x, y \in X$, on écrit $x \rightsquigarrow y$ lorsque $y \in \overline{\{x\}}$ : $y$ est une spécialisation de $x$, $x$ une générisation de $y$. Tout ouvert contenant $y$ contient alors $x$, d'où une application $\rho_{yx} : F_y \to F_x$, compatible aux germes : $\rho_{yx}(s_y) = s_x$ pour toute section $s$ définie au voisinage de $y$. Une famille $(\xi_x)$, $\xi_x \in F_x$, est cohérente si $\rho_{yx}(\xi_y) = \xi_x$ chaque fois que $x \rightsquigarrow y$. Dans $\operatorname{Spec} A$, $\mathfrak p \rightsquigarrow \mathfrak q$ équivaut à $\mathfrak p \subseteq \mathfrak q$. Un ouvert non vide de l'irréductible $\overline{\{x\}}$ contient son point générique $x$ ; la condition~(H) dit donc la même chose que la page, \q{un ouvert non vide} de $\overline{\{x\}}$ sur lequel les $F_y \to F_x$ sont injectives. Pour une partie multiplicative $S$ de $A$, on note $a \mapsto a/1$ le morphisme $A \to S^{-1}A$ ; on rappelle que $a/1 = 0$ si et seulement s'il existe $s \in S$ avec $sa = 0$, que tout $z \in S^{-1}A$ vérifie $z \cdot (s/1) = a/1$ pour un $a \in A$ et un $s \in S$, et que si $g : A \to B$ envoie $S$ dans les inversibles de $B$, il existe un unique $\bar g : S^{-1}A \to B$ avec $\bar g(a/1) = g(a)$. Les flèches $A_f \to A_{\mathfrak p}$ et $A_{\mathfrak q} \to A_{\mathfrak p}$ sont de cette forme, $g$ étant le morphisme canonique $A \to A_{\mathfrak p}$.

\rubrique{Énoncés}
\begin{enonce}[Proposition et lemme 1, page 3]
Soient $X$ un espace topologique noethérien et sobre, et $F$ un faisceau d'ensembles sur $X$ vérifiant
\begin{itemize}
\item[(H)] pour tout $x \in X$, il existe un ouvert $W \ni x$ tel que $\rho_{yx} : F_y \to F_x$ soit injective pour tout $y \in W \cap \overline{\{x\}}$.
\end{itemize}
\begin{enumerate}
\item (Lemme~1) Pour toute famille cohérente $(\xi_x)$ et toute section $s \in F(U)$ sur un ouvert $U$, l'ensemble $E = \{x \in U : s_x = \xi_x\}$ est ouvert.
\item (Proposition) L'application $\Gamma(X, F) \to \varprojlim_x F_x$, qui envoie une section sur la famille de ses germes, est bijective.
\end{enumerate}
\end{enonce}

\begin{enonce}[Lemme 2, pages 4 et 5]
Soient $A$ un anneau noethérien et $\mathfrak p$ un idéal premier de $A$.
\begin{enumerate}
\item Il existe $f \in A \setminus \mathfrak p$ tel que $A_f \to A_{\mathfrak p}$ soit injectif.
\item Si de plus $A \to A_{\mathfrak p}$ est injectif, alors $A_{\mathfrak q} \to A_{\mathfrak p}$ est injectif pour tout idéal premier $\mathfrak q \supseteq \mathfrak p$.
\item (Forme de la page) Il existe $f \in A \setminus \mathfrak p$ tel que, pour tout idéal premier $\mathfrak Q$ de $A_f$ dont la trace sur $A$ contient $\mathfrak p$, $(A_f)_{\mathfrak Q} \to A_{\mathfrak p}$ soit injectif.
\end{enumerate}
\end{enonce}

\begin{enonce}[Lemme 1 et corollaire 1, pages 3 et 4, cas affine]
Soit $A$ un anneau noethérien. Appelons famille cohérente une famille $(\xi_{\mathfrak p})$, $\xi_{\mathfrak p} \in A_{\mathfrak p}$, indexée par les idéaux premiers, telle que $\xi_{\mathfrak q} \mapsto \xi_{\mathfrak p}$ par $A_{\mathfrak q} \to A_{\mathfrak p}$ chaque fois que $\mathfrak p \subseteq \mathfrak q$.
\begin{enumerate}
\item (Lemme~1) Pour toute famille cohérente $(\xi_{\mathfrak p})$ et tous $a, s \in A$, l'ensemble des $\mathfrak p$ tels que $s \notin \mathfrak p$ et $\xi_{\mathfrak p} = a/s$ est ouvert dans $\operatorname{Spec} A$.
\item (Corollaire~1) L'application $a \mapsto (a/1)_{\mathfrak p}$ est une bijection de $A = \Gamma(\operatorname{Spec} A, \mathcal O)$ sur l'ensemble des familles cohérentes.
\end{enumerate}
\end{enonce}

\begin{lemme}\label{lem:42-ouvert}
Soient $X$ un espace noethérien et sobre et $E \subseteq X$ une partie stable par générisation telle que, pour tout $x \in E$, il existe un ouvert $W \ni x$ avec $W \cap \overline{\{x\}} \subseteq E$. Alors $E$ est ouvert.
\end{lemme}

\generalpool{CommutativeAlgebraToolkit}{NoetherianIsOpenOfStableUnderGeneralization}

\begin{proof}[Démonstration du lemme 1 de la page 3]
\emph{$E$ est stable par générisation.} Soient $x \in E$ et $y \rightsquigarrow x$. Comme $U$ est ouvert et contient $x$, il contient $y$, et $s_y = \rho_{xy}(s_x) = \rho_{xy}(\xi_x) = \xi_y$ par cohérence ; donc $y \in E$.

\emph{Condition locale.} Soit $x \in E$, et soit $W$ l'ouvert que fournit~(H) en $x$. L'ouvert $W \cap U$ contient $x$. Pour $y \in W \cap U \cap \overline{\{x\}}$, on a $x \rightsquigarrow y$, et $\rho_{yx}(s_y) = s_x = \xi_x = \rho_{yx}(\xi_y)$ ; l'injectivité de $\rho_{yx}$ donne $s_y = \xi_y$, donc $y \in E$. Le lemme~\ref{lem:42-ouvert} conclut.
\end{proof}

\begin{proof}[Démonstration de la proposition]
L'injectivité est l'axiome de séparation des faisceaux : deux sections globales qui ont les mêmes germes en tout point sont égales. Soit $(\xi_x)$ une famille cohérente. Pour chaque $x$, le germe $\xi_x$ provient d'une section $s^x$ sur un ouvert $U_x \ni x$ ; par le lemme~1, $V_x = \{y \in U_x : s^x_y = \xi_y\}$ est un ouvert, qui contient $x$. Les restrictions $s^x|_{V_x}$ ont, sur $V_x \cap V_{x'}$, les mêmes germes $\xi_y$ en tout point ; elles y coïncident donc, et se recollent, les $V_x$ recouvrant $X$, en une section globale $s$. Pour tout $x$, $s_x = (s^x|_{V_x})_x = \xi_x$.
\end{proof}

\begin{lemme}\label{lem:42-lift}
Soient $S \subseteq A$ une partie multiplicative et $g : A \to B$ un morphisme d'anneaux envoyant $S$ dans les inversibles de $B$. Si, pour tout $a \in A$, $g(a) = 0$ entraîne $a/1 = 0$ dans $S^{-1}A$, alors $\bar g : S^{-1}A \to B$ est injectif.
\end{lemme}

\begin{proof}
Comme $\bar g$ est additif, il suffit de montrer que son noyau est nul. Soit $z \in S^{-1}A$ avec $\bar g(z) = 0$, et écrivons $z \cdot (s/1) = a/1$ avec $a \in A$ et $s \in S$. En appliquant $\bar g$, on obtient $g(a) = \bar g(z)\, g(s) = 0$, donc $a/1 = 0$ par hypothèse, c'est-à-dire $z \cdot (s/1) = 0$. Comme $s/1$ est inversible dans $S^{-1}A$, $z = 0$.
\end{proof}

\begin{lemme}\label{lem:42-tue}
Soient $A$ un anneau noethérien et $\mathfrak p$ un idéal premier. Il existe $f \notin \mathfrak p$ tel que $fy = 0$ pour tout $y$ du noyau $J$ de $A \to A_{\mathfrak p}$.
\end{lemme}

\begin{proof}
Le noyau $J$ est l'ensemble des $a \in A$ tels que $sa = 0$ pour \emph{au moins un} $s \notin \mathfrak p$. L'anneau $A$ étant noethérien, l'idéal $J$ est engendré par un nombre fini d'éléments $x_1, \dots, x_n$. Pour chaque $i$, l'appartenance $x_i \in J$ donne un $s_i \notin \mathfrak p$ tel que $s_i x_i = 0$. Posons $f = s_1 \cdots s_n$ ; comme $\mathfrak p$ est premier, son complémentaire est stable par produit, et $f \notin \mathfrak p$. L'ensemble des $y \in A$ tels que $fy = 0$ est un idéal de $A$ ; il contient chaque $x_i$, car $f = s_i c_i$ avec $c_i = \prod_{j \neq i} s_j$, donc $f x_i = c_i (s_i x_i) = 0$ ; il contient donc l'idéal engendré par les $x_i$, qui est $J$.
\end{proof}

\begin{proof}[Démonstration du lemme 2]
(1) Soit $f$ donné par le lemme~\ref{lem:42-tue}. Appliquons le lemme~\ref{lem:42-lift} à $S = \{f^n\}$ et au morphisme canonique $g : A \to A_{\mathfrak p}$. Si $g(a) = 0$, alors $a \in J$, donc $fa = 0$ ; comme $f \in S$, cela signifie $a/1 = 0$ dans $A_f$. Le morphisme $A_f \to A_{\mathfrak p}$ est donc injectif.

(2) Appliquons le lemme~\ref{lem:42-lift} à $S = A \setminus \mathfrak q$ et au morphisme canonique $g : A \to A_{\mathfrak p}$, qui inverse $S$ puisque $\mathfrak p \subseteq \mathfrak q$. Si $g(a) = 0$, alors $a = 0$ par l'injectivité supposée de $g$, et a fortiori $a/1 = 0$ dans $A_{\mathfrak q}$.

(3) Prenons $f$ comme en~(1), et soit $\mathfrak Q$ un idéal premier de $A_f$ dont la trace $\mathfrak q$ sur $A$ contient $\mathfrak p$. Le morphisme $h : A_f \to A_{\mathfrak p}$ envoie $A_f \setminus \mathfrak Q$ dans les inversibles : écrivons $y \in A_f \setminus \mathfrak Q$ sous la forme $y \cdot (f^n/1) = a/1$ ; si $a$ était dans $\mathfrak p$, donc dans $\mathfrak q$, $a/1 = y \cdot (f^n/1)$ serait dans $\mathfrak Q$, ce qui est exclu puisque $y \notin \mathfrak Q$ et que $f^n/1$, inversible, n'est pas dans $\mathfrak Q$. Donc $a \notin \mathfrak p$, $h(y)\,h(f^n/1) = a/1$ est inversible dans $A_{\mathfrak p}$, et $h(y)$ l'est aussi. Le morphisme $(A_f)_{\mathfrak Q} \to A_{\mathfrak p}$ est donc défini, et il est injectif par le lemme~\ref{lem:42-lift} appliqué à $h$, qui est injectif par~(1) : c'est l'argument de~(2) pour l'anneau $A_f$.
\end{proof}

\begin{proof}[Démonstration du lemme 1 et du corollaire 1, cas affine]
Pour le lemme~1, soit $E$ l'ensemble des $\mathfrak p$ tels que $s \notin \mathfrak p$ et $\xi_{\mathfrak p} \cdot (s/1) = a/1$. Il est stable par générisation : si $\mathfrak q \in E$ et $\mathfrak p \subseteq \mathfrak q$, alors $s \notin \mathfrak p$, et l'image par $A_{\mathfrak q} \to A_{\mathfrak p}$ de l'égalité $\xi_{\mathfrak q} \cdot (s/1) = a/1$ est $\xi_{\mathfrak p} \cdot (s/1) = a/1$. Soit $\mathfrak p \in E$, et $f$ donné par le lemme~\ref{lem:42-tue}. L'ouvert $D(f) \cap D(s)$ contient $\mathfrak p$. Soit $\mathfrak q$ un premier de cet ouvert qui contient $\mathfrak p$ ; le lemme~\ref{lem:42-lift}, appliqué à $S = A \setminus \mathfrak q$, montre que $A_{\mathfrak q} \to A_{\mathfrak p}$ est injectif : si $a'/1 = 0$ dans $A_{\mathfrak p}$, alors $fa' = 0$ avec $f \notin \mathfrak q$, donc $a'/1 = 0$ dans $A_{\mathfrak q}$. Or $\xi_{\mathfrak q} \cdot (s/1) - a/1$ a pour image $\xi_{\mathfrak p} \cdot (s/1) - a/1 = 0$ ; il est donc nul, et $\mathfrak q \in E$. Le lemme~\ref{lem:42-ouvert} s'applique, $\operatorname{Spec} A$ étant noethérien et sobre.

Pour le corollaire~1, on utilise la description du faisceau structural comme faisceau des familles $(\sigma_{\mathfrak p}) \in \prod_{\mathfrak p \in U} A_{\mathfrak p}$ qui sont localement des fractions (pour tout $\mathfrak p \in U$, il existe un voisinage $V$ de $\mathfrak p$ et $a, s \in A$ avec $s \notin \mathfrak q$ et $\sigma_{\mathfrak q} = a/s$ pour tout $\mathfrak q \in V$), et le fait que $a \mapsto (a/1)_{\mathfrak p}$ est une bijection de $A$ sur les sections globales de ce faisceau. L'injectivité de l'application du corollaire en découle. Soit $(\xi_{\mathfrak p})$ une famille cohérente. Pour chaque $\mathfrak p$, écrivons $\xi_{\mathfrak p} \cdot (s/1) = a/1$ avec $s \notin \mathfrak p$ ; l'ensemble $E$ du lemme~1 pour ces $a$ et $s$ est un voisinage ouvert de $\mathfrak p$, sur lequel $\xi_{\mathfrak q} = a/s$. La famille $(\xi_{\mathfrak p})$ est donc localement une fraction, c'est une section globale du faisceau structural, et elle provient d'un $a \in A$.
\end{proof}

\begin{remarque}
Le corollaire~1, dans le cas affine, est un cas d'un énoncé de D.~Ferrand sur les modules qui sont limite projective de leurs localisés, annoncé sans démonstration en 1966 \cite{ferrand1966} et démontré dans une note de février 2004 (proposition~3).
\end{remarque}

\begin{remarque}
Le lemme~\ref{lem:42-ouvert} est le \q{donc} de la page~3. De la constructibilité, la page passe aussitôt à la propriété \q{s'il contient $x$, il contient les points d'un ouvert non vide de $\bar x$}. Le lemme prend pour hypothèse cette propriété, jointe à la stabilité par générisation, et la constructibilité n'intervient pas dans la démonstration.
\end{remarque}

\begin{remarque}
Les énoncés sont démontrés pour un espace noethérien, et le corollaire~1 pour $X = \operatorname{Spec} A$ affine. C'est le cas auquel la page se ramène (\q{La question est locale. On peut donc supposer $X$ noethérien}). La page~3 écrit \q{un voisinage ouvert $U$ de $\bar x$ tel que pour tt $y \in \bar x \cap U$}, le mot \q{ouvert} étant de lecture douteuse. Un ouvert contenant tout $\overline{\{x\}}$ donnerait une condition plus forte que~(H), qui l'entraîne. La démonstration de la page, comme celle-ci, n'emploie que la forme faible, \q{un ouvert non vide $U$ de $\bar x$}. L'injectivité de $\Gamma(X,F) \to \varprojlim F_x$ ne demande ni~(H) ni l'hypothèse noethérienne, et celle de $A \to \varprojlim A_{\mathfrak p}$ vaut pour tout anneau commutatif.
\end{remarque}

\begin{remarque}
L'hypothèse noethérienne n'intervient pas dans~(2) du lemme~2, qui vaut pour tout anneau commutatif. Dans~(1), elle sert seulement à rendre de type fini le noyau $J$ de $A \to A_{\mathfrak p}$. Ce noyau est formé des éléments annulés par \emph{un} élément de $A \setminus \mathfrak p$. L'annulateur de $A \setminus \mathfrak p$, que glose la page, est en général plus petit et ne convient pas. La démonstration de la page prend un annulateur par générateur, et suit donc la bonne description.
\end{remarque}

\begin{remarque}
Mathlib contient l'énoncé \q{constructible et stable par générisation, donc ouvert} pour les spectres d'anneaux, mais pas le critère de constructibilité des espaces noethériens par lequel la page y arrive ; le lemme~\ref{lem:42-ouvert} fait les deux pas à la fois.
\end{remarque}

\begin{remarque}
Dans la forme~(3) du lemme~2, l'hypothèse que la trace de $\mathfrak Q$ contienne $\mathfrak p$ est celle de la page, \q{provenant d'un idéal $q' \supset p$ ne rencontrant pas $f$} ; elle rend la flèche $(A_f)_{\mathfrak Q} \to A_{\mathfrak p}$ définie. La démonstration n'a pas besoin de l'identification $A_{\mathfrak p} = (A_f)_{\mathfrak p A_f}$ par laquelle la page se ramène au cas $f = 1$. Le corollaire~1 n'utilise du lemme~2 que le lemme~\ref{lem:42-tue}. Un même $f$ tue le noyau de $A \to A_{\mathfrak p}$ et rend injectives toutes les flèches $A_{\mathfrak q} \to A_{\mathfrak p}$ pour $\mathfrak q \in D(f) \cap V(\mathfrak p)$ : c'est~(H) pour le faisceau structural. Dans la démonstration du lemme~1, l'argument donne l'égalité $s_y = \xi_y$, et la page l'écrit, \q{d'où $s_y = \xi_y$}, d'après la révision du 27 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; la première lecture donnait \q{$s_x = \xi_y$}.
\end{remarque}

\noindent\emph{L'idée.} Un homomorphisme de réseaux donne en chaque point $x$ un germe de morphisme $\operatorname{Spec} \mathcal O_{X,x} \to Y$, et deux $S$-morphismes de mêmes germes coïncident au voisinage de chaque point. Chaque germe se prolonge à un voisinage de $x$, puisque $Y$ est localement de type fini ; le lieu où ce prolongement s'accorde à $\Phi$ est stable par générisation, et la séparation de $Y$ le rend ouvert. Les prolongements se recollent alors en un $f$ tel que $p(f) = \Phi$.

\begin{encadre}
\begin{theoreme*}[D'après les pages 1 à 6, réseaux d'anneaux locaux, forme corrigée par l'édition\piste{42-reseau-functor-fully-faithful}]
Soient $S$ un préschéma localement noethérien, $X$ et $Y$ des $S$-préschémas localement de type fini, $Y$ séparé sur $S$. Les $S$-morphismes $X \to Y$ correspondent bijectivement aux homomorphismes de réseaux d'anneaux locaux $p(X) \to p(Y)$ au-dessus de $p(S)$ : applications croissantes des ensembles ordonnés de spécialisation, munies d'homomorphismes locaux compatibles $\mathcal O_{Y,\varphi(x)} \to \mathcal O_{X,x}$. L'hypothèse \q{$Y$ séparé} est celle de l'édition.
\end{theoreme*}
\end{encadre}
{\small Le corollaire~3 de la page~6 se lit, depuis la révision du 5~décembre 2026 sur le fac-similé (passe machine non vérifiée par un lecteur), \q{$Y$ loc.\ de type fini sur $S$} et \q{la donnée d'un $S$-morphisme équivaut alors à la donnée d'un $S$-homom.\ de $p(X)$ dans $p(Y)$}, \q{loc.} et \q{homom.} étant douteux ; la première transcription laissait ces deux mots illisibles. La page y suppose $X$ localement noethérien, $Y$ localement de type fini et $S$ localement noethérien : c'est, la séparation de $Y$ en moins, la forme que Lean démontre dans \texttt{toReseau\_bijective} (ci-dessous). Une note de marge de la page~2, lue à la même révision et douteuse en entier, dit en regard d'un alinéa barré qu'il \q{était inutile de mettre des conditions de finitude ici} ; elle ne touche pas l'énoncé.\par}

\noindent Un homomorphisme de réseaux $\Phi : p(X) \to p(Y)$ au-dessus de $p(S)$ est la donnée d'une application $\varphi : X \to Y$ telle que $x \rightsquigarrow x'$ entraîne $\varphi(x) \rightsquigarrow \varphi(x')$ et que $s_Y(\varphi(x)) = s_X(x)$, et, pour chaque $x$, d'un homomorphisme local $\alpha_x : \mathcal O_{Y,\varphi(x)} \to \mathcal O_{X,x}$. On demande deux compatibilités : pour $x \rightsquigarrow x'$, le carré formé de $\alpha_{x'}$, $\alpha_x$ et des flèches de générisation $\mathcal O_{Y,\varphi(x')} \to \mathcal O_{Y,\varphi(x)}$, $\mathcal O_{X,x'} \to \mathcal O_{X,x}$ commute ; et le composé $\mathcal O_{S,s_X(x)} \to \mathcal O_{Y,\varphi(x)} \to \mathcal O_{X,x}$ est la flèche de $s_X$. La condition de localisation de la page~1 porte sur $p(X)$ et $p(Y)$, qui viennent de préschémas ; elle n'a pas à figurer dans les homomorphismes. Un $S$-morphisme $f$ donne $p(f) = (f, (f^\sharp_x)_x)$. On appelle \emph{germe} de $\Phi$ en $x$ le morphisme $g_x = \operatorname{Spec}(\alpha_x)$ suivi de $\operatorname{Spec} \mathcal O_{Y,\varphi(x)} \to Y$ ; c'est un $S$-morphisme $\operatorname{Spec} \mathcal O_{X,x} \to Y$, et pour $x \rightsquigarrow x'$ le germe $g_x$ est $g_{x'}$ précédé de $\operatorname{Spec} \mathcal O_{X,x} \to \operatorname{Spec} \mathcal O_{X,x'}$. Le germe de $p(f)$ en $x$ est $\operatorname{Spec} \mathcal O_{X,x} \to X \xrightarrow{f} Y$.

\begin{proof}
\emph{$\Phi$ est déterminé par ses germes.} Le point fermé de $\operatorname{Spec} \mathcal O_{X,x}$ va sur $\varphi(x)$ ; et $\operatorname{Spec} \mathcal O_{Y,y} \to Y$ est un monomorphisme, de sorte que $g_x$ détermine $\operatorname{Spec}(\alpha_x)$, donc $\alpha_x$.

\emph{Injectivité (corollaire~2).} Si $p(f) = p(f')$, les composés de $f$ et $f'$ avec $\operatorname{Spec} \mathcal O_{X,x} \to X$ coïncident pour tout $x$. Comme $X$ est localement noethérien, il existe un ouvert affine $U \ni x$ tel que $\Gamma(U, \mathcal O_X) \to \mathcal O_{X,x}$ soit injectif (lemme~2, (1)) ; $f$ et $f'$ coïncident alors sur un voisinage de $x$, et, ces voisinages recouvrant $X$, $f = f'$. Ni la séparation ni la finitude de $Y$ ne servent ici.

\emph{Le pas local du lemme~3.} Soient $x \rightsquigarrow x''$ tels que $\mathcal O_{X,x''} \to \mathcal O_{X,x}$ soit injectif, et $a, b : \operatorname{Spec} \mathcal O_{X,x''} \to Y$ deux $S$-morphismes qui coïncident après $\operatorname{Spec} \mathcal O_{X,x} \to \operatorname{Spec} \mathcal O_{X,x''}$. L'égalisateur de $a$ et $b$ est un sous-schéma fermé parce que $Y$ est séparé sur $S$, et $\operatorname{Spec} \mathcal O_{X,x} \to \operatorname{Spec} \mathcal O_{X,x''}$ se factorise par lui. Le noyau de cette flèche est nul, l'anneau étant injecté ; celui de l'égalisateur, plus petit, l'est aussi, et une immersion fermée de noyau nul est un isomorphisme : $a = b$. L'injectivité demandée a lieu pour $x''$ dans un ouvert affine $U \ni x$ où $\Gamma(U, \mathcal O_X) \to \mathcal O_{X,x}$ est injectif, puisque $\mathcal O_{X,x''}$ est alors un localisé de $\Gamma(U, \mathcal O_X)$.

\emph{Le lieu d'accord est ouvert (lemme~1).} Soient $W$ un préschéma localement noethérien, $\iota : W \to X$ et $h : W \to Y$ avec $s_Y h = s_X \iota$. Disons que $h$ s'accorde à $\Phi$ en $w$ si le composé $\operatorname{Spec} \mathcal O_{W,w} \to W \xrightarrow{h} Y$ est le germe $g_{\iota(w)}$ précédé de $\operatorname{Spec}(\iota^\sharp_w)$. Ce lieu $E$ est stable par générisation, par la compatibilité des germes. Si $w \in E$, prenons l'ouvert affine $U \ni w$ du pas précédent : pour $w'' \in U \cap \overline{\{w\}}$, les deux morphismes $\operatorname{Spec} \mathcal O_{W,w''} \to Y$ à comparer coïncident après $\operatorname{Spec} \mathcal O_{W,w} \to \operatorname{Spec} \mathcal O_{W,w''}$, puisque $w \in E$, et le pas local donne $w'' \in E$. Le lemme~\ref{lem:42-ouvert}, appliqué dans chaque ouvert affine de $W$, qui est un espace noethérien, montre que $E$ est ouvert.

\emph{Surjectivité (corollaire~3).} Soit $\Phi$. Comme $Y$ est localement de type fini sur $S$ et que $\Gamma(U, \mathcal O_X) \to \mathcal O_{X,x}$ est injectif pour un ouvert affine $U \ni x$, le germe $g_x$ se prolonge en un $S$-morphisme $f_x : U_x \to Y$ sur un ouvert $U_x \ni x$ : c'est le théorème de passage à la limite d'EGA~IV qu'invoque la lecture. Par le pas précédent, le lieu $V_x \subseteq U_x$ où $f_x$ s'accorde à $\Phi$ est un ouvert, qui contient $x$. Sur $V_x \cap V_{x'}$, les restrictions de $f_x$ et $f_{x'}$ s'accordent toutes deux à $\Phi$ en tout point, donc ont les mêmes germes, et coïncident par l'argument de l'injectivité. Elles se recollent en un $S$-morphisme $f : X \to Y$ dont les germes sont ceux de $\Phi$, donc $p(f) = \Phi$.
\end{proof}

\begin{remarque}
Lean démontre l'énoncé dans \href{\leanblob/Topology/Folder42.lean}{\texttt{Folder42.\allowbreak{}lean}}, espace \texttt{Reseau}, sous des hypothèses un peu plus larges : $X$ localement noethérien, $Y$ localement de type fini et séparé sur un $S$ quelconque (\texttt{toReseau\_bijective}) ; la forme de la page, $S$ localement noethérien et $X$ localement de type fini, s'en déduit (\texttt{corollaire3}). Les homomorphismes de réseaux sont la structure \texttt{ReseauHom}, et $p(f)$ est \texttt{toReseau}. L'injectivité, \texttt{toReseau\_injective}, ne demande que $X$ localement noethérien. La séparation de $Y$ n'intervient qu'au pas local du lemme~3, \texttt{ext\_of\_injective\_of\_isSeparated} ; le lieu d'accord ouvert est \texttt{isOpen\_matches}, qui s'appuie sur \texttt{isOpen\_of\_stableUnderGeneralization\_of\_locally}, version localement noethérienne du lemme~\ref{lem:42-ouvert} ; la surjectivité est \texttt{toReseau\_surjective}. Le prolongement d'un germe en un morphisme sur un voisinage est pris dans mathlib (\texttt{spread\_out\_of\_isGermInjective'}), avec l'unicité correspondante (\texttt{spread\_out\_unique\_of\_isGermInjective'}). La démonstration ne passe pas par le faisceau $U \mapsto \mathrm{Hom}_S(U, Y)$ ni par la proposition de la page~3 ; elle en reprend les deux pas, le lemme~1 et le lemme~3, sur les germes eux-mêmes. Le lemme~3 sous la forme de la page fait l'objet de l'encadré suivant. La question marginale de la page~6 sur la nécessité de l'hypothèse noethérienne et le cas non séparé ne sont pas formalisés.
\end{remarque}

\noindent\emph{L'idée.} Deux $S$-morphismes vers $Y$ séparé coïncident sur un sous-schéma fermé, leur égalisateur. Si $\mathcal O_{X,y} \to \mathcal O_{X,x}$ est injectif, $\operatorname{Spec} \mathcal O_{X,x} \to \operatorname{Spec} \mathcal O_{X,y}$ ne se factorise par aucun sous-schéma fermé strict : deux germes en $y$ qui s'accordent en $x$ sont donc égaux. La condition~(H) vient de ce que cette injectivité vaut pour toutes les spécialisations $y$ de $x$ dans un ouvert affine assez petit autour de $x$.

\begin{encadre}
\begin{theoreme*}[Lemme 3, page 5, forme de la page\piste{42-reseau-functor-fully-faithful}]
Soient $X$ un $S$-préschéma localement noethérien et $Y$ un $S$-préschéma séparé sur $S$. Le préfaisceau $F : U \mapsto \mathrm{Hom}_S(U, Y)$ est un faisceau sur $X$, et il vérifie~(H). Plus précisément, si $x \rightsquigarrow y$ et si $\mathcal O_{X,y} \to \mathcal O_{X,x}$ est injectif, alors $\rho_{yx} : F_y \to F_x$ est injective. Si de plus $X$ est noethérien, $\mathrm{Hom}_S(X, Y) \to \varprojlim_x F_x$ est bijective (corollaire~2, par la proposition de la page~3). L'hypothèse \q{$Y$ séparé} est celle de l'édition.
\end{theoreme*}
\end{encadre}

\begin{proof}
\emph{$F$ est un faisceau.} Si $V = \bigcup_i U_i$ et si des $S$-morphismes $f_i : U_i \to Y$ coïncident deux à deux sur $U_i \cap U_j$, qui est le produit fibré de $U_i \to V \leftarrow U_j$, ils se recollent en un unique $f : V \to Y$, qui est un $S$-morphisme parce qu'il l'est sur chaque $U_i$.

\emph{Les germes.} Pour $x \in U$, notons $\operatorname{Spec} \mathcal O_{X,x} \to U$ la flèche canonique. Deux sections $a \in F(U)$, $b \in F(V)$ ont le même germe en $x$ si et seulement si leurs composés avec $\operatorname{Spec} \mathcal O_{X,x} \to U$ et $\operatorname{Spec} \mathcal O_{X,x} \to V$ coïncident. Dans un sens, ces flèches se factorisent par un voisinage de $x$ où $a$ et $b$ coïncident. Dans l'autre, $U \cap V$ est localement noethérien, et deux morphismes qui coïncident sur $\operatorname{Spec} \mathcal O_{X,x}$ coïncident au voisinage de $x$ (le prolongement unique de mathlib, déjà employé pour l'injectivité du corollaire~2).

\emph{L'injectivité.} Soient $x \rightsquigarrow y$ avec $\mathcal O_{X,y} \to \mathcal O_{X,x}$ injectif, et $a, b$ deux sections au voisinage de $y$ dont les germes ont même image dans $F_x$, c'est-à-dire, l'ouvert contenant aussi $x$, mêmes germes en $x$. Leurs composés avec $\operatorname{Spec} \mathcal O_{X,y} \to Y$ sont deux $S$-morphismes qui coïncident après $\operatorname{Spec} \mathcal O_{X,x} \to \operatorname{Spec} \mathcal O_{X,y}$. Le pas local du lemme~3 de l'encadré précédent les rend égaux, et les germes en $y$ sont égaux.

\emph{La condition~(H).} Soit $W \ni x$ un ouvert affine où $\Gamma(W, \mathcal O_X) \to \mathcal O_{X,x}$ est injectif. Pour $y \in W \cap \overline{\{x\}}$, $\mathcal O_{X,y}$ est un localisé de $\Gamma(W, \mathcal O_X)$, donc $\mathcal O_{X,y} \to \mathcal O_{X,x}$ est injectif, et l'étape précédente s'applique. Pour $X = \operatorname{Spec} A$ avec $A \to A_{\mathfrak p}$ injectif, c'est le lemme~2,~(2), qui donne l'injectivité de $A_{\mathfrak q} \to A_{\mathfrak p}$ pour $\mathfrak q \supseteq \mathfrak p$, comme le veut la page. Le corollaire~2 est la proposition de la page~3 appliquée à $F$, l'espace sous-jacent d'un préschéma noethérien étant noethérien et sobre.
\end{proof}

\begin{remarque}
Lean démontre l'énoncé dans \href{\leanblob/Topology/Folder42.lean}{\texttt{Folder42.\allowbreak{}lean}}, espace \texttt{Reseau}, pour un $S$ quelconque : le faisceau est \texttt{homSheaf} (\texttt{isSheaf\_homPresheaf}), la description des germes \texttt{germ\_homSheaf\_eq\_iff}, l'injectivité \texttt{stalkSpecializes\_homSheaf\_injective}, la condition~(H) \texttt{lemme3}, et le corollaire~2 sous forme faisceautique \texttt{corollaire2}, qui applique \texttt{proposition} à \texttt{homSheaf}. La séparation ne sert, là encore, qu'à \texttt{ext\_of\_injective\_of\_isSeparated}. La forme affine de la page, avec $A_{\mathfrak q} \to A_{\mathfrak p}$, n'est pas énoncée en Lean : l'énoncé formalisé porte sur l'injectivité de $\mathcal O_{X,y} \to \mathcal O_{X,x}$, et l'identification de ces anneaux locaux aux localisés de $A$ n'y est pas écrite.
\end{remarque}

\rubrique{Non démontré ici} Le corollaire~1 pour un préschéma localement noethérien non affine ; les deux contre-exemples. Les corollaires~2 et~3 (pleine fidélité) sont démontrés dans l'avant-dernier encadré, et le lemme~3 sous la forme de la page, \q{$F$ vérifie~(H)}, dans le dernier encadré de la section.
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 12, critère d'immersion ouverte\piste{102-open-immersion-criterion}]\nonverifie
Sur une base localement noethérienne $S$, un monomorphisme formellement étale $u : G \to F$ de foncteurs sur les $S$-schémas est une immersion ouverte dès que $F$ et $G$ sont des faisceaux fpqc qui commutent aux limites inductives filtrantes d'anneaux et aux limites adiques d'anneaux artiniens.
\end{theoreme*}
\end{encadre}
{\small Démonstration donnée par l'édition, non vérifiée en Lean.\par}
{\small La page dit \q{infinitésimalement étale}. Mathlib n'a pas la descente fpqc des foncteurs sur les schémas. On se reportera aux notes de Grothendieck (\lot{102}{1}{12}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 2 à 4, 15 et 19, critère valuatif de platitude d'une adhérence\piste{127-closure-flatness-artinian-or-trait}]\nonverifie
Soient $X \to Y$ localement noethérien, $F$ cohérent sur $X$, $U$ un ouvert rétrocompact et $G_U$ un quotient cohérent de $F|_U$, plat sur $Y$. Si les anneaux locaux de $X$ aux points de $X - U$ ont des fibres formelles géométriquement normales, alors $G = \mathrm{Im}(F \to i_*G_U)$ est plat sur $Y$, avec $U$ universellement $G$-dense relativement à $Y$, si et seulement s'il en est ainsi après tout changement de base $Y' \to Y$ où $Y'$ est artinien ou un trait.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 3 et 4). La page~4, en grande partie illisible dans la première transcription, se lit pour l'essentiel à la révision du 4 décembre 2026 sur le fac-similé (passe machine non vérifiée par un lecteur) et confirme le plan de la démonstration ; le \q{vrai théorème} de la page~15, qui porte \q{artinien} et \q{trait} l'un sous l'autre, réunis par une accolade (la page n'écrit pas \q{ou}), est sans démonstration ; le mot \q{artinien} y est net, comme dans la remarque~1.4.2 qui le précède (même révision). Mathlib n'a pas la densité schématique universelle ni les fibres formelles. Le sens direct du critère, sa condition sur un trait et un contre-exemple à la platitude sur une base artinienne sont démontrés dans l'encadré suivant, dans le cas affine ; la réciproque ne l'est pas. On se reportera aux notes de Grothendieck (\lot{127}{1}{2}).\par}

\begin{encadre}
\begin{enonce}[D'après les pages 2 à 4 et 15, adhérence d'un quotient plat, cas affine\piste{127-closure-flatness-artinian-or-trait}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder127ClosureFlatness}
Soient $A$ un anneau, $\varphi : M \to N$ une application $A$-linéaire et $G = \operatorname{Im}\varphi$. On dit que $G$ est \emph{solution sur $A$} si $G$ est plat sur $A$ et si $A' \otimes_A G \to A' \otimes_A N$ est injective pour toute $A$-algèbre $A'$ : c'est, dans la donnée affine de l'encadré de la descente non plate, la condition \q{$G$ plat sur $Y$ et $U$ universellement $G$-dense relativement à $Y$}.
\begin{enumerate}
\item Si $G$ est solution sur $A$, l'image de $A' \otimes_A M$ dans $A' \otimes_A N$ est solution sur $A'$, pour toute $A$-algèbre $A'$.
\item Si $A$ est un anneau de Dedekind et $N$ plat sur $A$, alors $G$ est plat, et $G$ est solution si et seulement s'il est saturé dans $N$ : $rn \in G$ et $r \neq 0$ entraînent $n \in G$.
\item Si $B$ est un anneau, $g \in B$ agit de façon inversible sur le $B$-module $N$ et $\varphi$ est $B$-linéaire, surjective après inversion de $g$, alors $N$ est le localisé de $G$ en $g$.
\item Sur $A = \mathbf Z/4$, avec $B = A[X]$, $g = X$, $M = B^2$ et $N = A[T, T^{-1}]$, où $X$ agit par $T$, l'image de $(a, b) \mapsto a + 2T^{-1}b$ n'est pas plate sur $A$.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) Comme $A' \otimes_A G \to A' \otimes_A N$ est injective et que $A' \otimes_A M \to A' \otimes_A G$ est surjective, l'image $G'$ de $A' \otimes_A M$ s'identifie à $A' \otimes_A G$, plat sur $A'$ ; pour une $A'$-algèbre $A''$, $A'' \otimes_{A'} G' = A'' \otimes_A G$ s'injecte dans $A'' \otimes_A N$ par la même hypothèse (\texttt{range\_baseChange}, \texttt{IsFlatClosureSolution.\allowbreak{}baseChange}). (2) Sur un anneau de Dedekind, plat équivaut à sans torsion : $G \subset N$ est plat (\texttt{flat\_range\_of\_isDedekindDomain}). Si $G$ est saturé, $N/G$ est sans torsion, donc plat, et la suite $0 \to G \to N \to N/G \to 0$ reste exacte après tout changement de base. Inversement, l'injectivité de $G/rG \to N/rN$ donne $G \cap rN = rG$ ; si $rn \in G$, on a $rn = rg'$ avec $g' \in G$, et $n = g'$ puisque $N$ est sans torsion (\texttt{isFlatClosureSolution\_iff\_of\_isDedekindDomain}). (3) Tout $n \in N$ a un multiple $g^k n$ dans $G$, et $g$ est inversible sur $N$ (\texttt{isLocalizedModule\_range\_subtype}, \texttt{IsAffineSetting.\allowbreak{}isLocalizedModule\_range}) : l'adhérence induit bien $G_U$ sur $U$. (4) La donnée est celle de la piste, $N$ étant libre sur $A$ et tout élément de $N$ ayant un multiple $T^k n$ dans l'image de $B$. L'image $G = B + 2T^{-1}B$ contient $x = 2T^{-1}$, que $2$ annule. Si $G$ était plat, le critère équationnel donnerait $x = \sum_j a_j y_j$ avec $y_j \in G$ et $2a_j = 0$, donc $a_j \in 2A$ et $x \in 2G$ : $2T^{-1} = 2(p + 2T^{-1}q) = 2p$ avec $p \in B$, soit $2 = 2pX$ dans $(\mathbf Z/4)[X]$, ce qui est faux en $X = 0$ (\texttt{not\_flat\_range\_zmodFour}). Les noms sont ceux de \href{\leanblobmain/AlgebraicGeometry/Folder127ClosureFlatness.lean}{\texttt{Folder127ClosureFlatness.\allowbreak{}lean}}.

Le point~(1) est le sens direct du critère de la page~15, pour tout changement de base, artinien, trait ou non, sans hypothèse sur les fibres formelles. Le point~(2) dit ce que le critère demande sur un trait : la platitude y est automatique, et il ne reste que la clause de densité, qui est une saturation. Le point~(4) montre que sur une base artinienne la platitude est une vraie condition ; $k[\varepsilon]$ à la place de $\mathbf Z/4$, avec $\varepsilon$ pour $2$, donne le même exemple. Le fichier démontre aussi une unicité : sur un anneau intègre, si $N$ est sans torsion, un quotient sans torsion de $M$ qui a la fibre générique de $G$ est $G$ (\texttt{ker\_eq\_of\_isTorsionFree\_quotient}). N'est pas démontrée la réciproque du critère, qui remonte des changements de base artiniens et des traits à $Y$ : c'est son contenu, elle demande le critère valuatif de platitude et la densité schématique universelle (EGA~IV, 11.8 et 11.10), absents de mathlib et de la bibliothèque Stacks, et c'est le seul endroit où servent les fibres formelles géométriquement normales. Le cas d'un $X$ non affine ou d'un ouvert non principal n'est pas formalisé, et l'énoncé de \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/OpenProblems/Findings/Folder127.lean}{\texttt{OpenProblems/\allowbreak{}Findings/\allowbreak{}Folder127.\allowbreak{}lean}} reste un énoncé.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 7, 9, 10 et 12, ouverture de Hironaka sur une base réduite ; voir aussi Kollár 2011\piste{127-hironaka-reduced-base-openness}]\nonverifie
Soient $f : X \to Y$ de type fini, $Y$ noethérien, et $\mathcal O_{Y,y}$ réduit à fibres formelles géométriquement normales. Supposons $f$ universellement ouvert en $x$, à fibres équidimensionnelles de même dimension près de $x$, $X_y$ réduit aux générisations maximales de $x$ et $(X_y)_{\mathrm{red}}$ géométriquement normal. Alors $x$ a un voisinage ouvert $U$ tel que $U_{\mathrm{red}} \to Y$ soit plat à fibres géométriquement normales.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 9 à 12), avec un \q{lemme à dégager} jamais écrit. D'après le résumé de l'article de Kollár, Hironaka traite le cas d'une base régulière. Mathlib n'a pas les fibres formelles ni les morphismes universellement ouverts. On se reportera aux notes de Grothendieck (\lot{127}{1}{7}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 2 et 3, descente non plate sur une base artinienne\piste{127-non-flat-descent-artinian-epimorphism}]\nonverifie
Sur une base artinienne $Y$, le problème d'un quotient plat $G$ de $F$ qui prolonge $G_U$, avec $G \to i_*G_U$ universellement injectif relativement à $Y$, descend le long de tout épimorphisme de schémas $Y' \to Y$, plat ou non, pourvu que $Y' \to Y$ soit fini, ou que $f$ et la solution soient de présentation finie. La solution, si elle existe, est unique.
\end{theoreme*}
\end{encadre}
{\small Le lemme~1.3 n'est pas démontré dans les feuillets, et l'alternative \q{fini ou de présentation finie} vient d'une note au crayon. Le cas affine est démontré dans l'encadré suivant ; restent le cas d'un $X$ non affine et la branche \q{$f$ et la solution de présentation finie}. On se reportera aux notes de Grothendieck (\lot{127}{1}{2}).\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 2 et 3, lemme 1.3, cas affine\piste{127-non-flat-descent-artinian-epimorphism}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder127}
Soient $A$ un anneau artinien, $B$ une $A$-algèbre noethérienne, $M$ un $B$-module de type fini, $N$ un $B$-module plat sur $A$ sur lequel $g \in B$ agit de façon inversible, et $\varphi : M \to N$ $B$-linéaire, surjective après inversion de $g$ : c'est la donnée affine, pour $U = D(g)$, de $F$ et de $i_*G_U$ sur $X = \operatorname{Spec} B$ au-dessus de $Y = \operatorname{Spec} A$. Soit $A \to A'$ fini tel que $\operatorname{Spec} A' \to \operatorname{Spec} A$ soit un épimorphisme de schémas. Si l'image $G'$ de $A' \otimes_A M$ dans $A' \otimes_A N$ est plate sur $A'$, d'inclusion universellement injective relativement à $A'$, alors l'image $G$ de $M$ dans $N$ est plate sur $A$, d'inclusion universellement injective relativement à $A$.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Un épimorphisme $\operatorname{Spec} A' \to \operatorname{Spec} A$ vient d'un morphisme d'anneaux injectif : deux éléments $a$, $b$ de $A$ de même image dans $A'$ donnent deux morphismes $\operatorname{Spec} A \to \operatorname{Spec} A[X]$, $X \mapsto a$ et $X \mapsto b$, qui coïncident sur $\operatorname{Spec} A'$, donc sont égaux. Le cœur est un énoncé d'algèbre commutative : sur un anneau artinien $A$, un module $Q$ est plat dès que $A' \otimes_A Q$ est plat sur $A'$ pour un morphisme injectif $A \to A'$, sans platitude ni finitude de $A'$ et pour $Q$ quelconque. Par localisation aux idéaux maximaux, on se ramène à $A$ local d'idéal maximal $\mathfrak m$ nilpotent. On relève une base de $Q/\mathfrak m Q$ en une famille $x$ de $Q$ ; l'application $\pi : A^{(I)} \to Q$ qu'elle définit est surjective par Nakayama pour l'idéal nilpotent $\mathfrak m$, et son noyau est contenu dans $\mathfrak m A^{(I)}$ par indépendance des réductions. Après changement de base, $\pi' : A'^{(I)} \to A' \otimes_A Q$ est surjective sur un module plat, donc $\operatorname{Ker}\pi' \cap J A'^{(I)} = J \operatorname{Ker}\pi'$ pour $J = \mathfrak m A'$, et $\operatorname{Ker}\pi' \subset J A'^{(I)}$ par exactitude à droite ; d'où $\operatorname{Ker}\pi' \subset J\operatorname{Ker}\pi'$, et $\operatorname{Ker}\pi' = 0$, $J$ étant nilpotent. Comme $A^{(I)} \to A'^{(I)}$ est injective, $\pi$ l'est aussi, et $Q$ est libre. On l'applique à $Q = N/G$. L'image $G'$ est le noyau de $A' \otimes N \to A' \otimes Q$ par exactitude à droite ; son inclusion universellement injective dans le module plat $A' \otimes N$ donne $G' \cap I(A' \otimes N) = IG'$ pour tout idéal $I$ de $A'$, et $A' \otimes Q$ est plat sur $A'$. Donc $Q$ est plat, et la suite exacte $0 \to G \to N \to Q \to 0$, où $N$ et $Q$ sont plats, donne les deux conclusions : $G$ est plat, et $G \to N$ reste injective après tout changement de base. Voir \texttt{nonFlatDescentArtinian}, \texttt{nonFlatDescent\_of\_injective} et \texttt{injective\_of\_epi\_spec} dans \href{\leanblobmain/AlgebraicGeometry/Folder127.lean}{\texttt{AlgebraicGeometry/\allowbreak{}Folder127.\allowbreak{}lean}}, et \texttt{flat\_of\_flat\_baseChange\_of\_isArtinianRing} et \texttt{flat\_of\_flat\_baseChange\_of\_isNilpotent} dans \href{\leanblobmain/RingTheory/Folder127.lean}{\texttt{RingTheory/\allowbreak{}Folder127.\allowbreak{}lean}} ; l'énoncé est celui de \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/OpenProblems/Findings/Folder127.lean}{\texttt{OpenProblems/\allowbreak{}Findings/\allowbreak{}Folder127.\allowbreak{}lean}}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}.

Le lemme est vrai, sous moins d'hypothèses que la page n'en prend : la finitude de $A \to A'$ ne sert pas, ni la platitude de $G'$ ; l'épimorphisme ne sert que par l'injectivité de $A \to A'$, et parmi les hypothèses de la situation, seule la platitude de $N$ sur $A$ (celle de $G_U$ sur $Y$) est utilisée. L'exemple de la lecture, deux copies de $\operatorname{Spec} k[\varepsilon]$ envoyées sur les axes de $\operatorname{Spec} k[x, y]/(x, y)^2$, est un épimorphisme fini qui n'est pas universellement injectif : la descente de la platitude le long des morphismes universellement injectifs ne couvre donc pas le lemme. L'unicité de la solution, $G = \mathrm{Im}(F \to i_*G_U)$, est dans la forme même de l'énoncé. Ne sont pas formalisés : le cas d'un $X$ non affine ; la branche \q{$f$ et la solution de présentation finie} de l'alternative, qui demande la solution après changement de base comme module sur $A' \otimes_A B$.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 1 à 5, 13 et 15, représentabilité par un schéma localement quasi-fini ; voir aussi Murre 1965\piste{131-locally-quasi-finite-representability}]\nonverifie
Un foncteur $F$ sur les schémas au-dessus d'un $S$ localement noethérien est représentable par un $S$-schéma séparé localement quasi-fini si et seulement s'il vérifie la descente fpqc, testée sur $B \to \hat B$, la présentation finie locale, l'effectivité sur $\hat B = \varprojlim B_n$, la pro-représentabilité sur les anneaux artiniens par des anneaux finis sur eux, le critère valuatif de séparation, et deux conditions de \q{modularité}, l'une locale sur les bases locales complètes, l'autre générique.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 1 à 5) : la dernière étape s'arrête à la condition de constructibilité, et deux propositions formelles ne sont pas démontrées. Murre traite le cas non ramifié et dit seulement que le cas localement quasi-fini est possible. Mathlib n'a pas les critères de représentabilité de type Artin. On se reportera aux notes de Grothendieck (\lot{131}{1}{1}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 8, 9 et 19, Tor génériques et suites régulières : l'énoncé en un point\piste{94-generic-tor-regular-sequences}]
Soient $A$ un anneau commutatif, $J$ un idéal nilpotent de $A$ ($J^n = 0$), $A_0 = A/J$, et $R$ un $A$-module quelconque. On suppose que les gradués $\mathrm{gr}^k_J(A) = J^kA/J^{k+1}A$ sont des $A_0$-modules libres et que les gradués $\mathrm{gr}^k_J(R) = J^kR/J^{k+1}R$ sont des $A_0$-modules plats. Alors toute suite $A$-régulière $t = (t_1, \ldots, t_r)$ est $R$-régulière, et son image dans $A_0$ est $A_0$-régulière. Si $A$ est local noethérien, il suffit que les $\mathrm{gr}^k_J(A)$ soient plats sur $A_0$ ; si de plus $R$ est de type fini non nul et les $t_i$ dans l'idéal maximal, $t$ est une suite $R$-régulière au sens strict. C'est la situation de $A_{\mathfrak p}$, $\mathfrak p \in U$, dans les lemmes~6 et~16 ; le complexe de Koszul de $t$ résolvant $A/(t)$, on en tire $\mathrm{Tor}_i^A(R, A/(t)) = 0$ pour $i > 0$.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Trois outils. (1) Deux sur trois : pour une suite exacte $0 \to M' \to M \to M'' \to 0$ et $t$ faiblement régulière sur $M''$, $t$ est faiblement régulière sur $M'$ si et seulement si elle l'est sur $M$, et $M'/(t)M' \to M/(t)M$ reste injective (c'est l'annulation de $\mathrm{Tor}_1(M'', A/(t))$ que demande la page) ; on le voit élément par élément, par le lemme du serpent. (2) Dévissage : si $t$ est faiblement régulière sur les gradués $\mathrm{gr}^k_J(M)$ pour $k < j$, elle l'est sur $M/J^jM$, par la suite exacte $0 \to \mathrm{gr}^j_J(M) \to M/J^{j+1}M \to M/J^jM \to 0$ et (1) ; avec $J^nM = 0$, elle l'est sur $M$. (3) Platitude : si $\bar t$ est $A_0$-régulière, elle l'est sur tout $A_0$-module plat $N = N \otimes_{A_0} A_0$. Le pas de récurrence du lemme~6 se fait alors ainsi. Supposons $\bar t_1, \ldots, \bar t_k$ déjà $A_0$-régulière, et soit $J^m$ le dernier gradué non nul de $A$ ($J^{m+1} = 0$), libre et non nul sur $A_0$. Par (3) et (2), $(t_1, \ldots, t_k)$ est faiblement régulière sur $A/J^m$, donc, par (1), $J^m/(t)J^m$ s'injecte dans $A/(t)A$, où $t_{k+1}$ est régulier ; il l'est donc sur $J^m/(t)J^m \simeq (A_0/(\bar t))^{(I)}$, $I \neq \emptyset$, et, en restreignant à un facteur, sur $A_0/(\bar t_1, \ldots, \bar t_k)$. Une fois $\bar t$ régulière dans $A_0$, (3) la rend régulière sur chaque $\mathrm{gr}^k_J(R)$ et (2) sur $R$. Comme le dit la note de la page~19, la liberté ne sert, côté module, qu'à travers la platitude, et aucune finitude n'est demandée à $R$. Dans le cas local noethérien, les $\mathrm{gr}^k_J(A)$ sont de type fini sur l'anneau local $A_0$, et plats, donc libres. Lean (\href{\leanblob/RingTheory/Folder94.lean}{\texttt{Folder94.\allowbreak{}lean}}) démontre (1) (\texttt{isWeaklyRegular\_iff\_of\_exact}, \texttt{injective\_mapQ\_of\_exact}), (2) (\texttt{isWeaklyRegular\_quotient\_filt}, \texttt{isWeaklyRegular\_of\_layers}), (3) (\texttt{isWeaklyRegular\_of\_flat}), le pas de récurrence (\texttt{isWeaklyRegular\_quotient\_of\_layers\_free}), l'énoncé (\texttt{isWeaklyRegular\_of\_gr}) et sa forme locale (\texttt{isWeaklyRegular\_of\_gr\_flat\_of\_isLocalRing}, \texttt{isRegular\_of\_gr\_flat\_of\_isLocalRing}).\par}
{\small Le passage de la régularité de $t$ sur $R$ à l'annulation des $\mathrm{Tor}_i$ est démontré pour l'homologie de Koszul, avec les complexes de Koszul de la bibliothèque d'AxiomMath \cite{axiomstacks} : une suite faiblement régulière sur $M$ a un complexe de Koszul $K_\bullet(t) \otimes M$ sans homologie en degrés positifs (Stacks, étiquettes 062E et 062F). Comme $K_\bullet(t)$ est alors une résolution libre de $A_{\mathfrak p}/(t)$, cette homologie est $\mathrm{Tor}_i^{A_{\mathfrak p}}(R_{\mathfrak p}, A_{\mathfrak p}/(t))$ ; cette dernière identification, avec le $\mathrm{Tor}$ de mathlib, n'est pas formalisée. Voir \texttt{exists\_isOpen\_dense\_isKoszulRegularOn} dans \href{\leanblobmain/RingTheory/Folder94Koszul.lean}{\texttt{Folder94Koszul.\allowbreak{}lean}}. On se reportera aux notes de Grothendieck (\lot{94}{1}{8}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 8 et 9, l'ouvert dense pour $X = S$\piste{94-generic-tor-regular-sequences}]
Soient $A$ un anneau noethérien, $J$ un idéal nilpotent de $A$ tel que $A_0 = A/J$ soit réduit (par exemple le nilradical), et $R$ un $A$-module de type fini. Il existe un ouvert dense $U \subset \operatorname{Spec} A$ tel que, pour tout $\mathfrak p \in U$, toute suite $A_{\mathfrak p}$-faiblement régulière d'éléments de $A_{\mathfrak p}$ soit $R_{\mathfrak p}$-faiblement régulière. On peut prendre pour $U$ le lieu, dans $\operatorname{Spec} A = \operatorname{Spec} A_0$, où les gradués non nuls, en nombre fini, $\mathrm{gr}^k_J(A)$ et $\mathrm{gr}^k_J(R)$ sont libres sur $A_0$.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Les gradués sont des $A_0$-modules de type fini, donc de présentation finie, et leur lieu de liberté est ouvert ; l'intersection $U$ de ces lieux contient les idéaux premiers minimaux, où l'anneau réduit $A_0$ se localise en un corps, et un ensemble qui contient les premiers minimaux est dense. Les gradués commutent à la localisation : $\mathrm{gr}^k_J(S^{-1}M) = S^{-1}\mathrm{gr}^k_J(M)$, car $J^k(S^{-1}M)$ est le localisé de $J^kM$ ; si $\mathfrak p$ est au-dessus de $\mathfrak q \in \operatorname{Spec} A_0$, on a donc $\mathrm{gr}^k_J(M_{\mathfrak p}) = (A_0)_{\mathfrak q} \otimes_{A_0} \mathrm{gr}^k_J(M)$, libre sur $(A_0)_{\mathfrak q}$ pour $\mathfrak p \in U$. Le pas de récurrence de l'énoncé en un point vaut avec n'importe quelle $A$-algèbre $B$ au lieu de $A_0$ et n'importe quel module non nul $T$ au lieu de $A$, par la même démonstration ; avec $B = (A_0)_{\mathfrak q}$ et $T = A_{\mathfrak p}$, toute suite d'éléments de $A$ faiblement régulière sur $A_{\mathfrak p}$ l'est sur $R_{\mathfrak p}$. Enfin tout élément de $A_{\mathfrak p}$ est le produit d'une unité par l'image d'un élément de $A$, et la régularité faible ne dépend de la suite qu'à des unités près. Lean (\href{\leanblob/RingTheory/Folder94.lean}{\texttt{Folder94.\allowbreak{}lean}}) démontre la commutation à la localisation (\texttt{isLocalizedModule\_layerMap}, \texttt{layerEquiv}), le pas de récurrence généralisé (\texttt{isWeaklyRegular\_of\_gr'}) et l'énoncé (\texttt{exists\_isOpen\_dense\_isWeaklyRegular'}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 8, 9 et 19, Tor génériques et suites régulières : l'ouvert dense\piste{94-generic-tor-regular-sequences}]\nonverifie
Soient $S = \operatorname{Spec} A$ noethérien, non nécessairement réduit, et $R$ un faisceau cohérent sur un $S$-schéma $X$ de type fini. Il existe un ouvert dense $U \subset S$ tel que $\mathrm{Tor}_i^A(R, A_{\mathfrak p}/(t)) = 0$ pour tout $i > 0$, tout $\mathfrak p \in U$ et toute suite $A_{\mathfrak p}$-régulière~$t$. C'est un substitut de la platitude générique, qui tombe en défaut sur une base non réduite.
\end{theoreme*}
\end{encadre}
{\small Le pas de récurrence du lemme~6, que la page dit \q{bien standard}, est de l'édition, et la page écrit $\mathrm{gr}_J(\mathcal O_X)$ là où l'argument demande $\mathrm{gr}_J(R)$. L'énoncé en un point et le cas $X = S$ ci-dessus, pour la régularité des suites, sont vérifiés en Lean ; le passage aux $\mathrm{Tor}$ est démontré pour l'homologie de Koszul (ci-dessus), et le cas de $X = \operatorname{Spec} B$ affine de type fini l'est aussi, par la platitude générique sur une base réduite (Stacks, étiquette 051Z, dans la bibliothèque d'AxiomMath \cite{axiomstacks}). Les gradués $\mathrm{gr}^k_J(R)$ ne sont plus finis sur $A_0$ ; mais la filtration $J$-adique de $R$ comme $A$-module est sa filtration $JB$-adique comme $B$-module, de sorte que chaque gradué est un $B/JB$-module fini, libre sur $A_0$ au voisinage des points d'un ouvert dense. Voir \texttt{exists\_isOpen\_dense\_isWeaklyRegular\_of\_finiteType} dans \href{\leanblobmain/RingTheory/Folder94GenericFlatness.lean}{\texttt{Folder94GenericFlatness.\allowbreak{}lean}}. Restent l'identification de l'homologie de Koszul au $\mathrm{Tor}$ de mathlib et le recollement pour $X$ non affine. On se reportera aux notes de Grothendieck (\lot{94}{1}{8}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 15 et 16, critère de représentabilité sur $\mathrm{Mod}(A)$ ; voir aussi Hall 2013\piste{94-representability-criterion}]\nonverifie
Soit $A$ un anneau noethérien quotient d'un anneau régulier. Un foncteur $F : \mathrm{Mod}(A) \to \mathrm{Ens}$ est de la forme $\mathrm{Hom}_A(P, -)$ avec $P$ fini si et seulement s'il est exact à gauche, commute aux limites inductives filtrantes, vérifie une condition de complétion $\mathfrak m_{\mathfrak p}$-adique et une $g$-adique sur les modules finis, envoie les modules finis sur des modules finis, a une fonction $\mathfrak p \mapsto \dim F(k(\mathfrak p))$ constructible et, pour tout quotient $B$ et tout $B$-module fini $\Omega$, commute génériquement à la réduction de $\Omega$ modulo les systèmes de paramètres. La conservation des produits n'en fait pas partie.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 15 et 16) : plusieurs liens sont de l'édition, et la démonstration telle qu'elle est écrite n'est sûre que pour $A$ excellent. Hall énonce un autre critère, par la conservation des produits. Mathlib n'a pas ces conditions de complétion sur les foncteurs de modules. Dans la dernière condition, la page qualifie \q{quotient} par deux mots ajoutés, lus \q{non nul} avec doute, et écrit \q{toute suite de paramètres}, le mot \q{suite} étant douteux lui aussi : lecture de la révision du 27~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur. On se reportera aux notes de Grothendieck (\lot{94}{1}{15}). L'étape de dualité de Matlis de la proposition~4 est démontrée dans l'encadré suivant ; la pro-représentation dualisée de $F$ y est une hypothèse.\par}

\begin{encadre}
\begin{enonce}[D'après les pages 15 et 16, l'étape de dualité de Matlis de la proposition~4\piste{94-representability-criterion}]\verifie[\leanblobmain]{RingTheory/Folder94Matlis}
Soient $R$ un anneau local noethérien complet, $E$ une enveloppe injective de son corps résiduel et $D = \mathrm{Hom}_R(-, E)$.
\begin{enumerate}
\item Pour $M$ et $Q$ artiniens, $\mathrm{Hom}(DQ, M) \simeq \mathrm{Hom}(DM, Q)$, $R$-linéairement et naturellement en $M$.
\item Pour $Q$ artinien, $DQ$ est noethérien.
\item Si un foncteur $F$ sur les $R$-modules artiniens est isomorphe à $M \mapsto \mathrm{Hom}(DM, Q)$ pour un $Q$ artinien, alors $F \simeq \mathrm{Hom}(P, -)$ avec $P = DQ$ noethérien, en particulier de type fini.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} L'évaluation $\mathrm{ev}_M : M \to DDM$ est un isomorphisme pour $M$ artinien (Stacks, étiquette 08Z9), et $\chi(\mathrm{ev}_Q^{-1}\theta) = \theta(\chi)$ pour $\theta \in DDQ$ et $\chi \in DQ$ (\texttt{apply\_matlisEvaluation\_inv}). (1) On envoie $g : DQ \to M$ sur $\varphi \mapsto \mathrm{ev}_Q^{-1}(g \circ \varphi)$, c'est-à-dire $Dg$ suivi de $\mathrm{ev}_Q^{-1}$, et $\psi : DM \to Q$ sur $\chi \mapsto \mathrm{ev}_M^{-1}(\psi \circ \chi)$ ; les deux composés sont l'identité par la formule précédente (\texttt{homDualEquiv}), et la naturalité en $M$ est immédiate (\texttt{homDualIso}). (2) $DQ$ est l'image de $Q$ par l'anti-équivalence de Matlis entre modules artiniens et modules noethériens (Stacks, étiquette 08Z9 ; \texttt{isNoetherian\_dual}). (3) On compose l'isomorphisme donné avec~(1) (\texttt{exists\_representing\_of\_iso\_homDual}).

C'est le dernier pas de la proposition~4 : sur les modules de longueur finie, après dualisation, $F(M) \simeq \mathrm{Hom}(DM, Q)$ avec $Q$ artinien, et la dualité de Matlis donne $F(M) \simeq \mathrm{Hom}(DQ, M)$, si bien que $P = DQ$ représente $F$. L'isomorphisme $F \simeq \mathrm{Hom}(D-, Q)$ est une hypothèse : c'est ce que donne, après dualisation, la pro-représentabilité du foncteur exact à gauche $F$ sur les modules de longueur finie, $Q$ étant artinien par la finitude de $F(k)$. Ne sont pas formalisés cette pro-représentabilité et l'identification de $Q$, le passage des modules artiniens aux modules finis par la condition de complétion $\mathfrak m$-adique, celui du complété de $A_{\mathfrak p}$ à $A_{\mathfrak p}$, ni le reste du théorème~12 (remarque~5 bis, lemme~5, conditions~(v) et~(vi)). Le théorème encadré plus haut reste non démontré.\par}

\noindent Piste dont l'énoncé dépend d'une lecture à vérifier :
\begin{itemize}\small\setlength{\itemsep}{0pt}
\item Cote~94 : pour $A$ noethérien dont tout quotient intègre est génériquement normal, et $F$ exact à gauche, commutant aux limites inductives filtrantes et vérifiant la condition de complétion locale et la finitude locale, la représentabilité de $F$ par un module fini sur un ouvert non vide de chaque $V(\mathfrak p)$ équivaut à la constructibilité de $\mathfrak p \mapsto \dim_{k(\mathfrak p)} F(k(\mathfrak p))$. La réciproque repose sur le milieu de la page~7, d'abord en grande partie illisible et que la révision du 27~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, lit ligne à ligne, quelques mots restant douteux ; l'hypothèse de normalité repose sur une lecture incertaine, à vérifier sur le fac-similé. Mathlib n'a pas la constructibilité de ces fonctions de rang. On se reportera aux notes de Grothendieck (\lot{94}{1}{7}).\piste{94-rank-constructibility}
\end{itemize}

\begin{encadre}
\begin{contrexemple}[Page 7, la réciproque de la remarque 5 bis sous la finitude locale]\verifie[\leanblobmain]{RingTheory/Folder94}
Sur $A = k[x, y]$, $k$ un corps infini, soient $a_2, a_3, \dots$ des éléments distincts de $k$ et $h_j = x - a_j$. Le foncteur $F(M) = \varinjlim\,(M \xrightarrow{h_2} M \xrightarrow{h_3} M \to \cdots)$ est l'identité sur chaque $A_{\mathfrak p}$, vérifie la condition de complétion et la finitude locale, et $\dim_{k(\mathfrak p)} F(k(\mathfrak p)) = 1$ pour tout $\mathfrak p$ ; pourtant $F(A_g)$ n'est de type fini sur $A_g$ pour aucun $g \neq 0$, et $F$ n'est représentable sur aucun ouvert non vide de $\operatorname{Spec} A$.
\end{contrexemple}
\end{encadre}
{\small \emph{Démonstration.} Un idéal premier contient au plus un $h_j$, donc presque tous les $h_j$ sont inversibles dans $A_{\mathfrak p}$ et $F$ y est l'identité à partir d'un rang (\texttt{tele\_atPrime\_bijective}) ; d'où les conditions locales et la dimension~$1$ des fibres (\texttt{finrank\_tele\_field}). Un $g \neq 0$ n'est divisible que par un nombre fini de $h_j$, et $F(A_g)$ est la réunion strictement croissante des $(h_2 \cdots h_i)^{-1} A_g$ (\texttt{not\_finite\_tele\_away}, \texttt{not\_representable\_away}). L'exactitude à gauche et la commutation aux limites inductives filtrantes sont classiques et ne sont pas formalisées. Sous la finitude globale, $F(M)$ de type fini pour tout $M$ de type fini, que l'esquisse de la page utilise, la réciproque tient, et sans l'hypothèse sur le lieu normal : sur un ouvert de $V(\mathfrak p)$ où le rang vaut $n$, les modules locaux de la proposition~4 sont libres de rang $n$, $F(B)$ est projectif de type fini et $F(B) \otimes M \to F(M)$ est un isomorphisme en chaque point. Les deux étapes d'algèbre commutative de cet argument sont démontrées en Lean ci-dessous ; la proposition~4 et le passage du foncteur $F$ à ces énoncés ne le sont pas. Quelle finitude la page écrit au juste reste à lire sur le fac-similé.\par}

\begin{encadre}
\begin{theoreme*}[Page 7, rang constant sur un anneau réduit\piste{94-rank-constructibility}]
Soient $B$ un anneau local réduit, de corps résiduel $k$, et $P$ un $B$-module de type fini tel que $\dim_{B_{\mathfrak q}} (B_{\mathfrak q} \otimes_B P) = \dim_k (k \otimes_B P)$ pour tout idéal premier minimal $\mathfrak q$ ($B_{\mathfrak q}$ est alors un corps). Alors $P$ est libre. Par suite, si $P$ est de présentation finie sur un anneau $B$, à localisés libres aux idéaux maximaux, et si $\varphi \colon P \otimes_B M \to N$ est bijectif après localisation en chaque idéal maximal, $P$ est projectif et $N \simeq \operatorname{Hom}_B(P^\vee, M)$.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Une base de $k \otimes P$ se relève, par Nakayama, en une surjection $B^n \to P$. En un premier minimal $\mathfrak q$, elle devient une surjection entre deux $B_{\mathfrak q}$-espaces de même dimension $n$, donc une bijection ; les coordonnées d'un élément du noyau ont donc une image nulle dans chaque $B_{\mathfrak q}$, sont dans chaque premier minimal, donc nilpotentes, donc nulles. Aucune hypothèse noethérienne n'est utile. Pour le second point, la projectivité se lit sur les localisés en les idéaux maximaux, de même que la bijectivité de $\varphi$, et $P \otimes M \simeq P^{\vee\vee} \otimes M \simeq \operatorname{Hom}(P^\vee, M)$ pour $P$ projectif de type fini. C'est ce qu'on applique à $P = F(B)$ et $\varphi \colon F(B) \otimes M \to F(M)$ dans la réciproque sous la finitude globale. Lean (\href{\leanblob/RingTheory/Folder94.lean}{\texttt{Folder94.\allowbreak{}lean}}) : \texttt{free\_of\_finrank\_eq\_of\_isReduced}, \texttt{nonempty\_equiv\_hom\_dual}.\par}

\part{K-théorie, classes de Chern et Riemann--Roch}
\lettres{Le 3 novembre 1970, il demande à Daniel Ferrand s'il peut compter sur l'exposé XI de SGA~6 avant la fin de décembre, ou si le volume doit paraître sans lui (\lot{37}{4}{73}). La cote 153, datée \q{[à partir de 1982]}, reprend les $\lambda$-anneaux plus de dix ans après.}
\section[Cote 2 : une classe non nulle de classe de Chern totale triviale]{Cote 2 : une classe non nulle de classe de Chern totale triviale\protect\verifie{AlgebraicGeometry/Folder2}}\label{sec:2}

\rubrique{Le feuillet} La cote 2, \emph{Théorème de Riemann-Roch}, notes que l'inventaire dit antérieures à 1958, calcule aux pages~9 à~13 la classe de Chern de l'image directe par l'immersion $i : X \to X \times \mathbf P^r$ d'une section constante (\lot{2}{1}{9}). Dans $K(\mathbf P^r) = \mathbf Z[\xi]/(\xi^{r+1})$, $\xi = 1 - L^{-1}$, la classe d'un point est $\xi^r = \sum_i (-1)^i \binom ri L^{-i}$, et $c(L^{-i}) = 1 - i\eta$, où $\eta$ est la classe d'un hyperplan.

\rubrique{Contexte} Cette partie suit le groupe de Grothendieck $K(X)$ d'une variété $X$. On y range les faisceaux cohérents sous une seule règle : une suite exacte $0 \to E' \to E \to E'' \to 0$ donne $[E] = [E'] + [E'']$ ; le produit tensoriel en fait un anneau. Les classes de Chern traduisent une classe de $K(X)$ en classes de cycles : la classe de Chern totale $c(x) = 1 + c_1(x) + c_2(x) + \cdots$, dans l'anneau de Chow $A(X)$, vérifie $c(x + y) = c(x)\,c(y)$ et vaut $1 + c_1(L)$ pour un fibré en droites~$L$. Le théorème de Riemann--Roch de Grothendieck dit comment se comporte par image directe le caractère de Chern, version additive de $c$ qui demande des coefficients rationnels. La cote~2 garde les classes de Chern entières, et le prix se lit dans le facteur $(r-1)!$ des énoncés ci-dessous. La cote~47 (partie \q{Variétés abéliennes et schémas de Picard}) applique le théorème à l'addition $m_A$ et à la projection $\mathrm{pr}_2$ d'un schéma abélien, à côté de l'inversion de Fourier relative, qui est le théorème~1.1 de Mukai (1987) \cite{mukai1987}. La cote~153 (section~\ref{sec:153}) revient aux $\lambda$-anneaux, le cadre algébrique de $K(X)$ et de ses opérations, par les polynômes à valeurs entières. Le théorème de Riemann--Roch lui-même n'est vérifié en Lean nulle part dans cette annexe : mathlib n'a ni $K(X)$ ni les classes de Chern, et les sections~\ref{sec:2} et~\ref{sec:153} démontrent l'algèbre de quelques calculs, dans des modèles explicites.

\rubrique{Conventions} Lean démontre l'algèbre des deux pages, dans le modèle du principe de scindage que suit la lecture : $i_!(\mathcal O_Y) = \sum_i (-1)^i\binom ri\bigl([L^{-i}] - [L^{-i} \otimes \mathcal O(-Y)]\bigr)$ et $c(L^{-i} \otimes \mathcal O(-Y)) = 1 - y - i\eta$, avec $y = x'$. Une congruence modulo $\eta^{r+1}$ dans $A[[\eta]]$ est une égalité dans $A[\eta]/(\eta^{r+1})$.

\rubrique{Énoncés} Le premier énoncé calcule la classe de Chern totale du faisceau d'un point de $\mathbf P^r$. Pour $r = 1$ on trouve $1 + \eta$, pour $r = 2$, $1 - \eta^2$, et pour $r = 3$, $1 + 2\eta^3$ : le coefficient $(r-1)!$ grandit avec la dimension. Le second en tire une conséquence : si la classe $y$ du diviseur $Y$ est tuée par $(r-1)!$, le terme correctif disparaît, et l'image directe $i_!(\mathcal O_Y)$ a pour classe de Chern totale~$1$. Si cette classe est non nulle dans $K$, elle échappe entièrement aux classes de Chern entières ; c'est l'énoncé encadré plus bas, dont la non-nullité n'est pas vérifiée. Pour $r \leq 2$, le coefficient vaut $\pm 1$, l'hypothèse force $y = 0$, et le phénomène ne se produit pas.

\noindent\emph{L'idée.} Les exposants $(-1)^i\binom ri$ sont ceux de la différence $r$-ième, qui annule tout polynôme en $i$ de degré $< r$ et envoie $i^r$ sur $(-1)^r r!$. Dans le logarithme du produit, les termes en $\eta^k$, $k < r$, disparaissent donc, et le terme en $\eta^r$, divisé par $r$ comme dans le développement de $\log(1 - i\eta)$, laisse $(r-1)!$. Le second énoncé est le même calcul où $\eta$ devient $\eta/(1 - y)$, et l'hypothèse $(r-1)!\,y = 0$ égalise les deux termes correctifs.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 9, la classe de Chern d'un point\piste{2-trivial-total-chern-class}]\label{thm:2-point}
Soient $r \geq 1$ et $A$ un anneau commutatif. Dans $A[\eta]/(\eta^{r+1})$,
\[
  \prod_{i=0}^{r} (1 - i\eta)^{(-1)^i\binom ri} \;=\; 1 + (-1)^{r-1}(r-1)!\,\eta^r .
\]
\end{theoreme}
\end{encadre}

\begin{encadre}
\begin{theoreme}[D'après la page 13, la classe de Chern de $i_!(\mathcal O_Y)$]\label{thm:2-immersion}
Soient $r \geq 1$, $A$ un anneau commutatif et $y \in A$ tel que $1 - y$ soit inversible (par exemple $y$ nilpotent) et $(r-1)!\,y = 0$. Dans $A[\eta]/(\eta^{r+1})$,
\[
  \prod_{i=0}^{r} \Bigl(\frac{1 - i\eta}{1 - y - i\eta}\Bigr)^{(-1)^i\binom ri} \;=\; 1 ,
\]
c'est-à-dire $c(i_!(\mathcal O_Y)) = 1$ dans ce modèle.
\end{theoreme}
\end{encadre}

\noindent Les deux énoncés tiennent tels que la lecture les donne (\texttt{chernPoint}, \texttt{chernImmersion}, dans \href{\leanblob/AlgebraicGeometry/Folder2.lean}{\texttt{Folder2.\allowbreak{}lean}}). Le premier est démontré sur $\mathbf Z$ par la dérivée logarithmique, au lieu du logarithme de la lecture, puis transporté à tout anneau ; le second en découle, le produit des dénominateurs étant celui des numérateurs où $\eta$ est remplacé par $\eta/(1 - y)$. La page~13 suppose $y$ dans $A^1(X)$ ; seules servent l'inversibilité de $1 - y$ et l'hypothèse $(r-1)!\,y = 0$.

Au bas de la page~13, un \emph{N.B.} donne lui-même l'exemple : $X$ une courbe elliptique d'origine $0$, $a \neq 0$ un point tel que $a + a = 0$, $x = (a) - (0)$ la classe d'un diviseur de degré zéro, et $r = 3$. La page affirme que $y = i_!(x)$ n'est pas nul, et que pourtant sa classe de Chern est nulle : \q{On a donc dans $\mathbf P^3 \times X$ la différence de deux points : dont la classe de Chern est nulle ; sans que elle soit nulle}. Les mots \q{donc}, \q{la différence de}, \q{points} et \q{dont} sont des lectures douteuses de la révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; la première transcription lisait \q{les coefficients [\ldots] de la classe de Chern sont nuls}. La différence de deux points est bien $y = i_!\bigl((a) - (0)\bigr)$, et \q{nulle} y veut dire \q{triviale}, égale à~$1$. Dans le même modèle, $x = [\mathcal O_a] - [\mathcal O_0] = [\mathcal O(-0)] - [\mathcal O(-a)]$, et l'on note $p$, $q$ les classes des points $0$ et $a$ dans $A^1(X)$. Sur une courbe, $p^2 = q^2 = 0$, et $a + a = 0$ donne $2(p - q) = 0$.

\noindent\emph{L'idée.} Le même calcul vaut avec $1 - p$ et $1 - q$ à la place de $1$ et $1 - y$ : chaque produit vaut $1$ plus un terme correctif en $\eta^r$, et comme $p^2 = q^2 = 0$, les deux termes diffèrent d'un multiple de $r!\,(p - q)\,\eta^r$. Sur la courbe elliptique, $a + a = 0$ donne $2(p - q) = 0$, ce qui suffit pour $r = 3$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 13, le \emph{N.B.} : la classe de Chern de $i_!(x)$]\label{thm:2-nb}
Soient $r \geq 1$, $A$ un anneau commutatif et $p, q \in A$ tels que $p^2 = q^2 = 0$ et $r!\,(p - q) = 0$. Dans $A[\eta]/(\eta^{r+1})$,
\[
  \prod_{i=0}^{r} \Bigl(\frac{1 - p - i\eta}{1 - q - i\eta}\Bigr)^{(-1)^i\binom ri} \;=\; 1 .
\]
Pour $r = 3$, l'hypothèse $2(p - q) = 0$ suffit.
\end{theoreme}
\end{encadre}

\begin{proof}C'est encore le même calcul. Si $u$ est un élément inversible de $A$, le produit des $(u - i\eta)^{(-1)^i\binom ri}$ est celui du théorème~\ref{thm:2-point} où $\eta$ est remplacé par $\eta/u$, les exposants étant de somme nulle ; il vaut donc $1 + (-1)^{r-1}(r-1)!\,u^{-r}\eta^r$. Le quotient des deux produits, pour $u = 1 - p$ et $v = 1 - q$, vaut $1$ dès que $(r-1)!\,(u^{-r} - v^{-r}) = 0$. Comme $p^2 = 0$, $(1 - p)^{-1} = 1 + p$ et $(1 + p)^r = 1 + rp$, de sorte que $(r-1)!\,(u^{-r} - v^{-r}) = r!\,(p - q)$. Pour $r = 3$, $r! = 6 = 3 \cdot 2$.\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{chernRatio}, \texttt{chernCurve} et \texttt{chernEllipticNB} dans \href{\leanblob/AlgebraicGeometry/Folder2.lean}{\texttt{Folder2.\allowbreak{}lean}}.\par\endgroup

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 13, une classe non nulle de classe de Chern totale~$1$]\nonverifie
Soient $X$ une courbe elliptique d'origine $0$, $a \neq 0$ un point tel que $a + a = 0$, et $x = (a) - (0) \in K(X)$. La classe $y = i_!(x)$ est non nulle dans $K(X \times \mathbf P^3)$, et sa classe de Chern totale vaut~$1$. Plus généralement, si $Y \subset X$ est un diviseur dont la classe $x' \in A^1(X)$ est non nulle mais tuée par $(r-1)!$, la classe $i_!(\mathcal O_Y)$ est non nulle et de classe de Chern totale~$1$. (L'hypothèse \q{tuée par $(r-1)!$} ne s'énonce utilement que pour $r \geq 3$, mais elle n'est pas nécessaire : le calcul de \nolinkurl{computations/chern-trivial-2} donne $c(i_!x) = 1 + (-1)^{r-1} r!\,(p-q)\,\eta^r$, si bien que pour $a$ d'ordre~$2$ la classe est déjà triviale pour $r = 2$.)
\end{theoreme*}
\end{encadre}
{\small La partie qui porte sur les classes de Chern est démontrée plus haut, dans le modèle du principe de scindage. La non-nullité des classes et la restriction $r \geq 3$ relèvent de la géométrie : $y$ n'est pas nul parce que $c^1(x) = q - p$ ne l'est pas et que $i_!$ est injectif, ce que la page affirme sans le démontrer. Le second énoncé est celui de la \q{Conséquence} qui ouvre la page ; ce bloc est encadré et barré d'une longue oblique, alors que le \emph{N.B.} ne l'est pas. Le dernier membre de la formule de la \q{Conséquence} est écrit~$0$ là où la classe totale vaut~$1$ ; le \emph{N.B.} dit de même la classe de Chern \q{nulle}. La \q{Conséquence} s'ouvre sur \q{Soit donc $Y$ une hypersurface}, lecture de la même révision : la lettre est un $Y$, et le nom, qui commence par \q{hyp}, peut aussi être \q{hyperplan}, que l'article féminin fait moins probable. La page nomme aussi la classe $[\mathcal O_{Y \times \mathbf P^r}]$ là où le calcul porte sur $Y \times \{\text{point}\}$. Mathlib n'a ni le groupe $K$ des faisceaux cohérents ni les classes de Chern ; la bibliothèque Stacks d'AxiomMath a le premier, sans la formule du fibré projectif. On se reportera aux notes de Grothendieck (\lot{2}{1}{9}).\par}
{\small La non-nullité est démontrée dans le cas affine. Pour $A$ noethérien, $\mathfrak p$ premier minimal de $A$ et $I \subseteq \mathfrak p$, la classe $[A/I]$ est non nulle dans $K'_0(A)$ et dans $K'_0(\operatorname{Spec} A)$ : $[M] \mapsto \ell_{A_{\mathfrak p}}(M_{\mathfrak p})$ est un morphisme $K'_0(A) \to \mathbf Z$, $A_{\mathfrak p}$ étant artinien et la localisation exacte, et il est strictement positif sur $[A/I]$. En particulier $[\mathcal O_Y] \neq 0$ dans $K'_0(Y)$ pour $Y$ affine, réduit ou non. Voir \texttt{exists\_lengthAtPrimeHom} et \texttt{coherentKZero\_quotient\_ne\_zero} dans \href{\leanblobmain/AlgebraicGeometry/Folder2KCoherent.lean}{\texttt{Folder2KCoherent.\allowbreak{}lean}}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks} (étiquette 0FDH du Stacks Project). Cela ne donne pas la non-nullité de $i_!(\mathcal O_Y)$ dans $K(X \times \mathbf P^r)$ : cette classe est portée en codimension $r + 1$, où tout invariant local de ce type s'annule, et il y faudrait la formule $K(X \times \mathbf P^r) = K(X)[\xi]/(\xi^{r+1})$ et la non-nullité de $1 - [\mathcal O(-Y)]$ dans $K(X)$, qui ne sont pas formalisées.\par}

La page~21 pose une question sur deux anneaux attachés à un $\lambda$-anneau $K$ muni d'éléments \q{géométriques} (\lot{2}{2}{21}). L'anneau de Chern $CK$ est engendré par des symboles $c^i(x)$, soumis aux règles que vérifient les classes de Chern : formule de Whitney, produit, et $c^i(E) = 0$ au-delà du rang pour un élément géométrique $E$. L'anneau $GK$ est le gradué de $K$ pour la filtration $\gamma$. Une flèche $\varphi_K : CK \to GK$ envoie $c^i(x)$ sur la classe de $\gamma^i(x - \varepsilon(x))$. La page énonce que $\varphi_K$ est toujours surjective et que son noyau est un groupe de torsion, de sorte qu'elle devient bijective après tensorisation par $\mathbf Q$. Elle demande ensuite si $\varphi_K$ est toujours bijective, répond \q{Non}, et donne l'exemple de $K = K(\mathbf P^{n-1}) = \mathbf Z[L]/(L - 1)^n$, avec $L$ pour seul élément géométrique : la relation $(L-1)^n = 0$ n'impose à $CK$ que $(n-1)!\,\zeta^n = 0$ en degré~$n$, de sorte que \q{si $n - 1 > 1$, i.e.\ $n \geq 3$, $CK$ a de la torsion}, alors que $GK$ est sans torsion.

Dans cet exemple, $CK$ est engendré par $\zeta = c^1(L)$. On pose $\xi = 1 - L^{-1}$ ; comme $L$ est inversible, $\xi^n = 0$ équivaut à $(L - 1)^n = 0$. Avec $c(L^{-i}) = 1 - i\zeta$, la seule relation est $c(\xi^n) = 1$, c'est-à-dire l'annulation des composantes de degré $\geq 1$ de
\[
c(\xi^n) = \prod_{i=0}^{n} (1 - i\zeta)^{(-1)^i \binom ni} = 1 + (-1)^{n-1}(n-1)!\,\zeta^n + \cdots,
\]
le produit de la page~9 calculé plus haut. On prend donc $CK = \mathbf Z[\zeta]/I$, où $I$ est engendré par les $a_m \zeta^m$, $a_m$ le coefficient de $\zeta^m$ dans ce produit, et $GK = \mathbf Z[\zeta]/(\zeta^n)$. Les $a_m$ sont nuls pour $1 \leq m < n$, de sorte que $I \subset (\zeta^n)$ et que $\varphi_K$ est bien définie.

Pour $n = 3$, la relation de degré~$3$ est $2\zeta^3 = 0$. Pour que $CK$ ait de la torsion, il faut encore que $\zeta^3$ ne soit pas nul dans $CK$ ; la page l'affirme sans le montrer.

\noindent\emph{L'idée.} La seule relation que $CK$ connaisse en degré~$n$ est $(n-1)!\,\zeta^n = 0$, alors que $GK$ impose $\zeta^n = 0$ : pour $n \geq 3$, $\zeta^n$ est un élément de torsion que $\varphi_K$ envoie sur $0$. Pour voir qu'il n'est pas nul, il suffit d'un anneau où les relations de $CK$ valent et où $h^n \neq 0$, celui des polynômes tronqués à coefficients dans $\mathbf Z/(n-1)!$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 21, cas $n \geq 3$\piste{2-chern-ring-not-injective-pn}]
Pour $n \geq 3$, $\zeta^n$ est non nul dans $CK$ et $(n-1)!\,\zeta^n = 0$ ; $GK$ est sans torsion, et $\varphi_K$ est surjective sans être injective. Pour $n \leq 2$, $\varphi_K$ est bijective.
\end{theoreme}
\end{encadre}

\begin{proof}
L'idéal $I$ est engendré par des monômes $a_m\zeta^m$ avec $m \geq n$, et $a_n = \pm(n-1)!$, d'où $(n-1)!\,\zeta^n = 0$. Pour voir que $\zeta^n \neq 0$, on envoie $\zeta$ sur $h$ dans $T = (\mathbf Z/(n-1)!)[h]/(h^{n+1})$. Les relations y sont satisfaites : $a_m h^m = 0$ pour $m > n$ parce que $h^{n+1} = 0$, et $a_n h^n = 0$ parce que $(n-1)! = 0$ dans $T$. Or $h^n \neq 0$ dans $T$ dès que $(n-1)! > 1$, c'est-à-dire $n \geq 3$. Dans $GK$, si $k f$ est divisible par $\zeta^n$ avec $k \neq 0$, les coefficients de $f$ de degré $< n$ sont nuls. Pour $n \leq 2$, $a_n = \pm 1$, donc $\zeta^n \in I$ et $I = (\zeta^n)$.
\end{proof}

{\sloppy \noindent Voir \texttt{$\varphi$\_not\_injective}, \texttt{$\zeta$\_pow\_ne\_zero}, \texttt{factorial\_mul\_$\zeta$\_pow}, \texttt{GK\_torsionFree}, \texttt{$\varphi$\_bijective\_of\_le\_two} et \texttt{exists\_chern} dans \href{\leanblob/AlgebraicGeometry/Folder2.lean}{\texttt{Folder2.\allowbreak{}lean}}. L'anneau $T$ répond à la question que laissait la piste : il porte un homomorphisme de Chern avec $c(L) = 1 + h$, $c(\xi^n) = 1$, $h^n \neq 0$ et $(n-1)!\,h^n = 0$. Le cas $n \leq 2$ est de l'édition ; la page n'énonce que $n \geq 3$. L'exemple dépend aussi de la famille géométrique : si l'on déclare géométrique la classe $n - L^{-1}$, de rang $n - 1$, sa classe de Chern $(1 - \zeta)^{-1}$ force $\zeta^n = 0$, et $CK = GK$. La note en diagonale, où se lisent l'idéal, $P(n-1)$ et l'anneau $\mathbf Z[\xi]/\xi^n$, dit sans doute cela ; ce point n'est pas formalisé.\par}

Pour la question de la page~21, la fiche de la piste relève un travail publié. Mackall (2020) \cite{mackall2020} construit un anneau gradué universel pour les théories de classes de Chern dont la première classe est additive, et le relie au gradué de $K$ pour la filtration $\gamma$ par un théorème de type Grothendieck--Riemann--Roch. Dans sa remarque~4.3 (numérotation arXiv), il donne un exemple de non-injectivité en degré~$3$, pour une approximation finie du classifiant $BO^+(2n+1)$, en s'appuyant sur un théorème de Karpenko et Merkurjev. L'exemple de $K(\mathbf P^{n-1})$ avec $L$ pour seul élément géométrique n'y figure pas. L'énoncé encadré de la page~13 n'a pas encore été confronté à la littérature : sa fiche ne relève aucune source, et l'édition n'en cite pas.

\rubrique{La preuve en Lean} Lean ne vérifie pas que la présentation de $CK$ par $\zeta$ et la seule relation $c(\xi^n) = 1$ découle des relations générales de la page~28 : c'est la réduction que fait la page, reprise par l'édition. Les $\lambda$-anneaux et la filtration $\gamma$ ne sont pas construits. L'image directe $i_!$ et la formule de la page~11 qui donne $c(i_!x)$ ne sont pas formalisées non plus : Lean part du modèle de scindage que suit la lecture.
\section[IHÉS SGA\,6 2/3 : le groupe $K$ d'une catégorie triangulée, la formule d'Euler]{IHÉS SGA\,6 2/3 : le groupe $K$ d'une catégorie triangulée, et la formule d'Euler\protect\verifie[\leanblobmain]{CategoryTheory/IhesSGA6_2_3}}\label{sec:ihes-sga6-2-3}

\rubrique{Le feuillet} Comme la section~\ref{sec:ihes-sga6-1-5}, cette section porte sur une pièce du fonds Grothendieck--Illusie de l'IHÉS, \texttt{FG\_IL\_5\_SGA6\_2\_3} (\href{https://repo-archives.ihes.fr/FONDS_GROTHENDIECK_ILLUSIE/}{vue~1}). Ce sont des notes manuscrites de quinze vues, intitulées \q{Groupes $K$}, qui portent en haut de la première \q{(Pour Illusie)} ; le catalogue de l'IHÉS les date \q{1965 ?}. Elles esquissent un exposé sur les groupes $K$ : le groupe d'une catégorie triangulée, sa comparaison avec celui d'une catégorie abélienne, puis une généralisation. Aucune lecture modernisée n'en a été faite : les énoncés ci-dessous sont lus sur la transcription des vues~1 à~3.

\rubrique{Conventions} \emph{L'idée.} On cherche à mesurer les objets d'une catégorie par des nombres, ou des éléments d'un groupe abélien, de façon additive. Pour les espaces vectoriels de dimension finie, la dimension vérifie $\dim V = \dim V' + \dim V''$ pour toute suite exacte $0 \to V' \to V \to V'' \to 0$. Une \emph{fonction additive} sur une catégorie abélienne est une fonction $\chi$ des objets qui vérifie la même règle, et le groupe $K$ est le réceptacle universel de ces fonctions : le groupe abélien libre sur les objets, divisé par les relations $[V] = [V'] + [V'']$. Dans une catégorie triangulée, comme la catégorie dérivée, les \emph{triangles distingués} $X \to Y \to Z \to X[1]$ jouent le rôle des suites exactes courtes ; une suite exacte courte de complexes donne un tel triangle. Les notes posent donc : $K(\mathcal C)$ est le quotient du groupe abélien libre sur les objets de $\mathcal C$ par le sous-groupe engendré par les $[Y] - [X] - [Z]$, un pour chaque triangle distingué, et $\mathrm{cl}(X)$ est l'image de $X$ (vue~1).

Il faut rappeler ce qu'on demande aux triangles. Une catégorie \emph{prétriangulée} est une catégorie additive munie d'un foncteur de translation $X \mapsto X[1]$, inversible, et d'une classe de triangles $X \to Y \to Z \to X[1]$, dits distingués, telle que : un triangle isomorphe à un triangle distingué est distingué ; pour tout $X$, le triangle $X \xrightarrow{\mathrm{id}} X \to 0 \to X[1]$ est distingué ; tout morphisme $X \to Y$ se complète en un triangle distingué ; $X \to Y \to Z \to X[1]$ est distingué si et seulement si sa rotation $Y \to Z \to X[1] \to Y[1]$ l'est (au signe près) ; enfin un carré commutatif entre deux triangles distingués se complète en un morphisme de triangles. Une catégorie triangulée vérifie de plus l'axiome de l'octaèdre, qui ne sert pas ici.

\rubrique{Énoncés} \emph{L'idée.} Chaque égalité se lit sur un triangle distingué bien choisi : la rotation de $X \to X \to 0 \to X[1]$ donne $\mathrm{cl}(X[1]) = -\mathrm{cl}(X)$, et le triangle scindé donne la somme directe. La translation fournit ainsi des opposés parmi les objets eux-mêmes, et toute différence de classes devient la classe d'une seule somme directe.

\begin{encadre}
\begin{enonce}[Notes, vues 1 et 2\pisteresolue{FG_IL_5_SGA6_2_3-K0-triangulated-basics}]
Soit $\mathcal C$ une catégorie triangulée. Dans $K(\mathcal C)$ :
\begin{itemize}
\item $\mathrm{cl}(0) = 0$, et $\mathrm{cl}(X) = \mathrm{cl}(X')$ si $X \simeq X'$ ;
\item $\mathrm{cl}(X[n]) = (-1)^n\,\mathrm{cl}(X)$ pour tout $n \in \mathbf Z$, en particulier $\mathrm{cl}(X[1]) = -\mathrm{cl}(X)$ ;
\item $\mathrm{cl}(X \oplus Y) = \mathrm{cl}(X) + \mathrm{cl}(Y)$ ;
\item (proposition de la vue~2) tout élément de $K(\mathcal C)$ s'écrit $\mathrm{cl}(X)$ pour un objet $X$ ;
\item (fonctorialité) un foncteur exact $\varphi : \mathcal C \to \mathcal C'$ induit un homomorphisme $K(\varphi)$ tel que $K(\varphi)(\mathrm{cl}\,X) = \mathrm{cl}\,\varphi(X)$, et deux foncteurs isomorphes induisent le même.
\end{itemize}
\end{enonce}
\end{encadre}

\noindent Les notes écrivent ces propriétés pour une fonction additive $\chi$ quelconque, en partie dans une accolade ajoutée d'une encre plus foncée en marge de la vue~1 ; la propriété universelle de $K(\mathcal C)$ les transporte à $\mathrm{cl}$, et réciproquement.

\begin{proof}
Chaque égalité vient d'un triangle bien choisi. Le triangle $0 \to 0 \to 0 \to 0$ donne $\mathrm{cl}(0) = \mathrm{cl}(0) + \mathrm{cl}(0)$, d'où $\mathrm{cl}(0) = 0$. Pour un isomorphisme $e : X \to Y$, le triangle $X \xrightarrow{e} Y \to 0 \to X[1]$ est isomorphe à $X \xrightarrow{\mathrm{id}} X \to 0 \to X[1]$, donc distingué, et donne $\mathrm{cl}(Y) = \mathrm{cl}(X) + \mathrm{cl}(0)$. La rotation de $X \to X \to 0 \to X[1]$ est le triangle $X \to 0 \to X[1] \to X[1]$, qui donne $\mathrm{cl}(0) = \mathrm{cl}(X) + \mathrm{cl}(X[1])$, soit $\mathrm{cl}(X[1]) = -\mathrm{cl}(X)$. Comme $X[n+1] \simeq X[n][1]$, une récurrence sur $n$, vers le haut et vers le bas, donne $\mathrm{cl}(X[n]) = (-1)^n\,\mathrm{cl}(X)$. Le triangle scindé $X \to X \oplus Y \to Y \xrightarrow{0} X[1]$ est distingué, et donne la somme directe.

Pour la surjectivité, un élément de $K(\mathcal C)$ est une combinaison $\sum_i \mathrm{cl}(X_i) - \sum_j \mathrm{cl}(Y_j)$. Puisque $-\mathrm{cl}(Y) = \mathrm{cl}(Y[1])$, c'est une somme de classes, donc la classe d'une somme directe :
\[
  \sum_i \mathrm{cl}(X_i) - \sum_j \mathrm{cl}(Y_j) = \mathrm{cl}\Bigl(\bigoplus_i X_i \oplus \bigoplus_j Y_j[1]\Bigr).
\]
En particulier $\mathrm{cl}(X) - \mathrm{cl}(Y) = \mathrm{cl}(X \oplus Y[1])$. Enfin, un foncteur exact envoie triangles distingués sur triangles distingués, donc $X \mapsto \mathrm{cl}\,\varphi(X)$ est additive et passe au quotient ; si $\varphi \simeq \varphi'$, les objets $\varphi(X)$ et $\varphi'(X)$ sont isomorphes et ont la même classe.
\end{proof}

\begin{remarque}
La translation fait la différence avec les catégories abéliennes. À la vue~4, les notes doutent que tout élément du $K$ d'une catégorie abélienne soit une classe $\mathrm{cl}(X)$, et n'affirment que la forme $\mathrm{cl}(X) - \mathrm{cl}(Y)$, celle de la proposition~3\,a) de la rédaction Bourbaki n\textsuperscript{o}\,596 (document \texttt{bourbaki-lean.pdf}). Dans une catégorie triangulée, l'objet $Y[1]$ joue le rôle de $-Y$. Pour les espaces vectoriels gradués de dimension finie, où $X[1]$ décale les degrés, la caractéristique d'Euler $\sum_i (-1)^i \dim X^i$ change de signe par translation, ce qui est l'égalité $\chi(X[1]) = -\chi(X)$.
\end{remarque}

\emph{Le critère des deux triangles.} Un corollaire de la vue~2 dit que $\mathrm{cl}(X) = \mathrm{cl}(X')$ si et seulement s'il existe deux triangles distingués $A \to B \to C \to A[1]$ et $A' \to B' \to C' \to A'[1]$ tels que
\[
  X \oplus B \oplus A[1] \oplus C[1] \;\simeq\; X' \oplus B' \oplus A'[1] \oplus C'[1].
\]
Le sens \q{si} est un calcul : la classe de $B \oplus A[1] \oplus C[1]$ est $\mathrm{cl}(B) - \mathrm{cl}(A) - \mathrm{cl}(C) = 0$. Il est démontré. Le sens \q{seulement si} est le lemme~2.4 de Thomason \cite{thomason1997}. Les notes le déduisent d'une description de $K(\mathcal C)$ comme quotient du monoïde des classes d'isomorphie d'objets par le sous-monoïde des $B \oplus A[1] \oplus C[1]$ ; ce sens n'est pas formalisé.

\emph{La formule d'Euler.} À la vue~3, pour une fonction additive $\chi$ sur une catégorie abélienne, la cinquième propriété d'une liste est
\[
  \sum_i (-1)^i \chi(X^i) = \sum_i (-1)^i \chi\bigl(H^i(X^\bullet)\bigr)
\]
pour un complexe $X^\bullet$ fini. La même égalité est en marge de la vue~2 de la pièce voisine \texttt{FG\_IL\_5\_SGA6\_2\_1}, pour la somme alternée des classes. Elle dit que la caractéristique d'Euler d'un complexe ne dépend que de sa cohomologie. En particulier, un complexe exact a une somme alternée nulle : pour $0 \to K \to K^2 \to K \to 0$ exacte, $1 - 2 + 1 = 0$. On la démontre ici pour la dimension.

\noindent\emph{L'idée.} Le théorème du rang coupe chaque $V^i$ en cycles et bords, $\dim V^i = \dim \ker d^i + \dim \operatorname{im} d^i$, tandis que $\dim H^i = \dim \ker d^i - \dim \operatorname{im} d^{i-1}$. La différence des deux sommes alternées ne garde que les dimensions des bords, qui y paraissent chacune deux fois avec des signes opposés et se compensent.

\begin{encadre}
\begin{enonce}[Notes, vue~3, propriété~5, pour $\chi = \dim$]
Soit $V^0 \xrightarrow{d^0} V^1 \xrightarrow{d^1} \cdots \xrightarrow{d^{n-1}} V^n \to 0$ un complexe d'espaces vectoriels de dimension finie sur un corps, éventuellement gauche ($d^{i+1} \circ d^i = 0$). Avec $H^i = \ker d^i / \operatorname{im} d^{i-1}$,
\[
  \sum_{i=0}^{n} (-1)^i \dim V^i = \sum_{i=0}^{n} (-1)^i \dim H^i .
\]
\end{enonce}
\end{encadre}

\begin{proof}
Notons $z_i = \dim \ker d^i$ et $b_i = \dim \operatorname{im} d^{i-1}$, avec $b_0 = 0$, et $b_{n+1} = 0$ puisque $d^n = 0$. Le théorème du rang donne $\dim V^i = z_i + b_{i+1}$, et $\operatorname{im} d^{i-1} \subset \ker d^i$ donne $\dim H^i = z_i - b_i$. La différence des deux membres est donc $\sum_{i=0}^n (-1)^i (b_{i+1} + b_i)$, une somme télescopique : les termes $b_1, \dots, b_n$ s'y annulent deux à deux, et il reste $b_0 + (-1)^n b_{n+1} = 0$.
\end{proof}

\emph{Le quotient de Verdier.} La vue~3 énonce encore, avec la mention \q{à vérifier}, que pour une sous-catégorie triangulée \emph{épaisse} $\mathcal D$ d'une catégorie triangulée $\mathcal C$ la suite $K(\mathcal D) \to K(\mathcal C) \to K(\mathcal C/\mathcal D) \to 0$ est exacte. Le quotient $\mathcal C/\mathcal D$ est la localisation de Verdier : on inverse les morphismes dont le cône est dans $\mathcal D$ ; épaisse veut dire ici stable par facteurs directs.

\noindent\emph{L'idée.} Le foncteur $L$ annule $\mathcal D$, d'où la nullité de la composée, et tout objet du quotient est un $L(X)$, d'où la surjectivité. Pour l'exactitude au milieu, on construit l'inverse $\mathrm{cl}(L X) \mapsto [X]$ modulo l'image de $K(\mathcal D)$ : un isomorphisme de $\mathcal C/\mathcal D$ est fait de morphismes à cône dans $\mathcal D$, qui ne changent la classe que d'un élément de cette image, et l'épaisseur garantit que $L X \simeq 0$ seulement si $X \in \mathcal D$.

\begin{encadre}
\begin{enonce}[Notes, vue~3\pisteresolue{FG_IL_5_SGA6_2_3-verdier-quotient-K0}]\verifie[\leanblobmain]{CategoryTheory/IhesSGA6_2_3Verdier}
Soient $\mathcal C$ une catégorie triangulée, $\mathcal D$ une sous-catégorie triangulée stable par facteurs directs, et $L : \mathcal C \to \mathcal C/\mathcal D$ le foncteur de localisation. Alors $K(L)$ est surjectif, $K(\mathcal D) \to K(\mathcal C) \to K(\mathcal C/\mathcal D)$ est nul, et le noyau de $K(L)$ est exactement l'image de $K(\mathcal D)$.
\end{enonce}
\end{encadre}

\begin{proof}
La surjectivité vient de ce que tout objet de $\mathcal C/\mathcal D$ est un $L(X)$, et de la proposition de la vue~2. La composée est nulle parce que $L$ annule les objets de $\mathcal D$. Pour le milieu, on construit l'inverse : un homomorphisme $K(\mathcal C/\mathcal D) \to K(\mathcal C)/\operatorname{im} K(\mathcal D)$ qui envoie $\mathrm{cl}(L X)$ sur la classe de $X$. Il faut voir qu'il est bien défini. D'abord, $L X \simeq 0$ si et seulement si $X \in \mathcal D$ : le morphisme nul $X \to 0$ a pour cône $X[1]$, et c'est là que sert l'épaisseur, car un morphisme nul inversé par $L$ a un cône $Y \oplus X[1]$ dans $\mathcal D$, dont $X[1]$ est un facteur direct. Ensuite, un isomorphisme de $\mathcal C/\mathcal D$ est un toit $X \to Y' \leftarrow Y$ de deux morphismes à cône dans $\mathcal D$, et chacun ne change la classe que d'un élément de l'image de $K(\mathcal D)$. Enfin, les triangles distingués de $\mathcal C/\mathcal D$ sont, à isomorphisme près, les images de triangles de $\mathcal C$. L'inverse existe donc, et le noyau de $K(L)$ est l'image de $K(\mathcal D)$.
\end{proof}

\noindent L'épaisseur ne sert pas seulement à nommer le quotient : sans elle, l'exactitude au milieu est fausse. Dans $D^b(k)$, les complexes de caractéristique d'Euler paire forment une sous-catégorie triangulée $\mathcal D$, non épaisse puisque $k \oplus k$ y est et pas $k$ ; son épaissie est $D^b(k)$ tout entière, de sorte que $\mathcal C/\mathcal D = 0$, alors que l'image de $K(\mathcal D)$ dans $K(D^b(k)) = \mathbf Z$ est $2\mathbf Z$ (Thomason \cite{thomason1997}, théorème~2.1, qui classe les sous-catégories triangulées denses par les sous-groupes de $K$). La surjectivité et la nullité de la composée valent pour toute sous-catégorie triangulée.

\begin{enonce}[N\textsuperscript{o}\,2, le groupe $K$ d'une catégorie abélienne et de sa catégorie dérivée\pisteresolue{FG_IL_5_SGA6_2_3-K-abelian-equals-K-Db}]\verifie[\leanblobmain]{CategoryTheory/IhesSGA6_2_3Db}
Soit $\mathcal A$ une catégorie abélienne. Il existe un unique homomorphisme $K(\mathcal A) \to K(D^b(\mathcal A))$ qui envoie $[X]$ sur la classe du complexe $X$ placé en degré~$0$, et c'est un isomorphisme. En particulier tout élément de $K(\mathcal A)$ est l'image de la classe d'un seul objet de $D^b(\mathcal A)$.
\end{enonce}

\noindent Ici $K(\mathcal A)$ est le groupe abélien libre sur les objets modulo $[X_2] = [X_1] + [X_3]$ pour chaque suite exacte courte (Stacks, étiquette 02MU). Le groupe $K(D^b(\mathcal A))$ de l'édition est, par définition, celui de l'étiquette 0FCN, et le théorème est 0FCP de la bibliothèque d'AxiomMath \cite{axiomstacks} : l'inverse est la caractéristique d'Euler $\sum (-1)^i [H^i(X)]$. La dernière assertion est la forme triangulée de la propriété que la vue~4 met en doute pour une catégorie abélienne, où seules les différences $\mathrm{cl}\,X - \mathrm{cl}\,Y$ sont affirmées. Voir \texttt{exists\_addEquiv}, \texttt{addEquiv\_unique} et \texttt{exists\_cl\_eq} dans \href{\leanblobmain/CategoryTheory/IhesSGA6_2_3Db.lean}{\texttt{IhesSGA6\_2\_3Db.\allowbreak{}lean}}.

\begin{enonce}[Vue~3, la formule d'Euler pour une fonction additive quelconque]\verifie[\leanblobmain]{CategoryTheory/IhesSGA6_2_3Euler}
Soient $\mathcal A$ une catégorie abélienne, $G$ un groupe abélien et $\chi$ une fonction des objets de $\mathcal A$ dans $G$, additive sur les suites exactes courtes. Pour un complexe $X^\bullet$ nul hors de $[a, b]$,
\[\sum_{a \leq i \leq b} (-1)^i \chi(X^i) = \sum_{a \leq i \leq b} (-1)^i \chi\bigl(H^i(X^\bullet)\bigr),\]
et la somme de gauche est nulle si $X^\bullet$ est exact.
\end{enonce}

\begin{proof}
On démontre l'identité une fois dans $K(\mathcal A)$, par laquelle $\chi$ se factorise. Avec $Z^i$ les cycles et $B^i$ les bords, les suites exactes $0 \to Z^i \to X^i \to B^{i+1} \to 0$ et $0 \to B^i \to Z^i \to H^i \to 0$ donnent $[X^i] = [B^i] + [H^i] + [B^{i+1}]$. La somme alternée des classes de bords est télescopique, et ses deux termes extrêmes sont nuls parce que $X^\bullet$ l'est hors de $[a, b]$.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{sum\_negOnePow\_mk\_X\_eq} et \texttt{sum\_negOnePow\_eq\_sum\_negOnePow\_homology} dans \href{\leanblobmain/CategoryTheory/IhesSGA6_2_3Euler.lean}{\texttt{IhesSGA6\_2\_3Euler.\allowbreak{}lean}}. Le cas $\chi = \dim$, démontré plus haut, en est un cas particulier.\par\endgroup

\rubrique{La preuve en Lean} La catégorie est prétriangulée au sens de mathlib (\texttt{Pretriangulated C}), qui n'a pas de groupe $K_0$ de catégorie triangulée ; l'axiome de l'octaèdre n'est pas supposé. Le groupe est \texttt{K₀ C}, quotient de \texttt{FreeAbelianGroup C} par le sous-groupe \texttt{relations C} qu'engendrent les relations des triangles distingués : c'est la forme que l'édition donne au $\mathbf Z^{(\mathrm{Ob}\,\mathcal C)}$ des notes. La relation d'un triangle est \texttt{cl\_obj₂}, la propriété universelle \texttt{lift}, \texttt{lift\_cl} et \texttt{hom\_ext}. Les énoncés encadrés sont \texttt{cl\_zero}, \texttt{cl\_eq\_of\_iso}, \texttt{cl\_shift\_one}, \texttt{cl\_shift}, \texttt{cl\_biprod}, \texttt{cl\_sub}, \texttt{cl\_surjective}, et, pour la fonctorialité, \texttt{map}, \texttt{map\_cl} et \texttt{map\_eq\_of\_iso}. Le sens \q{si} du critère des deux triangles est \texttt{cl\_eq\_of\_iso\_biprod}. La formule d'Euler est \texttt{sum\_finrank\_eq\_sum\_finrank\_cohomology} : le complexe est une famille $(V^i)_{i \in \mathbf N}$ d'espaces de dimension finie sur un anneau à division, avec $d^n = 0$, et la cohomologie \texttt{cohomology d i} est le quotient de $\ker d^i$ par l'image de $d^{i-1}$, vue dans $\ker d^i$. La somme télescopique est \texttt{sum\_alternating\_telescope}. Les noms sont ceux de \href{\leanblobmain/CategoryTheory/IhesSGA6_2_3.lean}{\texttt{IhesSGA6\_2\_3.\allowbreak{}lean}}. Le quotient de Verdier est dans \href{\leanblobmain/CategoryTheory/IhesSGA6_2_3Verdier.lean}{\texttt{IhesSGA6\_2\_3Verdier.\allowbreak{}lean}}, qui suppose $\mathcal C$ triangulée (l'octaèdre sert, à travers le calcul de fractions de mathlib pour les morphismes à cône dans $\mathcal D$) et vaut pour tout foncteur de localisation triangulé, le quotient \texttt{P.trW.Localization} de mathlib compris : la surjectivité est \texttt{map\_surjective}, la nullité de la composée \texttt{map\_comp\_map\_ι}, et l'exactitude au milieu \texttt{ker\_map\_eq\_range}, \texttt{exact} et \texttt{exact\_localization}, à partir de l'inverse \texttt{descQuotient}, de \texttt{isZero\_map\_iff} et de \texttt{cl\_sub\_cl\_mem\_range\_of\_iso}.

\rubrique{Non démontré ici} Le sens \q{seulement si} du critère des deux triangles, et la description de $K(\mathcal C)$ par le monoïde des classes d'isomorphie ; le fait qu'une équivalence induise un isomorphisme ; le contre-exemple de Thomason sans l'hypothèse d'épaisseur.
\section[IHÉS SGA\,6 2/5 : une sous-catégorie abélienne pleine et le groupe $\mathrm{Ext}^1$]{IHÉS SGA\,6 2/5 : une sous-catégorie abélienne pleine dont le groupe $\mathrm{Ext}^1$ diffère\protect\verifie[\leanblobmain]{CategoryTheory/IhesSGA6_2_5}}\label{sec:ihes-sga6-2-5}

\rubrique{Le feuillet} Comme la section~\ref{sec:ihes-sga6-2-3}, cette section porte sur une pièce du fonds Grothendieck--Illusie de l'IHÉS, \texttt{FG\_IL\_5\_SGA6\_2\_5} (\href{https://repo-archives.ihes.fr/FONDS_GROTHENDIECK_ILLUSIE/}{vue~1}). C'est une page isolée de notes manuscrites, que le catalogue de l'IHÉS range parmi les pièces de SGA~6 ; il la dit porter sur \q{un lemme de prolongement ?} et la date \q{1965 ?}. Aucune lecture modernisée n'en a été faite. L'énoncé discuté ici est celui que la fiche de l'onglet Findings lit, écrit au crayon, sur la transcription : une sous-catégorie abélienne pleine donnerait un foncteur pleinement fidèle entre catégories dérivées. Les mots lus \q{s.-cat. ab.} y sont incertains.

\rubrique{Contexte} \emph{L'idée.} Soient $\mathcal A$ une catégorie abélienne et $\mathcal B \subset \mathcal A$ une sous-catégorie pleine, abélienne, d'inclusion exacte. L'inclusion induit un foncteur $D^b(\mathcal B) \to D^b(\mathcal A)$, et les groupes de morphismes de ces catégories contiennent les groupes $\mathrm{Ext}$ : $\mathrm{Hom}_{D(\mathcal B)}(X, Y[n]) = \mathrm{Ext}^n_{\mathcal B}(X, Y)$, et de même pour $\mathcal A$. Pour que le foncteur soit pleinement fidèle, il faut donc que les applications $\mathrm{Ext}^n_{\mathcal B}(X, Y) \to \mathrm{Ext}^n_{\mathcal A}(X, Y)$ soient bijectives. En degré~$0$, c'est la plénitude. En degré~$1$, il faut que toute extension $0 \to Y \to E \to X \to 0$ dans $\mathcal A$, d'extrémités dans $\mathcal B$, soit équivalente à une extension dans $\mathcal B$, et la plénitude ne le donne pas : le terme du milieu peut sortir de $\mathcal B$. Le critère du Stacks Project (étiquette \href{https://stacks.math.columbia.edu/tag/0FCL}{0FCL} \cite{stacks}) demande une condition de relèvement de ce genre.

L'exemple type est celui des groupes abéliens tués par un nombre premier~$p$, c'est-à-dire des $\mathbb F_p$-espaces vectoriels, dans la catégorie des groupes abéliens. Toute suite exacte d'espaces vectoriels est scindée, alors que $0 \to \mathbf Z/p \to \mathbf Z/p^2 \to \mathbf Z/p \to 0$ ne l'est pas, et son terme du milieu n'est pas tué par~$p$.

\rubrique{Énoncés}
\begin{encadre}
\begin{contrexemple}[Page isolée, vue~1, l'énoncé tel qu'il est lu, pour les $\mathbb F_p$-espaces vectoriels]\label{thm:ihes-sga6-2-5}
Soient $p$ un nombre premier et $F : \mathrm{Mod}(\mathbb F_p) \to \mathrm{Mod}(\mathbf Z)$ la restriction des scalaires le long de $\mathbf Z \to \mathbb F_p$, qui identifie les $\mathbb F_p$-espaces vectoriels aux groupes abéliens tués par~$p$. Le foncteur $F$ est plein, fidèle et exact. Pourtant $\mathrm{Ext}^1_{\mathbb F_p}(\mathbb F_p, \mathbb F_p) = 0$, tandis que $\mathrm{Ext}^1_{\mathbf Z}(\mathbf Z/p, \mathbf Z/p) \neq 0$ : l'application $\mathrm{Ext}^1(\mathbb F_p, \mathbb F_p) \to \mathrm{Ext}^1(F\mathbb F_p, F\mathbb F_p)$ induite par $F$ n'est pas surjective, et $F$ n'induit pas un foncteur pleinement fidèle entre catégories dérivées.
\end{contrexemple}
\end{encadre}

\begin{proof}
Une application additive $g$ entre $\mathbb F_p$-espaces vectoriels est $\mathbb F_p$-linéaire, puisque tout scalaire est l'image d'un entier $k$ et que $g(kx) = k\,g(x)$ : $F$ est plein. Sur un corps, tout espace vectoriel est libre, donc projectif, et tous les $\mathrm{Ext}^n$, $n \geq 1$, sont nuls. Dans les groupes abéliens, soient $r : \mathbf Z \to \mathbf Z/p$ la réduction et $\delta : \mathrm{Hom}(\mathbf Z, \mathbf Z/p) \to \mathrm{Ext}^1(\mathbf Z/p, \mathbf Z/p)$ l'application de connexion de la suite exacte $0 \to \mathbf Z \xrightarrow{p} \mathbf Z \xrightarrow{r} \mathbf Z/p \to 0$. Si $\delta(r)$ était nulle, la suite exacte longue des $\mathrm{Ext}(-, \mathbf Z/p)$ donnerait $h : \mathbf Z \to \mathbf Z/p$ avec $h(pn) = r(n)$ pour tout~$n$ ; pour $n = 1$, on aurait $1 = h(p) = p\,h(1) = 0$ dans $\mathbf Z/p$. La classe $\delta(r)$ est donc non nulle, et elle n'a pas d'antécédent dans $\mathrm{Ext}^1(\mathbb F_p, \mathbb F_p) = 0$.
\end{proof}

\noindent La classe $\delta(r)$ est, au signe près, celle de l'extension $0 \to \mathbf Z/p \to \mathbf Z/p^2 \to \mathbf Z/p \to 0$, poussée de la suite exacte de la preuve le long de~$r$ ; cette identification n'est pas formalisée.

\begin{remarque}
La fiche lit l'énoncé pour les $\mathbb F_p$-espaces vectoriels de dimension finie. La preuve prend tous les $\mathbb F_p$-espaces vectoriels, la catégorie de modules dont mathlib a les $\mathrm{Ext}$. Les deux $\mathrm{Ext}^1$ comparés portent sur $\mathbb F_p$, de dimension~$1$, et leur annulation a la même raison dans les deux sous-catégories : tous leurs objets y sont projectifs. Seule la version pour tous les espaces vectoriels est vérifiée. Si les mots incertains recouvrent une hypothèse plus forte, comme la condition de relèvement de l'étiquette 0FCL, l'énoncé de la page est juste, et la fiche de la piste réfutée est à reprendre.
\end{remarque}

\rubrique{La preuve en Lean} La sous-catégorie est \texttt{ModuleCat (ZMod p)}, la catégorie ambiante celle des modules sur $\mathbf Z$, et $F$ est \texttt{ModuleCat.restrictScalars} le long de \texttt{Int.castRingHom (ZMod p)}. Les $\mathrm{Ext}$ sont ceux de mathlib (\texttt{Abelian.Ext}), et l'application induite par $F$ est \texttt{mapExtAddHom}. La plénitude est \texttt{full\_restrictScalars} ; la fidélité, l'additivité et l'exactitude sont des instances de mathlib. L'annulation est \texttt{ext\_succ\_eq\_zero} et \texttt{ext\_one\_subsingleton}. La suite exacte $0 \to \mathbf Z \to \mathbf Z \to \mathbf Z/p \to 0$ est \texttt{ses}, avec \texttt{ses\_shortExact}, et la réduction \texttt{red} ; la non-nullité de $\delta(r)$ est \texttt{extClass\_comp\_red\_ne\_zero} et \texttt{ext\_one\_nontrivial}, la non-surjectivité \texttt{not\_surjective\_mapExt\_one}. Les noms sont ceux de \href{\leanblobmain/CategoryTheory/IhesSGA6_2_5.lean}{\texttt{IhesSGA6\_2\_5.\allowbreak{}lean}}.

\rubrique{Non démontré ici} Le foncteur entre catégories dérivées en tant que tel : la conclusion est vérifiée sur $\mathrm{Ext}^1$, par $\mathrm{Hom}_D(X, Y[1]) = \mathrm{Ext}^1(X, Y)$ ; l'identification de la classe non nulle à celle de $\mathbf Z/p^2$ ; la sous-catégorie des espaces de dimension finie elle-même ; la lecture où les mots incertains recouvrent la condition de relèvement de l'étiquette 0FCL.
\section[Cote 153 : polynômes à valeurs entières, co-opérations, analyseurs]{Cote 153 : polynômes à valeurs entières, co-opérations, analyseurs\protect\verifie{RingTheory/Folder153}}\label{sec:153}

\rubrique{Le feuillet} La cote 153, \emph{Analyseurs : notes manuscrites (s.d.)}, dix pages que l'inventaire date \q{[à partir de 1982]}, cherche la structure abstraite d'un anneau d'opérations muni d'une composition, aujourd'hui appelée pléthorie, notion étudiée par Tall et Wraith en 1970 \cite{tallwraith1970} et nommée ainsi par Borger et Wieland en 2005 \cite{borgerwieland2005}. Elle y arrive par les polynômes à valeurs entières. La page~3 fixe une inclusion d'anneaux commutatifs $k_0 \subset K_0$ et l'anneau $\Omega = \{F \in K_0[T] \mid F(\lambda) \in k_0 \ \forall \lambda \in k_0\}$. Les co-opérations $F(x + y) = \sum_i G_i(x) H_i(y)$ et $F(xy) = \sum_\alpha J_\alpha(x) K_\alpha(y)$ doivent être des éléments \q{bien déterminés} de $\Omega \otimes_{k_0} \Omega$. Pour cela, la page énonce un lemme, le mot \q{Lemme} étant lu sans certitude : le sous-ensemble des $F \in K_0[T] \otimes_{k_0} M$ tels que $F(x) \in M$ pour tout $x \in k_0$ \q{s'identifie à $\Omega \otimes_{k_0} M$} (\lot{153}{1}{3}). La page écrit l'ensemble ambiant $K_0[T] \otimes_{K_0} M_{K_0}$, d'après la révision du 27~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; si $M_{K_0}$ désigne $M \otimes_{k_0} K_0$, c'est le même module que $K_0[T] \otimes_{k_0} M$. La lecture précise : coordonnée par coordonnée dans une base de $M$.

La page~2 écrit les polynômes binomiaux $F_n = \binom{T}{n} \in \mathbf Q[T]$, affirme que $\bigoplus_n \mathbf Z F_n$ est une $\mathbf Z$-algèbre, et écrit la co-addition sous la forme générale $F_m(P + Q) = \sum \gamma^m_{ij} F_i(P) F_j(Q)$ ; la co-multiplication reste inachevée (\lot{153}{1}{2}). La page~5 définit l'analyseur, puis les constantes, et écrit sans justification $\Omega = \Omega_0 \oplus \Omega^0$ (\lot{153}{1}{5}). Les exemples $\mathrm{Appl}(A, A)$, $k[T]$ et $k[[T]]^+$ sont à la page~7, avec l'application $\Omega \to \mathrm{Appl}(\Omega_0, \Omega_0) = \Omega_{\Omega_0}$, avec le souhait \q{On est content quand $\Omega \to \Omega_{\Omega_0}$ est injectif !}, le mot \q{quand} étant lu avec doute (\lot{153}{1}{7}). La page~9 donne l'exemple relatif et l'analyseur binomial de $\mathbf Z \subset \mathbf Q$ (\lot{153}{1}{9}).

\rubrique{Conventions}

\begin{definition}
Soit $K_0$ une $k_0$-algèbre commutative ; on note $\iota : k_0 \to K_0$ le morphisme structural. On pose $\Omega = \{F \in K_0[T] \mid F(\iota(\lambda)) \in \iota(k_0) \ \forall \lambda \in k_0\}$ ; c'est une sous-$k_0$-algèbre de $K_0[T]$, les valeurs d'une somme et d'un produit étant la somme et le produit des valeurs, et un polynôme constant $\iota(c)$ y appartenant. Pour un $k_0$-module $M$, $x \in k_0$ et $F \in K_0[T] \otimes_{k_0} M$, on note $F(x) \in K_0 \otimes_{k_0} M$ l'image de $F$ par $\mathrm{ev}_x \otimes \mathrm{id}_M$, où $\mathrm{ev}_x : K_0[T] \to K_0$ est l'évaluation en $\iota(x)$, et l'on dit que $F(x) \in M$ lorsque $F(x)$ est dans l'image de $M \to K_0 \otimes_{k_0} M$, $m \mapsto 1 \otimes m$. On note $\Omega_M$ l'ensemble des $F$ tels que $F(x) \in M$ pour tout $x \in k_0$. Enfin \q{$\Omega_M$ s'identifie à $\Omega \otimes_{k_0} M$} est lu : l'application canonique $\Omega \otimes_{k_0} M \to K_0[T] \otimes_{k_0} M$ est injective, et son image est $\Omega_M$.
\end{definition}

\rubrique{Énoncés}

\begin{enonce}[Lemme, page 3]
Soit $M$ un $k_0$-module libre, de base $(e_i)_{i \in I}$, et écrivons tout $F \in K_0[T] \otimes_{k_0} M$ sous la forme $\sum_i F_i \otimes e_i$, les $F_i \in K_0[T]$ étant presque tous nuls.
\begin{enumerate}
\item $F \in \Omega_M$ si et seulement si $F_i \in \Omega$ pour tout $i$.
\item L'application canonique $\Omega \otimes_{k_0} M \to K_0[T] \otimes_{k_0} M$ est injective.
\item Son image est exactement $\Omega_M$.
\end{enumerate}
\end{enonce}

Dans la suite, $N$ et $P$ désignent des $k_0$-modules et $f : N \to P$ une application $k_0$-linéaire. La base $(e_i)$ donne, pour tout $N$, un isomorphisme $c_N : N \otimes_{k_0} M \to N^{(I)}$ sur les familles presque nulles d'éléments de $N$, qui envoie $n \otimes m$ sur $(m_i\, n)_i$, où les $m_i$ sont les coordonnées de $m$ ; c'est l'isomorphisme $N \otimes_{k_0} k_0^{(I)} \simeq N^{(I)}$. On appelle $c_N(t)_i$ la $i$-ième coordonnée de $t$.

\begin{lemme}\label{lem:153-nat}
Les coordonnées sont naturelles : pour $t \in N \otimes_{k_0} M$, la $i$-ième coordonnée de $(f \otimes \mathrm{id}_M)(t)$ est $f(c_N(t)_i)$.
\end{lemme}

\begin{proof}
Les deux membres sont additifs en $t$, et il suffit de le vérifier sur un tenseur pur $n \otimes m$ : la $i$-ième coordonnée de $f(n) \otimes m$ est $m_i f(n) = f(m_i n)$.
\end{proof}

\begin{lemme}\label{lem:153-image}
Un élément $t$ de $P \otimes_{k_0} M$ est dans l'image de $f \otimes \mathrm{id}_M$ si et seulement si chacune de ses coordonnées est dans l'image de $f$.
\end{lemme}

\generalpool{CommutativeAlgebraToolkit}{TensorProductMemRangeRTensorBasis}

\begin{lemme}\label{lem:153-un}
L'image de $M \to K_0 \otimes_{k_0} M$, $m \mapsto 1 \otimes m$, est l'image de $\iota \otimes \mathrm{id}_M : k_0 \otimes_{k_0} M \to K_0 \otimes_{k_0} M$.
\end{lemme}

\begin{proof}
La première application est la composée de l'isomorphisme $M \simeq k_0 \otimes_{k_0} M$, $m \mapsto 1 \otimes m$, et de $\iota \otimes \mathrm{id}_M$.
\end{proof}

\begin{proof}[Démonstration du lemme de la page 3]
(1) Soit $x \in k_0$. Par le lemme~\ref{lem:153-un}, $F(x) \in M$ signifie que $(\mathrm{ev}_x \otimes \mathrm{id})(F)$ est dans l'image de $\iota \otimes \mathrm{id}$, c'est-à-dire, par le lemme~\ref{lem:153-image}, que chacune de ses coordonnées est dans $\iota(k_0)$. Par le lemme~\ref{lem:153-nat}, sa $i$-ième coordonnée est $\mathrm{ev}_x(F_i) = F_i(\iota(x))$. Ainsi $F \in \Omega_M$ si et seulement si $F_i(\iota(x)) \in \iota(k_0)$ pour tout $x$ et tout $i$, c'est-à-dire si et seulement si $F_i \in \Omega$ pour tout $i$.

(2) Un module libre est plat, fait classique ; le produit tensoriel par $M$ conserve donc l'injectivité de l'inclusion $\Omega \hookrightarrow K_0[T]$.

(3) Par le lemme~\ref{lem:153-image} appliqué à l'inclusion $\Omega \hookrightarrow K_0[T]$, $F$ est dans l'image de $\Omega \otimes_{k_0} M$ si et seulement si chaque $F_i$ est dans $\Omega$, c'est-à-dire, par~(1), si et seulement si $F \in \Omega_M$.
\end{proof}

\begin{remarque}
L'hypothèse de la page que $k_0 \to K_0$ soit une inclusion ne sert pas. Le lemme vaut pour toute $k_0$-algèbre commutative $K_0$, $\Omega$ étant l'ensemble des polynômes qui envoient $k_0$ dans l'image de $k_0$.
\end{remarque}

\medskip
\noindent\textit{Stabilité par composition et co-opérations (page~3).} On garde les notations de la définition ; on écrit $K_0[X, Y]$ pour l'anneau des polynômes en deux variables sur $K_0$, et, pour $F \in K_0[T]$, $\Delta_a F = F(X + Y)$ et $\Delta_m F = F(XY)$. On note $\Phi : \Omega \otimes_{k_0} \Omega \to K_0[X, Y]$ l'application $k_0$-linéaire qui envoie $G \otimes H$ sur $G(X) H(Y)$.

\begin{enonce}[Page 3, stabilité]
Si $F, G \in \Omega$, alors $F \circ G \in \Omega$.
\end{enonce}

\begin{proof}
Pour $x \in k_0$, $G(\iota(x)) = \iota(y)$ pour un $y \in k_0$, et $(F \circ G)(\iota(x)) = F(\iota(y)) \in \iota(k_0)$.
\end{proof}

\begin{enonce}[Page 3, les co-opérations]
Supposons que $K_0$ soit un localisé $S^{-1} k_0$ de $k_0$, et que $\Omega$ soit un $k_0$-module libre.
\begin{enumerate}
\item L'application $\Phi$ est injective.
\item Son image est l'ensemble des $P \in K_0[X, Y]$ tels que $P(\iota(x), \iota(y)) \in \iota(k_0)$ pour tous $x, y \in k_0$.
\item Pour $F \in \Omega$, il existe un unique $t \in \Omega \otimes_{k_0} \Omega$ tel que $\Phi(t) = F(X + Y)$, et un unique $t'$ tel que $\Phi(t') = F(XY)$.
\item Si $\Phi\bigl(\sum_i G_i \otimes H_i\bigr) = F(X + Y)$, alors $F \circ (P + Q) = \sum_i (G_i \circ P)(H_i \circ Q)$ pour tous $P, Q \in K_0[T]$ ; si $\Phi\bigl(\sum_\alpha J_\alpha \otimes K_\alpha\bigr) = F(XY)$, alors $F \circ (PQ) = \sum_\alpha (J_\alpha \circ P)(K_\alpha \circ Q)$.
\end{enumerate}
\end{enonce}

Soit $(e_j)_{j \in I}$ une base du $k_0$-module $\Omega$. Deux lemmes traduisent l'hypothèse sur $K_0$ : toute famille finie d'éléments de $K_0$ admet un dénominateur commun $s \in S$, c'est-à-dire que les $\iota(s) a$ sont dans $\iota(k_0)$, et $\iota(s)$ est inversible dans $K_0$.

\begin{lemme}\label{lem:153-indep}
Les $e_j$, vus dans $K_0[T]$, sont linéairement indépendants sur $K_0$.
\end{lemme}

\begin{proof}
Soit $\sum_j a_j e_j = 0$, les $a_j \in K_0$ presque tous nuls, et $s \in S$ un dénominateur commun : $\iota(s) a_j = \iota(d_j)$, $d_j \in k_0$. Alors $\sum_j d_j e_j = \iota(s) \sum_j a_j e_j = 0$ dans $\Omega$, donc les $d_j$ sont nuls, puis $\iota(s) a_j = 0$ et $a_j = 0$, $\iota(s)$ étant inversible.
\end{proof}

\begin{lemme}\label{lem:153-engendre}
Les $e_j$ engendrent $K_0[T]$ comme $K_0$-module.
\end{lemme}

\begin{proof}
Soit $p \in K_0[T]$. On chasse les dénominateurs des coefficients : il existe $s \in S$ et $q \in k_0[T]$ tels que $\iota(s) p$ soit l'image de $q$. Cette image envoie $\iota(x)$ sur $\iota(q(x))$, elle est donc dans $\Omega$, combinaison $k_0$-linéaire des $e_j$, et $p = \iota(s)^{-1} \cdot \iota(s) p$ est combinaison $K_0$-linéaire des $e_j$.
\end{proof}

\begin{proof}[Démonstration des co-opérations]
(1) Tout $t \in \Omega \otimes_{k_0} \Omega$ s'écrit $\sum_j G_j \otimes e_j$, les $G_j \in \Omega$ étant les coordonnées de $t$ dans la base $(e_j)$ du second facteur, et $\Phi(t) = \sum_j G_j(X) e_j(Y)$. Le coefficient de $X^m$ dans $\Phi(t)$ est $\sum_j c_m(G_j)\, e_j(Y)$, où $c_m(G_j) \in K_0$ est le coefficient de $T^m$ dans $G_j$. Si $\Phi(t) = \Phi(t')$, le lemme~\ref{lem:153-indep} donne $c_m(G_j) = c_m(G'_j)$ pour tous $j$ et $m$, donc $G_j = G'_j$ et $t = t'$.

(2) Les valeurs de $G(X) H(Y)$ en $(\iota(x), \iota(y))$ sont les produits $G(\iota(x)) H(\iota(y)) \in \iota(k_0)$, et la condition passe aux sommes. Réciproquement, soit $P$ à valeurs dans $\iota(k_0)$. Le lemme~\ref{lem:153-engendre}, appliqué aux coefficients de chaque monôme $X^n$, écrit $P = \sum_j G_j(X)\, e_j(Y)$ avec des $G_j \in K_0[T]$. Pour $x \in k_0$, le polynôme $P(\iota(x), T) = \sum_j G_j(\iota(x))\, e_j$ est dans $\Omega$, donc égal à $\sum_j \iota(\beta_j) e_j$ pour des $\beta_j \in k_0$ ; le lemme~\ref{lem:153-indep} donne $G_j(\iota(x)) = \iota(\beta_j)$. Ainsi chaque $G_j$ est dans $\Omega$, et $P = \Phi\bigl(\sum_j G_j \otimes e_j\bigr)$.

(3) Pour $F \in \Omega$, $(\Delta_a F)(\iota(x), \iota(y)) = F(\iota(x + y))$ et $(\Delta_m F)(\iota(x), \iota(y)) = F(\iota(xy))$ sont dans $\iota(k_0)$ : l'existence vient de~(2), l'unicité de~(1).

(4) Soit $\mathrm{ev}_{P,Q} : K_0[X, Y] \to K_0[T]$ le morphisme d'anneaux qui fixe $K_0$ et envoie $X$ sur $P$, $Y$ sur $Q$. Il envoie $G(X) H(Y)$ sur $(G \circ P)(H \circ Q)$, $F(X + Y)$ sur $F \circ (P + Q)$ et $F(XY)$ sur $F \circ (PQ)$ ; on l'applique à l'égalité supposée.
\end{proof}

\begin{remarque}
L'hypothèse employée est que $K_0$ soit un localisé de $k_0$ ; la lecture le donne comme exemple de son hypothèse $K_0 \otimes_{k_0} K_0 = K_0$. La démonstration ne passe pas par l'identification $K_0[X] \otimes_{k_0} K_0[Y] = K_0[X, Y]$, l'application $\Phi$ arrivant directement dans $K_0[X, Y]$. La liberté de $\Omega$, que demande la marge de la page, sert aux deux lemmes et à l'écriture $t = \sum_j G_j \otimes e_j$. L'inclusion $k_0 \subset K_0$ n'est pas supposée. Elle découle de la liberté de $\Omega$ dès que $K_0 \neq 0$, un $c \in k_0$ tel que $\iota(c) = 0$ annulant tous les $e_j$. Les règles de~(4) valent pour n'importe quel représentant et ne demandent pas l'unicité ; l'unicité fait des co-opérations des éléments \q{bien déterminés} de $\Omega \otimes_{k_0} \Omega$. La formule $F \circ \lambda T = \sum_\alpha J_\alpha(\lambda) K_\alpha$ de la page en est le cas $P = \lambda$, $Q = T$.
\end{remarque}

L'hypothèse de localisation ne sert qu'aux deux lemmes, et le second n'en a pas besoin. On le voit sur l'application $K_0$-linéaire $\beta : K_0 \otimes_{k_0} \Omega \to K_0[T]$, $a \otimes F \mapsto aF$.

\begin{enonce}[Page 3, les co-opérations sans localisation\piste{153-relative-int-coproducts}]
Soit $K_0$ une $k_0$-algèbre commutative quelconque.
\begin{enumerate}
\item L'application $\beta$ est surjective.
\item Si $\beta$ est injective et que $\Omega$ est un $k_0$-module libre, les conclusions (1) à (3) de l'énoncé précédent valent : $\Phi$ est injective, son image est l'ensemble des $P$ à valeurs dans $\iota(k_0)$ sur $k_0 \times k_0$, et $F(X + Y)$, $F(XY)$ sont, pour $F \in \Omega$, les images d'éléments uniques de $\Omega \otimes_{k_0} \Omega$.
\item L'application $\beta$ est injective lorsque $K_0$ est un localisé de $k_0$ et que $\Omega$ est libre, et lorsque $K_0$ est plat sur $k_0$ et que la multiplication $K_0 \otimes_{k_0} K_0 \to K_0$ est injective, c'est-à-dire $K_0 \otimes_{k_0} K_0 = K_0$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Les monômes $T^n$ sont dans $\Omega$, puisqu'ils envoient $\iota(x)$ sur $\iota(x^n)$, et $\beta(a \otimes T^n) = a T^n$ ; ces polynômes engendrent $K_0[T]$.

(2) Soit $(e_j)$ une base de $\Omega$. Les $1 \otimes e_j$ forment une base du $K_0$-module $K_0 \otimes_{k_0} \Omega$, et $\beta\bigl(\sum_j a_j \otimes e_j\bigr) = \sum_j a_j e_j$. La surjectivité de $\beta$ donne donc la conclusion du lemme~\ref{lem:153-engendre}, son injectivité celle du lemme~\ref{lem:153-indep}, et la démonstration des co-opérations n'utilise rien d'autre de l'hypothèse sur $K_0$.

(3) Pour un localisé, l'injectivité est le lemme~\ref{lem:153-indep}, lu dans la base $(1 \otimes e_j)$. Dans le cas plat, $\beta$ est la composée de $\mathrm{id}_{K_0} \otimes (\Omega \hookrightarrow K_0[T])$, injective par platitude, et de $\mu : K_0 \otimes_{k_0} K_0[T] \to K_0[T]$, $a \otimes p \mapsto ap$. Comme $k_0$-module, $K_0[T]$ est isomorphe à $K_0^{(\mathbf N)}$ par les coefficients, donc $K_0 \otimes_{k_0} K_0[T]$ à $(K_0 \otimes_{k_0} K_0)^{(\mathbf N)}$, et $\mu$ devient la multiplication $K_0 \otimes_{k_0} K_0 \to K_0$ coefficient par coefficient, injective par hypothèse.
\end{proof}

\begin{remarque}
L'hypothèse de la lecture, $K_0[X] \otimes_{k_0} K_0[Y] = K_0[X, Y]$, revient à $K_0 \otimes_{k_0} K_0 = K_0$, le premier membre étant $(K_0 \otimes_{k_0} K_0)[X, Y]$. Sur la page, l'indice de ce produit tensoriel est repassé à l'encre et se lit $K_0$ ou $k_0$ (révision du 27~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, qui retient $K_0$ avec doute) ; écrite sur $K_0$, l'identité de la page est triviale, et l'hypothèse de la lecture porte alors sur le passage de $K_0[X] \otimes_{K_0} K_0[Y]$ à $\Omega \otimes_{k_0} \Omega$. Elle suffit ici avec la platitude de $K_0$, qui couvre les localisés. Sans platitude, la démonstration demande l'injectivité de $\beta$ ; l'énoncé suivant dit ce qu'en donnent $K_0 \otimes_{k_0} K_0 = K_0$ et la liberté de $\Omega$. Ni l'inclusion $k_0 \subset K_0$ ni le passage par $K_0[X] \otimes_{k_0} K_0[Y]$ ne servent.
\end{remarque}

\begin{enonce}[Énoncé de l'édition, page 3, l'injectivité de $\beta$\piste{153-relative-int-coproducts}]\verifie[\leanblobmain]{RingTheory/Folder153Injective}\leavevmode
\begin{enumerate}
\item Sans hypothèse sur $\Omega$, $K_0 \otimes_{k_0} K_0 = K_0$ ne suffit pas : pour $k_0 = \mathbf Z \subset K_0 = \mathbf Q \times \mathbf F_2$ (diagonal), $\mathbf Z \to K_0$ est injectif et $K_0 \otimes_{\mathbf Z} K_0 = K_0$, mais $\beta$ n'est pas injective ; le $\mathbf Z$-module $\Omega$ a de la torsion.
\item Si $k_0 / (s)$ est fini et que $s$ agit injectivement sur $\Omega$, il agit injectivement sur $K_0$.
\item Si $k_0$ est un anneau de Dedekind dont les quotients par les idéaux non nuls sont finis (par exemple $\mathbf Z$, ou un anneau d'entiers), que $\Omega$ est sans torsion (par exemple libre) et que $K_0 \otimes_{k_0} K_0 = K_0$, alors $\beta$ est injective.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Avec $\omega = (1, 0)(T^2 - T) \in \Omega$, le tenseur $(0, 1) \otimes \omega$ a pour image $0$ et n'est pas nul : l'application additive $\Omega \to \mathbf F_2$, $F \mapsto (F(2) - F(0))/2 \bmod 2$ sur la composante $\mathbf Q$, entière parce que $F(2) \equiv F(0) \bmod 2$ sur la composante $\mathbf F_2$, le détecte. (2) Si $s \cdot a = 0$ dans $K_0$, $a \prod_c (T - c)$, $c$ parcourant des représentants de $k_0 / (s)$, est dans $\Omega$ et tué par $s$ ; il est donc nul, et $a = 0$ puisque le produit est unitaire. (3) Par~(2), $K_0$ est sans torsion, donc plat sur l'anneau de Dedekind $k_0$ (étiquette 0AUW du Stacks Project), et l'énoncé précédent s'applique.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{Counterexample.not\_omegaBaseChange\_injective}, \texttt{Counterexample.not\_isTorsionFree}, \texttt{eq\_zero\_of\_smul\_eq\_zero}, \texttt{omegaBaseChange\_injective\_of\_hasFiniteQuotients} et \texttt{omegaBaseChange\_injective\_int} dans \href{\leanblobmain/RingTheory/Folder153Injective.lean}{\texttt{Folder153Injective.\allowbreak{}lean}}. La réponse est un complément de l'édition, pas un énoncé de la page. Pour $\Omega$ libre sur un $k_0$ quelconque, la question reste ouverte ; un contre-exemple demanderait $K_0$ non plat, $K_0 \otimes K_0 = K_0$, et une torsion de $K_0$ que les polynômes unitaires de l'argument~(2) ne voient pas.\par\endgroup

\medskip
\noindent\textit{Pólya et Vandermonde (page~2).} Pour $k_0 = \mathbf Z \subset K_0 = \mathbf Q$, $\Omega = \mathrm{Int}(\mathbf Z)$ ; on pose $F_n = \binom{T}{n} = T(T-1)\cdots(T-n+1)/n!$, et l'on note $\Delta f(x) = f(x+1) - f(x)$ la différence finie.

\begin{enonce}[Page 2, théorème de Pólya]
Les $F_n$ sont dans $\mathrm{Int}(\mathbf Z)$ et linéairement indépendants sur $\mathbf Z$. Tout $P \in \mathrm{Int}(\mathbf Z)$ de degré $d$ s'écrit $P = \sum_{k \le d} c_k F_k$ avec $c_k = (\Delta^k P)(0) \in \mathbf Z$. Ainsi $(F_n)_{n \in \mathbf N}$ est une base du $\mathbf Z$-module $\mathrm{Int}(\mathbf Z)$.
\end{enonce}

\generalpool{CommutativeAlgebraToolkit}{PolynomialIntegerValued}

\begin{enonce}[Page 2, Vandermonde, et les co-opérations de $\mathrm{Int}(\mathbf Z)$]
Dans $\mathbf Q[X, Y]$, $F_m(X + Y) = \sum_{i + j = m} F_i(X) F_j(Y)$. Par suite l'unique élément de $\mathrm{Int}(\mathbf Z) \otimes_{\mathbf Z} \mathrm{Int}(\mathbf Z)$ qui représente $F_m(X + Y)$ est $\sum_{i+j=m} F_i \otimes F_j$ : les $\gamma^m_{ij}$ de la page valent $1$ si $i + j = m$ et $0$ sinon. De même $F_m(XY) = \sum_{i,j} \delta^m_{ij} F_i(X) F_j(Y)$ pour des entiers $\delta^m_{ij}$ uniquement déterminés.
\end{enonce}

\begin{proof}
L'identité est la formule de Chu--Vandermonde (Zhu Shijie, 1303 ; Vandermonde, 1772) dans un anneau binomial, $\binom{r+s}{m} = \sum_{i+j=m} \binom{r}{i}\binom{s}{j}$, que mathlib démontre (\texttt{Ring.\allowbreak{}add\_choose\_eq}) et qu'on applique dans $\mathbf Q[X, Y]$ à $r = X$, $s = Y$ ; les morphismes d'anneaux commutent aux coefficients binomiaux généralisés, d'où l'identification de $\binom{X}{i}$ à $F_i(X)$. Par le théorème de Pólya, $\mathrm{Int}(\mathbf Z)$ est libre, $\mathbf Q$ est le localisé de $\mathbf Z$ en les entiers non nuls, et l'énoncé des co-opérations s'applique : il donne l'unicité, et, pour $F_m(XY)$, l'existence ; les coefficients dans la base $(F_i \otimes F_j)$ sont les $\delta^m_{ij}$.
\end{proof}

\begin{remarque}
Les entiers $c^p_{m,n}$ et $d^p_{m,n}$ de la page s'en déduisent : $F_m F_n$ et $F_m \circ F_n$ sont dans $\mathrm{Int}(\mathbf Z)$, sous-anneau stable par composition, donc sont des combinaisons entières des $F_p$, de degré au plus $m + n$ et $mn$ ; cette conséquence n'a pas d'énoncé Lean séparé. La lecture attribue le théorème à G.~Pólya, dont l'article de 1919 étudie les bases de ce type pour les polynômes à valeurs entières sur l'anneau des entiers d'un corps de nombres \cite{polya1919} (voir aussi \cite{cahen1997}) ; la démonstration suivie ici est celle des différences finies. La structure de biring de $\mathrm{Int}(\mathbf Z)$ que définissent ces co-opérations, et sa structure de pléthorie, sont étudiées par Elliott \cite{elliott2010}.
\end{remarque}

\medskip
\noindent\textit{Constantes et décomposition (page~5).} Soit $\Omega$ un pseudo-anneau commutatif muni d'une loi $\circ$ associative, d'unité $T$, telle que $F \mapsto F \circ G$ soit un morphisme de pseudo-anneaux pour tout $G$ : ce sont les conditions~1) et~2). On note $\Omega_0 = \{\lambda \mid \lambda \circ F = \lambda \ \forall F\}$ et $\Omega^0 = \{F \mid F \circ 0 = 0\}$.

\begin{enonce}[Page 5, $\Omega = \Omega_0 \oplus \Omega^0$]
$\Omega_0$ est un sous-pseudo-anneau de $\Omega$ ; pour $F \in \Omega$ et $\lambda \in \Omega_0$, $F \circ \lambda \in \Omega_0$, et en particulier $F \circ 0 \in \Omega_0$ ; $\Omega^0$ est un sous-groupe et un idéal ; et $\Omega$ est somme directe des sous-groupes $\Omega_0$ et $\Omega^0$, par $F = F \circ 0 + (F - F \circ 0)$. L'application $F \mapsto (\lambda \mapsto F \circ \lambda)$ de $\Omega$ dans $\mathrm{Appl}(\Omega_0, \Omega_0)$ respecte la somme, le produit et la composition, envoie $T$ sur l'identité, et envoie une constante $\lambda$ sur l'application constante de valeur $\lambda$.
\end{enonce}

\begin{proof}
Comme $F \mapsto F \circ G$ est additif, $0 \circ G = 0$ et $(-F) \circ G = -(F \circ G)$ ; additivité et multiplicativité montrent que $\Omega_0$ est stable par somme, opposé et produit. Si $\lambda \in \Omega_0$, $(F \circ \lambda) \circ G = F \circ (\lambda \circ G) = F \circ \lambda$, et $0 \in \Omega_0$. Si $F \in \Omega^0$, $(GF) \circ 0 = (G \circ 0)(F \circ 0) = 0$. Une constante $\lambda$ de $\Omega^0$ vérifie $\lambda = \lambda \circ 0 = 0$ : l'intersection est nulle. Enfin $(F - F \circ 0) \circ 0 = F \circ 0 - (F \circ 0) \circ 0 = 0$, $F \circ 0$ étant une constante, ce qui donne la somme. Les propriétés de $F \mapsto (\lambda \mapsto F \circ \lambda)$ sont les conditions~2), l'associativité, $T \circ \lambda = \lambda$ et la définition des constantes.
\end{proof}

\begin{remarque}
Les conditions~3) n'interviennent pas, ni l'unité $T$ sauf pour l'image de $T$. La décomposition n'utilise que l'associativité et l'additivité de $F \mapsto F \circ G$. La multiplicativité sert seulement à faire de $\Omega_0$ un sous-pseudo-anneau et de $\Omega^0$ un idéal. La somme directe est une somme de groupes abéliens, $\Omega_0$ n'étant pas un idéal en général.
\end{remarque}

\medskip
\noindent\textit{Exemples et contre-exemples (page~7).}

\begin{enonce}[Page 7, l'exemple $\mathrm{Appl}(A, A)$]
Soit $A$ un pseudo-anneau commutatif et $\Omega_A = \mathrm{Appl}(A, A)$, avec les lois ponctuelles et la composition des applications. Il vérifie~1) et~2) ; ses constantes sont les applications constantes, et $(\Omega_A)_0 \simeq A$ comme pseudo-anneaux. Si $A$ est un anneau commutatif unitaire non nul et infini, $\Omega_A$ ne vérifie pas~3a) : l'indicatrice $\delta$ de $0$ n'admet aucune famille finie $(F'_i, F''_i)_{i < n}$ telle que $\delta \circ (G' + G'') = \sum_i (F'_i \circ G')(F''_i \circ G'')$ pour tous $G'$, $G''$.
\end{enonce}

\begin{proof}
Une constante $\lambda$ vérifie $\lambda = \lambda \circ c_0$, où $c_0$ est l'application constante de valeur $0$, donc $\lambda(x) = \lambda(0)$ pour tout $x$ ; l'isomorphisme est $\lambda \mapsto \lambda(0)$. Pour~3a), prenons $G'$ et $G''$ constantes de valeurs $x$ et $y$ : on obtiendrait $\delta(x + y) = \sum_{i < n} F'_i(x) F''_i(y)$ pour tous $x, y \in A$. Choisissons $n + 1$ éléments distincts $a_0, \dots, a_n$ de $A$ et posons $U_{ji} = F'_i(a_j)$, $V_{ik} = F''_i(-a_k)$. Alors $(UV)_{jk} = \delta(a_j - a_k)$ est la matrice identité d'ordre $n + 1$, de rang $n + 1$ sur l'anneau commutatif non nul $A$, alors que le rang de $UV$ est au plus celui de $U$, qui a $n$ colonnes.
\end{proof}

\begin{enonce}[Page 7, l'analyseur des polynômes et l'application $\Omega \to \Omega_{\Omega_0}$]
Soit $k$ un anneau commutatif et $\Omega = k[T]$ avec la composition des polynômes. Il vérifie~1) et~2), et ses constantes sont les polynômes constants. Si $k$ est un corps fini à $q$ éléments, $T^q - T$ est non nul et $(T^q - T) \circ \lambda = 0$ pour toute constante $\lambda$ : l'application $\Omega \to \mathrm{Appl}(\Omega_0, \Omega_0)$ n'est pas injective. Si $k$ est un anneau intègre infini, elle l'est. Pour $\mathrm{Int}(\mathbf Z)$, deux polynômes $F, G \in \mathbf Q[T]$ tels que $F \circ n = G \circ n$ pour tout $n \in \mathbf Z$ sont égaux.
\end{enonce}

\begin{proof}
Pour une constante $\lambda$, $\lambda = \lambda \circ 0$ est le polynôme constant $\lambda(0)$ ; réciproquement un polynôme constant est une constante. Sur un corps fini, $a^q = a$ pour tout $a$, d'où $(T^q - T) \circ a = a^q - a = 0$, et $T^q - T$ est de degré $q \geq 2$. Sur un anneau intègre infini, comme sur $\mathbf Q$ avec la partie infinie $\mathbf Z$, un polynôme est déterminé par ses valeurs, et $F \circ a$ est le polynôme constant $F(a)$.
\end{proof}

\begin{enonce}[{Page 7, $k[[T]]^+$ ne vérifie pas 3a)}]
Soit $k$ un anneau commutatif non nul et $F = \sum_{m \ge 1} T^m$. Les coefficients de $X^p Y^q$ dans $F(X + Y) = \sum_{m \ge 1} (X + Y)^m$, qui valent $\binom{p+q}{p}$ hors de $(p, q) = (0, 0)$ et $0$ en $(0, 0)$, ne sont ceux d'aucune somme finie $\sum_{i < n} a_i(X) b_i(Y)$ de séries formelles : il n'existe pas de suites $(a_{i,p})$, $(b_{i,q})$ telles que ce coefficient soit $\sum_{i < n} a_{i,p} b_{i,q}$ pour tous $p, q$.
\end{enonce}

\begin{proof}
La matrice de Pascal $P_N = \bigl(\binom{p+q}{p}\bigr)_{p, q < N}$ est de déterminant $1$, énoncé général rappelé à la suite de la démonstration. Si les coefficients étaient $\sum_{i < n} a_{i,p} b_{i,q}$, ceux de $P_{n+2}$ seraient $\sum_{i < n} a_{i,p} b_{i,q} + [p = 0][q = 0]$, et $P_{n+2}$ serait le produit d'une matrice à $n + 1$ colonnes par une matrice à $n + 1$ lignes, de rang au plus $n + 1$, alors qu'elle est inversible, de rang $n + 2$.
\end{proof}
\generalpool{LinearAlgebraCombinatoricsAndAnalysis}{DetPascalMatrix}

\begin{remarque}
Le contre-exemple de~3a) pour $\mathrm{Appl}(A, A)$ est établi pour $A$ unitaire, commutatif, non nul et infini. La page ne parle pas de~3), et la lecture dit \q{pour $A$ infini}. Pour $k[[T]]^+$, la matrice des coefficients de $F(X + Y)$ diffère de la matrice de Pascal, que nomme la note de la lecture, par le coefficient $(0,0)$, nul puisque $F$ n'a pas de terme constant ; l'argument coûte donc un rang de plus. Le déterminant de la matrice de Pascal valant $1$ sur $\mathbf Z$, le contre-exemple vaut en toute caractéristique. L'énoncé Lean porte sur les coefficients. Le passage aux séries, où le coefficient de $X^p Y^q$ d'un produit $a(X) b(Y)$ est $a_p b_q$, est celui de la note.
\end{remarque}

\begin{encadre}
\begin{theoreme}[Pages 3 et 9, co-opérations de $\mathrm{Int}$ relatif, forme corrigée par l'édition\piste{153-relative-int-coproducts}]\nonverifie
Soit $K_0$ une $k_0$-algèbre commutative telle que $K_0 \otimes_{k_0} K_0 = K_0$, et soit $\Omega = \{F \in K_0[T] \mid F(k_0) \subset k_0\}$, supposé libre comme $k_0$-module. Alors $F(X + Y)$ et $F(XY)$ sont, pour tout $F \in \Omega$, les images d'éléments uniques de $\Omega \otimes_{k_0} \Omega$, et $\Omega$ porte ainsi une co-addition et une co-multiplication, lois de composition d'un analyseur.
\end{theoreme}
\end{encadre}

\rubrique{Non démontré ici} L'isomorphisme $(\Omega_A)_0 \simeq \Gamma A$ pour un anneau d'un topos et l'exemple $\mathrm{End}(W_k(A))$ ; les constantes de $k[[T]]^+$ et les séries à terme constant nilpotent ; les co-opérations sous la seule hypothèse $K_0 \otimes_{k_0} K_0 = K_0$, sans platitude, avec $\Omega$ libre sur un $k_0$ qui n'est pas un anneau de Dedekind à quotients finis ; le contre-exemple de 3a) pour $\mathrm{Appl}(A,A)$, $A$ pseudo-anneau infini quelconque ; les analyseurs des puissances divisées et des $\lambda$-anneaux.

\part{Cohomologie cristalline et de de Rham}
\section[Cote 5 : l'algèbre artinienne universelle à puissances divisées]{Cote 5 : l'algèbre artinienne universelle à puissances divisées\protect\verifie{RingTheory/Folder5}}\label{sec:5}

\rubrique{Le feuillet} La cote 5, \emph{Cristaux et cohomologie de De Rham : généralités, correspondances Deligne et Berthelot}, que l'inventaire date de 1965--1969, porte sur les puissances divisées et les sites cristallins. À la page~4, l'algèbre locale artinienne universelle sur $W(k)$ dont l'idéal maximal porte des puissances divisées nulles en degrés $\geq p^{\nu+1}$ est présentée comme $W[\Lambda_0, \dots, \Lambda_\nu]/(\Lambda_i^p - q_i\Lambda_{i+1}, \Lambda_\nu^p, \Lambda_0 - p)$, où $\Lambda_i = \gamma_{p^i}(p)$ et $q_i = (p^{i+1})!/((p^i)!)^p$ (\lot{5}{1}{4}) ; la relation est $\gamma_{p^i}(x)^p = q_i\, \gamma_{p^{i+1}}(x)$. Une note de la lecture s'appuie sur $v_p(q_\nu) = 1$.

\rubrique{Énoncés} \emph{L'idée.} Le quotient $q_i$ compte les façons de répartir $p^{i+1}$ objets en $p$ blocs numérotés de taille $p^i$, d'où son intégralité. La formule de Legendre, $v_p((pm)!) = v_p(m!) + m$, donne $(p-1)\,v_p((p^i)!) = p^i - 1$, et il reste $v_p(q_i) = p^i - (p-1)\,v_p((p^i)!) = 1$.

\begin{encadre}
\begin{theoreme}[Énoncé de l'édition, d'après la page 4\piste{5-universal-artinian-pd-normal-form}]
Pour tout entier $p$ et tout $i$, $((p^i)!)^p\, q_i = (p^{i+1})!$ : $q_i$ est un entier, le coefficient multinomial de $p$ blocs de taille $p^i$. Si $p$ est premier, $(p-1)\, v_p((p^i)!) = p^i - 1$ et $v_p(q_i) = 1$.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient. La valuation vient de la formule de Legendre sous la forme $v_p((pm)!) = v_p(m!) + m$ ; voir les théorèmes \texttt{factorial\_eq\_mul\_q}, \texttt{q\_eq\_multinomial} et \texttt{padicValNat\_q} de \href{\leanblob/RingTheory/Folder5.lean}{\texttt{Folder5.\allowbreak{}lean}}.

\noindent\emph{L'universalité (page~4).} La page place l'énoncé d'universalité entre crochets, sans démonstration ; la lecture en esquisse une par l'enveloppe à puissances divisées. La vérification en donne une autre, qui n'utilise que mathlib. On travaille sur un anneau intègre $W$ de caractéristique nulle où les entiers premiers à $p$ sont inversibles : c'est le cas de $W(k)$ et de $\mathbf Z_p$ (\texttt{padicInt\_isUnit\_natCast}). On pose
\[
A^{(\nu)} = W[\Lambda_0, \ldots, \Lambda_\nu] \big/ \bigl(\Lambda_i^{p} - q_i\Lambda_{i+1}\ (i < \nu),\ \Lambda_\nu^{p}\bigr), \qquad W^{(\nu)} = A^{(\nu)}/(\Lambda_0 - p),
\]
qui est bien le quotient de $W[\Lambda]$ par toutes les relations de la page (\texttt{presentation}), et $J = (\Lambda_0, \ldots, \Lambda_\nu) \subset W^{(\nu)}$.

\noindent\emph{L'idée.} On réalise $A^{(\nu)}$ dans $K[X]/(X^{p^{\nu+1}})$ en envoyant $\Lambda_i$ sur $X^{p^i}/(p^i)!$. Dans une $\mathbf Q$-algèbre, les puissances divisées $x^n/n!$ existent toujours, et il suffit de voir qu'elles restent dans l'image ; une récurrence où n'interviennent que les $\Lambda_i$ et des coefficients binomiaux premiers à~$p$ l'établit. On spécialise ensuite $X$ en $p$ par le quotient $\Lambda_0 = p$ ; l'unicité vient de ce que les $\Lambda_i$ sont imposés comme $\gamma_{p^i}(p)$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 4, universalité de la présentation\piste{5-universal-artinian-pd-normal-form}]
L'idéal $J$ de $W^{(\nu)}$ porte une structure de puissances divisées $\delta$ telle que $\delta_{p^i}(p) = \Lambda_i$ pour $0 \leq i \leq \nu$ et $\delta_n(y) = 0$ pour $y \in J$ et $n \geq p^{\nu+1}$. Pour toute $W$-algèbre $T$ munie d'un idéal $I$ à puissances divisées $\gamma$ tel que $p \in I$ et $\gamma_n(p) = 0$ pour $n \geq p^{\nu+1}$, il existe un unique morphisme de $W$-algèbres $W^{(\nu)} \to T$ compatible aux puissances divisées ; il envoie $\Lambda_i$ sur $\gamma_{p^i}(p)$.
\end{theoreme}
\end{encadre}

\begin{proof}
\emph{Un plongement.} Soit $K$ le corps des fractions de $W$ et $B = K[X]/(X^{p^{\nu+1}})$. L'application $\psi : \Lambda_i \mapsto X^{p^i}/(p^i)!$ respecte les relations, puisque $((p^i)!)^p q_i = (p^{i+1})!$, et définit $\psi : A^{(\nu)} \to B$. Elle est injective. D'une part les monômes $\Lambda^a$ à exposants $0 \leq a_i < p$ engendrent $A^{(\nu)}$ comme $W$-module : leur $W$-module est stable par multiplication par chaque $\Lambda_j$, grâce à la retenue de la page~8 ($\Lambda_j^{p} = q_j\Lambda_{j+1}$, ou $0$ si $j = \nu$). D'autre part $\psi(\Lambda^a)$ est un multiple non nul de $X^{\sum a_i p^i}$, et ces exposants sont distincts et $< p^{\nu+1}$ (écriture en base $p$). Un élément $\sum w_a \Lambda^a$ de noyau nul a donc tous ses $w_a$ nuls.

\emph{Les puissances divisées de $A^{(\nu)}$.} Comme $B$ est une $\mathbf Q$-algèbre, tout idéal de $B$ porte les puissances divisées $x^n/n!$. On les ramène sur $\bar I = (\Lambda_0, \ldots, \Lambda_\nu) \subset A^{(\nu)}$ par $\psi$ : il suffit que $\gamma_n(\psi(y))$ soit dans $\psi(\bar I)$ pour $y \in \bar I$. Par les formules de la somme et du produit, il suffit de le voir pour $y = \Lambda_i$, et comme $\gamma_n(\gamma_{p^i}(X))$ est un multiple entier de $\gamma_{np^i}(X)$, il suffit que chaque $\gamma_k(X) = X^k/k!$ vienne de $A^{(\nu)}$. C'est une récurrence sur $k$ : si $p^e$ est la plus grande puissance de $p$ divisant $k$, on a $\binom{k}{p^e}\gamma_k = \gamma_{p^e}\,\gamma_{k-p^e}$, et $\binom{k}{p^e} \equiv k/p^e \not\equiv 0 \pmod p$ par le théorème de Lucas, donc inversible dans $W$ ; et $\gamma_{p^e}(X) = \psi(\Lambda_e)$ si $e \leq \nu$, tandis que $\gamma_k(X) = 0$ si $k \geq p^{\nu+1}$.

\emph{Passage au quotient.} L'augmentation $\varepsilon : A^{(\nu)} \to W$, $\Lambda_i \mapsto 0$, a pour noyau $\bar I$. Si $(\Lambda_0 - p)a \in \bar I$, alors $-p\,\varepsilon(a) = 0$, donc $a \in \bar I$ ; et $\gamma_n((\Lambda_0 - p)a) = (\Lambda_0 - p)^n\gamma_n(a)$. Ainsi $(\Lambda_0 - p) \cap \bar I$ est un sous-idéal à puissances divisées, et celles-ci passent à $J = \bar I\,W^{(\nu)}$. On a $\delta_{p^i}(p) = \delta_{p^i}(\Lambda_0) = \Lambda_i$ par injectivité de $\psi$, et $\delta_n(y) = 0$ pour $n \geq p^{\nu+1}$ parce que $\psi(y)$ est un multiple de $X$.

\emph{L'universalité.} Le morphisme $\Lambda_i \mapsto \gamma_{p^i}(p)$ respecte les relations : $\gamma_{p^i}(p)^p = q_i\,\gamma_{p^{i+1}}(p)$ (\texttt{dpow\_pow\_eq\_q}), $\gamma_{p^\nu}(p)^p = q_\nu\gamma_{p^{\nu+1}}(p) = 0$ et $\gamma_1(p) = p$. Il commute aux $\delta_k(p)$ par la même récurrence sur $k$, et donc aux puissances divisées des générateurs $\Lambda_i$, ce qui suffit. Un morphisme compatible envoie nécessairement $\Lambda_i = \delta_{p^i}(p)$ sur $\gamma_{p^i}(p)$, d'où l'unicité.
\end{proof}

\noindent L'énoncé tient, sous une forme plus forte que celle de la page : ni la locali\-té, ni l'artinianité, ni le corps résiduel n'interviennent, et l'hypothèse sur $T$ ne porte que sur les $\gamma_n(p)$. Lean : \texttt{universal}, \texttt{dpWν}, \texttt{dpWν\_p}, \texttt{dpWν\_eq\_zero}, \texttt{presentation} ; pour les étapes, \texttt{boxSpan\_eq\_top} (la retenue), \texttt{deg\_injective}, \texttt{psi\_injective}, \texttt{dpow\_split} et \texttt{choose\_pow\_mul\_pow\_modEq} (Lucas), \texttt{psi\_hmem}, \texttt{dpIbar}, \texttt{isSubDPIdeal\_Kp}, dans \href{\leanblob/RingTheory/Folder5.lean}{\texttt{Folder5.\allowbreak{}lean}}.

\noindent\emph{L'idée.} La différence $\Lambda_i^p - \lambda_i^p = q_i\Theta_{i+1}$ est un multiple de $\Theta_i = \Lambda_i - \lambda_i$ : si $p^i\Theta_i = 0$, alors $p^iq_i\Theta_{i+1} = 0$, et comme $q_i$ ne contient qu'un facteur $p$, $p^{i+1}\Theta_{i+1} = 0$. Au dernier cran, la relation $\Lambda_\nu^p = 0$ tue de même $p^\nu\lambda_\nu^p$, qui est une puissance de $p$ à une unité près.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 5 et 6, la suffisance du lemme\piste{5-universal-artinian-pd-normal-form}]
Soient $\lambda_0, \ldots, \lambda_\nu \in W$ avec $\lambda_0 = p$ et $\lambda_i^p = q_i\lambda_{i+1}$ (ainsi $\lambda_i = p^{p^i}/(p^i)!$), et $\Theta_i = \Lambda_i - \lambda_i$. Dans $W^{(\nu)}$, on a $p^i\Theta_i = 0$ pour $0 \leq i \leq \nu$ et $p^\nu\lambda_\nu^p = 0$ ; si $\lambda_\nu = p^m u$ avec $u$ inversible, $p^{\nu + pm} = 0$.
\end{theoreme}
\end{encadre}

\begin{proof}
Récurrence sur $i$, comme à la page~6 : $\Theta_0 = \Lambda_0 - p = 0$. Si $p^i\Theta_i = 0$, la différence $\Lambda_i^p - \lambda_i^p = q_i\Theta_{i+1}$ est un multiple de $\Lambda_i - \lambda_i = \Theta_i$, donc $p^i q_i \Theta_{i+1} = 0$ ; comme $q_i = p\,r_i$ avec $r_i$ premier à $p$ ($v_p(q_i) = 1$), $p^{i+1}\Theta_{i+1} = 0$. Pour $i = \nu$, $\Lambda_\nu^p = 0$ donne de même $p^\nu\lambda_\nu^p = 0$. On n'a pas besoin de développer le binôme.
\end{proof}

\noindent Pour $\lambda_\nu = p^{p^\nu}/(p^\nu)!$, $m = p^\nu - (p^\nu - 1)/(p-1)$ (par \texttt{sub\_one\_mul\_padicValNat\_factorial\_pow}) et $\nu + pm = c(\nu)$ : c'est le \q{$p^{c(\nu)} \in I$} de la page~6. Lean : \texttt{p\_pow\_mul\_Θ\_mem}, \texttt{p\_pow\_mul\_lam\_pow\_mem}, \texttt{p\_pow\_mem\_Kp}, énoncés comme appartenances à l'idéal $(\Lambda_0 - p)$ de $A^{(\nu)}$.

La nécessité, que la page laisse \q{au lecteur} avec un point d'exclamation en marge, est démontrée elle aussi. Pour un exposant $a = (a_0, \ldots, a_\nu)$, $0 \leq a_i < p$, notons $\operatorname{ord}(a)$ l'indice du premier exposant non nul de $a$, et $\operatorname{ord}(0) = c(\nu) = \nu + pm$.

\noindent\emph{L'idée.} Dans les variables $\Theta_i$, la relation $\Lambda_0 - p$ devient le monôme $\Theta_0$, et la retenue $\Theta_i^p = q_i\Theta_{i+1} - \cdots$ fait passer d'un monôme d'ordre $i$ à un monôme d'ordre $i + 1$ en payant le facteur $p$ de $q_i$. Les combinaisons dont chaque coefficient $w_a$ est divisible par $p^{\operatorname{ord}(a)}$ forment ainsi un idéal ; il contient $\Theta_0$, donc tout l'idéal $(\Lambda_0 - p)$, et le théorème précédent donne l'inclusion inverse.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 5 et 6, le lemme et son corollaire\piste{5-universal-artinian-pd-normal-form}]
Soient $\lambda_i$ comme ci-dessus, avec $\lambda_\nu = p^m u$, $u$ inversible, et $\Theta_i = \Lambda_i - \lambda_i$.
\begin{enumerate}
\item Les monômes $\Theta^a$, $0 \leq a_i < p$, forment une base du $W$-module $A^{(\nu)}$.
\item \emph{(Le lemme de la page 5.)} $\sum_a w_a\Theta^a$ appartient à $(\Lambda_0 - p)$ si et seulement si $p^{\operatorname{ord}(a)}$ divise $w_a$ pour tout $a$ : $w_a \in p^iW$ si $a_i$ est le premier exposant non nul, et $w_0 \in p^{c(\nu)}W$.
\item \emph{(Le corollaire de la page 6.)} $W^{(\nu)} \simeq \bigoplus_a W/p^{\operatorname{ord}(a)}W$ comme $W$-module.
\item Si $p$ n'est pas inversible dans $W$, $p^k = 0$ dans $W^{(\nu)}$ si et seulement si $k \geq c(\nu)$ : l'ordre de $1$ est exactement $p^{c(\nu)}$.
\item Si $W$ est un anneau de valuation discrète d'uniformisante $p$, $W^{(\nu)}$ est de longueur $\sum_a \operatorname{ord}(a) = p + p^2 + \cdots + p^\nu + pm$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
\emph{La retenue dans les $\Theta_i$.} En développant $\Lambda_i^p = (\Theta_i + \lambda_i)^p$ et en utilisant $\lambda_i^p = q_i\lambda_{i+1}$, on trouve
\[
\Theta_i^p = q_i\Theta_{i+1} - \sum_{0<k<p}\binom pk\lambda_i^{p-k}\Theta_i^k \quad (i < \nu), \qquad \Theta_\nu^p = -\lambda_\nu^p - \sum_{0<k<p}\binom pk\lambda_\nu^{p-k}\Theta_\nu^k .
\]
Pour $i < \nu$ le terme constant $\lambda_i^p$ disparaît : c'est ce qui rend la retenue compatible avec les conditions a) et b).

\emph{Un idéal.} Soit $S_n$ le sous-$W$-module engendré par les $p^{\min(\operatorname{ord}(a), n)}\Theta^a$. On montre, par récurrence descendante sur $j$, que $p^{\min(\operatorname{ord}(a), j, n)}\,\Theta_j\Theta^a \in S_n$ pour tout $a$. Si $a_j < p - 1$, $\Theta_j\Theta^a$ est un monôme de la base, d'ordre au plus $\min(\operatorname{ord}(a), j)$. Si $a_j = p - 1$, soit $a'$ l'exposant $a$ où l'on a remplacé $a_j$ par $0$ ; alors $\Theta_j\Theta^a = \Theta_j^p\Theta^{a'}$, et l'on remplace $\Theta_j^p$ par la formule ci-dessus. Les termes en $\Theta_j^k\Theta^{a'}$, $0 < k < p$, sont des monômes de la base d'ordre au plus $\operatorname{ord}(a)$. Le terme $q_j\Theta_{j+1}\Theta^{a'}$ relève de l'hypothèse de récurrence : l'ordre ne monte que de $1$ au plus, de $j$ à $j+1$, et le facteur $p$ de $q_j$ le compense. Pour $j = \nu$, le terme $\lambda_\nu^p\Theta^{a'}$ porte le facteur $p^{pm}$, qui compense le passage de l'ordre $\nu$ à l'ordre $c(\nu) = \nu + pm$ quand $a' = 0$. Comme $\Lambda_j = \Theta_j + \lambda_j$, $S_n$ est stable par multiplication par les $\Lambda_j$ : c'est un idéal.

\emph{La base.} $S_0$ est un idéal qui contient $1$ : les $\Theta^a$ engendrent $A^{(\nu)}$. Comme les $\Lambda^a$ en forment une base (c'est la seconde moitié de l'injectivité de $\psi$), l'application $(w_a) \mapsto \sum_a w_a\Theta^a$ est une surjection d'un module libre de rang $p^{\nu+1}$ sur un module libre de même rang, donc une bijection : sur un anneau commutatif, un endomorphisme surjectif d'un module de type fini est injectif.

\emph{Le lemme et ses conséquences.} $S_{c(\nu)}$ est un idéal qui contient $\Theta_0 = \Lambda_0 - p$, donc contient $(\Lambda_0 - p)$ : c'est la nécessité. La suffisance (théorème précédent) donne l'inclusion inverse. L'unicité des coordonnées dans la base des $\Theta^a$ donne alors (2), puis (3). Pour (4), on applique (2) à $p^k = p^k\,\Theta^0$ : il faut et il suffit que $p^{c(\nu)}$ divise $p^k$. Pour (5), $W/p^kW$ est de longueur $k$, et l'on compte : si $a_0 \neq 0$, l'ordre est $0$, et si $a_0 = 0$, l'ordre est celui de $(a_1, \ldots, a_\nu)$ augmenté de $1$. Par récurrence sur $\nu$, $\sum_a \operatorname{ord}(a) + \nu + 1 = 1 + p + \cdots + p^\nu + c(\nu)$.
\end{proof}

\noindent L'énoncé tient. La seule propriété des $q_i$ dont la nécessité ait besoin est $p \mid q_i$. La longueur $p + \cdots + p^\nu + pm$ vaut, par télescopage, la formule $c(\nu) + \sum_{i=1}^{\nu} i(p-1)p^{\nu-i}$ de la lecture ; pour $p = 2$ et $\nu = 1$, on retrouve la longueur $4$ et $c(1) = 3$ de la note de la lecture. Pour les $\lambda_i$ usuels, définis par $\lambda_i\,(p^i)! = p^{p^i}$, on a $m = p^\nu - v_p((p^\nu)!)$, et pour $W = \mathbf Z_p$ l'ordre de $1$ est exactement $p^{c(\nu)}$. Lean : \texttt{normalForm}, \texttt{tmono\_linearIndependent}, \texttt{span\_tmono}, \texttt{WνEquiv}, \texttt{p\_pow\_eq\_zero\_iff}, \texttt{length\_Wν}, \texttt{length\_Wν\_eq} ; pour les étapes, \texttt{Θ\_pow\_castSucc} et \texttt{Θ\_pow\_last} (la retenue), \texttt{Θ\_mul\_tmono\_mem} et \texttt{mul\_mem\_S} (l'idéal), \texttt{mono\_linearIndependent}, \texttt{Kp\_le\_S} (la nécessité), \texttt{S\_le\_Kp}, \texttt{sum\_ord} (le dénombrement) ; pour les $\lambda_i$ usuels, \texttt{exists\_lamStd}, \texttt{p\_pow\_eq\_zero\_iff\_std}, \texttt{length\_Wν\_std} et \texttt{padicInt\_Wν}, dans \href{\leanblob/RingTheory/Folder5.lean}{\texttt{Folder5.\allowbreak{}lean}}.

Reste hors de la vérification le lemme de la page~7 :

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 7, les quotients $W^{(\nu,r)}$\piste{5-universal-artinian-pd-normal-form}]\nonverifie
Pour $1 \leq r \leq \nu$, soit $W^{(\nu,r)}$ le quotient de $W^{(\nu)}$ par $\Theta_1, \ldots, \Theta_r$. Alors $\sum w_a\Theta^a$ est dans $(\Theta_0, \ldots, \Theta_r)$ si et seulement si $w_a \in p^{i-r}W$ lorsque le premier exposant non nul $a_i$ a un indice $i > r$, et $w_0 \in p^{c(\nu)-r}W$.
\end{theoreme*}
\end{encadre}
{\small La forme normale de $W^{(\nu)}$ est démontrée ci-dessus. Pour les quotients $W^{(\nu,r)}$, l'édition n'a fait qu'une vérification à la machine, pour quelques $(p, \nu)$.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 49 et 50, dualité étale pour les sites annelés\pisteresolue{5-deligne-letter-ringed-duality}]\nonverifie
Soient $f : (X, B) \to (Y, A)$ un morphisme lisse compactifiable de sites annelés, $A$ un faisceau d'anneaux sur $Y$ tué par un entier $n$ premier aux caractéristiques résiduelles, et $B$ un faisceau d'anneaux muni de $f^{-1}(A) \to B$. La dualité étale vaut pour $f$, avec $f^!(K) = R\mathrm{Hom}_{f^{-1}(A)}(B, f^{-1}(K) \otimes T_{X/Y}[2d])$, et se ramène aux cas $f^{-1}(A) \simeq B$ et $f = \mathrm{id}$. La lettre du 10~décembre~1965 l'énonce sans démonstration.
\end{theoreme*}
\end{encadre}
{\small Mathlib n'a pas la dualité étale. On se reportera aux notes de Grothendieck (\lot{5}{3}{49}).\par}
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, non démontrées ici :
\begin{itemize}\small\setlength{\itemsep}{0pt}
\item Cote~8 : quand $\pi A$ a des puissances divisées, le relèvement de Lubin--Tate existe et est unique par la seule théorie des déformations cristallines ; sans puissances divisées, l'argument donne l'unicité à isogénie près. La lecture de la page est à vérifier sur le fac-similé. Mathlib n'a pas la théorie des déformations cristallines. On se reportera aux notes de Grothendieck (\lot{8}{3}{43}).\piste{8-lubin-tate-via-hodge-filtration}
\item Cote~8 : deux groupes de Barsotti--Tate de dimension un et de hauteur $[K : \mathbf Q_p]$ sur $\mathbf F_q$, munis d'une action de $A$, sont isogènes si et seulement si $\varpi = \varpi'$, et $\mathrm{Hom}_A(G_0, G'_0)$ est alors explicite. La lecture de la page est à vérifier sur le fac-similé. D'après la révision du 4 décembre 2026 sur le fac-similé, passe machine non contrôlée par un lecteur, la page~41 écrit le critère \q{$\pi = \pi'$}, avec l'uniformisante $\pi$ du triplet de la page~39 ; en dimension un $F^f = \pi$, et les deux formes coïncident. Mathlib n'a pas les groupes de Barsotti--Tate. On se reportera aux notes de Grothendieck (\lot{8}{2}{39} pour la proposition et le critère général des homomorphismes, \lot{8}{3}{41} pour l'énoncé en dimension un).\piste{8-dim-one-A-module-homs}
\end{itemize}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 1 et 4 à 7, valeurs propres unités de la cohomologie évanescente\piste{4-vanishing-unit-root-bound}]\nonverifie
On admet le théorème de Lefschetz faible cristallin avec torsion. Pour une section hyperplane lisse $Y$ d'une variété projective lisse $X$ de dimension $n$ sur un corps parfait de caractéristique $p$, le nombre de valeurs propres du Frobenius qui sont des unités $p$-adiques sur la cohomologie cristalline évanescente est au moins le rang $F$-semi-simple de la cohomologie cohérente évanescente $\operatorname{Coker}(H^{n-1}(X, \mathcal O_X) \to H^{n-1}(Y, \mathcal O_Y))$, le défaut étant mesuré par la $p$-torsion de $H^n_{\mathrm{cris}}(X)$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 1 et 4 à 6). Le titre dit l'estimation \q{heuristique}, et l'énoncé~8.4.4~a) de la page~1 y est sans argument. Mathlib n'a pas la cohomologie cristalline. On se reportera aux notes de Grothendieck (\lot{4}{1}{1}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 52 à 56, modules des variétés abéliennes ordinaires\piste{6-ordinary-moduli-complete-intersection}]\nonverifie
Pour une polarisation de degré quelconque, divisible par $p$ compris, l'anneau local en un point du schéma de modules des variétés abéliennes ordinaires polarisées en caractéristique~$p$ (degré de polarisation fixé, structure de niveau de Jacobi) est d'intersection complète et localement irréductible, et le schéma réduit est lisse : les modules formels des couples d'extensions compatibles forment le noyau d'un homomorphisme $\alpha - \beta$ de tores formels.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète : ils donnent le noyau de $\alpha - \beta$, mais le texte des pages 52 à 56 est en grande partie illisible et reconstitué, et l'hypothèse que $M_0$ est étale est ajoutée par l'édition.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 49 et 50, un groupe formel hors des variétés abéliennes\piste{6-formal-group-not-in-abelian-variety}]\nonverifie
Soient $k$ un corps fini et $E$ une courbe elliptique supersingulière sur $k$ dont tous les endomorphismes sont définis sur~$k$. La torsion du groupe formel de $E$ par une unité $\theta$ de $\mathrm{End}(E) \otimes \mathbf Z_p$ de norme réduite transcendante donne une forme de $G_{1,1}$ qui ne se plonge dans le groupe formel d'aucune variété abélienne sur $k$ ni sur aucune extension finie de~$k$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète : ils donnent l'obstruction, d'après Weil, et disent \q{facile} l'existence de~$\theta$, qu'ils ne montrent pas. L'arithmétique de l'argument est démontrée dans l'encadré suivant ; les groupes formels, la torsion et le théorème de Weil ne le sont pas.\par}

\begin{encadre}
\begin{enonce}[D'après les pages 49 et 50, l'arithmétique de l'argument\piste{6-formal-group-not-in-abelian-variety}]\verifie[\leanblobmain]{NumberTheory/Folder6}
Soit $p$ un nombre premier.
\begin{enumerate}
\item Pour un anneau intègre dénombrable $R$ ($\mathbf Z$ ou $\mathbf Q$), les unités de $\mathbf Z_p$ algébriques sur $R$ forment un ensemble dénombrable, et $\mathbf Z_p^*$ n'est pas dénombrable ; en particulier $\mathbf Z_p^*$ contient une unité transcendante sur~$\mathbf Q$.
\item Soient $K$ un corps contenant $\mathbf Q$, $A$ un monoïde et $\det : A \to K$ un morphisme de monoïdes multiplicatifs. Si $\det\varphi$ est algébrique sur $\mathbf Q$ et non nul, et si $\det\bigl((\theta\varphi)^n\bigr)$ est algébrique pour un entier $n \geq 1$, alors $\det\theta$ est algébrique.
\item Si $p$ est impair, pour toutes unités $u$, $v$ de $\mathbf Z_p$, il existe $x, y \in \mathbf Z_p$ tels que $v = x^2 - u y^2$.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) La sphère unité $\lVert x \rVert = 1$ de $\mathbf Q_p$ est ouverte, la norme étant ultramétrique ; elle a donc le cardinal de $\mathbf Q_p$, au moins celui du continu, et c'est l'image de $\mathbf Z_p^*$. Les éléments de $\mathbf Q_p$ algébriques sur $R$ sont dénombrables, puisque $R$ l'est (\texttt{countable\_setOf\_isAlgebraic}, \texttt{uncountable\_units}, \texttt{exists\_transcendental\_unit}). (2) Dans $K$, si $a \neq 0$ est algébrique, $ta$ l'est si et seulement si $t$ l'est (\texttt{isAlgebraic\_of\_mul\_isAlgebraic}, \texttt{transcendental\_mul\_isAlgebraic}). Or $\det\bigl((\theta\varphi)^n\bigr) = (\det\theta \cdot \det\varphi)^n$, et une racine $n$-ième d'un nombre algébrique est algébrique (\texttt{isAlgebraic\_det\_of\_twist}). Pour $n = 1$, c'est le \q{$\det\varphi' = \det\varphi \cdot \det\theta$ serait algébrique, donc $\det\theta$ aussi} de la page~50 ; pour $n \geq 1$, l'extension finie de $k$ de la lecture, qui remplace $\varphi' = \theta\varphi$ par une puissance. La contraposée est la forme sous laquelle la page s'en sert : si $\det\theta$ est transcendant, aucune puissance du Frobenius tordu n'a de déterminant algébrique (\texttt{transcendental\_det\_twist\_pow}). (3) Modulo $p$, les $(p+1)/2$ valeurs de $x^2$ et les $(p+1)/2$ valeurs de $v + u y^2$ se rencontrent ; la solution se relève par le lemme de Hensel le long de la coordonnée non nulle modulo~$p$, $2$ étant inversible (\texttt{exists\_sq\_eq\_of\_toZMod\_eq\_sq}, \texttt{exists\_sq\_sub\_mul\_sq\_eq}). Pour $u$ non carré, $x^2 - u y^2$ est la norme de $x + y\sqrt u$ depuis $\mathbf Z_p[\sqrt u]$, anneau des entiers de l'extension quadratique non ramifiée de $\mathbf Q_p$ : cette norme envoie les unités sur~$\mathbf Z_p^*$.

Le point~(1) donne l'unité transcendante que la lecture invoque en note à la page~50 ; le point~(3) est la surjectivité de la norme réduite $\mathcal A^* \to \mathbf Z_p^*$ restreinte à un sous-anneau quadratique. Ne sont pas formalisés les groupes formels, les formes de $G_{1,1}$, la torsion du groupe formel de $E$ par $\theta$ et son Frobenius $\theta\varphi$, ni le plongement dans le groupe formel d'une variété abélienne ; le théorème de Weil est une hypothèse, l'algébricité de $\det(\varphi'^n)$. L'ordre de quaternions $\mathcal A = \mathrm{End}(E) \otimes \mathbf Z_p$, sa norme réduite et le plongement de $\mathbf Z_p[\sqrt u]$ dans $\mathcal A$ manquent à mathlib, et le cas $p = 2$ n'est pas traité.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 47 et 48, même groupe formel, non isogènes\piste{6-same-formal-group-not-isogenous}]\nonverifie
Sur un corps algébriquement clos de caractéristique~$p$, il existe des surfaces abéliennes simples de même groupe formel $\hat{\mathbf G}_m \times G_{1,1}$ qui ne sont pas isogènes.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète : la discrétude de la classe d'isogénie n'y est pas justifiée, et la page~48 affirme à tort que toute surface isogène à un produit $E \times F$ est isomorphe à un produit $E' \times F'$ (le quotient de $E \times F$ par le graphe d'un isomorphisme $E[\ell] \simeq F[\ell]$, $\ell \neq p$, ne l'est pas), d'où elle tire un ouvert de surfaces simples. Le lieu non simple n'est qu'une réunion dénombrable de courbes définies sur $\overline{\mathbf F}_p$, ce qui suffit à l'argument : un point de degré de transcendance~$2$ est simple. La page compte ces familles \q{de dim 1 au plus}, chiffre douteux (révision du 4 décembre 2026 sur le fac-similé, passe machine ; le lecteur, Michel Hua, n'a pas pu trancher entre 1 et 2, \#265 ; la première lecture donnait~$2$).\par}

\begin{encadre}
\begin{enonce}[D'après la note de la lecture à la page 48, le polynôme de Weil $T^4 + T^3 + 5T + 25$\piste{6-same-formal-group-not-isogenous}]\verifie[\leanblobmain]{NumberTheory/Folder6WeilPolynomial}
Soit $P = T^4 + T^3 + 5T + 25$.
\begin{enumerate}
\item $P$ est irréductible sur $\mathbf Z$ et sur $\mathbf Q$.
\item Toute racine complexe de $P$ est de module $\sqrt 5$.
\item Sur $\mathbf Z_5$, $P = (T - \alpha)(T - \beta)(T^2 + bT + c)$ avec $\lVert\alpha\rVert = 1$, $\lVert\beta\rVert = 5^{-1}$, $\lVert b\rVert \leq 5^{-1}$ et $\lVert c\rVert = 5^{-1}$ ; dans $\overline{\mathbf Q}_5$, les racines de $P$, comptées avec multiplicité, sont de normes $1$, $5^{-1}$, $5^{-1/2}$ et $5^{-1/2}$, c'est-à-dire de pentes $0$, $1$, $\tfrac12$ et $\tfrac12$.
\item Pour toute racine $\pi$ de $P$ dans un corps contenant $\mathbf Q$ et tout $n \geq 1$, $[\mathbf Q(\pi^n) : \mathbf Q] = 4$.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) $4P = (2T^2 + T - 8)^2 + 31T^2 + 36T + 36$ est strictement positif sur tout anneau ordonné, donc $P$ n'a pas de racine entière ; un produit de deux facteurs unitaires de degré~$2$ est exclu sur les coefficients, et le lemme de Gauss passe à $\mathbf Q$ (\texttt{weilPoly\_pos}, \texttt{irreducible\_weilPoly}, \texttt{irreducible\_map\_weilPoly}). (2) Avec $x = z + 5/z$, $P(z)/z^2 = x^2 + x - 10$ ; les deux valeurs de $x$ sont réelles et vérifient $x^2 < 20$, de sorte que $z^2 - xz + 5 = 0$ a deux racines complexes conjuguées de produit~$5$ (\texttt{norm\_eq\_sqrt\_five}). (3) Le lemme de Hensel en $-1$, pour $P$ ($P(-1) = 20$, $P'(-1) = 4$) puis pour $P(5S)/25$ (valeur $20$, dérivée $-84$), donne $\alpha$ et $\beta$ ; le quotient est un facteur quadratique d'Eisenstein, dont les racines $r$ vérifient $\lVert r\rVert^2 = 5^{-1}$ (\texttt{exists\_factorization}, énoncé par ses quatre identités de coefficients, \texttt{roots\_weilPoly\_padicAlgCl}). (4) Le degré de $\pi^n$ divise~$4$, et les puissances $n$-ièmes des racines de normes $1$, $5^{-1}$ et $5^{-1/2}$ dans $\overline{\mathbf Q}_5$ sont trois racines distinctes de son polynôme minimal (\texttt{natDegree\_minpoly\_pow}, \texttt{finrank\_adjoin\_pow}).

Ajouté le 5 décembre 2026. C'est le noyau arithmétique de l'argument corrigé, pour $p = 5$ : la lecture y invoque la théorie de Honda--Tate pour avoir une surface abélienne simple de $p$-rang~$1$ sur $\mathbf F_p$, et sa note donne $P$ pour témoin. Le point~(2) dit que $P$ est un polynôme de $5$-Weil ; les pentes de~(3) donneraient le $p$-rang~$1$ ; (1) et~(4) donneraient la simplicité sur $\mathbf F_5$ et sur ses extensions finies, le Frobenius sur $\mathbf F_{5^n}$ étant $\pi^n$. Mathlib n'a pas de polygones de Newton : les pentes sont énoncées par les normes des racines. Ne sont pas formalisés la théorie de Honda--Tate, de sorte qu'aucune surface abélienne n'est produite, la famille de Manin et son lieu non simple, le quotient de $E \times F$ qui n'est pas un produit, ni l'argument par le degré de transcendance. Le théorème encadré plus haut reste non démontré (\lot{6}{3}{48}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 39 à 44 et 48 à 56, propriété universelle des complexes libres\piste{137-perfect-complexes-universal-sigma-exact}]\nonverifie
Soient $\mathcal P$ la catégorie $k$-linéaire des complexes bornés de $k$-modules libres de type fini, $\Sigma$ les suites exactes courtes scindées degré par degré et $\mathbb C^\bullet$ le complexe des disques. Pour toute catégorie $\mathcal B$ $k$-additive karoubienne munie d'une classe $\Sigma$ de suites exactes où tout morphisme a un $\Sigma$-noyau, $F \mapsto F(\mathbb C^\bullet)$ est une équivalence entre les foncteurs $k$-linéaires $\mathcal P \to \mathcal B$ qui envoient $\Sigma$ sur des suites exactes à gauche et les complexes de cochaînes de $\mathcal B$ ; les foncteurs $\Sigma$-exacts y correspondent aux $\Sigma$-résolutions.
\end{theoreme*}
\end{encadre}
{\small L'encadré suit la forme de la page~55 ; la page~50 hésite et biffe \q{équivalence} pour \q{pleinement fidèle}. Elle pose $\mathcal B$ $k$-additive et $\Sigma$ une famille de suites exactes \q{où toute flèche a un $\Sigma$-noyau}, lecture de la révision du 4~décembre 2026 sur le fac-similé confirmée par le lecteur (Michel Hua, \#266) ; la première transcription lisait \q{où tout projecteur a un noyau}. Les feuillets en esquissent une démonstration incomplète : les propositions 1 à 3 et la preuve des pages 52 à 55 sont en formules, et la page~52 note en marge \q{il faut condition de platitude ?}. La pleine fidélité, première moitié de a) et forme retenue par la page~50, est vérifiée en Lean et énoncée ci-dessous ; l'essentielle surjectivité (seconde moitié de a), là où servent les noyaux de $\mathcal B$) l'est aussi, pour $\mathcal B$ munie de noyaux et de sommes directes finies, dans le troisième encadré ; la forme karoubienne à classe $\Sigma$ de l'énoncé et b) ne le sont pas.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 40 et 50 à 55, la pleine fidélité\piste{137-perfect-complexes-universal-sigma-exact}]\verifie{CategoryTheory/Folder137}
Soient $k$ un anneau commutatif, $\mathcal P$ la catégorie des complexes de chaînes de $k$-modules libres de type fini, en degrés $\geqslant 0$ et nuls en grand degré, $\Sigma$ la classe des suites $0 \to L' \to L \to L'' \to 0$ exactes en chaque degré, et $\mathbb C^\bullet$ le complexe des disques, $\mathbb C^n = (k \xrightarrow{\mathrm{id}} k)$ en degrés $n+1$, $n$. Alors :
\begin{enumerate}
\item (proposition~1, page~40) $\mathrm{End}(\mathbb C^n) = k \cdot \mathrm{id}$, $\mathrm{Hom}(\mathbb C^n, \mathbb C^{n+1}) = k \cdot d^n$, et $\mathrm{Hom}(\mathbb C^n, \mathbb C^j) = 0$ pour $j \notin \{n, n+1\}$ ; en particulier $d^{n+1} d^n = 0$ ;
\item pour toute catégorie $k$-linéaire $\mathcal B$, sans hypothèse de noyaux, le foncteur $F \mapsto F(\mathbb C^\bullet)$, des foncteurs $k$-linéaires $\mathcal P \to \mathcal B$ qui envoient chaque suite de $\Sigma$ sur un diagramme noyau $0 \to F(L') \to F(L) \to F(L'')$ vers les complexes de cochaînes de $\mathcal B$, est pleinement fidèle.
\end{enumerate}
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} (1) Un morphisme $f : \mathbb C^n \to X$ est déterminé par l'image du générateur $1$ en degré $n+1$, sa composante de degré $n$ s'en déduisant par la différentielle ; dans $\mathbb C^j$ cette image vit dans $(\mathbb C^j)_{n+1}$, qui vaut $k$ pour $j = n$ (sommet) ou $j = n+1$ (base) et $0$ sinon. (2) Tout $L$ s'insère dans une suite de $\Sigma$
\[
\begin{gathered}
0 \to L \xrightarrow{\iota} I(L) \xrightarrow{\pi} L[1] \to 0, \qquad I(L)_m = L_m \oplus L_{m-1},\\
d(a, b) = (b, 0),\quad \iota(a) = (a, da),\quad \pi(a, b) = b - da,
\end{gathered}
\]
où $I(L)$, le cône de l'identité, est somme finie de disques : si $(b)$ parcourt une base de chaque $L_n$, $\sum_{n, b} p_{n,b}\, e_{n,b} = \mathrm{id}_{I(L)}$, avec $e_{n,b} : \mathbb C^n \to I(L)$ envoyant le générateur sur $(0, b)$ et $p_{n,b} : I(L) \to \mathbb C^n$ donné par la coordonnée $b^*$. Soient $F$, $G$ deux foncteurs comme dans l'énoncé et $\varphi : F(\mathbb C^\bullet) \to G(\mathbb C^\bullet)$ un morphisme de complexes. Par (1), $\varphi$ commute à toute flèche entre disques, $c\cdot\mathrm{id}$, $c \cdot d^n$ ou $0$, puisque $F$ et $G$ sont $k$-linéaires. On pose $\Phi_{I(L)} = \sum_{n,b} G(e_{n,b})\,\varphi_n\,F(p_{n,b})$ ; en insérant les deux décompositions de l'identité, $\Phi$ commute à toute flèche $I(L) \to I(M)$ et à toute flèche $\mathbb C^n \to I(M)$. Comme $G$ envoie la suite ci-dessus sur un diagramme noyau, $G(\iota)$ est un monomorphisme noyau de $G(\pi)$ ; la flèche $\Phi_{I(L)} F(\iota)$ est tuée par $G(\pi)$, car après le monomorphisme $G(\iota_{L[1]})$ elle devient $\Phi_{I(L[1])} F(\iota_{L[1]} \pi \iota) = 0$. Elle se relève donc en $\eta_L : F(L) \to G(L)$. La naturalité de $\eta$ vient de $\iota_M g = I(g)\,\iota_L$, où $I(g) = g \oplus g$ ; on a $\eta_{\mathbb C^n} = \varphi_n$ en appliquant la commutation de $\Phi$ à $\iota : \mathbb C^n \to I(\mathbb C^n)$. C'est la plénitude. La fidélité suit de même : une transformation $\eta$ vaut $\Phi$ sur $I(L)$ par la décomposition, puis est déterminée sur $L$ par le monomorphisme $G(\iota)$. Le doute marginal de la page~52 (\q{il faut condition de platitude ?}) ne se pose pas pour cette moitié : on n'y utilise ni noyaux dans $\mathcal B$, ni platitude, ni la caractérisation par récurrence sur la longueur des pages 53 et 54, que la suite du cône remplace. Lean (\href{\leanblob/CategoryTheory/Folder137.lean}{\texttt{Folder137.\allowbreak{}lean}}) définit $\mathcal P$ (\texttt{Perf}), les disques (\texttt{disc}, \texttt{dmap}, \texttt{univ}), $\Sigma$ (\texttt{IsSigma}) et les foncteurs $\Sigma$-exacts à gauche (\texttt{SigmaLeftExact}, \texttt{Lex}), et démontre (1) (\texttt{disc\_endo}, \texttt{disc\_succ}, \texttt{disc\_zero}), la suite du cône et sa décomposition (\texttt{isSigma\_cone}, \texttt{total}) et (2) (\texttt{\(\rho\)FullyFaithful}, avec \texttt{discNat}, \texttt{phi\_nat}, \texttt{extend}). L'essentielle surjectivité fait l'objet de l'encadré suivant ; ne sont pas démontrés la partie b), les propositions 2 et 3 (pages 42 à 44) et la version cosimpliciale des pages 45 et 46.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 50 à 55, l'essentielle surjectivité\piste{137-perfect-complexes-universal-sigma-exact}]\verifie{CategoryTheory/Folder137}
Avec les notations de l'encadré précédent, soit $\mathcal B$ une catégorie $k$-linéaire munie de noyaux et de sommes directes finies. Pour tout complexe de cochaînes $C^\bullet$ de $\mathcal B$, il existe un foncteur $k$-linéaire $\sigma(C^\bullet) : \mathcal P \to \mathcal B$, qui envoie chaque suite de $\Sigma$ sur un diagramme noyau, tel que $\sigma(C^\bullet)(\mathbb C^\bullet) \simeq C^\bullet$. Par conséquent $F \mapsto F(\mathbb C^\bullet)$ est une équivalence de catégories.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Pour un objet $T$ de $\mathcal B$, $M^\bullet = \mathrm{Hom}(T, C^\bullet)$ est un complexe de $k$-modules ; soit $\Phi_T(L) \subset \prod_n L_n \otimes_k M^n$ l'ensemble des familles $(z_n)$ telles que $(1 \otimes d)\, z_n = (d \otimes 1)\, z_{n+1}$ dans $L_n \otimes M^{n+1}$. Comme $L_n \otimes M = \mathrm{Hom}_k(L_n^\vee, M)$ pour $L_n$ libre de type fini, ce sont les morphismes de complexes $L^\vee \to M^\bullet$, c'est-à-dire les cycles de degré $0$ de $\underline{\mathrm{Hom}}^\bullet_k(L^\bullet, C^\bullet)$ vus à travers $T$ ; on définit $\sigma(C^\bullet)(L)$ comme un objet qui représente $T \mapsto \Phi_T(L)$. (i) $\Phi_T$ est exact à gauche sur $\Sigma$ : une suite de $\Sigma$ est scindée en chaque degré, $L''_n$ étant libre, donc reste exacte après $- \otimes_k M^n$ ; un élément de $\Phi_T(L)$ tué dans $\Phi_T(L'')$ provient d'un unique élément de $\Phi_T(L')$, la condition de cycle se transportant par injectivité. (ii) Le disque $\mathbb C^n$ est représenté par $C^n$ : un cycle de $\mathbb C^n$ est déterminé par sa composante de degré $n$, $x \in \mathrm{Hom}(T, C^n)$, celle de degré $n+1$ valant $dx$ ; par cette identification, $d^n$ correspond à la différentielle de $C^\bullet$. (iii) $I(L)$ est représenté par la somme directe finie $\bigoplus_{n,b} C^n$, car à la relation $\sum_{n,b} p_{n,b}\, e_{n,b} = \mathrm{id}$ s'ajoute l'orthogonalité $p_{m,c}\, e_{n,b} = \delta_{(n,b),(m,c)}$. (iv) $L$ est représenté par le noyau de la flèche $\sigma(I(L)) \to \sigma(I(L[1]))$ qui représente $I(L) \xrightarrow{\pi} L[1] \xrightarrow{\iota} I(L[1])$, par (i) appliqué aux suites du cône de $L$ et de $L[1]$. Les flèches de $\sigma(C^\bullet)$ s'obtiennent par Yoneda ; la $k$-linéarité et l'exactitude à gauche sur $\Sigma$ se lisent sur $\Phi$, et $\sigma(C^\bullet)(\mathbb C^n) \simeq C^n$, compatiblement aux différentielles, parce que deux objets qui représentent le même foncteur sont isomorphes. Il n'y a pas de récurrence sur la longueur ni de platitude. Les sommes directes finies sont nécessaires en plus des noyaux que nomme la page~50 : un foncteur $k$-linéaire envoie $\mathbb C^0 \oplus \mathbb C^0$ sur une somme directe $F(\mathbb C^0) \oplus F(\mathbb C^0)$, qui n'existe pas dans la sous-catégorie pleine $\{0, k\}$ des $k$-espaces vectoriels ($k$ un corps), laquelle a des noyaux ; le complexe réduit à $k$ en degré $0$ n'y est donc pas de la forme $F(\mathbb C^\bullet)$ (argument de l'édition, non formalisé). Lean (\href{\leanblob/CategoryTheory/Folder137.lean}{\texttt{Folder137.\allowbreak{}lean}}) définit $\Phi$ (\texttt{Phi}, \texttt{PhiMap}, \texttt{PhiPre}) et la représentabilité (\texttt{Rep}), et démontre (i) (\texttt{PhiMap\_injective}, \texttt{PhiMap\_exact}), (ii) (\texttt{discRep}, \texttt{discRep\_d}), (iii) (\texttt{eDec\_pDec\_self}, \texttt{eDec\_pDec\_ne}, \texttt{coneRep}) et (iv) (\texttt{kerRep}) ; il en tire $\sigma(C^\bullet)$ (\texttt{\(\sigma\)Fun}, \texttt{\(\sigma\)\_sigmaLeftExact}, \texttt{\(\sigma\)Lex}), l'isomorphisme $\sigma(C^\bullet)(\mathbb C^\bullet) \simeq C^\bullet$ (\texttt{\(\sigma\)Iso}) et, avec \texttt{\(\rho\)FullyFaithful}, l'équivalence (\texttt{\(\rho\)Equivalence}). Ne sont pas démontrés : la forme karoubienne à classe $\Sigma$ de suites exactes de $\mathcal B$ du premier encadré, la partie b), les propositions 2 et 3 (pages 42 à 44) et la version cosimpliciale des pages 45 et 46.\par}

\begin{encadre}
\begin{conjecture*}[Grothendieck, pages 16 à 18, un site $p$-adique sans puissances divisées\pisteresolue{7-noninfinitesimal-site}]
Soit $X_0$ un schéma sur un corps parfait $k$ de caractéristique $p$. La cohomologie du site des $W$-schémas formels affines $p$-adiquement complets $\operatorname{Spf} B$ munis d'une surjection $B \to A_0$ sur l'anneau d'un ouvert affine de $X_0$, de noyau nilpotent modulo $p$, sans puissances divisées ni surconvergence, est une cohomologie $p$-adique : elle redonne la cohomologie de Washnitzer--Monsky pour $X_0$ lisse affine, et $H_{\mathrm{DR}}(X/W)$ modulo la torsion quand $X_0$ a un relèvement propre et lisse $X$.
\end{conjecture*}
\end{encadre}
{\small Mathlib n'a pas de cohomologie $p$-adique des schémas. On se reportera aux notes de Grothendieck (\lot{7}{1}{16}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 74 à 83, catégories polynomiales\piste{137-polynomial-categories-pd-tensor-categories}]\nonverifie
Les catégories polynomiales strictes, catégories à produits finis munies d'une sous-catégorie additive de flèches de degré un et d'une graduation des $\mathrm{Hom}$ par l'homogénéité sous les scalaires, sont équivalentes aux $\otimes$-pd-catégories, catégories monoïdales symétriques additives munies d'un foncteur gradué exponentiel $\Gamma^*$ et de flèches $\alpha_{p,q} : \Gamma^{pq} \to \Gamma^p\Gamma^q$ ; le passage inverse est $\mathbf P_p(X, Y) = \mathrm{Hom}(\Gamma^p X, Y)$.
\end{theoreme*}
\end{encadre}
{\small La page~83 affirme l'équivalence sans la démontrer : \q{Les deux notions sont donc équivalentes}. Mathlib n'a aucune des deux notions. L'équivalence complète, avec les produits, l'additivité, les multidegrés, le produit tensoriel strict et la formule exponentielle, n'est pas vérifiée en Lean ; son c\oe ur, la partie qui porte le passage inverse $\mathbf P_p(X, Y) = \mathrm{Hom}(\Gamma^p X, Y)$ et la règle de composition, l'est, et il est énoncé ci-dessous. On se reportera aux notes de Grothendieck (\lot{137}{4}{74}).\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 77 à 83, forme réduite par l'édition, le c\oe ur de l'équivalence\piste{137-polynomial-categories-pd-tensor-categories}]\verifie{CategoryTheory/Folder137}
Soit $\mathcal C$ une catégorie, celle des flèches de degré un. Appelons \emph{catégorie polynomiale sur $\mathcal C$} la donnée d'ensembles $\mathbf P_n(X, Y)$, d'une composition $\mathbf P_p(X, Y) \times \mathbf P_q(Y, Z) \to \mathbf P_{qp}(X, Z)$ associative, d'identités de degré un, et d'une bijection $\mathrm{Hom}_{\mathcal C}(X, Y) \simeq \mathbf P_1(X, Y)$ compatible à la composition ; elle est \emph{représentable} si chaque foncteur $Y \mapsto \mathbf P_n(X, Y)$ sur $\mathcal C$ est représenté par un objet $\Gamma^n X$ et une flèche universelle $\gamma_n \in \mathbf P_n(X, \Gamma^n X)$. Appelons \emph{structure à puissances divisées sur $\mathcal C$} la donnée de foncteurs $\Gamma^n : \mathcal C \to \mathcal C$, de transformations naturelles $\alpha_{p,q} : \Gamma^{pq} \to \Gamma^p\Gamma^q$, d'un isomorphisme $\varepsilon : \Gamma^1 \simeq \mathrm{id}$, satisfaisant le carré d'associativité de la page~80 et les conditions d'unité $(**)$. Alors :
\begin{enumerate}
\item d'une structure à puissances divisées, $\mathbf P_p(X, Y) = \mathrm{Hom}(\Gamma^p X, Y)$ avec $g \circ f = g \circ \Gamma^q(f) \circ \alpha_{q,p}$ fait une catégorie polynomiale représentable, par $\Gamma^n X$ et $\gamma_n = \mathrm{id}$ ; si $\mathcal C$ est additive, cette composition est additive en $g$ ;
\item d'une catégorie polynomiale représentable, les $\Gamma^n$ sont des foncteurs, les $\alpha_{p,q}$ définis par la factorisation de $\gamma_p \circ \gamma_q$ sont naturels, $\Gamma^1 \simeq \mathrm{id}$, et le carré de la page~80 et $(**)$ sont vrais ;
\item les deux passages sont inverses l'un de l'autre : le premier suivi du second redonne exactement $\Gamma$, $\alpha$ et $\varepsilon$ ; le second suivi du premier redonne la catégorie polynomiale de départ à isomorphisme près, par $\varphi \mapsto \varphi \circ \gamma_p$.
\end{enumerate}
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Une structure à puissances divisées est une comonade graduée par le monoïde multiplicatif $(\mathbf N, \cdot)$, et la catégorie polynomiale qu'elle définit en est la catégorie de Kleisli. (1) L'associativité de la composition des pages~81 et~82 est ce qui demande la naturalité de $\alpha$ : dans $h \circ (g \circ f)$ et $(h \circ g) \circ f$, on fait passer $\Gamma^{rq}(f)$ à travers $\alpha_{r,q}$ par naturalité, et il reste à comparer $\alpha_{r,q} \circ \alpha_{rq,p}$ et $\Gamma^r(\alpha_{q,p}) \circ \alpha_{r,qp}$, qui est le carré de la page~80. Les unités sont $(**)$ et la naturalité de $\varepsilon$. La représentabilité est immédiate : $\varphi \circ \gamma_n = \alpha_{1,n} \circ \varepsilon \circ \varphi = \varphi$, par $(**)$. (2) Tout se lit à travers la bijection $\varphi \mapsto \varphi \circ \gamma_n$ de $\mathrm{Hom}(\Gamma^n X, Y)$ sur $\mathbf P_n(X, Y)$ : on définit $\Gamma^n(f)$ par $\Gamma^n(f) \circ \gamma_n = \gamma_n \circ f$, $\alpha_{p,q}$ par $\alpha_{p,q} \circ \gamma_{pq} = \gamma_p \circ \gamma_q$ (la page~80 : \q{ce qui revient au même}), et $\varepsilon$ par $\varepsilon \circ \gamma_1 = \mathrm{id}$. Chaque identité à démontrer, fonctorialité, naturalité, carré, unités, devient après composition avec le $\gamma$ convenable une égalité entre composés de $\gamma$, qui découle de l'associativité de $\mathbf P$ ; par exemple les deux côtés du carré deviennent $\gamma_p \circ \gamma_q \circ \gamma_r$, parenthésé de deux façons. L'inverse de $\varepsilon$ est la flèche de degré un qui correspond à $\gamma_1$. (3) Dans le premier passage, $\varphi \mapsto \varphi \circ \gamma_n$ est l'identité ; le second passage reconstruit donc $\Gamma$, $\alpha$ et $\varepsilon$ à partir de $\gamma_n = \mathrm{id}$, et les retrouve par $(**)$. Dans l'autre sens, la bijection $\varphi \mapsto \varphi \circ \gamma_p$ envoie $g \circ \Gamma^q(f) \circ \alpha_{q,p}$ sur $(g \circ \gamma_q) \circ (f \circ \gamma_p)$, par le même calcul. Rien n'utilise l'additivité, le produit tensoriel ni la formule exponentielle : le c\oe ur de l'équivalence vaut pour une catégorie $\mathcal C$ quelconque, et la règle de composition de la page~82 est forcée par la représentabilité. Les degrés sont portés par une équation $pq = n$, ce qui évite toute conversion d'indices. Lean (\href{\leanblob/CategoryTheory/Folder137.lean}{\texttt{Folder137.\allowbreak{}lean}}) définit les deux notions (\texttt{PDCategory}, \texttt{PolynomialCategory}, \texttt{PolynomialCategory.\allowbreak{}Representation}) et démontre (1) (\texttt{PDCategory.\allowbreak{}toPoly}, \texttt{PDCategory.\allowbreak{}representation}, \texttt{PDCategory.\allowbreak{}toPoly\_comp\_add}), (2) (\texttt{Representation.\allowbreak{}toPD}) et (3) (\texttt{PDCategory.\allowbreak{}toPD\_representation\_\(\Gamma\)\_map}, \texttt{PDCategory.\allowbreak{}toPD\_representation\_\(\alpha\)}, \texttt{PDCategory.\allowbreak{}toPD\_representation\_\(\varepsilon\)}, \texttt{Representation.\allowbreak{}toPDToPolyIso}) ; un modèle trivial, tous les $\Gamma^n$ égaux à l'identité, montre que les axiomes sont compatibles (\texttt{PDCategory.\allowbreak{}trivial}). Les axiomes a) à c) font l'objet de l'encadré suivant, et ce que Mathlib atteint de l'exemple des $k$-modules du second. Ne sont pas démontrés : la décomposition d) par multidegrés et l'homogénéité sous les scalaires, f) et g), la moitié $\mathbf 1 \simeq \Gamma^q(\mathbf 1)$ de $(***)$, le produit tensoriel strict, la formule exponentielle $\Gamma^*(X \oplus Y) \simeq \Gamma^*X \otimes \Gamma^*Y$ et, dans l'exemple des $k$-modules, le théorème de Roby.\par}

\begin{encadre}
\begin{theoreme*}[D'après la page 74, forme graduée par l'édition, les axiomes a) à c)\piste{137-polynomial-categories-pd-tensor-categories}]\verifie{CategoryTheory/Folder137}
Soit $\mathbf P$ une catégorie polynomiale représentable sur $\mathcal C$, au sens de l'encadré précédent. Si $\mathcal C$ a des produits binaires, alors pour tout $n$ les projections, de degré un, font de $X \times Y$ un produit dans chaque $\mathbf P_n$ : $\mathbf P_n(W, X \times Y) \simeq \mathbf P_n(W, X) \times \mathbf P_n(W, Y)$, et en degré un c'est l'accouplement de $\mathcal C$ ; l'objet final de $\mathcal C$ est final dans chaque $\mathbf P_n$. Si de plus $\mathcal C$ est préadditive, la loi $f + g = m \circ (f, g)$, où $m = \mathrm{pr}_1 + \mathrm{pr}_2 : X \times X \to X$ est de degré un, est une loi de groupe abélien sur $\mathbf P_n(W, X)$, qui prolonge l'addition de $\mathcal C$ en degré un, et
\[
  (f + g) \circ h = f \circ h + g \circ h
\]
pour $h$ de degré quelconque. Pour la catégorie polynomiale d'une structure à puissances divisées, c'est l'addition de $\mathrm{Hom}(\Gamma^n W, X)$.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Tout passe encore par la bijection $\varphi \mapsto \varphi \circ \gamma_n$ de $\mathrm{Hom}(\Gamma^n W, Y)$ sur $\mathbf P_n(W, Y)$, qui transforme la composition à droite par une flèche $u$ de degré un en $u \circ -$. (a) Les composantes de $\varphi \circ \gamma_n$ sont donc $(\mathrm{pr}_1 \varphi) \circ \gamma_n$ et $(\mathrm{pr}_2 \varphi) \circ \gamma_n$ : l'application $a \mapsto (\mathrm{pr}_1 \circ a, \mathrm{pr}_2 \circ a)$ est, à travers ces bijections, la propriété universelle du produit dans $\mathcal C$, d'où la bijection. De même pour l'objet final. (b) Par la même bijection, $m \circ (\varphi \gamma_n, \psi \gamma_n) = m (\varphi, \psi) \circ \gamma_n = (\varphi + \psi) \circ \gamma_n$ : la loi $m \circ (f, g)$ est celle de $\mathrm{Hom}(\Gamma^n W, X)$ transportée, donc une loi de groupe abélien ; en degré un, $(\iota f, \iota g) = \iota (f, g)$ et $m \circ (f, g) = f + g$. (c) Pour $h$ de degré $p$, les composantes de $(f, g) \circ h$ sont $f \circ h$ et $g \circ h$ par associativité, d'où $(f, g) \circ h = (f \circ h, g \circ h)$ par (a), puis $m \circ (f, g) \circ h = (f \circ h) + (g \circ h)$. La page tire de a) à c) que $\mathbf P(X, Y)$ est un groupe abélien, \q{fonctoriel en $X$ par des homomorphismes, mais pas en $Y$} : c'est (c), et la composition n'est pas additive en $h$ parce que $\Gamma^q$ n'est pas additif. Lean (\href{\leanblob/CategoryTheory/Folder137.lean}{\texttt{Folder137.\allowbreak{}lean}}) démontre (a) (\texttt{PolynomialCategory.\allowbreak{}pairMap\_bijective}, \texttt{pairMap\_\(\iota\)}, \texttt{terminal\_unique}), (b) (\texttt{PolynomialCategory.\allowbreak{}add\_eq}, \texttt{\(\iota\)\_add}, \texttt{PDCategory.\allowbreak{}add\_eq}) et (c) (\texttt{PolynomialCategory.\allowbreak{}comp\_add}). Le tout est démontré degré par degré : la catégorie totale $\mathbf P(X, Y) = \bigoplus_n \mathbf P_n(X, Y)$ n'est pas construite, car composer une somme de flèches de degrés différents demande $\Gamma^q$ d'une telle somme, et les multidegrés de d) ne sont pas formalisés.\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 80 et 84, l'exemple des $k$-modules, ce que Mathlib atteint\piste{137-polynomial-categories-pd-tensor-categories}]\verifie{CategoryTheory/Folder137}
Soient $k$ un anneau commutatif, $M$ un $k$-module et $\Gamma(M)$ son algèbre à puissances divisées, engendrée par les $m^{[n]}$. Pour toute application linéaire $\varphi : \Gamma(M) \to N$, l'application $m \mapsto \varphi(m^{[n]})$ est homogène de degré $n$, $\varphi((\lambda m)^{[n]}) = \lambda^n \varphi(m^{[n]})$, et sa composée avec une application linéaire $f : M' \to M$ est $(\varphi \circ \Gamma(f))((-)^{[n]})$. L'application $m \mapsto (m^{[q]})^{[p]}$ de $M$ dans $\Gamma(\Gamma(M))$, image de $m^{[pq]}$ par $\alpha_{p,q}$, est homogène de degré $pq$. Enfin $m \mapsto m^{[1]}$ est additive.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} C'est la relation $(\lambda m)^{[n]} = \lambda^n m^{[n]}$ de $\Gamma(M)$, appliquée une fois, puis deux fois avec $(\lambda^q)^p = \lambda^{pq}$ ; la fonctorialité est $\Gamma(f)(m^{[n]}) = f(m)^{[n]}$, et l'additivité de $m \mapsto m^{[1]}$ vient de $(x + y)^{[1]} = x^{[1]} y^{[0]} + x^{[0]} y^{[1]}$. Lean (\href{\leanblob/CategoryTheory/Folder137.lean}{\texttt{Folder137.\allowbreak{}lean}}, à partir de \texttt{DividedPowerAlgebra} de Mathlib) démontre \texttt{Modules.\allowbreak{}dp\_comp\_smul}, \texttt{Modules.\allowbreak{}dp\_comp\_map}, \texttt{Modules.\allowbreak{}dp\_dp\_smul} et \texttt{Modules.\allowbreak{}dp\_one\_add}. Ne sont pas démontrés : la graduation $\Gamma(M) = \bigoplus_n \Gamma^n M$, absente de Mathlib, la flèche $\alpha_{p,q} : \Gamma^{pq} M \to \Gamma^p \Gamma^q M$ elle-même, dont la définition demande la propriété universelle de $\Gamma^{pq} M$ pour les lois polynômes, le théorème de Roby $\mathrm{Hom}(\Gamma^p M, N) \simeq$ lois polynômes homogènes de degré $p$, et donc que les $k$-modules forment une $\otimes$-pd-catégorie.\par}

\part{Schémas en groupes et groupes algébriques}
\section[Cote 10 : les indécomposables de $\mathbb G_a \rtimes \mathbb G_m$]{Cote 10 : les indécomposables de $\mathbb G_a \rtimes \mathbb G_m$\protect\verifie{RepresentationTheory/Folder10}}\label{sec:10}

\rubrique{Le feuillet} La cote 10, \emph{Catégories tensorielles}, que l'inventaire date \q{[à partir de 1958]}, finit sur sept feuillets consacrés au groupe $G = k \rtimes k^*$, $k^*$ opérant sur $k$ par $\lambda \mapsto \lambda^p$, en caractéristique nulle (\lot{10}{10}{191}). La page~191 passe à l'algèbre de Lie, engendrée par $X$ (de $\mathbb G_a$) et $Y$ (de $\mathbb G_m$) avec $[Y, X] = pX$ ; les pages~192 à~194 classent les représentations indécomposables ; les pages~195 à~197 calculent l'anneau des classes. L'hypothèse $p \geq 1$ est de l'édition.

\rubrique{Conventions} Une représentation est un espace vectoriel muni de deux endomorphismes $X$ et $Y$, et un morphisme une application linéaire qui commute aux deux. La chaîne $e_{n,k}$ est $k^k$, de base $z_0, \ldots, z_{k-1}$, avec $X z_j = z_{j+1}$ ($z_k = 0$) et $Y z_j = (n + pj)\, z_j$ ; c'est le $k[Z]/(Z^k)$ de la page, de poids $n, n + p, \ldots, n + p(k-1)$. Le produit tensoriel est muni de $X \otimes 1 + 1 \otimes X$ et de $Y \otimes 1 + 1 \otimes Y$, le dual de $-{}^tX$ et $-{}^tY$, et l'on pose $\xi = e_{0,2}$.

\rubrique{Énoncés}
\begin{enonce}[Grothendieck, page 194, les chaînes\pisteresolue{10-split-ring-ga-rtimes-gm}]
En caractéristique nulle et pour $p \geq 1$, tout endomorphisme de $e_{n,k}$ est scalaire, de sorte que $e_{n,k}$ est indécomposable ; $e_{n,k} \simeq e_{n',k'}$ avec $k \geq 1$ entraîne $n = n'$ et $k = k'$ ; et le dual de $e_{n,k}$ est $e_{-n-p(k-1),k}$.
\end{enonce}

L'énoncé tient tel que la lecture le donne (\texttt{string\_end\_scalar}, \texttt{string\_indecomposable}, \texttt{string\_iso\_imp}, \texttt{string\_dual}). La formule du dual vaut sur tout corps et pour tout $p$.

\begin{enonce}[Énoncé de l'édition, d'après les pages 196 et 197, le terme dominant de $\xi^n$]
Sur un corps $K$ quelconque et pour tout $p$, si $k \geq 2$ est inversible dans $K$, on a $\xi \otimes e_{n,k} \simeq e_{n,k+1} \oplus e_{n+p,k-1}$.
\end{enonce}

\begin{proof}
Soient $a$, $b$ la base de $\xi$, de poids $0$ et $p$, avec $Xa = b$ et $Xb = 0$. Comme $X^2 = 0$ sur $\xi$, on a $X^c(a \otimes y) = a \otimes X^c y + c\, b \otimes X^{c-1} y$. Posons $v_j = X^j(a \otimes z_0)$, $0 \leq j \leq k$, et $w_i = X^i w_0$, $0 \leq i \leq k - 2$, avec $w_0 = a \otimes z_1 - (k-1)\, b \otimes z_0$. Alors $v_j = a \otimes z_j + j\, b \otimes z_{j-1}$ et $w_i = a \otimes z_{i+1} + (i - k + 1)\, b \otimes z_i$, d'où $X v_k = 0$ et $X w_{k-2} = 0$. La relation $[Y, X] = pX$ passe au produit tensoriel, et $a \otimes z_0$, $w_0$ sont propres pour $Y$, de valeurs $n$ et $n + p$ : les $v_j$ et les $w_i$ forment deux chaînes, de types $e_{n,k+1}$ et $e_{n+p,k-1}$. Enfin $v_{i+1} - w_i = k\, b \otimes z_i$ et $v_k = k\, b \otimes z_{k-1}$ ; comme $k$ est inversible, les $b \otimes z_i$, puis les $a \otimes z_j = v_j - j\, b \otimes z_{j-1}$, sont dans l'espace engendré. Les $2k$ vecteurs $v_j$, $w_i$ engendrent un espace de dimension $2k$ : ils en forment une base, et l'application qui envoie les bases des deux chaînes sur eux est un isomorphisme de représentations.
\end{proof}

\begin{remarque}
Cet isomorphisme rend triangulaire, à coefficient dominant $1$, l'écriture de $\xi^n$ sur les $e_{0,i}$ : $\xi \cdot e_{0,k} = e_{0,k+1} + \sigma_p\, e_{0,k-1}$ donne par récurrence $\xi^n = e_{0,n+1} + \sum_{i \leq n} c_{ni}\, e_{0,i}$, soit le $\alpha = 0$ que la page~197 obtient par les poids. La preuve n'utilise que l'inversibilité de $k$, ni la caractéristique nulle ni $p \geq 1$ : l'énoncé est plus général que celui dont la page a besoin (\texttt{xi\_tensor\_string}).
\end{remarque}

\begin{enonce}[Grothendieck, pages 192 à 194, lemmes 1 et 2\pisteresolue{10-split-ring-ga-rtimes-gm}]
En caractéristique nulle et pour $p \geq 1$, soit $V$ une représentation de dimension finie non nulle, avec $[Y, X] = pX$, sur laquelle $Y$ est diagonalisable à valeurs propres entières, $V = \bigoplus_{n \in \mathbf Z} \operatorname{Ker}(Y - n)$. Si $V$ est indécomposable, c'est-à-dire si ses seuls endomorphismes idempotents sont $0$ et $1$, alors $V \simeq e_{n,k}$ pour un $n \in \mathbf Z$ et un $k \geq 1$.
\end{enonce}

\begin{proof}
Comme $X$ envoie le poids $c$ sur le poids $c + p$ et que les poids de $V$ sont en nombre fini, $X$ est nilpotent ; soit $m$ tel que $X^{m+1} = 0 \neq X^m$. Prenons un vecteur propre $v$ de $Y$, de poids $n$, avec $X^m v \neq 0$, et une coordonnée $\psi$ dans une base propre de $Y$ telle que $\psi(X^m v) = 1$ : on a $\psi \circ Y = \mu\, \psi$, et $\mu = n + pm$ est le poids de $X^m v$. Comme $X^a v$ est de poids $n + pa$, on obtient $\psi(X^a v) = 0$ pour $a \neq m$, la caractéristique étant nulle et $p \neq 0$. Posons $P(x) = \sum_{l=0}^{m} \psi(X^{m-l} x)\, X^l v$. Alors $P$ commute à $X$ (car $X^{m+1} = 0$) et à $Y$ (car $X^{a} Y = (Y - pa) X^{a}$), et $P(X^l v) = X^l v$, de sorte que $P$ est un idempotent non nul : $P = 1$. Les $X^l v$, $0 \leq l \leq m$, engendrent donc $V$ ; ils sont libres, puisque $\psi(X^{m-l'} X^l v) = \delta_{l l'}$, et forment une chaîne de type $e_{n,m+1}$.
\end{proof}

\noindent Lean : \href{\leanblobmain/RepresentationTheory/Folder10.lean}{\texttt{indecomposable\_is\_string}} (avec une base propre de $Y$) et \href{\leanblobmain/RepresentationTheory/Folder10.lean}{\texttt{indecomposable\_is\_string'}} (avec $\sum_n \operatorname{Ker}(Y - n) = V$).

\begin{remarque}
La preuve ne suit pas celle de la page, qui construit la suite $E_0 \to E_1 \to \cdots$ et montre par récurrence que les $u_i$ sont injectifs, puis bijectifs : elle scinde directement la plus longue chaîne par un supplémentaire stable. L'hypothèse que $Y$ soit semi-simple est celle que la lecture tire du cas~II pour une représentation rationnelle de $G$ ; on ne peut l'omettre au niveau de l'algèbre de Lie, puisque $X = 0$ et $Y$ un bloc de Jordan de taille $2$ donnent une représentation indécomposable qui n'est pas une chaîne. Il en va de même de $p \geq 1$ : pour $p = 0$, $X$ n'est plus forcément nilpotent.
\end{remarque}

\rubrique{Non démontré ici} Le passage d'une représentation rationnelle du groupe algébrique $G$ à la représentation $(V, X, Y)$ de son algèbre de Lie, avec $Y$ semi-simple à poids entiers, et l'anneau $R(G) = \mathbf Z[\mathbf Z][\xi]$ lui-même, qui demande encore le théorème de Krull--Schmidt, absent de mathlib.

\subsection*{Page 65 : le $H^2$ d'un tore de norme un}

L'Exemple~1 de la page~65 traite d'une catégorie tannakienne de lien un tore $G$ de dimension~$1$, déployé par une extension quadratique $Z/k$. La suite exacte $0 \to G \to Z^* \to \mathbf G_m \to 0$, où $Z^* = R_{Z/k}\mathbf G_m$ et la flèche de droite est la norme, donne \q{par Hilbert 90} que le noyau de $H^2(k, G) \to H^2(k, Z^*) = \mathrm{Br}(Z)$ est nul. La page en conclut que le caractère numérique détermine la catégorie. Lean démontre le pas cohomologique, à un niveau galoisien fini. Il ne démontre ni le passage à la cohomologie galoisienne de $k$, ni la conclusion tannakienne (finding \texttt{10-numerical-character-rank-one-torus}).

Soient $L/K$ une extension galoisienne finie, $\Gamma = \mathrm{Gal}(L/K)$ et $\chi \colon \Gamma \to \{\pm 1\}$ un caractère, le signe d'une sous-extension quadratique $Z \subset L$ (\texttt{quadChar}). Pour un $\Gamma$-module $M$ (ici $M = L^\times$, noté additivement), on note $M_\chi$ le module $M$ tordu par $\chi$, soit $\gamma \star x = \chi(\gamma)\,\gamma x$, c'est-à-dire $\gamma(x)^{\chi(\gamma)}$ sur $L^\times$. On note $\mathrm{Ind}\,M$ le module $M \times M$, sur lequel $\gamma$ agit par $(\gamma x, \gamma y)$ si $\chi(\gamma) = 1$ et par $(\gamma y, \gamma x)$ sinon. Sur $L^\times$, ce sont les $L$-points de $G$ et de $Z^*$ : $(Z \otimes_K L)^\times$ s'écrit dans la base des deux idempotents.

\noindent\emph{L'idée.} Le tore de norme un est le noyau de la norme $Z^* \to \mathbf G_m$ ; dans la suite exacte longue, le noyau de $H^2(\Gamma, G(L)) \to H^2(\Gamma, (Z \otimes_K L)^\times)$ est l'image de $H^1(\Gamma, L^\times)$, que le théorème~90 de Hilbert annule. Le module $\mathrm{Ind}\,L^\times$ est induit du sous-groupe $\mathrm{Gal}(L/Z)$, et le lemme de Shapiro identifie sa cohomologie à celle de $L^\times$ sous ce sous-groupe.

\begin{encadre}
\begin{enonce}[Grothendieck, page 65, Exemple 1, à un niveau fini\piste{10-numerical-character-rank-one-torus}]\verifie[\leanblobmain]{RepresentationTheory/Folder10}\leavevmode
\begin{enumerate}
\item[(a)] Pour tout $\Gamma$-module $M$, la suite $0 \to M_\chi \xrightarrow{x \mapsto (x, -x)} \mathrm{Ind}\,M \xrightarrow{(x,y) \mapsto x + y} M \to 0$ est exacte. Si $H^1(\Gamma, M) = 0$, l'application $H^2(\Gamma, M_\chi) \to H^2(\Gamma, \mathrm{Ind}\,M)$ est injective.
\item[(b)] Pour $M = L^\times$, la suite est $1 \to G(L) \to (Z \otimes_K L)^\times \xrightarrow{N} L^\times \to 1$, et $H^2(\Gamma, G(L)) \to H^2(\Gamma, (Z \otimes_K L)^\times)$ est injective.
\item[(c)] Si $\chi$ est le signe d'une sous-extension quadratique $Z$, on a $H^2(\Gamma, \mathrm{Ind}\,L^\times) \simeq H^2(\mathrm{Gal}(L/Z), L^\times)$, et le composé $H^2(\Gamma, G(L)) \to H^2(\mathrm{Gal}(L/Z), L^\times)$ est injectif.
\end{enumerate}
\end{enonce}
\end{encadre}

\begin{proof}
(a) Le noyau de $(x, y) \mapsto x + y$ est formé des $(x, -x)$, et $(x, 0)$ est un antécédent de $x$. Les deux flèches sont équivariantes : si $\chi(\gamma) = -1$, l'échange des facteurs envoie $(\gamma x, -\gamma x)$ sur $(-\gamma x, \gamma x)$, image de $\gamma \star x = -\gamma x$, et ne change pas la somme. La suite exacte longue donne l'exactitude de $H^1(\Gamma, M) \xrightarrow{\delta} H^2(\Gamma, M_\chi) \to H^2(\Gamma, \mathrm{Ind}\,M)$, et le noyau est l'image d'un groupe nul. (b) La forme de Noether du théorème~90 de Hilbert donne $H^1(\mathrm{Gal}(L/K), L^\times) = 0$. (c) Soit $\tau$ hors de $\mathrm{Ker}\,\chi = \mathrm{Gal}(L/Z)$. L'application qui envoie $(x, y)$ sur la fonction $h \mapsto h x$ si $\chi(h) = 1$ et $h \mapsto h y$ sinon est un isomorphisme de $\mathrm{Ind}\,M$ sur le coinduit de $M|_{\mathrm{Ker}\,\chi}$, d'inverse $f \mapsto (f(1), \tau^{-1} f(\tau))$. On conclut par le lemme de Shapiro. Un tel $\tau$ existe, puisque $Z \neq K$.
\end{proof}

\noindent Lean : \href{\leanblobmain/RepresentationTheory/Folder10.lean}{\texttt{torusSeq\_shortExact}} et \href{\leanblobmain/RepresentationTheory/Folder10.lean}{\texttt{torus\_H2\_injective}} pour (a), \href{\leanblobmain/RepresentationTheory/Folder10.lean}{\texttt{norm\_one\_torus\_H2\_injective}}, \href{\leanblobmain/RepresentationTheory/Folder10.lean}{\texttt{torusIncl\_units}} et \href{\leanblobmain/RepresentationTheory/Folder10.lean}{\texttt{normMap\_units}} pour (b), \href{\leanblobmain/RepresentationTheory/Folder10.lean}{\texttt{indShapiro}} et \href{\leanblobmain/RepresentationTheory/Folder10.lean}{\texttt{norm\_one\_torus\_H2\_injective\_quadratic}} pour (c).

\begin{remarque}
L'énoncé (a) vaut pour tout caractère $\chi$, y compris le caractère trivial, cas où $Z = K \times K$ est déployée et où $G = \mathbf G_m$. Lean n'identifie pas le module $\mathrm{Ind}\,L^\times$ à $(Z \otimes_K L)^\times$ : il prend le modèle des deux idempotents comme définition. Il n'identifie pas non plus $H^2(\mathrm{Gal}(L/Z), L^\times)$ au groupe de Brauer relatif $\mathrm{Br}(L/Z)$. Restent hors de portée le passage à la limite sur $L$, qui donne $H^2(k, G) \to \mathrm{Br}(Z)$, et l'énoncé tannakien que la page en tire : que le caractère numérique détermine $\mathcal M$ à équivalence près. Ce dernier demande les catégories tannakiennes, leurs gerbes et leurs liens, absents de mathlib.
\end{remarque}
\section[Cote 90 : un groupe plat irréductible dont un saturé n'est pas de type fini]{Cote 90 : un groupe plat irréductible dont un saturé n'est pas de type fini\protect\verifie{AlgebraicGeometry/Folder90}}\label{sec:90}

\rubrique{Le feuillet} La cote 90, \emph{KG (X)}, est datée par l'inventaire \q{à partir de 1964} ; ses notes sont écrites au dos de feuillets dactylographiés d'EGA~IV, §\,18. Elles préparent l'existence de résolutions équivariantes. La page~1 pose, sur un anneau de Dedekind $A$, la notion de \emph{saturé} : pour un sous-module $N$ d'un module sans torsion $M$, le saturé $\widetilde N$ est l'ensemble des $y \in M$ dont un multiple non nul est dans $N$. Le lemme~1 donne des conditions équivalentes pour que le saturé de tout sous-module de type fini soit de type fini (\lot{90}{1}{1}). La page~9 applique ces conditions à l'algèbre $B$ d'un groupe affine et plat $G$ sur $A$, et dit dans une parenthèse (\lot{90}{1}{9}) :

\begin{quote}
\emph{cela signifie que pour les composantes irréd.\ de G, leurs fibres sont non vides}
\end{quote}

\noindent Pour un groupe de type fini, la parenthèse est raisonnable. Sans cette hypothèse, que la proposition ne pose pas, elle tombe en défaut.

\begin{remarque}
La révision du 28~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, lit la parenthèse autrement : \q{(c.à.d.\ si $G$ est de t.f.\ cela signifie que pour tte composante irréd.\ de $G$, ttes ses fibres sont non vides)}. Elle donne \q{si $G$ est de t.f.} pour net, et \q{c.à.d.}, \q{tte}, \q{ttes} pour douteux. Si un lecteur le confirme, la page pose elle-même l'hypothèse de type fini : le contre-exemple ne la contredit plus, il montre que cette hypothèse ne peut pas être omise, et la citation ci-dessus ainsi que les phrases \q{que la proposition ne pose pas} et \q{qui ne suppose pas $G$ de type fini} seront à reprendre. Elles sont laissées en l'état en attendant cette vérification.
\end{remarque}

\rubrique{Énoncés} \emph{Le contre-exemple.} Soient $R$ un anneau de valuation discrète, $K$ son corps des fractions, $\varpi$ une uniformisante et $k = R/\varpi R$ le corps résiduel. On pose
\[
B = \{ f \in K[T] \;:\; f(0) \in R \},
\]
les polynômes à coefficients dans $K$ dont le terme constant est entier. C'est la réunion des dilatations successives $R[T/\varpi^n]$ du groupe additif en l'origine : on autorise des dénominateurs arbitraires partout, sauf au point $T = 0$ de la fibre spéciale. Cet exemple figure déjà dans SGA~3 (exposé~VI\textsubscript{B}, 13.3), où l'anneau est décrit comme $R \oplus K \oplus K \oplus \cdots$, non projectif ; Duong, Hai et dos Santos le rappellent (arXiv:1701.06518, exemple~1.1). La page de la cote~90, qui ne suppose pas $G$ de type fini, le contredit donc dans le séminaire même de Grothendieck.

\noindent\emph{L'idée.} Dilaté indéfiniment en l'origine, le groupe additif reste intègre et garde ses deux fibres, la fibre spéciale se réduisant au point $T = 0$. Mais $T$ y devient divisible par toutes les puissances de $\varpi$, de sorte que la droite $R \cdot T$ se sature en tout $K \cdot T$ ; seule l'absence d'hypothèse de type fini laisse cette place.

\begin{encadre}
\begin{contrexemple}[SGA~3, exposé~VI\textsubscript{B}, 13.3, contre la parenthèse de la page 9 \cite{sga3-1}]
L'anneau $B$ est intègre, de sorte que $\mathrm{Spec}\,B$ est irréductible ; il est plat sur $R$ ; l'application $f \mapsto f(0) \bmod \varpi$ est surjective de $B$ sur $k$, de noyau $\varpi B$, de sorte que $B/\varpi B \simeq k$ ; et $K \otimes_R B \neq 0$. Les deux fibres sont donc non vides. Pour tout $f \in B$, il existe $b_i, c_i \in B$ en nombre fini tels que $f(x + y) = \sum_i b_i(x)\,c_i(y)$ pour tous $x, y \in K$ : la comultiplication du groupe additif préserve $B$. Pourtant le saturé de $R \cdot T$ dans $B$ est $K \cdot T$, qui n'est pas un $R$-module de type fini.
\end{contrexemple}
\end{encadre}

\begin{proof}
$B$ est un sous-anneau de $K[T]$, donc intègre. Il est sans torsion : si $r \neq 0$ et $r f = 0$ dans $K[T]$, alors $f = 0$, puisque $r$ est inversible dans $K$. Sur un anneau principal, un module sans torsion est plat.

Soit $f \in B$ avec $f(0) \in \varpi R$, disons $f(0) = a\varpi$. Alors $g = \varpi^{-1} f$ a pour terme constant $a \in R$, donc $g \in B$ et $f = \varpi g \in \varpi B$. Réciproquement, un élément de $\varpi B$ a un terme constant dans $\varpi R$. Le noyau de $f \mapsto f(0) \bmod \varpi$ est donc $\varpi B$, et l'application est surjective puisque les constantes de $R$ sont dans $B$. Pour la fibre générique, l'application $K \otimes_R B \to K[T]$, $\lambda \otimes f \mapsto \lambda f$, envoie $1 \otimes 1$ sur $1 \neq 0$.

Pour la comultiplication, écrivons $f = \sum_{k \leq d} f_k T^k$ avec $f_0 \in R$. La formule du binôme donne $f(x + y) = \sum_k \sum_{j \leq k} \binom{k}{j} f_k\, x^j y^{k-j}$. On répartit chaque terme en un produit de deux éléments de $B$ : pour $k = j = 0$, $f_0 \cdot 1$ ; pour $j = 0 < k$, le facteur $1$ en $x$ et $f_k y^k$ en $y$, de terme constant nul ; pour $j \geq 1$, le facteur $\binom{k}{j} f_k x^j$, de terme constant nul, et $y^{k-j}$. Tous ces facteurs sont dans $B$.

Le saturé. Si $r \neq 0$ et $r f = a T$ avec $a \in R$, alors $f = (a/r) T \in K \cdot T$. Inversement, pour $c \in K$, écrivons $c = a/s$ avec $a, s \in R$, $s \neq 0$ ; alors $s \cdot cT = aT \in R \cdot T$. Le saturé est donc $K \cdot T$, contenu dans $B$ puisque $cT$ s'annule en~$0$. L'application $cT \mapsto c$ est un isomorphisme de $R$-modules de $K \cdot T$ sur $K$. Si $K$ était de type fini sur $R$, il serait entier sur $R$ ; or $R$ est intégralement clos, donc $\varpi^{-1}$ serait dans $R$, et $\varpi$ serait inversible, ce qui n'est pas.
\end{proof}

\begin{remarque}
Le lemme~1 de la page~1 dit que, pour un module sans torsion sur un anneau de Dedekind, les saturés des sous-modules de type fini sont de type fini si et seulement si le module est réunion filtrante de sous-modules de type fini saturés. Ici $R \cdot T$ est de type fini et son saturé ne l'est pas : $B$ ne satisfait pas les conditions du lemme~1, alors que $\mathrm{Spec}\,B$, qui n'a qu'une composante irréductible, a ses deux fibres non vides. Que $B$ soit une algèbre de Hopf n'est vérifié que par l'identité de comultiplication, point par point sur $K$ ; comme $K$ est infini, c'est une identité de polynômes. L'antipode, $f(T) \mapsto f(-T)$, et la counité, $f \mapsto f(0)$, préservent visiblement $B$, mais ne sont pas écrites en Lean.
\end{remarque}

\noindent\emph{Le cas de type fini et réduit.} Pour un groupe de type fini, la parenthèse se ramène à une question d'algèbre commutative sur l'idéal $d(A) = \bigcap_n \pi^n A$ des éléments infiniment divisibles par l'uniformisante. On en démontre ici le cœur, valable pour tout élément $\pi$ d'un anneau commutatif.

\begin{encadre}
\begin{enonce}[Composantes et éléments infiniment divisibles, énoncé de l'édition]\verifie[\leanblobmain]{AlgebraicGeometry/Folder90}
Soient $A$ un anneau commutatif, $\pi \in A$ et $d(A) = \bigcap_{n} \pi^n A$.
\begin{enumerate}
\item[(a)] Si un idéal premier minimal $\mathfrak p$ de $A$ vérifie $\mathfrak p + \pi A = A$, autrement dit si la composante irréductible $V(\mathfrak p)$ de $\mathrm{Spec}\,A$ ne rencontre pas la fibre spéciale $V(\pi)$, alors $d(A) \neq 0$.
\item[(b)] Si $A$ est noethérien et réduit et si tout premier minimal $\mathfrak p$ vérifie $\mathfrak p + \pi A \neq A$, alors $d(A) = 0$.
\end{enumerate}
Pour $A$ noethérien et réduit, $d(A) = 0$ si et seulement si toutes les composantes irréductibles de $\mathrm{Spec}\,A$ rencontrent la fibre spéciale.
\end{enonce}
\end{encadre}

\begin{proof}
(a) Comme $\mathfrak p + \pi A = A$, il existe $c \in A$ tel que $1 - c\pi \in \mathfrak p$. Dans un anneau commutatif, tout élément d'un premier minimal est diviseur de zéro : il existe $a \neq 0$ tel que $a(1 - c\pi) = 0$. Alors $a = ac\pi$ et, par récurrence, $a = a(c\pi)^n = (ac^n)\,\pi^n$ pour tout $n$ : $a$ est un élément non nul de $d(A)$. L'idée : sur une composante qui évite la fibre spéciale, $\pi$ est inversible, et une fonction portée par cette composante est divisible par toutes les puissances de $\pi$. Cette partie n'utilise ni l'hypothèse noethérienne ni le théorème de Krull.

(b) Soit $\mathfrak p$ un premier minimal. L'anneau $A/\mathfrak p$ est intègre et noethérien, et l'image de $\pi$ y engendre un idéal propre, puisque $\mathfrak p + \pi A \neq A$. Le théorème d'intersection de Krull donne $\bigcap_n \bar\pi^n (A/\mathfrak p) = 0$ ; l'image de $d(A)$ dans $A/\mathfrak p$ est donc nulle, et $d(A) \subseteq \mathfrak p$. L'intersection des premiers minimaux est le nilradical, nul puisque $A$ est réduit : $d(A) = 0$.
\end{proof}

\noindent Lean : \href{\leanblobmain/AlgebraicGeometry/Folder90.lean}{\texttt{iInf\_pow\_ne\_bot\_of\_minimalPrime}} pour (a), \href{\leanblobmain/AlgebraicGeometry/Folder90.lean}{\texttt{iInf\_pow\_eq\_bot\_of\_minimalPrimes}} pour (b) et \href{\leanblobmain/AlgebraicGeometry/Folder90.lean}{\texttt{iInf\_pow\_eq\_bot\_iff}} pour l'équivalence.

\begin{remarque}
Pour $A = R[G]$, algèbre d'un groupe affine et plat de type fini sur un anneau de valuation discrète complet $R$ d'uniformisante $\pi$, la proposition~6.19 de Hai et dos Santos \cite{haidossantos2018} et le théorème de Kaplansky sur les modules projectifs traduisent $d(A) = 0$ en deux propriétés : $G$ est \emph{spécialement localement fini}, et $R[G]$ est un $R$-module libre. Avec l'énoncé ci-dessus, on obtient le critère de la page~9 quand $R[G]$ est réduit, ce qui est toujours le cas en caractéristique générique nulle. Ces deux résultats sont cités, non formalisés. Le cas non réduit, en caractéristique générique $p$, reste ouvert.
\end{remarque}

\rubrique{Non démontré ici} Le lemme~1 lui-même et l'énoncé suivant de la cote.

\begin{encadre}
\begin{theoreme*}[D'après les pages 13 à 23, sous-modules équivariants sur une base quelconque, forme précisée par la lecture\piste{90-equivariant-resolution-general-base}]\nonverifie
Soient $S$ un schéma et $G$ un $S$-schéma en groupes plat et affine, dont l'algèbre est réunion filtrante de sous-cogèbres localement libres de rang fini à quotients plats, opérant sur un $S$-schéma $X$ quasi-compact et quasi-séparé muni d'un faisceau ample relatif $G$-linéarisé. Tout sous-module quasi-cohérent d'un $G$-module quasi-cohérent $E$ sur $X$ est contenu dans un plus petit sous-module quasi-cohérent $G$-stable, compatible au changement de base plat sur $S$ et de type fini quand le premier l'est.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 19 à 23). L'argument s'arrête sur \q{Rédiger mieux ce début}. Mathlib n'a pas les modules quasi-cohérents équivariants. On se reportera aux notes de Grothendieck (\lot{90}{1}{13}).\par}

\subsection*{Le plus petit sous-comodule, sur $\mathrm{Spec}\,A$ (pages 7--9 et 13--15)\protect\verifie{AlgebraicGeometry/Folder90Comodules}}\label{sec:90-comodules}

La page~13 (\lot{90}{1}{13}) énonce, pour un groupe affine sur une base quelconque dont l'algèbre $B$ est réunion filtrante de sous-modules $B_i$ avec 1)~$B/B_i$ plat, 2)~$\Delta B_i \subset B_i \otimes B_i$, 3)~$B_i$ localement libre de type fini, et pour un $G$-module quasi-cohérent $E$, que la lecture prend à action triviale sur $X$, ce que la page n'écrit pas à cet endroit :

\begin{quote}
\emph{1) tout sous-module quasi-cohérent $F$ de $E$ est contenu dans un plus petit sous-module quasi-cohérent $F'$ stable par $G$ ; sa formation commute à tout changement de base plat ; si $F$ est de type fini, $F'$ aussi ; 2) si $X$ est quasi-compact et quasi-séparé, $E$ est réunion filtrante de sous-modules quasi-cohérents de type fini stables par $G$.}
\end{quote}

\noindent En 1), la page écrit \q{un plus petit sous-module qu.-coh.\ $F'$ de $F$} puis, après deux mots biffés, \q{stable par $G$}, sans \q{qui contienne $F$} ; \q{de $F$} est une lecture douteuse de la révision du 28~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, et le sens est celui de l'énoncé ci-dessus. La page n'en donne pas de démonstration ; la lecture propose la formule $F' = \sum_i U_i \cdot (F \cap E_i)$, $U_i = \check B_i$, tirée de la description des pages~7 et~9. On démontre ici le cas de l'anneau, $X = S = \mathrm{Spec}\,A$, que la page énonce et argumente. Mathlib a les cogèbres mais pas les comodules : un comodule est un $A$-module $E$ muni d'une coaction $\delta \colon E \to B \otimes E$ counitaire et coassociative, et $N \subset E$ est un sous-comodule si $\delta N$ est contenu dans l'image de $B \otimes N$.

\noindent\emph{L'idée.} Le plus petit sous-comodule contenant $F$ s'obtient en faisant agir sur $F$ les formes linéaires sur les $B_i$ : on développe $\delta f$ dans $B_i \otimes E$ et l'on en prend les coefficients. La platitude de $B/B_i$ garantit que ces coefficients restent dans tout sous-comodule qui contient $F$, et, $B_i$ étant projectif de type fini, une base duale finie suffit à les engendrer, d'où la finitude.

\begin{encadre}
\begin{enonce}[Pages 13--15, cas affine]\verifie[\leanblobmain]{AlgebraicGeometry/Folder90Comodules}
Soient $A$ un anneau commutatif et $B$ une $A$-cogèbre, réunion filtrante de sous-modules $B_i$ projectifs de type fini, avec $B/B_i$ plat et $\Delta B_i \subset \mathrm{Im}(B_i \otimes B_i \to B \otimes B)$. Soit $E$ un $B$-comodule.
\begin{enumerate}
  \item Tout sous-module $F$ de $E$ est contenu dans un plus petit sous-comodule $F'$, à savoir le sous-module engendré par les $(u \otimes \mathrm{id})(y)$, où $y \in B_i \otimes E$ relève $\delta f$, $f \in F$ et $u \in U_i = \mathrm{Hom}_A(B_i, A)$.
  \item Si $F$ est de type fini, $F'$ l'est, et $F' = U_i \cdot F$ pour un seul indice $i$.
  \item Tout élément de $E$ est dans un sous-comodule de type fini ; ceux-ci sont stables par somme, et $E$ en est la réunion filtrante.
  \item Pour tout morphisme de comodules $\varphi$, $\varphi(F') = (\varphi F)'$.
  \item Pour toute $A$-algèbre $A'$, $A' \otimes E$ est un comodule sur la $A'$-cogèbre $A' \otimes B$, et l'image de $A' \otimes F'$ dans $A' \otimes E$ est le plus petit sous-comodule contenant l'image de $A' \otimes F$. Si $A'$ est plat sur $A$, cette image est $A' \otimes F'$.
\end{enumerate}
\end{enonce}
\end{encadre}

\begin{proof}
\emph{L'étape de platitude.} Comme $B/B_i$ est plat, $B_i \otimes M \to B \otimes M$ est injectif pour tout $M$ (suite exacte $0 \to B_i \to B \to B/B_i \to 0$, lemme du serpent sur une présentation de $M$). Il en découle l'égalité de la lecture, $(B_i \otimes E) \cap (B \otimes N) = B_i \otimes N$ : si $y \in B_i \otimes E$ a son image dans $B \otimes N$, son image dans $B_i \otimes (E/N)$ s'envoie sur $0$ dans $B \otimes (E/N)$, donc est nulle, et $y$ provient de $B_i \otimes N$ par exactitude à droite.

\emph{$F'$ contient $F$.} Pour $f \in F$, $\delta f$ est une somme finie, donc dans un $B_i \otimes E$ ; la coünité restreinte à $B_i$ donne $(\varepsilon \otimes \mathrm{id})(y) = (\varepsilon \otimes \mathrm{id})\,\delta f = f$.

\emph{Minimalité.} Si $N \supset F$ est un sous-comodule et $y \in B_i \otimes E$ relève $\delta f$, $f \in F$, l'image de $y$ est dans $B \otimes N$, donc $y \in B_i \otimes N$ par l'étape de platitude, et $(u \otimes \mathrm{id})(y) \in N$.

\emph{Stabilité.} Le module projectif de type fini $B_i$ a une base duale finie $(b_k, b_k^*)$, et $\Delta$ se relève en $\Delta_i \colon B_i \to B_i \otimes B_i$ par projectivité. La coassociativité et l'injectivité de $B_i \otimes (B \otimes E) \to B \otimes (B \otimes E)$ donnent $(\mathrm{id} \otimes \delta)(y) = (\Delta_i \otimes \mathrm{id})(y)$ dans $B_i \otimes B \otimes E$, d'où
\[
\delta\big((u \otimes \mathrm{id})\,y\big) = \sum_k b_k \otimes \big((u * b_k^*) \otimes \mathrm{id}\big)(y), \qquad u * v = (u \otimes v) \circ \Delta_i ,
\]
et les coefficients sont encore des générateurs de $F'$.

\emph{Finitude.} Si $F$ est engendré par $f_1, \dots, f_m$, on choisit un $i$ commun (la famille est filtrante) et des relèvements $y_j$ de $\delta f_j$. Le sous-module $G$ engendré par les $(b_k^* \otimes \mathrm{id})(y_j)$ contient tous les $(u \otimes \mathrm{id})(y_j)$, puisque $u = \sum_k u(b_k)\, b_k^*$ ; il est stable par la formule précédente et contient $F$ ; donc $F' \subset G \subset F'$, et $F'$ est de type fini. Le point~3 s'en déduit avec $F = A e$.

\emph{Morphismes et changement de base.} Un morphisme $\varphi$ envoie les générateurs de $F'$ sur des générateurs de $(\varphi F)'$, et $\varphi(F')$ est un sous-comodule contenant $\varphi F$. Pour $A'$, l'application $e \mapsto 1 \otimes e$ est un morphisme de $B$-comodules $E \to A' \otimes E$ ; un sous-comodule de $A' \otimes E$ sur $A' \otimes B$ en est un sur $B$, par $(a \otimes b) \otimes n \mapsto b \otimes a n$ ; et l'image de $A' \otimes F'$ est le $A'$-module engendré par $1 \otimes F'$. Si $A'$ est plat, $A' \otimes F' \to A' \otimes E$ est injectif.
\end{proof}

\begin{remarque}
\raggedright L'énoncé~1 tient sur tout anneau commutatif tel que la lecture le complète, et la compatibilité au changement de base tient pour toute $A$-algèbre $A'$ dès qu'on l'énonce avec des images ; la platitude de $A'$ ne sert qu'à identifier l'image à $A' \otimes F'$. La platitude de $B/B_i$ n'intervient que par l'injectivité de $B_i \otimes M \to B \otimes M$. Ne sont pas formalisés : les modules quasi-cohérents sur un schéma $X$ au-dessus d'une base $S$ quelconque (recollement, hypothèse « quasi-compact et quasi-séparé » de 2)), les énoncés~3) et~4), l'équivalence de la page~7 entre comodules $i$-admissibles et $U_i$-modules, et l'action de $G$ sur $X$ des pages~17 à~23, qui est l'objet de la trouvaille. Noms Lean : \texttt{Comodule}, \texttt{IsSubcomodule}, \texttt{Exhaustion}, \texttt{Exhaustion.\allowbreak{}closure}, \texttt{Exhaustion.\allowbreak{}isLeast\_closure}, \texttt{Exhaustion.\allowbreak{}closure\_fg}, \texttt{Exhaustion.\allowbreak{}exists\_fg\_isSubcomodule}, \texttt{IsSubcomodule.\allowbreak{}sup}, \texttt{Exhaustion.\allowbreak{}map\_closure}, \texttt{Exhaustion.\allowbreak{}coact\_coeff}, \texttt{Exhaustion.\allowbreak{}mem\_range\_lTensor\_of\_rTensor\_mem}, \texttt{comoduleBaseChange}, \texttt{isLeast\_closure\_baseChange}, \texttt{baseChange\_closure\_injective}.
\end{remarque}
\section[Cote 40 : la régularité des torseurs sous α\_p ne passe pas à la somme]{Cote 40 : la régularité des torseurs sous $\alpha_p$ ne passe pas à la somme\protect\verifie{AlgebraicGeometry/Folder40}}\label{sec:40}

\rubrique{Le feuillet} La cote 40, \emph{Calculs [affines sur des] fibrés principaux affines : notes manuscrites (s.d.)}, que l'inventaire date \q{[années 1960-1970]}, compte vingt-sept pages de notes rapides, toutes de sa main. Elle traite des schémas en groupes affines comme algèbres de Hopf commutatives, de leurs actions et des espaces principaux homogènes (pages~1 à~15), puis du noyau $\alpha_p$ du Frobenius en caractéristique~$p$ (pages~16 à~18), de la classification $H^1(A, \alpha_p) = A/A^p$ (pages~18 à~23) et d'une version globale par la suite de Frobenius (pages~24 à~27). La remarque des pages~26 et~27 prend $A = k[[X]]$, $k$ algébriquement clos, et les revêtements obtenus en extrayant une racine $p$-ième : au changement d'uniformisante près, ce sont les $A[T]/(T^p - X^n)$, et \q{si $n = 1$, c'est un anneau local régulier. Sinon, il ne l'est pas, comme on voit facilement} (\lot{40}{2}{26}). Pour $p = 3$ et $n = 2$, la page décrit le cusp. La page~27 ajoute que, pour la structure de revêtement sous $\alpha_p$, ce revêtement est la somme de deux revêtements réguliers, ceux des racines $p$-ièmes de $X$ et de $-X + X^2$, et que le produit fibré de ces deux anneaux $C_1$, $C_2$ sur $A$ est \q{déjà un anneau non régulier [car isomorphe à $C_1[T]/(T^p)$, qui a des éléments nilpotents]} (\lot{40}{2}{27}). La phrase de la page~26 qui introduit la somme se lit \q{Pourtant, du point de vue de la structure des $\mathcal B$-revêtements,}, où seul \q{structure} reste douteux : c'est la lecture de la révision du 28 novembre 2026 sur le fac-similé, passe machine non contrôlée par un lecteur. L'énoncé de la page~27 est lu.

\rubrique{Conventions} Un anneau local noethérien de dimension un est régulier si et seulement s'il est de valuation discrète ; c'est ce dernier énoncé qui est démontré. Un anneau local régulier est intègre, donc un anneau non intègre n'est pas régulier. Pour un polynôme unitaire $g$ sur un anneau $R$, $R[T]/(g)$ est libre de base $1, T, \ldots, T^{\deg g - 1}$ ; en particulier la classe d'un polynôme non nul de degré $< \deg g$ n'y est pas nulle.

\rubrique{Énoncés}
\begin{lemme}\label{lem:40-dvr}
Soient $A$ un anneau de valuation discrète, $\varpi$ une uniformisante, $u \in A^\times$ et $n \geq 1$. L'anneau $C = A[T]/(T^n - \varpi u)$ est de valuation discrète, d'idéal maximal $(t)$, où $t$ est la classe de $T$.
\end{lemme}

\begin{proof}
Le polynôme $T^n - \varpi u$ est unitaire et d'Eisenstein pour l'idéal $(\varpi)$ : ses coefficients non dominants sont dans $(\varpi)$, et son terme constant $-\varpi u$ n'est pas dans $(\varpi^2)$. Il est donc irréductible dans $A[T]$, qui est factoriel, donc premier, et $C$ est intègre. L'anneau $C$ est fini sur $A$, donc entier, et tout idéal maximal $M$ de $C$ se contracte en un idéal maximal de $A$, c'est-à-dire en $(\varpi)$. Alors $\varpi \in M$, puis $t^n = \varpi u \in M$ et $t \in M$, puisque $M$ est premier. Inversement, tout $x \in M$ s'écrit $x = a + t y$ avec $a \in A$ et $y \in C$ ; comme $a = x - ty \in M \cap A = (\varpi)$ et $\varpi = t^n u^{-1}$, on a $x \in (t)$. Ainsi $M = (t)$ pour tout idéal maximal $M$ : $C$ est local d'idéal maximal $(t)$. Il est noethérien comme quotient de $A[T]$, et $t \neq 0$, puisque $t^n = \varpi u \neq 0$ et que $A \to C$ est injective. Un anneau local noethérien intègre dont l'idéal maximal est principal et non nul est de valuation discrète.
\end{proof}

\begin{enonce}[Page 26, le cusp $T^n = X^2$]\label{prop:40-cusp}
Soient $k$ un corps quelconque, $n \geq 2$, $S = k[[X]][T]/(T^n - X^2)$ et $y$ la classe de $T$.
\begin{enumerate}
\item Si $n$ est impair, ni $X$ ne divise $y$, ni $y$ ne divise $X$ dans $S$ ; $S$ n'est donc pas un anneau de valuation, ni a fortiori de valuation discrète.
\item Si $n = 2m$ est pair, $(y^m - X)(y^m + X) = 0$ et les deux facteurs sont non nuls ; $S$ n'est pas intègre.
\item Si $n = 2$ et si $k$ est de caractéristique~$2$, $(y - X)^2 = 0$ et $y - X \neq 0$.
\end{enumerate}
\end{enonce}

\begin{proof}
1) L'homomorphisme $A = k[[X]] \to k[[Z]]$, $f(X) \mapsto f(Z^n)$, se prolonge en $\varphi : S \to k[[Z]]$ par $y \mapsto Z^2$, puisque $(Z^2)^n = (Z^n)^2$. Soit $B \subset k[[Z]]$ l'ensemble des séries dont les coefficients d'exposant impair $< n$ sont nuls. C'est un sous-anneau : dans le coefficient d'exposant $m$ impair $< n$ d'un produit, chaque terme $a_i b_{m-i}$ a un indice impair $< n$. Il contient $f(Z^n)$, qui n'a que des exposants multiples de $n$, et $Z^2$ ; il contient donc $\varphi(S)$. Si $Xc = y$, alors $Z^n \varphi(c) = Z^2$, donc $Z^{n-2}\varphi(c) = 1$, égalité que le terme constant interdit, puisque $n \geq 3$. Si $yc = X$, alors $Z^2 \varphi(c) = Z^n$ et $\varphi(c) = Z^{n-2}$, qui n'est pas dans $B$ puisque $n - 2$ est impair et $< n$. Or, dans un anneau de valuation, de deux éléments l'un divise l'autre.

2) Le produit des polynômes unitaires $T^m - X$ et $T^m + X$ est $T^{2m} - X^2$, et leurs classes sont non nulles, étant de degré $m < 2m$.

3) $(T - X)^2 - (T^2 - X^2) = 2X(X - T)$ est nul en caractéristique~$2$, et $T - X$ est de degré $1 < 2$.
\end{proof}

\noindent\emph{L'idée.} Les racines $p$-ièmes de $X$ et de $-X + X^2$ donnent des anneaux de valuation discrète par le critère d'Eisenstein, puisque chacun de ces éléments est une uniformisante à une unité près. Leur somme est la racine $p$-ième de $X^2$, qui n'est plus une uniformisante, d'où le cusp. Dans le produit fibré, $-X + X^2$ a déjà une racine $p$-ième venue de $C_1$, à savoir $-s + s^2$, et $t$ en diffère par un élément de puissance $p$-ième nulle.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 26 et 27, la régularité ne passe pas à la somme des torseurs sous $\alpha_p$\piste{40-alpha-p-regular-sum}]
Soient $k$ un corps de caractéristique $p > 0$, $A = k[[X]]$, $C_1 = A[T]/(T^p - X)$ et $C_2 = A[T]/(T^p + X - X^2)$, de racines $s$ et $t$.
\begin{enumerate}
\item $C_1$ et $C_2$ sont des anneaux locaux réguliers.
\item Leur somme dans $H^1(A, \alpha_p) = A/A^p$, l'anneau $A[T]/(T^p - X^2)$ de la classe de $X + (-X + X^2) = X^2$, n'est pas régulière.
\item Le produit fibré $C_1 \otimes_A C_2$ n'est pas réduit : $z = 1 \otimes t + (s - s^2) \otimes 1$ est non nul et $z^p = 0$. Dans $C_1$, on a $-X + X^2 = (-s + s^2)^p$.
\item Il y a un isomorphisme de $C_1$-algèbres $C_1 \otimes_A C_2 \simeq C_1[T]/(T^p)$ qui envoie $z$ sur la classe de $T$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
1) C'est le lemme~\ref{lem:40-dvr} pour $\varpi = X$, avec $u = 1$, puis avec $u = X - 1$, qui est inversible de terme constant $-1$ et vérifie $-X + X^2 = X(X - 1)$.

2) Si $p$ est impair, c'est l'énoncé~\ref{prop:40-cusp}, 1). Si $p = 2$, l'anneau a un nilpotent non nul par l'énoncé~\ref{prop:40-cusp}, 3) ; il n'est donc pas intègre.

3) L'anneau $C_1$ est non nul et $p = 0$ dedans, donc de caractéristique~$p$, et le Frobenius y est additif : $(-s + s^2)^p = (s^2 - s)^p = s^{2p} - s^p = X^2 - X$, puisque $s^p = X$. Le produit fibré est non nul (voir plus bas) et de caractéristique~$p$ pour la même raison, et $z = 1 \otimes t - (-s + s^2) \otimes 1$. Donc
\[ z^p = 1 \otimes t^p - (-s + s^2)^p \otimes 1 = 1 \otimes a - a \otimes 1 = 0, \qquad a = -X + X^2 \in A, \]
car $a \otimes 1 = 1 \otimes a$ pour $a \in A$. Pour voir que $z \neq 0$, soit $D = C_1[T]/(T^p + X - X^2)$, l'extension des scalaires de $C_2$ à $C_1$. L'homomorphisme de $A$-algèbres $C_2 \to D$, $t \mapsto T$, et l'inclusion $C_1 \to D$ définissent $\psi : C_1 \otimes_A C_2 \to D$, $x \otimes y \mapsto x\,\psi_2(y)$. Alors $\psi(z) = T - (-s + s^2)$ est la classe d'un polynôme unitaire de degré $1 < p$, donc non nulle.

4) Soit $E = C_1[T]/(T^p)$, de racine $\tau$, et $b = -s + s^2$. L'anneau $E$ est non nul et de caractéristique~$p$, donc $(\tau + b)^p = \tau^p + b^p = b^p = -X + X^2$ par~3) : l'homomorphisme de $A$-algèbres $\varphi_2 : C_2 \to E$, $t \mapsto \tau + b$, est bien défini, et avec l'inclusion $C_1 \to E$ il définit $\varphi : C_1 \otimes_A C_2 \to E$, $x \otimes y \mapsto x\,\varphi_2(y)$, qui est $C_1$-linéaire. Inversement, $z^p = 0$ par~3), donc $\tau \mapsto z$ définit un homomorphisme de $C_1$-algèbres $\chi : E \to C_1 \otimes_A C_2$. On a $\varphi(z) = (\tau + b) - b = \tau$, donc $\varphi \circ \chi$ fixe le générateur $\tau$ et est l'identité. De même $\chi \circ \varphi$ est $C_1$-linéaire et $\chi(\varphi(1 \otimes t)) = \chi(\tau + b) = z + b \otimes 1 = 1 \otimes t$ ; il est l'identité sur $C_1 \otimes 1$ et sur $1 \otimes C_2$, donc partout.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{root\_add\_pow\_E}, \texttt{C$_2$toE}, \texttt{fibreToE}, \texttt{EtoFibre}, \texttt{fibreEquiv} et \texttt{fibreEquiv\_z} dans \href{\leanblob/AlgebraicGeometry/Folder40.lean}{\texttt{Folder40.\allowbreak{}lean}}.\par\endgroup

\begin{remarque}
Le théorème tient tel que la lecture l'énonce, et plus généralement. Le lemme~\ref{lem:40-dvr} n'utilise ni la complétude de $A$, ni la caractéristique, ni $k$ algébriquement clos, et vaut pour tout $n \geq 1$. L'énoncé~\ref{prop:40-cusp} vaut sur tout corps et pour tout $n \geq 2$. Le calcul de $\psi(z)$ est celui de la lecture : dans $D$, $T^p = -X + X^2 = (-s + s^2)^p$, donc $(T - (-s + s^2))^p = 0$, et le changement de variable $T \mapsto T - (-s + s^2)$ donne $D \simeq C_1[T]/(T^p)$, l'anneau de la page. La lecture en déduit $C_1 \otimes_A C_2 \simeq C_1[T]/(T^p)$ ; le point~4) le démontre directement, sans passer par $D$ ni par le changement de variable : on envoie $t$ sur $\tau + (-s + s^2)$ et, en sens inverse, $\tau$ sur $z$. La piste demande si cet échec de la régularité sous la loi de groupe de $H^1(A, \alpha_p)$ est consigné dans la littérature sur les modèles de torseurs sous $\alpha_p$.
\end{remarque}

\begin{enonce}[Page 27, sur toute $\mathbf F_p$-algèbre]
Soient $p$ premier et $A$ un anneau commutatif dans lequel $p = 0$.
\begin{enumerate}
\item Si $B$ est une $A$-algèbre commutative et $b \in B$ vérifie $b^p = a \in A$, il y a un isomorphisme de $B$-algèbres $B \otimes_A A[T]/(T^p - a) \simeq B[T]/(T^p)$ qui envoie $1 \otimes t$ sur $T + b$.
\item Pour tout $x \in A$, avec $C_1 = A[T]/(T^p - x)$, de racine $s$, et $C_2 = A[T]/(T^p + x - x^2)$, de racine $t$, on a $-x + x^2 = (-s + s^2)^p$ dans $C_1$, et un isomorphisme de $C_1$-algèbres $C_1 \otimes_A C_2 \simeq C_1[T]/(T^p)$ qui envoie $1 \otimes t$ sur $T + s - s^2$.
\end{enumerate}
\end{enonce}

\begin{proof}
1) Dans $B[T]/(T^p)$, où $p = 0$, $(\tau + b)^p = \tau^p + b^p = a$ : $t \mapsto \tau + b$ définit $A[T]/(T^p - a) \to B[T]/(T^p)$, et $y \otimes c \mapsto y\,\varphi(c)$ l'application directe. En sens inverse, $\tau \mapsto 1 \otimes t - b \otimes 1$, dont la puissance $p$-ième est $1 \otimes a - a \otimes 1 = 0$. Les deux composés fixent les générateurs, comme au point~4) du théorème. La formule $(u + v)^p = u^p + v^p$ ne demande que $p = 0$, et aucun anneau n'est supposé non nul. 2) Comme au point~3) du théorème, $(-s + s^2)^p = x^2 - x$, puisque $s^p = x$ ; on applique~1) avec $B = C_1$, $a = -x + x^2$ et $b = -s + s^2$.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{baseChangeEquiv}, \texttt{baseChangeEquiv\_tmul\_root}, \texttt{neg\_add\_sq\_eq\_pow}, \texttt{fibreEquiv} et \texttt{fibreEquiv\_tmul\_root} dans \href{\leanblob/AlgebraicGeometry/Folder40FibreProduct.lean}{\texttt{Folder40FibreProduct.\allowbreak{}lean}}.\par\endgroup

L'isomorphisme de la page~27 tient donc sur toute $\mathbf F_p$-algèbre, $X$ remplacé par un élément quelconque ; l'énoncé~1), de changement de base, est un complément de l'édition.

\rubrique{Non démontré ici} Les algèbres de Hopf, les actions et les deux critères des pages~1 à~15 ; la classification $H^1(A, \alpha_p) = A/A^p$ (pages~18 à~23), et donc l'identification de la loi de groupe de $H^1$ avec l'addition de $A/A^p$, que la page~22 dit ne pas avoir prouvée ; la suite de Frobenius (pages~24 à~26) ; la réduction de tout torseur de $k[[X]]$ à $A[T]/(T^p - X^n)$ par changement d'uniformisante ; la non-régularité de $A[T]/(T^p - X^n)$ pour $n \geq 2$ autre que $n = 2$.
\section[Cote 46 : relever un cocycle à travers la réduction modulo $\mathfrak m$]{Cote 46 : relever un cocycle à travers la réduction modulo $\mathfrak m$\protect\verifie{RingTheory/Folder46}}\label{sec:46}

\rubrique{Le feuillet} La cote 46, \emph{Schémas en groupes et fibrés principaux (Divers)}, quatre-vingt-quatorze pages sans pagination de sa main, réunit des liasses sur le Frobenius, les schémas de Brauer--Severi, la restriction des scalaires et, aux pages 71 à 92, des \q{Petits fourbis cohomologiques} : théorème~90 tordu, théorème de Lang, torsion des cocycles, version semi-locale. Les pages 90 à 92 en sont la dernière étape (\lot{46}{5}{90}). Soient $\mathcal O$ un anneau local, d'idéal maximal $\mathfrak m$ et de corps résiduel $k$ de caractéristique $p$, $\Gamma$ un groupe fini et $A$ une $(\mathcal O, \Gamma)$-algèbre finie, non nécessairement commutative : la marge de la page~90 cite $A = \mathrm M_n(\mathcal O)$. La page affirme que $H^1(\Gamma, A^*) \to H^1(\Gamma, (A/\mathfrak mA)^*) \times H^1(\Lambda, A^*)$ est injective, $\Lambda$ un $p$-sous-groupe de Sylow, et \q{en particulier}, quand $p$ ne divise pas l'ordre de $\Gamma$, que la réduction $H^1(\Gamma, A^*) \to H^1(\Gamma, (A/\mathfrak mA)^*)$ l'est. La lecture modernisée n'en retient que la forme \q{noyau trivial}. On démontre ici ce cas particulier, par une autre voie que la page, et montre qu'il se passe des deux hypothèses que la page discute ; puis l'injectivité elle-même, que la page affirme, et enfin la forme de Sylow, sous la forme \q{noyau trivial}.

\rubrique{Conventions} \emph{Cocycles et cobords.} Le groupe $\Gamma$ opère sur l'anneau $A$ par automorphismes d'anneau, et donc sur le groupe $A^*$ de ses inversibles. Un $1$-cocycle est une application $c : \Gamma \to A^*$ telle que $c(gh) = c(g)\, g(c(h))$ ; c'est un homomorphisme quand l'action est triviale, et en général un homomorphisme \q{tordu} par l'action. Il est cohomologue au cocycle trivial, ou est un cobord, s'il existe $u \in A^*$ avec $c(g) = u^{-1} g(u)$ pour tout $g$. L'ensemble $H^1(\Gamma, A^*)$ des classes n'est pas un groupe quand $A^*$ n'est pas commutatif, seulement un ensemble pointé, et \q{noyau trivial} y est plus faible qu'\q{injectif}. Dire que la classe de $c$ meurt dans $H^1(\Gamma, (A/\mathfrak mA)^*)$, c'est dire que l'image $\bar c$ de $c$ modulo $\mathfrak mA$ est un cobord : $\bar c(g) = \bar v^{-1} g(\bar v)$ pour un inversible $\bar v$ de $A/\mathfrak mA$. La question est de relever ce cobord.

\rubrique{Énoncés} \emph{La voie de la page : dévisser par les puissances de $\mathfrak m$.} Supposons d'abord $\mathfrak m^N A = 0$. La page corrige le cocycle couche par couche. Si $c$ est déjà trivial modulo $\mathfrak m^n A$, on peut l'écrire $c(g) = 1 + a(g)$ avec $a(g) \in \mathfrak m^n A$. Modulo $\mathfrak m^{n+1}A$, le produit $a(g)\,g(a(h))$ disparaît, et la relation de cocycle devient additive : $a(gh) = a(g) + g(a(h))$. La couche $\mathfrak m^n A/\mathfrak m^{n+1}A$ est un groupe abélien, et même un espace vectoriel sur $k$. Sur un tel module, quand $|\Gamma|$ est inversible, tout cocycle additif est un cobord : on pose $w = -\frac{1}{|\Gamma|}\sum_{\sigma} a(\sigma)$, et la relation de cocycle donne $a(g) = g(w) - w$. Alors $1 + w$ est inversible, et $(1+w)^{-1}g(1+w) = 1 + a(g)$ modulo $\mathfrak m^{n+1}A$ : le cocycle est trivial une couche plus bas. Après $N$ couches, il est trivial. L'inversibilité de $|\Gamma|$ est là où sert \q{$p$ ne divise pas $|\Gamma|$} : dans un espace vectoriel sur $k$, diviser par $|\Gamma|$ demande que $|\Gamma| \neq 0$ dans $k$. Pour le cas général, $A$ fini sur $\mathcal O$ sans $\mathfrak m$ nilpotent, la lecture passe à la limite par Artin--Rees.

\noindent\emph{La voie suivie ici : une seule moyenne.} La démonstration du théorème~90 de Hilbert fournit un raccourci. Pour un cocycle $c$ et un élément quelconque $w$ de $A$, posons $b = \sum_{\sigma \in \Gamma} c(\sigma)\,\sigma(w)$. Alors
\[
c(g)\, g(b) = \sum_\sigma c(g)\, g(c(\sigma))\, g\sigma(w) = \sum_\sigma c(g\sigma)\, (g\sigma)(w) = b,
\]
puisque $\sigma \mapsto g\sigma$ permute $\Gamma$. Si $b$ est inversible, cela s'écrit $c(g) = b\, g(b)^{-1}$, et $c$ est un cobord, avec $u = b^{-1}$. Tout revient à choisir $w$ pour que $b$ soit inversible. Si $c$ est trivial modulo $\mathfrak mA$, on prend $w = 1$ : $b = \sum_\sigma c(\sigma)$ est congru à $|\Gamma|$, donc s'écrit $|\Gamma|(1 + x)$ avec $x \in \mathfrak mA$, et il est inversible dès que $|\Gamma|$ l'est et que les éléments $1 + x$, $x \in \mathfrak mA$, le sont. Dans le cas général, on relève $\bar v^{-1}$ en un $w \in A$ ; alors $b \equiv \sum_\sigma \bar v^{-1}\sigma(\bar v)\,\sigma(\bar v^{-1}) = |\Gamma|\, \bar v^{-1}$, et $b = |\Gamma| w (1 + x)$ avec $x \in \mathfrak mA$. Les couches de la page sont ainsi traitées d'un coup : la moyenne se fait dans $A^*$ et non dans chaque quotient abélien.

Reste à voir que $1 + \mathfrak mA$ est fait d'inversibles, et que $w$ l'est. Quand $\mathfrak m^NA = 0$, un élément $x$ de $\mathfrak mA$ vérifie $x^N = 0$, et $1 + x$ a pour inverse $1 - x + x^2 - \cdots \pm x^{N-1}$. Quand $A$ est fini sur $\mathcal O$, c'est le lemme de Nakayama : la multiplication à gauche par $1 + x$ est une application $\mathcal O$-linéaire de $A$ dans lui-même, surjective modulo $\mathfrak mA$ puisqu'elle y est l'identité, donc surjective ; $1 + x$ a un inverse à droite, de même un inverse à gauche, et il est inversible. Un élément $w$ inversible modulo $\mathfrak mA$, avec $ww' = 1 + x$ et $w'w = 1 + y$, $x, y \in \mathfrak mA$, est alors inversible des deux côtés.

\begin{encadre}
\begin{enonce}[D'après les pages 90 à 92, forme reconstituée par l'édition, cas où $p$ ne divise pas l'ordre de $\Gamma$\piste{46-sylow-reduction-criterion}]
Soient $\mathcal O$ un anneau local commutatif, de corps résiduel de caractéristique $p$, $\Gamma$ un groupe fini d'ordre premier à $p$, et $A$ une $\mathcal O$-algèbre, non nécessairement commutative, sur laquelle $\Gamma$ opère par automorphismes d'anneau. On suppose $\mathfrak m^N A = 0$ pour un entier $N$, ou $A$ fini sur $\mathcal O$. Alors le noyau de $H^1(\Gamma, A^*) \to H^1(\Gamma, (A/\mathfrak mA)^*)$ est trivial : un cocycle dont la réduction modulo $\mathfrak mA$ est un cobord est un cobord. Plus généralement, il en est ainsi de $H^1(\Gamma, A^*) \to H^1(\Gamma, B^*)$ pour tout morphisme d'anneaux surjectif $A \to B$ compatible à $\Gamma$ et de noyau contenu dans $\mathfrak mA$.
\end{enonce}
\end{encadre}

\begin{proof}
Soit $c$ un cocycle et $\bar v$ un inversible de $B$ avec $\bar c(g) = \bar v^{-1} g(\bar v)$. Comme $|\Gamma|$ n'est pas divisible par $p$, son image dans le corps résiduel n'est pas nulle, et $|\Gamma|$ est inversible dans $\mathcal O$, donc dans $A$. Les éléments $1 + x$, $x \in \mathfrak mA$, sont inversibles, par nilpotence ou par Nakayama. Relevons $\bar v^{-1}$ et $\bar v$ en $w$ et $w'$ ; $ww'$ et $w'w$ sont de la forme $1 + x$, donc $w$ est inversible. L'élément $b = \sum_\sigma c(\sigma)\,\sigma(w)$ a pour image $\sum_\sigma \bar v^{-1}\,\sigma(\bar v)\,\sigma(\bar v^{-1}) = |\Gamma|\,\bar v^{-1}$, la même que $|\Gamma|\, w$. Donc $b = m(1 + m^{-1}x)$, avec $m = |\Gamma|\,w$ inversible et $x$ dans le noyau, et $b$ est inversible. L'identité $c(g)\,g(b) = b$ donne $c(g) = u^{-1} g(u)$ avec $u = b^{-1}$.
\end{proof}

\noindent\emph{L'idée.} La moyenne a pour réduction $|\Gamma|$ fois un inversible, et cesse d'être inversible quand $p$ divise $|\Gamma|$. Le cas le plus simple le montre : pour une action triviale sur un anneau commutatif, les cobords sont triviaux et les cocycles sont les homomorphismes $\Gamma \to A^*$, et $-1$, d'ordre~$2$ dans $\mathbb Z/4$, se réduit sur $1$ modulo~$2$.

\begin{encadre}
\begin{contrexemple*}[De l'édition : l'hypothèse sur $p$ est nécessaire]
Soit $\Gamma = \mathbb Z/2$, opérant trivialement sur $A = \mathcal O = \mathbb Z/4$, où $\mathfrak m = (2)$, $\mathfrak m^2 = 0$ et $p = 2 = |\Gamma|$. L'application $c$ qui envoie l'élément non trivial de $\Gamma$ sur $-1$ est un cocycle, trivial modulo $\mathfrak m$, puisque $-1 \equiv 1 \pmod 2$. Ce n'est pas un cobord : l'action étant triviale et $A$ commutatif, $u^{-1}g(u) = 1$ pour tout $u$, et $-1 \neq 1$ dans $\mathbb Z/4$.
\end{contrexemple*}
\end{encadre}

\begin{remarque}
La démonstration n'utilise que deux choses : $|\Gamma|$ inversible dans $A$, et $1 + x$ inversible pour $x$ dans le noyau de $A \to B$. Elle ne se sert ni de l'hypothèse du texte, que $\Gamma$ opère trivialement sur $A/\mathfrak mA$, ni de celle de la marge, que $A^\Gamma \to A/\mathfrak mA$ est surjectif, ni d'une action de $\Gamma$ sur $\mathcal O$, ni de la noethérianité, et le cas fini se passe d'Artin--Rees. La page en a besoin parce qu'elle vise la forme de Sylow : la restriction $H^1(\Gamma, A) \to H^1(\Lambda, A)$, injective puisque $[\Gamma : \Lambda]$ est inversible, fournit un $w \in A$ quelconque avec $a(g) = g(w) - w$, et la surjectivité de $A^\Gamma \to A/\mathfrak mA$ sert à corriger ce $w$ par un invariant pour que $\varepsilon(w) = 1$, donc pour que $w$ soit inversible. Quand $\Lambda$ est trivial, la moyenne donne directement un $w$ dans $\mathfrak m^nA$, et la correction n'a pas lieu d'être.
\end{remarque}

\begin{remarque}
La marge qui porte la surjectivité de $A^\Gamma \to A/\mathfrak mA$ est écrite en huit lignes obliques dans la marge gauche de la page~90, reliée par un double trait à \q{Supposons de plus que} ; la transcription, relue sur le fac-similé, y lit avec des doutes sur plusieurs mots \q{Nous supposerons plus précisément que $A^{\Gamma} \to A/\mathfrak{m}A$ est \emph{surjectif}}, avec l'exemple $A = M_n(\mathcal O)$, $\Gamma$ opérant trivialement sur $\mathcal O/\mathfrak m$, et la marge se termine par \q{??} ; \q{surjectif} est souligné deux fois. Une ligne voisine pose que l'ordre de $\Gamma$ est premier à la caractéristique~$p$, lue elle aussi avec doute. L'hypothèse dont la forme de Sylow dépend repose donc encore sur une lecture en partie incertaine, et Grothendieck lui-même la marque d'un double point d'interrogation. Le cas démontré ici n'en dépend pas.
\end{remarque}

\begin{remarque}
Pour $A$ commutatif, l'énoncé découle du lemme du §\,3.6 de Lorenz \cite{lorenz1999}, lu dans sa prépublication (arXiv:math/9808032) ; la version publiée n'a pas été consultée, et sa numérotation peut différer. Lorenz suppose $S$ commutatif et la trace $S \to S^G$ surjective, ce qu'entraîne $|G|$ inversible, et montre que $H^1(G, \mathrm{GL}_n(S)) \to H^1(G, \mathrm{GL}_n(S/\mathrm{rad}\, S))$ est de noyau trivial, par les modules projectifs et Nakayama. Comme $\mathfrak mA$ est contenu dans le radical de Jacobson de $A$ quand $A$ est fini sur $\mathcal O$, le cas $n = 1$ donne le cas commutatif de l'énoncé encadré. Le cas d'une algèbre non commutative à action quelconque, celui de la marge ($A = \mathrm M_n(\mathcal O)$ avec une action qui n'est pas forcément coefficient par coefficient), n'y est pas sous cette forme ; l'argument de moyenne est classique, et l'énoncé n'est pas présenté comme nouveau.
\end{remarque}

\noindent\emph{De noyau trivial à injectif.} Dans un ensemble pointé, un noyau trivial ne dit pas que deux classes de même image sont égales. Les pages~86 à~89 passent de l'un à l'autre en \emph{tordant} l'action par un cocycle $c'$ : on fait opérer $\Gamma$ sur $A$ par $\gamma \star a = c'(\gamma)\,\gamma(a)\,c'(\gamma)^{-1}$, et dire que $c$ et $c'$ sont cohomologues revient à dire qu'un cocycle de l'action tordue est un cobord. On peut éviter de changer d'action en faisant la moyenne directement avec les deux cocycles.

\begin{encadre}
\begin{enonce}[Grothendieck, page 90, injectivité, cas où $p$ ne divise pas l'ordre de $\Gamma$\piste{46-sylow-reduction-criterion}]
Sous les hypothèses de l'énoncé précédent, avec $A$ fini sur $\mathcal O$, l'application $H^1(\Gamma, A^*) \to H^1(\Gamma, B^*)$ est injective : si deux cocycles $c, c' : \Gamma \to A^*$ ont des réductions cohomologues dans $B^*$, ils sont cohomologues, c'est-à-dire que $c(g) = u^{-1}\,c'(g)\,g(u)$ pour un $u \in A^*$.
\end{enonce}
\end{encadre}

\begin{proof}
Pour $w \in A$, posons $u = \sum_\sigma c'(\sigma)\,\sigma(w)\,c(\sigma)^{-1}$. La relation de cocycle donne $g(c(\sigma))^{-1} = c(g\sigma)^{-1} c(g)$, d'où
\[
c'(g)\,g(u) = \sum_\sigma c'(g)\,g(c'(\sigma))\,(g\sigma)(w)\,g(c(\sigma))^{-1} = \sum_\sigma c'(g\sigma)\,(g\sigma)(w)\,c(g\sigma)^{-1}\,c(g) = u\,c(g).
\]
Si $u$ est inversible, cela s'écrit $c(g) = u^{-1} c'(g)\,g(u)$. Soit $v \in B^*$ avec $\bar c(g) = v^{-1}\,\bar c'(g)\,g(v)$ ; relevons $v$ en $w$, inversible comme plus haut. Alors $\bar c'(\sigma)\,\sigma(v)\,\bar c(\sigma)^{-1} = v$ pour tout $\sigma$, de sorte que $u$ a la même image que $|\Gamma|\,w$, et $u = |\Gamma| w (1 + x)$ avec $x$ dans le noyau : $u$ est inversible.
\end{proof}

\noindent Avec $c' = 1$, on retrouve la moyenne de l'énoncé précédent. La moyenne $u$ est celle du théorème~90 pour l'action tordue par $c'$, écrite sans changer d'action.

\noindent\emph{La forme de Sylow.} Reste le facteur $H^1(\Lambda, A^*)$ de la page~90. Quand $p$ divise l'ordre de $\Gamma$, la moyenne sur $\Gamma$ n'est plus possible, mais la moyenne sur les classes à gauche $g\Lambda$ l'est encore, puisque leur nombre $[\Gamma : \Lambda]$ est premier à $p$. Il faut pour cela que le terme $c(g)\,g(z)$ ne dépende que de la classe $g\Lambda$, c'est-à-dire que $c(\lambda)\,\lambda(z) = z$ pour $\lambda \in \Lambda$ : la relation de cocycle donne alors $c(g\lambda)\,(g\lambda)(z) = c(g)\,g\bigl(c(\lambda)\,\lambda(z)\bigr) = c(g)\,g(z)$. C'est là que servent les deux hypothèses de la page. Que $c$ soit un cobord sur $\Lambda$, $c(\lambda) = u^{-1}\lambda(u)$, permet de prendre $z = u^{-1}w$ avec $w$ invariant par $\Lambda$ ; que $w$ puisse être choisi de réduction prescrite modulo $\mathfrak mA$, c'est la surjectivité de la marge.

\begin{encadre}
\begin{enonce}[D'après la page 90 et sa marge, forme \q{noyau trivial}\piste{46-sylow-reduction-criterion}]
Soient $\mathcal O$ un anneau local commutatif, de corps résiduel de caractéristique $p$, $\Gamma$ un groupe fini, $\Lambda$ un sous-groupe d'indice premier à $p$, par exemple un $p$-sous-groupe de Sylow, et $A$ une $\mathcal O$-algèbre finie, non nécessairement commutative, sur laquelle $\Gamma$ opère par automorphismes d'anneau. On suppose que $A^\Lambda \to A/\mathfrak mA$ est surjectif, ce qu'entraîne la surjectivité de $A^\Gamma \to A/\mathfrak mA$ demandée par la marge. Alors une classe de $H^1(\Gamma, A^*)$ triviale dans $H^1(\Gamma, (A/\mathfrak mA)^*)$ et dans $H^1(\Lambda, A^*)$ est triviale. Il en est de même pour tout morphisme d'anneaux surjectif $\pi : A \to B$ compatible à $\Gamma$, de noyau contenu dans $\mathfrak mA$, tel que $A^\Lambda \to B$ soit surjectif.
\end{enonce}
\end{encadre}

\begin{proof}
Soient $u \in A^*$ avec $c(\lambda) = u^{-1}\lambda(u)$ pour $\lambda \in \Lambda$, et $\bar v \in B^*$ avec $\bar c(g) = \bar v^{-1} g(\bar v)$. Choisissons $w \in A^\Lambda$ de réduction $\pi(u)\,\bar v^{-1}$, et posons $z = u^{-1}w$. Pour $\lambda \in \Lambda$,
\[
c(\lambda)\,\lambda(z) = u^{-1}\lambda(u)\,\lambda(u^{-1})\,\lambda(w) = u^{-1} w = z ,
\]
de sorte que $b = \sum_{g\Lambda \in \Gamma/\Lambda} c(g)\,g(z)$ est bien défini. Comme plus haut, $c(\gamma)\,\gamma(b)$ est la même somme, réindexée par $g\Lambda \mapsto \gamma g\Lambda$, d'où $c(\gamma)\,\gamma(b) = b$. La réduction de $z$ est $\bar v^{-1}$, celle de chaque terme est $\bar v^{-1}g(\bar v)\,g(\bar v^{-1}) = \bar v^{-1}$, et celle de $b$ est $[\Gamma : \Lambda]\,\bar v^{-1}$. L'indice est inversible dans $A$, $z$ l'est puisque sa réduction l'est, et $b = m(1 + m^{-1}x)$ avec $m = [\Gamma : \Lambda]\,z$ et $x$ dans le noyau : $b$ est inversible, et $c(g) = b\,g(b)^{-1}$.
\end{proof}

Pour $\Lambda = \Gamma$, l'hypothèse sur $\Lambda$ dit déjà que $c$ est un cobord, et l'énoncé est vide ; pour $\Lambda$ trivial, $A^\Lambda = A$ se surjecte toujours sur $A/\mathfrak mA$, et l'on retrouve le premier énoncé. La démonstration n'utilise pas l'hypothèse du texte que $\Gamma$ opère trivialement sur le corps résiduel. Elle donne le noyau trivial et non l'injectivité : pour comparer deux cocycles $c$ et $c'$ égaux sur $\Lambda$, il faudrait un $w$ qui commute aux $c(\lambda)$, ce que l'invariance par $\Lambda$ ne fournit pas quand $A$ n'est pas commutatif. Pour $A$ commutatif, $H^1(\Gamma, A^*)$ est un groupe et le noyau trivial suffit.

\noindent\emph{L'injectivité dans la forme de Sylow.} Pour comparer deux cocycles $c$ et $c'$, on tord la moyenne comme plus haut : $b = \sum_{g\Lambda} c'(g)\,g(z)\,c(g)^{-1}$. La relation de cocycle donne
\[ c'(g)\,g\bigl(c'(h)\,h(z)\,c(h)^{-1}\bigr) = c'(gh)\,(gh)(z)\,c(gh)^{-1}\,c(g), \]
de sorte que le terme ne dépend que de la classe $g\Lambda$ dès que $c'(\lambda)\,\lambda(z)\,c(\lambda)^{-1} = z$ pour $\lambda \in \Lambda$, et qu'alors $c'(\gamma)\,\gamma(b) = b\,c(\gamma)$. Si $c(\lambda) = u^{-1}c'(\lambda)\,\lambda(u)$ sur $\Lambda$, on prend $z = wu$, et la condition devient $c'(\lambda)\,\lambda(w)\,c'(\lambda)^{-1} = w$ : $w$ doit être invariant par $\Lambda$ pour l'action tordue par $c'$, et non pour l'action donnée. C'est le point que la page ne vérifie pas en ramenant l'injectivité au noyau par torsion : l'hypothèse de la marge doit survivre à la torsion. Elle y survit dans deux cas : quand $c'$ est un cobord $t^{-1}\lambda(t)$ sur $\Lambda$, les invariants tordus sont les $t^{-1}wt$, $w \in A^\Lambda$, ce qui contient le noyau ($c' = 1$) ; quand $A$ est commutatif, l'action tordue est l'action donnée.

\begin{encadre}
\begin{enonce}[D'après la page 90 et sa marge, injectivité, forme reconstituée par l'édition\piste{46-sylow-reduction-criterion}]
Soient $\mathcal O$, $\Gamma$, $\Lambda$, $A$ et $\pi : A \to B$ comme dans l'énoncé précédent, sans supposer $A$ commutatif, et $c$, $c'$ deux cocycles $\Gamma \to A^*$ dont les images dans $H^1(\Gamma, B^*)$ et dans $H^1(\Lambda, A^*)$ coïncident. On suppose que tout élément de $B$ se relève en un $w \in A$ tel que $c'(\lambda)\,\lambda(w)\,c'(\lambda)^{-1} = w$ pour $\lambda \in \Lambda$. Alors $c$ et $c'$ sont cohomologues. L'hypothèse est celle de la marge, $A^\Lambda \to B$ surjectif, quand $c'$ est un cobord sur $\Lambda$ ou quand $A$ est commutatif ; dans ce dernier cas, $H^1(\Gamma, A^*) \to H^1(\Gamma, B^*) \times H^1(\Lambda, A^*)$ est injective.
\end{enonce}
\end{encadre}

\begin{proof}
Soient $u \in A^*$ avec $c(\lambda) = u^{-1}c'(\lambda)\,\lambda(u)$ sur $\Lambda$, $\bar v \in B^*$ avec $\bar c(g) = \bar v^{-1}\,\bar c'(g)\,g(\bar v)$, et $w$ un relèvement tordu-invariant de $\bar v\,\pi(u)^{-1}$. Alors $z = wu$ vérifie $c'(\lambda)\,\lambda(z)\,c(\lambda)^{-1} = z$ : multiplié à droite par $c(\lambda) = u^{-1}c'(\lambda)\lambda(u)$, c'est $c'(\lambda)\lambda(w)\lambda(u) = w\,c'(\lambda)\,\lambda(u)$. La réduction de $z$ est $\bar v$, celle de chaque terme $c'(g)\,g(z)\,c(g)^{-1}$ est $\bar v$, celle de $b$ est $[\Gamma:\Lambda]\,\bar v$, et $b$ est inversible comme dans la démonstration précédente ; $c'(\gamma)\,\gamma(b) = b\,c(\gamma)$ s'écrit $c(\gamma) = b^{-1}c'(\gamma)\,\gamma(b)$. Si $c'(\lambda) = t^{-1}\lambda(t)$ et $w_0 \in A^\Lambda$ relève $\pi(t)\,y\,\pi(t)^{-1}$, l'élément $t^{-1}w_0t$ relève $y$ et est invariant pour l'action tordue ; si $A$ est commutatif, $c'(\lambda)\,\lambda(w)\,c'(\lambda)^{-1} = \lambda(w)$.
\end{proof}

On ne sait pas si l'hypothèse non tordue de la marge suffit en général quand $A$ n'est pas commutatif ; la démonstration par la moyenne ne le donne pas, et l'on n'a pas cherché de contre-exemple.

\begin{sloppypar}
\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Lean définit les cocycles et les cobords à valeurs dans $A^*$ pour un anneau quelconque muni d'une action par automorphismes (\texttt{IsCocycle}, \texttt{IsCoboundary}), sans recourir à la cohomologie des groupes de mathlib, qui est abélienne. Il démontre l'identité de moyenne (\texttt{mul\_smul\_sum}), sa conséquence (\texttt{isCoboundary\_of\_isUnit\_sum}), le noyau trivial pour un morphisme surjectif compatible à $\Gamma$ quand $1 + \mathrm{Ker}$ est fait d'inversibles (\texttt{isCoboundary\_of\_map\_isCoboundary}), la nilpotence de $\mathfrak mA$ quand $\mathfrak m^NA = 0$ et l'inversibilité de $1 + \mathfrak mA$ pour $A$ fini, par Nakayama (\texttt{isNilpotent\_of\_mem\_smul\_top}, \texttt{isUnit\_one\_add\_of\_mem\_smul\_top}), puis les deux formes de l'énoncé encadré (\texttt{ker\_trivial\_of\_pow\_smul\_eq\_bot}, \texttt{ker\_trivial}), l'injectivité (\texttt{mul\_smul\_sum\_twist}, \texttt{isCohomologous\_of\_map}, \texttt{injective}) et le contre-exemple (\texttt{not\_isCoboundary\_signCocycle}). La forme de Sylow, dans \href{\leanblob/RingTheory/Folder46.lean}{\texttt{Folder46.\allowbreak{}lean}}, y est démontrée par la moyenne sur les classes (\texttt{mul\_smul\_sum\_cosets}, \texttt{isCoboundary\_of\_restrict}), puis sur un anneau local pour un sous-groupe d'indice premier à $p$ et pour un sous-groupe de Sylow (\texttt{ker\_trivial\_restrict}, \texttt{ker\_trivial\_sylow}). L'injectivité dans la forme de Sylow y est démontrée par la moyenne tordue sur les classes (\texttt{mul\_smul\_twist\_cocycle}, \texttt{mul\_smul\_sum\_cosets\_twist}, \texttt{isCohomologous\_of\_restrict}), sous l'hypothèse de relèvement pour l'action tordue par $c'$, sur un anneau local (\texttt{injective\_restrict}, \texttt{injective\_sylow}), puis sous l'hypothèse non tordue de la marge quand $c'$ est un cobord sur $\Lambda$ (\texttt{twisted\_lift\_of\_isCoboundary}, \texttt{injective\_sylow\_of\_isCoboundary}) et quand $A$ est commutatif (\texttt{injective\_sylow\_comm}). L'hypothèse \q{$p$ ne divise pas $|\Gamma|$} y est écrite avec la caractéristique du corps résiduel de mathlib. Ne sont pas formalisés l'injectivité dans la forme de Sylow pour $A$ non commutatif sous la seule hypothèse non tordue de la marge, dont on ignore si elle suffit, la base semi-locale des pages~84 à~89 et le passage à la limite par Artin--Rees, que le cas fini rend inutile.
\end{sloppypar}\par\endgroup

\noindent\emph{Pages 84 à 89 : l'inertie.} Avant ces trois pages, la cote en contient six autres (\lot{46}{5}{84}) qui énoncent une version semi-locale du théorème~90. Soient $\mathcal O$ un anneau local, de corps résiduel $k$, sur lequel $\Gamma$ opère ; $\Gamma$ est alors son propre groupe de décomposition $\Gamma_d$, et opère sur $k$. Le groupe d'inertie $\Gamma_i$ est le noyau de cette action : les $\gamma$ qui opèrent trivialement sur~$k$. L'action sur $A$ est semi-linéaire, $\gamma(\lambda a) = \gamma(\lambda)\,\gamma(a)$ pour $\lambda \in \mathcal O$. La page affirme que la restriction $H^1(\Gamma, A^*) \to H^1(\Gamma_i, A^*)$ est injective. Sa démonstration tord l'action, passe par inflation-restriction à $\Gamma/\Gamma_i$ opérant sur $A^{\Gamma_i}$, au-dessus de $\mathcal O^{\Gamma_i}$, admet (\q{on sait que}) que $\Gamma/\Gamma_i$ opère fidèlement sur le corps résiduel de $\mathcal O^{\Gamma_i}$, puis traite le cas $\Gamma_i = \{e\}$ : le cas d'un corps (pages 82 et 83), un dévissage le long des $\mathfrak m^nA$, et Artin--Rees pour conclure. On démontre ici l'énoncé quand $k$ est infini et que l'ordre de $\Gamma_i$ est inversible dans $k$, par une voie plus courte, qui n'a besoin ni de $\mathcal O^{\Gamma_i}$, ni du pas admis, ni du dévissage.

Deux outils suffisent. Le premier est l'indépendance des caractères de Dedekind. Les automorphismes de $k$ définis par les éléments de $\Gamma$ sont deux à deux distincts quand on les regroupe par classes modulo $\Gamma_i$. Si $\sum_\sigma a_\sigma\,\sigma(\mu) = 0$ pour tout $\mu \in k$, la somme des $a_\sigma$ sur chaque classe est donc nulle, en particulier $\sum_{\sigma \in \Gamma_i} a_\sigma = 0$. Avec $a_\sigma = 1$, cela dit que la trace $\mu \mapsto \sum_\sigma \sigma(\mu)$ n'est pas identiquement nulle quand $|\Gamma_i| \neq 0$ dans $k$. Le second outil est un élément de trace un. Relevons dans $\mathcal O$ un $\mu$ de trace non nulle en $\lambda_0$. La trace $t = \sum_\sigma \sigma(\lambda_0)$ est inversible, puisque sa réduction ne s'annule pas, et invariante, donc $\lambda = \lambda_0 t^{-1}$ vérifie $\sum_\sigma \sigma(\lambda) = 1$. Cet élément remplace le $1/|\Gamma|$ de la moyenne : si $\bar c$ et $\bar c'$ sont cohomologues modulo $\mathfrak mA$, par $\bar v = \pi(w)$, la moyenne
\[
u = \sum_{\sigma \in \Gamma} c'(\sigma)\,\sigma(\lambda w)\,c(\sigma)^{-1}
\]
vérifie $c'(\gamma)\,\gamma(u) = u\,c(\gamma)$, et sa réduction est $\sum_\sigma \sigma(\lambda)\,\bar v = \bar v$ ; elle est donc inversible, et $c$, $c'$ sont cohomologues dans $A^*$. Il n'y a ni dévissage ni passage à la limite : le relèvement se fait en une seule moyenne.

\begin{encadre}
\begin{enonce}[D'après les pages 84 à 89, cas local, inertie modérée, corps résiduel infini\piste{46-semilocal-hilbert90-inertia}]
Soient $\mathcal O$ un anneau local commutatif, de corps résiduel $k$ infini, $\Gamma$ un groupe fini qui opère sur $\mathcal O$, $\Gamma_i$ son groupe d'inertie, d'ordre inversible dans $k$, et $A$ une $\mathcal O$-algèbre finie, non nécessairement commutative, munie d'une action semi-linéaire de~$\Gamma$. Alors $H^1(\Gamma, A^*) \to H^1(\Gamma_i, A^*)$ est injective : deux cocycles cohomologues sur $\Gamma_i$ le sont sur $\Gamma$. En particulier, si $\Gamma$ opère fidèlement sur $k$, alors $H^1(\Gamma, A^*) = 1$. Le cas $\mathfrak m = 0$ est le théorème~90 pour une algèbre finie quelconque sur un corps infini.
\end{enonce}
\end{encadre}

\begin{proof}
Soient $c$ et $c'$ deux cocycles, et $u_0 \in A^*$ avec $c(\gamma) = u_0^{-1}c'(\gamma)\,\gamma(u_0)$ pour $\gamma \in \Gamma_i$. Quitte à remplacer $c'$ par $\gamma \mapsto u_0^{-1}c'(\gamma)\,\gamma(u_0)$, on peut supposer $c = c'$ sur $\Gamma_i$. Soit $B = A/\mathfrak mA$, une $k$-algèbre de dimension finie, et $\gamma \star x = c'(\gamma)\,\gamma(x)\,c(\gamma)^{-1}$ l'action tordue de $\Gamma$ sur $B$. Elle est semi-linéaire sur $k$ et fixe $1$ sous $\Gamma_i$. Soit $X$ l'ensemble de ses points fixes, les $x$ avec $c'(\gamma)\,\gamma(x) = x\,c(\gamma)$.

\emph{Lemme de Speiser.} Un élément $v$ fixé par $\Gamma_i$ est dans le $k$-sous-espace engendré par $X$. Sinon, une forme linéaire $f$ s'annule sur $X$ sans s'annuler en $v$. Pour tout $\mu \in k$, la moyenne $\sum_\sigma \sigma \star (\mu v)$ est dans $X$, d'où $\sum_\sigma \sigma(\mu)\,f(\sigma \star v) = 0$. Par Dedekind, $\sum_{\sigma \in \Gamma_i} f(\sigma \star v) = |\Gamma_i|\,f(v) = 0$, ce qui est absurde.

\emph{Un point fixe inversible.} On a donc $1 = \sum_j t_j e_j$, avec des $e_j \in X$ et des $t_j \in k$. Le déterminant de la multiplication à gauche par $\sum_j x_j e_j$ est un polynôme $P$ en les $x_j$, qui vaut $1$ en $t$. Le corps fixe $k^\Gamma$ est infini, puisque $[k : k^\Gamma] \leq |\Gamma|$ et que $k$ est infini. Le polynôme $P$ ne s'annule donc pas partout sur $(k^\Gamma)^n$. Pour un tel point $x$, l'élément $\bar u = \sum_j x_j e_j$ est inversible et reste dans $X$, puisque ses coefficients sont invariants. Ainsi $\bar c$ et $\bar c'$ sont cohomologues dans $B^*$.

\emph{Relèvement.} L'élément de trace un $\lambda$ existe puisque $|\Gamma_i| \neq 0$ dans $k$, et la moyenne ci-dessus relève la cohomologie de $B^*$ à $A^*$, puisque $1 + \mathfrak mA \subset A^*$ par Nakayama. Si $\Gamma$ opère fidèlement sur $k$, alors $\Gamma_i = \{e\}$, et l'hypothèse sur $\Gamma_i$ est vide.
\end{proof}

La démonstration n'utilise pas la noethérianité, ni une hypothèse de normalité, ni l'anneau $\mathcal O^{\Gamma_i}$ : le pas que la page admet n'intervient pas dans ce cas. Le corps infini sert au choix d'un point fixe inversible. Pour un corps fini, la page invoque le théorème de Lang. L'ordre de $\Gamma_i$ inversible sert au lemme de Speiser et à l'élément de trace un. Quand $p$ divise $|\Gamma_i|$, la trace peut être identiquement nulle, et la page passe alors par $\mathcal O^{\Gamma_i}$.

\begin{sloppypar}
\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Dans \href{\leanblob/RingTheory/Folder46.lean}{\texttt{Folder46.\allowbreak{}lean}}, Lean définit l'inertie (\texttt{inertia}) et démontre l'indépendance de Dedekind regroupée par fibres (\texttt{sum\_inertia\_eq\_zero}, \texttt{exists\_sum\_smul\_ne\_zero}), le lemme de Speiser tordu (\texttt{mem\_span\_fixed}), le cas d'un corps infini (\texttt{isCohomologous\_of\_eqOn\_inertia}), l'élément de trace un et le relèvement (\texttt{exists\_sum\_smul\_eq\_one}, \texttt{isCohomologous\_of\_map\_of\_sum\_eq\_one}), puis l'énoncé encadré (\texttt{isCohomologous\_of\_restrict\_inertia}) et le cas d'une action fidèle sur $k$ (\texttt{isCohomologous\_of\_faithful}). Comme plus haut, $A/\mathfrak mA$ est remplacé par un morphisme surjectif $\pi : A \to B$ compatible à $\Gamma$, de noyau contenu dans $\mathfrak mA$, vers une $k$-algèbre de dimension finie à action semi-linéaire.
\end{sloppypar}\par\endgroup

La base semi-locale se traite de la même façon, sans complétion. Soient $\mathcal O$ un anneau commutatif, $\Gamma$ un groupe fini qui opère sur $\mathcal O$, et $\mathfrak m$ un idéal maximal dont les conjugués $\sigma^{-1}(\mathfrak m) = \{a \mid \sigma(a) \in \mathfrak m\}$ sont tous les idéaux maximaux de $\mathcal O$ ; c'est la transitivité de la page~84, et $\mathcal O$ est alors semi-local. On note $\Gamma_d$ le groupe de décomposition de $\mathfrak m$.

\noindent\emph{L'idée.} On fait la moyenne sur $\Gamma$ en pondérant par $L$, qui est dans $\mathfrak m$ après tout $\sigma \notin \Gamma_d$ : modulo $\mathfrak mA$, seuls restent les termes de $\Gamma_d$, et la moyenne redonne la solution $w$ connue sur $\Gamma_d$. L'invariance tordue transporte cette inversibilité modulo $\mathfrak mA$ à chacun des idéaux maximaux conjugués, et Nakayama conclut.

\begin{encadre}
\begin{enonce}[D'après les pages 84 à 89, base semi-locale et première flèche\piste{46-semilocal-hilbert90-inertia}]
Soient $A$ une $\mathcal O$-algèbre finie, non nécessairement commutative, munie d'une action semi-linéaire de~$\Gamma$, et $L \in \mathcal O$ tel que $\sigma(L) \in \mathfrak m$ pour $\sigma \notin \Gamma_d$ et $\sum_{\sigma \in \Gamma} \sigma(L) \equiv 1 \bmod \mathfrak m$. Deux cocycles $c, c' : \Gamma \to A^*$ dont les restrictions à $\Gamma_d$ sont cohomologues modulo $\mathfrak mA$, a fortiori dans $A_{\mathfrak m}^*$, sont cohomologues dans $A^*$. Un tel $L$ existe dès qu'il existe $\lambda \in \mathcal O$ de trace un modulo $\mathfrak m$ pour $\Gamma_d$, en particulier quand l'inertie $\Gamma_i$ est d'ordre inversible dans $k = \mathcal O/\mathfrak m$. Si de plus $k$ est infini, deux cocycles dont les restrictions à $\Gamma_i$ sont cohomologues dans $(A/\mathfrak mA)^*$ sont cohomologues dans $A^*$ : la composée $H^1(\Gamma, A^*) \to H^1(\Gamma_d, A_{\mathfrak m}^*) \to H^1(\Gamma_i, A_{\mathfrak m}^*)$ est injective.
\end{enonce}
\end{encadre}

\begin{proof}
Soit $w \in A$, inversible modulo $\mathfrak mA$, d'inverse $w'$, avec $c'(\delta)\,\delta(w) \equiv w\,c(\delta)$ modulo $\mathfrak mA$ pour $\delta \in \Gamma_d$. La moyenne $u = \sum_{\sigma \in \Gamma} c'(\sigma)\,\sigma(Lw)\,c(\sigma)^{-1}$ vérifie $c'(\gamma)\,\gamma(u) = u\,c(\gamma)$. Modulo $\mathfrak mA$, les termes $\sigma \notin \Gamma_d$ disparaissent, puisque $\sigma(L) \in \mathfrak m$, et chacun des autres vaut $\sigma(L)\,w$ ; donc $u \equiv w$, et $u$ est inversible modulo $\mathfrak mA$. Par l'invariance tordue, $u = c'(\sigma)\,\sigma(u)\,c(\sigma)^{-1}$, et $c(\sigma)\,\sigma(w')\,c'(\sigma)^{-1}$ est un inverse de $u$ modulo $\sigma(\mathfrak m)A$, des deux côtés. Un élément de $A$ inversible modulo chacun des idéaux maximaux est inversible : la multiplication par $u$, à gauche comme à droite, est surjective modulo $\prod_\sigma \sigma(\mathfrak m)$, contenu dans le radical de Jacobson, donc surjective par Nakayama. Ainsi $c$ et $c'$ sont cohomologues.

Pour construire $L$, les restes chinois donnent $e \in \mathcal O$, $e \equiv 1 \bmod \mathfrak m$ et $e \in \sigma^{-1}(\mathfrak m)$ pour $\sigma \notin \Gamma_d$, puisque ces idéaux maximaux sont distincts de $\mathfrak m$ ; on prend $L = e\lambda$. Quand $|\Gamma_i|$ est inversible dans $k$, Dedekind donne $\mu \in k$ de trace non nulle pour $\Gamma_d$, et $\lambda$ relève $\mu$ divisé par sa trace. Enfin, si $k$ est infini, le cas d'un corps démontré plus haut, appliqué à $\Gamma_d$ opérant sur $A/\mathfrak mA$, rend les restrictions à $\Gamma_d$ cohomologues modulo $\mathfrak mA$ dès qu'elles le sont sur $\Gamma_i$.
\end{proof}

La page passe par le complété $\hat A = \prod_{\mathfrak n} \hat A_{\mathfrak n}$, où $\hat A^*$ est induit de $\Gamma_d$, puis redescend par Artin--Rees. L'élément $e$ joue ici le rôle de l'idempotent du facteur $\hat A_{\mathfrak m}$, et la moyenne sur $\Gamma$ celui du lemme de Shapiro. Ce lemme lui-même se démontre sans hypothèse sur les ordres : si $A = \prod_{\Gamma/\Gamma_d} \sigma(e)A$ pour un idempotent $e$ dont les conjugués sont centraux et deux à deux orthogonaux quand ils sont distincts, $\Gamma_d$ le stabilisateur de $e$, deux cocycles $\Gamma \to A^*$ dont les restrictions à $\Gamma_d$ sont cohomologues dans $(eA)^*$ sont cohomologues dans $A^*$, par la moyenne $\sum_{g\Gamma_d} c'(g)\,g(z)\,c(g)^{-1}$ sur les classes, d'inverse $\sum_{g\Gamma_d} c(g)\,g(z^{-1})\,c'(g)^{-1}$.

\begin{sloppypar}
\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Dans \href{\leanblob/RingTheory/Folder46.lean}{\texttt{Folder46.\allowbreak{}lean}}, Lean démontre le critère d'inversibilité sur une base semi-locale (\texttt{surjective\_of\_forall}, \texttt{isUnit\_of\_forall}), l'énoncé encadré pour un $L$ donné (\texttt{isCohomologous\_of\_semilocal}), la construction de $L$ par les restes chinois et par Dedekind (\texttt{exists\_trace\_one\_semilocal}, \texttt{exists\_trace\_one\_mod}), le cas modéré à corps résiduel infini (\texttt{isCohomologous\_of\_restrict\_inertia\_semilocal}) et le lemme de Shapiro pour un produit (\texttt{isCohomologous\_of\_shapiro}). Le groupe de décomposition est un sous-groupe $D$ caractérisé par $\sigma \in D \iff \sigma^{-1}(\mathfrak m) = \mathfrak m$ ; le corps résiduel est un corps $k$ muni d'une surjection $\mathcal O \to k$ de noyau $\mathfrak m$, compatible à $D$, et $A/\mathfrak mA$ est remplacé comme plus haut par un morphisme surjectif vers une $k$-algèbre de dimension finie, de noyau contenu dans $\mathfrak mA$. La localisation $A_{\mathfrak m}$ et la complétion n'interviennent pas : l'hypothèse porte sur la réduction modulo $\mathfrak mA$, plus faible.
\end{sloppypar}\par\endgroup

\rubrique{Non démontré ici} De la même cote :

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 84 à 89, Hilbert~90 semi-local et inertie ; voir aussi Lorenz 1999\piste{46-semilocal-hilbert90-inertia}]\nonverifie
Soient $\mathcal O$ un anneau semi-local noethérien, $\Gamma$ un groupe fini qui opère fidèlement et transitivement sur ses idéaux maximaux, et $A$ une $\mathcal O$-algèbre finie, non nécessairement commutative, munie d'une action semi-linéaire de~$\Gamma$. Les applications $H^1(\Gamma, A^*) \to H^1(\Gamma_d, A_{\mathfrak m}^*) \to H^1(\Gamma_i, A_{\mathfrak m}^*)$ vers les groupes de décomposition et d'inertie sont injectives comme applications d'ensembles pointés, et non seulement de noyau trivial.
\end{theoreme*}
\end{encadre}
{\small La finitude de $A$ sur $\mathcal O$ est ajoutée par l'édition, et un pas que la page admet (\q{on sait que}) peut demander une hypothèse de normalité. Lorenz considère ces applications pour un anneau commutatif et n'en donne que le noyau trivial. La seconde flèche est démontrée plus haut quand $\mathcal O$ est local, $k$ infini et l'inertie modérée, et la base semi-locale avec la première flèche quand l'inertie est modérée (ou, plus généralement, quand $\Gamma_d$ a un élément de trace un modulo $\mathfrak m$), ainsi que le lemme de Shapiro pour un produit. Restent non formalisés la première flèche dans le cas sauvage (complétion et descente par Artin--Rees), l'inertie sauvage, où la page passe à $\mathcal O^{\Gamma_i}$ et admet que $\Gamma/\Gamma_i$ opère fidèlement sur son corps résiduel, et le corps résiduel fini (théorème de Lang). Mathlib n'a pas la cohomologie non abélienne $H^1(\Gamma, A^*)$. On se reportera aux notes de Grothendieck (\lot{46}{5}{84}).\par}
\section[Cote 53 : un monoïde simplifiable est un groupe]{Cote 53 : un monoïde simplifiable est un groupe\protect\verifie{AlgebraicGeometry/Folder53}}\label{sec:53}

\rubrique{Le feuillet} La cote 53, \emph{Groupes algébriques : notes manuscrites (s.d.), lettre (1973)}, trente-trois pages, garde des notes pour un cours sur les groupes algébriques : sur un corps aux pages 2 à 15, sur un anneau aux pages 21 à 33 (distributions, comodules, plongements linéaires). Entre les deux, une lettre d'une autre main, de juin 1973, objecte au cours qu'un monoïde affine de type fini ne se plonge pas toujours dans $\mathrm{GL}_n$ : le monoïde $\{0, 1\}$ muni de la multiplication en est un exemple. La page~21 s'ouvre sur une \q{Rectification} : le plongement fermé multiplicatif se fait dans l'espace des matrices $\mathrm M_n$, et non dans $\mathrm{GL}_n$ (\lot{53}{2}{21}) ; à la page~30, le $\mathrm M$ de la proposition est écrit par-dessus un $\mathrm{GL}$ (\lot{53}{2}{30}).

La page donne aussitôt la raison. Un monoïde $G$ de présentation finie sur un anneau, \q{tel que les translations à g (dr) sont des monos}, par exemple s'il existe un \q{mono $G \to G'$, $G'$ un foncteur en groupes}, serait un groupe ; la fin de la phrase, \q{alors $G$ est un objet groupe}, garde un dernier mot douteux. C'est la lecture de la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; auparavant les deux mots après \q{sont} ne se lisaient pas et la fin se lisait \q{objet gr.-pr.}. La lecture modernisée avait complété les deux mots par \q{des monomorphismes} et propose une démonstration par le théorème d'Ax--Grothendieck (EGA~IV, 10.4.11 \cite{ega4-3}). L'énoncé a donc été reconstruit avant d'être lu : un lecteur dira, sur le fac-similé, si les mots sont bien ceux-là. La vérification porte sur sa forme classique, pour les points sur un corps algébriquement clos.

\rubrique{Contexte} \emph{Pourquoi un monoïde fermé de $\mathrm{GL}_n$ serait un groupe.} Dans un groupe, on simplifie : $ax = ay$ entraîne $x = y$. Un sous-monoïde $S$ de $\mathrm{GL}_n$ hérite de cette propriété, et la multiplication à gauche par $a \in S$ est une application injective de $S$ dans lui-même. Si $S$ était fini, une injection d'un ensemble fini dans lui-même serait une bijection, il existerait $b \in S$ avec $ab = 1$, et $S$ serait un groupe. Pour un ensemble infini, l'argument tombe : dans $\mathbb C^*$, le sous-monoïde $\{1, 2, 4, 8, \ldots\}$ est simplifiable et n'est pas un groupe : la multiplication par~$2$ y est injective sans être surjective. Mais ce sous-monoïde n'est pas une variété : il n'est défini par aucun système d'équations polynomiales.

\noindent\emph{Le théorème d'Ax--Grothendieck.} Sur un corps algébriquement clos $K$, une application polynomiale injective d'une variété affine dans elle-même est surjective \cite{ax1968, borel1969}. L'idée d'Ax est de se ramener au cas fini. Une application polynomiale ne fait intervenir qu'un nombre fini de coefficients. Sur la clôture algébrique de $\mathbb F_p$, ces coefficients vivent dans un corps fini $\mathbb F_q$, et la clôture est la réunion des $\mathbb F_{q^r}$ : sur chacun, l'application envoie un ensemble fini dans lui-même, injectivement, donc surjectivement, et tout point de la variété est atteint. Le passage aux autres corps algébriquement clos, en caractéristique nulle en particulier, se fait par la logique : \q{injective entraîne surjective} s'écrit, à degrés bornés, comme un énoncé du premier ordre, vrai dans tous les corps algébriquement clos de caractéristique $p$ pour $p$ assez grand, donc dans ceux de caractéristique nulle. L'hypothèse \q{algébriquement clos} est nécessaire : sur $\mathbb Q$, $x \mapsto x^3$ est injective et ne prend pas la valeur~$2$. Mathlib contient ce théorème, démontré par la théorie des modèles, sous la forme \texttt{MvPolynomial.\allowbreak{}ax\_grothendieck\_zeroLocus} : pour le lieu des zéros $S \subset K^\iota$ d'un idéal de polynômes et une application polynomiale $S \to S$ injective, elle est surjective sur~$S$.

\rubrique{Conventions} Un monoïde de points d'une variété affine, à loi polynomiale, est un monoïde $M$ muni d'une application injective $\varphi : M \to K^\iota$, $\iota$ fini, dont l'image est le lieu des zéros d'un idéal de $K[X_i]$, et de polynômes $m_i$ en deux jeux de variables tels que $\varphi(xy) = m(\varphi(x), \varphi(y))$. La translation à gauche par $x$ est alors, dans les coordonnées, l'application polynomiale $v \mapsto m(\varphi(x), v)$. On dit que $M$ est simplifiable à gauche si $xy = xz$ entraîne $y = z$.

\rubrique{Énoncés}

\begin{encadre}
\begin{enonce}[D'après la page 21, forme reconstituée par l'édition, sur les points\piste{53-cancellative-monoid-is-group}]
Soient $K$ un corps algébriquement clos et $M$ un monoïde de points d'une variété affine sur $K$, à loi polynomiale. Si $M$ est simplifiable à gauche, tout élément de $M$ est inversible : $M$ est un groupe.
\end{enonce}
\end{encadre}

\begin{proof}
Soit $x \in M$. La translation $y \mapsto xy$ est injective, puisque $M$ est simplifiable. Lue dans les coordonnées, c'est l'application polynomiale $v \mapsto m(\varphi(x), v)$ du lieu des zéros $\varphi(M)$ dans lui-même, injective sur ce lieu puisque $\varphi$ l'est. Par Ax--Grothendieck, elle est surjective, et $\varphi(1)$ est atteint : il existe $y$ avec $\varphi(xy) = \varphi(1)$, donc $xy = 1$. Alors $x(yx) = (xy)x = x = x \cdot 1$, et la simplification donne $yx = 1$. L'élément $y$ est un inverse de $x$ des deux côtés.
\end{proof}

\begin{encadre}
\begin{enonce}[D'après la page 21, sous-monoïdes fermés de $\mathrm{GL}_n$]
Sur un corps algébriquement clos $K$, un sous-monoïde de $\mathrm{GL}_n(K)$ fermé dans $\mathrm{GL}_n$, c'est-à-dire défini par des équations polynomiales en les coefficients de la matrice et en l'inverse de son déterminant, est un sous-groupe.
\end{enonce}
\end{encadre}

\begin{proof}
On repère une matrice inversible $A$ par ses $n^2$ coefficients et par $t = \det(A)^{-1}$ : $\mathrm{GL}_n$ devient le lieu des zéros de $t \det(A) - 1$ dans $K^{n^2 + 1}$, et le sous-monoïde $S$ le lieu des zéros de ses équations et de celle-ci. La loi $(A, t)(B, s) = (AB, ts)$ est polynomiale, et $S$ est simplifiable, comme partie d'un groupe. L'énoncé précédent donne, pour $A \in S$, un $B \in S$ avec $AB = 1$, c'est-à-dire $A^{-1} = B \in S$.
\end{proof}

\begin{remarque}
La démonstration n'utilise que la simplification à gauche, là où la page suppose les translations à gauche et à droite injectives. Le passage de $xy = 1$ à $yx = 1$ est un argument de monoïde, sans géométrie. Un sous-monoïde fermé de $\mathrm{M}_n$ contenu dans $\mathrm{GL}_n$ est fermé dans $\mathrm{GL}_n$ ; c'est un cas particulier du second énoncé. Un sous-monoïde fermé de $\mathrm M_n$ qui contient une matrice non inversible, comme $\{0, 1\}$, n'est évidemment pas un groupe : c'est pourquoi le cours doit plonger les monoïdes dans $\mathrm M_n$.
\end{remarque}

\begin{remarque}
L'énoncé est classique. Brion \cite[§\,2.2, prop.~3]{brion2014} démontre par le même argument (une translation injective est surjective, par le théorème~C d'Ax) qu'un élément d'un monoïde algébrique qui a un inverse à gauche est inversible, et que si $1$ est le seul idempotent, le monoïde est un groupe. Un monoïde simplifiable n'a pas d'autre idempotent que $1$, car $e^2 = e = e \cdot 1$ donne $e = 1$ ; l'énoncé encadré en découle. Pour les monoïdes algébriques linéaires, le livre de Putcha \cite{putcha1988} est la référence que Brion cite ; il n'a pas été relu ici. La fiche de la piste reste \q{non cherchée} pour la forme sur un anneau, avec des monomorphismes de schémas.
\end{remarque}

\noindent\emph{Le critère d'irréductibilité géométrique de la page~9.} La page~9 porte un \q{Rectificatif sur critère d'irréductibilité géom.} (\lot{53}{1}{9}). La page n'écrit pas \q{$X$ irréductible} ; sa démonstration l'utilise (\q{$p(X'_i) = X$}) et la lecture l'ajoute, car sans cette hypothèse l'énoncé est faux (deux droites disjointes et un point de l'une). Sous la forme corrigée par l'édition, l'énoncé est le suivant.

\noindent\emph{L'idée.} Sur une extension galoisienne finie, l'image de $Z$ est irréductible et stable par le groupe de Galois ; elle tombe dans une composante, dont chaque conjuguée passe encore par cette image. Un point de l'image qui n'est que sur une composante force les conjuguées à coïncider, et la composante, stable, est l'image réciproque de son image, qui est $X$. Sur $x^2 + y^2 = 0$, les deux droites conjuguées $x = \pm i y$ se coupent justement à l'origine.

\begin{encadre}
\begin{theoreme*}[Page 9, forme corrigée par l'édition, critère d'irréductibilité géométrique\piste{53-geometric-irreducibility-criterion}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder53GeometricIrreducibility}
Soit $X$ un schéma irréductible sur un corps $k$. Si un $k$-schéma géométriquement irréductible $Z$ s'envoie dans $X$ avec une image non contenue dans l'ensemble des points où passent plusieurs composantes irréductibles de $X_{\bar k}$, alors $X$ est géométriquement irréductible ; un point géométriquement normal de $X_{\mathrm{red}}$ dans l'image suffit. Sans la seconde hypothèse, $x^2 + y^2 = 0$ sur $\mathbf R$, avec pour $Z$ l'origine, est un contre-exemple.
\end{theoreme*}
\end{encadre}

La démonstration de la page se lit ainsi. Soient $k'$ une extension finie galoisienne de $k$, de groupe $G$, $p : X' = X_{k'} \to X$ et $f' : Z' = Z_{k'} \to X'$. L'image $f'(Z')$ est irréductible, puisque $Z'$ l'est, et stable par $G$, puisque $f'$ est défini sur $k$. Elle est contenue dans une composante irréductible $X'_i$ de $X'$. Chaque conjuguée $g X'_i$ est encore une composante et contient $f'(Z')$ ; par l'hypothèse b), un point de $f'(Z')$ n'est que sur une composante, donc $g X'_i = X'_i$. Comme $G$ agit transitivement sur les fibres de $p$, la composante $X'_i$ est l'image réciproque de $p(X'_i)$, et $p(X'_i) = X$ ; donc $X' = X'_i$ est irréductible. Le passage de $k'$ à $\bar k$ se fait par une extension radicielle, qui ne change pas la topologie.

Tout le cœur de l'argument est topologique, et c'est cette étape que Lean vérifie, dans une généralité qui ne mentionne plus de corps.

\begin{encadre}
\begin{enonce}[D'après la page 9, l'étape galoisienne, sous forme topologique]
Soient $X'$ et $X$ des espaces sobres, $X$ irréductible, et $p : X' \to X$ une application fermée qui relève les générisations. Soit $G$ un groupe opérant sur $X'$ par homéomorphismes, transitivement sur chaque fibre de $p$. Si une partie irréductible $S$ de $X'$, stable par $G$, contient un point par lequel ne passe qu'une composante irréductible de $X'$, alors $X'$ est irréductible.
\end{enonce}
\end{encadre}

\begin{proof}
Soit $C$ une composante irréductible de $X'$ contenant $S$, et $s \in S$ le point de l'hypothèse. Pour $g \in G$, $gC$ est une composante, car $x \mapsto gx$ est un homéomorphisme ; elle contient $g S = S$, donc $s$, et l'unicité donne $gC = C$. Si $p(y) = p(x)$ avec $x \in C$, il existe $g$ avec $y = gx \in gC = C$ : la composante $C$ est saturée pour $p$. Reste à voir que $p(C) = X$. Soient $c$ le point générique de $C$ et $\eta$ celui de $X$. Comme $\eta$ se spécialise en $p(c)$ et que $p$ relève les générisations, il existe $x$ qui se spécialise en $c$ avec $p(x) = \eta$. L'adhérence de $x$ est irréductible et contient $C$, donc lui est égale par maximalité, et $x \in C$. Ainsi $p(C)$ est un fermé qui contient le point générique de $X$ : c'est $X$. Comme $C$ est saturée, $C = p^{-1}(p(C)) = X'$.
\end{proof}

Dans l'application, $X'$ est $X_{k'}$ et $p$ le morphisme de changement de base : il est fini, donc fermé, et plat, donc il relève les générisations ; les schémas sont sobres, et $\mathrm{Gal}(k'/k)$ opère transitivement sur les fibres. La page justifie $p(X'_i) = X$ par \q{platitude $p$ + $p$ fermé}, le premier mot douteux (révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; on lisait \q{$p$ ouvert + $p$ fermé}) ; la démonstration ci-dessus remplace l'ouverture par le relèvement des générisations, plus commode à formaliser et vrai ici par platitude.

\noindent\emph{Le contre-exemple.} Sur $\mathbf R$, l'anneau $A = \mathbf R[x,y]/(x^2 + y^2)$ est intègre : le morphisme $\mathbf R[x,y] \to \mathbf C[t]$, $x \mapsto t$, $y \mapsto i t$, a pour noyau exactement $(x^2 + y^2)$. En effet, $y^2 + x^2$ est unitaire en $y$ ; un polynôme du noyau a pour reste $a(x) + b(x)\,y$, qui s'envoie sur $a(t) + i\,t\,b(t)$ ; pour $t$ réel, parties réelle et imaginaire donnent $a(t) = 0$ et $t\,b(t) = 0$, d'où $a = b = 0$. Le noyau d'un morphisme vers un anneau intègre est premier, et $X = \operatorname{Spec} A$ est irréductible. Sur $\mathbf C$, en revanche, $x^2 + y^2 = (x + iy)(x - iy)$, et aucun des deux facteurs n'est nilpotent modulo $x^2 + y^2$ : l'évaluation en $(1, -i)$, point du cône, envoie $x + iy$ sur $2$, et l'évaluation en $(1, i)$ envoie $x - iy$ sur $2$. Le nilradical n'est donc pas premier, et $\operatorname{Spec} \mathbf C[x,y]/(x^2 + y^2)$ n'est pas irréductible : ce sont les deux droites $x = \pm i y$. Le point $Z = \operatorname{Spec} \mathbf R$ s'envoie sur l'origine, où elles se coupent : l'hypothèse b) y est en défaut.

Au niveau des schémas, le contre-exemple s'énonce avec la définition de Mathlib : un morphisme $X \to S$ est géométriquement irréductible si, pour tout corps $K$ et tout $\operatorname{Spec} K \to S$, le produit fibré $X \times_S \operatorname{Spec} K$ est irréductible.

\begin{encadre}
\begin{enonce}[Page 9, le contre-exemple au niveau des schémas]
On a un isomorphisme de $\mathbf C$-algèbres $\mathbf C \otimes_{\mathbf R} \mathbf R[x,y]/(x^2 + y^2) \simeq \mathbf C[x,y]/(x^2 + y^2)$. Le schéma $X = \operatorname{Spec} \mathbf R[x,y]/(x^2 + y^2)$ est intègre, et il n'est pas géométriquement irréductible sur $\mathbf R$.
\end{enonce}
\end{encadre}

\begin{proof}
L'application $z \otimes f \mapsto z f$ de $\mathbf C \otimes_{\mathbf R} \mathbf R[x,y]$ dans $\mathbf C[x,y]$ et l'application $\mathbf C$-linéaire $\mathbf C[x,y] \to \mathbf C \otimes_{\mathbf R} \mathbf R[x,y]$ qui envoie $x$ sur $1 \otimes x$ et $y$ sur $1 \otimes y$ sont des morphismes d'algèbres inverses l'un de l'autre : il suffit de le vérifier sur $x$, $y$ et sur $\mathbf C$. Le produit tensoriel par $\mathbf C$ commute au passage au quotient : $\mathbf C \otimes_{\mathbf R} (\mathbf R[x,y]/I)$ est le quotient de $\mathbf C \otimes_{\mathbf R} \mathbf R[x,y]$ par l'idéal engendré par $1 \otimes I$, et l'isomorphisme précédent envoie $1 \otimes (x^2 + y^2)$ sur $x^2 + y^2$. L'anneau $A$ est intègre (ci-dessus), donc $X$ est intègre. Si $X$ était géométriquement irréductible, la fibre de $X \to \operatorname{Spec} \mathbf R$ au-dessus de $\operatorname{Spec} \mathbf C$ serait irréductible ; c'est $\operatorname{Spec}(A \otimes_{\mathbf R} \mathbf C)$, homéomorphe à $\operatorname{Spec} \mathbf C[x,y]/(x^2 + y^2)$, qui ne l'est pas.
\end{proof}

\begingroup\raggedright
\rubrique{La preuve en Lean} Lean formalise un monoïde de points à loi polynomiale par les données $(\varphi, I, m)$ ci-dessus et démontre les deux énoncés (\texttt{isUnit\_of\_isLeftCancelMul} et \texttt{inv\_mem\_of\_isClosed}) par \texttt{ax\_grothendieck\_zeroLocus} ; les translations y sont écrites comme polynômes par substitution (\texttt{translation}, \texttt{eval\_translation}). La forme de la page n'est pas formalisée : un schéma en monoïdes de présentation finie sur un anneau quelconque, des translations qui sont des monomorphismes de schémas, et la surjectivité des endomorphismes radiciels d'EGA~IV, 10.4.11, qui la démontrerait. Mathlib n'a pas les schémas en monoïdes. Le plongement dans $\mathrm M_n$ de la page~30 n'est pas formalisé non plus.\par\endgroup

\begingroup\raggedright
\noindent Lean démontre l'étape galoisienne (\texttt{irreducibleSpace\_of\_stable}, et \texttt{irreducibleSpace\_of\_map}, où $S$ est l'image d'un espace irréductible $Z'$), avec le lemme \texttt{smul\_mem\_irreducibleComponents}, et le contre-exemple au niveau des anneaux (\texttt{isPrime\_span\_sumSq\_real} par \texttt{ker\_toLines}, et \texttt{not\_irreducibleSpace\_complex}). L'énoncé de la page est démontré au niveau des schémas, avec l'irréductibilité géométrique de mathlib (\texttt{AlgebraicGeometry.\allowbreak{}GeometricallyIrreducible}) et trois résultats de la bibliothèque d'AxiomMath \cite{axiomstacks} : $X$ est géométriquement irréductible dès que $X_{k^{\mathrm{sep}}}$ est irréductible, étape radicielle comprise (Stacks, étiquette 038I) ; $\mathrm{Aut}(k^{\mathrm{sep}}/k)$ opère sur les composantes irréductibles de $X_{k^{\mathrm{sep}}}$ ; une composante fixe est l'image inverse d'une composante de $X$ (038J). La transitivité sur les fibres n'est pas nécessaire : l'argument travaille avec l'image inverse tout entière $p^{-1}(g(Z))$, que chaque automorphisme préserve et qui est irréductible comme image de $Z_{k^{\mathrm{sep}}}$. L'hypothèse b) est faite, comme sur la page, au-dessus d'une extension $L \supset k^{\mathrm{sep}}$ quelconque, par exemple $\bar k$ ; elle redescend à $k^{\mathrm{sep}}$ le long du morphisme plat et surjectif $X_L \to X_{k^{\mathrm{sep}}}$. Voir \texttt{geometricallyIrreducible\_of\_point} et \texttt{geometricallyIrreducible\_of\_point\_extension} dans \href{\leanblobmain/AlgebraicGeometry/Folder53GeometricIrreducibility.lean}{\texttt{Folder53GeometricIrreducibility.\allowbreak{}lean}}. La variante du point géométriquement normal de $X_{\mathrm{red}}$ n'est pas formalisée. Le contre-exemple, lui, est démontré au niveau des schémas : l'isomorphisme $\mathbf C \otimes_{\mathbf R} \mathbf R[x][y] \simeq \mathbf C[x][y]$ (\texttt{baseChangeEquiv}, construit par \texttt{baseChangeHom} et \texttt{baseChangeInv}), puis $\mathbf C \otimes_{\mathbf R} A \simeq \mathbf C[x,y]/(x^2 + y^2)$ (\texttt{tensorQuotSumSqEquiv}, par \texttt{Algebra.\allowbreak{}TensorProduct.\allowbreak{}tensorQuotientEquiv}, \texttt{Ideal.\allowbreak{}quotientEquivAlg} et \texttt{baseChangeEquiv\_tmul\_sumSq}) ; l'intégrité de $X$ (\texttt{isIntegral\_spec\_sumSq}) et l'absence d'irréductibilité géométrique (\texttt{not\_geometricallyIrreducible\_sumSq}, par \texttt{pullbackSpecIso} et \texttt{PrimeSpectrum.\allowbreak{}homeomorphOfRingEquiv}), réunies dans \texttt{isIntegral\_and\_not\_geometricallyIrreducible\_sumSq}, avec la définition \texttt{AlgebraicGeometry.\allowbreak{}GeometricallyIrreducible} de Mathlib. N'est pas formalisée la condition suffisante par un point géométriquement normal de $X_{\mathrm{red}}$.\par\endgroup
\section[Cote 78 : le critère de fermeture des polygones réguliers sur un anneau, et les 2p-gones en bande]{Cote 78 : le critère de fermeture $u_\alpha^n = 1$ sur un anneau, et les $2p$-gones en bande\protect\verifie{NumberTheory/Folder78}}\label{sec:78}

\rubrique{Le feuillet} La cote 78, \emph{[Polygones réguliers et polynômes cyclotomiques] : notes manuscrites (s.d.)}, que l'inventaire date \q{[à partir de 1977]}, compte cent vingt-neuf pages. Elle cherche une définition du polygone régulier dans un plan affine sur un corps, ou un anneau, quelconque, sans longueurs ni angles : un $n$-gone dont chaque automorphisme combinatoire se prolonge d'une seule façon en une affinité. Dans le repère $(s_0, s_1, s_{-1})$ de trois sommets consécutifs, les pages~81 à~85 ramènent un tel polygone, quand il est \q{propre}, à un seul paramètre $\alpha$, l'invariant numérique, et la rotation s'écrit $u_\alpha(x, y) = (1 - y + \alpha x, x)$ (\lot{78}{5}{81}). Les pages~109 à~113, sous le titre \q{Polynômes cyclotomiques}, définissent des polynômes $F_n \in \mathbb Z[U]$, prouvent une identité entre trois produits consécutifs, écrivent les sommets et la matrice de $u^n$ en fonction de $\alpha$ seul et énoncent, \q{soient $k$ un anneau}, que $u_\alpha^n = 1$ si et seulement si $F_n(\alpha) = 0$ (\lot{78}{6}{109}, \lot{78}{6}{111}, \lot{78}{6}{112}). La page~112 conclut \q{la relation $F_n(\alpha) = 1$} et le premier coefficient de Bézout de la page~113, \q{$A_n(U) = F_{n-2}(U) - U F_{n-1}(U)$}, est faux tel qu'il est écrit : l'indice que la note de la transcription dit peu net, celui du premier $F$, se lit $n - 2$ à la révision du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur (\lot{78}{6}{113}) ; la lecture modernisée lit $F_n(\alpha) = 0$ et corrige le coefficient. Les pages~84 et~85, puis~94 à~99, décrivent deux polygones de caractéristique $p$ dont les sommets sont alternativement sur deux droites parallèles : l'\q{impropre}, et celui d'invariant $\alpha = -2$ (\lot{78}{5}{85}, \lot{78}{5}{95}, \lot{78}{5}{99}).

\rubrique{Conventions} $k$ est un anneau commutatif, $\alpha \in k$, et $S_m \in \mathbb Z[U]$, $m \in \mathbb Z$, les polynômes de Tchebychev de seconde espèce renormalisés : $S_0 = 1$, $S_1 = U$, $S_{m+1} = U S_m - S_{m-1}$, de sorte que $S_{-1} = 0$. On pose
\[ F_{2m} = S_{m-1}, \qquad F_{2m+1} = S_m + S_{m-1} \qquad (m \in \mathbb Z), \]
d'où $F_0 = 0$, $F_1 = F_2 = 1$, $F_3 = U + 1$, $F_4 = U$, $F_5 = U^2 + U - 1$, $F_6 = U^2 - 1$. On note $u_\alpha$ la bijection $(x, y) \mapsto (1 - y + \alpha x, x)$ de $k^2$, d'inverse $(x, y) \mapsto (y, 1 - x + \alpha y)$, $s_n = u_\alpha^n(0, 0)$ pour $n \in \mathbb Z$, et $\sigma_1(x, y) = (y, x)$.

\rubrique{Énoncés}

\begin{enonce}[Page 109, les polynômes $F_n$]
Les $F_n$ sont ceux de la page : $F_{-n} = -F_n$ et, pour tout $t \in k$ inversible d'inverse $t'$ et tout entier $m \geq 0$,
\[ F_{2m+2}(t + t')\,(t^2 - 1)\,t^m = t^{2m+2} - 1, \qquad F_{2m+1}(t + t')\,(t - 1)\,t^m = t^{2m+1} - 1. \]
\end{enonce}

\begin{proof}
L'égalité $F_{-n} = -F_n$ se lit sur $S_{-m-2} = -S_m$. Dans chaque classe de parité, la récurrence de $S$ donne $F_{n+4} = U F_{n+2} - F_n$. Les deux formules se vérifient pour $m = 0$ et $m = 1$ ; si $A_m$ désigne le membre de gauche de l'une d'elles, la récurrence donne $A_{m+2} = (t + t')\,t\,A_{m+1} - t^2 A_m$, et $(t^2 + tt')(t^{j+2} - 1) - t^2(t^j - 1) = t^{j+4} - 1 + (tt' - 1)(t^{j+2} - 1)$.
\end{proof}

\noindent\emph{L'idée.} La rotation $u_\alpha$ est affine et commute à ses puissances : $u_\alpha^n$ est l'identité dès qu'elle fixe un sommet, puisqu'elle fixe alors les trois sommets consécutifs d'un repère. Les coordonnées de $s_n$ sont $F_nF_{n+1}(\alpha)$ et $F_{n-1}F_n(\alpha)$, et l'identité de Cassini, qui rend $F_{n-1}$ et $F_{n+1}$ étrangers, ramène leur annulation à la seule équation $F_n(\alpha) = 0$, sans aucune division, donc sur un anneau quelconque.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 109 à 113, le critère de fermeture sur un anneau\piste{78-closure-criterion-over-rings}]
\leavevmode
\begin{enumerate}
\item Pour tout $n \in \mathbb Z$, on a dans $\mathbb Z[U]$
\[ F_n F_{n+1} - U F_{n-1} F_n + F_{n-2} F_{n-1} = 1, \]
c'est-à-dire $A_n F_{n-1} + F_n F_{n+1} = 1$ avec $A_n = F_{n-2} - U F_n$ ; en particulier $F_{n-1}$ et $F_{n+1}$ sont étrangers.
\item Pour tout $n \in \mathbb Z$ et tout $(x, y) \in k^2$, avec $X_n = F_n F_{n+1}(\alpha)$,
\[ u_\alpha^n(x, y) = (1 - x - y)\, s_n + x\, s_{n+1} + y\, s_{n-1}, \]
où $s_n = (X_n, X_{n-1}) = \bigl(F_n F_{n+1}(\alpha), F_{n-1} F_n(\alpha)\bigr)$.
\item Pour $n \in \mathbb Z$, les conditions suivantes sont équivalentes : a) $u_\alpha^n = \mathrm{id}$ ; b) $s_n = s_0$ ; c) $u_\alpha^n(s_i) = s_i$, pour un $i \in \mathbb Z$ donné ; d) $F_n(\alpha) = 0$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
1) Si $n = 2m$, les quatre polynômes sont $S_{m-1}$, $S_m + S_{m-1}$, $S_{m-1} + S_{m-2}$ et $S_{m-2}$ ; en remplaçant $S_m$ par $U S_{m-1} - S_{m-2}$, le membre de gauche devient $S_{m-1}^2 - U S_{m-1} S_{m-2} + S_{m-2}^2$. Si $n = 2m + 1$, il devient de même $S_m^2 - U S_m S_{m-1} + S_{m-1}^2$. Or $Q_m = S_m^2 - U S_m S_{m-1} + S_{m-1}^2$ ne dépend pas de $m$ : $Q_{m+1} = S_{m+1}(S_{m+1} - U S_m) + S_m^2 = -S_{m+1} S_{m-1} + S_m^2 = Q_m$, et $Q_0 = 1$. C'est l'identité de Cassini des $S_m$. La relation de Bézout n'en est qu'une réécriture.

2) L'identité au rang $n + 1$, évaluée en $\alpha$, donne $X_{n+1} = \alpha X_n - X_{n-1} + 1$ pour tout $n$. Notons $V_n(x, y)$ le membre de droite. On a $V_0(x, y) = (x, y)$, puisque $X_0 = X_{-1} = 0$ et $X_1 = X_{-2} = 1$. La récurrence donne $u_\alpha \circ V_n = V_{n+1}$ : la seconde coordonnée de $u_\alpha(V_n(x, y))$ est la première de $V_n(x, y)$, et la première est $1 - (\text{seconde}) + \alpha\,(\text{première})$, où l'on remplace chacun des trois termes $1 - X_{j-1} + \alpha X_j$ par $X_{j+1}$, pour $j = n$, $n + 1$, $n - 1$, les poids $1 - x - y$, $x$, $y$ ayant pour somme $1$. On conclut par récurrence vers le haut et, comme $u_\alpha$ est bijective, vers le bas.

3) a) $\Rightarrow$ b) est clair. d) $\Rightarrow$ a) : si $F_n(\alpha) = 0$, alors $X_n = X_{n-1} = 0$, puis $X_{n+1} = 1$ et $X_{n-2} = 1$ par la récurrence, et la formule de 2) se réduit à $u_\alpha^n(x, y) = (x, y)$. b) $\Rightarrow$ d) : si $F_n F_{n+1}(\alpha) = F_{n-1} F_n(\alpha) = 0$, on multiplie l'identité évaluée en $\alpha$ par $F_n(\alpha)$ :
\[ F_n(\alpha) = F_n(\alpha)\cdot F_nF_{n+1}(\alpha) + \bigl(F_{n-2}(\alpha) - \alpha F_n(\alpha)\bigr)\cdot F_{n-1}F_n(\alpha) = 0. \]
c) $\Leftrightarrow$ b) : $u_\alpha^n$ et $u_\alpha^i$ commutent, donc $u_\alpha^n(s_i) = u_\alpha^i(s_n)$, et $u_\alpha^i$ est injective.
\end{proof}

\begin{remarque}
Le théorème tient tel que la lecture l'énonce, sur tout anneau commutatif et pour tout $n \in \mathbb Z$, diviseurs de zéro compris : la réciproque passe par la relation de Bézout et non par une factorisation. Les colonnes de la formule 2) sont $s_{n+1} - s_n$, $s_{n-1} - s_n$ et $s_n$, soit $\bigl(F_{n+1}(F_{n+2} - F_n), F_n(F_{n+1} - F_{n-1})\bigr)$, $\bigl(F_n(F_{n-1} - F_{n+1}), F_{n-1}(F_{n-2} - F_n)\bigr)$ et $(F_n F_{n+1}, F_{n-1} F_n)$ : c'est la première version de la matrice de la page~111, celle qui est barrée, que la lecture retient. La suite $X_n$ vérifie une récurrence linéaire d'ordre deux avec second membre, et, avec la suite de Lucas $U_m = U_m(\alpha, 1)$ ($U_0 = 0$, $U_1 = 1$, $U_{m+1} = \alpha U_m - U_{m-1}$) \cite{lucas1878}, on a $F_{2m}(\alpha) = U_m$ et $F_{2m+1}(\alpha) = U_{m+1} + U_m$ ; la piste demande si l'équivalence sur un anneau quelconque y figure déjà, sous un autre nom. Le fichier vérifie aussi que $\sigma_1 u_\alpha \sigma_1 = u_\alpha^{-1}$ et $\sigma_1(s_n) = s_{-n}$, de sorte que $u_\alpha$ et $\sigma_1$ font opérer le groupe diédral sur les sommets, et que la forme $f_\alpha(x, y) = x^2 - x + y^2 - y - \alpha xy$ de la page~96 est invariante par $u_\alpha$ et nulle en tous les sommets. Enfin une affinité de $k^2$ est déterminée par ses valeurs en $s_0 = (0, 0)$, $s_1 = (1, 0)$ et $s_{-1} = (0, 1)$ : un automorphisme du polygone combinatoire se prolonge au plus d'une façon.
\end{remarque}

\noindent\emph{L'idée.} Le coefficient juste, $F_{n-2} - U F_n$, sort de l'identité de Cassini. Avec $F_{n-1}$ à la place de $F_n$, l'indice que la page écrit, la combinaison n'est plus constante, et un seul rang et une seule valeur de $U$ suffisent à le voir.

\begin{encadre}
\begin{contrexemple}[Page 113, le coefficient de la page]
Le couple $A_n = F_{n-2} - U F_{n-1}$, $B_n = F_n$ ne vérifie pas $A_n F_{n-1} + B_n F_{n+1} = 1$ pour $n = 4$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Pour $n = 4$, $(1 - U(U + 1))(U + 1) + U(U^2 + U - 1) = 1 - U - U^2$, qui vaut $-1$ en $U = 1$.
\end{proof}

\noindent\emph{Les deux polygones en bande.} Pour $\alpha = -2$, $u_{-2}(x, y) = (1 - y - 2x, x)$ ; le polygone impropre de la page~85 a pour rotation $v(x, y) = (1 - y, -x)$, et l'on pose $t_n = v^n(0, 0)$. Une \emph{caractéristique} $p$ est un entier $p \geq 0$ tel que, pour $m \in \mathbb Z$, l'image de $m$ dans $k$ soit nulle si et seulement si $p$ divise $m$ ; on suppose $k$ non nul.

\begin{enonce}[Pages 84, 85 et 94 à 99, existence des $2p$-gones en bande\piste{78-strip-2p-gon}]
Soit $k$ un anneau non nul de caractéristique $p$.
\begin{enumerate}
\item Pour $m \in \mathbb Z$, $s_{2m} = (-m, m)$ et $s_{2m+1} = (1 + m, -m)$ : les sommets pairs sont sur la droite $x + y = 0$, les impairs sur la droite parallèle $x + y = 1$ (figure~\ref{fig:78-bande}), et $f_{-2}(x, y) = (x + y)(x + y - 1)$.
\item $u_{-2}^n = \mathrm{id}$ si et seulement si $2p$ divise $n$, ce qui équivaut à $F_n(-2) = 0$ ; $u_{-2}$ est d'ordre $2p$, et $s_n = s_m$ si et seulement si $2p$ divise $n - m$.
\item Trois sommets consécutifs ne sont jamais alignés : le déterminant de $(s_{n+1} - s_n, s_{n-1} - s_n)$ vaut $1$. La partie linéaire $(x, y) \mapsto (-2x - y, x)$ est de déterminant~$1$.
\item Pour le polygone impropre, $v^{2m}$ est la translation de vecteur $m\,(1, -1)$, $t_{2m} = (m, -m)$ et $t_{2m+1} = (m + 1, -m)$, sur les deux mêmes droites ; $v^n = \mathrm{id}$ si et seulement si $2p$ divise $n$, $v$ est d'ordre $2p$, $t_n = t_m$ si et seulement si $2p$ divise $n - m$, trois sommets consécutifs ne sont pas alignés (déterminant $\pm 1$), $\sigma_1 v \sigma_1 = v^{-1}$, et la partie linéaire $(x, y) \mapsto (-y, -x)$ est de déterminant $-1$.
\end{enumerate}
\end{enonce}

\begin{proof}
1) Par récurrence sur $m$ dans les deux sens : $u_{-2}(-m, m) = (1 + m, -m)$ et $u_{-2}(1 + m, -m) = (-(m + 1), m + 1)$. La factorisation de $f_{-2}$ est immédiate.

2) Par 1), $s_{2m} = (0, 0)$ équivaut à $m = 0$ dans $k$, c'est-à-dire à $p \mid m$, ou encore à $2p \mid 2m$ ; et $s_{2m+1} = (0, 0)$ imposerait $m = 0$ et $1 + m = 0$, donc $1 = 0$. Le théorème ci-dessus (b $\Leftrightarrow$ a $\Leftrightarrow$ d) donne $u_{-2}^n = \mathrm{id} \iff 2p \mid n \iff F_n(-2) = 0$, d'où l'ordre. Enfin $s_n = s_m$ équivaut à $u_{-2}^{n-m}(s_m) = s_m$, donc à $2p \mid n - m$ par la condition c).

3) Pour $n = 2m$, les deux vecteurs sont $(1 + 2m, -2m)$ et $(2m, 1 - 2m)$, de déterminant $1 - 4m^2 + 4m^2 = 1$ ; le cas impair est analogue.

4) $v(1 - y + m, -x - m) = (x + m + 1, y - m - 1)$ et $v(x + m, y - m) = (1 - y + m, -x - m)$ donnent par récurrence $v^{2m}(x, y) = (x + m, y - m)$ et $v^{2m+1}(x, y) = (1 - y + m, -x - m)$. Les sommets s'en déduisent, et l'on raisonne comme en 2) : $t_{2m} = (0, 0)$ si et seulement si $p \mid m$, $t_{2m+1} \neq (0, 0)$, et $v^{2m}$ est l'identité dès que $m = 0$ dans $k$. Les déterminants se calculent sur les sommets : les vecteurs sont $(1, 0)$ et $(0, 1)$ en un sommet pair, $(0, -1)$ et $(-1, 0)$ en un sommet impair.
\end{proof}

Le point~2 recoupe la proposition~7.2 et les formules (1.6) et (1.7) d'Alderliefste \cite{alderliefste2612b}. En caractéristique $p$ impaire, une racine de $\Psi_{2p^r}$ y est $\alpha = -2$, et $u_\alpha$ est alors d'ordre $2p$ ; modulo~$p$, $\Psi_{2p} \equiv (U + 2)^{(p-1)/2}$ et $\Psi_p \equiv (U - 2)^{(p-1)/2}$. Les deux droites, le polygone impropre et l'unicité de la page~3 n'y figurent pas. Ce texte a été produit par une IA et n'a été vérifié par aucun humain, de son propre aveu. Ces congruences sont vérifiées en Lean (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/pull/108}{GrothendieckArchivesProofs~\#108}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.5cm, y=1.5cm, pt/.style={circle, fill, inner sep=1.2pt}, lab/.style={font=\scriptsize, inner sep=1.5pt}]
\begin{scope}[yshift=0cm]
\draw[black!35] (-5,0) -- (5.6,0); \draw[black!35] (-5,1) -- (5.6,1);
\node[lab, black!55, anchor=west] at (5.7,0) {$x + y = 0$}; \node[lab, black!55, anchor=west] at (5.7,1) {$x + y = 1$};
\draw[thick] (4,0) -- (-3,1) -- (2,0) -- (-1,1) -- (0,0) -- (1,1) -- (-2,0) -- (3,1) -- (-4,0);
\node[pt] at (4,0) {};
\node[lab, below] at (4,0) {$s_{-4}$};
\node[pt] at (-3,1) {};
\node[lab, above] at (-3,1) {$s_{-3}$};
\node[pt] at (2,0) {};
\node[lab, below] at (2,0) {$s_{-2}$};
\node[pt] at (-1,1) {};
\node[lab, above] at (-1,1) {$s_{-1}$};
\node[pt] at (0,0) {};
\node[lab, below] at (0,0) {$s_{0}$};
\node[pt] at (1,1) {};
\node[lab, above] at (1,1) {$s_{1}$};
\node[pt] at (-2,0) {};
\node[lab, below] at (-2,0) {$s_{2}$};
\node[pt] at (3,1) {};
\node[lab, above] at (3,1) {$s_{3}$};
\node[pt] at (-4,0) {};
\node[lab, below] at (-4,0) {$s_{4}$};
\node[font=\small, anchor=east] at (-5.2,0.5) {$\alpha = -2$};
\end{scope}
\begin{scope}[yshift=-2.6cm]
\draw[black!35] (-5,0) -- (5.6,0); \draw[black!35] (-5,1) -- (5.6,1);
\node[lab, black!55, anchor=west] at (5.7,0) {$x + y = 0$}; \node[lab, black!55, anchor=west] at (5.7,1) {$x + y = 1$};
\draw[thick] (-4,0) -- (-3,1) -- (-2,0) -- (-1,1) -- (0,0) -- (1,1) -- (2,0) -- (3,1) -- (4,0) -- (5,1);
\node[pt] at (-4,0) {};
\node[lab, below] at (-4,0) {$t_{-4}$};
\node[pt] at (-3,1) {};
\node[lab, above] at (-3,1) {$t_{-3}$};
\node[pt] at (-2,0) {};
\node[lab, below] at (-2,0) {$t_{-2}$};
\node[pt] at (-1,1) {};
\node[lab, above] at (-1,1) {$t_{-1}$};
\node[pt] at (0,0) {};
\node[lab, below] at (0,0) {$t_{0}$};
\node[pt] at (1,1) {};
\node[lab, above] at (1,1) {$t_{1}$};
\node[pt] at (2,0) {};
\node[lab, below] at (2,0) {$t_{2}$};
\node[pt] at (3,1) {};
\node[lab, above] at (3,1) {$t_{3}$};
\node[pt] at (4,0) {};
\node[lab, below] at (4,0) {$t_{4}$};
\node[pt] at (5,1) {};
\node[lab, above] at (5,1) {$t_{5}$};
\node[font=\small, anchor=east] at (-5.2,0.5) {impropre};
\end{scope}
\end{tikzpicture}
\caption{Les deux polygones en bande de l'énoncé, sur $\mathbf Z$, dans les coordonnées $(x - y,\ x + y)$ du repère $(s_0, s_1, s_{-1})$, où les deux droites sont horizontales. En haut, $s_n = u_{-2}^n(0, 0)$ : $s_{2m} = (-m, m)$ et $s_{2m+1} = (1 + m, -m)$ vont et viennent de part et d'autre de $s_0$, les pairs sur $x + y = 0$, les impairs sur $x + y = 1$. En bas, le polygone impropre $t_n = v^n(0, 0)$ avance en zigzag d'un seul côté, sur les deux mêmes droites. En caractéristique $p$, les deux suites sont périodiques de période $2p$ et l'on obtient un $2p$-gone dans la bande. Figure de l'édition ; Grothendieck dessine à la page~95 les axes, la droite $D$ de direction $a$ et les points $s_0$, $-s_0$ (\lot{78}{5}{95}).}
\label{fig:78-bande}
\end{figure}

Le polygone d'invariant $\alpha = -2$, dessiné sur $\mathbf Q$ dans les coordonnées $(x - y,\ x + y)$ : les sommets pairs sur la droite $x + y = 0$, les impairs sur $x + y = 1$, de $s_{-2}$ à $s_5$. Sur $\mathbf Q$ il ne se referme pas ; en caractéristique $p$, $s_{n + 2p} = s_n$ et c'est un $2p$-gone.
\begin{center}
\begin{tikzpicture}[x=0.95cm, y=1.5cm, every node/.style={font=\small}]
\draw[black!45] (-4.6,0) -- (5.6,0) node[right] {$x + y = 0$};
\draw[black!45] (-4.6,1) -- (5.6,1) node[right] {$x + y = 1$};
\coordinate (a) at (2,0);   % s_{-2}
\coordinate (b) at (-1,1);  % s_{-1}
\coordinate (c) at (0,0);   % s_0
\coordinate (d) at (1,1);   % s_1
\coordinate (e) at (-2,0);  % s_2
\coordinate (f) at (3,1);   % s_3
\coordinate (g) at (-4,0);  % s_4
\coordinate (h) at (5,1);   % s_5
\draw (a)--(b)--(c)--(d)--(e)--(f)--(g)--(h);
\foreach \p in {a,b,c,d,e,f,g,h} \fill (\p) circle (1.5pt);
\node[below] at (a) {$s_{-2}$}; \node[above] at (b) {$s_{-1}$}; \node[below] at (c) {$s_0$}; \node[above] at (d) {$s_1$};
\node[below] at (e) {$s_2$}; \node[above] at (f) {$s_3$}; \node[below] at (g) {$s_4$}; \node[above] at (h) {$s_5$};
\end{tikzpicture}
\end{center}

\begin{remarque}
L'existence tient en toute caractéristique, sans supposer $p$ premier ni impair. Pour $p = 2$, $\alpha = -2 = 0$ et l'on retrouve le carré, d'ordre $4 = 2p$, comme le note la lecture ; pour $p = 0$, les deux rotations sont d'ordre infini et les sommets forment les deux $\infty$-polygones en escalier de la page~85. Le déterminant $-1$ ne sépare le polygone impropre des polygones unimodulaires que si $2 \neq 0$, c'est-à-dire pour $p$ impair. Les formules 1) et 4) montrent que les deux polygones ont le même ensemble de sommets : $s_{2m+1} = t_{2m+1}$ et $s_{2m} = t_{-2m}$. Le premier zigzague en parcourant les deux droites en sens contraires, $(0, 0)$, $(1, 0)$, $(-1, 1)$, $(2, -1)$, et ainsi de suite ; le second monte en escalier en les parcourant dans le même sens, $(0, 0)$, $(1, 0)$, $(1, -1)$, $(2, -1)$, et ainsi de suite. Ils ne diffèrent que par l'ordre des sommets et par le déterminant de la rotation.
\end{remarque}

\begin{remarque}
La factorisation $F_n = \prod_{d \mid n,\, d \geq 3} \Psi_d$ pour tout $n \geq 1$, qui identifie le $F_n$ des pages~109 à~113 au produit des $\Psi_d$ de la page~114, est démontrée à la section~\ref{sec:85}, avec les cas $\Psi_p = F_p$ pour $p$ premier impair (page~115) et $\Psi_4 = U = F_4$ (page~116). Elle n'est pas sur les pages : la lecture dit \q{Cette factorisation est de nous}. Voir \texttt{F\_eq\_prod\_Psi}, \texttt{Psi\_prime\_eq\_F} et \texttt{Psi\_four} dans \href{\leanblob/Geometry/Folder85Factorisation.lean}{\texttt{Folder85Factorisation.\allowbreak{}lean}}.
\end{remarque}

\rubrique{Non démontré ici} L'énoncé de la piste selon lequel le $2p$-gone impropre est le seul polygone régulier fini non unimodulaire, que la page~3 annonce sans démonstration (\q{automatiquement satisfaite sauf dans le cas des polygones réguliers : $2p$ côtés en car.~$p$}, \q{sauf} vérifié sur le fac-similé par Michel Hua, \#35) et qui demande la classification des réalisations régulières ; la proposition de la page~83, qui met les réalisations épinglées en bijection avec les couples $(\alpha, \beta)$ vérifiant $\alpha\beta = 0$ et $\beta(\beta + 2) = 0$ ; le polynôme semi-cyclotomique $\Psi_n$ des pages~114 à~120 au-delà de la factorisation et des deux cas démontrés à la section~\ref{sec:85}, avec la réduction $\Psi_p \equiv (U - 2)^{(p-1)/2}$ modulo $p$ ; le $p$-gone de la parabole (pages~95 et~100), dont la piste est retrouvée dans la littérature ; les gerbes et la descente des pages~39 à~48.
\section[Cote 75 : orientation d'une somme directe indexée par un ensemble sans ordre]{Cote 75 : orientation d'une somme directe indexée par un ensemble sans ordre\protect\verifie[\leanblobmain]{LinearAlgebra/Folder75}}\label{sec:75}

\rubrique{Le feuillet} La cote 75, \emph{Cours C4, DEA : notes manuscrites (s.d.), lettre (1978), tapuscrit (1977-1978)}, trente-deux pages que l'inventaire date \q{1977-1978}, prépare deux cours de Montpellier, sur la géométrie de l'icosaèdre et sur les polygones réguliers au-dessus d'un anneau quelconque. L'outil qui organise les feuillets est le torseur. Les pages~24 et~25 définissent de trois façons l'ensemble $\omega$ des orientations, chaque fois un torseur sous $\{\pm 1\}$ : celui d'un espace vectoriel réel, par les bases modulo $\mathrm{GL}^+$ ; celui d'un module quadratique à base orthonormale, par ces bases modulo $\mathrm{SO}$ ; celui d'un ensemble fini, par les numérotations modulo le groupe alterné. Les pages~26 et~27 écrivent ensuite des \q{formules d'associativité} (\lot{75}{2}{26}). Pour une famille finie $(E_i)_{i \in I}$ d'espaces vectoriels réels de dimensions $d_i$, indexée par un ensemble $I$ sans ordre, et $I^-$ l'ensemble des indices de dimension impaire, la page encadre un isomorphisme canonique
\[
\omega_{\bigoplus_i E_i} \simeq \omega_{I^-} \wedge \bigwedge_{i \in I} \omega_{E_i} .
\]
Elle le construit en concaténant des bases des $E_i$ le long d'une numérotation de $I$, et s'arrête au milieu de la vérification des signes, sur \q{la matrice de passage est de dét.~$+1$ en tous cas\dots}. La page~27 énonce la même formule pour les modules quadratiques et, pour une application d'ensembles finis $p : J \to I$, $\omega_J \simeq \omega_{I^-} \wedge \bigwedge_i \omega_{p^{-1}(i)}$, où $I^-$ est l'ensemble des $i$ dont la fibre est de cardinal impair (\lot{75}{2}{27}). La lecture complète le calcul : échanger deux blocs consécutifs de tailles $d$ et $d'$ coûte $(-1)^{d d'}$. C'est la règle de signe de Koszul. On démontre ici cette règle sous la forme qui rend l'isomorphisme bien défini.

\rubrique{Conventions} Une \emph{numérotation} d'un ensemble fini $X$ de cardinal $n$ est une bijection $e : X \to \{1, \ldots, n\}$. Deux numérotations $f$, $g$ diffèrent par la permutation $g^{-1} \circ f$ de $X$, et une \emph{inversion} de $(f, g)$ est un couple $(x, y)$ tel que $f(x) < f(y)$ et $g(y) < g(x)$. On fixe des entiers $d_i$, $i \in I$, et l'on pose $I^- = \{i \mid d_i \text{ impair}\}$. Une numérotation $e$ de $I$ numérote la réunion disjointe $\Sigma = \coprod_i \{1, \ldots, d_i\}$ par l'ordre lexicographique de $(e(i), a)$ : c'est la \emph{concaténation} $c_e$ des blocs dans l'ordre de $e$. Elle numérote aussi $I^-$ par l'ordre que $e$ y induit, et l'on note $\varepsilon(e, e')$ la signature de la permutation de $I^-$ par laquelle diffèrent les numérotations induites par $e$ et $e'$. La somme directe $\bigoplus_i E_i$ est le produit $\prod_i E_i$, $I$ étant fini.

\rubrique{Énoncés}

\begin{lemme}[signature d'un changement de numérotation]\label{lem:75-inversions}
Deux numérotations $f$, $g$ d'un ensemble fini $X$ diffèrent par une permutation de signature $(-1)^N$, où $N$ est le nombre d'inversions de $(f, g)$.
\end{lemme}

\begin{proof}
Transportée sur $\{1, \ldots, n\}$ par $g$, la permutation est $\tau = f \circ g^{-1}$, et sa signature est $(-1)$ à la puissance du nombre de couples $u < v$ tels que $\tau(v) < \tau(u)$. Le couple $(x, y) = (g^{-1}(v), g^{-1}(u))$ de $X$ vérifie alors $g(x) > g(y)$ et $f(x) < f(y)$ : c'est une inversion de $(f, g)$, et l'on obtient ainsi chaque inversion une fois.
\end{proof}

\noindent\emph{L'idée.} Changer l'ordre des blocs ne change pas l'ordre à l'intérieur d'un bloc ; chaque paire de blocs $(i, j)$ que l'on échange produit $d_i d_j$ inversions, d'où le signe $(-1)^{d_i d_j}$. Ce signe ne vaut $-1$ que si les deux blocs sont de dimension impaire : seuls comptent les échanges entre indices de $I^-$.

\begin{encadre}
\begin{theoreme}[énoncé de l'édition, pages 26 et 27, la règle des signes\piste{75-unordered-orientation-of-direct-sum}]\label{thm:75-signe}
Soient $e$ et $e'$ deux numérotations de $I$. Les concaténations $c_e$ et $c_{e'}$ diffèrent par une permutation de $\Sigma$ de signature
\[
\prod_{(i, j)} (-1)^{d_i d_j} = \varepsilon(e, e') ,
\]
le produit portant sur les couples $(i, j)$ que $e$ et $e'$ rangent dans des ordres différents. En particulier elle ne dépend de $e$ et $e'$ que par l'ordre qu'ils induisent sur $I^-$, à permutation paire près.
\end{theoreme}
\end{encadre}

\begin{proof}
Par le lemme~\ref{lem:75-inversions}, il suffit de compter les inversions de $(c_e, c_{e'})$. Deux éléments $(i, a)$ et $(j, b)$ d'un même bloc, $i = j$, sont rangés par $a$ et $b$ dans les deux concaténations : ils ne forment jamais une inversion. Pour $i \neq j$, ils sont rangés par $e(i)$, $e(j)$ dans l'une, par $e'(i)$, $e'(j)$ dans l'autre, et forment une inversion si et seulement si $(i, j)$ en est une de $(e, e')$. Chaque inversion $(i, j)$ de $(e, e')$ donne donc $d_i d_j$ inversions de $(c_e, c_{e'})$, d'où la signature $\prod (-1)^{d_i d_j}$. Le facteur $(-1)^{d_i d_j}$ vaut $-1$ si et seulement si $d_i$ et $d_j$ sont impairs, et le produit est $(-1)$ à la puissance du nombre d'inversions de $(e, e')$ dont les deux termes sont dans $I^-$. Ce sont exactement les inversions des numérotations que $e$ et $e'$ induisent sur $I^-$, qui sont rangées comme par $e$ et $e'$ ; le lemme~\ref{lem:75-inversions} appliqué à $I^-$ donne $\varepsilon(e, e')$.
\end{proof}

\noindent\emph{L'idée.} À numérotation fixée, la matrice de passage est diagonale par blocs, et son déterminant est le produit des déterminants des blocs. Changer la numérotation des vecteurs permute les colonnes et multiplie le déterminant par la signature du théorème~\ref{thm:75-signe}, c'est-à-dire par $\varepsilon(e, e')$.

\begin{encadre}
\begin{theoreme}[énoncé de l'édition, page 26, déterminant et orientation\piste{75-unordered-orientation-of-direct-sum}]\label{thm:75-det}
Soient $R$ un anneau commutatif, $E_i$ des $R$-modules, et pour chaque $i$ deux bases $b_i$, $b'_i$ de $E_i$ indexées par $\{1, \ldots, d_i\}$. Notons $B_e$ la base de $\prod_i E_i$ obtenue en concaténant les $b_i$ dans l'ordre de $e$, et $B'_{e'}$ celle des $b'_i$ dans l'ordre de $e'$. Alors
\[
\det\nolimits_{B_e}(B'_{e'}) = \varepsilon(e, e') \prod_{i \in I} \det\nolimits_{b_i}(b'_i) .
\]
Si $R$ est un anneau ordonné, par exemple $\mathbf R$, et si chaque $b'_i$ a l'orientation de $b_i$, les bases $B_e$ et $B'_{e'}$ ont la même orientation si $\varepsilon(e, e') = 1$, des orientations opposées si $\varepsilon(e, e') = -1$.
\end{theoreme}
\end{encadre}

\begin{proof}
Les familles $(b_i)$ et $(b'_i)$ définissent deux bases du produit, indexées par $\Sigma$, et la matrice de passage de l'une à l'autre est diagonale par blocs, de blocs les matrices de passage de $b_i$ à $b'_i$. Son déterminant est le produit des déterminants des blocs, $\prod_i \det_{b_i}(b'_i)$ ; c'est le déterminant d'une matrice triangulaire par blocs pour un ordre quelconque sur $I$. Les bases $B_e$ et $B'_{e'}$ sont ces deux bases renumérotées par $c_e$ et par $c_{e'}$. Renuméroter les vecteurs de $B'_{e'}$ par $c_e$ au lieu de $c_{e'}$, c'est les permuter par la permutation du théorème~\ref{thm:75-signe}, ce qui multiplie le déterminant, forme multilinéaire alternée, par sa signature $\varepsilon(e, e')$. Pour l'orientation, les $\det_{b_i}(b'_i)$ sont positifs, leur produit aussi, et le signe de $\det_{B_e}(B'_{e'})$ est celui de $\varepsilon(e, e')$.
\end{proof}

Le théorème~\ref{thm:75-det} est la vérification que la page interrompt. Changer une base $b_i$ sans changer son orientation, ou changer la numérotation de $I$ sans changer l'orientation induite sur $I^-$, ne change pas l'orientation de la base concaténée ; changer l'une des orientations la renverse. L'application qui envoie une orientation de $I^-$ et des orientations des $E_i$ sur l'orientation de $\bigoplus_i E_i$ est donc bien définie, et compatible à l'action de $\{\pm 1\}$ sur chaque facteur : c'est l'isomorphisme encadré. Les numérotations de $I^+$ n'interviennent pas, et l'on peut concaténer selon n'importe quel ordre de $I$ qui induit l'ordre voulu sur $I^-$, comme le note la marge.

\noindent\emph{L'idée.} Le changement de numérotation de $J$ se fait en deux temps : renuméroter chaque fibre dans son bloc, au prix du produit des signatures sur les blocs, puis changer l'ordre des blocs, au prix de $\varepsilon(e, e')$ par le théorème~\ref{thm:75-signe}. La signature étant un morphisme, les deux facteurs se multiplient.

\begin{encadre}
\begin{corollaire}[énoncé de l'édition, page 27, le cas des ensembles finis\piste{75-unordered-orientation-of-direct-sum}]\label{cor:75-fibres}
Soit $p : J \to I$ une application d'ensembles finis, et $d_i$ le cardinal de la fibre $J_i = p^{-1}(i)$. Une numérotation $e$ de $I$ et des numérotations $f_i$ des fibres définissent une numérotation de $J$, par concaténation des $f_i$ dans l'ordre de $e$. Si l'on remplace $e$ par $e'$ et les $f_i$ par $f'_i$, la numérotation de $J$ change par une permutation de signature
\[
\varepsilon(e, e') \prod_{i \in I} \operatorname{sgn}(f'^{-1}_i \circ f_i) .
\]
\end{corollaire}
\end{encadre}

\begin{proof}
La réunion des fibres identifie $J$ à $\coprod_i J_i$, et les $f_i$ l'identifient à $\Sigma$. Le changement se décompose en la permutation de $\Sigma$ qui remplace chaque $f_i$ par $f'_i$ dans son bloc, suivie, à conjugaison près, de la permutation du théorème~\ref{thm:75-signe}. La signature d'une permutation de $\coprod_i J_i$ qui préserve chaque bloc est le produit des signatures sur les blocs : c'est le théorème~\ref{thm:75-det} sur $R = \mathbf Z$, pour la matrice de la permutation, qui est diagonale par blocs. La signature étant un morphisme, et invariante par conjugaison, le produit des deux facteurs est la signature cherchée.
\end{proof}

\begin{remarque}
Le corollaire est la règle de signe de l'isomorphisme $\omega_J \simeq \omega_{I^-} \wedge \bigwedge_i \omega_{J_i}$ de la page~27. La lecture le déduit du cas des espaces vectoriels appliqué à $\mathbf R^J = \bigoplus_i \mathbf R^{J_i}$ ; la démonstration ci-dessus passe par le théorème~\ref{thm:75-signe} directement, et n'utilise le déterminant que sur $\mathbf Z$, pour la signature d'une permutation qui préserve les blocs. Une fibre vide est de cardinal pair et n'intervient pas. Le théorème~\ref{thm:75-det} vaut sur tout anneau commutatif : la page ne l'écrit que pour les espaces réels, mais l'identité de déterminants est celle dont la version quadratique, sur un anneau connexe où $2$ est inversible, aura besoin.
\end{remarque}

\begingroup\raggedright
\rubrique{La preuve en Lean} Lean démontre ces énoncés dans \href{\leanblobmain/LinearAlgebra/Folder75.lean}{\texttt{Folder75.\allowbreak{}lean}}, espace \texttt{Grothendieck.\allowbreak{}Folder75}, sur mathlib seule : le lemme~\ref{lem:75-inversions} est \texttt{sign\_trans\_symm} ; le théorème~\ref{thm:75-signe} est \texttt{sign\_concat\_eq\_prod} (le produit sur les inversions) et \texttt{sign\_concat} (son égalité à $\varepsilon(e, e')$, noté \texttt{oddSign}, que \texttt{oddSign\_eq} écrit comme $(-1)$ au nombre d'inversions dans $I^-$) ; le théorème~\ref{thm:75-det} est \texttt{det\_concatBasis}, sur un anneau commutatif, et \texttt{orientation\_concatBasis}, sur un anneau ordonné ; le corollaire~\ref{cor:75-fibres} est \texttt{sign\_fibreNumbering}, et \texttt{sign\_fibreNumbering\_of\_eq} le cas où seule la numérotation de $I$ change. Deux lemmes absents de mathlib y sont démontrés : le déterminant d'un changement de base de $\prod_i E_i$ qui préserve les facteurs (\texttt{det\_pi\_basis}, par le déterminant d'une matrice triangulaire par blocs) et la signature d'une permutation d'un type somme qui préserve les blocs (\texttt{sign\_sigmaCongrRight}, qui s'en déduit). La formalisation ne trouve rien de faux.\par\endgroup

\rubrique{Non démontré ici} L'isomorphisme encadré comme isomorphisme de $\{\pm 1\}$-torseurs, les torseurs $\omega_{I^-}$, $\omega_{E_i}$ et leur produit contracté n'étant pas définis en Lean (ce qui est démontré est la règle des signes qui rend l'application bien définie) ; la version pour les modules quadratiques à base orthonormale sur un anneau connexe où $2$ est inversible, dont l'identité de déterminants est démontrée mais non les bases orthonormales ni le fait que leurs changements soient de déterminant $\pm 1$ ; la compatibilité des isomorphismes a), b) et c) que la page se donne à établir ; le cas d'un drapeau, $\omega_E \simeq \bigwedge_i \omega_{E_i/E_{i-1}}$, que la page pose sans démonstration ; et le reste du dossier, torseurs, contours, polygones réguliers et isomorphismes exceptionnels.
\section[Cote 64 : la configuration octaédrale en caractéristique 5]{Cote 64 : la configuration octaédrale en caractéristique 5\protect\verifie{AlgebraicGeometry/Folder64}}\label{sec:64}

\rubrique{Le feuillet} La cote 64, \emph{Modules courbes elliptiques en caractéristiques $\neq 2$ : notes manuscrites (s.d.)}, cent cinquante-six pages que l'inventaire date \q{[à partir de 1980-1982]}, consacre sa partie~II aux structures octaédrales dans $\mathbf P^1$ (pages~43 à~52, \lot{64}{3}{44}). Une action fidèle du groupe de Klein se met localement sous la forme $\sigma_1(z) = -z$, $\sigma_2(z) = 1/z$, et la somme des axes est la configuration octaédrale $\Delta = \{0, \infty, \pm 1, \pm i\}$. Pour identifier $\mathrm{Aut}(X, \Delta)$ au groupe des rotations de l'octaèdre, la page~48 calcule le fixateur de deux sommets non opposés, $\infty$ et $-1$ : un tel automorphisme s'écrit $z \mapsto az + (a - 1)$, et s'il n'est pas l'identité il permute $\{0, 1, i, -i\}$. Les quatre conditions sur $a$ qui en résultent ont, dit la page, une intersection vide hors des caractéristiques $2$ et~$5$. La marge note que $a^4 = \pm 4$ \q{ne peut être $= 1$ qu'en car.\ $3$ et $5$}, et la lecture ajoute l'hypothèse \q{$5$ inversible} partout où elle sert.

\rubrique{Énoncés} \emph{L'idée.} Une application affine qui permute quatre points conserve leur somme. Celle de $0$, $1$, $i$, $-i$ vaut~$1$, et $z \mapsto az + (a - 1)$ la change en $5a - 4$ : l'égalité $5a - 4 = 1$ force $a = 1$ dès que $5$ est inversible.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 48]\label{thm:64-fixateur}
Soit $K$ un corps où $2 \neq 0$, et $i \in K$ avec $i^2 = -1$. Si $z \mapsto az + (a - 1)$ envoie $\{0, 1, i, -i\}$ dans lui-même, alors $5(a - 1) = 0$. En particulier, si $5 \neq 0$ dans $K$, le fixateur de $\infty$ et $-1$ dans $\mathrm{Aut}(\mathbf P^1_K, \Delta)$ est trivial.
\end{theoreme}
\end{encadre}

\begin{proof}
Les quatre points sont distincts, puisque $2 \neq 0$. Si $a = 0$, l'image de $0$ est $-1$, qui n'est aucun des quatre points. Sinon l'application est injective, donc permute les quatre points, et conserve leur somme, qui vaut~$1$ ; or elle la change en $a \cdot 1 + 4(a - 1) = 5a - 4$. D'où $5(a - 1) = 0$.
\end{proof}

Les six points de $\Delta$ sont les sommets d'un octaèdre dont les sommets opposés sont $0$ et $\infty$, $1$ et $-1$, $i$ et $-i$. Le fixateur de deux sommets non opposés, $\infty$ et $-1$ (cerclés), permute les quatre autres.
\begin{center}
\begin{tikzpicture}[x=1cm, y=1cm, every node/.style={font=\small}]
\coordinate (inf) at (0,1.9); \coordinate (z) at (0,-1.9);
\coordinate (p1) at (1.9,-0.25); \coordinate (m1) at (-1.9,0.25);
\coordinate (pi) at (0.7,0.55); \coordinate (mi) at (-0.7,-0.55);
\draw (m1)--(mi)--(p1); \draw[densely dashed] (p1)--(pi)--(m1);
\foreach \v in {m1,mi,p1} { \draw (inf)--(\v); \draw (z)--(\v); }
\draw[densely dashed] (inf)--(pi); \draw[densely dashed] (z)--(pi);
\foreach \v in {inf,z,p1,m1,pi,mi} \fill (\v) circle (1.5pt);
\draw (inf) circle (4pt); \draw (m1) circle (4pt);
\node[above=3pt] at (inf) {$\infty$}; \node[below=2pt] at (z) {$0$};
\node[right=2pt] at (p1) {$1$}; \node[left=3pt] at (m1) {$-1$};
\node at (0.95,0.13) {$i$}; \node at (-1.02,-0.1) {$-i$};
\end{tikzpicture}
\end{center}

\noindent\emph{L'idée.} La démonstration précédente n'a besoin de $5 \neq 0$ que pour tirer $a = 1$ de $5(a - 1) = 0$ ; en caractéristique~$5$, la somme ne contraint plus rien. Sur $\mathbf F_5$, où $-1 = 4$ est le carré de~$2$, les six points de $\Delta$ remplissent $\mathbf P^1(\mathbf F_5)$, et toute homographie les préserve : le groupe de la configuration devient trop gros pour être celui de l'octaèdre.

\begin{encadre}
\begin{contrexemple}[énoncé de l'édition, d'après la note de la lecture à la page 49]\label{ce:64-car5}
En caractéristique~$5$, le fixateur de $\infty$ et $-1$ n'est pas trivial : $z \mapsto 2z + 1$ permute $\{0, 1, i, -i\}$. Sur $\mathbf F_5$, avec $i = 2$, la configuration $\Delta$ est $\mathbf P^1(\mathbf F_5)$ tout entier ; les bijections de $\mathbf P^1(\mathbf F_5)$ induites par $\mathrm{GL}_2(\mathbf F_5)$, qui préservent toutes $\Delta$, sont au nombre de $120$ et non de $24$, et le fixateur de $\infty$ et $-1$ est formé de l'identité et des $z \mapsto az + (a - 1)$ pour $a = 2, 3, 4$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Comme $i^2 = -1 = 4$, $i = \pm 2$. Pour $i = 2$, l'application $z \mapsto 2z + 1$ envoie $0 \mapsto 1 \mapsto 3 = -i \mapsto 2 = i \mapsto 0$ ; de même pour $i = -2$. Sur $\mathbf F_5$, les six points $\infty, 0, 1, -1, 2, -2$ sont les six points de $\mathbf P^1(\mathbf F_5)$. Le décompte des bijections induites et du fixateur se fait sur les $625$ matrices de $M_2(\mathbf F_5)$ ; Lean le vérifie par calcul (\texttt{card\_pgl}, \texttt{card\_fixer}).
\end{proof}

\begin{remarque}
La démonstration du théorème~\ref{thm:64-fixateur} n'utilise que $2 \neq 0$ et $5 \neq 0$ : la caractéristique~$3$, que la marge exclut, n'a pas à l'être. Le contre-exemple confirme l'hypothèse \q{$5$ inversible} de la lecture : sans elle, $\mathrm{Aut}(X, \Delta)$ est $\mathrm{PGL}_2(\mathbf F_5)$, d'ordre $120$, et non le groupe des rotations de l'octaèdre, d'ordre~$24$.
\end{remarque}

\rubrique{Non démontré ici} La forme normale locale de la page~46, l'égalité $\mathrm{Aut}(X, \Delta) = \mathrm{Aut}^+_{\mathrm{oct}}(\Delta)$ qui suit du théorème, et les énoncés relatifs au-dessus d'une base, qui restent ouverts :

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 44 à 52, configurations octaédrales sur une base ; voir aussi Beauville~\cite{beauville2010}\piste{64-octahedral-configurations-relative}]\nonverifie
Soit $X$ un fibré en droites projectives sur un schéma $S$ de caractéristiques résiduelles différentes de~$2$. Se correspondent bijectivement : les sous-schémas en groupes de $\mathrm{Aut}_S(X)$ localement isomorphes à $(\mathbf Z/2)^2$, ceux localement isomorphes à $\mathfrak S_4$, et les configurations octaédrales régulières, diviseurs étales de degré~$6$ munis d'une antipodie. Les couples $(X, \Delta)$ dont le torseur d'orientation est identifié à $\mu_4^*$ équivalent aux revêtements étales finis de degré~$4$ de~$S$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 46 à 49). Le corollaire~2 n'est pas démontré, et l'hypothèse qui en fait une équivalence est une addition marginale, \q{munis d'un iso $\underline{\mathrm{Or}}_{\Delta/S} \simeq \mu^*_{4S}$ (on dit qu'ils sont $\mu_4^*$-orientés)}, que la révision du 4 décembre 2026 sur le fac-similé lit sans réserve, la parenthèse comprise, et que le lecteur, Michel Hua, a vérifiée sur le fac-similé (\#35, 5 décembre 2026 ; \lot{64}{3}{52}). Là où la page identifie $\mathrm{Aut}_S(X, \Delta)$ au groupe des rotations de l'octaèdre, l'édition suppose $5$ inversible, hypothèse nécessaire par le contre-exemple~\ref{ce:64-car5}. Beauville traite le cas d'un corps, sans base. Mathlib n'a pas les formes de $\mathbf P^1$ sur une base.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 74 à 79 et 84 à 91, épinglages de Legendre ; voir aussi Antieau--Meier~\cite{antieaumeier2020}\piste{64-legendre-pinning-moduli}]\nonverifie
Sur $\mathbf Z[1/2]$, les courbes elliptiques munies d'un épinglage de Jacobi de niveau~$2$ et d'un épinglage de Legendre (un vecteur tangent à l'origine, tordu par un $\mu_4$-torseur fixé, dont le carré correspond à l'espace tangent de $E/\pm1$ en l'image de l'origine) forment un groupoïde rigide représenté par $U_{0,3} \times \mu_4^*$. Le groupe $\mu_4 \times \mathfrak S_3$ opère sur ce schéma, $\mathfrak S_3$ tautologiquement sur $U_{0,3}$ et par la signature sur~$\mu_4^*$.
\end{theoreme*}
\end{encadre}
{\small La représentabilité est affirmée sans démonstration (page~85). Antieau et Meier (2020, définition~4.4, proposition~4.5 et lemme~4.7 dans la numérotation de arXiv:1608.00851) décrivent, sur $\mathbf Z[1/2]$, l'espace de Legendre $X = \mathbf A^1 \smallsetminus \{0, 1\}$ comme le $C_2$-torseur des racines carrées de $p\,\omega^{\otimes 2}$ au-dessus de $\mathcal M(2) \simeq BC_{2,X}$, et notent que l'action de $\mathfrak S_3$ ne se relève pas strictement à $X$ ; l'épinglage tordu par $\mu_4^*$, qui rend l'action de $\mu_4 \times \mathfrak S_3$ stricte sur $U_{0,3} \times \mu_4^*$, n'y figure pas. Le $\mathfrak S_3$ qui opère ici sur $U_{0,3}$ est celui des sections~\ref{sec:62} et~\ref{sec:146}. Mathlib n'a pas les espaces de modules de courbes elliptiques. On se reportera aux notes de Grothendieck (\lot{64}{4}{74}). Les identités en coordonnées de l'action de $\mathfrak S_3$ sont démontrées dans l'encadré suivant ; les groupoïdes d'épinglages, leur représentabilité et l'action sur le schéma $U_{0,3} \times \mu_4^*$ ne le sont pas.\par}

\noindent\emph{L'idée.} La courbe $y^2 = x(x - 1)(x - t)$ ne dépend que de l'ensemble de ses racines $0$, $1$, $t$. Permuter les racines, puis ramener les deux premières en $0$ et $1$ par une translation et une homothétie, donne une autre courbe de Legendre, de paramètre $t'$ homographique en $t$ ; l'homothétie demande une racine carrée de $Ct + D$. Sur le modèle tordu par $F$, le changement de variables s'écrit avec $u = \zeta\,(Ct + D)^2$, sans racine carrée de $Ct + D$, et il ne reste que la racine carrée $\zeta$ de la signature.

\begin{encadre}
\begin{enonce}[D'après les pages 74 à 79 et 84 à 91, la famille de Legendre et l'action de $\mathfrak S_3$ par la signature\piste{64-legendre-pinning-moduli}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder64Legendre}
Soient $R$ un anneau commutatif, $t \in R$ et $E_t : y^2 = x(x - 1)(x - t)$ la courbe de Legendre.
\begin{enumerate}
\item $\Delta(E_t) = 16\,t^2(t - 1)^2$ ; si $2$, $t$ et $t - 1$ sont inversibles, $E_t$ est une courbe elliptique et $j(E_t)\,t^2(t - 1)^2 = 256\,(t^2 - t + 1)^3$.
\item Soient $\sigma$ une permutation des racines $e = (0, 1, t)$, $Ct + D = e_{\sigma 1} - e_{\sigma 0}$, $At + B = e_{\sigma 2} - e_{\sigma 0}$, et $t' \in R$ avec $(Ct + D)\,t' = At + B$. Alors $AD - BC = \mathrm{sg}(\sigma)$, et pour toute unité $u$ telle que $u^2 = Ct + D$, le changement de variables $x = u^2 x' + e_{\sigma 0}$, $y = u^3 y'$ envoie $E_t$ sur $E_{t'}$ ; en particulier $j(E_{t'}) = j(E_t)$.
\item Soient $F = t(t - 1)$ et $\zeta \in R$ avec $\zeta^2 = \mathrm{sg}(\sigma)$. Sur le modèle $Y^2 = X(X - F)(X - Ft)$, le changement de variables de paramètre $u = \zeta\,(Ct + D)^2$ et de translation $F e_{\sigma 0}$ envoie le modèle de $t$ sur celui de $t'$, et $s = u\,F(t')/F(t)$ vérifie $s\,(Ct + D) = \mathrm{sg}(\sigma)\,\zeta$ et $s^2 (Ct + D)^2 = AD - BC$.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) Calcul direct sur les coefficients de Weierstrass ; $j\Delta = c_4^3$ avec $c_4 = 16(t^2 - t + 1)$, et $16$ est inversible (\texttt{legendre\_$\Delta$}, \texttt{legendre\_c$_4$}, \texttt{isElliptic\_legendre}, \texttt{legendre\_j}). (2) La courbe $y^2 = \prod_i (x - e_i)$ ne dépend pas de l'ordre des racines, et le changement $(u, r, 0, 0)$ envoie les racines $e$ sur $e'$ dès que $e = u^2 e' + r$ ; avec $r = e_{\sigma 0}$ et $u^2 = Ct + D$, les nouvelles racines sont $0$, $1$ et $t'$ (\texttt{legendre\_variableChange}, \texttt{legendre\_j\_perm}). Le déterminant se vérifie sur les six permutations (\texttt{det\_mobius}). Pour $t \mapsto 1 - t$, $u^2 = -1$ (\texttt{legendre\_one\_sub}) ; pour $t \mapsto 1/t$, $u^2 = t$ : sur $E_t$ même, l'action de $\mathfrak S_3$ demande des racines carrées de $-1$, de $t$ et de $1 - t$. (3) Le produit de Vandermonde des racines change par la signature, d'où le cocycle $(Ct + D)^3 F(t') = \mathrm{sg}(\sigma) F(t)$, qui donne les deux identités (\texttt{pinned\_variableChange}, \texttt{pinned\_tangent}, \texttt{pinned\_tangent\_sq}). Les identités sont démontrées sans inverse, $t'$ étant donné par la relation $(Ct + D)\,t' = At + B$.

Le modèle est la tordue quadratique $F y^2 = x(x - 1)(x - t)$ de $E_t$, et le vecteur tangent épinglé à l'origine est $F^{-1}\partial_W$, $W = X/Y$. Si le changement $(u, r, 0, 0)$ multiplie $\partial_W$ par $u$, ce qui se lit sur $W = X/Y$ mais n'est pas démontré, mathlib n'ayant pas l'espace tangent à l'origine, il envoie le vecteur épinglé de $t$ sur $s$ fois celui de $t'$, et $s^2 = g_\sigma'(t) = \mathrm{sg}(\sigma)/(Ct + D)^2$, l'action tautologique sur $\mathcal O(2)$ tordue par la signature, comme en~(53). Une permutation paire ne demande que $\zeta = \pm 1$, une impaire $\zeta = \pm i$ : c'est la forme en coordonnées de \q{$\mathfrak S_3$ opère sur $\mu_4^*$ par la signature}, (47) et (51~bis). La normalisation de l'épinglage (la torsion par $F$, le vecteur $F^{-1}\partial_W$, le choix de $\zeta$ au lieu du $\mu_4$-torseur $Q_0$) est celle de la lecture. Ne sont pas formalisés les groupoïdes d'épinglages de Legendre et de Legendre--Jacobi, leur rigidité, leur représentabilité par $U_{0,3} \times \mu_4^*$, les torseurs $Q_0$ et $L_{E/S}$, l'action de $\mu_4 \times \mathfrak S_3$ sur ce schéma et sur $\mathcal O(1)$, ni les énoncés sur une base.\par}

\noindent\emph{L'idée.} Les six substitutions forment un groupe qui fixe $j$ ; les fonctions sur $U_{0,3}$ qu'elles fixent sont celles qui ne dépendent que de~$j$, et $U_{0,3}$ est un revêtement de degré six de la droite des $j$.

\begin{encadre}
\begin{enonce}[D'après les pages 84 à 91, le quotient de $U_{0,3}$ par les six substitutions est la droite des $j$]{\protect\verifie[\leanblobmain]{AlgebraicGeometry/Folder64LegendreQuotient}}
Soient $R$ un anneau commutatif où $2$ est inversible et $\Lambda = R[t, (t(t - 1))^{-1}]$ l'anneau de $U_{0,3}$. Les six substitutions de la page, $t \mapsto t'$ pour les permutations des racines $0$, $1$, $t$, sont exactement les éléments du groupe anharmonique de $\Lambda$ et fixent $j(E_t) = 256\,(t^2 - t + 1)^3 / (t(t - 1))^2$. Si de plus $6$ n'est pas diviseur de zéro dans $R$, un élément de $\Lambda$ fixé par les six substitutions est un polynôme en $j(E_t)$ à coefficients dans $R$, et $\Lambda$ est libre de rang six sur $R[j]$.
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} Sur l'anneau de Legendre de Tau Ceti, $(t^2 - t + 1)^3 = u\,(t(t - 1))^2$, d'où $j(E_t) = 256\,u$ par l'énoncé précédent (\texttt{legendre\_lambda\_j}). Chaque permutation $\sigma$ donne l'élément du groupe anharmonique qui envoie $t$ sur le paramètre $t'$ de l'énoncé précédent, et réciproquement (\texttt{exists\_anharmonic\_of\_perm}, \texttt{exists\_perm\_of\_anharmonic}) ; chacun fixe $u$, donc $j$ (\texttt{anharmonic\_j}). Les invariants du groupe anharmonique sont les polynômes en $u$ et $\Lambda$ est libre de rang six sur $R[u]$, d'après Tau Ceti (\texttt{TauCeti.finrank\_legendreRing}, d'après Katz et Mazur, 8.2.1) ; d'où l'énoncé (\texttt{exists\_eq\_aeval\_j\_of\_fixed}). L'énoncé porte sur les anneaux : le quotient comme schéma, $U_{0,3} \to \mathbf A^1_j$, en est le spectre. Il donne le quotient grossier de la base, non le groupoïde des épinglages, qui reste non formalisé. La partie de Tau Ceti utilisée est celle de son commit 0642eae, compilée sur la version de Mathlib du dépôt après huit corrections d'une ligne (projections numériques, un lemme renommé).\par}
\section[Cote 80 : un contre-exemple au théorème des arrangements cruciaux]{Cote 80 : un contre-exemple au théorème des arrangements cruciaux\protect\verifie{Combinatorics/Folder80}}\label{sec:80}

\rubrique{Le feuillet} La cote 80, \emph{Systèmes de pseudo-droites}, n'est pas datée de sa main ; l'inventaire la date \q{à partir de 1981}, et une notice administrative du 13~mai 1981, à la page~27, appuie cette date. Un arrangement de pseudo-droites est une famille finie de courbes fermées simples du plan projectif réel qui se coupent deux à deux en un seul point ; les droites en sont l'exemple. Les pages~20 à~28 cherchent les arrangements \q{cruciaux} et leur donnent des noms (\lot{80}{2}{22}) : $\mathrm{I}_N$, $\mathrm{I}_{p,q}$ et $\mathrm{II}'_{p,q}$ sont formés de deux faisceaux, c'est-à-dire que deux sommets suffisent pour que chaque pseudo-droite passe par l'un d'eux ; $\mathrm{II}_4$ et $\mathrm{II}_5$ sont quatre et cinq pseudo-droites en position générale, sans trois concourantes ; $\mathrm{III}_6$ est le quadrangle complet, les six droites qui joignent quatre points dont trois ne sont jamais alignés (quatre points triples) ; $\mathrm{IV}_7$ est un quadrilatère complet et ses trois diagonales. La page~24 énonce (\lot{80}{2}{24}) :

\begin{quote}
\emph{Théorème : supposons qu'il n'existe pas deux sommets tels que tte ps.\ droite passe par l'un d'eux [\dots]. Supposons de plus $N \geq 5$ (sinon c'est le cas $\mathrm{II}_4$) que K ne contienne pas de sous-arrangement du type $\mathrm{II}_5$ ; elle est de l'un des types suivants : $\mathrm{III}_6$, $\mathrm{IV}_7$.}
\end{quote}

\rubrique{Énoncés} Pour le réfuter, des droites suffisent (figure~\ref{fig:80-contre-exemple}). La clause \q{$N \geq 5$ (sinon c'est le cas $\mathrm{II}_4$)} est biffée sur la page puis rétablie par une rangée de tirets, selon la relecture du 5 décembre 2026 sur le fac-similé, vérifiée sur le fac-similé par Michel Hua, \#35 (on la donnait jusque-là pour biffée) ; elle ne change rien à la réfutation, le contre-exemple ayant six droites. On écrit une droite $u_0x + u_1y + u_2z = 0$ du plan projectif comme un triplet d'entiers $u$ ; trois droites $u, v, w$ sont concourantes si et seulement si le déterminant de la matrice de lignes $u, v, w$ est nul. Toutes les vérifications deviennent alors des calculs finis sur des entiers.

\noindent\emph{L'idée.} Avec des pentes bien choisies, un triangle dont chaque sommet porte une troisième droite n'a que trois points triples. Deux points triples ont un côté commun, si bien qu'aucune paire de sommets ne porte les six droites ; et retirer une droite en laisse toujours trois concourantes, si bien qu'aucun $\mathrm{II}_5$ n'apparaît. L'arrangement échappe pourtant aux deux types permis, qui ont quatre points triples ou sept droites.

\begin{encadre}
\begin{contrexemple}[Énoncé de l'édition, page 24]
Soient $A = (0, 0)$, $B = (1, 0)$, $C = (0, 1)$ dans le plan affine, et les six droites
\[
AB : y = 0, \quad BC : x + y = 1, \quad CA : x = 0, \quad a : y = 2x, \quad b : y = 3x - 3, \quad c : y = 5x + 1,
\]
les trois dernières passant respectivement par $A$, $B$ et $C$. Cet arrangement a exactement trois points triples, $A$, $B$ et $C$ ; il n'existe pas deux sommets par l'un desquels passe chacune des six droites ; cinq quelconques d'entre elles contiennent trois droites concourantes, de sorte qu'il ne contient pas de $\mathrm{II}_5$ ; il n'est ni $\mathrm{III}_6$, qui a quatre points triples, ni $\mathrm{IV}_7$, qui a sept droites.
\end{contrexemple}
\end{encadre}

\begin{proof}
Les triplets sont $(0, 1, 0)$, $(1, 1, -1)$, $(1, 0, 0)$, $(2, -1, 0)$, $(3, -1, -3)$ et $(5, -1, 1)$. Parmi les vingt triples de droites, trois seulement ont un déterminant nul : $\{AB, CA, a\}$, $\{AB, BC, b\}$ et $\{BC, CA, c\}$, qui concourent en $A$, $B$ et $C$. Deux droites distinctes sont toujours non proportionnelles, puisque chacune forme avec l'autre et une troisième un déterminant non nul. Un sommet est l'intersection de deux droites, et une droite y passe si elle est l'une des deux ou si elle forme avec elles un triple concourant. Chaque point triple porte trois droites et chaque point double deux, et deux points triples distincts ont une droite commune, un côté du triangle : deux sommets portent au plus cinq droites, jamais six. Cinq droites parmi six en omettent une. Si c'est un côté, disons $BC$, les droites $AB$, $CA$ et $a$ restent et concourent en $A$ ; si c'est $a$, il reste $AB$, $BC$ et $b$, qui concourent en $B$, et de même pour $b$ et $c$. Enfin il y a trois points triples et non quatre, et six droites et non sept. En Lean, ces assertions sont décidées par calcul sur les entiers.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.35cm, y=1cm, pt/.style={circle, fill, inner sep=1.4pt}, lab/.style={font=\scriptsize, inner sep=1pt}]
\begin{scope}
\clip (-1.3,-1.6) rectangle (2.3,2.6);
\draw (-3,0) -- (4,0);
\draw (-3,4) -- (4,-3);
\draw (0,-3) -- (0,4);
\draw (-2,-4) -- (2,4);
\draw (0,-3) -- (2.2,3.6);
\draw (-1,-4) -- (0.6,4);
\end{scope}
\node[pt] at (0,0) {}; \node[pt] at (1,0) {}; \node[pt] at (0,1) {};
\node[lab, fill=white] at (-0.17,-0.2) {$A$}; \node[lab, fill=white] at (1.17,0.2) {$B$}; \node[lab, fill=white] at (-0.17,1.2) {$C$};
\node[lab] at (2.5,0) {$AB$}; \node[lab] at (2.45,-1.45) {$BC$}; \node[lab] at (0,-1.8) {$CA$};
\node[lab] at (1.3,2.8) {$a$}; \node[lab] at (1.87,2.8) {$b$}; \node[lab] at (0.32,2.8) {$c$};
\node[font=\small] at (0.5,-2.3) {le contre-exemple};
\begin{scope}[xshift=6.2cm, x=1cm]
\coordinate (P) at (0,0); \coordinate (Q) at (2,0); \coordinate (R) at (0.6,2.2); \coordinate (S) at (0.85,0.75);
\begin{scope}
\clip (-1.1,-1.6) rectangle (3.1,2.6);
\foreach \u/\v in {P/Q,P/R,P/S,Q/R,Q/S,R/S} \draw ($(\u)!-3!(\v)$) -- ($(\u)!4!(\v)$);
\end{scope}
\foreach \v in {P,Q,R,S} \node[pt] at (\v) {};
\node[font=\small] at (1,-2.3) {$\mathrm{III}_6$};
\end{scope}
\end{tikzpicture}
\caption{À gauche, les six droites du contre-exemple, tracées d'après leurs équations : trois points triples seulement, $A$, $B$ et $C$, aucun couple de sommets par lesquels passent toutes les droites, et trois droites concourantes parmi cinq quelconques. À droite, $\mathrm{III}_6$, le quadrangle complet, qui a quatre points triples. Figure de l'édition ; Grothendieck dessine aux pages~22 à~28 les faisceaux et les arrangements cruciaux qu'il nomme (\lot{80}{2}{22}, \lot{80}{2}{24}).}
\label{fig:80-contre-exemple}
\end{figure}

\begin{remarque}
Le contre-exemple contient un $\mathrm{II}'_{3,2}$, trois pseudo-droites par un point et deux par un autre sans droite de jonction : les cinq droites $AB$, $CA$, $a$, $b$, $c$ n'ont qu'un triple concourant, $\{AB, CA, a\}$. La forme encadrée de la page~24, et la version corrigée par la lecture où l'on exclut aussi $\mathrm{II}'_{3,2}$, ne sont donc pas atteintes. La lecture corrige aussi la parenthèse de la page parce que $\mathrm{IV}_7$ contient lui aussi un $\mathrm{II}'_{3,2}$, et cela se vérifie de la même façon : pour le carré $A = (0, 0)$, $B = (1, 0)$, $C = (1, 1)$, $D = (0, 1)$, avec $E = AB \cap CD$ et $F = AD \cap BC$ à l'infini, les sept droites $AB$, $BC$, $CD$, $DA$, $AC$, $BD$, $EF$ ont six points triples, et parmi elles $AB$, $AD$, $AC$, $BD$, $EF$ n'ont que le triple $\{AB, AD, AC\}$.
\end{remarque}

Le calcul porte sur des droites. Un arrangement de droites est un arrangement de pseudo-droites, et le contre-exemple vaut donc pour l'énoncé de la page tel qu'il est écrit ; les pseudo-droites en général ne sont pas formalisées. Viennent ensuite les autres énoncés de la cote, avec ce qu'en dit Lean.

\noindent\emph{L'idée.} La structure cellulaire ne dépend que de l'ordre dans lequel chaque courbe coupe les autres et de l'ordre des extrémités sur le cercle : les régions du disque sont alors les cycles d'une permutation des demi-arêtes, et le recollement des points opposés du bord donne les faces du plan projectif. Une face recollée de deux morceaux à $a$ et $b$ côtés de courbe en a $a + b - 2$, et les trois triangles ainsi formés au bord sont ceux que la page range parmi les quadrilatères.

\begin{encadre}
\begin{theoreme*}[D'après la page~9, les régions de l'arrangement de neuf courbes\piste{80-p9-region-count-rim-arcs}]\verifie{Combinatorics/Folder80Count}
L'arrangement de la page~9, tel que le relevé le donne, découpe le plan projectif en $37$ faces : $10$ triangles, $21$ quadrilatères et $6$ pentagones, de somme des côtés $144 = 2 \cdot 72$, avec $36$ sommets et $72$ arêtes, et $36 - 72 + 37 = 1$. Le décompte de la page, $7$ triangles, $24$ quadrilatères et $6$ pentagones, de somme $147$, est celui-là, les trois triangles qui traversent le bord étant rangés parmi les quadrilatères.
\end{theoreme*}
\end{encadre}
{\small La page~9 n'est qu'une figure et son décompte (\lot{80}{1}{9}) : neuf courbes $\Delta_A$, $\Delta_{A'}$, $\Delta_B$, $\Delta_{B'}$, $\Delta_C$, $\Delta_{C'}$, $D_A$, $D_B$, $D_C$ dans un cercle, chaque région marquée de son nombre de côtés, primé pour les régions \q{à l'infini}, et \q{triangles $1 + 3 + 3 = 7$, carrés $3 + \dots + 3 = 24$, pentagones $3 + 3 = 6$}. La structure cellulaire est lue par un programme de l'édition sur le redessin \texttt{80/drawings/01-3.tex}, superposé au fac-similé, dont l'éditeur a confirmé le centre (\#151) mais qu'aucun lecteur n'a vérifié ; elle ne dépend pas du lissage des courbes. Deux données suffisent : l'ordre dans lequel chaque courbe coupe les huit autres, et l'ordre des dix-huit extrémités sur le cercle. Chaque paire de courbes se coupe une fois dans le disque, et les extrémités sont en ordre antipodal (\texttt{seq\_simple}, \texttt{rim\_antipodal}). Le sens dans lequel une courbe en traverse une autre se lit sur le cercle ; en tournant à gauche à chaque croisement et en longeant le bord aux extrémités, on obtient les $46$ régions du disque comme cycles d'une permutation des $180$ demi-arêtes, et Lean vérifie que la liste donnée est exactement celle de ces cycles (\texttt{faces\_cover}, \texttt{faces\_cycle}), avec $54 - 99 + 46 = 1$ (\texttt{euler\_disc}). Le recollement des points opposés du bord réunit la région de l'arc $k$ et celle de l'arc $k + 9$, et les deux bouts d'une même courbe deviennent une seule arête : une face recollée de morceaux à $a$ et $b$ côtés de courbe a $a + b - 2$ côtés. On obtient le décompte projectif (\texttt{proj\_count}, \texttt{euler\_proj}). Loin du bord, il y a $7$ triangles, dont le triangle central $D_A D_B D_C$, $18$ quadrilatères et $3$ pentagones ; les neuf faces qui traversent le bord sont $3$ triangles, $3$ quadrilatères et $3$ pentagones (\texttt{inner\_count}, \texttt{rim\_count}, \texttt{central\_triangle}). Les dix-huit étiquettes que la page met sur les morceaux de bord sont justes pour le plan projectif : les deux morceaux d'une face portent son nombre de côtés, l'un primé (\texttt{labels\_rim}). Les lignes du décompte sont donc : $7$, les triangles loin du bord ; $24 = 18 + 3 + 3$, les quadrilatères et les trois triangles de bord ; $6 = 3 + 3$, les pentagones ; d'où $147 = 144 + 3$ (\texttt{page\_count}). Chaque triangle de bord recolle un morceau $\Delta_X \Delta_{X'} D$ à trois côtés de courbe, quatre avec l'arc du bord qui le ferme, et un morceau à deux côtés : $3 + 2 - 2 = 3$ (\texttt{rim\_triangle\_pieces}) ; la page les marque $3$ et $3'$. Aucune convention uniforme ne redonne le décompte de la page : compter l'arc du bord comme un côté de chaque face de bord donne $7$ triangles, $21$ quadrilatères, $6$ pentagones et $3$ hexagones (\texttt{rim\_arc\_side}), et les $46$ régions du disque, arc compris, sont $13$ triangles, $24$ quadrilatères et $9$ pentagones (\texttt{disc\_count}). La piste supposait que les trois régions marquées $4'$, les coins minces entre $\Delta_X$ et $\Delta_{X'}$, étaient les triangles comptés en trop ; ce sont des quadrilatères ($2 + 4 - 2 = 4$), justement marqués, et les arcs épaissis ferment leurs moitiés opposées, à quatre côtés de courbe. Le passage du dessin aux deux listes n'est pas formalisé, ni la non-étirabilité de l'arrangement, résultat connu de la littérature.\par}

\noindent\emph{L'idée.} Sans pseudo-droite bigonale, l'arrangement a un point double, d'où l'on tire quatre pseudo-droites en position générale ; s'il n'y en a pas d'autre, c'est $\mathrm{II}_4$. Une cinquième qui passe par au plus un de leurs six sommets donne $\mathrm{II}_5$ ou $\mathrm{II}'_{3,2}$ ; sinon elle joint deux sommets opposés, et une seule telle diagonale serait bigonale, alors que deux forment le quadrangle complet.

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 20, 24 et 28, arrangements sans bigones\piste{80-bigon-free-five-line-dichotomy}]\verifie{Combinatorics/Folder80Maps2}
Tout arrangement de pseudo-droites du plan projectif réel (qui ne passent pas toutes par un même point) sans pseudo-droite bigonale est l'arrangement simple de quatre pseudo-droites ($\mathrm{II}_4$), ou contient un sous-arrangement de l'un de trois types : cinq pseudo-droites en position générale ($\mathrm{II}_5$), un faisceau de trois et un faisceau de deux sans la droite qui joint leurs centres ($\mathrm{II}'_{3,2}$), ou le quadrangle complet ($\mathrm{III}_6$).
\end{theoreme*}
\end{encadre}
{\small La page tire cet énoncé du théorème de la page~24, faux tel qu'il est écrit, et ne donne pour le lemme de la page~28 qu'une \q{idée} ; le nom $\mathrm{II}'_{3,2}$ est de la lecture. L'édition le démontre, sans Lean, avec le lemme de numérotation ; l'article \cite{huabigon} reprend cette démonstration. Un arrangement sans bigones n'est pas un quasi-faisceau (chaque droite du faisceau n'y porte que le centre et son point sur la transversale) ; il a donc un point double $p = a \cap b$ (Kelly et Rottenberg, théorème~3.6 \cite{kellyrottenberg1972} ; voir aussi Bokowski et Pokora \cite{bokowskipokora2018}). La droite $a$ porte au moins deux autres sommets $q_i$, $q_j$ ; deux pseudo-droites $c \ni q_i$ et $d \ni q_j$ qui coupent $b$ en des points distincts forment avec $a$, $b$ quatre pseudo-droites en position générale $Q$, et s'il n'en existe pas, toutes passent par un même point de $b$, qui est alors bigonale. Une autre pseudo-droite qui ne passe par aucun ou par un seul des six sommets de $Q$ donne $\mathrm{II}_5$ ou $\mathrm{II}'_{3,2}$ ; sinon c'est une diagonale du quadrilatère $Q$, passant par deux sommets opposés ; une diagonale seule serait bigonale, deux donnent $\mathrm{III}_6$. Pour la numérotation, on part de $\mathrm{III}_6$ s'il est présent (toute pseudo-droite coupe ses six côtés en au moins trois points), sinon de $Q$, en ajoutant en dernier la diagonale éventuelle ; ajouter une pseudo-droite n'ôte aucun sommet aux autres, si bien que chaque arrangement partiel est sans bigones. Une énumération par ordinateur de tous les arrangements d'au plus neuf pseudo-droites le confirme. La version combinatoire est vérifiée en Lean (\texttt{Folder80Maps2.lean}) pour les cartes combinatoires de la page~60 : une carte généralisée (drapeaux et trois involutions) de caractéristique d'Euler~$1$, dont les drapeaux sont étiquetés par les pseudo-droites, chacune connexe et passant une fois par chacun de ses sommets, deux d'entre elles se coupant en un seul sommet ; \q{sans bigone} veut dire que chaque pseudo-droite porte au moins trois sommets, ce qui exclut aussi les faisceaux (\texttt{map\_dichotomy}). L'inégalité de Melchior, tirée de $\chi = 1$ et de ce que les faces ont au moins trois côtés (le squelette n'a ni boucle ni arête multiple), donne un point double (\texttt{melchior}) ; le reste est de l'incidence pure : quatre pseudo-droites en position générale, puis une cinquième, qui donne $\mathrm{II}_5$, $\mathrm{II}'_{3,2}$ ou une diagonale ; deux diagonales donnent $\mathrm{III}_6$, une seule est bigonale (\texttt{dichotomy}). Le lemme de numérotation de la page~28 est vérifié de même, pour ces cartes et sans l'hypothèse $N \geq 5$, sous une forme plus forte : chaque arrangement partiel est sans bigones, et pas seulement la dernière pseudo-droite ajoutée (\texttt{numberingLemma}, dans \href{\leanblobmain/Combinatorics/Folder80Numbering.lean}{\texttt{Folder80Numbering.\allowbreak{}lean}}). Le passage d'un arrangement topologique à sa carte n'est pas formalisé. On se reportera aux notes de Grothendieck (\lot{80}{1}{20}).\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 24 et 26, cas latticiel, condition b) lue par l'édition\piste{80-lattice-criterion}]\nonverifie
Pour un arrangement de pseudo-droites du plan projectif réel, les cellules fermées de la décomposition induite se coupent deux à deux suivant le vide ou une seule cellule fermée si et seulement si aucune pseudo-droite n'est bigonale et l'arrangement n'est pas l'arrangement simple de quatre pseudo-droites~$\mathrm{II}_4$.
\end{theoreme*}
\end{encadre}
{\small La page~26 l'énonce sans démonstration. Vérifié en Lean (\texttt{Folder80Maps1.lean}) : l'énoncé est faux dans le sens « si », déjà pour de vraies droites. L'arrangement $\mathrm{II}'_{3,2}$, formé des droites $x = 0$, $x = z$, $x = 2z$ et $y = 0$, $y = z$, n'a pas de pseudo-droite bigonale et n'est pas $\mathrm{II}_4$, mais ses deux faces « de coin » ont pour intersection les deux centres $[0 : 1 : 0]$ et $[1 : 0 : 0]$, qui ne forment pas une cellule (\texttt{lattice\_criterion\_false}) ; la page~24 le dit pourtant latticiel. Le critère juste, démontré dans le modèle des covecteurs (signes des points, fermeture topologique comprise), est : on est dans le cas latticiel si et seulement s'il n'existe pas deux points par l'un desquels passe chaque pseudo-droite, c'est-à-dire si l'arrangement n'est d'aucun des types $\mathrm{I}_N$, $\mathrm{I}_{p,q}$, $\mathrm{II}'_{p,q}$, l'hypothèse même du théorème de la page~24 (\texttt{lattice\_iff}, \texttt{lattice\_iff\_not\_twoPencil}). Le sens « seulement si » de la page tient : une pseudo-droite bigonale, ou $\mathrm{II}_4$, fournit deux tels points (\texttt{not\_lattice\_of\_bigonal}, \texttt{not\_lattice\_of\_four}). Le critère abstrait vaut pour tout ensemble de vecteurs de signes symétrique et stable par composition, donc pour toute pseudo-droite par la représentation de Folkman--Lawrence, qui n'est pas formalisée. On se reportera aux notes de Grothendieck (\lot{80}{2}{24}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 39 à 54, squelette d'un arrangement sans bigones\piste{80-skeleton-full-faithfulness}]\nonverifie
Un arrangement combinatoire de pseudo-droites du plan projectif réel sans pseudo-droite bigonale est déterminé par son $1$-squelette muni de la décomposition des arêtes en pseudo-droites, et cela fonctoriellement : le foncteur des arrangements sans bigones vers les arrangements de dimension~$1$ sans bigones est pleinement fidèle, de sorte que tout automorphisme du squelette décomposé vient de la carte.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 41 à 54). Les conditions (A1) à (A6) y sont dites satisfaites \q{bien entendu}, sans démonstration, et l'indépendance des choix en~(34) n'est pas vérifiée. Partiellement vérifié en Lean (\texttt{Folder80Maps3.lean}), pour les cartes combinatoires de la page~60 (carte généralisée de caractéristique d'Euler~$1$ étiquetée par les pseudo-droites, sans bigone, chaque pseudo-droite allant tout droit en chaque sommet). Le foncteur est fidèle (\texttt{faithful}). Le \q{théorème général des cartes} de la page~41 est démontré : un isomorphisme de squelettes décomposés vient d'un isomorphisme de cartes si et seulement s'il respecte les chemins de trois arêtes consécutives d'une face (\texttt{lift\_iff}) ; la pleine fidélité revient donc à lire ces chemins sur le squelette. En homologie modulo~$2$, $\chi = 1$ donne $\dim Z_1/B_1 \leqslant 1$, la relation $c_2 = c(K)$ de la page~42 (\texttt{finrank\_Z1\_le}) ; une pseudo-droite est un cycle qui ne borde pas (\texttt{lineChain\_not\_mem}), et une pseudo-droite coupe le bord d'une réunion de faces en un nombre pair de points (\texttt{parity}). D'où la condition~(A5) de la page~50 : si une quatrième pseudo-droite $\Delta$ évite les trois sommets d'un triangle, un cycle triangulaire borde si et seulement si $\Delta$ en coupe un nombre pair de côtés (\texttt{triangle\_iff}) ; l'orientation canonique du triangle se lit donc sur le squelette et ne dépend pas de~$\Delta$. Les segments d'une pseudo-droite se lisent sur le squelette (\texttt{seg\_unique}), et tout isomorphisme de squelettes décomposés respecte cette orientation (\texttt{SkelIso.triangle\_map}). Le théorème de la page~54 est démontré pour les arrangements simples (\texttt{full\_simple}) : le triangle découpé par un chemin de face borde (\texttt{path\_bounds}, par un comptage de parité le long de la droite de l'arête médiane), les coins en un sommet de deux droites se lisent sur le squelette (\texttt{corner2}), et tout isomorphisme de squelettes décomposés se relève. Restent les points multiples ((A1)--(A3) en un sommet d'au moins trois droites), (A6) et le quadrangle complet III$_6$. La condition (A4) est démontrée en des sommets de multiplicité quelconque : deux arêtes quittant les extrémités d'une arête du même côté découpent un triangle qui borde, et de côtés opposés un triangle qui ne borde pas (\texttt{side\_bounds}, \texttt{side\_not}) ; le côté se lit donc sur le squelette dès qu'une quatrième droite évite le triangle. Restent (A1)--(A3) aux points multiples (l'ordre cyclique déduit des côtés), (A6) et le quadrangle complet III$_6$. Le théorème de la page~54 est démontré, points multiples compris, dès que tout triangle a une quatrième droite évitant ses sommets (\texttt{full\_of\_fourth'}) : si tout triangle a une quatrième droite évitant ses sommets, tout isomorphisme de squelettes décomposés se relève de façon unique. L'ingrédient est (A1)--(A3) : les côtés d'une arête se lisent par les triangles qui bordent (\texttt{side\_tri}), et deux arêtes en un sommet sont adjacentes si aucune arête n'est entre elles (\texttt{between\_iff}, \texttt{SkelIso.corner\_map}). Restent les arrangements où un triangle a toutes les autres droites par ses sommets, dont le quadrangle complet III$_6$ : c'est (A6). L'hypothèse de quatrième droite découle d'une condition intrinsèque : un triangle ayant un sommet double a toujours une quatrième droite évitant ses sommets (\texttt{fourth\_at}). D'où la pleine fidélité dès que tout triangle a un sommet sur exactement deux droites (\texttt{full\_of\_simpleCorner}). Restent les arrangements ayant un triangle sans quatrième droite : ses trois sommets sont multiples et toutes les autres droites passent par eux. C'est (A6) et le quadrangle complet III$_6$, entre autres. Plus précisément, restent non formalisés les conditions (A1) à (A4), qui lisent sur le squelette l'ordre circulaire en un sommet et le transport le long d'une arête, et les cas~(A6) et $\mathrm{III}_6$ de l'orientation canonique ; le théorème de la page~54 n'est donc pas démontré en entier. Mathlib n'a pas les arrangements de pseudo-droites ni les cartes. On se reportera aux notes de Grothendieck (\lot{80}{2}{39}).\par}

{\small Le cas restant se démontre par un autre chemin, celui des chirotopes (\texttt{Folder80Signs.lean}). Un chirotope attribue un signe à chaque triple de pseudo-droites sans point commun : il dit dans quel sens tourne le triangle qu'elles forment. Un isomorphisme de squelettes décomposés conserve, le long de chaque pseudo-droite, l'ordre circulaire de ses sommets au retournement près. En rang~$2$, cela veut dire que les deux chirotopes, restreints aux triples qui contiennent cette pseudo-droite, ne diffèrent que par un signe global et par le retournement de certaines des autres pseudo-droites. Le produit $\psi$ des deux chirotopes, corrigé par ces signes, s'écrit alors en chaque pseudo-droite $i$ sous la forme $\psi(i,j,l) = \delta^i_j\delta^i_l$. Si une quatrième pseudo-droite évite les sommets d'un triangle, les quatre triples formés par ces quatre pseudo-droites ont la même valeur, et leur produit vaut~$1$ : on retrouve (A5) sous une autre forme (\texttt{eq\_zero\_of\_fourth}). Sinon, on coupe le triangle $a, b, c$ en deux le long d'une pseudo-droite $x$ qui passe par $b \cap c$ et par un troisième sommet de~$a$. Les triangles $a, b, x$ et $a, x, c$ ont chacun une quatrième pseudo-droite, qui passe par $a \cap c$ pour le premier et par $a \cap b$ pour le second (\texttt{eq\_zero}). Dans le quadrangle complet, les trois pseudo-droites auxiliaires sont les côtés qui passent par le quatrième point. Les deux chirotopes diffèrent donc d'une réorientation (\texttt{reorientation\_of\_locallyEquivalent}), et le théorème de Folkman et Lawrence fournit l'homéomorphisme. Le pas de rang~$2$ est démontré lui aussi. Le long d'une pseudo-droite, les autres se rangent en classes, une par sommet, et la somme des signes sur un cycle de quatre arêtes dit si deux sommets en séparent deux autres. Une fonction de signes dont toutes ces sommes s'annulent, sur un graphe multiparti complet d'au moins trois parts, est une constante plus une coupure (\texttt{const\_add\_cut}). Deux chirotopes qui ont les mêmes relations de séparation le long de chaque pseudo-droite diffèrent donc d'une réorientation (\texttt{reorientation\_of\_sameSeparation}). Le théorème de Folkman et Lawrence n'est pas formalisé, et l'argument, qui est celui de l'édition, n'a pas été relu par un spécialiste.\par}

{\small La page~44 décrit l'ordre circulaire en un sommet multiple, la donnée que les conditions (A1) à (A3) lisent sur le squelette (figure~\ref{fig:80-hexagone}). Soit $s$ un sommet par lequel passent $\nu = \nu_s$ pseudo-droites $D_i$, $i \in I_s$. Autour de $s$, les $2\nu$ demi-arêtes se suivent dans un ordre circulaire, et chaque pseudo-droite, qui traverse $s$ tout droit, en occupe deux opposées. En tournant dans un sens fixé, qui est le choix de $u_0$, on passe d'une pseudo-droite $D_i$ à la suivante $D_{u_0(i)}$ : le polygone de sommets $I_s$ est ainsi orienté. On passe aussi d'une orientation de $D_i$, c'est-à-dire d'une demi-arête sortante, à une orientation de la suivante, d'où une bijection $\alpha_i$ des deux orientations de $D_i$ sur celles de $D_{u_0(i)}$. Après $\nu$ pas on a fait un demi-tour, et l'on retrouve $D_{i_0}$ orientée dans l'autre sens : le composé des $\nu$ bijections échange les deux orientations. C'est la condition~(28) de la page : les $\nu - 1$ premières bijections déterminent la dernière, qui doit faire du composé l'échange et non l'identité. Le polygone se referme donc comme un ruban de Möbius. Cette condition n'est pas formalisée. On se reportera aux notes de Grothendieck (\lot{80}{3}{44}).\par}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[>=stealth, pt/.style={circle, fill, inner sep=1.3pt}, lab/.style={font=\scriptsize, inner sep=1pt}]
\begin{scope}
\foreach \a/\i in {0/1, 60/2, 120/3} {
  \draw (\a:-1.6) -- (\a:1.6);
}
\node[lab, anchor=west] at (0:1.65) {$D_1^+$};
\node[lab, anchor=south west] at (60:1.65) {$D_2^+$};
\node[lab, anchor=south east] at (120:1.65) {$D_3^+$};
\node[lab, anchor=east] at (180:1.65) {$D_1^-$};
\node[lab, anchor=north east] at (240:1.65) {$D_2^-$};
\node[lab, anchor=north west] at (300:1.65) {$D_3^-$};
\node[pt] at (0,0) {};
\node[lab, anchor=north] at (0,-0.1) {$s$};
\draw[->] (10:0.55) arc (10:340:0.55);
\node[lab] at (30:0.8) {$u_0$};
\end{scope}
\begin{scope}[xshift=6.2cm]
\draw (90:2.1) -- (210:2.1) -- (330:2.1) -- cycle;
\foreach \a/\i in {90/0, 210/1, 330/2} {
  \draw[dotted] (\a:1.5) -- (\a:2.8);
  \node[pt] (p\i) at (\a:1.6) {};
  \node[pt] (m\i) at (\a:2.65) {};
}
\node[lab, anchor=south] at (90:2.7) {$\omega_{i_0}^-$};
\node[lab, anchor=east] at (-0.12,1.6) {$\omega_{i_0}^+$};
\node[lab, anchor=north east] at (210:2.7) {$\omega_{i_1}^-$};
\node[lab, anchor=south west] at (210:1.5) {$\omega_{i_1}^+$};
\node[lab, anchor=north west] at (330:2.7) {$\omega_{i_2}^-$};
\node[lab, anchor=south east] at (330:1.5) {$\omega_{i_2}^+$};
\draw[->, shorten >=3pt, shorten <=3pt] (p0) to[bend left=15] node[lab, pos=0.5, right=1pt] {$\alpha_{i_0}$} (p1);
\draw[->, shorten >=3pt, shorten <=3pt] (p1) to[bend left=15] node[lab, pos=0.5, above=1pt] {$\alpha_{i_1}$} (p2);
\draw[->, dashed, shorten >=3pt, shorten <=3pt] (m0) to[bend right=25] (m1);
\draw[->, dashed, shorten >=3pt, shorten <=3pt] (m1) to[bend right=25] (m2);
\draw[->, shorten >=3pt, shorten <=3pt] (p2) to[bend right=10] node[lab, pos=0.3, right=2pt] {$\alpha_{i_2}$} (m0);
\draw[->, dashed, shorten >=3pt, shorten <=3pt] (m2) to[bend right=10] (p0);
\end{scope}
\end{tikzpicture}
\caption{Le cas $\nu = 3$. À gauche, les trois pseudo-droites par le sommet $s$ et leurs six demi-arêtes, $D_i^+$ et $D_i^-$ opposées ; $u_0$ tourne d'une demi-arête à la suivante. À droite, le polygone de sommets $I_s$ orienté par $u_0$, avec en chaque coin les deux orientations $\omega_i^\pm$ de $D_i$ ; les bijections $\alpha_i$ suivent la rotation, et la dernière échange l'intérieur et l'extérieur : le composé des trois est l'échange, condition~(28). Figure de l'édition ; à la page~44 Grothendieck dessine ce polygone comme un hexagone aux côtés fléchés, deux points sur la bissectrice extérieure de chaque coin (\lot{80}{3}{44}).}
\label{fig:80-hexagone}
\end{figure}
\section[Cote 82 : $\mathfrak{sl}(2)$ et la conique en caractéristique 2, cas déployé]{Cote 82 : $\mathfrak{sl}(2)$ et la conique en caractéristique 2, cas déployé\protect\verifie{AlgebraicGeometry/Folder82}}\label{sec:82}

\rubrique{Le feuillet} La cote 82, \emph{SO(3) $\simeq$ GP(1)}, notes que l'inventaire date \q{[vers 1982]}, compare les formes de $\mathrm{SO}(3)$ et de $\mathrm{PGL}(2)$ sur une base quelconque. Aux pages~77 et~78, sur une base où $2 = 0$, elle prend le module $\tilde{\mathfrak g}$ des matrices $2 \times 2$ de trace nulle avec $\varphi(u, v) = \mathrm{Tr}(uv)$ : comme $\mathrm{Tr}\,1 = 2 = 0$, $\mathcal O_S \cdot 1 \subset \tilde{\mathfrak g}$ est le noyau de $\varphi$ (58). Le morphisme (59), qui envoie un sous-groupe de Borel, c'est-à-dire une droite isotrope $L \subset \tilde{\mathfrak g}$, sur son orthogonal, se factorise par $\mathbf P(\tilde{\mathfrak g}/\mathcal O_S)$ (60), et la page affirme que (60) est le Frobenius relatif, non un monomorphisme (\lot{82}{4}{77}). L'édition le vérifie dans le cas déployé, sur tout anneau commutatif $R$ où $2 = 0$, dans les coordonnées $u = x\tilde X + y\tilde Y + z\tilde H$, $\tilde X = E_{12}$, $\tilde Y = E_{21}$, $\tilde H = \mathrm{diag}(1, -1)$, pour lesquelles $u^2 = (xy + z^2) \cdot 1$.

Aux pages~26 et~27, sur une base où $2 = 0$, une forme de $\mathfrak{sl}(2)$ équivaut à un couple $(V, E)$, $V$ de rang~$2$ et $E$ une extension de $V$ par $\det V$ ; le groupe des automorphismes d'une forme est un \q{groupe affine à deux variables, lisse de dim rel.~6}, celui d'un plan affine symplectique $\mathrm{SL}(V) \ltimes V$, \q{lisse de dim~5}, et \q{ce n'est en tous cas pas une forme de $\mathrm{GP}(1)$ !}. Ces mots de la page~27 sont ceux de la révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; la première transcription laissait illisible la fin de l'alinéa. L'identification du groupe de dimension~$6$ au groupe affine, $\mathrm{GL}_2(R) \ltimes R^2$ dans le cas déployé du théorème ci-dessous, est donc celle de la page. La lecture identifie $\mathfrak{sl}(2)$ à l'algèbre de Heisenberg : son centre $\mathcal O \tilde H$ est son algèbre dérivée et le crochet induit $\Lambda^2 V \simeq \mathcal O \tilde H$.

\rubrique{Énoncés} \emph{L'idée.} Comme $2 = 0$, le crochet ne retient de $u$ et $u'$ que le déterminant $xy' - yx'$ de leurs coordonnées en $\tilde X$, $\tilde Y$ : $\mathfrak{sl}_2(R)$ devient une algèbre de Heisenberg, de centre $R\tilde H$. Un endomorphisme envoie les crochets sur des crochets, donc $\tilde H$ dans $R\tilde H$ ; il agit sur le quotient $R^2$ par une matrice $g$, sur $\tilde H = [\tilde X, \tilde Y]$ par $\det g$, et il ne reste de libre que les composantes $a$, $b$ des images de $\tilde X$ et $\tilde Y$ sur $\tilde H$.

\begin{encadre}
\begin{theoreme}[D'après les pages 26 et 27, cas déployé\piste{82-char2-sl2-forms-affine}]
Soit $R$ un anneau commutatif où $2 = 0$. Dans $\mathfrak{sl}_2(R)$, $[u, u'] = (xy' - yx')\tilde H$ pour $u = x\tilde X + y\tilde Y + z\tilde H$, et le centre $R\tilde H$ est fait de crochets. Tout endomorphisme d'algèbres de Lie de $\mathfrak{sl}_2(R)$ s'écrit de façon unique $u \mapsto g(x, y) + (ax + by + \det g \cdot z)\tilde H$, avec $g \in M_2(R)$ et $a, b \in R$, la composition étant celle de $\mathrm{GL}(V) \ltimes \operatorname{Hom}(V, \det V)$ ; c'est un automorphisme si et seulement si $\det g$ est inversible. Ainsi $\operatorname{Aut}(\mathfrak{sl}_2)(R) \simeq \mathrm{GL}_2(R) \ltimes R^2$, et les automorphismes qui fixent $\tilde H$ forment $\mathrm{SL}_2(R) \ltimes R^2$. Les dérivations forment un $R$-module libre de rang~$6$, celles qui annulent $\tilde H$ un module libre de rang~$5$.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient : voir \texttt{bijective\_iff}, \texttt{bijective\_fix\_iff}, \texttt{autFun\_comp}, \texttt{finrank\_der} et \texttt{finrank\_derFix} dans \href{\leanblob/AlgebraicGeometry/Folder82.lean}{\texttt{Folder82.\allowbreak{}lean}}. Les dimensions $6$ et $5$ de la page sont celles des algèbres de Lie. Ne sont pas démontrés : les formes sur une base, $\mathfrak{gp}(1)$ et le couplage, le caractère lisse des schémas d'automorphismes.

\noindent\emph{L'idée.} Puisque $2 = 0$, $\tilde H$ est l'identité, que $\varphi$ ne voit pas : l'orthogonal de $s^2\tilde X + t^2\tilde Y + st\tilde H$ ne dépend que de $s^2$ et $t^2$, et (60) élève les coordonnées au carré. Élever au carré n'est pas injectif en présence de nilpotents : $\varepsilon^2 = 0$ confond $(1 : \varepsilon)$ et $(1 : 0)$.

\begin{encadre}
\begin{theoreme}[D'après les pages 77 et 78, cas déployé\piste{82-char2-conic-frobenius}]\label{thm:82-frobenius}
Soit $R$ un anneau commutatif où $2 = 0$. Alors $\tilde H = 1$ et le noyau de $\varphi$ sur $\tilde{\mathfrak g}$ est $R \cdot 1$. Pour $s, t \in R$, l'élément $s^2\tilde X + t^2\tilde Y + st\tilde H$ est de carré nul, et son orthogonal pour $\varphi$ est l'hyperplan $t^2 x + s^2 y = 0$, qui contient $1$ et ne dépend que de $(s^2 : t^2)$ : (60) est $(s : t) \mapsto (s^2 : t^2)$. Sur $R = \mathbf F_2[\varepsilon]/(\varepsilon^2)$, les points distincts $(1 : \varepsilon)$ et $(1 : 0)$ de $\mathbf P^1(R)$ ont le même orthogonal : (60) n'est pas un monomorphisme.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient tel que la note de la lecture le donne (\texttt{ker\_phi}, \texttt{orth\_iff}, \texttt{orth\_smul}, \texttt{not\_mono}, dans \href{\leanblob/AlgebraicGeometry/Folder82.lean}{\texttt{Folder82.\allowbreak{}lean}}). Le calcul de l'orthogonal vaut pour tous $s$, $t$, sans hypothèse d'unimodularité.

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 78, (61)]\nonverifie
Pour une algèbre de quaternions sur une base de caractéristique~$2$, il existe un isomorphisme canonique $\mathbf P(\tilde{\mathfrak g}/\mathcal O_S) \simeq X^{(2)}$, et (60) est le Frobenius relatif $X \to X^{(2)}$ : il est fini, plat de rang~$2$ et radiciel.
\end{theoreme*}
\end{encadre}
{\small La page~78 l'affirme sans démonstration. Sur un corps, la projection depuis le noyau de la conique est classique ; la forme relative et canonique ne l'est pas. Mathlib n'a pas les coniques sur une base ni le Frobenius relatif des schémas. On se reportera aux notes de Grothendieck (\lot{82}{4}{77}).\par}
\section[Cote 83 : la droite des twists et son lieu dégénéré]{Cote 83 : la droite des twists et son lieu dégénéré\protect\verifie[\leanblobmain]{AlgebraicGeometry/Folder83}}\label{sec:83}

\rubrique{Le feuillet} La cote 83 réunit des notes manuscrites sur les algèbres d'Azumaya de rang~$4$ ; sa station~X, datée \q{Avril 86}, couvre les pages~101 à~147. Les pages~92 à~98 avaient construit, pour $(b, c, b', c', t) \in k^5$, une algèbre $M(b, c; b', c'; t)$ libre de base $1, u, v, uv$, avec $u^2 = bu - c$, $v^2 = b'v - c'$ et $\operatorname{Tr}(uv) = t$, et le théorème de la page~98 dit qu'elle est d'Azumaya si et seulement si $Q = t^2 - bb't + b^2c' + b'^2c - 4cc'$ est inversible. Les pages~126 à~136 reprennent la question de façon intrinsèque. Pour deux algèbres quadratiques $H$, $H'$ et $P = H \otimes H'$, le \q{Th. récapitulatif} affirme que les structures d'algèbre de Hamilton--Cayley sur $P$ qui induisent les structures données sur $H \otimes 1$ et $1 \otimes H'$ forment un torseur sous $(L \otimes L')^{\vee}$, $L = H/k$, $L' = H'/k$, identifié à celui des \emph{twists} $T : H \times H' \to k$, avec $T(u, 1) = \operatorname{Tr}u$ et $T(1, v) = \operatorname{Tr}v$ (\lot{83}{7}{130}, \lot{83}{7}{136}). Les pages~137 à~143 étudient le lieu $\widetilde S = \delta_{P,B}^{-1}(0)$ où la structure cesse d'être d'Azumaya. À deux caractères $\varphi$, $\varphi'$ de $H$ et $H'$, elles associent le twist $t_{\varphi,\varphi'}(u, v) = \operatorname{Tr}(v)\varphi(u) + \operatorname{Tr}(u)\varphi'(v) - 2\varphi(u)\varphi'(v)$, vérifient qu'il annule $Q$ et identifient l'algèbre de $\widetilde S$ au produit $H * H'$, engendré par $u * v = \operatorname{Tr}(v)u + \operatorname{Tr}(u)v - 2u \otimes v$ (\lot{83}{7}{138}, \lot{83}{8}{143}). La page~138 écrit le terme constant de $Q$ sous la forme $b^2b' + b'^2b - 4cc'$, et la page~143 donne $\det(u * v) = b^2c + b'^2c' - 4cc'$. La lecture corrige les deux en $b^2c' + b'^2c - 4cc'$.

\rubrique{Conventions} Soit $k$ un anneau commutatif, sans hypothèse sur~$2$. On prend $H = k[u]/(u^2 - bu + c)$ et $H' = k[v]/(v^2 - b'v + c')$ libres, ce qui trivialise $L$ et $L'$, donc $(L \otimes L')^{\vee} = k$. On note $\delta = b^2 - 4c$, $\delta' = b'^2 - 4c'$, et $Q(t) = t^2 - bb't + b^2c' + b'^2c - 4cc'$. Sur $P = k^4$, de base $(1, u, v, uv)$, la multiplication de $M(b, c; b', c'; t)$ est la table de la page~92 : $vu = (t - bb') + b'u + bv - uv$, $v(uv) = -bc' + c'u + tv$, $(uv)u = -b'c + tu + cv$, $(uv)v = -c'u + b'uv$, $(uv)^2 = -cc' + t\,uv$. On pose $\operatorname{Tr}(x) = 2x_0 + bx_1 + b'x_2 + tx_3$ pour $x = x_0 + x_1u + x_2v + x_3uv$, et
\[ \det(x) = x_0^2 + cx_1^2 + c'x_2^2 + cc'x_3^2 + bx_0x_1 + b'x_0x_2 + tx_0x_3 + (bb' - t)x_1x_2 + b'cx_1x_3 + bc'x_2x_3. \]

\rubrique{Énoncés}
\begin{enonce}[Pages 81 à 84 et 130 à 136, la droite des structures\piste{83-twist-line-degenerate-locus-is-product}]\leavevmode
\begin{enumerate}
\item Pour tout $t \in k$, $M(b, c; b', c'; t)$ est une $k$-algèbre associative et unitaire. Elle induit les structures données sur $H$ et $H'$ ($u^2 = bu - c$, $v^2 = b'v - c'$, $u \cdot v = uv$), tout élément $x$ y vérifie $x^2 - \operatorname{Tr}(x)x + \det(x) = 0$, $\det$ est multiplicatif et $\operatorname{Tr}(uv) = t$.
\item Réciproquement, soit $A$ une $k$-algèbre dont tout élément vérifie $x^2 - T(x)x + N(x) = 0$, pour une forme linéaire $T$ et une fonction $N$. Soient $u, v \in A$ avec $T(u) = b$, $N(u) = c$, $T(v) = b'$, $N(v) = c'$. Il existe alors $t \in k$ tel que $x \mapsto x_0 + x_1u + x_2v + x_3uv$ soit multiplicative de $M(b, c; b', c'; t)$ dans $A$. Si cette application est injective, $t$ est unique.
\item Deux valeurs distinctes de $t$ donnent deux multiplications distinctes. Les structures forment donc la droite affine des $t$, torseur sous $k = (L \otimes L')^{\vee}$, où $\lambda \in k$ agit par $t \mapsto t + \lambda$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Chaque axiome est une identité polynomiale en les coordonnées et en $b, c, b', c', t$, que l'on vérifie coordonnée par coordonnée, et l'associativité aussi : la page~84 l'évite par un argument de prolongement des identités, mais elle se vérifie directement sur la table. (2) Hamilton--Cayley appliqué à $u$ et à $v$ donne $u^2 = bu - c$ et $v^2 = b'v - c'$. Appliqué à $u + v$, avec $T(u + v) = b + b'$, il donne la relation~(6') : $vu = (t - bb') + b'u + bv - uv$, où $t = bb' + c + c' - N(u + v)$. Les autres produits s'en déduisent par associativité. Par exemple $v(uv) = (vu)v = (t - bb')v + b'uv + b(b'v - c') - u(b'v - c') = -bc' + c'u + tv$, et de même pour $u(uv)$, $(uv)u$, $(uv)v$ et $(uv)^2$. On retrouve la table de la page~92, d'où la multiplicativité en développant. Si deux valeurs $t$ et $t'$ conviennent, les images de $v \cdot u$ coïncident ; par injectivité, $vu$ est le même élément de $P$ pour les deux structures, et son coefficient de~$1$, $t - bb' = t' - bb'$, donne $t = t'$. (3) Même calcul sur le coefficient de $1$ dans $v \cdot u$.
\end{proof}

\begin{enonce}[Pages 94, 116 à 120 et 137 à 143, le lieu dégénéré et le produit\piste{83-twist-line-degenerate-locus-is-product}]\leavevmode
\begin{enumerate}
\item Sur $B = k1 + ku + kv$, la forme $\det$ est $x_0^2 + cx_1^2 + c'x_2^2 + bx_0x_1 + b'x_0x_2 + (bb' - t)x_1x_2$. Son demi-discriminant $\delta_{P,B}$ (la moitié du déterminant de la matrice polaire, défini sur tout anneau en rang impair) vaut $-Q(t)$. Le polynôme $Q$ a pour discriminant $\delta\delta'$ et est invariant par $t \mapsto bb' - t$. Le discriminant de la forme trace $\operatorname{Tr}(e_ie_j)$ de $M(b, c; b', c'; t)$ dans la base $(1, u, v, uv)$ vaut $-Q(t)^2$. Enfin $\widetilde S = \operatorname{Spec} k[t]/(Q)$ est libre de rang~$2$ sur~$k$.
\item Dans $H \otimes H'$, l'élément $u * v = b'u + bv - 2u \otimes v$ annule $Q$. On a donc un morphisme de $k$-algèbres $k[t]/(Q) \to H \otimes H'$, $t \mapsto u * v$, comorphisme de $X \times_S X' \to \widetilde S$. En particulier $\operatorname{Tr}(u * v) = bb'$ et $\det(u * v) = b^2c' + b'^2c - 4cc'$.
\item L'involution canonique $\sigma$ de $H$ ($u \mapsto b - u$), étendue par $\sigma \otimes 1$, envoie $u * v$ sur $bb' - u * v$ ; il en va de même de $1 \otimes \sigma'$, d'où $u' * v = u * v'$.
\item Pour deux caractères $\varphi : H \to K$, $\varphi' : H' \to K$ à valeurs dans une $k$-algèbre commutative $K$, posons $z = \varphi(u)$ et $z' = \varphi'(v)$. Alors $(\varphi \otimes \varphi')(u * v) = b'z + bz' - 2zz' = t_{\varphi,\varphi'}(u, v)$, et c'est une racine de $Q$. Pour des traces vérifiant $\operatorname{Tr}1 = 2$, la forme $t_{\varphi,\varphi'}$ est un twist : $t_{\varphi,\varphi'}(x, 1) = \operatorname{Tr}x$ et $t_{\varphi,\varphi'}(1, y) = \operatorname{Tr}y$. Remplacer $\varphi$ par le caractère conjugué $\varphi \circ \sigma$ change $t$ en $bb' - t$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) On restreint $\det$ à $x_3 = 0$. Pour une forme ternaire $\sum a_ix_i^2 + \sum_{i<j} a_{ij}x_ix_j$, le demi-discriminant est $4a_1a_2a_3 + a_{12}a_{13}a_{23} - a_1a_{23}^2 - a_2a_{13}^2 - a_3a_{12}^2$, et son double est le déterminant de la matrice polaire (règle de Sarrus). Avec $a_1 = 1$, $a_2 = c$, $a_3 = c'$, $a_{12} = b$, $a_{13} = b'$, $a_{23} = bb' - t$, on obtient $4cc' + bb'(bb' - t) - (bb' - t)^2 - cb'^2 - c'b^2 = -Q(t)$. Le discriminant de $Q$ est $(bb')^2 - 4(b^2c' + b'^2c - 4cc') = (b^2 - 4c)(b'^2 - 4c')$, et $Q(bb' - t) = Q(t)$ se développe directement. La matrice de la forme trace est celle de la page~92, avec $t^2 - 2cc'$ en bas à droite ; son déterminant, développé selon la première ligne, vaut $-Q^2$. Comme $Q$ est unitaire de degré~$2$, $k[t]/(Q)$ a pour base $(1, t)$. (2) Dans l'anneau commutatif $H \otimes H'$, avec $U = u \otimes 1$ et $V = 1 \otimes v$, on a l'identité
\[ Q(b'U + bV - 2UV) = (2V - b')^2(U^2 - bU + c) + (b^2 - 4c)(V^2 - b'V + c'), \]
dont le second membre est nul. (3) $(\sigma \otimes 1)(u * v) = b'(b - U) + bV - 2(b - U)V = bb' - (b'U + bV - 2UV)$, et symétriquement. (4) $\varphi \otimes \varphi'$ envoie $U$ sur $z$ et $V$ sur $z'$, d'où la valeur ; l'identité de (2), appliquée dans $K$ aux racines $z$ et $z'$, montre que $b'z + bz' - 2zz'$ annule $Q$. Pour le twist, $t_{\varphi,\varphi'}(x, 1) = 2\varphi(x) + \operatorname{Tr}(x) - 2\varphi(x)$. Enfin $b'(b - z) + bz' - 2(b - z)z' = bb' - (b'z + bz' - 2zz')$.
\end{proof}

\begin{enonce}[Pages 97 et 98, le critère d'Azumaya\piste{83-twist-line-degenerate-locus-is-product}]
Soit $k$ un anneau commutatif quelconque, caractéristique~$2$ comprise, et $(b, c, b', c', t) \in k^5$, sans hypothèse sur $\delta$, $\delta'$. L'algèbre $M = M(b, c; b', c'; t)$ est d'Azumaya sur $k$ (finie, projective, fidèle, et $M \otimes M^{\mathrm{op}} \to \operatorname{End}_k M$, $a \otimes a' \mapsto (x \mapsto axa')$, bijective) si et seulement si $Q(t) = t^2 - bb't + b^2c' + b'^2c - 4cc'$ est inversible dans $k$. De façon équivalente, la forme $\det$ est non dégénérée sur $B = k1 + ku + kv$, c'est-à-dire que $\delta_{P,B}$ est inversible. Sur un corps, $M$ est d'Azumaya si et seulement si $Q(t) \neq 0$ : le lieu non Azumaya de la droite des twists est $\widetilde S = \{Q = 0\}$. Pour $b = c = b' = c' = 0$, $M(0, 0; 0, 0; t)$ est d'Azumaya si et seulement si $t \in k^{*}$ (page~97).
\end{enonce}

\begin{proof}
$M$ est libre de base $e = (1, u, v, uv)$, donc finie, projective et fidèle ; tout se ramène à la bijectivité de $\Phi : M \otimes M^{\mathrm{op}} \to \operatorname{End}_k M$. Dans les bases $(e_i \otimes e_j)$ et $(E_{rs})$, $\Phi$ a pour matrice la matrice $16 \times 16$ dont le coefficient d'indice $((r, s), (i, j))$ est la coordonnée $r$ de $e_ie_se_j$ ; $\Phi$ est bijective si et seulement si son déterminant $D$ est inversible. Un calcul en coordonnées donne $\operatorname{Tr}(x \mapsto axa') = \operatorname{Tr}(a)\operatorname{Tr}(a')$. Composons $\Phi$ avec l'accouplement trace de $\operatorname{End}_k M$, $(f, g) \mapsto \operatorname{Tr}(fg)$, dont la matrice dans la base $(E_{rs})$ est la permutation $(r, s) \mapsto (s, r)$. Comme $\Phi$ est multiplicative, on obtient la forme $(e_i \otimes e_j, e_k \otimes e_l) \mapsto \operatorname{Tr}(e_ke_i)\operatorname{Tr}(e_je_l)$, produit de Kronecker $F \otimes F$ de la forme trace $F = (\operatorname{Tr}(e_ie_j))$. Son déterminant vaut $\det(F)^8 = (-Q^2)^8 = Q^{16}$, d'où $\varepsilon D^2 = Q^{16}$ avec $\varepsilon = \pm 1$ la signature de la permutation. Ainsi $D$ est inversible si et seulement si $Q$ l'est. L'équivalence avec $\delta_{P,B}$ vient de $\delta_{P,B} = -Q(t)$, et le cas nilpotent de $Q = t^2$. L'argument n'utilise que le déterminant de la forme trace, et non sa non-dégénérescence : il vaut donc aussi en caractéristique~$2$, où la remarque de la lecture ne s'appliquait pas.
\end{proof}

\rubrique{La preuve en Lean} Lean (\href{\leanblobmain/AlgebraicGeometry/Folder83.lean}{\texttt{Folder83.\allowbreak{}lean}}) démontre le premier énoncé (\texttt{mulM\_assoc}, \texttt{one\_mulM}, \texttt{mulM\_one}, \texttt{mulM\_add}, \texttt{add\_mulM}, \texttt{u\_mul\_u}, \texttt{v\_mul\_v}, \texttt{u\_mul\_v}, \texttt{v\_mul\_u}, \texttt{hamilton\_cayley}, \texttt{nrdM\_mulM}, \texttt{trM\_w}, \texttt{realise\_mulM}, \texttt{realise\_unique}, \texttt{mulM\_inj}), le second (\texttt{nrdM\_B}, \texttt{two\_mul\_halfDisc3}, \texttt{deltaPB\_eq}, \texttt{disc\_Q}, \texttt{Q\_invol}, \texttt{det\_traceForm}, \texttt{Stilde\_rank}, \texttt{Q\_star\_identity}, \texttt{star\_root}, \texttt{starHom}, \texttt{conjL\_star}, \texttt{conjR\_star}, \texttt{productMap\_star}, \texttt{twist\_eq\_productMap}, \texttt{twist\_root}, \texttt{productMap\_star\_root}, \texttt{twist\_one\_right}, \texttt{twist\_one\_left}, \texttt{twist\_conj}) et le troisième (\texttt{isAzumaya\_iff}). Tout vaut sur un anneau commutatif quelconque, caractéristique~$2$ comprise. Le cœur algébrique de la piste est donc démontré en coordonnées. Dans le cas libre, les structures de Hamilton--Cayley forment la droite des $t$, et leur lieu dégénéré $\delta_{P,B} = 0$ est $Q(t) = 0$. Son algèbre $k[t]/(Q)$ reçoit $t \mapsto u * v$, et $Q$ est le polynôme du produit $H * H'$ (cote~84, section~\ref{sec:84}). La structure de torseur n'est démontrée que pour $H$, $H'$ libres, $L$ et $L'$ trivialisés : les torseurs intrinsèques sur une base et la chaîne d'isomorphismes $AZ_P \to \underline{Q}_P \to \underline{Q}_B \to \underline{\Psi}_B \to \underline{\Phi}_B \to \underline{L}_P$ ne sont pas formalisés. Le critère \q{Azumaya si et seulement si $Q$ inversible} de la page~98, qui fait de $Q = 0$ le lieu non Azumaya, est démontré pour la notion d'algèbre d'Azumaya de mathlib (\texttt{IsAzumaya}), sur l'algèbre \texttt{MAlg} qui munit $k^4$ de la table de la page~92 : \texttt{isAzumaya\_iff}, par \texttt{mulLeftRight\_coords}, \texttt{sum\_diag\_mul}, \texttt{sandwich\_gram}, \texttt{sandwich\_det\_sq} et \texttt{isUnit\_sandwichMatrix\_iff}, avec les variantes \texttt{isAzumaya\_iff\_deltaPB}, \texttt{isAzumaya\_iff\_ne\_zero} et \texttt{isAzumaya\_nilpotent\_iff} (page~97). Sa forme intrinsèque, pour deux sous-algèbres de rang~$2$ transverses d'une algèbre localement libre de rang~$4$, ne l'est pas. Pour l'identification $\widetilde S \simeq X \wedge X'$, quotient de $X \times X'$ par $\sigma \times \sigma'$ quand $(2, \delta, \delta')$ engendrent l'idéal unité, seul est démontré le cœur algébrique, les invariants de $\sigma \otimes \sigma'$ égaux à $k[u * v]$ si $(2, b, b')$ est l'idéal unité, et il l'est dans \texttt{Folder84.\allowbreak{}lean} (\texttt{invariants\_of\_span\_eq\_top}). Les traces de $H$ et $H'$ sont des hypothèses ($\operatorname{Tr}1 = 2$, $\operatorname{Tr}u = b$), et non la trace de mathlib.
\section[Cote 84 : le produit des algèbres quadratiques, en coordonnées]{Cote 84 : le produit des algèbres quadratiques, en coordonnées\protect\verifie{RingTheory/Folder84}}\label{sec:84}

\rubrique{Le feuillet} La cote 84, \emph{[Formes quadratiques] : notes manuscrites (s.d.)}, cent quatre-vingt-douze pages que l'inventaire date \q{[à partir de 1982-vers 1986]}, étudie les formes quadratiques binaires et les algèbres quadratiques au-dessus d'une base quelconque, sans diviser par~$2$. Sa deuxième partie construit le produit $A_1 * A_2$ de deux algèbres quadratiques. La page~47 encadre $T_0^2 \equiv \delta \pmod 4$ ; la page~48 énonce, quand $2$ est régulier, l'équivalence entre revêtements quadratiques et triplets $(L, \delta, T_0)$ (\lot{84}{3}{47}, \lot{84}{3}{48}). La page~63 pose \q{sauf erreur} $b = b_1b_2$ et en tire $c$ par $4c = b^2 - \delta$ ; l'encadré écrit \q{$4c_1c_1$}, le membre de droite et le calcul donnent $4c_1c_2$ (\lot{84}{4}{63}). La page~64 vérifie par une identité polynomiale que l'élément $u_1b_2 + u_2b_1 + 2u_1u_2$ annule l'équation du produit quand $u_1$ et $u_2$ annulent les leurs (\lot{84}{4}{64}). Page~84, elle calcule des générateurs de $\operatorname{Im}(\sigma_1 \otimes \sigma_2 - \mathrm{id})$ ; page~85, elle énonce la proposition sur les coinvariants, avec un décompte de rangs au-dessus de $X_0 = V(2)$ ; page~86, le corollaire sur les invariants, \q{et inversement si on sait que ceci reste vrai après toute changement de base} (\lot{84}{5}{84}, \lot{84}{5}{85}, \lot{84}{5}{86}). Page~89, le théorème donne $b = b_1b_2$, $c = c_1b_2^2 + c_2b_1^2 - 4c_1c_2$ et $\delta = \delta_1\delta_2$ (\lot{84}{5}{89}) ; page~102, l'image $i(\mathcal U) = 2U_1U_2 + b_1U_2 + b_2U_1$ du générateur dans $A_1 \otimes A_2$ (\lot{84}{6}{102}). Pages~65 à~79, elle introduit les extensions $\chi$-trivialisées et leur produit ; page~78, le cas scindé donne $b = b_1 \otimes b_2$, et une note marginale de la page~79, oblique et en partie illisible, donne le critère d'inversibilité (\lot{84}{4}{78}, \lot{84}{4}{79}). Pages~125 à~131, elle refait le produit en coordonnées pour un quotient $M$ quelconque et commence la relation de cocycle sans l'achever ; page~169, elle met en place les produits poussé et tiré (\lot{84}{7}{125}, \lot{84}{7}{129}, \lot{84}{7}{131}, \lot{84}{9}{169}).

\rubrique{Conventions} \emph{Algèbres quadratiques libres.} Pour $b, c \in R$, on note $A(b, c) = R[U]/(U^2 + bU + c)$, de base $(1, U)$, et $\delta(b, c) = b^2 - 4c$. Le changement de variable $V = \varepsilon U + t$, $\varepsilon \in R^\times$, $t \in R$, envoie l'équation de $U$ sur celle de $V$ avec
\[ (b', c') = (\varepsilon b - 2t,\ \varepsilon^2c - \varepsilon bt + t^2). \]
Dans le cas libre, $L = A/R$ est engendré par l'image de $U$, $T_0$ est la réduction de la trace $-b$ modulo~$2$, donc $T_0 \equiv b$ modulo~$2$, et changer de base de $L$ revient à multiplier par $\varepsilon$. Le triplet $(L, \delta, T_0)$ de la page~48 devient, à isomorphisme près, la classe de $(\delta, b \bmod 2)$ sous $(\delta, b) \mapsto (\varepsilon^2\delta, \varepsilon b)$.

\rubrique{Énoncés}
\begin{enonce}[Pages 47 à 53, \emph{le théorème des triplets, cas libre}\pisteresolue{84-two-regular-triplet-classification}]
Soit $R$ un anneau commutatif.
\begin{enumerate}
\item Les $R$-algèbres $A(b, c)$ et $A(b', c')$ sont isomorphes si et seulement si $(b', c')$ se déduit de $(b, c)$ par un changement de variable $V = \varepsilon U + t$.
\item (Page~47) Pour tous $b, c$, $b^2 - \delta(b, c) = 4c$. Si $\tau^2 - \delta \in 4R$, alors $(\tau + 2a)^2 - \delta \in 4R$ pour tout $a$. Si $\tau^2 - \delta \in 4R$, il existe $c$ avec $\delta(\tau, c) = \delta$.
\item (Page~48) Supposons que $2$ ne divise pas zéro dans $R$. Alors $A(b, c) \simeq A(b', c')$ si et seulement s'il existe $\varepsilon \in R^\times$ avec $\delta(b', c') = \varepsilon^2\delta(b, c)$ et $b' \equiv \varepsilon b$ modulo $2R$. Avec $\varepsilon = 1$ (la base de $L$ fixée), il existe une translation $V = U + t$ de $(b, c)$ sur $(b', c')$ si et seulement si $\delta(b', c') = \delta(b, c)$ et $b' \equiv b$ modulo $2R$, et cette translation est unique.
\item (Page~53, sur $\mathbb Z$) Un entier $\delta$ est de la forme $b^2 - 4c$ si et seulement si $\delta \equiv 0$ ou $1$ modulo~$4$, et $A(b, c) \simeq A(b', c')$ si et seulement si $\delta(b, c) = \delta(b', c')$.
\item Sur $\mathbb F_2$, $(1, 0)$ et $(1, 1)$ ont le même $\delta = 1$ et le même $b$, et $A(1, 0) = \mathbb F_2[U]/(U^2 + U)$ n'est pas isomorphe à $A(1, 1) = \mathbb F_2[U]/(U^2 + U + 1)$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Tout élément de $A(b, c)$ s'écrit $a + eU$, et $a + eU = 0$ entraîne $a = e = 0$ : le polynôme unitaire $U^2 + bU + c$ de degré~$2$ ne divise aucun polynôme non nul de degré au plus~$1$, et le reste de la division par lui donne l'écriture. Si $V = \varepsilon U + t$ convient, $\varepsilon U + t$ annule $V^2 + b'V + c'$ dans $A(b, c)$ : le calcul donne $\varepsilon^2(U^2 + bU + c)$. On obtient un morphisme $A(b', c') \to A(b, c)$, $V \mapsto \varepsilon U + t$ ; le changement inverse $U = \varepsilon^{-1}V - \varepsilon^{-1}t$ donne le morphisme réciproque, et les deux composés fixent les générateurs. Réciproquement, soit $\varphi : A(b, c) \to A(b', c')$ un isomorphisme. Écrivons $\varphi^{-1}(V) = t + \varepsilon U$ et $\varphi(U) = s + \eta V$. Alors $U = \varphi^{-1}(\varphi(U)) = (s + \eta t) + \eta\varepsilon U$, donc $\eta\varepsilon = 1$ et $\varepsilon$ est inversible. L'image par $\varphi^{-1}$ de l'équation de $V$, où l'on remplace $U^2$ par $-bU - c$, donne
\[ (t^2 + b't + c' - \varepsilon^2c) + (2t\varepsilon + b'\varepsilon - \varepsilon^2b)\,U = 0, \]
d'où $b' = \varepsilon b - 2t$ après multiplication par $\eta$, puis $c' = \varepsilon^2c - \varepsilon bt + t^2$.

(2) Ce sont des identités : $(\tau + 2a)^2 - \tau^2 = 4(a\tau + a^2)$, et si $\tau^2 - \delta = 4k$, on prend $c = k$.

(3) Un changement de variable donne $\delta(b', c') = \varepsilon^2\delta(b, c)$ en développant, et $b' = \varepsilon b + 2(-t)$ ; cela vaut sur tout anneau. Réciproquement, si $b' = \varepsilon b + 2s$ et $\delta(b', c') = \varepsilon^2\delta(b, c)$, posons $t = -s$. Alors $b' = \varepsilon b - 2t$, et l'égalité des discriminants s'écrit $4c' = 4(\varepsilon^2c - \varepsilon bt + t^2)$. Comme $2$ est régulier, $4$ l'est, et $c' = \varepsilon^2c - \varepsilon bt + t^2$. Le cas $\varepsilon = 1$ est le même calcul ; deux translations $t$, $t'$ vérifient $2t = 2t'$, donc $t = t'$.

(4) Si $b$ est pair, $b^2 - 4c \equiv 0$ ; s'il est impair, $b^2 - 4c \equiv 1$ modulo~$4$. Inversement $\delta = 0^2 - 4(-\delta/4)$ ou $\delta = 1^2 - 4\cdot\frac{1 - \delta}{4}$. Les unités de $\mathbb Z$ sont $\pm 1$, donc $\varepsilon^2 = 1$ et l'énoncé~(3) se réduit à $\delta = \delta'$ et $b' \equiv b$ modulo~$2$. Cette congruence découle de $\delta = \delta'$ : $(b' - b)(b' + b) = 4(c' - c)$ est pair, donc l'un des facteurs l'est, et $b' - b$, $b' + b$ ont la même parité.

(5) Dans $\mathbb F_2$, la seule unité est $1$ et $t^2 = t$ pour tout $t$ ; un changement de variable envoie donc $(1, c)$ sur $(1, c - t + t^2) = (1, c)$. Par~(1), $A(1, 0) \not\simeq A(1, 1)$.
\end{proof}

\begin{remarque}
Dans le cas libre, la classification des algèbres quadratiques par $(\delta, b \bmod 2)$ quand $2$ est régulier découle de la proposition~3.11 et du théorème~4.3 de Voight (2016) \cite{voight2016}. La vérification porte sur le cas libre du théorème de la page~48 : $L$ trivial, l'algèbre donnée par une base $(1, U)$, et la correspondance sur les classes d'isomorphisme. Le cas $L$ inversible non trivial, sur une base affine, est démontré plus bas, ainsi que la compatibilité aux changements de base et la reconstruction de $E$, $A$, de la trace, de la norme et du produit par divisions (pages~49 à~52) ; l'équivalence de catégories fibrées sur un schéma ne l'est pas. L'énoncé~(1) vaut sur tout anneau et ne demande pas que $2$ soit régulier ; l'hypothèse sert à l'injectivité de $(b, c) \mapsto (\delta, b \bmod 2)$ sur les classes, et l'exemple de $\mathbb F_2$, où $\mathbb F_2 \times \mathbb F_2$ et $\mathbb F_4$ ont les mêmes $\delta$ et $T_0$, montre qu'elle est nécessaire. La surjectivité, (2), vaut sur tout anneau. Sur $\mathbb Z$, on retrouve que les discriminants sont les entiers congrus à $0$ ou $1$ modulo~$4$ et qu'un anneau quadratique est déterminé par son discriminant ; $T_0$ y est déterminé par $\delta$, comme la lecture le dit.
\end{remarque}

$R$ est un anneau commutatif quelconque. Les algèbres $A_i$ ont pour bases $(1, U_i)$ avec $U_i^2 + b_iU_i + c_i = 0$, de sorte que $\mathrm{Tr}(U_i) = -b_i$ et que la conjugaison est $\sigma_i(1) = 1$, $\sigma_i(U_i) = -b_i - U_i$ ; on pose $\delta_i = b_i^2 - 4c_i$. C'est la convention de la lecture (pages~98 à~102). Du côté des extensions, $E_i$ a pour base $(e_i, x_i)$, où $e_i$ engendre $L_i$ et $x_i$ est le scindage ; $\psi(e_i) = 0$, $\psi(x_i) = 1$, $T_i = 2x_i - b_ie_i$ et $\sigma_i(x) = \psi(x)T_i - x$, donc $\sigma_i(e_i) = -e_i$ et $\sigma_i(x_i) = x_i - b_ie_i$ (page~84). On écrit $E_1 \otimes E_2 = R^4$ dans la base $(e_1 \otimes e_2, e_1 \otimes x_2, x_1 \otimes e_2, x_1 \otimes x_2)$, $\sigma_1 \otimes \sigma_2$ par le produit de Kronecker des deux matrices, et $E_1 * E_2 = R^2$ dans la base $(e_1 \otimes e_2, x_1 * x_2)$. L'application $E_1 \otimes E_2 \to E_1 * E_2$ est celle de la page~63, $(x_1 + u_1) * (x_2 + u_2) = x_1 * x_2 + u_1b_2 + u_2b_1 + 2u_1u_2$ : elle envoie $(a, a', a'', a''')$ sur $(2a + b_2a' + b_1a'',\ a''')$. Du côté des algèbres, $A = A_1 * A_2$ a pour base $(1, \mathcal U)$, $A_1 \otimes A_2$ la base $(1, U_1, U_2, U_1U_2)$, et $i$ envoie $(\lambda, \mu)$ sur $(\lambda, \mu b_2, \mu b_1, 2\mu)$.

\begin{enonce}[Pages 63, 64, 89 et 102, \emph{la formule du produit}\pisteresolue{84-product-quadratic-algebras-formula}]
Soient $A_1$, $A_2$ deux $R$-algèbres commutatives et $u_i \in A_i$ avec $u_i^2 + b_iu_i + c_i = 0$, $b_i, c_i \in R$. Posons $U_1 = u_1 \otimes 1$, $U_2 = 1 \otimes u_2$ dans $A_1 \otimes_R A_2$, $b = b_1b_2$ et $c = c_1b_2^2 + c_2b_1^2 - 4c_1c_2$.
\begin{enumerate}
\item (Page~64) Dans tout anneau commutatif, avec $Q_i = u_i^2 + b_iu_i + c_i$ et $u = 2u_1u_2 + b_1u_2 + b_2u_1$,
\[ u^2 + bu + c = b_2^2Q_1 + b_1^2Q_2 + 4\bigl(Q_1Q_2 - c_1Q_2 - c_2Q_1\bigr). \]
\item (Page~102) L'élément $\mathcal U = 2U_1U_2 + b_1U_2 + b_2U_1$ vérifie $\mathcal U^2 + b\,\mathcal U + c = 0$ dans $A_1 \otimes_R A_2$ ; il existe donc un unique morphisme de $R$-algèbres $R[\mathcal U]/(\mathcal U^2 + b\,\mathcal U + c) \to A_1 \otimes_R A_2$ envoyant $\mathcal U$ sur cet élément.
\item (Pages~63 et~89) $b^2 - 4c = \delta_1\delta_2$, et $c_1\delta_2 + c_2\delta_1 + 4c_1c_2 = c_1b_2^2 + c_2b_1^2 - 4c_1c_2$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) et (3) sont des identités entre polynômes à coefficients entiers ; on les vérifie en développant. (2) Les inclusions $A_1 \to A_1 \otimes A_2$ et $A_2 \to A_1 \otimes A_2$ sont des morphismes de $R$-algèbres ; elles transportent les équations de $u_1$ et $u_2$ en $U_1^2 + b_1U_1 + c_1 = 0$ et $U_2^2 + b_2U_2 + c_2 = 0$. L'identité~(1), appliquée dans l'anneau $A_1 \otimes A_2$ à $U_1$ et $U_2$, donne $\mathcal U^2 + b\,\mathcal U + c = 0$, puisque $Q_1 = Q_2 = 0$. La propriété universelle de $R[\mathcal U]/(\mathcal U^2 + b\,\mathcal U + c)$ donne le morphisme.
\end{proof}

\begin{remarque}
La formule du produit est publiée par Voight (2016, construction~3.12 et théorème~3.24) \cite{voight2016}, qui l'attribue à A.~Hahn (1994), le monoïde général à O.~Loos (1996), et son existence à une lettre de P.~Deligne à M.~Rost et à M.~Bhargava (2005). L'identité de la page~64 vaut sans hypothèse sur $u_1$, $u_2$, dans tout anneau commutatif, et la vérification ne divise jamais par~$2$ : le produit est défini sur $\mathbb Z$. La lecture de \q{$4c_1c_1$} en $4c_1c_2$ est confirmée : avec $4c_1c_2$, l'identité~(1) et la relation $b^2 - 4c = \delta_1\delta_2$ tiennent, et la première forme de l'encadré est égale à la seconde. Seule la partie en coordonnées de la piste est démontrée ; la construction intrinsèque de $X_1 * X_2$ et l'unicité de la forme quadratique de la page~89 ne le sont pas.
\end{remarque}

\noindent\emph{L'idée.} L'application vers $E_1 * E_2$ a pour première coordonnée $2a + b_2a' + b_1a''$ : elle est surjective exactement quand $2$, $b_1$ et $b_2$ engendrent $R$. Les images de $\sigma_1 \otimes \sigma_2 - \mathrm{id}$ sont les relations de Koszul entre ces trois éléments, et, quand ils engendrent $R$, ces relations engendrent toutes les relations linéaires entre eux, d'où l'injectivité.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 84 et 85, \emph{proposition}\piste{84-product-coinvariants-one-etale}]
Dans les coordonnées ci-dessus, l'application induite
\[ (E_1 \otimes E_2)/\operatorname{Im}(\sigma_1 \otimes \sigma_2 - \mathrm{id}) \to E_1 * E_2 \]
est bien définie, et elle est bijective si et seulement si $2R + b_1R + b_2R = R$.
\end{theoreme}
\end{encadre}

\begin{proof}
On calcule $\sigma_1 \otimes \sigma_2 - \mathrm{id}$ sur la base : $e_1 \otimes e_2 \mapsto 0$, $e_1 \otimes x_2 \mapsto (b_2, -2, 0, 0)$, $x_1 \otimes e_2 \mapsto (b_1, 0, -2, 0)$, $x_1 \otimes x_2 \mapsto (b_1b_2, -b_1, -b_2, 0)$ ; ce sont les générateurs de la page~84. L'application $(a, a', a'', a''') \mapsto (2a + b_2a' + b_1a'', a''')$ les annule, d'où l'application induite.

Elle a même image que $E_1 \otimes E_2 \to E_1 * E_2$. Si elle est surjective, $(1, 0)$ est atteint, donc $2a + b_2a' + b_1a'' = 1$ pour des $a, a', a'' \in R$, et $2R + b_1R + b_2R = R$. Réciproquement, si $2g_0 + b_1g_1 + b_2g_2 = 1$, l'image de $(y_0g_0, y_0g_2, y_0g_1, y_1)$ est $(y_0, y_1)$.

Sous la condition, montrons que le noyau est dans $\operatorname{Im}(\sigma_1 \otimes \sigma_2 - \mathrm{id})$ ; l'injectivité de l'application induite en résulte. Écrivons $f = (2, b_2, b_1)$ et $g = (g_0, g_2, g_1)$, de sorte que $f \cdot g = 1$. Un élément du noyau est $(a_0, a_1, a_2, 0)$ avec $f \cdot a = 0$. Les relations de Koszul $\kappa_{jk} = f_k\varepsilon_j - f_j\varepsilon_k$ de $f$ dans $R^3$ sont $\kappa_{01} = (b_2, -2, 0)$, $\kappa_{02} = (b_1, 0, -2)$ et $\kappa_{12} = (0, b_1, -b_2)$ ; les deux premières sont les images de $e_1 \otimes x_2$ et $x_1 \otimes e_2$, la troisième celle de $x_1 \otimes x_2 - b_1\, e_1 \otimes x_2$. Or
\[ a = \sum_{j < k} (g_ka_j - g_ja_k)\,\kappa_{jk}, \]
car la $i$-ème coordonnée du second membre est $a_i (f \cdot g) - g_i (f \cdot a) = a_i$. L'élément $a$ est donc l'image d'une combinaison explicite des vecteurs de base.
\end{proof}

\begin{enonce}[Page 86, \emph{corollaire}\piste{84-product-coinvariants-one-etale}]
Dans les coordonnées ci-dessus, disons que $A \to (A_1 \otimes A_2)^{\sigma_1 \otimes \sigma_2}$ est un isomorphisme si $i$ est injectif et si son image est le sous-module des invariants de $\sigma_1 \otimes \sigma_2$.
\begin{enumerate}
\item Si $2R + b_1R + b_2R = R$, c'est un isomorphisme.
\item C'est un isomorphisme après tout changement de base $R \to S$ si et seulement si $2R + b_1R + b_2R = R$.
\item Sur $R = \mathbb Z[X]$, avec $b_1 = X$ et $b_2 = 0$, c'est un isomorphisme, alors que $2$, $X$ et $0$ engendrent un idéal propre.
\end{enumerate}
\end{enonce}

\begin{proof}
Un vecteur $(p, q, r, s)$ (coefficients de $1$, $U_1$, $U_2$, $U_1U_2$) est invariant si et seulement si $-b_1q - b_2r + b_1b_2s = 0$, $2q = b_2s$ et $2r = b_1s$. L'image $(\lambda, \mu b_2, \mu b_1, 2\mu)$ de $i$ vérifie ces relations.

(1) Soit $2g_0 + b_1g_1 + b_2g_2 = 1$. Si $i(\lambda, \mu) = 0$, alors $\lambda = 0$ et $\mu = \mu(2g_0 + b_1g_1 + b_2g_2) = 0$. Soit $(p, q, r, s)$ invariant. Des relations on tire $b_1q = b_2r$, car $b_1b_2s = 2b_1q$ (on multiplie $2q = b_2s$ par $b_1$). Posons $\mu = sg_0 + rg_1 + qg_2$. Alors $2\mu = s$, $b_1\mu = r$ et $b_2\mu = q$ ; par exemple $b_2\mu - q = g_0(b_2s - 2q) + g_1(b_2r - b_1q) = 0$, en remplaçant $q$ par $q(2g_0 + b_1g_1 + b_2g_2)$. Donc $(p, q, r, s) = i(p, \mu)$.

(2) La condition passe à tout $S$ : l'image de $1 = 2g_0 + b_1g_1 + b_2g_2$ est une relation du même type, et (1) s'applique. Réciproquement, si l'idéal $I = (2, b_1, b_2)$ n'est pas $R$, prenons $S = R/I$, qui n'est pas nul. Dans $S$, $2 = b_1 = b_2 = 0$, et le vecteur $U_2 = (0, 0, 1, 0)$ est invariant. S'il était $i(\lambda, \mu)$, sa coordonnée sur $U_2$ serait $\mu b_1 = 0$, et l'on aurait $1 = 0$ dans $S$.

(3) Avec $b_1 = X$, $b_2 = 0$, les relations deviennent $2q = 0$, $2r = Xs$. L'anneau $\mathbb Z[X]$ est intègre, donc $q = 0$ et $i$ est injectif ($2\mu = 0$ entraîne $\mu = 0$). L'élément $2$ est premier dans $\mathbb Z[X]$ et ne divise pas $X$ ; de $2 \mid Xs$ on tire $s = 2\mu$, puis $r = X\mu$ en simplifiant par~$2$, et $(p, q, r, s) = i(p, \mu)$. Enfin, si $2g_0 + Xg_1 = 1$, le coefficient constant donne $2\,g_0(0) = 1$ dans $\mathbb Z$, ce qui est impossible.
\end{proof}

\begin{remarque}
La proposition de la page~85 tient en coordonnées sur tout anneau commutatif, dans les deux sens, sans changement de base, sans hypothèse de rang et sans la réduction au cas $2 = 0$ que la page annonce. Le noyau est engendré par les relations de Koszul de la suite unimodulaire $(2, b_2, b_1)$. Lorsque les deux algèbres sont séparables, l'identification du produit aux invariants de $\sigma_1 \otimes \sigma_2$ est énoncée par Voight (théorème~3.24\,(iii)) \cite{voight2016} ; voir aussi Kanzaki et C.~Small (1972), qu'il cite. Pour le corollaire de la page~86, la condition suffit sur $R$ lui-même, et la réciproque demande l'hypothèse de la page, \q{après toute changement de base} : l'exemple de $\mathbb Z[X]$ montre que l'isomorphisme sur $R$ seul n'entraîne pas la condition. Un changement de base vers $R/(2, b_1, b_2)$ suffit. La formulation ponctuelle (en tout point de $V(2)$, l'un des $T_{i,0}$ engendre $L_{i,0}$) n'est pas démontrée ; elle équivaut à la condition en coordonnées dès que $L_1$, $L_2$ sont triviaux et munis de scindages, comme la page le dit aussi. Le passage de l'énoncé sur les coinvariants à l'énoncé sur les invariants par dualité n'est pas formalisé : les deux sont démontrés séparément, en coordonnées.
\end{remarque}

\noindent\emph{Extensions $\chi$-scindées en coordonnées.} Soit $\chi \in R$. On prend une extension scindée $0 \to L \to M \oplus L \to M \to 0$, $\alpha(\xi) = (0, \xi)$, $\psi(\eta, \xi) = \eta$, de $R$-modules quelconques. Un $\chi$-scindage est un couple $(\pi, \varpi)$, $\pi : M \oplus L \to L$, $\varpi : M \to M \oplus L$, avec $\pi\alpha = \chi$, $\psi\varpi = \chi$ et $\alpha\pi + \varpi\psi = \chi$ (page~169). Pour $b : M \to L$, on pose $\pi_b(\eta, \xi) = b(\eta) + \chi\xi$ et $\varpi_b(\eta) = (\chi\eta, -b(\eta))$. La transvection $T_w$, pour $w : M \to L$, est $(\eta, \xi) \mapsto (\eta, \xi + w(\eta))$. Le produit de deux objets $b_1 : M_1 \to L_1$ et $b_2 : M_2 \to L_2$ est $b_1 \otimes b_2 : M_1 \otimes M_2 \to L_1 \otimes L_2$ (page~78, \q{Il n'y a pas plus simple !}, et page~129). Pour $M = L = R$, un objet est un scalaire $b$, et l'objet unité est $b = 1$, $\pi(u, \lambda) = \lambda + \chi u$ (page~78).

\begin{enonce}[Pages 77--79 et 123--131, extensions $\chi$-scindées\piste{84-chi-trivialised-extension-product}]\leavevmode
\begin{enumerate}
\item Le couple $(\pi_b, \varpi_b)$ est un $\chi$-scindage. Réciproquement, tout $\chi$-scindage $(\pi, \varpi)$ de $M \oplus L$ est de cette forme, avec $b = \pi|_M$.
\item Il existe un endomorphisme $f$ de $M \oplus L$ induisant l'identité sur $L$ et sur $M$ et tel que $\pi_{b'} \circ f = \pi_b$ si et seulement si $b = b' + \chi w$ pour un $w : M \to L$ ; c'est alors $T_w$. On a aussi $T_w \circ \varpi_b = \varpi_{b'}$ et $T_w \circ T_{w'} = T_{w + w'}$.
\item (Page~129) Pour $u_i : M_i \to L_i$, $(b_1 + \chi u_1) \otimes (b_2 + \chi u_2) = b_1 \otimes b_2 + \chi u$ avec $u = b_1 \otimes u_2 + u_1 \otimes b_2 + \chi\, u_1 \otimes u_2$.
\item (Page~131) Si l'on change d'abord par $u_i$, puis par $u'_i$ en partant de $b'_i = b_i + \chi u_i$, la somme des deux données est celle du changement par $u_i + u'_i$ : $u'' = u + u'$.
\item (Page~78) Le produit est associatif, commutatif et unitaire : à travers les isomorphismes d'associativité et de commutativité des produits tensoriels, $(b_1 \otimes b_2) \otimes b_3$ correspond à $b_1 \otimes (b_2 \otimes b_3)$ et $b_1 \otimes b_2$ à $b_2 \otimes b_1$ ; à travers $R \otimes M \simeq M$ et $R \otimes L \simeq L$, $\mathrm{id}_R \otimes b$ correspond à $b$.
\item (Page~79) Pour $M = L = R$, disons $b \sim b'$ s'il existe $\varepsilon \in R^\times$ et $w \in R$ avec $\varepsilon b = b' + \chi w$ (un isomorphisme qui agit par $\varepsilon$ sur $L$). La relation est compatible au produit, et la classe de $b$ est inversible, c'est-à-dire $bb' \sim 1$ pour un $b'$, si et seulement si $bR + \chi R = R$, si et seulement si $b$ est inversible dans $R/\chi R$ : la section $T_0 = -b_0$ engendre $L_0$ sur $V(\chi)$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Les trois relations se vérifient sur $(\eta, 0)$ et $(0, \xi)$ ; par exemple $\alpha\pi_b(\eta, \xi) + \varpi_b(\eta) = (0, b\eta + \chi\xi) + (\chi\eta, -b\eta) = \chi(\eta, \xi)$. Si $(\pi, \varpi)$ est un $\chi$-scindage, $\pi(0, \xi) = \chi\xi$ donne $\pi = \pi_b$. La relation $\alpha\pi + \varpi\psi = \chi$ appliquée à $(\eta, 0)$ donne $\varpi(\eta) = \chi(\eta, 0) - (0, b\eta)$, et $\varpi = \varpi_b$.

(2) Si $f$ induit l'identité sur $L$ et sur $M$, alors $f(0, \xi) = (0, \xi)$ et la première coordonnée de $f(\eta, 0)$ est $\eta$, donc $f = T_w$ avec $w(\eta)$ la seconde coordonnée de $f(\eta, 0)$. On a $\pi_{b'}(T_w(\eta, \xi)) = b'\eta + \chi\xi + \chi w\eta = \pi_{b' + \chi w}(\eta, \xi)$, d'où la condition $b = b' + \chi w$, en évaluant en $(\eta, 0)$. Inversement $T_w$ convient. Le calcul de $T_w \circ \varpi_b$ et de $T_w \circ T_{w'}$ est direct.

(3) et (4) Le produit tensoriel d'applications linéaires est bilinéaire ; on développe. Pour (4), on compare $u + u'$, où $u' = (b_1 + \chi u_1) \otimes u'_2 + u'_1 \otimes (b_2 + \chi u_2) + \chi\, u'_1 \otimes u'_2$, avec $(b_1 \otimes (u_2 + u'_2)) + ((u_1 + u'_1) \otimes b_2) + \chi\,(u_1 + u'_1) \otimes (u_2 + u'_2)$ ; les deux développements ont les mêmes neuf termes.

(5) Ce sont la naturalité des isomorphismes d'associativité et de commutativité, qui sont dans mathlib, et un calcul sur les tenseurs purs pour l'unité.

(6) Si $\varepsilon_i b_i = b'_i + \chi w_i$, alors $\varepsilon_1\varepsilon_2 b_1b_2 = b'_1b'_2 + \chi(b'_1w_2 + w_1b'_2 + \chi w_1w_2)$. Si $\varepsilon bb' = 1 + \chi w$, alors $b(\varepsilon b') + \chi(-w) = 1$. Si $bg + \chi h = 1$, alors $bg = 1 + \chi(-h)$, et $bg \sim 1$ avec $\varepsilon = 1$. Enfin $bR + \chi R = R$ équivaut à l'existence de $g$ avec $bg \equiv 1$ modulo $\chi R$.
\end{proof}

\begin{remarque}
Seule la partie en coordonnées de la piste est démontrée, pour une extension scindée de modules quelconques, sans diviser par $\chi$ ni par~$2$. Le recollement de ces coordonnées en un produit $E_1 * E_2$ sur une base non affine et la compatibilité des contraintes entre elles (la quatrième compatibilité de la page~177 n'est pas écrite) ne le sont pas ; la construction par somme amalgamée et la propriété universelle des applications bi-affines (pages~68 à~76) sont démontrées sur une base affine à la fin de la section. La relation de cocycle de la page~131, que la page commence sans l'achever, est vraie avec les signes $b'_i = b_i + \chi u_i$. Le critère d'inversibilité de la note marginale de la page~79 est démontré dans le cas $L = M = R$ (pour $L$ quelconque, voir le théorème de la fin de la section) : l'inverse de la classe de $b$ est la classe de $g$ dès que $bg \equiv 1$ modulo~$\chi$, et l'on n'a besoin d'aucune unité $\varepsilon$ autre que $1$ pour le construire.
\end{remarque}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.35mm,y=1.35mm,line cap=round,>={Stealth[length=1.8mm]},
  every node/.style={inner sep=2pt},
  eq/.style={double,double distance=1.3pt},
  gap/.style={white,line width=4.5pt}]
% back face (shifted by the depth vector (10,12))
\node (L)   at (10,34) {$L_i$};
\node (E)   at (38,34) {$E_i'$};
\node (Mp)  at (66,34) {$M_i'$};
\node (L3)  at (10,12) {$L_i'''$};
\node (E3)  at (38,12) {$E_i'''$};
\node (Mp3) at (66,12) {$M_i'$};
% front face
\node (L2)  at (0,22)  {$L_i''$};
\node (E2)  at (28,22) {$E_i''$};
\node (M)   at (56,22) {$M_i$};
\node (L1)  at (0,0)   {$L_i'$};
\node (E1)  at (28,0)  {$E_i'$};
\node (M1)  at (56,0)  {$M_i$};
% back face edges
\draw (L) -- (E);
\draw[->] (E) -- (Mp);
\draw (L3) -- (E3);
\draw[->] (Mp3) -- (E3);
\draw (L) -- (L3);
\draw[->] (E) -- (E3);
\draw[eq] (Mp) -- (Mp3);
% depth edges, back to front
\draw[eq] (L) -- (L2);
\draw[->] (E) -- (E2);
\draw[->] (Mp) -- (M);
\draw[->] (L3) -- (L1);
\draw[->] (E3) -- (E1);
\draw (Mp3) -- (M1);
% front face edges, over the back ones
\draw[gap] (L2) -- (E2);
\draw (L2) -- (E2);
\draw[gap] (E2) -- (M);
\draw (E2) -- (M);
\draw[->] (L1) -- (E1);
\draw[->] (E1) -- (M1);
\draw[eq,-{Implies}] (L2) -- (L1);
\draw[gap] (E2) -- (E1);
\draw[->] (E2) -- (E1);
\draw[gap] (M) -- (M1);
\draw[eq] (M) -- (M1);
\end{tikzpicture}
\caption{Figure de l'édition, redessinée d'après le dessin de la page 125. Deux cubes partageant la face des $E$ : les suites $L_i \to E_i \to M_i$ et leurs copies primées, placées aux sommets, sur trois colonnes $L$, $E$, $M$ ; face avant $L_i''$, $E_i''$, $M_i$ au-dessus de $L_i'$, $E_i'$, $M_i$, face arrière $L_i$, $E_i'$, $M_i'$ au-dessus de $L_i'''$, $E_i'''$, $M_i'$. Les traits doubles, les traits sans pointe et les primes des étiquettes sont ceux du dessin ; les deux traits doubles verticaux de droite sont les signes d'égalité de la page, et plusieurs primes restent une lecture.}\label{fig:84-cubes}
\end{figure}

\begin{enonce}[Pages 125, 127 et 169, \emph{produit poussé et produit tiré}\piste{84-chi-trivialised-extension-product}]
En coordonnées, le produit poussé porte le $\chi$-scindage de $b = b_1 \otimes b_2$ et le produit tiré celui de $-b$ (page~125).
\begin{enumerate}
\item Si $\gamma\chi = 2$, la transvection $T_{\gamma b}$ envoie le $\chi$-scindage $\pi_b$ sur $\pi_{-b}$ : $\pi_{-b} \circ T_{\gamma b} = \pi_b$.
\item (Page~125, \q{commute !}, figure~\ref{fig:84-carre}) Si $\gamma\chi = 2$, pour un changement de scindage qui remplace $b$ par $b + \chi u$ du côté poussé et $-b$ par $-b - \chi u$ du côté tiré, $T_{\gamma b} \circ T_u = T_{-u} \circ T_{\gamma(b + \chi u)}$.
\item Pour les objets unités ($M = L = R$, $b_1 = b_2 = \mathrm{id}$), il existe un endomorphisme de $R \oplus R$ qui induit l'identité sur $L$ et sur $M$ et envoie le scindage poussé sur le scindage tiré si et seulement s'il existe $\gamma$ avec $\gamma\chi = 2$. Sur $\mathbb Z$, avec $\chi = 4$, il n'en existe pas.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Par l'énoncé précédent, $\pi_{-b} \circ T_{\gamma b} = \pi_{-b + \chi\gamma b} = \pi_{-b + 2b} = \pi_b$. (2) Les transvections se composent par addition : il faut $\gamma b + u = -u + \gamma b + \gamma\chi u$, ce qui est $\gamma\chi u = 2u$. (3) Par l'énoncé précédent, un tel endomorphisme existe si et seulement si $\mathrm{id} = -\mathrm{id} + \chi w$ pour un $w : R \to R$ ; en $1$, cela donne $w(1)\chi = 2$, et inversement $w = \gamma\,\mathrm{id}$ convient. Sur $\mathbb Z$, $4\gamma = 2$ n'a pas de solution.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzcd}[column sep=6em, row sep=4em]
E \arrow[r, "T_u"] \arrow[d, "T_{\gamma(b + \chi u)}"'] & E \arrow[d, "T_{\gamma b}"] \\
E \arrow[r, "T_{-u}"'] & E
\end{tikzcd}
\caption{Le carré \q{commute !} de la page~125, point~2 de l'énoncé, pour $\gamma\chi = 2$. Les transvections $T_w$ de l'extension $E$ se composent par addition, et le carré commute parce que $\gamma b + u = -u + \gamma b + \gamma\chi u$. La transvection $T_{\gamma b}$ fait passer du $\chi$-scindage $b$ du produit poussé au scindage $-b$ du produit tiré (point~1) ; changer le scindage par $u$ d'un côté et par $-u$ de l'autre ne change pas cette comparaison. Figure de l'édition ; Grothendieck dessine sur la même page deux cubes de suites $L_i \to E_i \to M_i$ (\lot{84}{7}{125}).}
\label{fig:84-carre}
\end{figure}

\begin{remarque}
L'hypothèse $\gamma\chi = 2$, que la lecture prend à la page~127 pour l'isomorphisme de la page~169, est suffisante, et elle est nécessaire dès les objets unités, parmi les isomorphismes qui induisent l'identité sur $L_1 \otimes L_2$ et $M_1 \otimes M_2$ : la comparaison demande que $2$ soit multiple de $\chi$. Le signe $-b$ du produit tiré est pris de la page~125 ; la construction du produit tiré comme produit fibré (page~169) et l'identification de la flèche du milieu du diagramme de la page~167 avec l'opérateur $F_{11}$ ne sont pas formalisées.
\end{remarque}

\noindent\emph{Le cas $L$ inversible, sur une base affine.} Sur $X = \operatorname{Spec} R$, la page~45 décrit un revêtement quadratique par un triplet $(L, P_1, Q)$ : $L$ inversible, $P_1$ un torseur sous $L$ et $Q : P_1 \to L^{\otimes 2}$ une fonction polynôme de degré~$2$ de partie homogène $u \mapsto u^2$. Sur une base affine le torseur est trivial ; le choix d'une origine $x_0$ identifie $P_1$ à $L$ et écrit $Q(x_0 + u) = u \otimes u + b \otimes u + c$, avec $b = 2x_0 - T \in L$ et $c \in L \otimes L$ (\texttt{qform}). Un morphisme $(L, b, c) \to (L', b', c')$ est un isomorphisme $\varphi : L \to L'$ accompagné de l'application de torseurs $x_0 + u \mapsto x'_0 + t + \varphi(u)$, $t \in L'$, qui transporte $Q$ sur $Q'$ : $Q'(t + \varphi u) = (\varphi \otimes \varphi)(Q(u))$ pour tout $u$ (\texttt{IsCoverHom}). Le triplet associé est $(L, \delta, T_0)$ avec $\delta = b \otimes b - 4c$ (\texttt{discL}) et $T_0$ la classe de $b$ dans $L/2L = \Gamma(V(2), L_0)$ ; la condition $T_0^2 \equiv \delta \bmod 4$ dit qu'un relèvement $\tau$ de $T_0$ vérifie $\tau \otimes \tau - \delta \in 4\,(L \otimes L)$ (\texttt{TripletCond}). Un morphisme de triplets est un isomorphisme $\varphi$ avec $(\varphi \otimes \varphi)(\delta) = \delta'$ et $\varphi_0(T_0) = T'_0$, où $\varphi_0 : L/2L \to L'/2L'$ est induit par $\varphi$ (\texttt{mod2}).

\noindent\emph{L'idée.} Changer d'origine dans le torseur modifie $b$ de $2t$ et $c$ d'un terme en $t$ ; la quantité $\delta = b \otimes b - 4c$ ne bouge pas, et de $b$ seule la classe modulo~$2$ subsiste. Quand $2$ est régulier, on retrouve $t$ en divisant par~$2$, et la condition sur $c$ en divisant par~$4$ l'égalité des discriminants : le triplet $(L, \delta, T_0)$ ne perd alors rien.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 45 à 53, classification par triplets, base affine\pisteresolue{84-two-regular-triplet-classification}]
Soit $R$ un anneau commutatif, et $L$, $L'$ des $R$-modules inversibles.
\begin{enumerate}
\item Sur tout $R$, $(\varphi, t)$ est un morphisme si et seulement si $\varphi(b) = b' + 2t$ et $(\varphi \otimes \varphi)(c) = c' + b' \otimes t + t \otimes t$ ; les morphismes forment un groupoïde, d'identité $(\mathrm{id}, 0)$, de composé $(\psi, s) \circ (\varphi, t) = (\psi\varphi, s + \psi t)$ et d'inverse $(\varphi^{-1}, -\varphi^{-1}t)$.
\item (Page~47) Sur tout $R$, $(L, \delta, T_0)$ vérifie $T_0^2 \equiv \delta \bmod 4$, et la condition ne dépend pas du relèvement $\tau$ choisi. Un morphisme $(\varphi, t)$ de revêtements est un morphisme de triplets.
\item (Page~48) Supposons que $2$ ne divise pas zéro dans $R$. Tout morphisme de triplets $\varphi$ se relève en un unique morphisme $(\varphi, t)$ de revêtements. Tout triplet $(L, \delta, T_0)$ avec $T_0^2 \equiv \delta \bmod 4$ provient d'un revêtement de même $L$, et cela vaut sur tout $R$. Le foncteur $(L, b, c) \mapsto (L, \delta, T_0)$ est donc une équivalence de groupoïdes ; en particulier deux revêtements sont isomorphes si et seulement si leurs triplets le sont.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
On utilise deux faits sur un module inversible $L$. D'abord $L \otimes L$ est symétrique : $x \otimes y = y \otimes x$ (\texttt{Module.\allowbreak{}Invertible.\allowbreak{}tmul\_comm} de mathlib, par localisation en un idéal maximal, où $L$ devient libre de rang~$1$). C'est ce qui donne un sens au produit $b\,u$ de la page. Ensuite, si $x \otimes w = 0$ pour tout $w \in L$, alors $x = 0$ (\texttt{eq\_zero\_of\_tmul\_eq\_zero}) : on écrit $1 = \sum \gamma_i(w_i)$ avec $\gamma_i \in L^\vee$, ce que permet l'inversibilité, et l'on applique $\mathrm{id} \otimes \gamma_i$ à $x \otimes w_i = 0$, d'où $x = \sum \gamma_i(w_i)\,x = 0$.

(1) En $u = 0$, la condition donne $t \otimes t + b' \otimes t + c' = (\varphi \otimes \varphi)(c)$. En $u = \varphi^{-1}(w)$, les termes en $w \otimes w$ et les termes constants se simplifient, et il reste, par symétrie, $(\varphi(b) - b' - 2t) \otimes w = 0$ pour tout $w$, donc $\varphi(b) = b' + 2t$. La réciproque se vérifie en développant. Pour le composé, $s + \psi t + \psi\varphi u = s + \psi(t + \varphi u)$, et $(\psi \otimes \psi)(\varphi \otimes \varphi) = \psi\varphi \otimes \psi\varphi$. Pour l'inverse, on applique la condition à $u = -\varphi^{-1}t + \varphi^{-1}w$ et l'on compose par $\varphi^{-1} \otimes \varphi^{-1}$ (\texttt{isCoverHom\_iff}, \texttt{isCoverHom\_refl}, \texttt{isCoverHom\_trans}, \texttt{isCoverHom\_symm}).

(2) Le relèvement $\tau = b$ donne $b \otimes b - \delta = 4c$. Si $\tau' = \tau - 2a$, la symétrie donne $\tau' \otimes \tau' - \tau \otimes \tau = 4(a \otimes a - \tau \otimes a)$. Si $\varphi(b) = b' + 2t$ et $(\varphi \otimes \varphi)(c) = c' + b' \otimes t + t \otimes t$, alors
\[ (\varphi \otimes \varphi)(\delta) = (b' + 2t) \otimes (b' + 2t) - 4(c' + b' \otimes t + t \otimes t) = b' \otimes b' - 4c' = \delta', \]
et $\varphi(b) - b' = 2t \in 2L'$ (\texttt{tripletCond\_iff\_forall}, \texttt{tripletCond\_discL}, \texttt{isCoverHom\_triplet}).

(3) Un module inversible est projectif, donc facteur direct d'un module libre ; si $2$ est régulier dans $R$, il l'est sur tout module libre, donc sur $L'$ et sur $L' \otimes L'$, qui est inversible (\texttt{two\_smul\_injective\_of\_projective}). Soit $\varphi$ un morphisme de triplets. La condition sur $T_0$ donne $t$ avec $\varphi(b) = b' + 2t$. Alors
\[ 4\,(\varphi \otimes \varphi)(c) = \varphi(b) \otimes \varphi(b) - \delta' = (b' + 2t) \otimes (b' + 2t) - b' \otimes b' + 4c' = 4\,(c' + b' \otimes t + t \otimes t), \]
et l'on simplifie par~$4$ : $(\varphi, t)$ est un morphisme par~(1). Si $(\varphi, t')$ en est un autre, $2t = 2t'$, donc $t = t'$. Enfin, si $\tau$ relève $T_0$ et $\tau \otimes \tau - \delta = 4k$, le revêtement $(L, \tau, k)$ a pour triplet $(L, \delta, T_0)$ ; c'est la formule $c = (\tau^2 - \delta)/4$ de la page, sans division (\texttt{triplet\_full\_faithful}, \texttt{triplet\_ess\_surj}, \texttt{triplet\_classification}, \texttt{cover\_iso\_iff\_triplet\_iso}).
\end{proof}

\begin{remarque}
Le cas $L$ non trivial ne demande rien de plus que le cas libre, une fois les produits $b\,u$ lus dans $L \otimes L$ : la symétrie de $L \otimes L$ remplace la commutativité de $R$, et la projectivité de $L$ et de $L \otimes L$ transporte la régularité de~$2$. Comme dans le cas libre, l'hypothèse sur~$2$ ne sert qu'à la pleine fidélité, et l'exemple de $\mathbb F_2$ montre qu'elle est nécessaire ; la surjectivité essentielle vaut sur tout anneau. Seule la symétrie utilise le rang~$1$ : pour le sens « morphisme de revêtements $\Rightarrow$ morphisme de triplets », il suffit que $L'$ soit inversible. L'énoncé démontré porte sur les triplets $(L, P_1, Q)$ de la page~45, l'origine de $P_1$ choisie, sur une base affine.
\end{remarque}

\noindent\emph{Changement de base.} Soit $R \to S$ un morphisme d'anneaux commutatifs. Pour un $R$-module $L$, on note $L_S = S \otimes_R L$, $b_S = 1 \otimes b$ pour $b \in L$, et $c \mapsto c_S$ l'application $R$-linéaire $L \otimes_R L \to L_S \otimes_S L_S$, $x \otimes y \mapsto (1 \otimes x) \otimes (1 \otimes y)$ (\texttt{bc2}) ; pour $\varphi : L \simeq L'$, $\varphi_S = \mathrm{id}_S \otimes \varphi$.

\begin{enonce}[Pages 45 à 48, \emph{compatibilité aux changements de base}\pisteresolue{84-two-regular-triplet-classification}]
Soit $R \to S$ un morphisme d'anneaux commutatifs, $L$, $L'$ des $R$-modules, $L'$ inversible.
\begin{enumerate}
\item $\delta(b_S, c_S) = \delta(b, c)_S$ ; si $\tau \otimes \tau - \delta \in 4\,(L \otimes L)$ pour un relèvement $\tau$ de $T_0$, alors $\tau_S \otimes \tau_S - \delta_S \in 4\,(L_S \otimes L_S)$ : la condition $T_0^2 \equiv \delta \bmod 4$ passe à $S$.
\item Si $(\varphi, t)$ est un morphisme de revêtements $(L, b, c) \to (L', b', c')$, alors $(\varphi_S, t_S)$ est un morphisme $(L_S, b_S, c_S) \to (L'_S, b'_S, c'_S)$. Si $\varphi$ est un morphisme de triplets, $\varphi_S$ en est un.
\end{enumerate}
Le foncteur $(L, b, c) \mapsto (L, \delta, T_0)$ commute donc aux changements de base, sur les objets et sur les morphismes.
\end{enonce}

\begin{proof}
L'application $c \mapsto c_S$ est bien définie : $(1 \otimes rx) \otimes (1 \otimes y) = r\,(1 \otimes x) \otimes (1 \otimes y)$, le scalaire $r$ agissant sur $L_S \otimes_S L_S$ par son image dans $S$. Par récurrence sur les tenseurs, elle commute à $\varphi \otimes \varphi$ : $((\varphi \otimes \varphi)\,c)_S = (\varphi_S \otimes \varphi_S)(c_S)$. (1) Par linéarité, $(b \otimes b - 4c)_S = b_S \otimes b_S - 4c_S$ ; si $\tau' - \tau = 2a$, alors $\tau'_S - \tau_S = 2a_S$, et $\tau \otimes \tau - \delta = 4k$ donne $\tau_S \otimes \tau_S - \delta_S = 4k_S$. (2) $L'_S$ est inversible sur $S$ (mathlib), et l'on applique le critère en coordonnées du théorème précédent sur $S$ : $\varphi_S(b_S) = (\varphi b)_S = b'_S + 2t_S$ et $(\varphi_S \otimes \varphi_S)(c_S) = ((\varphi \otimes \varphi)c)_S = c'_S + b'_S \otimes t_S + t_S \otimes t_S$. Pour un morphisme de triplets, $(\varphi_S \otimes \varphi_S)(\delta_S) = ((\varphi \otimes \varphi)\delta)_S = \delta'_S$, et $\varphi(\tau) - \tau' = 2a$ donne $\varphi_S(\tau_S) - \tau'_S = 2a_S$ (\texttt{discL\_baseChange}, \texttt{tripletCond\_baseChange}, \texttt{isCoverHom\_baseChange}, \texttt{tripletHom\_baseChange}).
\end{proof}

\noindent\emph{La reconstruction des pages 49 à 52.} Dans le cas libre, $A = A(b, c)$, $\delta = b^2 - 4c$, et $\mathrm{Tr}$, $N$ sont la trace et la norme de $A$ sur $R$ (celles de mathlib, \texttt{Algebra.\allowbreak{}trace} et \texttt{Algebra.\allowbreak{}norm}). Pour $y = a + eU \in A$, on pose $\beta = \mathrm{Tr}(y)$ et $\gamma = e$, de sorte que $y = (\beta + \gamma z)/2$ avec $z = 2U + b$, $z^2 = \delta$ (\texttt{recon}) ; pour $x \in E = \check A$, on pose $\lambda = \psi(x) = x(1)$ et $\zeta = (2x - \lambda\,\mathrm{Tr})(U) = 2x(U) + \lambda b$, la coordonnée de $2x - \psi(x)T \in L$ (\texttt{eCoord}). La fonction de la page~45, dans le scindage $x_0 = (1, 0)$, est $Q(x) = x(U)^2 + b\,x(1)x(U) + c\,x(1)^2$, c'est-à-dire $Q(x_0 + u) = u^2 + bu + c$ (\texttt{qE}), et $\varphi_N(y) = \mathrm{Tr}(y)\,\mathrm{Tr} - \mathrm{Tr}(y\,\cdot)$ est la forme polaire de la norme (\texttt{phiN}).

\noindent\emph{L'idée.} Avec $z = 2U + b$, de carré $\delta$, tout élément s'écrit $y = (\beta + \gamma z)/2$, comme les entiers d'un corps quadratique s'écrivent $(\beta + \gamma\sqrt\delta)/2$. Le produit, la norme et l'accouplement se calculent alors comme avec une racine carrée de $\delta$, les formules étant écrites multipliées par $2$ ou $4$ pour ne rien diviser ; la congruence $\beta \equiv \gamma b$ modulo~$2$ garantit que les moitiés existent.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 46 et 49 à 52, reconstruction de $E$, $A$, de la trace, de la norme et du produit\pisteresolue{84-two-regular-triplet-classification}]
Soit $R$ un anneau commutatif et $b, c \in R$.
\begin{enumerate}
\item $\mathrm{Tr}(a + eU) = 2a - eb$ et $N(a + eU) = a^2 - abe + ce^2$.
\item (Page~49) Sur tout $R$, les couples $(\beta, \gamma)$ des éléments de $A$ sont ceux qui vérifient $\beta \equiv \gamma b$ modulo~$2$, et les couples $(\lambda, \zeta)$ des éléments de $E$ ceux qui vérifient $\zeta \equiv \lambda b$ modulo~$2$ ; $b$ est un relèvement de $T_0$. Si $2$ est régulier, $y \mapsto (\beta, \gamma)$ et $x \mapsto (\lambda, \zeta)$ sont injectives.
\item (Pages~50 et~51) L'unité a pour couple $(2, 0)$, et, sans division,
\[ 2\beta(yy') = \beta\beta' + \gamma\gamma'\delta, \qquad 2\gamma(yy') = \beta\gamma' + \gamma\beta', \qquad 4N(y) = \beta^2 - \gamma^2\delta. \]
\item (Pages~50 et~52) $2\,x(y) = \lambda\beta + \gamma\zeta$, et $4Q(x) = \zeta^2 - \lambda^2\delta$.
\item (Pages~46 et~50) $\varphi_N(y)$ a pour couple $(\beta, -\gamma\delta)$, et $Q(\varphi_N(y)) = -N(y)\,\delta$.
\item (Pages~49 à~52, $L$ inversible) Soit $\tau \in L$ et $\delta \in L \otimes L$ avec $\tau \otimes \tau - \delta \in 4\,(L \otimes L)$, et $(\beta, \gamma)$, $(\beta', \gamma') \in R \times \check L$ avec $\beta \equiv \gamma(\tau)$ et $\beta' \equiv \gamma'(\tau)$ modulo~$2$. Alors $\beta^2 - \gamma^2\delta \in 4R$, $\beta\beta' + \gamma\gamma'\delta \in 2R$ et $\beta\gamma' + \beta'\gamma \in 2\check L$ ; si $2$ est régulier, des moitiés $\beta''$, $\gamma''$ de ces deux derniers vérifient encore $\beta'' \equiv \gamma''(\tau)$ modulo~$2$. Si $\zeta \in L$ et $\zeta \equiv \lambda\tau$ modulo $2L$, alors $\zeta \otimes \zeta - \lambda^2\delta \in 4\,(L \otimes L)$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
(1) Dans la base $(1, U)$, la multiplication par $y = a + eU$ envoie $1$ sur $a + eU$ et $U$ sur $-ec + (a - eb)U$, puisque $U^2 = -bU - c$ ; la trace et le déterminant de la matrice $\begin{pmatrix} a & -ec \\ e & a - eb \end{pmatrix}$ sont $2a - eb$ et $a^2 - abe + ce^2$ (\texttt{trace\_qalg}, \texttt{norm\_qalg}). (2) $\beta = 2a - eb = eb + 2(a - eb)$ ; inversement, si $\beta = \gamma b + 2s$, l'élément $(s + \gamma b) + \gamma U$ convient. Si $\beta = \gamma = 0$, alors $2a = 0$, donc $a = 0$ quand $2$ est régulier. Du côté de $E$, $\mathrm{Tr}(U) = -b$ donne $\zeta = 2x(U) + \lambda b$ ; la forme $\lambda\,1^\vee + s\,U^\vee$ a pour couple $(\lambda, \lambda b + 2s)$, et $x$ est connu par $x(1)$ et $x(U)$ (\texttt{recon\_range}, \texttt{recon\_injective}, \texttt{eCoord\_range}, \texttt{eCoord\_injective}). (3) à (5) Ce sont des identités entre polynômes en $a, e, a', e', b, c$ et $x(1), x(U)$, une fois écrits $yy' = (aa' - ee'c) + (ae' + a'e - ee'b)U$, $\varphi_N(y)(1) = 2a - eb$ et $\varphi_N(y)(U) = 2ec - ab$ (\texttt{recon\_one}, \texttt{recon\_mul}, \texttt{recon\_norm}, \texttt{coupling}, \texttt{four\_qE}, \texttt{phiN\_coords}). (6) On écrit $\beta = \gamma(\tau) + 2s$, $\beta' = \gamma'(\tau) + 2s'$, $\delta = \tau \otimes \tau - 4k$, et $\gamma\gamma'\delta$ pour $(\gamma \otimes \gamma')(\delta)$. Alors $\beta^2 - \gamma^2\delta = 4(\gamma(\tau)s + s^2 + \gamma^2k)$ et $\beta\beta' + \gamma\gamma'\delta = 2(\gamma(\tau)\gamma'(\tau) + s\gamma'(\tau) + s'\gamma(\tau) + 2ss' - 2\gamma\gamma'k)$. La symétrie de $\check L \otimes \check L$, à laquelle on applique $f \otimes g \mapsto g(\tau)f$, donne $\gamma'(\tau)\gamma = \gamma(\tau)\gamma'$, d'où $\beta\gamma' + \beta'\gamma = 2(\gamma(\tau)\gamma' + s\gamma' + s'\gamma)$. Évaluée en $\tau$, la seconde moitié donne $2\gamma''(\tau) = \beta\gamma'(\tau) + \beta'\gamma(\tau)$, et $2(\beta'' - \gamma''(\tau)) = 4(ss' - \gamma\gamma'k)$ ; on simplifie par~$2$. Enfin, si $\zeta = \lambda\tau + 2a$, la symétrie $a \otimes \tau = \tau \otimes a$ donne $\zeta \otimes \zeta - \lambda^2\delta = 4(\lambda^2k + \lambda\,\tau \otimes a + a \otimes a)$ (\texttt{div\_norm}, \texttt{div\_prod\_fst}, \texttt{div\_prod\_snd}, \texttt{div\_prod\_mem}, \texttt{div\_qform}).
\end{proof}

\begin{remarque}
Chaque division des pages~49 à~52 est donc légitime, comme la page le vérifie \q{à chaque étape}, et dans le cas libre la description de $A$ et de $E$ par les couples $(\beta, \gamma)$ et $(\lambda, \zeta)$ redonne l'algèbre, sa trace, sa norme et son produit. Le signe de $Q(\varphi_N(x)) = -N(x)\,\delta$, couvert page~46 et écrit $+$ page~52, est confirmé. Pour $L$ non trivial, seule la légitimité des divisions et la stabilité du produit sont démontrées ; que les couples $(\beta, \gamma)$ forment un anneau isomorphe à l'algèbre du revêtement ne l'est pas, faute de l'équivalence de la page~45.
\end{remarque}

\begin{enonce}[Pages 45 et 48, \emph{la forme globale}\pisteresolue{84-two-regular-triplet-classification}]\nonverifie
Sur un schéma ou un topos localement annelé où $2$ n'est pas diviseur de zéro, la catégorie fibrée des revêtements quadratiques est équivalente à celle des triplets $(L, P_1, Q)$ (page~45), donc à celle des triplets $(L, \delta, T_0)$, compatiblement aux changements de base.
\end{enonce}

\noindent Ne sont pas démontrés : l'équivalence de la page~45 entre algèbres quadratiques localement libres de rang~$2$ et triplets $(L, P_1, Q)$, quand $L$ n'est pas trivial (le cas libre est l'énoncé des pages~47 à~53 ci-dessus) ; elle demande que $\mathcal O \to A$ soit scindé et que $A/\mathcal O$ soit inversible, ce qui n'est pas formalisé ; le passage d'une base affine à un schéma, où $P_1$ n'a plus d'origine globale et les morphismes se recollent. La compatibilité aux changements de base entre bases affines est démontrée plus haut ; c'est le recollement qui manque pour en faire une équivalence de catégories fibrées sur un schéma.

\noindent\emph{La catégorie des extensions $\chi$-scindées.} On reprend les coordonnées ci-dessus, sur un anneau commutatif $R$ et pour $\chi \in R$. Un objet est un triplet $(M, L, b)$, $b : M \to L$ linéaire, c'est-à-dire l'extension scindée $0 \to L \to M \oplus L \to M \to 0$ munie du $\chi$-scindage $(\pi_b, \varpi_b)$ (\texttt{ChiExt}). Un morphisme $(M, L, b) \to (M', L', b')$ est un triplet $(f, \varphi, w)$, $f : M \to M'$, $\varphi : L \to L'$, $w : M \to L'$, avec $\varphi \circ b = b' \circ f + \chi w$ ; il représente l'application $F(\eta, \xi) = (f\eta, \varphi\xi + w\eta)$ de $M \oplus L$ dans $M' \oplus L'$. Le composé de $(f, \varphi, w)$ puis $(g, \psi, v)$ est $(gf, \psi\varphi, \psi w + vf)$. Le produit est $(M_1 \otimes M_2, L_1 \otimes L_2, b_1 \otimes b_2)$ (page~78), celui de deux morphismes est $(f_1 \otimes f_2, \varphi_1 \otimes \varphi_2, w)$ avec $w = b'_1f_1 \otimes w_2 + w_1 \otimes b'_2f_2 + \chi\, w_1 \otimes w_2$, la donnée $u$ de la page~129 ; l'unité est $(R, R, \mathrm{id})$, $\pi(u, \lambda) = \lambda + \chi u$. Les contraintes d'associativité, d'unité et de commutativité sont celles du produit tensoriel sur $M$ et sur $L$, avec $w = 0$.

\noindent\emph{L'idée.} Un morphisme d'extensions scindées est déterminé par $f$, $\varphi$ et un terme correctif $w$, et respecter les $\chi$-scindages revient à demander que $\varphi b$ et $b'f$ diffèrent d'un multiple de $\chi$, porté par $w$. La structure monoïdale est celle du produit tensoriel sur $M$ et sur $L$, le terme $w$ se calculant par bilinéarité ; l'objet $(R, L, b)$ a un inverse quand $L$ est inversible et que $b$ engendre $L$ modulo~$\chi$, car on trouve alors une forme $\beta$ avec $\beta(b) \equiv 1$ modulo~$\chi$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 65 à 79, produit des extensions $\chi$-scindées, base affine\piste{84-chi-trivialised-extension-product}]
Soit $R$ un anneau commutatif et $\chi \in R$.
\begin{enumerate}
\item Une application linéaire $F : M \oplus L \to M' \oplus L'$ qui induit $f$ sur $M$ et $\varphi$ sur $L$ est de la forme $(\eta, \xi) \mapsto (f\eta, \varphi\xi + w\eta)$ ; elle respecte les $\chi$-rétractions, $\pi_{b'} F = \varphi\pi_b$, si et seulement si $\varphi b = b'f + \chi w$, et de même pour les $\chi$-sections, $F\varpi_b = \varpi_{b'}f$.
\item Les extensions scindées munies d'un $\chi$-scindage, avec ces morphismes et le produit $b_1 \otimes b_2$, forment une catégorie monoïdale symétrique.
\item Un morphisme $(f, \varphi, w)$ est un isomorphisme dès que $f$ et $\varphi$ en sont.
\item (Page~79) Soit $L$ un $R$-module et $b \in L$. L'objet $(R, L, b)$ est inversible pour le produit, c'est-à-dire $(R, L, b) * Y \simeq (R, R, \mathrm{id})$ pour un objet $Y$, si et seulement si $L$ est un module inversible et $b$ engendre $L$ modulo $\chi$, $L = Rb + \chi L$, c'est-à-dire si la section $T_0 = -b_0$ engendre $L_0 = L/\chi L$ sur $V(\chi)$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
(1) $F(0, \xi) = (0, \varphi\xi)$, et la première coordonnée de $F(\eta, 0)$ est $f\eta$ ; on pose $w\eta$ la seconde. Alors $\pi_{b'}F(\eta, \xi) = b'f\eta + \chi\varphi\xi + \chi w\eta$ et $\varphi\pi_b(\eta, \xi) = \varphi b\eta + \chi\varphi\xi$ ; de même $F\varpi_b(\eta) = (\chi f\eta, -\varphi b\eta + \chi w\eta)$ et $\varpi_{b'}(f\eta) = (\chi f\eta, -b'f\eta)$ (\texttt{eq\_extMap}, \texttt{extMap\_pi\_iff}, \texttt{extMap\_varpi\_iff}).

(2) Le composé est un morphisme : $\psi\varphi b = \psi(b'f + \chi w) = (b''g + \chi v)f + \chi\,\psi w = b''(gf) + \chi(\psi w + vf)$. Le produit de deux morphismes en est un : $(b_1 \otimes b_2)(\varphi_1 \otimes \varphi_2) = (b'_1f_1 + \chi w_1) \otimes (b'_2f_2 + \chi w_2)$, qu'on développe par bilinéarité de $\otimes$ sur les morphismes, ce qui donne $(b'_1 \otimes b'_2)(f_1 \otimes f_2) + \chi w$ : c'est le calcul de la page~129, sans division. Les axiomes portent sur trois composantes. Sur $M$ et sur $L$, ce sont ceux de la catégorie monoïdale symétrique des $R$-modules (\texttt{ModuleCat} de mathlib). Sur $w$, il reste deux identités. La fonctorialité du produit, $(p_1 \otimes p_2)(q_1 \otimes q_2) = p_1q_1 \otimes p_2q_2$, se ramène, après avoir remplacé $b'_i\varphi'_i$ par $f'_ib''_i + \chi w'_i$, à l'égalité de deux sommes de huit termes. La naturalité de l'associativité développe les deux membres en sept termes $(x_1 \otimes x_2) \otimes x_3$ et $x_1 \otimes (x_2 \otimes x_3)$, $x_i \in \{b'_if_i, w_i\}$, que l'associativité du produit tensoriel identifie. Toutes les autres identités, pentagone, triangle, hexagones, symétrie, n'ont que des $w$ nuls (\texttt{ChiExt.\allowbreak{}instMonoidalCategory}, \texttt{ChiExt.\allowbreak{}instSymmetricCategory}, avec \texttt{tensorHom\_comp\_tensorHom'} et \texttt{associator\_naturality'}).

(3) Si $f$ et $\varphi$ sont inversibles, $(f^{-1}, \varphi^{-1}, -f^{-1}w\varphi^{-1})$ est un morphisme, en composant $\varphi b = b'f + \chi w$ par $f^{-1}$ et $\varphi^{-1}$, et c'est l'inverse : les composantes $w$ des deux composés sont $w\varphi^{-1} - w\varphi^{-1} = 0$ et $-f^{-1}w + f^{-1}w = 0$ (\texttt{ChiExt.\allowbreak{}isIso\_of}).

(4) Nécessité. Soit $Y = (M', L', b')$ et $(f, \varphi, w)$ un isomorphisme $(R, L, b) * Y \to (R, R, \mathrm{id})$. Sa composante $\varphi : L \otimes L' \to R$ est un isomorphisme, donc $L$ est inversible (\texttt{Module.\allowbreak{}Invertible.\allowbreak{}left} de mathlib). Sa composante $f : R \otimes M' \to R$ est surjective : il existe $m'$ avec $f(1 \otimes m') = 1$. Posons $y = b'(m')$ ; la relation $\varphi(b \otimes b') = f + \chi w$, évaluée en $1 \otimes m'$, donne $\varphi(b \otimes y) = 1 + \chi c$. Pour $x \in L$, la symétrie $x \otimes b = b \otimes x$ de $L \otimes L$ (\texttt{Module.\allowbreak{}Invertible.\allowbreak{}tmul\_comm}), à laquelle on applique $u \otimes v \otimes y \mapsto \varphi(v \otimes y)\,u$, donne $(1 + \chi c)\,x = \varphi(x \otimes y)\,b$, donc $x = \varphi(x \otimes y)\,b + \chi(-cx) \in Rb + \chi L$. Suffisance. Écrivons $1 = \sum \gamma_i(x_i)$ avec $\gamma_i \in L^\vee$, ce que permet l'inversibilité de $L$, et $x_i = r_ib + \chi y_i$. Alors $\beta = \sum r_i\gamma_i$ vérifie $\beta(b) = 1 - \chi\sum\gamma_i(y_i) = 1 + \chi c$. (Lean le dit sans choisir de somme : l'idéal $\beta(b)$, $\beta \in L^\vee$, plus $\chi R$, contient l'image de l'accouplement $L^\vee \otimes L \to R$, qui est $R$.) Soit $Y = (R, L^\vee, 1 \mapsto \beta)$. Le morphisme $(R \otimes R \simeq R,\ L \otimes L^\vee \simeq R,\ c \cdot (R \otimes R \simeq R))$ vérifie la relation, puisque $(rb) \otimes (s\beta) \mapsto rs\,\beta(b) = rs + \chi\,c\,rs$, et c'est un isomorphisme par~(3). Enfin $L = Rb + \chi L$ équivaut à ce que la classe de $b$ engendre $L/\chi L$ (\texttt{ChiExt.\allowbreak{}invertible\_iff\_generates}, \texttt{generates\_iff\_span}, \texttt{ChiExt.\allowbreak{}invertible\_iff\_span}).
\end{proof}

\begin{remarque}
La note marginale de la page~79 dit \q{$L$ inversible et $T_0$ base de $L_0$} ; la preuve ci-dessus montre que l'inversibilité de $L$ est nécessaire, et qu'avec elle il suffit que $b$ engendre $L$ modulo~$\chi$ : on n'a pas à localiser, ni à rendre $b$ unitaire hors de $V(\chi)$ comme le fait la lecture. L'inverse est $(R, L^\vee, \beta)$ pour toute forme $\beta$ avec $\beta(b) \equiv 1$ modulo $\chi$ ; pour $L = R$, c'est la classe de $g$ avec $bg \equiv 1$ de l'énoncé précédent. Rien n'est divisé par $\chi$ ni par $2$, et $\chi$ peut être nul : pour $\chi = 0$, l'objet est inversible si et seulement si $b$ est une base de $L$. Le critère n'utilise que les objets dont le quotient est $R$, qui sont tous scindés sur une base affine.
\end{remarque}

\noindent\emph{Le produit intrinsèque, sur une base affine.} Une extension $\chi$-trivialisée de $\mathcal O$ par $L$ est la donnée de $\iota : L \to E$, $\psi : E \to R$ et $\pi : E \to L$ linéaires avec $\psi\iota = 0$ et $\pi\iota = \chi$ (\texttt{ChiTriv}) ; rien n'est scindé, et l'exactitude n'est supposée que là où elle sert. Pour deux d'entre elles, on pose $K = (L_1 \otimes E_2) \oplus (E_1 \otimes L_2)$, d'image $E_1 \otimes_0 E_2$ dans $E_1 \otimes E_2$ par $j = (\iota_1 \otimes \mathrm{id}, \mathrm{id} \otimes \iota_2)$, et $\mu = (\mathrm{id} \otimes \pi_2, \pi_1 \otimes \mathrm{id}) : K \to L_1 \otimes L_2$ (page~68). Le produit est le quotient
\[ E_1 * E_2 = \bigl((E_1 \otimes E_2) \oplus (L_1 \otimes L_2)\bigr) / \{(j(k), -\mu(k))\}, \]
où $x_1 * x_2$ est la classe de $(x_1 \otimes x_2, 0)$ (\texttt{Amal}, \texttt{starA}, \texttt{incl}).

\noindent\emph{L'idée.} Le produit recolle $E_1 \otimes E_2$ et $L_1 \otimes L_2$ en identifiant $\iota_1(u_1) \otimes x_2$ à $u_1 \otimes \pi_2(x_2)$, et de même de l'autre côté : c'est la règle de calcul des pages~72 à~74, imposée sans choisir de scindage. Sur une base affine, toute extension de $R$ par $L$ est scindée, et dans un scindage la somme amalgamée redevient $R \times (L_1 \otimes L_2)$, de rétraction donnée par $b_1 \otimes b_2$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 68 à 76, le produit par somme amalgamée, base affine\piste{84-chi-trivialised-extension-product}]
Soit $R$ un anneau commutatif et $\chi \in R$.
\begin{enumerate}
\item $E_1 * E_2$ est la somme amalgamée de $E_1 \otimes E_2$ et de $L_1 \otimes L_2$ le long de $K$, dans la catégorie des $R$-modules. Elle porte, sans division et sans scindage, $\psi(x_1 * x_2) = \psi_1(x_1)\psi_2(x_2)$, l'application $L_1 \otimes L_2 \to E_1 * E_2$ et la $\chi$-rétraction $\pi(x_1 * x_2) = \pi_1(x_1) \otimes \pi_2(x_2)$, $\pi = \chi$ sur $L_1 \otimes L_2$ (page~70) : c'est une extension $\chi$-trivialisée.
\item (Pages~72 à~74) $u_1 * x_2 = u_1 \otimes \pi_2(x_2)$, $x_1 * u_2 = \pi_1(x_1) \otimes u_2$, et $(x_1 + u_1) * (x_2 + u_2) = x_1 * x_2 + u_1 \otimes \pi_2(x_2) + \pi_1(x_1) \otimes u_2 + \chi\,u_1 \otimes u_2$.
\item Toute suite exacte $0 \to L \to E \to R \to 0$ est scindée. Pour des scindages $x_1$, $x_2$, de rétractions $p_1$, $p_2$, on a $E_1 * E_2 \simeq R \times (L_1 \otimes L_2)$, avec $\psi$ la première projection, $L_1 \otimes L_2$ le second facteur et $\pi(\lambda, u) = \lambda\, b_1 \otimes b_2 + \chi u$, $b_i = \pi_i(x_i)$. En particulier $0 \to L_1 \otimes L_2 \to E_1 * E_2 \to R \to 0$ est exacte, scindée par $x_1 * x_2$, et $b = b_1 \otimes b_2$ (page~78) : c'est le produit $(\mathcal O, L_1, b_1) \otimes (\mathcal O, L_2, b_2)$ de la catégorie des extensions $\chi$-scindées ci-dessus.
\item (Pages~75 et~76) Soit $N$ un $R$-module, $f : P_1 \times P_2 \to N$, où $P_i = \psi_i^{-1}(1)$, et $\alpha : L_1 \otimes L_2 \to N$ linéaire, avec
\[ \begin{gathered} f(x_1 + u_1, x_2) = f(x_1, x_2) + \alpha(u_1 \otimes \pi_2(x_2)), \\ f(x_1, x_2 + u_2) = f(x_1, x_2) + \alpha(\pi_1(x_1) \otimes u_2). \end{gathered} \]
Si les extensions sont exactes, il existe une unique application linéaire $g : E_1 * E_2 \to N$ avec $g(x_1 * x_2) = f(x_1, x_2)$ sur $P_1 \times P_2$ et $g = \alpha$ sur $L_1 \otimes L_2$. Réciproquement, toute application linéaire $g$ définit ainsi un tel couple $(f, \alpha)$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
(1) Une application linéaire hors du quotient est un couple $(g, h)$ avec $g \circ j = h \circ \mu$ ; c'est la propriété universelle de la somme amalgamée, et le cocône correspondant est colimite dans \texttt{ModuleCat} (\texttt{isPushout}). Le couple $(\psi_1 \otimes \psi_2, 0)$ convient, puisque $\psi_i\iota_i = 0$ ; le couple $(\pi_1 \otimes \pi_2, \chi)$ aussi, puisque $\pi_1\iota_1(u_1) \otimes \pi_2(x_2) = \chi\,u_1 \otimes \pi_2(x_2) = \chi\,\mu(u_1 \otimes x_2)$, et de même de l'autre côté. (2) C'est la relation $(j(k), -\mu(k)) = 0$ pour $k = u_1 \otimes x_2$ et $k = x_1 \otimes u_2$, puis la bilinéarité. (3) Si $\psi(x_0) = 1$, l'endomorphisme $e \mapsto e - \psi(e)x_0$ est à valeurs dans $\ker\psi = \iota(L)$, et l'on en tire la rétraction $p$ (\texttt{ChiTriv.\allowbreak{}splittingOf}) ; alors $e = \iota p(e) + \psi(e)x_0$ et $\pi = \chi p + \psi\, b$. L'application $e_1 \otimes e_2 \mapsto (\psi_1(e_1)\psi_2(e_2),\ p_1(e_1) \otimes \pi_2(e_2) + \psi_1(e_1)\, b_1 \otimes p_2(e_2))$, avec l'identité sur $L_1 \otimes L_2$, passe au quotient : sur $e_1 \otimes \iota_2 u_2$, la seconde coordonnée vaut $(\chi p_1(e_1) + \psi_1(e_1) b_1) \otimes u_2 = \pi_1(e_1) \otimes u_2$. Son inverse est $(\lambda, u) \mapsto \lambda\,x_1 * x_2 + u$ : par~(2), $e_1 * e_2 = \psi_1(e_1)\psi_2(e_2)\,x_1 * x_2 + p_1(e_1) \otimes \pi_2(e_2) + \psi_1(e_1)\, b_1 \otimes p_2(e_2)$. On lit $\psi$, $\iota$ et $\pi$ dans ces coordonnées ; l'identification avec le produit de la catégorie précédente est $R \otimes R \simeq R$ sur $M$ et l'identité sur $L_1 \otimes L_2$ (\texttt{splitEquiv}, \texttt{split\_coords}, \texttt{prod\_exact}, \texttt{prodSplitting\_b}, \texttt{ChiExt.\allowbreak{}ofSectionTensorIso}). (4) Existence : $g(\lambda, u) = \lambda f(x_1, x_2) + \alpha(u)$ dans les coordonnées de~(3) ; pour $y_i = x_i + \iota_i p_i(y_i)$ dans $P_i$, les deux relations donnent $f(y_1, y_2) = f(x_1, x_2) + \alpha(b_1 \otimes p_2(y_2)) + \alpha(p_1(y_1) \otimes \pi_2(y_2))$, qui est $g(y_1 * y_2)$. Unicité : par la formule de~(3) pour $e_1 * e_2$, $g$ est connu par $g(x_1 * x_2) = f(x_1, x_2)$ et par $\alpha$. La réciproque est~(2) (\texttt{biaffine\_universal}, \texttt{biaffine\_of\_linear}).
\end{proof}

\begin{remarque}
La construction de la page~68 est démontrée telle quelle, sans division et sans choisir de scindage, pour $\chi$ quelconque, nul ou diviseur de zéro ; sur une base affine, toute extension de $\mathcal O$ est scindée, et le produit intrinsèque y coïncide avec le produit en coordonnées $b_1 \otimes b_2$, ce qui transporte au produit intrinsèque la structure de catégorie monoïdale symétrique démontrée plus haut. La remarque de la page~76, que la donnée de $\alpha$ n'est pas superflue, se retrouve dans l'énoncé : $g$ est déterminé par $f$ et $\alpha$ ensemble, $\mu$ n'étant pas surjectif en général. La variante de la page où l'on exige aussi $\pi_\Pi(f(x_1, x_2)) = \pi_1(x_1) \otimes \pi_2(x_2)$ n'est pas formalisée.
\end{remarque}

\begin{enonce}[Pages 65 à 79, \emph{le produit intrinsèque}\piste{84-chi-trivialised-extension-product}]\nonverifie
Soit $\chi \in \Gamma(\mathcal O)$ sur un schéma ou un topos annelé quelconque. Les extensions $0 \to L \to E \to M \to 0$, non nécessairement scindées, munies d'un $\chi$-scindage, forment une catégorie monoïdale symétrique pour le produit $E_1 * E_2$ construit par somme amalgamée de $E_1 \otimes E_2$ et $L_1 \otimes L_2$ le long de $E_1 \otimes_0 E_2$, sans division ; dans le cas scindé, il redonne $b = b_1 \otimes b_2$.
\end{enonce}

\noindent Ne sont pas démontrés : la fonctorialité et les contraintes du produit par somme amalgamée écrites intrinsèquement, sans passer par les coordonnées ; les extensions d'un quotient $M$ quelconque ; le passage d'une base affine à un schéma, où les extensions de $\mathcal O$ par $L$ ne sont plus scindées globalement et où les coordonnées se recollent par la relation de cocycle de la page~131. La construction par somme amalgamée, son identification avec le produit en coordonnées et la propriété universelle des applications bi-affines sont démontrées sur une base affine (théorème ci-dessus).

\rubrique{Non démontré ici} L'équivalence de catégories fibrées du théorème de la page~48 sur une base non affine et le lien de la page~45 entre algèbres et triplets $(L, P_1, Q)$ pour $L$ non trivial (le cas $L$ inversible sur une base affine, les changements de base et la reconstruction des pages~49 à~52 sont démontrés plus haut), la construction intrinsèque du produit $X_1 * X_2$ et des extensions $\chi$-scindées sur une base non affine (sur une base affine, la somme amalgamée des pages~68 à~70 et la propriété universelle des pages~75 et~76 sont démontrées plus haut), la construction du produit tiré comme produit fibré et l'opérateur $F_{11}$ (pages~141 à~169), l'unicité de la forme quadratique du théorème de la page~89, la formulation ponctuelle de la proposition de la page~85 et du corollaire de la page~86, l'énoncé du corollaire pour $\underline{\mathrm{Hom}}(-, M)$, le passage des coinvariants aux invariants par dualité, la trace et la norme de $A_1 \otimes A_2$ sur $A$ (pages~104 et~105), la quatrième partie du dossier et le reste de la troisième.
\section[Cote 160 : le déterminant de Moore et les coefficients de Dickson]{Cote 160 : le déterminant de Moore et les coefficients de Dickson\protect\verifie{RingTheory/Folder160}}\label{sec:160}

\rubrique{Le feuillet} La cote 160, \emph{Schémas [en] groupes : notes manuscrites (s.d.)}, est rangée dans le groupe \q{Dérivateurs} que l'inventaire date de 1990-[1991] ; ses vingt-deux pages traitent des sous-groupes finis de $\mathbb G_a$ en caractéristique $p$. Aux pages~7 à~9, le déterminant de Moore $\Delta_n(\xi) = \det(\xi_j^{p^i})$ donne par la règle de Cramer les coefficients $A_i$ de la relation $\xi_k^{p^n} + A_{n-1}\xi_k^{p^{n-1}} + \dots + A_0 \xi_k = 0$, et la page~9 affirme sans raison que $\Delta_n$ divise les numérateurs (\lot{160}{1}{9}). Les pages~14 et~15 transposent la construction à un faisceau $E$ localement libre de rang~$n$ muni de $u : E^{(p)} \simeq E$ : $\Delta_n^E$ est homogène de degré $\frac{p^n-1}{p-1}$, les $A_i^E$, définis hors du diviseur des zéros de $\Delta_n^E$, s'étendent à $V(E)$ tout entier, et $A_0^E = \pm(\Delta_n^E)^{p-1}$ (\lot{160}{1}{14}). On traite ici le cas où $E$ est trivialisé et $u$ l'identité.

\rubrique{Énoncés} \emph{L'idée.} Les $A_i$ sont les coefficients du polynôme $\prod_{\lambda \in \mathbf F_p^n}(T - \lambda \cdot X)$, dont chaque $X_k$ est racine, d'où la relation. Écrite pour $k = 1, \dots, n$, elle est un système linéaire en les $A_i$ dont la matrice est celle de Moore : si $\Delta_n(\xi)$ est inversible, la règle de Cramer fixe les coefficients. Pour l'homogénéité, la ligne $i$ de la matrice de Moore se multiplie par $c^{p^i}$, et $1 + p + \dots + p^{n-1} = (p^n - 1)/(p - 1)$.

\begin{encadre}
\begin{theoreme}[D'après les pages 9, 14 et 15, $E$ trivialisé\piste{160-relative-moore-determinant}]
Soit $p$ premier. Sur tout anneau commutatif, $\Delta_n(c\xi) = c^{(p^n-1)/(p-1)}\Delta_n(\xi)$. Il existe des polynômes $A_0, \dots, A_{n-1} \in \mathbf F_p[X_1, \dots, X_n]$ tels que, pour toute $\mathbf F_p$-algèbre $S$ et tout $\xi \in S^n$, $\xi_k^{p^n} + \sum_i A_i(\xi)\, \xi_k^{p^i} = 0$ pour tout $k$ ; si $\Delta_n(\xi)$ est inversible, les $A_i(\xi)$ sont les seuls coefficients de cette relation. Enfin $A_0 = (-1)^n \Delta_n^{p-1}$.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient : voir \texttt{moore\_smul'}, \texttt{dickson\_relation\_eval}, \texttt{dickson\_unique} et \texttt{A\_zero\_eval} dans \href{\leanblob/RingTheory/Folder160.lean}{\texttt{Folder160.\allowbreak{}lean}}, avec le signe $(-1)^n$ que page et lecture laissent en $\pm$.

\begin{remarque}
Les $A_i$ sont les coefficients de $\prod_{\lambda \in \mathbf F_p^n}(T - \lambda \cdot X)$, et $\Delta_{n+1}(T, X_1, \dots, X_n) = (-1)^n \Delta_n \prod_\lambda (T - \lambda \cdot X)$ : les $p^n$ formes $\lambda \cdot X$ sont des racines distinctes d'un polynôme de degré $p^n$ en $T$ dont le coefficient dominant $\pm\Delta_n$ est non nul (par récurrence sur $n$). La factorisation de la page~7 et sa constante $c$ ne servent pas.
\end{remarque}

\noindent\emph{Le signe du corollaire de la page~13.} Pour un sous-groupe étale $M = \operatorname{Ker} f_a$ de $\mathbb G_a$ de rang $p^n$, $f_a = x^{p^n} + a_{n-1}x^{p^{n-1}} + \dots + a_0 x$, la page~13 affirme que les trivialisations de $\Lambda^n_{\mathbf F_p} M$ correspondent bijectivement aux racines $(p-1)$-ièmes de $a_0$ (\lot{160}{1}{13}). Le signe laissé en $\pm$ à la page~9 compte ici ; le corollaire~1 de cette page y est lu \q{$A_0 = \pm\Delta_n^{p-1}(-1)^n$}, le $\pm$ devant le facteur $(-1)^n$ (lecture de la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur). Sur un corps, une base $e = (e_1, \dots, e_n)$ de $M$ donne la trivialisation $e_1 \wedge \dots \wedge e_n$, et $\Delta_n(e)$ en est la valeur ; le théorème précédent donne $a_0 = A_0(e) = (-1)^n \Delta_n(e)^{p-1}$.

\noindent\emph{L'idée.} Le théorème précédent donne $a_0 = (-1)^n \Delta_n(e)^{p-1}$ : les valeurs de $\Delta_n$ sont des racines $(p-1)$-ièmes de $(-1)^n a_0$, non de $a_0$. Pour $p$ et $n$ impairs, le signe compte, car $-1$ n'est pas une puissance $(p-1)$-ième dans $\mathbf F_p$.

\begin{encadre}
\begin{contrexemple}[Énoncé de l'édition, page 13]
Sur $\mathbf F_3$, avec $n = 1$ et $M = \mathbf F_3 = \operatorname{Ker}(x^3 - x)$, on a $a_0 = -1$, qui n'a pas de racine carrée dans $\mathbf F_3$, alors que $\Lambda^1 M = M$ a deux trivialisations, ses deux éléments non nuls. Le corollaire est faux dès que $p$ et $n$ sont impairs.
\end{contrexemple}
\end{encadre}

\noindent En effet $A_0(1) = (-1)^1 \cdot 1^2 = -1$, et les carrés de $\mathbf F_3$ sont $0$ et $1$. En général, si $y^{p-1} = a_0$, alors $(y/\Delta_n)^{p-1} = (-1)^n$, et $-1$ n'est pas une puissance $(p-1)$-ième dans $\mathbf F_p$ pour $p$ impair.

\noindent\emph{L'idée.} Les coefficients de $g$ sont fixés par Frobenius ; changer de base multiplie donc la matrice de Moore par la transposée de $g$, et $\Delta_n$ par $\det g$. Deux racines $(p-1)$-ièmes de $(-1)^n a_0$ diffèrent d'un élément de $\mathbf F_p^\times$, que réalise le déterminant d'une matrice diagonale.

\begin{encadre}
\begin{enonce}[Énoncé de l'édition, forme corrigée sur un corps]
Soient $K$ un corps de caractéristique $p$, $n \geq 1$ et $e \in K^n$ avec $\Delta_n(e) \neq 0$. Pour une matrice $g$ à coefficients dans $\mathbf F_p$, notons $g \cdot e$ la famille $\bigl(\sum_k g_{jk} e_k\bigr)_j$. Alors $\Delta_n(g \cdot e) = \det(g)\,\Delta_n(e)$ ; $\Delta_n(e)$ est une racine $(p-1)$-ième de $(-1)^n a_0$, où $a_0 = A_0(e)$ ; toute racine $(p-1)$-ième de $(-1)^n a_0$ est de la forme $\Delta_n(g \cdot e)$ avec $g \in \mathrm{GL}_n(\mathbf F_p)$ ; et $\Delta_n(g \cdot e) = \Delta_n(h \cdot e)$ si et seulement si $\det g = \det h$. Les trivialisations correspondent donc aux racines $(p-1)$-ièmes de $(-1)^n a_0$, les fibres étant les orbites de $\mathrm{SL}_n(\mathbf F_p)$.
\end{enonce}
\end{encadre}

\begin{proof}
Les coefficients de $g$ sont fixes par Frobenius, donc $\bigl(\sum_k g_{jk} e_k\bigr)^{p^i} = \sum_k g_{jk} e_k^{p^i}$ : la matrice de Moore de $g \cdot e$ est celle de $e$ multipliée par la transposée de $g$, et les déterminants se multiplient. La deuxième assertion est le théorème précédent, puisque $(-1)^n A_0(e) = \Delta_n(e)^{p-1}$. Soit $y$ avec $y^{p-1} = \Delta_n(e)^{p-1}$ ; alors $y \neq 0$, et $c = y/\Delta_n(e)$ vérifie $c^{p-1} = 1$, donc $c^p = c$. Les solutions de $c^p = c$ dans $K$ sont les $p$ éléments de $\mathbf F_p$, puisqu'un polynôme de degré $p$ a au plus $p$ racines : $c \in \mathbf F_p^\times$, et la matrice diagonale $g = \mathrm{diag}(c, 1, \dots, 1)$ donne $\Delta_n(g \cdot e) = c\,\Delta_n(e) = y$. La dernière assertion vient de la première, $\Delta_n(e)$ étant non nul et $\mathbf F_p \to K$ injectif.
\end{proof}

\begin{lemme}[Changement de base]
Soient $K$ un corps de caractéristique $p$ et $e, f \in K^n$ deux familles $\mathbf F_p$-libres engendrant le même sous-$\mathbf F_p$-espace $M \subset K$. Il existe $g \in \mathrm{GL}_n(\mathbf F_p)$ tel que $f = g \cdot e$, et alors $\Delta_n(f) = \det(g)\,\Delta_n(e)$.
\end{lemme}

\begin{proof}
Les familles $e$ et $f$ sont deux bases de $M$ ; la matrice de passage $P$, de colonnes les coordonnées des $f_j$ dans la base $e$, est inversible, et $f_j = \sum_k P_{kj} e_k$, soit $f = {}^t\!P \cdot e$ avec $\det {}^t\!P = \det P$ inversible. La formule pour $\Delta_n$ est alors la première assertion de l'énoncé précédent. Voir \texttt{exists\_act\_eq\_of\_span\_eq} et \texttt{moore\_eq\_of\_span\_eq}, qui s'appuient sur \texttt{Basis.\allowbreak{}toMatrix}, \texttt{Basis.\allowbreak{}invertibleToMatrix} et \texttt{Basis.\allowbreak{}sum\_toMatrix\_smul\_self} de Mathlib.
\end{proof}

\noindent Les valeurs $\Delta_n(f)$, pour $f$ parcourant les bases de $M$, sont donc exactement les $\Delta_n(g \cdot e)$ pour une base fixée $e$ : avec l'énoncé précédent, elles forment l'ensemble des racines $(p-1)$-ièmes de $(-1)^n a_0$, et deux bases ont même valeur si et seulement si elles diffèrent d'un élément de $\mathrm{SL}_n(\mathbf F_p)$.

\noindent\emph{Le théorème de Dickson.} Les pages~9 à~12 en tirent les invariants de $\Gamma_n = \mathrm{GL}_n(\mathbf F_p)$ et de $S\Gamma_n = \mathrm{SL}_n(\mathbf F_p)$, opérant sur $\mathbf F_p[X_1, \dots, X_n]$ par $X_j \mapsto \sum_k g_{jk} X_k$ (\lot{160}{1}{9}).

\noindent\emph{L'idée.} Le groupe $\mathrm{GL}_n(\mathbf F_p)$ permute les formes $\lambda \cdot X$, racines du polynôme dont les $A_i$ sont les coefficients, et $\mathbf F_p(X)$ est le corps de décomposition de ce polynôme sur $\mathbf F_p(A)$. Tout automorphisme de $\mathbf F_p(X)$ au-dessus de $\mathbf F_p(A)$ agit par une matrice inversible ; un invariant est donc dans $\mathbf F_p(A)$, et, entier sur l'algèbre de polynômes $\mathbf F_p[A]$, il est dans $\mathbf F_p[A]$.

\begin{encadre}
\begin{theoreme}[Dickson, pages 9 à 12\piste{160-relative-moore-determinant}]
Soit $p$ premier. Un polynôme $f \in \mathbf F_p[X_1, \dots, X_n]$ est invariant par $\mathrm{GL}_n(\mathbf F_p)$ si et seulement s'il appartient à la sous-algèbre engendrée par $A_0, \dots, A_{n-1}$, et ceux-ci sont algébriquement indépendants : $\mathbf F_p[X_1, \dots, X_n]^{\mathrm{GL}_n(\mathbf F_p)} = \mathbf F_p[A_0, \dots, A_{n-1}]$ est une algèbre de polynômes. De même $\mathbf F_p[X_1, \dots, X_n]^{\mathrm{SL}_n(\mathbf F_p)} = \mathbf F_p[\Delta_n, A_1, \dots, A_{n-1}]$, algèbre de polynômes en $\Delta_n, A_1, \dots, A_{n-1}$.
\end{theoreme}
\end{encadre}

\begin{proof}[Esquisse]
La démonstration vérifiée est la démonstration galoisienne, non celle de la page, qui passe par le Main Theorem de Zariski. Les $A_i$ sont invariants : $g$ permute les formes $\lambda \cdot X$, donc fixe $\prod_\lambda (T - \lambda \cdot X)$ ; et $\Delta_n(g \cdot X) = \det(g)\,\Delta_n(X)$. Chaque $X_k$ est racine du polynôme unitaire $\prod_\lambda (T - \lambda \cdot X)$, à coefficients dans $\mathbf F_p[A]$ ; $\mathbf F_p[X]$ est donc entier sur $\mathbf F_p[A]$, et les $n$ éléments $A_i$, qui engendrent une algèbre sur laquelle une algèbre de degré de transcendance $n$ est algébrique, sont algébriquement indépendants ; de même pour $\Delta_n, A_1, \dots, A_{n-1}$, puisque $A_0 = (-1)^n \Delta_n^{p-1}$. Le corps $\mathbf F_p(X)$ est le corps de décomposition sur $\mathbf F_p(A)$ de ce polynôme, séparable puisque sa dérivée est la constante $A_0 \neq 0$ ; c'est une extension galoisienne. Un automorphisme $\sigma$ de $\mathbf F_p(X)$ au-dessus de $\mathbf F_p(A)$ envoie chaque $X_k$ sur une racine, soit une forme $\lambda_k \cdot X$ ; il agit donc comme la matrice $g$ de lignes $\lambda_k$, qui est inversible puisque $\sigma$ est injectif. Un invariant $f$ est fixé par tous les $\sigma$, donc appartient à $\mathbf F_p(A)$ ; entier sur $\mathbf F_p[A]$, algèbre de polynômes donc intégralement close, il appartient à $\mathbf F_p[A]$. Pour $\mathrm{SL}_n$, on prend le corps $\mathbf F_p(\Delta_n, A_1, \dots, A_{n-1})$ : un $\sigma$ qui le fixe fixe $\Delta_n$, donc $\det g = 1$. Voir \texttt{dickson\_theorem}, \texttt{dickson\_algebraicIndependent}, \texttt{dickson\_theorem\_SL} et \texttt{dicksonSL\_algebraicIndependent}, qui s'appuient sur \texttt{IsGalois.\allowbreak{}of\_separable\_splitting\_field}, \texttt{IsGalois.\allowbreak{}mem\_bot\_iff\_fixed} et le degré de transcendance de Mathlib.
\end{proof}

\noindent Le lemme de la page~11 sur $A_\alpha(X_1, \dots, X_{n-s}, 0, \dots, 0)$, les degrés $p^n - p^i$ des $A_i$ et la démonstration géométrique de la page (quasi-finitude, surjectivité par les sous-groupes de $\mathbb G_a$, Main Theorem de Zariski) ne sont pas formalisés.

\rubrique{Non démontré ici} La version relative pour $(E, u)$ non trivial et la trivialisation $(\Lambda^n \check E)^{\otimes(p-1)} \simeq \mathcal O_S$ par $\Lambda^n \check u$ ; la bijection $a \mapsto \operatorname{Ker} f_a$ des pages~2 à~6 ; la forme relative du corollaire de la page~13 sur une base $S$, et l'identification de $\Delta_n(e)$ à une trivialisation de $\Lambda^n_{\mathbf F_p} M$ au sens de la puissance extérieure.
\section[Cote 69 : les automorphismes du graphe des vingt-sept droites qui fixent un triangle]{Cote 69 : les automorphismes du graphe des vingt-sept droites qui fixent un triangle\protect\verifie{Geometry/Folder69}}\label{sec:69}

\rubrique{Le feuillet} La cote 69, \emph{Graphes cubiques : notes manuscrites (s.d.)}, cent dix-neuf pages, étudie le graphe $C$ des vingt-sept droites d'une surface cubique, deux droites étant liées quand elles se coupent, et son groupe d'automorphismes $W$, d'ordre $51\,840$. Aux pages~25 et~26, elle marque un triangle $t$ (trois droites deux à deux concourantes) et décrit $(C, t)$ par un ensemble $t$ à trois éléments, un plan $V$ sur $\mathbf F_2$ et un torseur sous une extension centrale $\widetilde\Psi$ d'ordre $32$, produit de Baer de trois copies de $Q_8$ (\lot{69}{2}{25}, \lot{69}{2}{26}). La page~25 donne le groupe $W'_t$ des automorphismes qui fixent $t$ point par point comme extension de $\mathfrak S_4$ par $\mathbf F_2^3$, et le corollaire de la page~26 en tire l'ordre du groupe $W_t$ des automorphismes de $(C, t)$.

\rubrique{Conventions} Les sommets sont $a_i$, $b_i$ ($0 \leq i \leq 5$) et $c_{ij}$ ($i < j$) ; $a_i$ et $b_j$ sont liés si $i \neq j$, $a_i$ et $b_i$ sont liés à $c_{jk}$ si $i \in \{j, k\}$, $c_{ij}$ et $c_{kl}$ sont liés si $\{i, j\} \cap \{k, l\} = \emptyset$, et il n'y a pas d'autre arête. C'est le modèle classique des vingt-sept droites ; chaque sommet a dix voisins. On prend $t = \{a_0, b_1, c_{01}\}$.

\rubrique{Énoncés} \emph{L'idée.} Un automorphisme du graphe est déterminé par les images de six sommets bien choisis, car ceux-ci séparent tous les autres. On compte donc les images possibles sommet après sommet, chacune parmi les sommets qui ont les mêmes incidences avec ceux déjà placés, et le triangle $t$ limite le premier choix à trois : $3 \cdot 2 \cdot 8 \cdot 4 \cdot 3 \cdot 2 = 1152$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 26]
Le groupe $W_t$ des automorphismes de $C$ qui conservent le triangle $t$ est d'ordre $32 \cdot 36 = 1152$.
\end{theoreme}
\end{encadre}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[line width=1.2pt, fill=blue!13] (90:1.6) -- (210:1.6) -- (330:1.6) -- cycle;
\node[font=\scriptsize] at (2.01,2.21) {$b_2$};
\node[font=\scriptsize] at (1.68,2.86) {$c_{02}$};
\draw (0.00,1.60) -- (1.72,2.13) -- (1.44,2.68) -- cycle;
\fill (1.72,2.13) circle (1.3pt);
\fill (1.44,2.68) circle (1.3pt);
\node[font=\scriptsize] at (1.08,3.40) {$b_3$};
\node[font=\scriptsize] at (0.40,3.66) {$c_{03}$};
\draw (0.00,1.60) -- (0.93,3.14) -- (0.34,3.37) -- cycle;
\fill (0.93,3.14) circle (1.3pt);
\fill (0.34,3.37) circle (1.3pt);
\node[font=\scriptsize] at (-0.40,3.66) {$b_4$};
\node[font=\scriptsize] at (-1.08,3.40) {$c_{04}$};
\draw (0.00,1.60) -- (-0.34,3.37) -- (-0.93,3.14) -- cycle;
\fill (-0.34,3.37) circle (1.3pt);
\fill (-0.93,3.14) circle (1.3pt);
\node[font=\scriptsize] at (-1.68,2.86) {$b_5$};
\node[font=\scriptsize] at (-2.01,2.21) {$c_{05}$};
\draw (0.00,1.60) -- (-1.44,2.68) -- (-1.72,2.13) -- cycle;
\fill (-1.44,2.68) circle (1.3pt);
\fill (-1.72,2.13) circle (1.3pt);
\fill (0.00,1.60) circle (2pt);
\node at (0.00,0.90) {$a_0$};
\node[font=\scriptsize] at (-2.92,0.63) {$a_2$};
\node[font=\scriptsize] at (-3.32,0.02) {$c_{12}$};
\draw (-1.39,-0.80) -- (-2.70,0.43) -- (-3.04,-0.10) -- cycle;
\fill (-2.70,0.43) circle (1.3pt);
\fill (-3.04,-0.10) circle (1.3pt);
\node[font=\scriptsize] at (-3.49,-0.76) {$a_3$};
\node[font=\scriptsize] at (-3.37,-1.48) {$c_{13}$};
\draw (-1.39,-0.80) -- (-3.19,-0.77) -- (-3.09,-1.39) -- cycle;
\fill (-3.19,-0.77) circle (1.3pt);
\fill (-3.09,-1.39) circle (1.3pt);
\node[font=\scriptsize] at (-2.97,-2.18) {$a_4$};
\node[font=\scriptsize] at (-2.40,-2.64) {$c_{14}$};
\draw (-1.39,-0.80) -- (-2.74,-1.98) -- (-2.26,-2.37) -- cycle;
\fill (-2.74,-1.98) circle (1.3pt);
\fill (-2.26,-2.37) circle (1.3pt);
\node[font=\scriptsize] at (-1.64,-2.88) {$a_5$};
\node[font=\scriptsize] at (-0.91,-2.85) {$c_{15}$};
\draw (-1.39,-0.80) -- (-1.61,-2.59) -- (-0.98,-2.55) -- cycle;
\fill (-1.61,-2.59) circle (1.3pt);
\fill (-0.98,-2.55) circle (1.3pt);
\fill (-1.39,-0.80) circle (2pt);
\node at (-0.78,-0.45) {$b_1$};
\node[font=\scriptsize] at (0.91,-2.85) {$a_1$};
\node[font=\scriptsize] at (1.64,-2.88) {$b_0$};
\draw (1.39,-0.80) -- (0.98,-2.55) -- (1.61,-2.59) -- cycle;
\fill (0.98,-2.55) circle (1.3pt);
\fill (1.61,-2.59) circle (1.3pt);
\node[font=\scriptsize] at (2.40,-2.64) {$c_{23}$};
\node[font=\scriptsize] at (2.97,-2.18) {$c_{45}$};
\draw (1.39,-0.80) -- (2.26,-2.37) -- (2.74,-1.98) -- cycle;
\fill (2.26,-2.37) circle (1.3pt);
\fill (2.74,-1.98) circle (1.3pt);
\node[font=\scriptsize] at (3.37,-1.48) {$c_{24}$};
\node[font=\scriptsize] at (3.49,-0.76) {$c_{35}$};
\draw (1.39,-0.80) -- (3.09,-1.39) -- (3.19,-0.77) -- cycle;
\fill (3.09,-1.39) circle (1.3pt);
\fill (3.19,-0.77) circle (1.3pt);
\node[font=\scriptsize] at (3.32,0.02) {$c_{25}$};
\node[font=\scriptsize] at (2.92,0.63) {$c_{34}$};
\draw (1.39,-0.80) -- (3.04,-0.10) -- (2.70,0.43) -- cycle;
\fill (3.04,-0.10) circle (1.3pt);
\fill (2.70,0.43) circle (1.3pt);
\fill (1.39,-0.80) circle (2pt);
\node at (0.78,-0.45) {$c_{01}$};
\end{tikzpicture}
\end{center}
{\small Les vingt-sept droites vues du triangle $t = \{a_0, b_1, c_{01}\}$, teinté. Chaque droite est dans cinq triangles, dont $t$ ; les quatre autres donnent huit droites par sommet, et $3 + 3 \cdot 8 = 27$. Seules les arêtes de ces treize triangles sont dessinées.\par}
\medskip

\noindent L'énoncé tient : voir \texttt{card\_Wt} et \texttt{card\_aut} dans \href{\leanblob/Geometry/Folder69.lean}{\texttt{Folder69.\allowbreak{}lean}}. Le sous-groupe $W'_t$ est d'ordre $192 = 8 \cdot 24$, comme le donne la suite exacte de la page~25 (\texttt{card\_pointwise}). La vérification est un calcul fini : la base $a_0, b_1, a_1, a_2, a_3, a_4$ a des orbites de tailles $3, 2, 8, 4, 3, 2$ ; chaque orbite est contenue dans l'ensemble des sommets qui ont les mêmes incidences avec les points déjà fixés, et parcourue par des automorphismes explicites que le noyau vérifie ; un automorphisme qui fixe la base fixe tout, car la base sépare les sommets. La cote~74 retrouve $1152$ par un autre chemin, les $96$ autotopies de la table de Klein (§\,\ref{sec:74}).

\noindent\emph{L'idée.} Le dessin de la page~81 montre la moitié d'un dodécaèdre : une face, ses cinq voisines et un bord en décagone. Recoller les points opposés de ce bord revient à quotienter le dodécaèdre par sa symétrie centrale, qui divise par deux sommets, arêtes et faces : il reste dix sommets, quinze arêtes et six pentagones, dont le graphe est celui de Petersen. La règle des paires disjointes identifie alors ces dix sommets aux droites $c_{ij}$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[fill=blue!13] (0.00,0.95) -- (-0.90,0.29) -- (-0.56,-0.77) -- (0.56,-0.77) -- (0.90,0.29) -- cycle;
\draw[line width=1.1pt] (0.00,2.35) -- (-1.44,1.98) -- (-2.23,0.73) -- (-2.33,-0.76) -- (-1.38,-1.90) -- (-0.00,-2.45) -- (1.38,-1.90) -- (2.33,-0.76) -- (2.23,0.73) -- (1.44,1.98) -- cycle;
\draw (0.00,0.95) -- (0.00,2.35);
\fill (0.00,0.95) circle (1.6pt);
\node[font=\small] at (0.00,0.62) {$12$};
\draw (-0.90,0.29) -- (-2.23,0.73);
\fill (-0.90,0.29) circle (1.6pt);
\node[font=\small] at (-0.59,0.19) {$34$};
\draw (-0.56,-0.77) -- (-1.38,-1.90);
\fill (-0.56,-0.77) circle (1.6pt);
\node[font=\small] at (-0.36,-0.50) {$15$};
\draw (0.56,-0.77) -- (1.38,-1.90);
\fill (0.56,-0.77) circle (1.6pt);
\node[font=\small] at (0.36,-0.50) {$23$};
\draw (0.90,0.29) -- (2.23,0.73);
\fill (0.90,0.29) circle (1.6pt);
\node[font=\small] at (0.59,0.19) {$45$};
\fill (0.00,2.35) circle (1.6pt);
\node[font=\small] at (0.00,2.80) {$35$};
\fill (-1.44,1.98) circle (1.6pt);
\node[font=\small] at (-1.65,2.27) {$14$};
\fill (-2.23,0.73) circle (1.6pt);
\node[font=\small] at (-2.66,0.87) {$25$};
\fill (-2.33,-0.76) circle (1.6pt);
\node[font=\small] at (-2.66,-0.87) {$13$};
\fill (-1.38,-1.90) circle (1.6pt);
\node[font=\small] at (-1.65,-2.27) {$24$};
\fill (-0.00,-2.45) circle (1.6pt);
\node[font=\small] at (-0.00,-2.80) {$35$};
\fill (1.38,-1.90) circle (1.6pt);
\node[font=\small] at (1.65,-2.27) {$14$};
\fill (2.33,-0.76) circle (1.6pt);
\node[font=\small] at (2.66,-0.87) {$25$};
\fill (2.23,0.73) circle (1.6pt);
\node[font=\small] at (2.66,0.87) {$13$};
\fill (1.44,1.98) circle (1.6pt);
\node[font=\small] at (1.65,2.27) {$24$};
\end{tikzpicture}
\end{center}
{\small Schéma de l'édition : la moitié d'un dodécaèdre, chaque sommet étiqueté par une paire d'indices, deux sommets voisins ayant des paires disjointes. Les points opposés du bord portent la même paire et doivent être identifiés ; il reste dix sommets, quinze arêtes et six pentagones.\par}
\medskip

\begin{encadre}
\begin{theoreme*}[D'après les pages~77 et~81, le dodécaèdre gauche de la page~81\piste{69-petersen-hemidodecahedra-432}]\verifie{Geometry/Folder69Petersen}
Dans la figure de la page~81, une arête joint deux $\xi$ dont les paires d'indices sont disjointes et porte le cinquième indice ; le sommet lu $\xi_{4,12}$ est nécessairement $\xi_{24}$. Le pentagone de bord porte alors la même étiquette et le même numéro d'arête en deux points opposés ; identifiés, les dix sommets $\xi_{ij}$, $1 \leq i < j \leq 5$, et leurs quinze arêtes forment le graphe de Petersen, que les dix droites $c_{ij}$, $i, j \leq 5$, induisent dans le graphe $C$ des vingt-sept droites. Les six pentagones dessinés sont ceux d'un hémi-dodécaèdre : chaque arête est sur deux d'entre eux, chaque sommet sur trois, et $10 - 15 + 6 = 1$. Le graphe de Petersen a douze pentagones et exactement deux familles de six qui recouvrent chaque arête deux fois ; celle du dessin en est une.
\end{theoreme*}
\end{encadre}
{\small La page~81 n'est qu'un dessin, sans définition (\lot{69}{5}{81}) ; la page~77 compte les \q{dodécaèdres gauches} $2^4 \cdot 3^3 = 36 \cdot 6 \cdot 2 = 432$ et en dessine un (\lot{69}{4}{77}). Les étiquettes et les numéros d'arêtes sont ceux du relevé \texttt{transcripts/69/drawings/05-1.json}, un redessin à la machine que personne n'a encore relu sur le fac-similé ; la règle de numérotation, l'identification des sommets opposés et la lecture de \q{dodécaèdre gauche} comme hémi-dodécaèdre sont de l'édition. Dans la cote, $\xi_{ij}$ est la droite qui coupe $\xi_i$ et $\xi'_j$ pour une base $\xi_1, \dots, \xi_6$, la $c_{ij}$ du modèle classique ; la page écrit $\xi_{51}$, $\xi_{41}$, $\xi_{53}$, $\xi_{31}$, $\xi_{52}$ dans l'un ou l'autre ordre. Dix-huit des vingt arêtes suivent la règle telles qu'elles sont lues (\texttt{rule\_read}). Les deux arêtes du sommet incertain vont à $\xi_{35}$, numérotée~$1$, et à $\xi_{13}$, numérotée~$5$ : sa paire évite $\{3, 5\}$ et $\{1, 3\}$, c'est donc $\{2, 4\}$, et aucune autre paire de $\{1, \dots, 5\}$ ne convient (\texttt{forced}) ; la position opposée du décagone de bord porte d'ailleurs $\xi_{24}$. Avec cette valeur, les vingt arêtes suivent la règle, les dix sommets de bord se correspondent deux à deux avec leurs numéros d'arêtes, et les cinq sommets intérieurs avec cinq sommets de bord consécutifs portent les dix étiquettes une fois chacune (\texttt{antipodal}) : recoller les points opposés du bord, c'est identifier les étiquettes égales. Les vingt arêtes donnent alors quinze arêtes, deux étiquettes étant liées si et seulement si leurs paires sont disjointes : c'est le graphe de Kneser $K(5, 2)$, le graphe de Petersen (\texttt{quotient\_adj}), et il se plonge comme sous-graphe induit dans $C$ (\texttt{petersen\_lines}, \texttt{petersenEmb}). Les six pentagones deviennent des $5$-cycles, chaque arête du quotient est le côté de deux d'entre eux, chaque sommet en porte trois (\texttt{hemi}) : on a un hémi-dodécaèdre, de caractéristique d'Euler $1$. Sur les $2^{12}$ familles de pentagones du graphe de Petersen, deux exactement recouvrent chaque arête deux fois (\texttt{pentagons\_card}, \texttt{hemi\_systems\_card}), et le dessin en donne une (\texttt{drawn\_is\_system}) : c'est le facteur~$2$ de $432 = 216 \cdot 2$.

Le nombre $432$ n'est pas démontré dans ce théorème ; il l'est comme un seul énoncé depuis le 6 décembre 2026, plus bas. Le nombre $216$ de sous-graphes de Petersen induits dans $C$ l'est depuis le 5 décembre 2026, ci-dessous, et il est joint au facteur~$2$ du théorème qui précède dans le dernier énoncé de la section. Il avait été obtenu par un programme, qui parcourt les plongements (il en trouve $25\,920$, soit $216$ sous-graphes de $120$ automorphismes chacun) ; une preuve par énumération porterait sur les $\binom{27}{10} = 8\,436\,285$ parties à dix éléments, hors de portée du noyau, et la preuve structurée passerait par la transitivité de $W(E_6)$ sur ces sous-graphes ($51\,840 / 216 = 240$, l'ordre de $\mathfrak S_5 \times \mathfrak S_2$ que la page~61 associe aux $216$ \q{2-bases}), que la cote n'établit pas et qui n'est pas formalisée ; la démonstration ci-dessous s'en passe.\par}

La table de la page~61 donne, pour des configurations de droites, leur nombre, un groupe et, en dernière colonne, une liste d'entiers (\lot{69}{4}{61}). La ligne~2° porte sur les \q{2-bases}, au nombre de $216$, de groupe $\mathfrak S_5 \times \mathfrak S_2$, la ligne~3° sur les \q{2 bases ordonnées}, au nombre de $432$, de groupe $\mathfrak S_5$ ; la relecture machine du 5 décembre 2026 sur le fac-similé, qu'aucun lecteur n'a vérifiée, lit leurs dernières colonnes \q{$2, 5, 10, 10$} et \q{$1, 1, 5, 5, 5, 10$}, là où la première transcription donnait des listes de somme~$26$. La ligne~8°, les \q{5 base}, de groupe $\mathfrak S_5$, porte le même nombre $432$ et la même liste \q{$1, 1, 5, 5, 5, 10$} ; elle est démontrée plus bas. Une 2-base est une paire de droites gauches, c'est-à-dire deux sommets non liés de~$C$.

\noindent\emph{L'idée.} Les cinq droites qui coupent deux droites gauches $\ell$, $m$ sont $c_{01}, \dots, c_{05}$ pour $\{\ell, m\} = \{a_0, b_0\}$, et les dix qui ne coupent ni l'une ni l'autre sont les $c_{ij}$, $1 \leq i < j \leq 5$ ; $c_{ij}$ évite exactement $c_{0i}$ et $c_{0j}$ parmi les cinq, ce qui l'étiquette par une paire de $\{1, \dots, 5\}$ et fait d'elles un graphe de Petersen. Inversement, dans le graphe de Petersen, chacun des six sommets non voisins d'un sommet donné est lié à exactement un de ses trois voisins, ce qui enferme un sous-graphe de Petersen induit dans un ensemble que le noyau contrôle.

\begin{encadre}
\begin{enonce}[D'après la page 61, lignes 2° et 3° de la table\piste{69-petersen-hemidodecahedra-432}]\verifie[\leanblobmain]{Geometry/Folder69SkewPairs}\leavevmode
\begin{enumerate}
\item Le graphe $C$ a $216$ paires de droites gauches. Pour une telle paire $\{\ell, m\}$, cinq droites coupent $\ell$ et $m$ ; chacune des dix droites qui ne coupent ni $\ell$ ni $m$ évite exactement deux de ces cinq, et cette étiquette fait des dix droites un graphe de Petersen induit dans~$C$. Les droites $\ell$ et $m$ sont les seules, hors de ces dix, à n'en couper aucune.
\item Tout sous-graphe de Petersen induit de $C$ est l'ensemble des droites qui ne coupent aucune droite d'une paire gauche. Les paires gauches et les sous-graphes de Petersen induits sont donc en bijection, et il y a $216$ sous-graphes de Petersen induits dans~$C$.
\item Pour une paire gauche ordonnée $(\ell, m)$, deux droites sont dans la même orbite du groupe des automorphismes de $C$ qui fixent $\ell$ et $m$ si et seulement si elles sont du même type : $\ell$ ; $m$ ; coupant $\ell$ et $m$ ; coupant $\ell$ seule ; coupant $m$ seule ; ne coupant ni l'une ni l'autre. Ces orbites ont $1, 1, 5, 5, 5, 10$ éléments.
\item Sous le groupe des automorphismes de $C$ qui conservent $\{\ell, m\}$, les orbites sont $\{\ell, m\}$, les droites qui coupent $\ell$ et $m$, celles qui en coupent exactement une, celles qui n'en coupent aucune ; elles ont $2, 5, 10, 10$ éléments.
\end{enumerate}
\end{enonce}
\end{encadre}

\begingroup\raggedright
\noindent Voir \texttt{card\_skewPairs}, \texttt{common\_card}, \texttt{misses\_two}, \texttt{labEmb}, \texttt{range\_labEmb}, \texttt{recover}, \texttt{isPetersenSet\_iff}, \texttt{skewPetersenEquiv}, \texttt{card\_petersenSets}, \texttt{orbit\_ordered}, \texttt{orbit\_sizes\_ordered}, \texttt{orbit\_unordered} et \texttt{orbit\_sizes\_unordered} dans \href{\leanblobmain/Geometry/Folder69SkewPairs.lean}{\texttt{Folder69SkewPairs.\allowbreak{}lean}}, ajouté le 5 décembre 2026. Les deux listes de la page, telles qu'elles sont lues, sont donc justes, dans l'ordre de la page. Tout ce qui est fini est décidé par le noyau sur une table d'adjacence. Pour 2, on ramène un sommet du sous-graphe en $a_0$ par un automorphisme, et le noyau vérifie les $480$ triplets de droites deux à deux gauches qui coupent $a_0$ ; aucune énumération des $\binom{27}{10}$ parties n'intervient. Pour 3 et~4, des automorphismes explicites, trouvés par un programme et vérifiés par le noyau, rendent le groupe transitif sur les paires gauches ordonnées et sur chaque type ; les tailles sont vérifiées pour les $432$ paires ordonnées. La bijection de~2 avait été observée par la recherche de nouveautés du 5 décembre 2026 sur la piste ; elle répond à la question de savoir si la page~61 parle des mêmes objets que la page~77. Le groupe est celui des automorphismes du graphe ; il n'est pas identifié à $W(E_6)$, et les ordres $240$ et $120$ de la troisième colonne ne sont pas formalisés. Une correspondance canonique entre les $432$ paires gauches ordonnées et les $432$ hémi-dodécaèdres reste ouverte.\par\endgroup

\noindent\emph{L'idée.} Les $432$ paires gauches ordonnées sont les $216$ paires gauches prises dans les deux ordres. Les $432$ hémi-dodécaèdres sont les $216$ sous-graphes de Petersen induits, chacun muni de l'un de ses deux systèmes de faces : le nombre de systèmes ne dépend que de la classe d'isomorphie du graphe, et celui de Petersen en a deux.

\begin{encadre}
\begin{theoreme*}[D'après les pages~61 et~77, le nombre $432$\piste{69-petersen-hemidodecahedra-432}]\verifie[\leanblobmain]{Geometry/Folder69Count432}
Appelons pentagone d'un graphe un ensemble de cinq sommets dont chacun y a exactement deux voisins, et système de faces hémi-dodécaédral un ensemble de six pentagones tel que chaque arête soit dans exactement deux d'entre eux. Dans le graphe $C$, il y a $432$ paires ordonnées de droites gauches, et $432$ couples $(S, F)$ où $S$ est l'ensemble des sommets d'un sous-graphe de Petersen induit de $C$ et $F$ un système de faces hémi-dodécaédral du graphe induit sur~$S$.
\end{theoreme*}
\end{encadre}

\begingroup\raggedright
\noindent Voir \texttt{pentagons}, \texttt{hemiSystems}, \texttt{card\_hemiSystems\_congr}, \texttt{card\_hemiSystems\_petersen}, \texttt{card\_hemiSystems\_of\_isPetersenSet}, \texttt{card\_orderedSkewPairs} et \texttt{count\_432} dans \href{\leanblobmain/Geometry/Folder69Count432.lean}{\texttt{Folder69Count432.\allowbreak{}lean}}, ajouté le 6 décembre 2026. Le compte des systèmes de faces du graphe de Petersen est celui de \texttt{hemi\_systems\_card}, transporté des masques de bits aux ensembles finis ; les $216$ sous-graphes sont ceux de \texttt{card\_petersenSets}. Les deux ensembles de $432$ ont seulement le même cardinal : aucune bijection canonique entre eux n'est démontrée. Que ces hémi-dodécaèdres soient les \q{dodécaèdres gauches} de la page~77 reste l'identification de l'édition, tirée de la figure de la page~81.\par\endgroup

La ligne~8° se lit \q{$5$ base | $\mathrm{Ens}_5$ | $\mathfrak S_5$, card.\ $5! = 120 = 2^3 \cdot 3 \cdot 5$ | $2^4 \cdot 3^3 = 27 \cdot 16 = 432 = 6 \cdot 72$ | $1, 1, 5, 5, 5, 10$}, \q{$27 \cdot 16 = 432$} surchargé ; sa dernière colonne, comme toute la transcription de la page, est une lecture machine (première passe du 27 septembre 2026, relecture sur le fac-similé du 5 décembre 2026) qu'aucun lecteur n'a vérifiée. Une base est un ensemble de six droites deux à deux gauches ; on lit une \q{5-base} comme un ensemble de cinq droites contenu dans une base, ce que la page~67 compte, $B'_5(C) = 27 \cdot 16 \cdot 10 \cdot 6 \cdot 2 : 5! = 432$, avec $\mathfrak S_5$ pour groupe d'automorphismes.

\begin{encadre}
\begin{enonce}[D'après la page 61, ligne 8° de la table\piste{69-petersen-hemidodecahedra-432}]\verifie[\leanblobmain]{Geometry/Folder69FiveBases}\leavevmode
\begin{enumerate}
\item Il y a $432$ ensembles de cinq droites contenus dans une base.
\item L'application qui envoie une paire gauche ordonnée $(\ell, m)$ sur les cinq droites gauches à $\ell$ qui coupent $m$ est une bijection des $432$ paires gauches ordonnées sur ces $5$-bases : $\ell$ est la seule droite qui complète la $5$-base en une base, et $m$ la seule qui coupe ses cinq droites. Pour $\{a_1, \ldots, a_5\}$, c'est $(\ell, m) = (a_6, b_6)$.
\item Un automorphisme de $C$ conserve la $5$-base de $(\ell, m)$ si et seulement s'il fixe $\ell$ et $m$.
\item Pour une $5$-base $S$, deux droites sont dans la même orbite du groupe des automorphismes de $C$ qui conservent $S$ si et seulement si elles sont du même type : la droite qui complète $S$ en une base ; la droite qui coupe les cinq droites de $S$ ; celles qui en coupent exactement une ; exactement quatre ; celles de $S$ ; celles qui en coupent exactement deux. Ces orbites ont $1, 1, 5, 5, 5, 10$ éléments.
\end{enumerate}
\end{enonce}
\end{encadre}

\begingroup\raggedright
\noindent Voir \texttt{card\_fiveBases}, \texttt{fiveOf}, \texttt{fiveEquiv}, \texttt{recover\_l}, \texttt{recover\_m}, \texttt{stab\_iff}, \texttt{orbit\_fiveBase} et \texttt{orbit\_sizes\_fiveBase} dans \href{\leanblobmain/Geometry/Folder69FiveBases.lean}{\texttt{Folder69FiveBases.\allowbreak{}lean}}. Le nombre et la liste de la ligne~8°, tels qu'ils sont lus, sont donc justes. La bijection avec les paires gauches ordonnées est de l'édition, d'après la proposition de la page~67 ; par elle, les orbites sont celles de la ligne~3°, ce qui explique que les deux lignes portent le même nombre et la même liste. Les faits finis sont décidés par le noyau sur la table d'adjacence, et les automorphismes explicites de la ligne~3° resservent. Que la \q{5 base} de la page soit une partie à cinq éléments d'une base est la lecture de l'édition : cinq droites deux à deux gauches ne sont pas toujours dans une base ($a_0, a_1, a_2, a_3, c_{45}$ n'y sont pas), et un programme, hors de Lean, trouve $648$ tels ensembles, dont $432$ dans une base. L'ordre $120$ du stabilisateur (troisième colonne) et le groupe $W(E_6)$ ne sont pas formalisés.\par\endgroup

\rubrique{Non démontré ici} La description de $(C, t)$ par $(t, V, \widetilde P)$ et l'équivalence de catégories de la page~26, l'identification de $\widetilde\Psi$ au produit de Baer des relevés de $Q_8$, la suite exacte $1 \to \widetilde\Psi \to W_t \to \mathfrak S_t \times \mathfrak S_{V^*} \to 1$, et le rapprochement de $W_t$ avec $W(F_4)$.
\section[Cote 89 : la relation fondamentale en rang deux]{Cote 89 : trois vecteurs de somme nulle dans un module libre de rang deux\protect\verifie[\leanblobmain]{Combinatorics/Folder89}}\label{sec:89}

\rubrique{Le feuillet} La cote 89, \emph{[Hexagone] combinatoire. [Ensembles 3-3] : notes manuscrites (s.d.)}, vingt pages non datées du groupe de cotes 69 à 102 que l'inventaire date de 1976 à vers 1986, part de la structure la plus pauvre qui soit : six objets rangés en deux groupes de trois. Les pages~2 à~14 y lisent un hexagone, puis un plan sur $\mathbf F_3$. Les pages~15 à~18 reprennent la question sur un anneau quelconque : comment reconstituer un module libre de rang~$2$ à partir de l'ensemble de ses droites, muni de quelques données combinatoires (\lot{89}{1}{15}). Pour définir l'addition à partir des seules droites, la page~16 s'appuie sur une relation entre trois vecteurs, qu'elle dit se vérifier \q{de suite}. C'est elle que l'on démontre ici.

\rubrique{Conventions} Soient $\Lambda$ un anneau commutatif et $V$ un $\Lambda$-module libre de rang~$2$. Une \emph{droite} de $V$ est un facteur direct libre de rang~$1$ ; pour une droite $x$, on note $D_x$ le sous-module et $T_x$ l'ensemble de ses générateurs. Deux générateurs d'une même droite diffèrent d'une unité de $\Lambda$, de sorte que $T_x$ est un torseur sous le groupe $\Lambda^*$ des unités. Le déterminant $\det V = \Lambda^2 V$ est libre de rang~$1$, et l'on note $u \wedge v$ l'image de $(u, v)$ ; dans une base, $u \wedge v = u_0 v_1 - u_1 v_0$. Deux droites $x$ et $y$ sont \emph{disjointes} si $V = D_x \oplus D_y$, ce qui revient à dire que $u \wedge v$ engendre $\det V$ pour $u \in T_x$ et $v \in T_y$, ou encore que $u \wedge v$ est une unité quand on identifie $\det V$ à $\Lambda$ par une base. Sur un corps, deux droites sont disjointes dès qu'elles sont distinctes ; sur un anneau local, il faut que leurs réductions modulo l'idéal maximal le soient.

\emph{L'image du triangle.} Sur $\mathbf R$, $u \wedge v$ est l'aire orientée du parallélogramme construit sur $u$ et $v$. Trois vecteurs de somme nulle sont les côtés d'un triangle parcouru dans l'ordre (figure~\ref{fig:89-triangle}). Deux côtés consécutifs engendrent alors toujours le même parallélogramme, d'aire double de celle du triangle et de même orientation : $u \wedge v = v \wedge w = w \wedge u$. La relation de la page dit que la réciproque est vraie, et qu'elle l'est sur tout anneau dès que $u$ et $v$ forment une base.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.1, >=stealth, every node/.style={font=\small}]
\coordinate (A) at (0,0);
\coordinate (B) at (3,0.4);
\coordinate (C) at (1.2,2);
\fill[piste!10] (A) -- (B) -- (C) -- cycle;
\draw[->, very thick] (A) -- node[below] {$u$} (B);
\draw[->, very thick] (B) -- node[above right] {$v$} (C);
\draw[->, very thick] (C) -- node[above left] {$w$} (A);
\draw[black!45, dashed] (C) -- (-1.8,1.6) -- (A);
\node[black!60] at (-0.45,1.15) {\footnotesize $u \wedge v$};
\end{tikzpicture}
\caption{Trois vecteurs de somme nulle, côtés d'un triangle parcouru dans l'ordre. Le parallélogramme construit sur $u$ et $v$, complété en pointillé, a pour aire orientée $u \wedge v$, le double de celle du triangle ; les paires $(v, w)$ et $(w, u)$ donnent la même.}
\label{fig:89-triangle}
\end{figure}

\rubrique{Énoncés} \emph{L'idée.} Trois vecteurs d'un module libre de rang~$2$ sont toujours liés, avec pour coefficients les trois produits extérieurs $v \wedge w$, $w \wedge u$ et $u \wedge v$ : c'est l'identité de Cramer. Quand ces trois coefficients valent un même $d$, la relation devient $d\,(u + v + w) = 0$, et la disjonction de $x$ et $y$ rend $d$ inversible.

\begin{encadre}
\begin{enonce}[Grothendieck, page 16, la relation fondamentale]
Soient $\Lambda$ un anneau commutatif, $V$ un $\Lambda$-module libre de rang~$2$, $x$ et $y$ deux droites disjointes, $z$ une droite, et $u \in T_x$, $v \in T_y$, $w \in T_z$. Alors
\[ u \wedge v = v \wedge w = w \wedge u \iff u + v + w = 0 . \]
\end{enonce}
\end{encadre}

\noindent La page ajoute que ces relations entraînent que $z$ est disjointe de $x$ et de $y$. La lecture modernisée démontre l'équivalence en écrivant $w = au + bv$ dans la base $(u, v)$ : les égalités équivalent à $a = b = -1$. La démonstration suivie ici, celle de la preuve vérifiée, passe par une identité qui vaut pour trois vecteurs quelconques.

\begin{proof}
On choisit une base de $V$, qui identifie $\det V$ à $\Lambda$. Pour trois vecteurs quelconques $u$, $v$, $w$ de $V$, on a l'identité de Cramer
\[ (v \wedge w)\, u + (w \wedge u)\, v + (u \wedge v)\, w = 0 . \]
Elle exprime que trois vecteurs d'un plan sont liés, avec pour coefficients les mineurs de rang~$2$, et se vérifie coordonnée par coordonnée : pour la première, les six termes de $(v_0 w_1 - v_1 w_0) u_0 + (w_0 u_1 - w_1 u_0) v_0 + (u_0 v_1 - u_1 v_0) w_0$ s'annulent deux à deux. Si les trois produits extérieurs valent un même $d$, l'identité devient $d\,(u + v + w) = 0$, et $d = u \wedge v$ est une unité puisque $x$ et $y$ sont disjointes, d'où $u + v + w = 0$. Réciproquement, si $w = -(u + v)$, alors $v \wedge w = -\,v \wedge u = u \wedge v$ et $w \wedge u = -\,v \wedge u = u \wedge v$.
\end{proof}

\begin{remarque}
L'énoncé tient sous une hypothèse plus faible que celle de la page : $w$ n'a pas besoin d'engendrer une droite, et seule sert l'inversibilité de $u \wedge v$. Celle-ci ne peut être omise. Sur $\mathbf Z$, avec $u = v = w = (1, 0)$, les trois produits extérieurs sont nuls, donc égaux, alors que $u + v + w = (3, 0)$. La conséquence que la page ajoute se lit sur les égalités : si $u + v + w = 0$, alors $v \wedge w$ et $w \wedge u$ sont égaux à $u \wedge v$, donc inversibles, et $z$ est disjointe de $y$ et de $x$. Elle n'est pas vérifiée en Lean.
\end{remarque}

\rubrique{La preuve en Lean} La preuve vérifiée travaille dans $R^2$, pour un anneau commutatif $R$ quelconque, avec le produit extérieur $u_0 v_1 - u_1 v_0$ (\texttt{wedge}) ; c'est le cas général, puisque $V$ est libre de rang~$2$. Elle établit l'identité de Cramer coordonnée par coordonnée (\texttt{cramer}), puis l'équivalence sous la seule hypothèse que $u \wedge v$ est une unité (\texttt{fundamental\_relation}). Les noms sont ceux de \href{\leanblobmain/Combinatorics/Folder89.lean}{\texttt{Folder89.\allowbreak{}lean}}.

\rubrique{Non démontré ici} La disjonction de $z$ que la page ajoute ; la reconstruction de $V$, sur un corps, à partir de l'ensemble de ses droites, des torseurs $T_x$, du torseur des générateurs de $\det V$, de la relation de disjonction et des isomorphismes de $T_x \wedge T_y$ sur ce dernier torseur (page~17), avec la seule propriété de ces données que la page~18 écrit ; les hexagones et les ensembles 3-3 des pages~2 à~8, leur groupe d'automorphismes d'ordre~$36$ ; les plans sur $\mathbf F_3$ des pages~9 à~14 ; les polygones combinatoires des pages~19 et~20.
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 11 à 16, polarisations hodgiennes\piste{10-hodgian-polarisations-torsor}]\nonverifie
Soient $G$ un groupe algébrique réel muni d'homomorphismes $\mathbb G_m \xrightarrow{i} G \xrightarrow{\varepsilon} \mathbb G_m$, $\eta = i(-1)$ et $G' = \mathrm{Ker}\,\varepsilon$. Deux éléments $C, C'$ de $G'(\mathbb R)$ de carré $\eta$ qui définissent des polarisations de $\mathrm{Rep}(G)$ sont, après conjugaison par $G'(\mathbb R)^\circ$, liés par $C' = zC$ avec $z$ central d'ordre divisant~$2$, et $z \neq 1$ donne une autre polarisation : les polarisations hodgiennes forment un torseur sous un groupe d'éléments centraux de $2$-torsion. Sur toute $\otimes$-catégorie graduée sur $K \subset \mathbb R$, les $\otimes$-automorphismes $z$ de l'identité tels que $z^2 = 1$, triviaux sur $K(1)$, opèrent librement sur les polarisations.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 15 et 16). La conjugaison de la page~15 tient en trois lignes abrégées qui, d'après la révision du 4 décembre 2026 sur le fac-similé, passe machine non contrôlée par un lecteur, invoquent la conjugaison des sous-groupes compacts maximaux d'un groupe de Lie connexe ; deux mots d'une parenthèse y restent illisibles. Le groupe qui opère, la $2$-torsion de $Z \cap G'$, est le choix de l'édition. Mathlib n'a pas les catégories tannakiennes ni leurs polarisations. On se reportera aux notes de Grothendieck (\lot{10}{1}{11}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 62 à 65, caractère numérique et tore de rang un\piste{10-numerical-character-rank-one-torus}]\nonverifie
Une catégorie tannakienne sur un corps $k$ dont le lien est un tore de dimension~$1$ est déterminée à équivalence près par son caractère numérique : l'ensemble des classes d'objets simples, les constantes de structure de $K(\mathcal M)$, les centres $Z_\sigma$ des algèbres d'endomorphismes avec leurs classes de Brauer, et le rang. Pour le tore $G$ des éléments de norme~$1$ d'une extension quadratique $Z/k$, l'application $H^2(k, G) \to H^2(k, R_{Z/k}\mathbb G_m) = \mathrm{Br}(Z)$ est en effet injective, par Hilbert~90.
\end{theoreme*}
\end{encadre}
{\small La page passe par \q{on vérifie aussitôt} l'équivalence entre le caractère numérique et les données $(G, u(\xi))$, où $u$ parcourt tous les homomorphismes de $G$ dans des tores $\prod_{Z/k} \mathbb G_m$ : d'après la révision du 4 décembre 2026 sur le fac-similé, passe machine non contrôlée par un lecteur, l'indice $\sigma$ de $u$ est annulé aux deux endroits de la page~65. Mathlib n'a pas les catégories tannakiennes ni leurs gerbes. On se reportera aux notes de Grothendieck (\lot{10}{4}{62}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 10 à 12, groupe de Picard de l'espace de Grothendieck--Springer\piste{123-grothendieck-springer-pic-twisted-torus}]\nonverifie
Soient $S$ un schéma normal intègre, $G$ un $S$-schéma en groupes réductif dont le tore maximal abstrait $T$ n'est pas déployé, et $\Gamma$ l'image de $\pi_1(S)$ dans $\mathrm{Aut}\,X^*(T)$. L'application $\mathrm{Pic}(\mathrm{Bor}) \to \mathrm{Pic}(\tilde G)$ est injective, de conoyau contenu dans $H^1(\Gamma, X^*(T))$, et bijective quand ce $H^1$ est nul. Un fibré en droites sur $\mathrm{Bor}$ est ample si et seulement si son image réciproque sur $\tilde G$ l'est, sans hypothèse de normalité sur~$S$.
\end{theoreme*}
\end{encadre}
{\small La condition $H^1(\Gamma, X^*(T)) = 0$ vient d'une marge de la page~10 et de la page~12. La marge se lit \q{Si $T$ non tordu, i.e.\ forme intérieure, génériquement si pour les points maximaux de $S$, l'image $\Gamma$ de $\pi_1(S, \xi)$ dans $\operatorname{Ext}(G_\xi)$ est telle que $H^1(\Gamma, M) = 0$} ; \q{non tordu}, \q{forme intérieure}, \q{génériquement} et \q{pour} y sont douteux (lecture de la révision du 24 novembre 2026 sur le fac-similé, passage machine non relu par un lecteur). La page~12 garde plusieurs mots incertains ou illisibles ; la réciproque pour $S$ régulier, que la marge annonce, n'est pas reprise ici. Mathlib n'a pas les schémas en groupes réductifs ni leurs schémas de Borel. On se reportera aux notes de Grothendieck (\lot{123}{1}{10}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 21, 28, 30 et 34, rigidifications de Kostant\piste{123-kostant-rigidifications-count}]\nonverifie
Soient $G$ un groupe simple adjoint de nombre de Coxeter $h$ premier à la caractéristique, et $z$ l'ordre du groupe $\mathfrak z$ tel que $N(T) \cap N(T')$ soit extension de $(\mathbf Z/h)^*$ par $\mathbf Z/h \times \mathfrak z$. Le groupe $G$ opère librement sur les quadruplets $(T, B, T', B')$ formés de tores maximaux $T, T'$ en apposition au sens de Kostant et de sous-groupes de Borel $B \supset T$, $B' \supset T'$. Le quotient est fini étale de rang $\mathrm{card}(W)^2/(h\,z\,\varphi(h))$, et de rang $\mathrm{card}(W)^2/(h\,z)$ quand on se donne aussi un générateur de $T \cap N(T') \simeq \mu_h$.
\end{theoreme*}
\end{encadre}
{\small La lettre à Kostant du 22~octobre~1969 (page~21) et la page~34 donnent ce compte sans démonstration. La grille de sous-groupes de la page~28 en donne le dénominateur : \q{une extension can. de $(\mathbf Z/h\mathbf Z)^*$ par $\mu \times \mathfrak z$}, de sorte que $N(T) \cap N(T')$ est d'ordre $h\,z\,\varphi(h)$ (\lot{123}{2}{28}). L'édition déduit le compte de la théorie de Kostant et de Springer \cite{kostant1959,springer1974}, par un argument que Lean ne vérifie pas. Soit $x = \rho^\vee(e^{2i\pi/h})$ l'élément principal de $T$ ; un $t \in T$ qui normalise $T'$ envoie l'élément cyclique $E'$ sur un multiple de lui-même, d'où $\alpha_i(t) = \theta(t)^{-1} = \lambda$ avec $\lambda^h = 1$, et $T \cap N(T') = \langle x \rangle$. L'image de $N(T) \cap N(T')$ dans $W$ est formée des $w$ tels que $w(x) \in \langle x \rangle$ : le stabilisateur de $x$ est le groupe $\Omega \simeq P^\vee/Q^\vee$, d'ordre $z$, car le centralisateur de $x$ dans le groupe adjoint n'est pas connexe, et $x$ n'est conjugué à $x^k$ que pour $k$ premier à $h$ ; chacun de ces $w$ se relève, par la conjugaison des sous-espaces de Cartan des $\mathfrak g^{\zeta^j}$ sous $Z_G(x)^\circ = T$. D'où l'ordre $h\,z\,\varphi(h)$, et le compte, puisque le stabilisateur d'un quadruplet est $T \cap T' = 1$. La page~30 esquisse sa propre voie vers le facteur $h$ : sous \q{À prouver}, un élément de $T$ qui normalise $D$ est dans $K(\mu_h)$, ramené à un indice de réseaux, $\det(n_j + \delta_{ij}) = \sum n_i + 1 = h$, soit $T \cap N(D) = \mu_h$ ; elle tire $T \cap T' = 0$ de ce que \q{tout élément de $T$ qui centralise $D$ est l'élément neutre} (lecture des pages~28 et~30 par la révision du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; \lot{123}{2}{30}). Un comptage par ordinateur sur $\mathbf F_q$ donne 2, 4 et 12 orbites pour $A_2$, $B_2$ et $G_2$. La lettre pose aussi à Kostant deux questions, auxquelles répond la note de l'édition sur la lettre (\href{https://github.com/Commutator-IO/grothendieck-project/blob/main/docs/kostant/article.pdf}{\texttt{grothendieck-kostant.pdf}} ; \cite{huakostant}), par des arguments que Lean ne vérifie qu'en partie. La première, si $B$ et $B'$ sont toujours en position générale, a une réponse positive dans tous les types : tout sous-groupe de Borel qui contient $T'$ est opposé à $B$, et aussi au Borel opposé $B^-$. Cela suit de deux faits publiés, que $\operatorname{Lie} T'$ contient un élément de $f + \mathfrak b$, $f$ nilpotent principal de $\mathfrak b^-$ (Kostant), et qu'une sous-algèbre de Borel contenant un tel élément est opposée à $\mathfrak b$ (un argument de Bălibanu). La seconde, s'il existe une classe de quadruplets distinguée, invariante par les automorphismes extérieurs, a une réponse négative en type $A_{2l}$, où l'automorphisme extérieur ne fixe aucune classe ; dans les autres types calculés, une construction par le plan de Coxeter donne une paire canonique de classes invariantes, échangées par le signe de $e_{-\theta}$. L'encadré qui suit démontre en Lean la forme en drapeaux de la première réponse, en types $A$, $B$, $C$ et~$D$, les deux suivants le passage des drapeaux aux sous-groupes de Borel opposés, sur les points rationnels, et le dernier l'arithmétique de la seconde en type $A_{2l}$. Mathlib n'a pas les tores maximaux ni les sous-groupes de Borel des groupes algébriques. On se reportera aux notes de Grothendieck (\lot{123}{2}{21}).\par}

\begin{encadre}
\begin{enonce}[Le nombre annoncé aux pages 21 et 34, en petit rang, vérification de l'édition]\verifie[\leanblobmain]{RepresentationTheory/Folder123Kostant}
Soient $W$ le groupe de Weyl d'un type simple, $h$ son nombre de Coxeter et $z$ l'ordre du centre du groupe simplement connexe. Pour les types $A_1$ à $A_8$, $B_2$ à $B_8$, $C_3$ à $C_8$, $D_4$ à $D_8$, $E_6$, $E_7$, $E_8$, $F_4$ et $G_2$, l'entier $h\,z\,\varphi(h)$ divise $\mathrm{card}(W)^2$. Le quotient vaut $1$, $2$, $4$ et $12$ pour $A_1$, $A_2$, $B_2$ et $G_2$.
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} Les données sont les valeurs classiques : $\bigl((n+1)!,\, n+1,\, n+1\bigr)$ pour $(\mathrm{card}\,W, h, z)$ en type $A_n$, $(2^n n!,\, 2n,\, 2)$ en types $B_n$ et $C_n$, $(2^{n-1} n!,\, 2n - 2,\, 4)$ en type $D_n$, et $(51\,840, 12, 3)$, $(2\,903\,040, 18, 2)$, $(696\,729\,600, 30, 1)$, $(1152, 12, 1)$, $(12, 6, 1)$ pour $E_6$, $E_7$, $E_8$, $F_4$, $G_2$. Pour $A_2$, par exemple, $36/(3 \cdot 3 \cdot \varphi(3)) = 36/18 = 2$, et pour $G_2$, $144/(6 \cdot 1 \cdot 2) = 12$. Lean décide que chaque reste est nul (\texttt{integral\_A}, \texttt{integral\_B}, \texttt{integral\_C}, \texttt{integral\_D}, \texttt{integral\_exceptional}) et calcule les quatre valeurs (\texttt{small\_cases}). Les données sont entrées à la main et ne sont pas tirées des systèmes de racines. L'intégralité est une condition nécessaire pour que le nombre soit un nombre d'orbites, et les valeurs pour $A_2$, $B_2$ et $G_2$ sont celles du comptage sur $\mathbf F_q$ rappelé plus haut. Lean ne vérifie ni l'action libre de $G$ sur les quadruplets, ni le compte lui-même, et l'encadré précédent reste non vérifié. Les noms sont ceux de \href{\leanblobmain/RepresentationTheory/Folder123Kostant.lean}{\texttt{Folder123Kostant.\allowbreak{}lean}}.\par}

\begin{encadre}
\begin{enonce}[La question de la page 21, en position générale dans les types classiques, forme de l'édition\piste{123-kostant-rigidifications-count}]\verifie[\leanblobmain]{RepresentationTheory/Folder123KostantClassical}
Soit $E'$ l'élément cyclique de Kostant, somme à coefficients non nuls des vecteurs des racines simples et du vecteur de la plus petite racine, dans le modèle matriciel standard de $\mathfrak{sl}_n$, $\mathfrak{sp}_{2n}$, $\mathfrak{so}_{2n+1}$ ($n \geq 1$) ou $\mathfrak{so}_{2n}$ ($n \geq 3$), la forme appariant $e_i$ et $e_{N-1-i}$ sur $\mathbf C^N$, et soit $F_m = \langle e_0, \ldots, e_{m-1} \rangle$ le drapeau standard. En types $A$, $C$ et $B$, tout sous-espace $W$ stable par $E'$, de dimension $k$, vérifie $W \cap F_{N-k} = 0$ : tout drapeau complet stable par $E'$ est opposé au drapeau standard. En type $D_n$, tout sous-espace isotrope stable par $E'$ de dimension $k < n$ vérifie $W \cap F_{2n-k} = 0$ et $W^\perp \cap F_k = 0$ ; si $V_1 \subset \cdots \subset V_{n-1}$ est un drapeau isotrope stable par $E'$, des deux sous-espaces isotropes maximaux $L \neq L'$ qui contiennent $V_{n-1}$, exactement un rencontre $F_n$ en~$0$. Le drapeau complet $V_1 \subset \cdots \subset V_{n-1} \subset L \subset V_{n-1}^\perp \subset \cdots \subset V_1^\perp$ est donc opposé au drapeau standard pour exactement un des deux choix de~$L$.
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} En type $A$, le décalage pondéré $S$, $(Sx)_j = x_{j-1}/c_{j-1}$, indices modulo~$n$, est un inverse à gauche de $E'$ ; il préserve donc tout sous-espace $W$ stable par $E'$. Si $v \in W \cap F_{n-k}$ est non nul et $p$ son plus grand indice non nul, $p + k \leq n - 1$, et les vecteurs $v, Sv, \ldots, S^k v$ de $W$ ont des indices dominants distincts, ce qui en fait $k + 1$ vecteurs indépendants dans un espace de dimension~$k$. En type $C$, $E'$ est dans la base $e_0, \ldots, e_{2n-1}$ un élément cyclique de type $A_{2n-1}$. En types $B$ et $D$, $E'$ n'est pas inversible ; une application explicite $G$ vérifie $G(E'x) = x - \mu(x)u$ (et $- \mu'(x)u'$ en type $D$), où $u$, $u'$ engendrent le noyau de $E'$, et le même argument, le long d'un chemin de coordonnées qui évite la coordonnée $n$ en type $D$, ramène $v$ à un multiple du noyau, que la condition sur les coordonnées annule en type~$B$ et l'isotropie en type~$D$. Toujours en type~$D$, les pas $k > n$ s'obtiennent par dualité : si $W$, de dimension $k$, rencontre $F_{N-k}$ en~$0$, alors $W + F_{N-k}$ est l'espace entier, et $F_k$ est orthogonal à $F_{N-k}$, d'où $W^\perp \cap F_k = 0$. Pour le pas médian, $V_{n-1}^\perp = L + L'$, et un vecteur isotrope non nul de $V_{n-1}^\perp$ hors de $V_{n-1}$ est dans exactement un de $L$, $L'$, sans quoi $L + \mathbf C\,l'$ serait isotrope de dimension $n+1$ ; si $L$ et $L'$ rencontraient tous deux $F_n$ en~$0$, $F_n$, isotrope, rencontrerait $V_{n-1}^\perp$ hors de~$0$ par un argument de dimension, en un vecteur qui n'est dans aucun des deux ; si $x \in L \cap F_n$ et $x' \in L' \cap F_n$ étaient non nuls, $x + x'$ ne serait dans aucun des deux. Voir \texttt{kostantOppositeTypeA} dans \href{\leanblobmain/RepresentationTheory/Folder123KostantOpposite.lean}{\texttt{Folder123KostantOpposite.\allowbreak{}lean}}, et \texttt{kostantOppositeTypeC}, \texttt{kostantOppositeTypeB}, \texttt{kostantOppositeTypeD}, \texttt{path\_shift}, \texttt{cyclicElementB\_mem\_so}, \texttt{orth\_inf\_stdF}, \texttt{xor\_mem}, \texttt{middle\_xor} et \texttt{kostantOppositeTypeD\_full} dans \href{\leanblobmain/RepresentationTheory/Folder123KostantClassical.lean}{\texttt{Folder123KostantClassical.\allowbreak{}lean}} ; les énoncés sont ceux de \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/OpenProblems/AbelianVarieties.lean}{\texttt{OpenProblems/AbelianVarieties.\allowbreak{}lean}}.

Le passage des drapeaux aux sous-groupes de Borel fait l'objet des deux encadrés suivants. Le pas médian démontré ici remplace le calcul numérique pour $n = 3, 4, 5$ des versions précédentes. La réponse dans les types exceptionnels est traitée dans la note sur la lettre à Kostant, sans formalisation.\par}

\begin{encadre}
\begin{enonce}[La question de la page 21, des drapeaux aux sous-groupes de Borel en type $A$, forme de l'édition\piste{123-kostant-rigidifications-count}]\verifie[\leanblobmain]{RepresentationTheory/Folder123KostantBorel}
Soient $K$ un corps, $F_m = \langle e_0, \ldots, e_{m-1} \rangle$ et $F^-_k = \langle e_{n-k}, \ldots, e_{n-1} \rangle$ les drapeaux standard et opposé de $K^n$, $B$ et $B^-$ leurs stabilisateurs dans $\mathrm{GL}_n(K)$ ; $B$ est le groupe des matrices triangulaires supérieures. Disons qu'un sous-groupe est opposé à $B$ s'il est de la forme $b\,B^-\,b^{-1}$ avec $b \in B$. Le stabilisateur d'un drapeau complet $V_\bullet$ est opposé à $B$ si et seulement si $V_k \cap F_{n-k} = 0$ pour tout~$k$. Sur $\mathbf C$, si les $c_i$ sont non nuls et si $T'$ est le centralisateur de l'élément cyclique $E'$ dans $\mathrm{GL}_n(\mathbf C)$, le stabilisateur d'un drapeau contient $T'$ si et seulement si le drapeau est stable par $E'$, et le stabilisateur de tout drapeau complet qui contient $T'$ est opposé à~$B$ (théorème~2.1 de la note sur la lettre à Kostant, en type~$A$).
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} Si $V_\bullet$ est transverse à $F_\bullet$, la droite $V_{n-j} \cap F_{j+1}$ contient un vecteur $w_j$ de coordonnée $j$ égale à~$1$ (\texttt{exists\_column}) ; la matrice de colonnes $w_j$ est unitriangulaire supérieure et envoie $F^-_\bullet$ sur $V_\bullet$ (\texttt{exists\_borel\_act\_oppFlag}), d'où la grosse cellule. Réciproquement, un drapeau complet fixé par $B^-$ est $F^-_\bullet$, les transvections inférieures suffisant à le forcer (\texttt{eq\_oppFlag\_of\_le\_stab}), et $b\,F^-_\bullet$ est transverse à $F_\bullet$ pour $b \in B$ (\texttt{act\_oppFlag\_inf\_stdFlag}) ; c'est \texttt{isOpposite\_stab\_iff}. Le vecteur $e_0$ est cyclique pour $E'$ (\texttt{eq\_top\_of\_cyclic}), donc une matrice qui commute à $E'$ est un polynôme en $E'$ (\texttt{exists\_eq\_aeval}) et préserve tout sous-espace stable par $E'$ ; inversement $E'$, inversible, est dans $T'$, donc un drapeau fixé par $T'$ est stable par $E'$ (\texttt{le\_stab\_iff}). Avec \texttt{kostantOppositeTypeA}, cela donne \texttt{borel\_through\_torus\_isOpposite}. Voir aussi \texttt{mem\_borel\_iff} et \texttt{IsOpposite} dans \href{\leanblobmain/RepresentationTheory/Folder123KostantBorel.lean}{\texttt{Folder123KostantBorel.\allowbreak{}lean}}.

N'est pas formalisé : que tout sous-groupe de Borel de $\mathrm{GL}_n$ soit le stabilisateur d'un drapeau complet, énoncé sur les schémas en groupes que Tau Ceti démontre sur un corps algébriquement clos, mais que rien n'importe, Tau Ceti (commit \texttt{0642eae}) ne compilant pas avec le Mathlib du dépôt (\texttt{6c9a0a0}) ; ni le passage de $\mathrm{GL}_n$ à $\mathrm{PGL}_n$, qui a les mêmes sous-groupes de Borel modulo le centre.\par}

\begin{encadre}
\begin{enonce}[La question de la page 21, des drapeaux aux sous-groupes de Borel en types $B$, $C$ et $D$, forme de l'édition\piste{123-kostant-rigidifications-count}]\verifie[\leanblobmain]{RepresentationTheory/Folder123KostantBorelClassical}
Soient $J$ une matrice de forme antidiagonale et $G_J = \{g \in \mathrm{GL}_N(K) : g^{\mathsf T} J g = J,\ \det g = 1\}$, soit $\mathrm{SO}_{2n+1}$, $\mathrm{Sp}_{2n}$ ou $\mathrm{SO}_{2n}$. Un drapeau complet $V_\bullet$ autoorthogonal ($V_{N-k} = V_k^\perp$) et transverse à $F_\bullet$ s'écrit $b\,F^-_\bullet$ avec $b$ triangulaire supérieure dans $G_J$, et son stabilisateur dans $G_J$ est $b\,(B^- \cap G_J)\,b^{-1}$, opposé au Borel triangulaire supérieur de~$G_J$. En particulier, sur $\mathbf C$ et pour des coefficients non nuls, le stabilisateur dans $\mathrm{SO}_{2n+1}$, $\mathrm{Sp}_{2n}$ ou $\mathrm{SO}_{2n}$ ($n \geq 3$) d'un drapeau complet autoorthogonal stable par l'élément cyclique $E'$ est opposé au Borel triangulaire supérieur ; en type~$D$, la stabilité n'est demandée qu'aux pas $k < n$, et le pas médian est celui des deux sous-espaces isotropes maximaux contenant $V_{n-1}$ qui rencontre $F_n$ en~$0$. En type $C$, le centralisateur $T'$ de $E'$ dans $\mathrm{Sp}_{2n}(\mathbf C)$ fixe tout drapeau stable par~$E'$.
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} La matrice unitriangulaire de la grosse cellule a pour matrice de Gram $J$ : sous l'antidiagonale par sa forme (\texttt{form\_col}), au-dessus par l'autoorthogonalité ; elle est donc dans $G_J$ (\texttt{exists\_isom\_act\_oppFlag}), d'où \texttt{stab\_inf\_eq} et \texttt{isOppositeIn\_of\_transversal}. Les formes en drapeaux démontrées plus haut (\texttt{kostantOppositeTypeB}, \texttt{kostantOppositeTypeC}, \texttt{kostantOppositeTypeD\_full}) donnent alors \texttt{kostantBorelOppositeTypeB}, \texttt{kostantBorelOppositeTypeC} et \texttt{kostantBorelOppositeTypeD}, les pas $k > n$ du type~$D$ par dualité (\texttt{orth\_inf\_stdF}). En type~$C$, $E'$ est un élément cyclique de type $A_{2n-1}$, et \texttt{le\_stab\_iff} donne \texttt{torusC\_le\_stab}. Les noms sont ceux de \href{\leanblobmain/RepresentationTheory/Folder123KostantBorelClassical.lean}{\texttt{Folder123KostantBorelClassical.\allowbreak{}lean}}.

Ne sont pas formalisés : que les Borel qui contiennent $T'$ soient les stabilisateurs des drapeaux autoorthogonaux stables par $E'$ (une inclusion en type~$C$, aucune en types $B$ et $D$, où $E'$ a un noyau), et que tout sous-groupe de Borel soit le stabilisateur d'un tel drapeau (Tau Ceti a le cas symplectique pour les schémas en groupes, non importé, comme plus haut). La réciproque, opposé entraîne transverse, n'est démontrée que dans $\mathrm{GL}_N$ ; en type~$D$ elle est fausse pour les drapeaux complets, les deux drapeaux complets passant par $V_{n-1}$ ayant le même stabilisateur dans $\mathrm{SO}_{2n}$ alors qu'un seul est transverse à~$F_\bullet$. Le théorème~2.1 dans les types exceptionnels n'est pas formalisé.\par}

\begin{encadre}
\begin{enonce}[La seconde question de la page 21, en type $A_{2l}$, forme de l'édition\piste{123-kostant-rigidifications-count}]\verifie[\leanblobmain]{RepresentationTheory/Folder123KostantOuter}
Soient $n = 2l + 1 \geq 3$, $\omega$ une racine primitive $n$-ième de l'unité et $\mathrm{rev}(i) = n - 1 - i$ sur $\{0, \ldots, n-1\}$. Il n'existe pas de bijections $a, m : \{0, \ldots, n-1\} \to \mathbf Z/n$, de $k \in \mathbf Z/n$, de $\lambda \in \mathbf C$ et d'application $\pi : \mathbf Z/n \to \mathbf Z/n$ telles que $(\omega^{a(\mathrm{rev}\,i)})^{-1} = \lambda\,(\omega^{a(i)})^k$ pour tout~$i$, $\pi(x+1) = \pi(x) + k$ pour tout~$x$ et $\pi(m(\mathrm{rev}\,i)) = m(i)$ pour tout~$i$. Ce sont les données qu'induirait sur un quadruplet $(T, B, T', B')$ de $\mathrm{PGL}_n(\mathbf C)$ un automorphisme extérieur $\sigma$ qui le fixerait : la relation $\sigma(P') = \lambda P'^k$ sur les coefficients diagonaux du générateur $P' = \mathrm{diag}(\omega^{a(i)})$ de $T \cap N(T')$, la permutation $\pi$ des droites propres de $T'$, et l'ordre $m$ de ces droites qui définit~$B'$. L'automorphisme extérieur ne fixe donc aucune classe de quadruplets (théorème~10.1 de la note sur la lettre à Kostant).
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} La première relation donne $-a(\mathrm{rev}\,i) = k\,a(i) + c$ pour une constante~$c$ (\texttt{congruence\_of\_diag}), la deuxième $\pi(x) = kx + \pi(0)$ (\texttt{affine\_of\_step}). Une application affine $x \mapsto ux + c$ de $\mathbf Z/n$ qui a exactement un point fixe a $u - 1$ inversible (\texttt{isUnit\_sub\_one}) ; pour $n$ impair, $\mathrm{rev}$ a exactement un point fixe, et les bijections $a$ et $m$ le conjuguent aux applications affines $x \mapsto -kx - c$ et $x \mapsto kx + \pi(0)$. Donc $k + 1$ et $k - 1$ sont inversibles, alors que la première relation, appliquée deux fois, donne $k^2 = 1$ : $(k-1)(k+1) = 0$ serait inversible, ce qui est impossible pour $n > 1$ (\texttt{no\_affine\_pair}, \texttt{outer\_fixes\_no\_class}). Les noms sont ceux de \href{\leanblobmain/RepresentationTheory/Folder123KostantOuter.lean}{\texttt{Folder123KostantOuter.\allowbreak{}lean}}.

Ne sont pas formalisés : que $T \cap N(T')$ soit cyclique d'ordre $n$, engendré par un élément diagonal régulier $P'$, ce qui repose sur la description de $N(T) \cap N(T')$ que l'édition argumente sans qu'un spécialiste l'ait vérifiée ; que $\sigma$ puisse être pris fixant $T$ et $B$ et agisse sur le tore diagonal par $\mathrm{diag}(d_i) \mapsto \mathrm{diag}(d_{\mathrm{rev}\,i}^{-1})$ ; et la façon dont il permute les droites propres de $T'$ et les Borel qui contiennent~$T'$. Mathlib n'ayant pas de sous-groupes de Borel, l'énoncé sur les classes de quadruplets n'est pas écrit en Lean. La paire canonique de classes invariantes des autres types n'est pas formalisée.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 10 à 13, pas de résolution de Steinberg sans changement de base\piste{123-steinberg-no-resolution-picard}]\nonverifie
Sur une base $S$, il n'existe pas de résolution du morphisme de Steinberg $G \to T/W$ qui soit un isomorphisme au-dessus de $G^{\mathrm{reg}}$ et dont le lieu exceptionnel soit de codimension $\geq 2$ fibre par fibre : son groupe de Picard serait fini modulo $\mathrm{Pic}(S)$, alors que celui de l'espace de Grothendieck--Springer $\tilde G$ contient le réseau des poids et son cône ample. Le changement de base $T \to T/W$ est ainsi rendu nécessaire par une comparaison de groupes de Picard, et non par la monodromie.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 10 à 13). La phrase de conclusion s'interrompt, et l'argument demande une résolution régulière et projective sur $G$, hypothèses que la page ne formule pas. Mathlib n'a pas les schémas en groupes réductifs ni leurs groupes de Picard. On se reportera aux notes de Grothendieck (\lot{123}{1}{10}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 71 à 77, catégorie de Picard de Brandt\piste{15-brandt-picard-category}]\nonverifie
Soit $C$ une catégorie de Deuring sur un anneau de Dedekind, équivalente à celle des modules inversibles sur un ordre $\mathfrak o$ d'une algèbre $E$ dont tous les automorphismes sont intérieurs et dont les bimodules inversibles contenus dans $E$ commutent entre eux. Le $2$-groupe $\mathrm{Eqv}(C)$ des autoéquivalences porte une structure symétrique strictement commutative, indépendante de l'objet choisi pour l'identifier aux bimodules. Les catégories de Deuring d'un même type sont donc des catégories-torseurs sous une même catégorie de Picard stricte, la catégorie de Picard de Brandt.
\end{theoreme*}
\end{encadre}
{\small C'est l'édition qui affirme, d'après Auslander--Goldman et Reiner, que la condition de commutation vaut pour les ordres maximaux. Mathlib n'a pas les catégories de Picard ni les catégories-torseurs. On se reportera aux notes de Grothendieck (\lot{15}{4}{71}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 116 à 118, foncteurs fibres réels\piste{15-real-fibre-functor-criterion}]\nonverifie
Soit une catégorie motivique sur $\mathbf Q$ de lien commutatif $G$, de caractère de Tate $\varepsilon$ et de cocaractère des poids $j$ avec $\varepsilon j(\lambda) = \lambda^2$, et soit $U = \mathrm{Ker}(\varepsilon|_{G^\circ})$, où $U^\circ$ est un tore compact. La catégorie admet un foncteur fibre à valeurs dans les espaces vectoriels réels si et seulement si $U$ est connexe ; sinon $U \simeq U^\circ \times \mu_2$. Sa sous-catégorie de poids pairs, de groupe $G/j(\mu_2)$, en admet donc toujours un.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (page 116). La condition intermédiaire~(ii) se lit dans les deux propositions, \q{$\varepsilon$ est primitif dans l'ens.\ des caractères} dans la première et, lecture douteuse, \q{$\varepsilon$ est un carré normalisé} dans la seconde, sans \q{pas} ; c'est la lecture de la révision du 24 novembre 2026 sur le fac-similé, passage machine non relu par un lecteur. L'implication qui passe par~(ii) est celle de l'édition. Mathlib n'a pas les catégories tannakiennes ni les foncteurs fibres. On se reportera aux notes de Grothendieck (\lot{15}{6}{116}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 27 à 36, semi-continuité des rangs\piste{27-semicontinuity-proof}]\nonverifie
Pour un schéma en groupes lisse, séparé et de présentation finie sur une base quelconque, la dimension de la partie affine et les rangs nilpotent, affine-nilpotent et unipotent sont semi-continus supérieurement ; le rang abélien, le rang abélien plus réductif et le rang semi-simple sont semi-continus inférieurement.
\end{theoreme*}
\end{encadre}
{\small SGA~3, X~8.7, énonce ces inégalités sans démonstration. La réduction à un trait suppose les invariants localement constructibles, propriété que ni la page ni la lecture ne vérifient, et l'équivalence entre les inégalités (3) et (9) que la page affirme ne suit pas des identités de la page~28 (encadré suivant). Mathlib n'a pas les schémas en groupes lisses ni leur décomposition de Chevalley. On se reportera aux notes de Grothendieck (\lot{27}{2}{28}). L'arithmétique des pages~28 et~29 est vérifiée dans l'encadré suivant ; les invariants y sont des entiers et les identités de la page~28 des hypothèses.\par}

\begin{encadre}
\begin{enonce}[D'après les pages 28 et 29, les implications entre les inégalités\piste{27-semicontinuity-proof}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder27SemicontinuityRanks}
Soient, pour la fibre spéciale et pour la fibre générique, des entiers naturels $d$, $\rho_{\mathrm{ab}}$, $d_{\mathrm{aff}}$, $\rho_{\mathrm r}$, $\rho_{\mathrm{ss}}$, $d_{\mathrm{ss}}$, $d_{\mathrm{rad}}$, $\rho_{\mathrm{na}}$, $\rho_{\mathrm u}$, $\rho_{\mathrm n}$ (primés pour la fibre générique) vérifiant les identités de la page~28, $\rho_{\mathrm{na}} = \rho_{\mathrm r} + \rho_{\mathrm u}$, $\rho_{\mathrm n} = \rho_{\mathrm{na}} + \rho_{\mathrm{ab}}$, $d_{\mathrm{aff}} = d_{\mathrm{ss}} + d_{\mathrm{rad}}$, $d = \rho_{\mathrm{ab}} + d_{\mathrm{aff}}$, et $d = d'$. Numérotons comme la page~29 les inégalités (1)~$\rho_{\mathrm{ab}} \leq \rho'_{\mathrm{ab}}$, (2)~$\rho_{\mathrm{ab}} + \rho_{\mathrm r} \leq \rho'_{\mathrm{ab}} + \rho'_{\mathrm r}$, (3)~$\rho_{\mathrm{ss}} \leq \rho'_{\mathrm{ss}}$, (4)~$d_{\mathrm{ss}} \leq d'_{\mathrm{ss}}$, (5)~$\rho_{\mathrm n} \geq \rho'_{\mathrm n}$, (6)~$\rho_{\mathrm u} \geq \rho'_{\mathrm u}$, (7)~$\rho_{\mathrm{na}} \geq \rho'_{\mathrm{na}}$, (8)~$d_{\mathrm{aff}} \geq d'_{\mathrm{aff}}$, (9)~$d_{\mathrm{rad}} \geq d'_{\mathrm{rad}}$, et (10)~$d_{\mathrm{radaff}} \geq d'_{\mathrm{radaff}}$ avec $d_{\mathrm{radaff}} = d - d_{\mathrm{ss}}$.
\begin{enumerate}
\item (2)~$+$~(5) $\Rightarrow$ (6), (1)~$+$~(5) $\Rightarrow$ (7) et (1) $\Leftrightarrow$ (8), comme l'écrit la page~29 ; de plus (1)~$+$~(4) $\Rightarrow$ (9), et (10) $\Leftrightarrow$ (4).
\item (3) $\Rightarrow$ (9) est faux : $\mathrm{SL}_3$ contre $\mathrm{SL}_2 \times \mathrm{SL}_2 \times \mathbf G_a^2$. (9) $\Rightarrow$ (3) l'est aussi, même avec~(1) : $\mathrm{SL}_2 \times \mathrm{SL}_2 \times \mathbf G_a^3$ contre $\mathrm{SL}_2 \times \mathbf G_a \times E$, $E$ abélienne de dimension~$5$. Et (1)~$+$~(3) $\Rightarrow$ (10) est faux pour l'un et l'autre sens de~(10).
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} (1) De l'arithmétique sur les identités : $\rho_{\mathrm u} = \rho_{\mathrm n} - (\rho_{\mathrm{ab}} + \rho_{\mathrm r})$, $\rho_{\mathrm{na}} = \rho_{\mathrm n} - \rho_{\mathrm{ab}}$, $d_{\mathrm{aff}} = d - \rho_{\mathrm{ab}}$, $d_{\mathrm{rad}} = d - \rho_{\mathrm{ab}} - d_{\mathrm{ss}}$ et $d_{\mathrm{radaff}} = d - d_{\mathrm{ss}}$ (\texttt{ineq6\_of\_ineq2\_ineq5}, \texttt{ineq7\_of\_ineq1\_ineq5}, \texttt{ineq1\_iff\_ineq8}, \texttt{ineq9\_of\_ineq1\_ineq4}, \texttt{dRadAff}, \texttt{ineq10\_iff\_ineq4}). (2) Les invariants sont ceux des groupes nommés : $\rho_{\mathrm{ss}} = \rho'_{\mathrm{ss}} = 2$ et $d_{\mathrm{rad}} = 0 < 2 = d'_{\mathrm{rad}}$ dans le premier cas, $d_{\mathrm{rad}} = 3 \geq 1 = d'_{\mathrm{rad}}$ et $\rho_{\mathrm{ss}} = 2 > 1 = \rho'_{\mathrm{ss}}$ dans le second ; les mêmes groupes, dans un sens puis dans l'autre, réfutent (1)~$+$~(3) $\Rightarrow$ (10) (\texttt{not\_ineq3\_imp\_ineq9}, \texttt{not\_ineq9\_imp\_ineq3}, \texttt{not\_ineq1\_ineq3\_imp\_ineq10}, \texttt{not\_ineq1\_ineq3\_imp\_ineq10\_ge}).

Aucune famille de groupes ayant ces fibres n'est affirmée : les contre-exemples portent sur les implications que la page tire des identités, non sur le théorème. Ce que les identités donnent pour~(9) est (1)~$+$~(4) $\Rightarrow$ (9), et (10) équivaut à~(4) : le (3) de la page~29 devrait sans doute être un~(4), aux deux endroits. La révision du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, y lit deux \q{3} nets, sans surcharge : c'est un lapsus de sa main, non de la transcription. La page~36 écrit encore \q{(3) $\Leftrightarrow$ (9)}, mais l'alinéa qui y démontre $\rho'_{\mathrm{ss}} \geq \rho_{\mathrm{ss}}$, l'inégalité~(3) des pages~29 et~31, porte un \q{(4)} entouré : la page emploie là les deux numéros à rebours de la liste (\lot{27}{2}{36}). Le \q{(4)} entouré de la page~36 a été vérifié sur le fac-similé par le lecteur, Michel Hua (\#268, 5 décembre 2026) ; les deux \q{3} de la page~29 restent la lecture de la passe machine. $d_{\mathrm{radaff}}$, que les feuillets ne définissent pas, est lu sur les accolades de la page~29 comme $d - d_{\mathrm{ss}}$ ; les sens de (4) et de (9), que les pages~29 et~31 n'écrivent pas, sont pris des colonnes de la page~29. Ne sont pas formalisés les schémas en groupes, la décomposition de Chevalley, les tores, les sous-groupes de Cartan, les radicaux, la réduction à un trait ni les démonstrations des pages~32 à~36. Le théorème encadré plus haut reste non démontré.\par}

\begin{encadre}
\begin{enonce}[D'après les pages 29 à 36, l'inégalité (4) ne suit pas de (1), (3) et (9)\piste{27-semicontinuity-proof}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder27SemicontinuityRanks}
Avec les notations de l'encadré précédent, les identités de la page~28, $d = d'$ et les inégalités (1), (3) et (9) n'entraînent pas (4)~$d_{\mathrm{ss}} \leq d'_{\mathrm{ss}}$ : $\mathrm{SL}_3$ contre $\mathrm{SL}_2 \times \mathrm{SL}_2 \times E$, $E$ abélienne de dimension~$2$.
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} Les invariants sont ceux des groupes nommés : $d = d' = 8$, $\rho_{\mathrm{ab}} = 0 \leq 2 = \rho'_{\mathrm{ab}}$, $\rho_{\mathrm{ss}} = \rho'_{\mathrm{ss}} = 2$, $d_{\mathrm{rad}} = d'_{\mathrm{rad}} = 0$, et $d_{\mathrm{ss}} = 8 > 6 = d'_{\mathrm{ss}}$ (\texttt{not\_ineq1\_ineq3\_ineq9\_imp\_ineq4}).

Ajouté le 5 décembre 2026. SGA~3, X~8.7, énonce la semi-continuité inférieure de la \emph{dimension} semi-simple ; la cote démontre celle du \emph{rang} semi-simple~(3) et, la page~36 étant lue \q{résoluble} par la révision du 4 décembre 2026 (passe machine non vérifiée par un lecteur), la semi-continuité supérieure de $d_{\mathrm{rad}}$~(9), mais non~(4), qui n'en est donc pas une conséquence arithmétique. Aucune famille de groupes ayant ces fibres n'est affirmée, et rien n'est démontré sur~(4) elle-même. Le théorème encadré plus haut reste non démontré (\lot{27}{2}{36}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 10 à 14, liens sur un corps de Tsen\piste{45-bands-tsen-field}]\nonverifie
Sur un corps $C_1$, tout lien algébrique, lisse ou non, provient d'un $k$-schéma en groupes, et $H^2(k, L)$ se réduit alors à sa classe neutre.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 11 à 14), par deux principes de réduction pour les gerbes de réalisations. Le deuxième cas suppose une conjugaison des sous-groupes de Cartan infinitésimaux qui n'est pas établie ; en dimension $> 0$, la page annonce \q{trois} cas, le biffe et n'en traite que deux, le troisième ne se lisant que dans deux lignes biffées (lecture de la révision du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur). Mathlib n'a pas les liens ni la cohomologie non abélienne de degré~$2$. On se reportera aux notes de Grothendieck (\lot{45}{1}{10}).\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 3 à 10, forme corrigée par l'édition, surjectivité en $H^1$ en dimension un\piste{45-h1-surjectivity-dim-one}]\nonverifie
Soit $k$ un corps tel que $\mathrm{Br}(k') = 0$ pour toute extension finie séparable $k'/k$. Pour tout épimorphisme $G \to G'$ de schémas en groupes algébriques sur $k$, non nécessairement lisses ni linéaires, à noyau non nécessairement commutatif, l'application $H^1(k, G) \to H^1(k, G')$ de cohomologie plate est surjective.
\end{theoreme*}
\end{encadre}
{\small La page suppose $\mathrm{cd}(k) \leq 1$ dans le théorème ; l'hypothèse sur les groupes de Brauer, la dimension $\leq 1$ au sens de Serre, est celle du lemme~5 de la page~9, qui la pose pour toute \q{extension séparable finie} (lecture de la révision du 4 décembre 2026 sur le fac-similé, vérifiée sur le fac-similé par le lecteur, Michel Hua, \#35, 5 décembre 2026, là où celle du 18 octobre lisait \q{radicielle}) ; la reporter dans le théorème est de l'édition (\lot{45}{1}{9}). Les feuillets en esquissent une démonstration incomplète (pages 3 à 9). Le lemme~4 invoque une conjugaison des sous-algèbres de Cartan qui n'est pas établie et qui tombe en défaut en général en caractéristique~$p$, et l'énoncé de la page~9 conclut que $H^1(k,G) \to H^1(k,G')$ est un épimorphisme pour tout épimorphisme $G \to G'$ de groupes algébriques sur~$k$. Mathlib n'a pas la cohomologie plate des schémas en groupes. On se reportera aux notes de Grothendieck (\lot{45}{1}{3}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 13, principe d'identité et lemme~B\piste{55-lemma-b-identity-principle}]\nonverifie
Soit $X$ un espace annelé quasi-compact, de faisceau structural cohérent et d'anneaux locaux noethériens, qui vérifie un principe d'identité : pour tout Idéal cohérent $J$ et tout point $y$ de $Y = \mathrm{Supp}(\mathcal O/J)$ où $\mathcal O_{Y,y}$ est intègre, il existe un voisinage ouvert $U$ de $y$ dans $Y$ sur lequel toute section nulle près de $y$ est nulle. Alors toute suite croissante de sous-faisceaux cohérents d'un faisceau cohérent est stationnaire, et $\Gamma(X, \mathcal O_X)$ est noethérien.
\end{theoreme*}
\end{encadre}
{\small La page énonce le lemme~B et son corollaire sans démonstration, et propose les polycylindres analytiques compacts comme cas d'application, peut-être sous une condition, \q{dont le bord est loc.\ connexe}, mots douteux lus par la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; le passage au corollaire par le lemme~A est de la lecture. Mathlib n'a pas les faisceaux cohérents sur un espace annelé, et le pas central, celui où sert le principe d'identité, n'est pas vérifié en Lean ; lu pour un espace annelé quelconque, l'énoncé est faux (remarque ci-dessous), mais il reste ouvert dans le cadre de la page. Lean vérifie ce qui entoure ce pas, énoncé ci-dessous. On se reportera aux notes de Grothendieck (\lot{55}{1}{13}).\par}

\begin{encadre}
\begin{theoreme*}[D'après la page 13, forme réduite par l'édition, le lemme~B moins le principe d'identité\piste{55-lemma-b-identity-principle}]\verifie{AlgebraicGeometry/Folder55}
Soient $X$ un espace quasi-compact et $(S_k)_{k \in \mathbf N}$ une suite croissante de sous-faisceaux d'un préfaisceau d'ensembles sur $X$. On suppose qu'en chaque point $x$ les germes des $S_k$ se stabilisent, et que cette stabilisation se propage uniformément : pour tout $x$ et tout $k$, il existe un voisinage ouvert $W$ de $x$ tel que tout $S_l$, $l \geq k$, qui a en $x$ les mêmes germes que $S_k$, coïncide avec $S_k$ sur $W$. Alors la suite $(S_k)$ est stationnaire. Sans l'hypothèse d'uniformité, la conclusion tombe en défaut. Enfin, si les idéaux de type fini $I$ d'un anneau $A$ s'envoient de façon croissante sur des objets $\widetilde I$ d'une classe où toute suite croissante est stationnaire, avec $\Gamma(\widetilde I) = I$, alors $A$ est noethérien.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Un sous-faisceau est ici une famille d'ensembles de sections, stable par restriction et locale : une section y appartient dès qu'elle y appartient localement. En chaque point $x$, on prend l'indice $k_x$ où les germes se stabilisent, puis le voisinage $W_x$ que donne l'uniformité pour $k_x$ : sur $W_x$, tous les $S_l$, $l \geq k_x$, coïncident avec $S_{k_x}$. Par quasi-compacité, un nombre fini de $W_x$ recouvrent $X$ ; soit $K$ le plus grand des $k_x$ correspondants. Pour $l \geq K$, une section de $S_l$ sur un ouvert $U$ appartient, sur chaque $U \cap W_x$, à $S_l = S_{k_x} \subset S_K$, donc à $S_K$ par localité : la suite est stationnaire à partir de $K$. La stabilisation des germes est ce que donne l'hypothèse~(iv) : la fibre d'un faisceau cohérent est un module de type fini sur l'anneau noethérien $\mathcal O_{X,x}$, où toute suite croissante de sous-modules est stationnaire. Pour le contre-exemple, on prend le compactifié d'Alexandrov $\mathbf N \cup \{\infty\}$, le faisceau de toutes les fonctions à valeurs dans $\{0, 1\}$, et pour $S_k$ les fonctions qui ne valent $1$ qu'aux points $0, \ldots, k-1$. En un entier $n$, les germes sont constants à partir de $k = n + 1$ ; en $\infty$, une section de $S_k$ est nulle sur le voisinage ouvert obtenu en retirant les points $0, \ldots, k-1$, et les germes sont tous ceux de $S_0$. Pourtant la fonction indicatrice de $\{k\}$ est dans $S_{k+1}$ et pas dans $S_k$ : les sous-faisceaux s'accumulent en $\infty$, ce que le principe d'identité est là pour interdire. Pour le corollaire, une suite croissante d'idéaux de type fini $I_k$ donne la suite croissante des $\widetilde{I_k}$, stationnaire, et $I_k = \Gamma(\widetilde{I_k})$ l'est aussi ; la condition des chaînes ascendantes sur les idéaux de type fini suffit à rendre $A$ noethérien. Les noms sont \texttt{stationary\_of\_locally\_stationary} (le pas de quasi-compacité), \texttt{stationary\_of\_germs} (le lemme~B sous l'hypothèse d'uniformité), \texttt{germs\_stabilize\_of\_noetherian} (le rôle de (iv)), \texttt{not\_stationary\_without\_uniformity} (le contre-exemple) et \texttt{isNoetherianRing\_of\_tilde} (le corollaire), dans \href{\leanblob/AlgebraicGeometry/Folder55.lean}{\texttt{Folder55.\allowbreak{}lean}}. Ne sont pas démontrés : que le principe d'identité~(v) entraîne l'hypothèse d'uniformité, ce qui demanderait les faisceaux cohérents, les supports des $\mathcal O/\mathcal J$ et une décomposition primaire dans les fibres, et que le lemme~A fournisse $I \mapsto \widetilde I$ avec $\Gamma(\widetilde I) = I$. Le principe~(v) ne parle que des sections sur un voisinage $U$ fixé, pas sur les ouverts plus petits où vivent les sous-faisceaux qui s'accumulent.\par}
{\small \emph{Remarque.} Sur un espace annelé quelconque, le principe~(v) ne suffit pas, et le lemme~B, lu dans cette généralité, est faux. Soient $k$ un corps, $D = k[[t]]$ et $K = k((t))$. L'espace a un point $\infty$ et, pour chaque $n$, quatre points $c_n, e_n, o_n, d_n$ ; un ouvert qui contient $c_n$ contient $o_n$ et $d_n$, un ouvert qui contient $e_n$ contient $o_n$, et un ouvert qui contient $\infty$ contient l'un des $B_N = \{\infty\} \cup \{d_n\}_n \cup \{c_n, e_n, o_n\}_{n \geq N}$. Les fibres du faisceau structural sont $k$ en $\infty$ et en $e_n$, le nœud $D \times_k D$ en $c_n$, et $K$ en $o_n$ et $d_n$. Les conditions (i), (ii), (iv) et (v) sont satisfaites, et les Idéaux $\mathcal G_j$ des sections nulles en $\infty$, en tous les $d_n$ et sur les morceaux d'indice $n \geq j$, tous de germe nul en $\infty$, forment une suite croissante jamais stationnaire : (v) vaut sur chaque $B_M$, et pourtant $\Gamma(B_M, \mathcal G_j) = 0$ alors que $\mathcal G_j \neq 0$ sur $B_M$ pour $j > M$. Lean (\href{\leanblobmain/AlgebraicGeometry/Folder55LemmaB.lean}{\texttt{Folder55LemmaB.\allowbreak{}lean}}) démontre la partie topologique et sur les sections, les anneaux restant abstraits : quasi-compacité (\texttt{instCompactSpacePt}), $\mathcal O$ et les $\mathcal G_j$ comme sous-faisceaux stables par les opérations (\texttt{O\_mul\_mem}, \texttt{G\_mul\_mem}), (v) pour $\mathcal O$ en $\infty$ (\texttt{rigid}, \texttt{identity\_principle}), la non-stationnarité (\texttt{G\_not\_stationary}) et l'échec de l'uniformité du théorème précédent (\texttt{G\_not\_uniform}, \texttt{identity\_principle\_not\_enough}). Depuis le 22 novembre 2026, quatre fichiers de plus (\texttt{Folder55Sheaf}, \texttt{Folder55Generation}, \texttt{Folder55Coherent}, \texttt{Folder55Ideals}) démontrent que $\mathcal O$ est un faisceau d'anneaux cohérent (\texttt{isCoherent\_O}, étiquette 01BV du Stacks Project), que toutes ses fibres sont noethériennes (\texttt{isNoetherianRing\_stalk}) et que les $\mathcal G_j$ sont cohérents (\texttt{Gmod\_isCoherent}) ; \texttt{lemmeB\_counterexample} rassemble le tout, avec les seuls axiomes usuels. Le fichier \href{\leanblobmain/AlgebraicGeometry/Folder55Quotients.lean}{\texttt{Folder55Quotients.\allowbreak{}lean}} construit, pour tout Idéal $\mathcal J$, le faisceau d'anneaux $\mathcal O/\mathcal J$, avec sa propriété universelle (\texttt{quotMap\_universal}), comme conoyau de $\mathcal J \to \mathcal O$ dans les faisceaux de groupes abéliens et de $\mathcal O$-modules (\texttt{isColimit\_cokernelCofork\_mod}), de fibres $\mathcal O_x/\mathcal J_x$ (\texttt{stalkQuotientEquiv}) et de support fermé (\texttt{isClosed\_Supp}), et démontre (v) pour tout Idéal de type fini, donc pour tout Idéal cohérent (\texttt{identity\_principle\_quotient}). En un point $y \neq \infty$, (v) vaut pour tout faisceau, $y$ ayant un plus petit voisinage ouvert. En $\infty$, la fibre $k$ est un corps, si bien que $\infty \in \operatorname{Supp} \mathcal O/\mathcal J$ force $\mathcal J_\infty = 0$ ; les générateurs locaux de $\mathcal J$, en nombre fini, s'annulent alors sur un même $B_M$, où $\mathcal O/\mathcal J = \mathcal O$. L'hypothèse que $\mathcal O_{Y,y}$ soit intègre ne sert pas. \texttt{lemmeB\_counterexample\_v} rassemble (i), (ii), (iv), (v) pour tout Idéal cohérent et la suite non stationnaire des $\mathcal G_j$ : le contre-exemple est entièrement formalisé. Seul l'espace annelé $Y = (\operatorname{Supp} \mathcal O/\mathcal J, \mathcal O/\mathcal J)$ n'est pas construit pour lui-même : (v) est énoncé sur $X$, $\mathcal O/\mathcal J$ tenant lieu de l'image directe de $\mathcal O_Y$. Ce contre-exemple porte sur la lecture abstraite du lemme, non sur la page : dans le cadre de la page, espaces analytiques ou schémas noethériens, à fixer sur le fac-similé, le lemme~B reste ouvert, et la piste garde son statut.\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 15 à 21, rigidité infinitésimale de $\varphi^\sharp$, forme affine\piste{91-hom-unramified-rigidification}]
Soient $R$ un anneau, $B$, $C'$ et $D'$ des $R$-algèbres, $I \subset C'$ un idéal de carré nul et $\psi : C' \to D'$ un morphisme de $R$-algèbres. Soient $u, u' : B \to C'$ deux morphismes de $R$-algèbres égaux modulo $I$ et tels que $\psi u = \psi u'$. Si toute $u$-dérivation $R$-linéaire $B \to I$ annulée par $\psi$ est nulle, alors $u = u'$.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} La différence $u - u'$ est une $u$-dérivation à valeurs dans $I$, puisque $I^2 = 0$, et $\psi$ l'annule. Voir \texttt{eq\_of\_comp\_eq\_of\_rigid} dans \href{\leanblobmain/AlgebraicGeometry/Folder91HomUnramified.lean}{\texttt{Folder91HomUnramified.\allowbreak{}lean}}, ainsi que \texttt{exists\_unique\_lift\_of\_surjective}, le carré cartésien de la page~19, et \texttt{obstruction\_vanishes\_of\_admitted}, la condition~7° des pages 19 et~20, où les deux pas que la page admet sont pris pour hypothèses.

C'est l'unicité des relèvements le long de $\varphi^\sharp : \mathrm{Hom}_S(X, Y; \varphi) \to \mathrm{Hom}_S(Z, Y)$, la non-ramification formelle, sous la forme de la surjectivité de $M_v \to M_u$ qui découpe le sous-foncteur ouvert de la page~15. Ne sont pas formalisés : le foncteur $\mathrm{Hom}_S(X, Y)$ comme espace algébrique et l'ouverture de $\mathrm{Hom}_S(X, Y; \varphi)$, la représentabilité de $\varphi^\sharp$ par des morphismes non ramifiés énoncée page~16, et les deux pas admis de la condition~7°. On se reportera aux notes de Grothendieck (\lot{91}{1}{15}).\par}

\begin{encadre}
\begin{enonce}[D'après la page 53, la restriction de Weil le long d'un morphisme fini localement libre\piste{91-weil-restriction-finite-etale-criterion}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder91WeilRestrictionEtale}
Soient $S$ un schéma, $t : T \to U$ un morphisme fini localement libre et $x : T' \to T$ un morphisme, objets du gros site fppf de~$S$, et $\mathrm{Res}_{T/U}(T')$ le foncteur $V \mapsto \mathrm{Hom}_T(V \times_U T, T')$ sur ce site.
\begin{enumerate}
\item $\mathrm{Res}_{T/U}(T')$ est un espace algébrique sur~$S$.
\item Si $x$ est étale, la projection $\mathrm{Res}_{T/U}(T') \to U$ est étale.
\item Pour $g : T'' \to T'$ étale, le morphisme $\mathrm{Res}_{T/U}(T'') \to \mathrm{Res}_{T/U}(T')$ induit par~$g$ est représentable par des espaces algébriques et étale.
\end{enumerate}
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} Un morphisme du site fini, plat et localement de présentation finie est fini localement libre comme morphisme d'espaces algébriques (Stacks, étiquettes 02KB et 03ZU ; \texttt{isFiniteLocallyFree\_schemeSpaceMap}). La restriction des scalaires est celle de l'étiquette 05YA. (1) est l'étiquette 05YF (\texttt{isAlgebraicSpace\_weilRestriction}), (2) l'étiquette 05XR (\texttt{isAlgebraicSpace\_isEtale\_weilRestriction}, résultat principal), (3) l'étiquette 05YD (\texttt{isEtale\_weilRestrictionMap}). Aucune hypothèse n'est ajoutée à celles de la page : ni séparation, ni condition sur~$\nu$.

La page énonce, pour $T \to S$ fini localement libre, l'équivalence de quatre conditions : (i) le nombre $\nu(s)$ de points géométriques de $T_s$ est localement constant ; (ii) $\mathrm{Res}_{T/S}$ transforme revêtements finis étales en revêtements finis étales ; (iii) $\mathrm{Res}_{T/S}(T')$ est fini étale pour tout $T'$ fini étale sur~$T$ ; (iv) $\mathrm{Res}_{T/S}(T \sqcup T)$ est fini étale sur~$S$. L'encadré en donne la partie étale, et (3) la moitié étale de~(ii). Ne sont pas formalisés : la finitude de $\mathrm{Res}_{T/U}(T')$ pour $T'$ fini étale quand $\nu$ est localement constant, et le fait qu'il est alors un schéma, les équivalences (i) à (iv), ni le $\pi_0$ relatif des pages~55 à~58. On se reportera aux notes de Grothendieck (\lot{91}{3}{53}).\par}

\part{Surfaces de Riemann, uniformisation et modules des courbes}
\section[Cote 93 : la différence schwarzienne en dérivées divisées]{Cote 93 : la différence schwarzienne en dérivées divisées\protect\verifie{AlgebraicGeometry/Folder93}}\label{sec:93}

\rubrique{Le feuillet} La cote 93, du groupe \q{Géométrie et topologie combinatoire}, étudie la dérivée schwarzienne et les connexions projectives sur une courbe lisse $X$ au-dessus d'une base $S$. Pour deux uniformisantes $t$, $s$, la lecture note $G(t,s) = \bigl(-2\,s'''/s' + 3\,(s''/s')^2\bigr)\,dt^2$. Page~72, la page remplace les dérivées par les opérateurs $D^{(i)}_t = \frac{1}{i!}\frac{d^i}{dt^i}$ sur une base variable, les dérivées de Hasse (Hasse et Schmidt, 1937 \cite{hasseschmidt1937}), observe que $G$ \q{est identiquement nulle en car.~2 et~3} (lecture de la révision du 14 novembre 2026 sur le fac-similé, passe automatique non vérifiée par un lecteur ; on lisait \q{elle a des coeff.~2 et~3}), et prend $G_0 = \frac{1}{12}G$ ; elle fixe le signe par la valeur test $G_0(t, t^3) = \frac{2}{3t^2}\,dt^2$, après un premier essai sur $G_0(t, t^2)$ (\lot{93}{4}{72}). Pages~115 à~117, la mise au net énonce l'invariance par les homographies~(1) et la relation de cocycle~(2) (\lot{93}{6}{115}). Page~120, elle écrit $G(t,s) = 12\,G_0(t,s)$ avec $G_0(t,s) = -D^{(3)}_t s/D^{(1)}_t s + (D^{(2)}_t s/D^{(1)}_t s)^2$ (\lot{93}{6}{120}). Une marge de la page~121, marquée \q{OK}, dit que les fonctions annulées par $D^{(1)}$, $D^{(2)}$, $D^{(3)}$ forment $\mathcal O^{(p)}$ si $p \neq 2, 3$ et $\mathcal O^{(p^2)}$ sinon ; la Proposition des pages~121 à~123 en tire la rigidité locale (\lot{93}{7}{121}, \lot{93}{7}{123}). On démontre ici le noyau algébrique de ces pages dans le modèle local $R[X]$, sur un anneau commutatif quelconque : la formule $G = 12\,G_0$, la relation de cocycle, l'invariance par les homographies, les deux valeurs tests, la description de la marge de la page~121, le fait qu'en caractéristique $2$ et $3$ une translation par une puissance $p$-ième change $G_0$, et la rigidité de la Proposition des pages~121 à~123 dans l'anneau tronqué $A[T]/(T^n)$, c'est-à-dire pour $\alpha = 0$.

\rubrique{Contexte} Le titre d'inventaire du dossier est \emph{Connexions de Gauss-Manin et équations de Picard-Fuchs. Opération de Cartier}, et la cote ouvre ici l'axe des connexions, de la $p$-courbure et de la monodromie. Une connexion $\nabla$ sur un fibré $E$ est une règle pour dériver ses sections le long d'un champ de vecteurs~$D$. Sur les nombres complexes, elle est à courbure nulle quand $E$ admet localement une base de sections de dérivée nulle ; prolongées le long d'un lacet, ces sections reviennent transformées, et cette transformation est la monodromie. Sur une famille de variétés, la cohomologie des fibres porte une connexion canonique, celle de Gauss--Manin : les pages~161 à~166 la construisent d'après Katz et Oda (1968) \cite{katzoda1968}, et les pages~218 à~220 en tracent un plan. En caractéristique $p$, le composé de $D$ avec lui-même $p$ fois est encore une dérivation, notée $D^{[p]}$, et la $p$-courbure mesure l'écart entre $\nabla(D)^p$ et $\nabla(D^{[p]})$. La page~188 énonce que les connexions de courbure et de $p$-courbure nulles sont celles qui proviennent d'un module sur le quotient de Frobenius~$X'$ : c'est la descente de Cartier, sous la forme que lui donne Katz (1970) \cite{katz1970}, §5. Les pages~193 et~194 demandent si une connexion définie sur les entiers, de $p$-courbure nulle pour presque tout~$p$, a une monodromie finie ; c'est la conjecture de Grothendieck--Katz, démontrée par Katz (1972) \cite{katz1972} pour les connexions de Gauss--Manin et ouverte en général. La descente de Cartier est formalisée quand l'anneau a une coordonnée : sur le fibré trivial, puis sur un module quelconque et en plusieurs variables, en particulier sur une algèbre munie de coordonnées de Frobenius, comme une algèbre étale sur un anneau de polynômes, sous la forme \q{les sections horizontales engendrent} ; la remarque des pages~193 et~194 l'est en rang un, avec la formule de Jacobson qui calcule la $p$-courbure, puis, à titre d'illustration, sur le fibré trivial de rang quelconque, avec trois exemples calculés en rang deux ; la conjecture est énoncée plus bas. Les autres énoncés démontrés portent sur les connexions projectives d'une courbe : une connexion projective désigne les coordonnées locales qui se déduisent les unes des autres par des homographies, et la différence schwarzienne $G(t, s)$ mesure l'écart entre les structures définies par $t$ et par~$s$. S'y ajoute le morphisme dérivé des pages~233 à~235, qui compare les complexes de De~Rham de deux relèvements.

Le même axe traverse trois cotes sans section propre. La cote~162-5 (partie \q{Catégories et foncteurs}) place les connexions intégrables et les groupes formels dans le cadre des catégories formelles, et y compare un complexe de De~Rham à un complexe de Hochschild dans la catégorie dérivée. La cote~60 (partie \q{Cohomologie étale et $\ell$-adique}) lit la monodromie locale d'un faisceau $\ell$-adique sur une courbe dans sa représentation de Weil--Deligne. La cote~34 (partie \q{Groupes fondamentaux et théorie de Galois}) décrit la monodromie modérée d'une famille dégénérée en caractéristique résiduelle~$p$, sur une base de dimension quelconque.

\rubrique{Conventions} $R$ est un anneau commutatif et $X$ joue le rôle de l'uniformisante $t$. Pour $f \in R[X]$, $D^{(k)} f$ est la dérivée de Hasse, définie sans division par $k!$ par $D^{(k)} X^n = \binom nk X^{n-k}$ ; on a $k!\,D^{(k)} f = f^{(k)}$. On pose
\[
N(f) = (D^{(2)} f)^2 - D^{(3)} f \cdot D^{(1)} f, \qquad G_0(f) = N(f)\,(D^{(1)} f)^{-2},
\]
où l'inverse est pris quand $D^{(1)} f$ est inversible (Lean utilise \texttt{Ring.\allowbreak{}inverse}, qui vaut $0$ sinon). Ainsi $G_0(f)$ est le coefficient de $dt^2$ dans $G_0(t, f)$, et $N(f)$ est ce coefficient débarrassé de son dénominateur. On note de même $N_{\mathrm{cl}}(f) = 3\,(f'')^2 - 2\,f''' f'$ et $G(f) = N_{\mathrm{cl}}(f)\,(f')^{-2}$. Pour $s, u \in R[X]$, $s \circ u$ est le polynôme composé. On dit que $f$ est \emph{tué} si $D^{(1)} f = D^{(2)} f = D^{(3)} f = 0$. On note $f_i$ le coefficient de $X^i$ dans $f$.

\rubrique{Énoncés}

\begin{enonce}[Page 120, le facteur $12$\piste{93-integral-schwarzian-level-p2}]
Pour tout $f \in R[X]$, $N_{\mathrm{cl}}(f) = 12\,N(f)$ et $G(f) = 12\,G_0(f)$.
\end{enonce}

\begin{proof}
On a $f' = D^{(1)} f$, $f'' = 2\,D^{(2)} f$ et $f''' = 6\,D^{(3)} f$ (par un lemme de mathlib sur les dérivées de Hasse). Donc $3\,(f'')^2 - 2\,f''' f' = 12\,(D^{(2)} f)^2 - 12\,D^{(3)} f\,D^{(1)} f$. La seconde égalité s'en déduit en multipliant par $(f')^{-2}$.
\end{proof}

\begin{lemme}\label{lem:93-chaine}
Pour $s, u \in R[X]$, en notant $s_i = (D^{(i)} s) \circ u$ et $u_i = D^{(i)} u$ :
\[
D^{(1)}(s \circ u) = s_1 u_1, \quad
D^{(2)}(s \circ u) = s_1 u_2 + s_2 u_1^2, \quad
D^{(3)}(s \circ u) = s_1 u_3 + 2\,s_2 u_1 u_2 + s_3 u_1^3 .
\]
\end{lemme}

\begin{proof}
Les trois identités sont additives en $s$ et valent pour $s$ constant. On les démontre ensemble par récurrence sur les monômes, en passant de $s$ à $Xs$. On a $(Xs) \circ u = u \cdot (s \circ u)$, et la formule de Leibniz $D^{(k)}(fg) = \sum_{i+j=k} D^{(i)} f\, D^{(j)} g$ donne, avec $D^{(1)}X = 1$ et $D^{(2)}X = D^{(3)}X = 0$, $D^{(1)}(Xs) = s + X D^{(1)}s$, $D^{(2)}(Xs) = D^{(1)}s + X D^{(2)}s$, $D^{(3)}(Xs) = D^{(2)}s + X D^{(3)}s$. On développe les deux membres par Leibniz et l'hypothèse de récurrence ; ils coïncident comme polynômes en $u$, les $u_i$, $s \circ u$ et les $s_i$.
\end{proof}

\begin{enonce}[Pages 115 à 117, la relation de cocycle\piste{93-integral-schwarzian-level-p2}]
Pour $s, u \in R[X]$ :
\begin{enumerate}
\item $N(s \circ u) = N(s) \circ u \cdot (D^{(1)} u)^4 + \bigl((D^{(1)} s) \circ u\bigr)^2 N(u)$, sans hypothèse ;
\item si $D^{(1)} s$ et $D^{(1)} u$ sont inversibles, $G_0(s \circ u) = G_0(s) \circ u \cdot (D^{(1)} u)^2 + G_0(u)$.
\end{enumerate}
De plus $N(X) = 0$, donc $G_0(X) = 0$.
\end{enonce}

\begin{proof}
(1) On reporte les formules du lemme~\ref{lem:93-chaine} dans $N(s \circ u)$. Avec les notations du lemme,
\[
(s_1 u_2 + s_2 u_1^2)^2 - (s_1 u_3 + 2 s_2 u_1 u_2 + s_3 u_1^3)\, s_1 u_1 = u_1^4 (s_2^2 - s_3 s_1) + s_1^2 (u_2^2 - u_3 u_1),
\]
les termes croisés $\pm 2 s_1 s_2 u_1^2 u_2$ se compensant. (2) On a $D^{(1)}(s \circ u) = s_1 u_1$ ; $s_1$ est inversible comme image de l'inversible $D^{(1)} s$ par l'homomorphisme $f \mapsto f \circ u$, qui envoie l'inverse de $(D^{(1)} s)^2$ sur l'inverse de $s_1^2$. On divise~(1) par $(s_1 u_1)^2$.
\end{proof}

\begin{remarque}
Là où $6$ est inversible, la relation de cocycle et l'invariance par les homographies sont les propriétés classiques de la dérivée schwarzienne, qui porte le nom de H.~A.~Schwarz. Dans~(2), $G_0(s) \circ u \cdot (D^{(1)} u)^2$ est le coefficient de $dt^2$ dans $G_0(u, s \circ u)$, puisque $du = D^{(1)}u\,dt$ ; l'énoncé est donc la relation $G_0(t, r) = G_0(t, u) + G_0(u, r)$ pour $r = s \circ u$. La forme~(1) n'utilise aucune hypothèse d'inversibilité : la relation de cocycle est une identité entre polynômes des coefficients, valable sur $\mathbf Z$ et donc sur toute base, en caractéristique~$2$ et~$3$ comprises. L'inversibilité ne sert qu'à diviser.
\end{remarque}

\begin{enonce}[Page 115, invariance par les homographies\piste{93-integral-schwarzian-level-p2}]
Soient $s, p, q \in R[X]$ avec $s\,q = p$ et $D^{(2)} p = D^{(3)} p = D^{(2)} q = D^{(3)} q = 0$. Alors $q^2 N(s) = 0$. En particulier, si $a, b, c, d \in R[X]$ sont tués, si $cX + d$ est inversible et si $s\,(cX + d) = aX + b$, alors $G_0(s) = 0$ ; c'est le cas pour $a, b, c, d \in R$.
\end{enonce}

\begin{proof}
On applique $D^{(2)}$ et $D^{(3)}$ à $s\,q = p$ par Leibniz : $D^{(2)}s\,q + D^{(1)}s\,D^{(1)}q = 0$ et $D^{(3)}s\,q + D^{(2)}s\,D^{(1)}q = 0$. Alors
\[
q^2 N(s) = D^{(2)}s\,q\,\bigl(D^{(2)}s\,q + D^{(1)}s\,D^{(1)}q\bigr) - D^{(1)}s\,q\,\bigl(D^{(3)}s\,q + D^{(2)}s\,D^{(1)}q\bigr) = 0 .
\]
Si $a$ est tué, Leibniz donne $D^{(2)}(aX) = D^{(1)}a = 0$ et $D^{(3)}(aX) = D^{(2)}a = 0$ ; les hypothèses valent donc pour $p = aX + b$ et $q = cX + d$. Si $q$ est inversible, $N(s) = 0$, d'où $G_0(s) = 0$. Les constantes sont tuées.
\end{proof}

\begin{enonce}[Page 72, les valeurs tests]
Dans $R[X]$, $N(X^2) = 1$ et $D^{(1)}(X^2) = 2X$ ; $N(X^3) = 6X^2$ et $D^{(1)}(X^3) = 3X^2$. Donc $G_0(t, t^2) = \frac{1}{4t^2}\,dt^2$ là où $2$ est inversible, et $G_0(t, t^3) = \frac{2}{3t^2}\,dt^2$ là où $3$ est inversible.
\end{enonce}

\begin{proof}
$D^{(k)} X^n = \binom nk X^{n-k}$. Pour $X^2$ : $D^{(2)} = 1$, $D^{(3)} = 0$. Pour $X^3$ : $D^{(1)} = 3X^2$, $D^{(2)} = 3X$, $D^{(3)} = 1$, et $9X^2 - 3X^2 = 6X^2$.
\end{proof}

\begin{enonce}[Marge de la page 121, les fonctions tuées\piste{93-integral-schwarzian-level-p2}]
Soit $R$ de caractéristique $p$ première.
\begin{enumerate}
\item $f \in R[X]$ est tué si et seulement si, pour tout $n$ tel que le coefficient de $X^n$ dans $f$ soit non nul, $p$ divise $n$ si $p > 3$, $4$ divise $n$ si $p = 2$, $9$ divise $n$ si $p = 3$.
\item Si $u$ est tué, tout polynôme $f \circ u$ est tué ; c'est le cas des polynômes en $X^p$ ($p > 3$), en $X^4$ ($p = 2$), en $X^9$ ($p = 3$).
\item Si $p = 2$, $D^{(1)}(X^2) = 0$, $D^{(1)}(X + X^2) = 1$ et $G_0(X + X^2) = 1$.
\item Si $p = 3$, $D^{(1)}(X^3) = D^{(2)}(X^3) = 0$, $D^{(3)}(X^3) = 1$, $D^{(1)}(X + X^3) = 1$ et $G_0(X + X^3) = -1$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Le coefficient de $X^n$ dans $D^{(k)} f$ est $\binom{n+k}{k}$ fois celui de $X^{n+k}$ dans $f$ ; donc $D^{(k)} f = 0$ si et seulement si $\binom nk a_n = 0$ pour tout $n$, où $a_n$ est le coefficient de $X^n$. Dans un anneau de caractéristique $p$, un entier $c$ non divisible par $p$ est inversible, car il l'est dans $\mathbf F_p$ ; donc $\binom nk a_n = 0$ équivaut à $p \mid \binom nk$ ou $a_n = 0$. Ainsi $f$ est tué si et seulement si $p$ divise $n$, $\binom n2$ et $\binom n3$ pour tout $n$ tel que $a_n \neq 0$. Le théorème de Lucas (\texttt{Choose.\allowbreak{}choose\_modEq\_choose\_mod\_mul\_choose\_div\_nat} de Mathlib) donne $\binom nk \equiv \binom{n \bmod p}{k \bmod p}\binom{\lfloor n/p\rfloor}{\lfloor k/p\rfloor} \pmod p$. Si $p > 3$ et $p \mid n$, cela vaut $\binom 0k = 0$ pour $k = 2, 3$ : la condition se réduit à $p \mid n$. Si $p = 2$ : $\binom n2 \equiv \lfloor n/2\rfloor$ quand $n$ est pair, donc $2 \mid n$ et $2 \mid \binom n2$ équivalent à $4 \mid n$, et alors $\binom n3 \equiv \binom 01 \lfloor n/2 \rfloor = 0$. Si $p = 3$ : $\binom n3 \equiv \lfloor n/3\rfloor$ quand $3 \mid n$, donc $3 \mid n$ et $3 \mid \binom n3$ équivalent à $9 \mid n$, et alors $\binom n2 \equiv \binom 02 = 0$. (2) Par le lemme~\ref{lem:93-chaine}, les trois dérivées de $f \circ u$ sont des combinaisons de $u_1$, $u_2$, $u_3$, nuls ; et $X^m$ est tué par~(1). (3) et (4) sont des calculs de coefficients binomiaux : $N(X + X^2) = 1$ sur tout anneau et $D^{(1)}(X + X^2) = 1 + 2X$ ; $N(X + X^3) = 6X^2 - 1$ et $D^{(1)}(X + X^3) = 1 + 3X^2$.
\end{proof}

\begin{remarque}
La vérification confirme la page~120 sans hypothèse sur la base : $G = 12\,G_0$ est une identité sur $\mathbf Z$, et $G_0$ est défini partout, en caractéristique~$2$ et~$3$ comprises. La relation de cocycle vaut sous la forme~(1), sans dénominateur ; l'invariance par les homographies ne demande que $D^{(2)}$ et $D^{(3)}$ nuls sur le numérateur et le dénominateur, ce qui couvre les homographies à coefficients dans $\mathcal O'$, les fonctions tuées, en toute caractéristique. La valeur test de la page~72 est confirmée, $G_0(t, t^3) = \frac{2}{3t^2}\,dt^2$, ainsi que la correction de la lecture pour le premier essai : $G_0(t, t^2) = \frac{1}{4t^2}\,dt^2$, là où la page écrit $\frac{1}{2t}\,dt^2$. Dans le modèle local, la marge de la page~121 est exacte : les fonctions tuées sont les polynômes en $X^p$ si $p > 3$, en $X^4$ si $p = 2$, en $X^9$ si $p = 3$. Les points~(3) et~(4) montrent que ce niveau $p^2$ est nécessaire pour l'invariance : en caractéristique~$2$, $t^2$ a une différentielle nulle mais la translation $t \mapsto t + t^2$ donne $G_0 = dt^2$ ; en caractéristique~$3$, $t \mapsto t + t^3$ donne $G_0 = -dt^2$. Le groupe qui laisse $G_0$ invariant n'est donc pas celui des homographies à coefficients dans $\mathcal O^{(p)}$ pour $p = 2, 3$. Ces énoncés portent sur l'invariance ; la rigidité réciproque est traitée plus bas dans l'anneau tronqué. Le cadre est $R[X]$ : les unités de $R[X]$ sont rares, et l'hypothèse \q{$D^{(1)}$ inversible} n'y est satisfaite que pour des $f$ particuliers ; les formes sans dénominateur, (1) du cocycle et $q^2 N(s) = 0$, n'ont pas cette limite. Le passage aux séries formelles, à $A[T]/(T^{p^N} - \alpha)$ pour $\alpha \neq 0$ ou à une courbe lisse n'est pas formalisé.
\end{remarque}

\noindent\emph{Le modèle tronqué.} La Proposition des pages~121 à~123 porte sur $B = A[T]/(T^{p^N} - \alpha)$, et la page se ramène d'abord à $\alpha = 0$ (\lot{93}{7}{122}). On travaille dans $B_n = A[T]/(T^n)$, en écrivant ses éléments comme classes de polynômes $s \in A[X]$. Comme $t$ est nilpotent dans $B_n$, un élément de $B_n$ est inversible si et seulement si son terme constant l'est ; $D^{(1)} s$ est donc inversible dans $B_n$ si et seulement si $s_1 \in A^*$. Le lemme suivant dit que, pour $n = p^N > 3$ en caractéristique $p$, la condition $G_0(t, s) = 0$ dans $B_n$ s'écrit $X^n \mid N(s)$. L'énoncé de rigidité est formulé dans $A[X]$ avec ces deux traductions.

\begin{lemme}\label{lem:93-tronque}
Soit $A$ de caractéristique $p$ première et $n = p^N$. Pour $k < n$ et $g \in A[X]$, $D^{(k)}(X^n g) = X^n D^{(k)} g$. Si $n > 3$, $X^n$ divise $N(s + X^n g) - N(s)$ pour tous $s, g \in A[X]$.
\end{lemme}

\begin{proof}
La première assertion est l'énoncé général rappelé à la suite de la démonstration : par Leibniz, elle revient à la nullité des $D^{(i)}(X^n)$ pour $0 < i < p^N$. Si $n > 3$, on l'applique à $k = 1, 2, 3$ : $D^{(k)}(s + X^n g) = D^{(k)} s + X^n D^{(k)} g$, et en développant, $N(s + X^n g) - N(s)$ est $X^n$ fois $2\,D^{(2)}s\,D^{(2)}g + X^n (D^{(2)}g)^2 - D^{(3)}s\,D^{(1)}g - D^{(3)}g\,D^{(1)}s - X^n D^{(3)}g\,D^{(1)}g$.
\end{proof}
\generalpool{CommutativeAlgebraToolkit}{HasseDerivXPowMul}

\begin{enonce}[Page 122, le premier terme non affine\piste{93-integral-schwarzian-level-p2}]
Soient $A$ un anneau commutatif, $s \in A[X]$, $a, b, c, d \in A$, $q = cX + d$ et $r = s\,q$.
\begin{enumerate}
\item $q\,N(s) = D^{(2)} s \cdot D^{(2)} r - D^{(1)} s \cdot D^{(3)} r$.
\item Si $X^{j+3}$ divise $r - (aX + b)$, le coefficient de $X^j$ dans $q\,N(s)$ est $-\binom{j+3}{3}\, s_1\, r_{j+3}$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) On a $D^{(1)} q = c$ et $D^{(2)} q = D^{(3)} q = 0$, donc par Leibniz $D^{(2)} r = D^{(2)}s\,q + c\,D^{(1)}s$ et $D^{(3)} r = D^{(3)}s\,q + c\,D^{(2)}s$. Alors $D^{(2)} s \cdot D^{(2)} r - D^{(1)} s \cdot D^{(3)} r = q\,\bigl((D^{(2)}s)^2 - D^{(3)}s\,D^{(1)}s\bigr)$, les termes en $c$ se compensant. (2) Soit $e = r - (aX + b)$. Les dérivées $D^{(2)}$ et $D^{(3)}$ tuent $aX + b$, donc $D^{(k)} r = D^{(k)} e$ pour $k = 2, 3$. Le coefficient de $X^i$ dans $D^{(k)} e$ est $\binom{i+k}{k} e_{i+k}$, nul si $i + k < j + 3$. Donc $X^{j+1}$ divise $D^{(2)} e$ et $X^j$ divise $D^{(3)} e$, dont le coefficient de $X^j$ est $\binom{j+3}{3} e_{j+3} = \binom{j+3}{3} r_{j+3}$, puisque $j + 3 \geq 2$. Dans~(1), le premier produit n'a pas de terme en $X^j$, et le terme en $X^j$ du second est $(D^{(1)}s)_0 \binom{j+3}{3} r_{j+3} = s_1 \binom{j+3}{3} r_{j+3}$.
\end{proof}

\begin{enonce}[Pages 121 à 123, la rigidité\piste{93-integral-schwarzian-level-p2}]
Soient $A$ un anneau commutatif et $n$ un entier tel que $\binom k3$ soit inversible dans $A$ pour $3 \leq k < n$. Soit $s \in A[X]$ avec $s_1 \in A^*$, et supposons nuls les coefficients de $X^m$ dans $N(s)$ pour $m + 3 < n$ (c'est le cas si $X^n \mid N(s)$). Posons $c = -s_2/s_1$, $b = s_0$, $a = s_1 + c\,s_0$. Alors $a - bc = s_1$ et $X^n$ divise $s\,(cX + 1) - (aX + b)$ : dans $B_n$, $s = (at + b)/(ct + 1)$. En particulier :
\begin{enumerate}
\item si $A$ est de caractéristique $p$ première et $n = p$, sans autre hypothèse sur $A$ ; et si de plus $p > 3$, pour $s_1 \in A^*$, $X^p \mid N(s)$ équivaut à l'existence de $a, b, c \in A$ avec $X^p \mid s\,(cX + 1) - (aX + b)$ ;
\item pour $n = 4$, sur tout anneau $A$ (niveau $p^2$ pour $p = 2$) ;
\item si $A$ est de caractéristique $3$ et $n = 9$ (niveau $p^2$ pour $p = 3$) ;
\item si $A$ est une $\mathbf Q$-algèbre, dans $A[X]$ même : $N(s) = 0$ et $s_1 \in A^*$ entraînent $s\,(cX + 1) = aX + b$.
\end{enumerate}
Plus généralement, si $A$ est de caractéristique $p$, $n = p^N > 3$, $d \in A^*$ et $X^n \mid s\,(cX + d) - (aX + b)$, alors $X^n \mid N(s)$.
\end{enonce}

\begin{proof}
Soit $r = s\,(cX + 1)$, de coefficients $r_0 = s_0 = b$, $r_1 = s_1 + c\,s_0 = a$ et $r_2 = s_2 + c\,s_1 = 0$ ; on a $a - bc = s_1$. On montre par récurrence sur $i < n$ que le coefficient de $X^i$ dans $r - (aX + b)$ est nul. Pour $i \leq 2$ c'est le calcul précédent. Pour $i = j + 3 < n$, l'hypothèse de récurrence dit que $X^{j+3}$ divise $r - (aX + b)$. Les coefficients de $N(s)$ de degré $\leq j$ sont nuls, donc aussi le coefficient de $X^j$ dans $(cX + 1)\,N(s)$ ; par l'énoncé précédent, $\binom{j+3}{3} s_1 r_{j+3} = 0$, et $r_{j+3} = 0$ puisque $\binom{j+3}3$ et $s_1$ sont inversibles. (1) Pour $3 \leq k < p$, $p$ ne divise pas $\binom k3$ : sinon il diviserait $\binom k3 \cdot 3!\,(k-3)! = k!$, d'où $p \leq k$. Un entier premier à $p$ est inversible dans $A$, car il l'est dans $\mathbf F_p$. (2) Seul $k = 3$ intervient, et $\binom 33 = 1$. (3) Pour $k = 3, \dots, 8$, $\binom k3 = 1, 4, 10, 20, 35, 56$, premiers à $3$. (4) $\binom k3 \neq 0$ pour $k \geq 3$, donc inversible dans $\mathbf Q$ et dans $A$ ; les hypothèses valent pour tout $n$, et on prend $n$ plus grand que le degré de $f = s\,(cX + 1) - (aX + b)$ : tous les coefficients de $f$ sont nuls. Pour la dernière assertion, écrivons $s\,q = aX + b + X^n g$ avec $q = cX + d$. Par l'énoncé précédent et le lemme~\ref{lem:93-tronque}, $q\,N(s) = D^{(2)}s \cdot X^n D^{(2)} g - D^{(1)}s \cdot X^n D^{(3)} g$, divisible par $X^n$. Le polynôme $q$, de terme constant $d$ inversible, est premier à $X$, donc à $X^n$ (énoncé général rappelé à la suite de la démonstration) ; donc $X^n$ divise $N(s)$. La réciproque de~(1) en est le cas $N = 1$, $d = 1$.
\end{proof}
\generalpool{CommutativeAlgebraToolkit}{PolynomialIsCoprimeX}

\noindent\emph{L'idée.} Une homographie $(at + b)/(ct + d)$ n'est définie qu'à un scalaire près, et changer ce scalaire multiplie le déterminant $ad - bc$ par un carré. Pour $s = 2t$, le déterminant vaut $2$ à un carré près, et $2$ n'est pas un carré dans $\mathbf F_5$ : on ne peut pas le ramener à~$1$.

\begin{encadre}
\begin{contrexemple}[Page 121, le déterminant\piste{93-integral-schwarzian-level-p2}]
Si $u \in A$ et si $X^3$ divise $uX\,(cX + d) - (aX + b)$ avec $ad - bc = 1$, alors $u$ est un carré dans $A$. En particulier, dans $\mathbf F_5[T]/(T^5)$, $s = 2t$ vérifie $N(s) = 0$ et $D^{(1)} s = 2 \in \mathbf F_5^*$, et $s = (2t + 0)/(0 \cdot t + 1)$, mais $s$ n'est égal à aucune homographie $(at + b)/(ct + d)$ avec $a, b, c, d \in \mathbf F_5$ et $ad - bc = 1$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Les coefficients de $X^0$, $X^1$ donnent $b = 0$ et $a = ud$. Alors $u = u\,(ad - bc) = u^2 d^2 = (ud)^2$. Dans $\mathbf F_5$, $2$ n'est pas un carré (les carrés sont $0$, $1$, $4$), et $X^5 \mid \cdot$ entraîne $X^3 \mid \cdot$. $N(2X) = 0$ car $D^{(2)}$ et $D^{(3)}$ tuent $2X$.
\end{proof}

\begin{remarque}
Dans le modèle tronqué avec $\alpha = 0$, la Proposition des pages~121 à~123 est confirmée sur tout anneau de caractéristique $p$ : l'hypothèse \q{$A$ local, plus généralement $\mathrm{Pic}(A) = 0$} ne sert pas, l'homographie se normalise par $d = 1$ et son déterminant est $s_1$. Cette hypothèse ne sert qu'au passage de $\alpha$ à $0$, démontré plus bas. La démonstration suit la page, avec une différence : au lieu de normaliser $s$ en $t + a t^d + \cdots$ en composant par des homographies, on multiplie $s$ par $cX + 1$ et l'on suit les coefficients de $r = s\,(cX + 1)$ ; l'égalité $q\,N(s) = D^{(2)} s\,D^{(2)} r - D^{(1)} s\,D^{(3)} r$ remplace la relation de cocycle, et le coefficient $a\binom d3$ de la page devient $s_1 \binom{j+3}3 r_{j+3}$ avec $d = j + 3$. Seuls les coefficients de $N(s)$ de degré $< n - 3$ servent. Pour $p = 2$ seul $\binom 33 = 1$ intervient, comme le dit la page~123, et l'énoncé vaut alors sur tout anneau ; pour $p = 3$, les restes $\binom k3 \bmod 3 = 1, 1, 1, 2, 2, 2$ pour $k = 3, \dots, 8$ confirment la colonne de droite de la page~123. L'hypothèse $p > 3$ du point~(1) ne sert pas à l'implication directe, vide pour $n = p \leq 3$ ; elle sert à ce que $D^{(3)}$ passe au quotient $B_p$, ce qui demande $p > 3$, d'où le niveau $p^2$ pour $p = 2, 3$. La normalisation \q{avec $ad - bc = 1$}, ajoutée sur la page~121, est fausse en général : le déterminant est une unité, carré seulement si $s_1$ l'est, et l'énoncé correct porte sur $\mathrm{PGL}_2(A)$. En caractéristique nulle, la conclusion dans $A[X]$ permet $c$ nilpotent : sur $A = \mathbf Q[\varepsilon]/(\varepsilon^2)$, $s = X + \varepsilon X^2$ vérifie $s\,(1 - \varepsilon X) = X$ ; si $A$ est intègre, $c = 0$ et $s$ est affine.
\end{remarque}

{\sloppy\noindent Ces énoncés sont, dans \href{\leanblob/AlgebraicGeometry/Folder93.lean}{\texttt{Folder93.\allowbreak{}lean}} : \texttt{Ncl\_eq} et \texttt{G\_eq} pour le facteur~$12$ ; \texttt{chain}, \texttt{N\_comp} et \texttt{G0\_comp} pour la relation de cocycle ; \texttt{N\_homography}, \texttt{G0\_homography} et \texttt{G0\_homography\_const} pour l'invariance ; \texttt{N\_X\_sq} et \texttt{N\_X\_cube} pour les valeurs tests ; \texttt{killed\_iff}, \texttt{killed\_iff\_of\_gt}, \texttt{killed\_iff\_two}, \texttt{killed\_iff\_three}, \texttt{Killed.\allowbreak{}comp}, \texttt{char\_two} et \texttt{char\_three} pour la marge de la page~121 ; \texttt{hasseDeriv\_X\_pow\_mul} et \texttt{N\_add\_X\_pow\_mul} pour le lemme~\ref{lem:93-tronque} ; \texttt{N\_mul\_lin} et \texttt{step} pour la page~122 ; \texttt{rigidity\_core}, \texttt{rigidity}, \texttt{rigidity\_of\_gt}, \texttt{rigidity\_four}, \texttt{rigidity\_nine}, \texttt{rigidity\_char\_zero}, \texttt{N\_of\_homography\_trunc} et \texttt{rigidity\_iff\_of\_gt} pour la rigidité ; \texttt{det\_one\_square} et \texttt{det\_one\_counterexample} pour le déterminant.\par}

La marge de la page~121 est le seul point où ces énoncés rejoignent la descente de Cartier. En caractéristique $p$, les fonctions de dérivée nulle forment $\mathcal O^{(p)}$, le faisceau des fonctions du quotient de Frobenius, que la descente de Cartier prend pour faisceau de constantes ; la marge demande en outre $D^{(2)}$ et $D^{(3)}$ nuls, et trouve $\mathcal O^{(p^2)}$ pour $p = 2, 3$. Lean le vérifie dans $R[X]$, sans faisceau ni Frobenius relatif.

\subsection*{La $p$-courbure en rang un et la question de la page~193}

Les pages~193 et~194 partent d'une remarque et posent une question (\lot{93}{10}{193}). La remarque : si une connexion définie sur les entiers a une monodromie finie, sa réduction modulo~$p$ est de $p$-courbure nulle pour presque tout~$p$. La question : la réciproque est-elle vraie ? On démontre ici la remarque dans le cas le plus simple, celui d'un fibré de rang un trivial, avec le calcul qui la sous-tend, la formule de Jacobson. La question reste ouverte ; on l'énonce à la fin.

\noindent\emph{Le cadre.} Soient $A$ un anneau commutatif et $D$ une dérivation de $A$, c'est-à-dire une application additive telle que $D(xy) = x\,Dy + y\,Dx$ ; on peut penser à $A = k[x]$ ou $k(x)$ et à $D = d/dx$. On note $\mu_c$ la multiplication par $c \in A$, vue comme un opérateur sur $A$. Une connexion sur le fibré trivial de rang un, dont les sections sont les éléments de $A$, se donne par une $1$-forme $\omega$ : elle dérive une section $f$ le long de $D$ par $\nabla_D f = Df + \omega(D)\,f$. On écrit $a = \omega(D)$, de sorte que $\nabla_D = D + \mu_a$. Une section $y$ est \emph{horizontale} si $\nabla_D y = 0$, soit $Dy + ay = 0$. Sur les nombres complexes, avec $D = d/dx$, les solutions sont les multiples de $\exp(-\int a)$ ; elles sont algébriques quand la monodromie est finie, par exemple pour $a = -\frac{1}{2x}$, où $y = \sqrt x$.

\noindent\emph{Pourquoi la caractéristique $p$.} En itérant la règle de Leibniz, $D^n(xy) = \sum_k \binom nk D^k x\,D^{n-k} y$. Pour $n = p$ premier, les coefficients $\binom pk$ avec $0 < k < p$ sont divisibles par~$p$ ; si $p = 0$ dans $A$, il ne reste que $D^p(xy) = x\,D^p y + y\,D^p x$, et $D^p$ est encore une dérivation. La connexion sait donc dériver le long de $D^p$, par $\nabla_{D^p} = D^p + \mu_{\omega(D^p)}$, et l'on peut comparer cet opérateur à la puissance $p$-ième $(\nabla_D)^p$. La différence
\[
\psi(D) = (\nabla_D)^p - \nabla_{D^p}
\]
est la \emph{$p$-courbure}. Elle commute aux multiplications : c'est une multiplication par un élément de $A$, et non plus un opérateur différentiel. Elle joue le rôle d'un commutateur. La courbure $[\nabla_D, \nabla_{D'}] - \nabla_{[D, D']}$ mesure le défaut de $\nabla$ à respecter le crochet des champs de vecteurs ; $\psi$ mesure son défaut à respecter la puissance $p$-ième. Si $E$ a localement une base de sections horizontales, $\psi$ les annule ; comme elle est linéaire, elle est nulle. C'est l'idée de la remarque de la page~194.

\begin{enonce}[$D^p$ est une dérivation, classique]
Si $A$ est de caractéristique $p$ premier, pour tous $x, y \in A$, $D^p(xy) = x\,D^p y + y\,D^p x$.
\end{enonce}

\begin{enonce}[Formule de Jacobson en rang un, classique]
Si $A$ est de caractéristique $p$ premier, pour tout $a \in A$, on a l'égalité d'opérateurs sur $A$
\[
(D + \mu_a)^p = D^p + \mu_{a^p + D^{p-1}(a)} .
\]
\end{enonce}

La formule est un cas particulier de celle de Jacobson (1941) \cite{jacobson1941} pour la puissance $p$-ième d'une somme dans une algèbre de caractéristique~$p$. Elle donne la $p$-courbure en rang un : $\psi(D) = \mu_{a^p + D^{p-1}(a) - \omega(D^p)}$. Pour $D = d/dx$ sur $k[x]$ ou $k(x)$, on a $D^p = 0$ (la dérivée $p$-ième de $x^n$ contient le facteur $n(n-1)\cdots(n-p+1)$, divisible par~$p$), et il reste $\psi = a^p + a^{(p-1)}$. Le premier terme est $p$-linéaire en $a$, le second linéaire. C'est la forme que la page~208 donne à la $p$-courbure d'une connexion $d + \omega$ sur $\mathcal O$, $K_0(\omega) = \omega^{\otimes p} - F^*_{X/S}(\widetilde C\omega)$, \q{somme d'une opération $p$-linéaire et d'une opération linéaire} (\lot{93}{11}{208}). L'identification du terme linéaire à l'opérateur de Cartier n'est pas vérifiée en Lean.

\begin{proof}[Idée de la démonstration]
Écrivons $L = D + \mu_a$. La règle de Leibniz dit que $L\,\mu_c = \mu_c\,L + \mu_{Dc}$ : faire passer $L$ à droite d'une multiplication coûte une dérivée. Par récurrence, $L^n \mu_c = \sum_k \binom nk \mu_{D^k c}\,L^{n-k}$, d'où, en caractéristique~$p$, $D^p \mu_c = \mu_c D^p + \mu_{D^p c}$ : c'est le premier énoncé, appliqué à $y$. Pour le second, on introduit une variable $t$ qui commute à tout et l'on considère $(D + t\mu_a)^p$, polynôme en $t$ à coefficients opérateurs. Son terme constant est $D^p$ et son coefficient de $t^p$ est $\mu_a^p = \mu_{a^p}$. Sa dérivée en $t$ est $\sum_{i<p} L_t^i\,\mu_a\,L_t^{p-1-i}$, avec $L_t = D + t\mu_a$ ; la même règle de commutation et l'identité $\sum_{i<n}\binom ik = \binom n{k+1}$ la ramènent à $\sum_k \binom p{k+1} \mu_{D^k a} L_t^{p-1-k}$, où seul le terme $k = p - 1$ survit : la dérivée vaut $\mu_{D^{p-1} a}$ et ne dépend pas de $t$. Le coefficient de $t$ est donc $\mu_{D^{p-1}a}$, et ceux de $t^i$ pour $2 \leq i \leq p-1$ sont nuls, puisque $i$ fois chacun d'eux est nul et que $i$ est inversible modulo~$p$. On fait $t = 1$.
\end{proof}

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 193 et 194, la remarque]\nonverifie
Soient $S$ intègre, de type fini et dominant sur $\mathrm{Spec}\,\mathbf Z$, de point générique $\eta$, $X$ lisse sur $S$ et $E$ localement libre sur $X$ muni d'une connexion relative à courbure nulle. Si $E_\eta$ devient trivial sur un revêtement fini étale de $X_\eta$, il existe un voisinage $U$ de $\eta$ tel que, pour tout $s \in U$ de caractéristique $p > 0$, la $p$-courbure de $E_s$ sur $X_s/k(s)$ soit nulle.
\end{theoreme}
\end{encadre}

La page l'affirme sans démonstration. En voici le cas que Lean vérifie ; c'est un énoncé de l'édition.

\begin{enonce}[Le sens facile en rang un, modèle de l'édition]
Soient $A$ de caractéristique $p$ premier, $y \in A$ inversible d'inverse $z$, et $a \in A$ avec $Dy + ay = 0$. Pour la connexion de forme $\omega = -dy/y$, qui vérifie $\omega(D) = a$ et $\omega(D^p) = -D^p(y)\,z$, la $p$-courbure est nulle :
\[
(D + \mu_a)^p = D^p + \mu_{-D^p(y)\,z} .
\]
Avec la formule de Jacobson, $a^p + D^{p-1}(a) = -D^p(y)\,z$ ; si de plus $D^p = 0$, comme pour $d/dx$ sur $\mathbf F_p(x)$, alors $a^p + D^{p-1}(a) = 0$.
\end{enonce}

\begin{proof}
La section $y$ trivialise la connexion. Pour toute $f$, $y\,D(zf) = Df + y\,D(z)\,f$, et $y\,D(z) = -z\,Dy = a$ en dérivant $yz = 1$ ; donc $D + \mu_a = \mu_y\, D\, \mu_z$. En élevant à la puissance $p$, les facteurs $\mu_z\mu_y = 1$ se simplifient : $(D + \mu_a)^p = \mu_y\, D^p\, \mu_z = D^p + \mu_{y\,D^p(z)}$, par la règle de commutation de $D^p$. Enfin $D^p$ est une dérivation et $D^p(1) = 0$, donc $y\,D^p(z) + z\,D^p(y) = D^p(yz) = 0$. Pour la seconde affirmation, on compare les deux expressions de $(D + \mu_a)^p$ en les appliquant à~$1$.
\end{proof}

Pour $d/dx$ sur $\mathbf F_p(x)$ et $y = x^m$ avec $m$ entier, on a $a = -m/x$. Le calcul direct le confirme : $a^{(p-1)} = -m\,(p-1)!\,x^{-p} = m\,x^{-p}$ par le théorème de Wilson, $a^p = -m^p x^{-p}$, et la somme $(m - m^p)\,x^{-p}$ est nulle par le petit théorème de Fermat. Sur $\mathbf Q$, la connexion $d/dx - c/x$ avec $c$ rationnel a pour solution $x^c$, qui est algébrique ; modulo tout $p$ qui ne divise pas le dénominateur de $c$, $c$ devient un élément de $\mathbf F_p$, donc la classe d'un entier $m$, et la $p$-courbure est nulle par ce calcul.

{\sloppy\noindent Ces énoncés sont, dans \href{\leanblob/AlgebraicGeometry/Folder93.lean}{\texttt{Folder93.\allowbreak{}lean}}, espace \texttt{PCurvature} : \texttt{iterate\_leibniz} et \texttt{pDerivation} pour le premier, sur un anneau commutatif $A$ avec \texttt{CharP A p} et une dérivation \texttt{D : Derivation ℤ A A} ; \texttt{jacobson} pour la formule de Jacobson, dans \texttt{Module.\allowbreak{}End ℤ A} ; \texttt{pCurvature\_eq\_zero}, \texttt{jacobson\_logDeriv} et \texttt{jacobson\_logDeriv\_of\_pow\_eq\_zero} pour le sens facile. Les règles de commutation sont démontrées dans un anneau quelconque, pour un élément $L$ et une famille $M_c$ avec $L M_c = M_c L + M_{Dc}$ (\texttt{pow\_mul\_eq\_sum}, \texttt{pow\_char\_mul}, \texttt{sum\_pow\_mul\_pow}) ; la variable $t$ est celle des polynômes à coefficients dans l'anneau non commutatif des opérateurs.\par}

Ici Lean ne vérifie que le rang un, sur le fibré trivial, et pour un seul champ $D$ ; la sous-section suivante passe au rang quelconque sur le fibré trivial. La $p$-linéarité en $D$, sur un module quelconque, est démontrée plus bas. Ni la $p$-courbure d'un fibré non trivial, ni l'existence du tenseur demandé page~208, ni le passage d'une connexion sur $X/S$ à ses réductions $E_s$ ne sont formalisés. Le théorème encadré, en rang quelconque et avec un revêtement fini étale, ne l'est pas non plus.

\begin{encadre}
\begin{conjecture*}[Question de la page 193, conjecture de Grothendieck--Katz]
Soient $K$ un corps de nombres, $X$ une variété lisse sur $K$ et $(E, \nabla)$ un fibré vectoriel sur $X$ muni d'une connexion intégrable. On choisit un modèle de $(X, E, \nabla)$ sur un anneau $\mathcal O_K[1/N]$. Si, pour presque tout idéal premier $\mathfrak p$, la réduction de $(E, \nabla)$ modulo $\mathfrak p$ est de $p$-courbure nulle, alors $(E, \nabla)$ a une monodromie finie : de façon équivalente, $E$ admet une base de sections horizontales algébriques, ou encore $(E, \nabla)$ devient trivial sur un revêtement fini étale de $X$.
\end{conjecture*}
\end{encadre}

Katz l'a démontrée pour les connexions de Gauss--Manin (1972) \cite{katz1972}. Le cas où la monodromie est résoluble, qui contient le rang un, a été établi par D.~et G.~Chudnovsky pour les courbes (1985) \cite{chudnovsky1985}, puis par J.-B.~Bost (2001) \cite{bost2001} et Y.~André (2004) \cite{andre2004}. Le cas général est ouvert, et Lean ne le démontre pas. Il l'énonce seulement, sur un ouvert de la droite affine, sous le nom \texttt{PCurvatureConjecture}. On y prend $A = R[x][1/g]$, où $R$ est intègre, de type fini sur $\mathbf Z$ et de caractéristique nulle, avec $D = d/dx$ et $\nabla = D + \Gamma$ sur $A^n$. L'hypothèse demande que, pour presque tout $p$, la matrice $\Gamma_p$ de la sous-section suivante ait ses coefficients dans $pA$ : comme $D^p$ s'annule modulo~$p$, c'est exactement dire que la $p$-courbure de la réduction est nulle. La conclusion est celle de Katz, une base de solutions algébriques dans une extension de corps où $D$ se prolonge. L'énoncé est une proposition et non un axiome, de sorte qu'aucune preuve n'en dépend.

\subsection*{La $p$-courbure en rang deux, illustration de l'édition}

La page~193 pose sa question pour une connexion de rang quelconque. On reprend donc le calcul du rang un sur le fibré trivial de rang~$n$, et l'on calcule trois exemples en rang deux. Rien de ceci n'est écrit sur la page : ce sont des énoncés de l'édition, qui illustrent la notion dont la page parle.

\noindent\emph{Le cadre.} Les sections sont les vecteurs $v = (v_1, \dots, v_n)$ de $A^n$, et $D$ agit coordonnée par coordonnée. Une connexion est donnée par une matrice $\Gamma \in M_n(A)$, la valeur de la forme de connexion sur $D$, et elle dérive une section par $\nabla v = Dv + \Gamma v$. Une section horizontale est une solution du système différentiel $Dv = -\Gamma v$. Pour $D = d/dx$ et $n = 2$, un tel système équivaut à une équation du second ordre : avec $\Gamma = \bigl(\begin{smallmatrix} 0 & 1 \\ x & 0 \end{smallmatrix}\bigr)$, il s'écrit $v_1' = -v_2$, $v_2' = -x v_1$, d'où $v_1'' = x v_1$, l'équation d'Airy.

\noindent\emph{Pourquoi $\nabla^p$ est linéaire.} Faire passer $\nabla$ à droite d'une multiplication par $c \in A$ coûte, comme en rang un, la dérivée de $c$ : $\nabla(cv) = c\,\nabla v + (Dc)\,v$, car la matrice $\Gamma$ commute à la multiplication par~$c$. En itérant, $\nabla^k(cv) = \sum_j \binom kj (D^j c)\,\nabla^{k-j} v$, et pour $k = p$ les coefficients binomiaux intermédiaires sont nuls modulo~$p$ : il reste $\nabla^p(cv) = c\,\nabla^p v + (D^p c)\,v$. Le même calcul vaut pour $D$ seul, qui est la connexion de matrice nulle. Dans la différence $\psi = \nabla^p - D^p$, les deux termes $(D^p c)\,v$ se compensent, et $\psi(cv) = c\,\psi(v)$. Sur les nombres complexes, $\nabla^p - D^p$ serait un opérateur différentiel d'ordre $p - 1$ ; en caractéristique~$p$, c'est une matrice. Lorsque $D^p = 0$, comme pour $d/dx$ sur $\mathbf F_p[x]$, la connexion dérive le long de $D^p$ par l'opérateur nul, et $\psi$ est exactement la $p$-courbure $\nabla(D)^p - \nabla(D^p)$ ; sinon les deux diffèrent de la matrice $\omega(D^p)$, qui ne change pas la linéarité.

\noindent\emph{La mesure d'un défaut de solutions.} En caractéristique~$p$, l'équation $Dv = -\Gamma v$ est bien plus contrainte que sur $\mathbf C$ : la dérivée de $x^p$ est nulle, les \q{constantes} forment l'anneau $\mathbf F_p[x^p]$, et l'on peut se demander si le système a une base de solutions, c'est-à-dire une matrice inversible $Y$ dont les colonnes sont horizontales. La $p$-courbure est l'obstruction : s'il existe une telle base, $\psi$ est nulle. La réciproque, qui est le théorème de Cartier de la page~188, fait l'objet de la sous-section suivante.

\begin{enonce}[La $p$-courbure du fibré trivial de rang $n$, illustration de l'édition]
Soient $A$ de caractéristique $p$ premier, $D$ une dérivation de $A$, $\Gamma \in M_n(A)$ et $\nabla = D + \Gamma$ sur $A^n$.
\begin{enumerate}
\item L'opérateur $\psi = \nabla^p - D^p$ est $A$-linéaire : $\psi(cv) = c\,\psi(v)$.
\item On pose $\Gamma_0 = 1$ et $\Gamma_{k+1} = D(\Gamma_k) + \Gamma\,\Gamma_k$, où $D$ agit sur chaque coefficient. Alors $\psi(v) = \Gamma_p\,v$ pour tout $v$.
\item Si $Y \in M_n(A)$ vérifie $D(Y) + \Gamma Y = 0$, alors $\Gamma_p Y = -D^p(Y)$. Si de plus $Y$ est inversible et $D^p = 0$, alors $\Gamma_p = 0$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) est le calcul ci-dessus, écrit dans l'anneau des opérateurs additifs sur $A^n$ avec la règle de commutation déjà employée en rang un. (2) Par récurrence, $\nabla^k e_j$ est la $j$-ième colonne de $\Gamma_k$ : appliquer $\nabla$ à la colonne $j$ d'une matrice $M$ donne la colonne $j$ de $D(M) + \Gamma M$. Comme $D^p e_j = 0$ (les coordonnées de $e_j$ sont $0$ et $1$), $\psi(e_j)$ est la colonne $j$ de $\Gamma_p$, et l'on conclut par linéarité en écrivant $v = \sum_j v_j e_j$. (3) Chaque colonne $y_j$ de $Y$ est horizontale, donc $\nabla^p y_j = 0$ et $\psi(y_j) = -D^p y_j$ ; par~(2), c'est la colonne $j$ de $\Gamma_p Y$. Si $D^p = 0$, $\Gamma_p Y = 0$, et l'on multiplie à droite par l'inverse de~$Y$.
\end{proof}

La récurrence de~(2) donne un moyen pratique de calculer la $p$-courbure d'un système différentiel : on dérive la matrice $p - 1$ fois en la corrigeant à chaque pas.

\begin{enonce}[Trois exemples en rang deux, illustration de l'édition]
Soit $A$ de caractéristique $p$ premier, avec une dérivation $D$.
\begin{enumerate}
\item Si $\Gamma = \mathrm{diag}(a, b)$, alors $\Gamma_p = \mathrm{diag}\bigl(a^p + D^{p-1}a,\ b^p + D^{p-1}b\bigr)$ : la $p$-courbure est faite des deux $p$-courbures de rang un.
\item Si $\Gamma = \bigl(\begin{smallmatrix} 0 & f \\ 0 & 0 \end{smallmatrix}\bigr)$, alors $\Gamma_p = \bigl(\begin{smallmatrix} 0 & D^{p-1} f \\ 0 & 0 \end{smallmatrix}\bigr)$. Sur $\mathbf F_p[x]$, avec $D = d/dx$ et $f = x^{p-1}$, on trouve $\Gamma_p = \bigl(\begin{smallmatrix} 0 & -1 \\ 0 & 0 \end{smallmatrix}\bigr) \neq 0$, et il n'existe aucune matrice inversible de sections horizontales.
\item Si $Dx = 1$ et $\Gamma = \bigl(\begin{smallmatrix} 0 & 1 \\ x & 0 \end{smallmatrix}\bigr)$ (Airy), alors
\[
\Gamma_3 = \begin{pmatrix} -1 & x \\ x^2 & 1 \end{pmatrix} \text{ en caractéristique } 3, \qquad
\Gamma_5 = \begin{pmatrix} x & x^2 \\ x^3 - 1 & -x \end{pmatrix} \text{ en caractéristique } 5 .
\]
\end{enumerate}
\end{enonce}

\begin{proof}
(1) La récurrence reste diagonale, et sur chaque coefficient elle calcule $(D + \mu_a)^k(1)$ ; la formule de Jacobson donne la valeur pour $k = p$. (2) Comme $\Gamma^2 = 0$ et que $\Gamma$ annule toute matrice de la forme $\bigl(\begin{smallmatrix} 0 & g \\ 0 & 0 \end{smallmatrix}\bigr)$, on a $\Gamma_{k+1} = \bigl(\begin{smallmatrix} 0 & D^k f \\ 0 & 0 \end{smallmatrix}\bigr)$ par récurrence. Pour $f = x^{p-1}$, $D^{p-1} f = (p-1)! = -1$ par le théorème de Wilson ; comme $D^p = 0$ sur $\mathbf F_p[x]$, l'énoncé précédent interdit une base de sections horizontales. (3) Sur un anneau quelconque, la récurrence donne
\[
\Gamma_2 = \begin{pmatrix} x & 0 \\ 1 & x \end{pmatrix}, \quad
\Gamma_3 = \begin{pmatrix} 2 & x \\ x^2 & 1 \end{pmatrix}, \quad
\Gamma_4 = \begin{pmatrix} x^2 & 2 \\ 4x & x^2 \end{pmatrix}, \quad
\Gamma_5 = \begin{pmatrix} 6x & x^2 \\ x^3 + 4 & 4x \end{pmatrix},
\]
et l'on réduit modulo $3$ et modulo $5$.
\end{proof}

Le deuxième exemple montre une $p$-courbure qui ne se lit pas sur les morceaux de rang un. La droite engendrée par $e_1$ et le quotient sont des connexions triviales, de $p$-courbure nulle, mais l'extension ne l'est pas. Les sections horizontales vérifient $v_2' = 0$ et $v_1' = -f v_2$ : il faut une primitive de $f$, et $x^{p-1}$ n'en a pas dans $\mathbf F_p[x]$, puisque la primitive attendue $x^p/p$ n'a pas de sens. C'est l'analogue du logarithme, primitive de $1/x$ qui n'est pas algébrique sur $\mathbf C$. La $p$-courbure, ici nilpotente, détecte exactement ce défaut.

Dans le troisième exemple, la trace de $\Gamma_p$ est nulle et son déterminant vaut $-1 - x^3 = -(1 + x)^3$ pour $p = 3$ et $-x^5$ pour $p = 5$ : le polynôme caractéristique, $T^2 - (1+x)^3$ ou $T^2 - x^5$, a ses coefficients dans $\mathbf F_p[x^p]$. Ce fait général n'est pas démontré en Lean. Sur $\mathbf C$, les fonctions d'Airy ne sont pas algébriques ; la conjecture de Grothendieck--Katz prévoit donc une $p$-courbure non nulle pour une infinité de~$p$, et le calcul le constate pour $p = 3$ et $p = 5$.

{\sloppy\noindent Ces énoncés sont, dans \href{\leanblob/AlgebraicGeometry/Folder93.lean}{\texttt{Folder93.\allowbreak{}lean}}, espace \texttt{PCurvature} : \texttt{nabla}, \texttt{nabla\_comm}, \texttt{pCurvature} et \texttt{pCurvature\_smul} pour la linéarité ; \texttt{curvMat} et \texttt{pCurvature\_apply} pour la récurrence ; \texttt{curvMat\_mul\_horizontal} et \texttt{curvMat\_eq\_zero\_of\_horizontal} pour le sens facile ; \texttt{curvMat\_diagonal\_char}, \texttt{curvMat\_unipotent\_char}, \texttt{curvMat\_unipotent\_X\_pow}, \texttt{not\_horizontal\_unipotent\_X\_pow}, \texttt{curvMat\_airy}, \texttt{curvMat\_airy\_three} et \texttt{curvMat\_airy\_five} pour les exemples. Les trois premiers énoncés sont en rang $n$ quelconque, sur $A^n$ vu comme \texttt{Fin n → A}, et réemploient la règle de commutation \texttt{pow\_char\_mul} du rang un.\par}

Ne sont pas formalisés : le fait que le polynôme caractéristique de $\psi$ a ses coefficients dans $A^p$, et les fibrés non triviaux. La $p$-linéarité de $\psi$ en $D$ fait l'objet de l'énoncé suivant.

\begin{enonce}[Énoncé de l'édition, d'après la question de la page 208 : la $p$-linéarité de la $p$-courbure]\verifie[\leanblobmain]{AlgebraicGeometry/Folder93Jacobson}\leavevmode
Soient $A$ un anneau commutatif de caractéristique $p$ premier, $M$ un $A$-module et $D \mapsto \nabla_D$ une connexion sur $M$ : additive et $A$-linéaire en la dérivation $D$, chaque $\nabla_D$ vérifiant $\nabla_D(am) = D(a)m + a\nabla_D(m)$. Posons $\psi(D) = (\nabla_D)^p - \nabla_{D^p}$.
\begin{enumerate}
\item (Hochschild) $(fD)^p = f^pD^p + \bigl((fD)^{p-1}f\bigr)D$ pour $f \in A$ et $D$ une dérivation de $A$.
\item $\psi(D)$ est $A$-linéaire, et $\psi(fD) = f^p\psi(D)$, sans hypothèse d'intégrabilité.
\item (Jacobson) Dans tout anneau où $p = 0$, $(a + b)^p = a^p + b^p + \sum_{i=1}^{p-1} s_i(a, b)$, où les $s_i$ sont des polynômes de Lie en $a$, $b$.
\item Si la connexion est intégrable, $\nabla_{[D, D']} = [\nabla_D, \nabla_{D'}]$, alors $\psi(D + D') = \psi(D) + \psi(D')$ : $\psi$ est $p$-linéaire en $D$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Dans un anneau $R$ muni de $S : A \to R$ et de $N$ avec $[N, S(c)] = S(D c)$, $(S(f)N)^n = \sum_k S(a_{n,k})N^k$ pour des $a_{n,k}$ donnés par une récurrence qui ne dépend que de $f$ et de $D$. Dans un modèle, les suites de coefficients de $A[X]$ avec $N = D + d/dX$, la relation $[N, X] = 1$ rend les puissances de $N$ indépendantes, et le commutateur de $(fN)^p$ avec $X$ force $a_{p,k} = 0$ pour $2 \leqslant k < p$. (2) La linéarité en la section est celle déjà démontrée ; on applique~(1) dans l'anneau des endomorphismes de $M$ à $N = \nabla_D$, puis à $D$ dans celui de $A$, et les termes en $(fD)^{p-1}f$ se compensent. (3) $s_i(a, b)$ est $i^{-1}$ fois le coefficient de $t^{i-1}$ dans $\mathrm{ad}(ta + b)^{p-1}(a)$, $i^{-1}$ l'inverse de $i$ modulo $p$, et c'est le coefficient de $t^i$ dans $(ta + b)^p$. (4) On applique~(3) aux dérivations, $(D + D')^p = D^p + D'^p + \sum s_i(D, D')$, et aux $\nabla_D$ ; un morphisme additif qui respecte les crochets envoie $s_i(D, D')$ sur $s_i(\nabla_D, \nabla_{D'})$, et la différence s'annule.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{hochschild}, \texttt{pDerivation\_smul}, \texttt{psi\_smul} et \texttt{psi\_add\_of\_commute} dans \href{\leanblobmain/AlgebraicGeometry/Folder93Hochschild.lean}{\texttt{Folder93Hochschild.\allowbreak{}lean}}, \texttt{jacobson}, \texttt{pDerivation\_add}, \texttt{psi\_add} et \texttt{psi\_pLinear} dans \href{\leanblobmain/AlgebraicGeometry/Folder93Jacobson.lean}{\texttt{Folder93Jacobson.\allowbreak{}lean}}. La page~208 ne fait que poser la question ; ces énoncés sont des compléments de l'édition, la réponse de Katz (1970, 5.2), et aucun n'est attribué à la page. Ne sont pas démontrés : la version faisceautique sur un schéma lisse, l'identification de $\psi$ à une section de $\underline{\mathrm{End}}(E) \otimes F^*\Omega^1_{X'/S}$, qui demanderait qu'une application $p$-linéaire sur le module des dérivations d'une algèbre à $p$-base soit déterminée par ses valeurs sur une base, et l'application $K_0$ de rang un de la page~208 (opérateur de Cartier).\par\endgroup

\subsection*{La réciproque de Cartier sur le fibré trivial}

Une base de sections horizontales force la $p$-courbure à s'annuler. La page~188 affirme la réciproque, sous la forme de la descente de Cartier : une connexion de courbure et de $p$-courbure nulles provient d'un module sur le quotient de Frobenius, et elle a donc localement une base de sections horizontales (\lot{93}{10}{188}). On la démontre ici dans le cas le plus simple, celui du fibré trivial $A^n$ sur un anneau qui a une coordonnée.

\noindent\emph{Le cadre.} L'anneau $A$ est commutatif, de caractéristique $p$, muni d'une dérivation $D$ telle que $D^p = 0$ et d'un élément $x$ tel que $Dx = 1$. C'est le cas de $d/dx$ sur $\mathbf F_p[x]$, sur $\mathbf F_p(x)$ et sur $\mathbf F_p[[x]]$. Pour $k < p$, l'entier $k!$ n'est pas divisible par $p$ et il est inversible dans $A$ : on peut écrire $x^k/k!$, et c'est tout ce dont on aura besoin. Comme $D^p = 0$, la $p$-courbure de $\nabla = D + \Gamma$ est $\psi = \nabla^p$, et elle est nulle si et seulement si $\nabla^p v = 0$ pour tout $v$.

\noindent\emph{L'idée : la formule de Taylor.} Sur les nombres réels, une fonction se retrouve à partir de ses dérivées en $0$ : $f(x) = \sum_k f^{(k)}(0)\, x^k/k!$. En caractéristique $p$, on ne peut pas diviser par $p!$, et la série s'arrête d'elle-même au rang $p - 1$ ; l'hypothèse $\nabla^p = 0$ dit justement que les termes suivants seraient nuls. Cartier en tire un opérateur qui fabrique des sections horizontales,
\[
P = \sum_{k=0}^{p-1} \frac{(-x)^k}{k!}\, \nabla^k .
\]
On peut le lire comme \q{la valeur en $x = 0$} : $P(v)$ est la section horizontale qui coïncide avec $v$ au point $x = 0$, quand ce point a un sens.

\noindent\emph{Pourquoi $P(v)$ est horizontal.} La règle de Leibniz $\nabla(c\,w) = c\,\nabla w + (Dc)\,w$ et le calcul $D\bigl((-x)^k/k!\bigr) = -(-x)^{k-1}/(k-1)!$ donnent
\[
\nabla P(v) = \sum_{k=0}^{p-1} \frac{(-x)^k}{k!}\, \nabla^{k+1} v \;-\; \sum_{k=1}^{p-1} \frac{(-x)^{k-1}}{(k-1)!}\, \nabla^{k} v = \frac{(-x)^{p-1}}{(p-1)!}\, \nabla^p v = 0 .
\]
Les deux sommes se compensent terme à terme, sauf le dernier terme de la première, qui est nul par hypothèse.

\noindent\emph{Pourquoi les $P(\nabla^j v)$ suffisent.} La formule de Taylor se retourne :
\[
v = \sum_{j=0}^{p-1} \frac{x^j}{j!}\, P(\nabla^j v) .
\]
En développant, le membre de droite vaut $\sum_{j,k} \frac{x^j (-x)^k}{j!\,k!}\, \nabla^{j+k} v$. Les termes où $j + k \geq p$ sont nuls, puisque $\nabla^p = 0$. Pour $m = j + k < p$, le coefficient de $\nabla^m v$ est $\sum_{j+k=m} \frac{x^j(-x)^k}{j!\,k!} = \frac{(x - x)^m}{m!}$ par la formule du binôme : il vaut $1$ pour $m = 0$ et $0$ sinon. C'est l'identité $e^{xT} e^{-xT} = 1$, tronquée modulo $T^p$, où elle a un sens sans dénominateur divisible par~$p$.

\begin{encadre}
\begin{enonce}[D'après la page 188, réciproque de Cartier sur le fibré trivial]
Soient $A$ un anneau commutatif de caractéristique $p$ premier, $D$ une dérivation de $A$ telle que $D^p = 0$, et $x \in A$ tel que $Dx = 1$.
\begin{enumerate}
\item Si la connexion $\nabla = D + \Gamma$ sur $A^n$ est de $p$-courbure nulle, tout $v \in A^n$ s'écrit $v = \sum_{j<p} \frac{x^j}{j!}\, w_j$ avec $\nabla w_j = 0$ : les sections horizontales engendrent $A^n$.
\item Si $A$ est local (un corps comme $\mathbf F_p(x)$, ou $\mathbf F_p[[x]]$), la connexion $D + a$ de rang un a une base horizontale, c'est-à-dire un inversible $y$ tel que $Dy + ay = 0$, si et seulement si sa $p$-courbure $a^p + D^{p-1}(a)$ est nulle.
\end{enumerate}
\end{enonce}
\end{encadre}

\begin{proof}
Le premier point est le calcul qui précède, avec $w_j = P(\nabla^j v)$. Pour le second, le sens direct est la remarque démontrée plus haut. Réciproquement, la formule de Jacobson donne $(D + a)^p = D^p + a^p + D^{p-1}(a) = 0$, et le premier point appliqué à $v = 1$ écrit $1 = \sum_j \frac{x^j}{j!}\, y_j$ avec des $y_j$ horizontaux. Dans un anneau local, les non-inversibles forment l'idéal maximal, et une somme de non-inversibles n'est pas inversible ; l'un des $y_j$ est donc inversible.
\end{proof}

L'exemple $a = -m/x$ sur $\mathbf F_p(x)$, vu plus haut, en est le cas typique : sa $p$-courbure est nulle, et la réciproque retrouve la solution $x^m$. Sur $\mathbf F_p[x]$, en revanche, le second point dégénère. Les inversibles de $\mathbf F_p[x]$ sont les constantes non nulles, de dérivée nulle, et une base horizontale force $a = 0$. Inversement, si $a^p + a^{(p-1)} = 0$, le premier point fournit une section horizontale non nulle $y$, qui vérifie $y' = -ay$, et la comparaison des degrés impose $a = 0$ : en rang un sur $\mathbf F_p[x]$, la $p$-courbure n'est nulle que pour la connexion triviale. Le premier point, lui, dit quelque chose sur $\mathbf F_p[x]$ en tout rang.

\begin{enonce}[Réciproque de Cartier en rang un sur une algèbre à coordonnées de Frobenius]\verifie[\leanblobmain]{AlgebraicGeometry/Folder93Stacks}
Soient $p$ premier, $A \to B$ un morphisme d'anneaux commutatifs avec $B$ de caractéristique $p$, et $t_1, \ldots, t_n \in B$ des coordonnées de Frobenius : les $dt_j$ forment une base de $\Omega_{B/A}$, et les monômes $t^\alpha$, $0 \leqslant \alpha_j < p$, une base de $B$ sur ses puissances $p$-ièmes. Soit $\partial_j = \partial/\partial t_j$. Alors $\partial_j^p = 0$, et pour tout $a \in B$ tel que $a^p + \partial_j^{p-1}(a) = 0$, les sections horizontales de $\partial_j + a$ engendrent $B$.
\end{enonce}

\begin{proof}
La dérivation $\partial_j$ tue les puissances $p$-ièmes et les $t_l$, $l \neq j$ ; sur $c^p\, t^\alpha$, elle abaisse d'un l'exposant de $t_j$ avec le facteur $\alpha_j$. Au bout de $p$ pas, le facteur est la factorielle descendante de $\alpha_j$ sur $p$ termes, nulle puisque $\alpha_j < p$, et $\partial_j^p$ s'annule sur les $c^p t^\alpha$, qui engendrent $B$. On applique alors la réciproque précédente avec $D = \partial_j$ et $x = t_j$.
\end{proof}

\noindent La notion de coordonnées de Frobenius est celle de la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}, qui en déduit l'isomorphisme de Cartier ; une algèbre de polynômes sur un anneau parfait en a, et une algèbre étale sur elle aussi, ce qui couvre une courbe lisse munie d'une coordonnée locale étale. Voir \texttt{partialD\_iterate\_p\_eq\_zero} et \texttt{horizontal\_generate\_of\_frobeniusCoordinates}. Restent la descente pour une connexion en plusieurs variables à la fois, sur un fibré non trivial et en rang supérieur.

\begin{sloppypar}
\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Lean démontre ces énoncés dans \href{\leanblob/AlgebraicGeometry/Folder93.lean}{\texttt{Folder93.\allowbreak{}lean}}, espace \texttt{PCurvature} : \texttt{exp\_mul\_exp} pour l'identité tronquée, \texttt{proj}, \texttt{mul\_proj} et \texttt{taylor} pour le projecteur et la formule de Taylor, écrits dans un anneau d'opérateurs quelconque où $[\nabla, c] = Dc$, \texttt{horizontal\_generate} et \texttt{horizontal\_span} pour le premier point en rang un et en rang $n$, \texttt{horizontal\_unit\_iff} pour le second, et \texttt{horizontal\_unit\_iff\_Fp} pour le cas de $\mathbf F_p[x]$. Les fibrés non triviaux et les connexions intégrables en plusieurs variables sont traités dans \href{\leanblob/AlgebraicGeometry/Folder93Connections.lean}{\texttt{Folder93Connections.\allowbreak{}lean}} : sur un module $M$ quelconque, pour une connexion le long de $D$ avec $Dx = 1$ et $\nabla^p = 0$, les sections horizontales engendrent $M$ (\texttt{span\_horizontal}) ; pour des $\nabla_i$ qui commutent le long de dérivations $D_i$ avec $D_i^p = 0$ et $D_i x_j = \delta_{ij}$, toutes les $p$-courbures sont nulles si et seulement si les sections horizontales communes engendrent $M$ (\texttt{span\_horizontal\_iff}, et \texttt{span\_horizontal\_iff\_frobeniusCoordinates} sur une algèbre à coordonnées de Frobenius). Ne sont pas démontrés : l'injectivité de $A \otimes_{A^{D}} M^\nabla \to M$, donc le fait que les sections horizontales forment un module libre de rang $n$ sur $A^{D} \supseteq \mathbf F_p[x^p]$, qui est la descente de Cartier proprement dite, et les anneaux sans coordonnée globale.
\end{sloppypar}\par\endgroup

Les pages~233 à~235 cherchent à comparer les complexes de De~Rham de deux relèvements $X'$, $X''$ d'un même $X_0$ sur un épaississement de carré nul (\lot{93}{12}{233}, \lot{93}{12}{234}). Localement on dispose d'isomorphismes $p : X' \to X''$, qui forment un torseur $\mathcal P$ sous un faisceau abélien $\mathcal G$ : deux d'entre eux diffèrent d'un $g \in \mathcal G$. Chaque $p$ donne un isomorphisme de complexes $u(p)$, et changer $p$ en $p + g$ modifie $u(p)$ par une homotopie explicite $k(g)$ :
\[
u(p + g) - u(p) = d\,k(g) + k(g)\,d .
\]
Si $\mathcal P$ avait une section globale, on prendrait $u(p)$ et l'on aurait fini, puisque deux choix sont homotopes. Il n'y en a pas en général, et la page veut éviter les recouvrements. Elle introduit pour cela l'extension $0 \to \mathcal G \to \bar{\mathcal G} \xrightarrow{j} \mathbf Z \to 0$ telle que $j^{-1}(1) = \mathcal P$, le complexe $\mathcal L = [\mathcal G \to \bar{\mathcal G}]$, quasi-isomorphe à $\mathbf Z$, et l'application $\varphi : \mathcal L \to \underline{\mathrm{Hom}}^\bullet(K', K'')$ égale à $k$ en degré $-1$ et à $u$ sur $\mathcal P$. Elle s'arrête sur \q{un homom.\ de la cat.\ dérivée}.

On formalise la version où $\mathcal P$ est un torseur sous un groupe abélien $G$, et non sous un faisceau. Ici $K'$ et $K''$ sont des complexes d'une catégorie additive, $\underline{\mathrm{Hom}}^n(K', K'')$ est le groupe des familles de flèches de degré $n$, et $\delta$ sa différentielle, $\delta(k) = dk + kd$ en degré $-1$.

\noindent\emph{L'idée.} Les morphismes $u(p)$ dépendent du choix d'un point du torseur, mais deux choix diffèrent par l'homotopie explicite $k(g)$. Le complexe $[G \to \bar G]$, quasi-isomorphe à $\mathbf Z$, contient tous les choix à la fois : $\varphi$ y recueille les $u(p)$ et les homotopies, et sa classe ne dépend plus d'aucun point.

\begin{encadre}
\begin{theoreme}[D'après les pages 234 et 235, cas d'un groupe abélien\piste{93-derived-morphism-homotopy-torsor}]
Soient $\mathcal P$ un torseur sous un groupe abélien $G$, $k : G \to \underline{\mathrm{Hom}}^{-1}(K', K'')$ additive et $u : \mathcal P \to \underline{\mathrm{Hom}}^0(K', K'')$, avec $u(p + g) - u(p) = \delta(k(g))$ et chaque $u(p)$ morphisme de complexes. L'extension $\bar G$ de $\mathbf Z$ par $G$ avec $j^{-1}(1) = \mathcal P$ se construit sans choisir de point, et $[G \to \bar G]$ est quasi-isomorphe à $\mathbf Z$. Il existe $\varphi^0 : \bar G \to \underline{\mathrm{Hom}}^0(K', K'')$ additif, égal à $u$ sur $\mathcal P$ et à $\delta \circ k$ sur $G$ ; $(k, \varphi^0)$ est un morphisme de complexes. La classe de $u(p)$ dans la catégorie d'homotopie, et dans la catégorie dérivée, ne dépend pas de $p$.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient : voir \texttt{j\_eq\_zero\_iff}, \texttt{j\_eq\_one\_iff}, \texttt{$\delta$\_$\varphi$0}, \texttt{quotient\_map\_eq} et \texttt{derived\_map\_eq} dans \href{\leanblob/AlgebraicGeometry/Folder93.lean}{\texttt{Folder93.\allowbreak{}lean}}. On prend pour $\bar G$ le quotient de $G \times \mathbf Z^{(\mathcal P)}$ par les relations $[p + g] - [p] = g$. L'homotopie entre $u(p')$ et $u(p)$ est $k(p' - p)$.

Pour un groupe, le torseur a toujours un point, et l'énoncé se réduit à l'indépendance du choix. Le cas que les pages ont en vue, un torseur sous un faisceau sans section globale, n'est pas formalisé, pas plus que l'application aux complexes de De~Rham. La chemise de ces pages annonce la connexion canonique en cohomologie de De~Rham ; y voir une construction de la connexion de Gauss--Manin est une inférence de la lecture, que les pages n'écrivent pas, et Lean n'en vérifie rien.

\noindent\emph{L'idée.} Les dérivées divisées absorbent les facteurs $2$ et $3$ du schwarzien classique, d'où une formule sans dénominateur, valable sur toute base. La rigidité se lit coefficient par coefficient : si $G_0$ est nul, le premier coefficient non affine de $s(ct + 1)$, en degré $k$, est tué par $\binom k3$, qu'il faut pouvoir inverser pour $3 \leq k < p^N$. Pour $p > 3$, $T^p$ suffit ; pour $p = 2$ ou~$3$, il faut $T^{p^2}$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 71 à 73 et 120 à 123, schwarzien à dérivées divisées\piste{93-integral-schwarzian-level-p2}]
La différence schwarzienne écrite avec les dérivées divisées $D^{(i)} = \frac{1}{i!}\frac{d^i}{dt^i}$, $G_0(t,s) = -D^{(3)}s/D^{(1)}s + (D^{(2)}s/D^{(1)}s)^2 = G/12$, est un cocycle à valeurs dans $\omega^{\otimes 2}$ défini sur toute base, caractéristiques $2$ et $3$ comprises. Sur un anneau local $A$ de caractéristique~$p$ (on a alors $\mathrm{Pic}(A) = 0$), pour tout $\alpha \in A$, un $s \in A[T]/(T^{p^N} - \alpha)$ avec $D^{(1)}s$ inversible et $G_0(t,s) = 0$ s'écrit $(at+b)/(ct+d)$ avec $a, b, c, d \in A$ et $ct + d$ inversible, pour $N = 1$ si $p > 3$ et pour $N = 2$ si $p = 2$ ou $3$.
\end{theoreme}
\end{encadre}

\begin{enonce}[Grothendieck, pages 121 à 123, anneau non local\piste{93-integral-schwarzian-level-p2}]
La même conclusion vaut sur tout anneau $A$ de caractéristique~$p$ tel que $\mathrm{Pic}(A) = 0$.
\end{enonce}
\begin{demopage}[pages 120 à 123]
Le facteur $12$, la relation de cocycle et la rigidité pour $\alpha = 0$ sont démontrés plus haut ; la page écrit $G = 12\,G_0$ sans le calcul (p.~120). Elle se ramène à $\alpha = 0$ (\q{OPS}) sans argument, puis, par deux changements de variable homographiques, à $s \equiv t \bmod t^3$ (p.~122). Si $s = t + at^d + \cdots$ avec $d \geq 3$, la comparaison de $D^{(3)}s\,D^{(1)}s$ et de $(D^{(2)}s)^2$ modulo $t^{d-2}$ donne $a\binom d3 = 0$, d'où $a = 0$ pour $p > 3$ (p.~122) ; pour $p = 2$ ou $3$, avec $T^{p^2}$, la page conclut par le critère de Lucas, le cas $p = 3$ refait en marge (p.~123). L'unicité de $G_0$ au signe près (p.~72) n'est pas démontrée.
\end{demopage}

\begin{proof}[Réduction à $\alpha = 0$]
Posons $q = p^N$ et $B = A[T]/(T^q - \alpha)$, et notons $\beta$ la classe de $T$. Sur $B$ lui-même, $T^q - \alpha = (T - \beta)^q$ par Frobenius : l'extension $A \to B$ est celle qui rend le cas $\alpha = 0$ applicable. L'application de Taylor $\theta(f) = f(\beta + Y)$, de $A[T]$ dans $B[Y]$, a pour coefficients les classes des $D^{(k)}f$, commute aux dérivées divisées et envoie $T^q - \alpha$ sur $Y^q$. Le polynôme $\theta(s)$ vérifie donc, sur la base $B$ et modulo $Y^q$, les hypothèses du cas $\alpha = 0$, et la rigidité démontrée plus haut donne
\[
\theta(s)\,(cY + 1) \equiv aY + s \pmod{Y^q}, \qquad c = -\frac{D^{(2)}s}{D^{(1)}s}, \quad a = D^{(1)}s + cs ,
\]
avec $a, c \in B$ : c'est l'homographie osculatrice en $\beta$, de vecteur de coefficients $v = (a,\ s - aT,\ c,\ 1 - cT)$ en la variable $T$, et l'on a $s\,(v_3 T + v_4) = v_1 T + v_2$ identiquement. Reste à descendre $v$ de $B$ à $A$. En dérivant la congruence une et deux fois en $Y$, on obtient pour chaque coordonnée
\[
(cY + 1)\,\theta(v_j) \equiv v_j \pmod{Y^q},
\]
ce qui dit que l'homographie osculatrice en $\beta + Y$ est la même, à un scalaire près. Pour $\ell = \lambda c + \mu (1 - cT)$, $\lambda, \mu \in A$, le produit $x = \ell^{q-1} v_j$ vérifie alors $(cY + 1)^q\,\theta(x) \equiv x$, et $(cY + 1)^q = 1 + c^q Y^q$ : $\theta(x) \equiv x$, c'est-à-dire $D^{(k)} x = 0$ dans $B$ pour $0 < k < q$. Un élément de $B$ ainsi tué est dans $A$ (on le voit sur le représentant de degré $< q$). Le vecteur $\ell^{q-1} v$ est donc dans $A^4$, et donne $s = (aT + b)/(cT + d)$ avec $cT + d = \ell^{q-1}$ ; de même $\ell^q \in A$. Il reste à choisir $\ell$ inversible. Avec $\gamma = c^q \in A$, on a $(1 - cT)^q = 1 - \gamma\alpha$. Si $A$ est local, $\gamma$ ou $1 - \gamma\alpha$ est inversible, et l'on prend $\ell = c$ ou $\ell = 1 - cT$.

Si l'on suppose seulement $\mathrm{Pic}(A) = 0$, on considère le sous-$A$-module $I$ de $B$ formé des $x = c'T + d$ ($c', d \in A$) tels que $s\,x = a'T + b'$ avec $a', b' \in A$ : ce sont les dénominateurs des homographies égales à $s$. Le coefficient de $Y^2$ dans $\theta(s)\,\theta(x) \equiv a'(\beta + Y) + b' \pmod{Y^q}$, où $q > 2$, donne $D^{(2)}s\cdot x + D^{(1)}s\cdot c' = 0$, donc $c\,x = c' \in A$ et $(1 - cT)\,x = d \in A$ : le module $J = Ac + A(1 - cT)$ vérifie $IJ \subseteq A$. Par ce qui précède, $c^{q-1}$ et $(1 - cT)^{q-1}$ sont dans $I$, et $\alpha\,c^{q-1}\cdot c + (1 - cT)^{q-1}(1 - cT) = \alpha\gamma + 1 - \gamma\alpha = 1$, donc $IJ = A$. Le module $I$ est un sous-$A$-module inversible de $B$, et sa classe dans $\mathrm{Pic}(A)$ est triviale : il est alors de la forme $Au$ avec $u$ inversible dans $B$ (suite exacte $A^\times \to B^\times \to \{\text{sous-modules inversibles}\} \to \mathrm{Pic}(A)$). Comme $u \in I$, on a $u = cT + d$ et $s\,u = aT + b$ avec $a, b, c, d \in A$.
\end{proof}

\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Lean démontre la réduction dans \href{\leanblob/AlgebraicGeometry/Folder93.lean}{\texttt{Folder93.\allowbreak{}lean}}, espace \texttt{Alpha}, avec $B$ = \texttt{AdjoinRoot}$(T^q - \alpha)$ : \texttt{$\theta$\_coeff}, \texttt{$\theta$\_D}, \texttt{$\theta$\_P} pour l'application de Taylor, \texttt{descent} pour la descente, \texttt{rigidity\_alpha} pour l'énoncé sur un anneau quelconque de caractéristique $p$ où $\binom k3$ est inversible pour $3 \leq k < q$, avec $\ell$ quelconque, et \texttt{rigidity\_alpha\_local}, \texttt{rigidity\_alpha\_of\_gt}, \texttt{rigidity\_alpha\_four}, \texttt{rigidity\_alpha\_nine} pour l'anneau local et les cas $p > 3$, $p = 2$, $p = 3$, puis \texttt{rigidity\_alpha\_pic}, \texttt{rigidity\_alpha\_pic\_of\_gt}, \texttt{rigidity\_alpha\_pic\_four}, \texttt{rigidity\_alpha\_pic\_nine} pour un anneau tel que $\mathrm{Pic}(A) = 0$ (hypothèse \texttt{Subsingleton (CommRing.Pic A)}), par le sous-module inversible $I$ et \texttt{Submodule.ker\_unitsToPic} de Mathlib. Les deux dernières clauses de la Proposition le sont aussi (GrothendieckArchivesProofs, pull request~163) : $ad - bc$ est inversible dans $A$, car $D^{(1)}s\,(cT + d)^2 = ad - bc$ dans $B$ et un élément de $A$ inversible dans $B$ l'est dans $A$, par la norme (\texttt{isUnit\_det}, \texttt{isUnit\_of\_isUnit\_of}) ; deux quadruplets représentant $s$ diffèrent d'un scalaire de $A$ dès que $p^N > 2$ (\texttt{homography\_unique\_B}, d'après le lemme d'algèbre \texttt{homography\_unique}). La normalisation $ad - bc = 1$ de la page ne vaut qu'au carré d'une unité près, puisque multiplier le quadruplet par $\lambda$ multiplie $ad - bc$ par $\lambda^2$. Le passage au faisceau sur une courbe, où $t$ n'est qu'une coordonnée locale, n'est pas formalisé.\par\endgroup

\begin{remarque}
La caractérisation des polynômes tués par les dérivées de Hasse d'ordre $0 < k < p^e$ en caractéristique~$p$ (ce sont les polynômes en $X^{p^e}$) vaut sous cette forme générale, avec le critère de divisibilité qu'elle utilise, tiré du théorème de Lucas (1878) \cite{lucas1878} sur les coefficients binomiaux modulo~$p$. Pour $p = 3$ elle porte sur les ordres $k < 9$, quand la marge n'emploie que $D^{(1)}$, $D^{(2)}$, $D^{(3)}$.
\end{remarque}

\begin{remarque}
Deux lemmes servent à la démonstration de la rigidité : le passage des dérivées de Hasse d'ordre $< p^e$ à travers la multiplication par $X^{p^e}$, et le critère selon lequel un polynôme $P$ est premier à $X - a$ si et seulement si $P(a)$ est inversible. Pour $a = 0$, il dit qu'un polynôme de terme constant inversible est premier à $X$, donc à $X^n$, ce qu'emploie la démonstration.
\end{remarque}

\rubrique{Non démontré ici} Hors du fibré trivial traité plus haut, en rang un et en rang quelconque, aucun énoncé du dossier sur la connexion de Gauss--Manin ou sur la $p$-courbure n'est démontré ici : ni la filtration du complexe de De~Rham relatif et la connexion qu'elle définit (pages~161 à~166), ni la descente de Cartier de la page~188 sous sa forme complète (l'injectivité de $A \otimes M^\nabla \to M$, et le faisceau sur un schéma lisse ; la génération par les sections horizontales est démontrée sur un module quelconque, voir plus haut), ni les foncteurs de Picard relatifs à connexion et l'existence d'un tenseur de $p$-courbure en rang quelconque (pages~205 à~212 ; la linéarité de $\psi$ en la section et sa $p$-linéarité en $D$, pour une connexion intégrable, sont démontrées sur un module quelconque, voir plus haut, pas l'existence du tenseur comme section d'un faisceau), ni le plan des pages~218 à~220. Ne sont pas démontrés non plus : la rigidité dans $A[X]$ ou dans les séries formelles en caractéristique $p$, avec des coefficients tués non constants, et sur une courbe lisse en caractéristique $p$ ; l'injectivité espérée page~121 du quotient de $\mathcal P_{X/S}$ par les homographies à coefficients dans $\mathcal O'_X$ dans $\mathrm{Conn}^0_{X/S}$ ; la construction des torseurs $\mathrm{Conn}_{X/S}$ et $\mathrm{Conn}_{0,X/S}$ ; l'unicité de $G_0$ au signe près sur $\mathbf Z$ (page~72) et l'unicité en caractéristique $p$ de la remarque~3 (page~73).
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{exemple*}[Grothendieck, pages 30 à 32 et 35, carte des structures spéciales de $M_{0,5}$\piste{148-m05-special-structures-chart}]\nonverifie
Comme points de base et générateurs d'une présentation du groupoïde de Teichmüller de cinq points sur la sphère, construite à partir de pièces de dimension modulaire $\leq 1$, la cote propose une carte de $542$ structures spéciales en neuf orbites sous $\mathfrak S_5$ sur trois niveaux ($12$ pentagonales, $20$ bitétraédriques et $30$ pyramidales ; $60 + 60 + 120$ ; $60 + 120 + 60$), reliées par $1620$ flèches en quatorze orbites.
\end{exemple*}
\end{encadre}
{\small Les relations sont annoncées et jamais écrites. Pour trois types de flèches, les sources et buts dessinés ne correspondent pas aux facteurs du décompte, que l'édition reproduit sans le vérifier, et \q{1620} surcharge un \q{1580} barré. Mathlib n'a pas le groupoïde de Teichmüller. On se reportera aux notes de Grothendieck (\lot{148}{2}{30}).\par}

\begin{encadre}
\begin{enonce}[Grothendieck, pages 30 et 32, les décomptes de la carte]\verifie[\leanblobmain]{Combinatorics/Folder148Chart}
Si chacun des neuf types de structures spéciales de la page~30 compte $120/|G|$ structures, où $G$ est son groupe d'automorphismes holomorphes, d'ordres $10$, $6$ et $4$ au niveau~$2$, $2$, $2$ et $1$ au niveau~$1$, $2$, $1$ et $2$ au niveau~$0$, les trois niveaux portent $62$, $240$ et $240$ structures, $542$ en tout. Les quatorze types de flèches de la page~32, comptés comme la lecture les tabule, forment trois groupes de $180$, $420$ et $1020$ flèches, $1620$ en tout.
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} Le groupe $\mathfrak S_5$, d'ordre $120$, permute les structures d'un même type, et $G$ est le stabilisateur de l'une d'elles ; d'où les $120/|G|$ structures du type, que la page inscrit dans son tableau. Ces nombres sont $12$, $20$, $30$ ; $60$, $60$, $120$ ; $60$, $120$, $60$ (\texttt{counts\_eq}), de sommes $62$, $240$ et $240$ par niveau et $542$ en tout (\texttt{vertices}). Les flèches de la page~32 se comptent par groupes : $60 + 120 = 180$ pour les flèches entre structures de niveau~$2$, $60 + 120 + 60 + 60 + 120 = 420$ et $120 + 120 + 120 + 120 + 360 + 120 + 60 = 1020$ pour les deux autres, soit quatorze types et $1620$ flèches (\texttt{arrows\_eq}). Lean décide ces égalités d'entiers. Il ne vérifie ni la liste des neuf types, ni leurs groupes d'automorphismes, ni le nombre de flèches de chaque type. Le $360$ du septième type du dernier groupe est celui que la lecture restitue sous une ligne surchargée, et pour trois types les sources et buts du tableau ne s'accordent pas avec les facteurs du décompte ; la carte elle-même reste donc non vérifiée. Les noms sont ceux de \href{\leanblobmain/Combinatorics/Folder148Chart.lean}{\texttt{Folder148Chart.\allowbreak{}lean}}.\par}

\begin{encadre}
\begin{definition*}[Grothendieck, pages 40 et 49 à 60, groupoïde de Teichmüller multimarqué\piste{148-multimarked-teichmuller-groupoid}]
Dans le groupoïde de Teichmüller des surfaces découpées, chaque cercle de découpe ou de bord $a$ porte un nombre quelconque $r(a) \geq 0$ de points marqués, qui forment un torseur sous le groupe tordu $\mathbf Z_a/r(a)$. Les opérations élémentaires sont, outre le découpage et le recollement, l'effacement partiel uniforme, restriction au sous-groupe d'ordre $r'$ divisant $r$, et le surmarquage uniforme, extension le long de $\mathbf Z/r \to \mathbf Z/dr$. Le recollement de deux cercles est défini à isomorphisme unique près dès qu'ils portent le même nombre de points et qu'on se donne un anti-isomorphisme de leurs torseurs.
\end{definition*}
\end{encadre}
{\small Depuis la révision du 4 décembre 2026 sur le fac-similé (passe machine non vérifiée par un lecteur), la définition du surmarquage uniforme se lit en entier : le seul mot illisible de la ligne, placé avant la virgule, semble un synonyme donné en incise (\q{surmarquage uniforme ou \ldots, de multiplic.\ par $d(a)$}, \q{ou} douteux), et la phrase qui ramène le recollement à $r(a) = r(a')$ se lit \q{on peut tjrs s'en tirer par surmarquages uniformes de côté et d'autre}, les quatre derniers mots douteux ; la restriction au sous-groupe d'ordre $r'$ corrige la page. Mathlib n'a pas le groupoïde de Teichmüller des surfaces découpées, et Lean ne vérifie pas la définition elle-même. Il vérifie l'unique énoncé qu'elle contient, l'unicité du recollement, dont la page affirme qu'il est \q{bien déterminé} sans dire pourquoi (encadré suivant). On se reportera aux notes de Grothendieck (\lot{148}{2}{40} et \lot{148}{3}{58}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 55 à 58, unicité du recollement\piste{148-multimarked-teichmuller-groupoid}]\verifie[\leanblobmain]{Combinatorics/Folder148}
Soient $a$ et $a'$ deux cercles orientés portant chacun $r \geq 1$ points marqués, ceux de $a$ formant un torseur $R_a$ sous $\mathbf Z/r$, et soit $u : R_a \to R_{a'}$ un anti-isomorphisme de torseurs. L'espace des homéomorphismes $a \to a'$ qui renversent l'orientation et induisent $u$ sur les points marqués est non vide et contractile. En particulier deux recollements le long de $u$ sont isotopes parmi les recollements le long de~$u$.
\end{theoreme*}
\end{encadre}
{\small Lean vérifie l'énoncé dans le modèle des relèvements. Le cercle est $\mathbf R/\mathbf Z$, orienté par $\mathbf R$ ; ses points marqués sont donnés par leurs relèvements $p : \mathbf Z \to \mathbf R$, strictement croissants avec $p(k + r) = p(k) + 1$, à des positions quelconques (\texttt{Marking}). Le point $p(k)$ porte l'étiquette $k \bmod r$, et le générateur de $\mathbf Z/r$ fait passer au point suivant dans le sens de l'orientation. Un anti-isomorphisme $u$ vérifie $u(x + 1) = u(x) - 1$, donc $u(x) = c - x$ (\texttt{antiIso\_eq}). Un homéomorphisme renversant l'orientation se relève en $F : \mathbf R \to \mathbf R$ continue, strictement décroissante, avec $F(x + 1) = F(x) - 1$ ; deux relèvements diffèrent d'un entier, et on normalise par $F(p(k)) = q(c - k)$ pour tout $k$, où $c \in \mathbf Z$ relève $u$. L'espace $\mathcal G(p, q, c)$ de ces $F$, muni de la topologie compacte-ouverte, est l'espace de l'énoncé (\texttt{gluings}). Il est non vide (\texttt{gluings\_nonempty}). On interpole $p$ de façon affine par morceaux, en un homéomorphisme croissant $h_p$ de $\mathbf R$ avec $h_p(k) = p(k)$ et $h_p(y + r) = h_p(y) + 1$ (\texttt{Marking.\allowbreak{}interpHomeomorph}), de même pour $q$, et $F = h_q \circ (c - \cdot) \circ h_p^{-1}$ convient. Il est convexe (\texttt{convex\_gluings}) : si $F$ et $G$ conviennent et $s + t = 1$ avec $s, t \geq 0$, alors $sF + tG$ est encore strictement décroissante, vérifie $(sF + tG)(x + 1) = (sF + tG)(x) - 1$ et prend en $p(k)$ la valeur $q(c - k)$. C'est l'argument de la lecture, qui raisonne arc par arc : la convexité vaut sur chaque arc entre deux points marqués consécutifs. Un convexe non vide est contractile par l'homotopie rectiligne (\texttt{contractibleSpace\_gluings}), donc connexe par arcs (\texttt{isPathConnected\_gluings}). Chaque élément est un homéomorphisme de $\mathbf R$ (\texttt{toHomeomorph}). Enfin, tout homéomorphisme décroissant qui envoie les points marqués de $a$ sur ceux de $a'$ induit un anti-isomorphisme $k \mapsto c - k$ (\texttt{exists\_antiIso}), de sorte que les espaces $\mathcal G(p, q, c)$ épuisent les recollements qui respectent les marquages. Lean vérifie ensuite l'énoncé sur le cercle lui-même, $\mathbf R/\mathbf Z$ (\texttt{AddCircle 1}). Un homéomorphisme du cercle y renverse l'orientation s'il admet un relèvement continu strictement décroissant, et l'espace de l'énoncé est celui des bijections continues ayant un tel relèvement et envoyant $p(k)$ sur $q(c - k)$ (\texttt{circleGluings}), muni de la topologie compacte-ouverte. Passer au quotient est un homéomorphisme de $\mathcal G(p, q, c)$ sur cet espace (\texttt{gluingsHomeomorph}), qui est donc contractile (\texttt{contractibleSpace\_circleGluings}). Trois points font la preuve. Un relèvement strictement décroissant d'un homéomorphisme est de degré $-1$ : $F(x + 1) - F(x)$ est un entier constant $n < 0$, et si $n \leq -2$ le théorème des valeurs intermédiaires donne $t \in [0, 1]$ avec $F(t) = F(0) - 1$, contre l'injectivité (\texttt{lift\_add\_one}). Les entiers $F(p(k)) - q(c - k)$ ne dépendent pas de $k$, puisque deux consécutifs diffèrent de moins de $1$, et on normalise en retranchant leur valeur (\texttt{exists\_gluing\_of\_mem}). Enfin si deux relèvements normalisés ont des images à distance uniforme $< \varepsilon \leq 1/2$, leur différence, nulle en $p(0)$ et partout à moins de $\varepsilon$ d'un entier, reste par connexité à moins de $\varepsilon$ de $0$ (\texttt{abs\_sub\_lt\_of\_dist\_lt}) ; c'est la continuité de l'inverse. Lean ne vérifie pas le groupoïde. Les noms sont ceux de \href{\leanblobmain/Combinatorics/Folder148.lean}{\texttt{Folder148.\allowbreak{}lean}}.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 49, recollement de cercles sans points marqués\piste{148-multimarked-teichmuller-groupoid}]\verifie[\leanblobmain]{Combinatorics/Folder148}
L'espace des homéomorphismes du cercle qui renversent l'orientation a le type d'homotopie du cercle, et son groupe fondamental est $\mathbf Z$. L'espace des recollements de deux cercles sans points marqués n'est donc pas contractible, contrairement au cas $r \geq 1$.
\end{theoreme*}
\end{encadre}
{\small La page prend $r(a) = 0$ sans commentaire, avec le groupe $\mathbf Z_a/0 = \mathbf Z$ ; l'énoncé est celui de la lecture. Lean le vérifie sur \texttt{AddCircle 1}, avec la même définition de l'orientation (\texttt{circleReversing}). L'application $f \mapsto (f(0), f - f(0))$ est un homéomorphisme sur le produit du cercle par l'espace des homéomorphismes renversants qui fixent $0$ (\texttt{circleReversingHomeomorph}). Ce dernier est l'espace de l'encadré précédent pour $r = 1$, $p = q = \mathrm{id}$ et $c = 0$, donc contractile, d'où l'équivalence d'homotopie avec le cercle (\texttt{circleReversingHomotopyEquiv}) et, par le groupe fondamental du cercle de Mathlib (\texttt{AddCircle.\allowbreak{}windingNumberIso}), l'isomorphisme $\pi_1 \simeq \mathbf Z$ (\texttt{circleReversing\_\allowbreak{}fundamentalGroup}). Lean ne vérifie pas que le générateur, la rotation complète d'un des deux bords, est le twist de Dehn le long du cercle de recollement, ni que le recollement devient unique une fois donné un torseur de cadrages sous $\mathbf Z$ ; ces deux points sont ceux de la lecture.\par}

\part{Champs, gerbes et catégories fibrées}
\section[Cote 62 : l'invariant $j$ d'une conique munie d'une trisection étale]{Cote 62 : l'invariant $j$ d'une conique munie d'une trisection étale\protect\verifie{AlgebraicGeometry/Folder62}}\label{sec:62}

\rubrique{Le feuillet} La cote 62, \emph{Courbes elliptiques (généralités -- vieille rédaction)}, notes que l'inventaire date \q{[à partir de 1963]}, décrit aux pages~41 à~53 les triplets $(X, X', s)$ formés d'une conique, d'une trisection étale et d'une section disjointe de $X'$, sur une base où $6$ est inversible. Dans une coordonnée qui envoie $X'$ sur $\{0, 1, \infty\}$, les six substitutions anharmoniques $t$, $1/t$, $1 - t$, $t/(t-1)$, $1/(1-t)$, $(t-1)/t$ forment $\mathfrak S_3$, et la page~39 calcule le quotient (11),
\[
  j(t) = -\frac{1}{27}\Bigl(\frac{(t+1)(2t-1)(t-2)}{t(t-1)}\Bigr)^2 ,
\]
revêtement galoisien de groupe $\mathfrak S_3$ non ramifié au-dessus de $\mathbf P^1 \smallsetminus \{0, 1, \infty\}$ ; l'involution $\kappa(t) = (t-2)/(2t-1)$ donne $j(\kappa t) = 1/j(t)$ (12) (\lot{62}{2}{39}). L'invariant du triplet est $j(s)$, et il détermine le triplet là où $j(j-1)$ est inversible (\lot{62}{3}{41}). Lean démontre cet énoncé fibre à fibre, sur un corps $K$ où $6$ est inversible, pour $t \notin \{0, 1\}$.

\rubrique{Énoncés} \emph{L'idée.} La fraction $j$, de degré~$6$, est le quotient de la droite par les six substitutions anharmoniques. La preuve écrit $j(s) - j(t)$ comme un multiple du produit des six facteurs $s - g(t)$ : les fibres de $j$ sont donc exactement les orbites de $\mathfrak S_3$. Les valeurs $0$ et $1$ sont celles des deux orbites exceptionnelles, de trois et de deux points, où une substitution non triviale fixe $t$.

\begin{encadre}
\begin{theoreme}[D'après les pages 39 à 47, l'invariant $j$\piste{62-triples-rigidified-moduli}]\label{thm:62-j}
Soit $K$ un corps où $6$ est inversible, et soient $s, t \in K \smallsetminus \{0, 1\}$. Alors $j(s) = j(t)$ si et seulement si $s$ est l'une des six images anharmoniques de $t$ ; en particulier $j$ est invariant par $\mathfrak S_3$. On a $j(t) = 0$ si et seulement si $t \in \{-1, 2, \frac12\}$, et $j(t) = 1$ si et seulement si $t^2 - t + 1 = 0$ ; aucune substitution non triviale ne fixe $t$ si et seulement si $j(t)(j(t) - 1) \neq 0$. Enfin $j = 1 - j_{\mathrm{cl}}/1728$, avec $j_{\mathrm{cl}}(t) = 256\,(t^2 - t + 1)^3/t^2(t-1)^2$, et $j(\kappa t)\,j(t) = 1$ pour $t \notin \{-1, 2, \frac12\}$.
\end{theoreme}
\end{encadre}

\begin{sloppypar}
\noindent L'énoncé tient tel que la lecture le donne (\texttt{j\_eq\_iff}, \texttt{stabilizer\_trivial\_iff}, \texttt{j\_eq\_one\_sub\_jcl}, \texttt{j\_kappa\_mul}, dans \href{\leanblob/AlgebraicGeometry/Folder62.lean}{\texttt{Folder62.\allowbreak{}lean}}). La différence $j(s) - j(t)$ vaut $\frac{4}{27}$ fois le produit des six facteurs $s - g(t)$, dénominateurs chassés, divisé par $(s(s-1)\,t(t-1))^2$ ; l'invariance et les fibres s'en déduisent d'un coup. Le rapprochement avec $j_{\mathrm{cl}}$ est de l'édition.
\end{sloppypar}

\begin{encadre}
\begin{theoreme*}[D'après les pages 41 à 53, trois descriptions des triplets]\nonverifie
Sur une base où $6$ est inversible, les triplets $(X, X', s)$ se décrivent de trois façons équivalentes : par un $\mathfrak S_3$-torseur $T$ muni d'une fonction $t$ sur $T$, $t$ et $t - 1$ inversibles, telle que $g \cdot t = g(t)$ ; par un faisceau inversible muni d'une trisection étale de somme nulle de son fibré vectoriel ; ou, par le quotient $q : X \to \mathbf P^1$ de degré~$6$, par l'invariant $j \in \Gamma(S, \mathcal O_S)$, qui détermine le triplet là où $j(j-1)$ est inversible.
\end{theoreme*}
\end{encadre}
{\small La transcription est très lacunaire ici : l'ouverture de la page~49 et la plus grande partie des pages~51 et~53 sont illisibles ou incertaines. Mathlib n'a pas les courbes de genre $0$ sur une base ni leurs trisections étales. On se reportera aux notes de Grothendieck (\lot{62}{3}{41}).\par}

\rubrique{La preuve en Lean} La preuve vérifiée ne connaît ni coniques, ni trisections, ni base $S$. Le groupe $\mathfrak S_3$ et ses deux orbites exceptionnelles, $\{-1, 2, \frac12\}$ au-dessus de $j = 0$ et les racines de $t^2 - t + 1$ au-dessus de $j = 1$, sont ceux du cocycle anharmonique de la section~\ref{sec:146}, où les points fixes $-1$ et $\zeta$ donnent l'exposant~$6$ ; la droite $U = \mathbf P^1 \smallsetminus \{0, 1, \infty\}$ est le $U_{0,3}$ de l'épinglage de Legendre de la section~\ref{sec:64}. En termes de champs, $j$ est l'application de $U$ vers son quotient grossier par $\mathfrak S_3$, et les triplets $(X, X', s)$ sont les points du champ quotient $[U/\mathfrak S_3]$ ; cette formulation est de l'édition et n'est pas démontrée ici.
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 14 et 15, Gr-champs épinglés et cohomologie relative\piste{103-gr-stacks-relative-cohomology-BG}]\nonverifie
Soient $G$ un Groupe sur un topos $X$, non nécessairement commutatif, et $N$ un $G$-Module. Les Gr-champs sur $X$ épinglés par $(G, N)$, qui sont pour l'essentiel des 2-gerbes sur le topos classifiant $B_G$ liées par $N$ et trivialisées sur $X$, correspondent au complexe tronqué $\tau_{\leq 2}(R\Gamma(B_G \bmod X, N)[1])$, cohomologie de $B_G$ relative à $q_G : X \to B_G$.
\end{theoreme*}
\end{encadre}
{\small Mathlib n'a pas les Gr-champs ni les topos classifiants. On se reportera aux notes de Grothendieck (\lot{103}{1}{14}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 3 à 5, suite exacte des champs de Picard épinglés\piste{134-1-picard-sign-sequence}]\nonverifie
Pour des faisceaux abéliens $M$, $N$ sur un topos, il existe une suite exacte de faisceaux $0 \to \mathrm{Ext}^2(M, N) \to P(M, N) \to \mathrm{Hom}(M, {}_2N) \to 0$, où $P(M, N)$ est le faisceau des champs de Picard épinglés par $M$, $N$ à équivalence près et où la dernière flèche est l'invariant de symétrie de $L \otimes L$. La page la tire, à titre heuristique, d'un triangle distingué.
\end{theoreme*}
\end{encadre}
{\small Mathlib n'a pas les champs de Picard sur un topos. On se reportera aux notes de Grothendieck (\lot{134-1}{1}{3}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 5, réalisation de l'invariant de symétrie\piste{134-1-sign-realisation-universal-argument}]\nonverifie
Sur tout topos, tout homomorphisme $M \to {}_2N$ est l'invariant de symétrie d'un champ de Picard épinglé par $M$, $N$ : l'obstruction, a priori dans $\mathrm{Ext}^3(M, N)$, est tuée par un argument \q{universel}, que la page annonce \q{sauf erreur} sans le donner.
\end{theoreme*}
\end{encadre}
{\small Mathlib n'a pas les champs de Picard ni leurs obstructions dans $\mathrm{Ext}^3$. On se reportera aux notes de Grothendieck (\lot{134-1}{1}{5}).\par}

\part{Topologie combinatoire, surfaces et cartes}
\lettres{Le 15 avril 1984, l'année de l'\emph{Esquisse d'un programme}, il écrit à Lipman Bers sur l'espace de Teichmüller et l'espace de Thurston des surfaces à bord, avec des modèles en disques et en tranches d'orange (\lot{67}{1}{15}). C'est la seule lettre datée du fonds sur les surfaces et leurs découpages.}
\section[Cote 152 : le dictionnaire des graphes circularisés et des contours]{Cote 152 : le dictionnaire des graphes circularisés et des contours\protect\verifie{Combinatorics/Folder152}}\label{sec:152}

\rubrique{Le feuillet} La cote 152, \emph{Catégorie des types de mots [dont arbres plans] : notes manuscrites (s.d.)}, douze pages que l'inventaire date \q{[à partir de 1982]}, décrit un arbre plan de trois manières et montre qu'elles sont équivalentes. Les pages~4 à~12, sous sa pagination $1, 1', 2, 2', 3, 3'$, forment un texte suivi. On découpe la surface le long d'un graphe circularisé et l'on obtient un \emph{contour}, réunion de polygones, un par face. Les pages~7 et~9 écrivent le dictionnaire entre les deux données, trois fois, et les trois formes ne s'accordent pas. La page~7 encadre des formules où seule la rotation intervient. La page~9 pose en tête \q{$\sigma_\Gamma = \sigma_C$, $\rho_\Gamma = \rho_C$}, puis dresse un tableau dont les deux dernières lignes associent $\rho_\Gamma \sigma_\Gamma$ à $\rho_C$ et $\rho_\Gamma$ à $\rho_C \sigma_C$. Elle encadre enfin un critère pour qu'un graphe soit un arbre, dont un mot, après \q{totalement non}, ne se lit pas, et qui s'achève sur une abréviation de lecture douteuse, \q{n.\ p.}, laquelle reprend sans doute ce mot (lecture de la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur) (\lot{152}{1}{9}). La lecture retient la convention du tableau.

\rubrique{Conventions}
\begin{definition}
Soit $D$ un ensemble, celui des arcs (arêtes orientées, ou demi-arêtes). Un \emph{graphe circularisé sans sommet isolé} sur $D$ est la donnée d'une involution sans point fixe $\sigma_\Gamma$ de $D$ (le renversement des arcs) et d'une permutation $\rho_\Gamma$ de $D$ (l'arc suivant autour de l'origine) ; ses sommets sont les orbites de $\rho_\Gamma$. Un \emph{contour} sur $D$ est la donnée d'une permutation $\rho_C$ de $D$ (l'arête suivante sur le contour orienté) et d'une involution sans point fixe $\sigma_C$ de $D$ (le recollement) ; ses polygones, ou faces, sont les cycles de $\rho_C$. Le graphe est \emph{connexe} si deux arcs quelconques sont reliés par une suite de pas $x \mapsto \rho_\Gamma x$ et $x \mapsto \sigma_\Gamma x$, parcourus dans un sens ou dans l'autre. Comme la lecture, on identifie l'ensemble $A(C)$ des arêtes du contour à celui des arcs par l'application \q{arête droite}.
\end{definition}

\rubrique{Énoncés}
\begin{enonce}[Équivalence, pages 7 et 9, sur les objets]
Sur un même ensemble $D$, les applications
\[
  (\sigma_\Gamma, \rho_\Gamma) \longmapsto (\rho_C, \sigma_C) = (\rho_\Gamma \sigma_\Gamma,\ \sigma_\Gamma),
  \qquad
  (\rho_C, \sigma_C) \longmapsto (\sigma_\Gamma, \rho_\Gamma) = (\sigma_C,\ \rho_C \sigma_C)
\]
sont des bijections réciproques entre graphes circularisés sans sommet isolé et contours munis d'une involution de recollement sans point fixe. Les trois formules $\sigma_C = \sigma_\Gamma$, $\rho_C = \rho_\Gamma \sigma_\Gamma$, $\rho_\Gamma = \rho_C \sigma_C$ valent ensemble, et les orbites de $\rho_C \sigma_C$ sont les sommets du graphe.
\end{enonce}

\begin{enonce}[Connexité, dans la démonstration du critère de la page 9]
Si $D$ est fini et que $\rho_C$ n'a qu'un cycle, le graphe est connexe.
\end{enonce}

\begin{enonce}[Critère encadré de la page 9, sous forme combinatoire{\protect\verifie[\leanblobmain]{Combinatorics/Folder152Criterion}}]
Soit $n \geq 1$ et soit un contour formé d'un seul polygone à $2n$ côtés numérotés dans l'ordre, $\rho_C$ étant la rotation $x \mapsto x + 1 \bmod 2n$, muni d'une involution de recollement sans point fixe $\sigma_C$. Le graphe associé a au plus $n + 1$ sommets ; il en a exactement $n + 1$, c'est-à-dire qu'il est un arbre, si et seulement si $\sigma_C$ est sans croisement : il n'existe pas $a < b < \sigma_C(a) < \sigma_C(b)$.
\end{enonce}

\begin{enonce}[Arbres plans et cordes sans croisement, pages 10 et 12{\protect\verifie[\leanblobmain]{Combinatorics/Folder152Catalan}}]
Soit $n \geq 0$. Les arbres plans à $n + 1$ sommets sont en bijection avec les involutions sans point fixe et sans croisement des $2n$ côtés d'un polygone : l'arbre est l'arbre dual du disque découpé par les cordes, un sommet par région, une arête par corde. Les uns et les autres sont comptés par le nombre de Catalan $C_n = \frac{1}{n+1}\binom{2n}{n}$. Pour $n \geq 1$, avec le critère précédent, les involutions sans point fixe des côtés d'un polygone à $2n$ côtés dont le recollement est un arbre sont donc au nombre de $C_n$.
\end{enonce}

\begin{remarque}
La tête de la page~9, $\rho_\Gamma = \rho_C$, est incompatible avec le tableau dès que $D$ n'est pas vide : jointe à $\rho_C = \rho_\Gamma \sigma_\Gamma$, elle forcerait $\sigma_\Gamma = \mathrm{id}$.
\end{remarque}

\begin{proof}[Démonstration de l'équivalence]
Tout repose sur $\sigma^2 = \mathrm{id}$ pour une involution. Partant de $(\sigma_\Gamma, \rho_\Gamma)$, on obtient le contour $(\rho_\Gamma \sigma_\Gamma, \sigma_\Gamma)$, dont l'involution est sans point fixe puisque c'est $\sigma_\Gamma$, puis le graphe $(\sigma_\Gamma, \rho_\Gamma \sigma_\Gamma \sigma_\Gamma) = (\sigma_\Gamma, \rho_\Gamma)$. Partant de $(\rho_C, \sigma_C)$, on obtient le graphe $(\sigma_C, \rho_C \sigma_C)$, puis le contour $(\rho_C \sigma_C \sigma_C, \sigma_C) = (\rho_C, \sigma_C)$. Les deux premières formules sont les définitions, et la troisième en résulte : $\rho_C \sigma_C = \rho_\Gamma \sigma_\Gamma \sigma_\Gamma = \rho_\Gamma$. Les permutations $\rho_C \sigma_C$ et $\rho_\Gamma$ étant égales, elles ont les mêmes orbites, qui sont les sommets.
\end{proof}

\begin{proof}[Démonstration de la connexité]
Soient $a, b \in D$. Comme $\rho_C$ n'a qu'un cycle et que $D$ est fini, il existe un entier $k \geq 0$ tel que $b = \rho_C^{\,k}(a)$. Raisonnons par récurrence sur $k$. Pour $k = 0$, $b = a$. Si $\rho_C^{\,k}(a)$ est relié à $a$, alors $\rho_C^{\,k+1}(a) = \rho_\Gamma\bigl(\sigma_\Gamma(\rho_C^{\,k}(a))\bigr)$ l'est aussi, par un pas $\sigma_\Gamma$ suivi d'un pas $\rho_\Gamma$.
\end{proof}

\begin{proof}[Démonstration du critère]
Le graphe est connexe par l'énoncé précédent et a $n$ arêtes, les paires de $\sigma_C$ ; il est donc un arbre exactement quand il a $n + 1$ sommets, les cycles de $\rho_\Gamma = \rho_C \sigma_C$. On raisonne par récurrence sur $n$, le cas $n = 1$ étant immédiat. Si deux côtés consécutifs $x$ et $x + 1$ sont recollés, $x + 1$ est un point fixe de $\rho_\Gamma$ et $\rho_\Gamma$ envoie $x$ sur $x + 2$ ; retirer ces deux côtés donne un polygone à $2n - 2$ côtés, enlève exactement un cycle, et ne crée ni ne supprime de croisement, puisqu'un croisement ne peut pas passer par deux côtés consécutifs. S'il n'y a pas de tels côtés, $\rho_\Gamma$ n'a pas de point fixe, donc au plus $n$ cycles ; et $\sigma_C$ a un croisement, car un recollement sans croisement recolle toujours deux côtés consécutifs : un arc $a < \sigma_C(a)$ de longueur minimale. La preuve de la lecture passe par le genre de la surface recollée, que Mathlib n'a pas ; celle-ci n'en a pas besoin. La réciproque \q{arbre $\Rightarrow$ un seul polygone} demande la borne du genre pour les cartes à plusieurs faces ; elle est démontrée plus bas, sans surfaces.
\end{proof}

\begin{proof}[Démonstration des arbres plans]
Une forêt plane $(t_1, \dots, t_k)$, où $t_1$ a pour enfants la forêt $c$, donne la corde de $0$ à $2|c| + 1$, les cordes de $c$ à l'intérieur et celles de $(t_2, \dots, t_k)$ après : c'est une involution sans point fixe et sans croisement. Réciproquement, une telle involution se coupe au partenaire de $0$ : un croisement interdit à une corde de sortir de l'intervalle intérieur, ce qui donne les deux forêts par récurrence. Les forêts planes à $n$ sommets sont en bijection avec les arbres binaires à $n$ nœuds (correspondance de rotation), comptés par $C_n$ dans Mathlib. Les arbres plans sont ceux de la bibliothèque \emph{Enumerative Combinatorics}, copiée dans le dépôt ; par l'arbre dual, sa démonstration de la proposition~6.2.1 de Stanley relie aussi ces involutions aux découpages d'un polygone convexe par des diagonales. Que l'arbre construit soit l'arbre dual du disque découpé est l'image de la lecture ; la bijection est démontrée, pas la topologie. Le compte par $C_n$ est une remarque de l'édition, pas de Grothendieck.
\end{proof}

\begin{proof}[Démonstration de la remarque]
Si $\rho_\Gamma = \rho_\Gamma \sigma_\Gamma$, la composition à gauche par $\rho_\Gamma^{-1}$ donne $\sigma_\Gamma = \mathrm{id}$, et tout arc serait un point fixe de $\sigma_\Gamma$, ce qui est exclu dès qu'il y a un arc.
\end{proof}

La figure~\ref{fig:152-arbre} suit le dictionnaire sur l'arbre plan à trois arêtes issues d'un même sommet. Les six arcs sont numérotés de sorte que $1$, $2$, $3$ partent du centre et que $\sigma_\Gamma$ échange $1$ et $4$, $2$ et $5$, $3$ et $6$ ; la rotation est $\rho_\Gamma = (1\,2\,3)$, qui fixe $4$, $5$, $6$. Alors $\rho_C = \rho_\Gamma\sigma_\Gamma$ envoie $1$ sur $\rho_\Gamma(4) = 4$, $4$ sur $\rho_\Gamma(1) = 2$, et ainsi de suite : $\rho_C = (1\,4\,2\,5\,3\,6)$ n'a qu'un cycle, le contour est un hexagone, et l'énoncé de connexité s'applique. Les sommets se lisent aux coins de l'hexagone : entre le côté $x$ et le côté $\rho_C x$ se trouve l'orbite de $\rho_\Gamma$ qui contient $\rho_C x$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=stealth, every node/.style={font=\small}]
\begin{scope}
\foreach \ang/\o/\r in {90/1/4, 210/2/5, 330/3/6} {
  \begin{scope}[rotate=\ang]
  \draw[black!35, line width=2.4pt] (0,0) -- (2,0);
  \draw[->, shorten >=5pt, shorten <=5pt] (0,-0.17) -- (2,-0.17);
  \draw[<-, shorten >=5pt, shorten <=5pt] (0,0.17) -- (2,0.17);
  \fill (2,0) circle (1.8pt);
  \end{scope}
  \node at ([shift={(\ang-90:0.36)}]\ang:1.05) {$\o$};
  \node at ([shift={(\ang+90:0.36)}]\ang:1.05) {$\r$};
}
\fill (0,0) circle (1.8pt);
\draw[->, black!60] (105:0.5) arc[start angle=105, end angle=195, radius=0.5];
\node[black!60] at (150:0.8) {\footnotesize $\rho_\Gamma$};
\end{scope}
\begin{scope}[xshift=6.3cm, yshift=0.15cm]
\foreach \k in {0,...,5} \coordinate (h\k) at ({90-60*\k}:1.8);
\fill[black!8] (h0)--(h1)--(h2)--(h3)--(h4)--(h5)--cycle;
\foreach \a/\b in {0/1, 1/2, 2/3, 3/4, 4/5, 5/0} \draw[->, shorten >=2pt, shorten <=2pt] (h\a) -- (h\b);
\foreach \k/\l in {0/1, 1/4, 2/2, 3/5, 4/3, 5/6} \node at ({60-60*\k}:1.33) {$\l$};
\foreach \k in {0,...,5} \fill (h\k) circle (1.5pt);
\foreach \k/\v in {0/{1,2,3}, 1/{4}, 2/{1,2,3}, 3/{5}, 4/{1,2,3}, 5/{6}} \node[black!70] at ({90-60*\k}:2.28) {\footnotesize $\{\v\}$};
\node[black!60] at (0,0) {\footnotesize $\rho_C$};
\end{scope}
\end{tikzpicture}
\caption{À gauche, un arbre plan à trois arêtes et ses six arcs : $\sigma_\Gamma$ échange les deux arcs d'une même arête, $\rho_\Gamma = (1\,2\,3)$ tourne autour du centre. À droite, le contour obtenu en découpant le plan le long de l'arbre : un seul polygone, dont les côtés se succèdent selon $\rho_C = \rho_\Gamma\sigma_\Gamma = (1\,4\,2\,5\,3\,6)$, et que $\sigma_C = \sigma_\Gamma$ recolle en identifiant les côtés $1$ et $4$, $2$ et $5$, $3$ et $6$. Les coins portent les sommets, orbites de $\rho_C\sigma_C = \rho_\Gamma$ : le centre trois fois, chaque feuille une fois.}
\label{fig:152-arbre}
\end{figure}

\begin{remarque}
L'équivalence est le dictionnaire classique des cartes combinatoires, où les faces sont les cycles du produit de la rotation et de l'involution. Il remonte aux systèmes de rotation d'Edmonds (1960) ; sa forme par une paire de permutations est celle de Jacques (1968) \cite{jacques1968} et de Cori (1975) \cite{cori1975}.
\end{remarque}

\begin{remarque}
L'équivalence est établie sur les objets, les deux données vivant sur le même ensemble ; les morphismes ne sont examinés ni ici ni sur la page.
\end{remarque}

\begin{enonce}[Borne du genre, et le critère encadré de la page 9 tout entier{\protect\verifie[\leanblobmain]{Combinatorics/Folder152Genus}}]\leavevmode
\begin{enumerate}
\item Soient $D$ un ensemble fini à $2n$ éléments, $\sigma$ une involution sans point fixe de $D$ et $\rho$ une permutation de $D$ telle que le groupe engendré par $\sigma$ et $\rho$ soit transitif. Le nombre de cycles de $\rho$ plus celui de $\rho\sigma$ est au plus $n + 2$ : pour la carte, sommets plus faces $\leq$ arêtes $+ 2$, c'est-à-dire genre $\geq 0$.
\item Un arbre à $n \geq 1$ arêtes a un contour formé d'un seul polygone.
\item (Critère) Pour $n \geq 1$, $\Gamma$ est un arbre si et seulement si son contour est un seul polygone, c'est-à-dire qu'une numérotation des côtés envoie $\rho_C$ sur la rotation $x \mapsto x + 1 \bmod 2n$, et que le recollement $\sigma_C$ est sans croisement dans cette numérotation.
\end{enumerate}
\end{enonce}

\begin{proof}
1) On recolle les arêtes une à une. Pour une partie $S$ de $D$ stable par $\sigma$, soient $\tau_S$ égale à $\sigma$ sur $S$ et à l'identité ailleurs, et $k_S$ le nombre d'orbites du groupe engendré par $\rho$ et $\tau_S$. Par récurrence sur $|S| = 2m$, le nombre de cycles de $\rho$ plus celui de $\rho\tau_S$ est au plus $2k_S + m$. Ajouter l'arête $\{d, \sigma d\}$ multiplie $\rho\tau_S$ par la transposition $(d\ \sigma d)$, qui change le nombre de cycles d'au plus un. Si $d$ et $\sigma d$ étaient déjà dans une même orbite, $k$ ne change pas et le nombre de cycles croît d'au plus un ; sinon $k$ baisse d'un, et, $d$ et $\sigma d$ étant dans des cycles distincts de $\rho\tau_S$, la transposition les fusionne et le nombre de cycles baisse. Pour $S = D$, la transitivité donne $k = 1$. 2) Pour un arbre, connexe, les sommets sont au nombre de $n + 1$, cycles de $\rho_\Gamma$, et les faces sont les cycles de $\rho_C = \rho_\Gamma\sigma_\Gamma$ ; par~1), $\rho_C$ a au plus un cycle, donc exactement un. 3) Le sens direct est~2), suivi du critère sous forme combinatoire, que l'on applique après avoir numéroté les côtés dans l'ordre du cycle de $\rho_C$ ; la réciproque est ce même critère.
\end{proof}

\begin{remarque}
La lecture obtient la borne par la formule d'Euler et le genre de la surface recollée, preuve qu'elle donne comme la sienne ; celle-ci est combinatoire, et la borne~1) est un complément de l'édition, pas un énoncé de la page. Le mot illisible de \q{totalement non \dots} est lu, comme dans la lecture, \q{sans croisement}. Voir \texttt{numCycles\_add\_numCycles\_le}, \texttt{une\_face\_of\_arbre}, \texttt{arbre\_iff\_nonCrossing\_of\_polygone} et \texttt{critere} dans \href{\leanblobmain/Combinatorics/Folder152Genus.lean}{\texttt{Folder152Genus.\allowbreak{}lean}}.
\end{remarque}

\rubrique{Non démontré ici} Les plongements dans une surface orientée et les circularisations (page~4) ; la formule d'Euler et le genre de la surface recollée eux-mêmes ; la fonctorialité ; les pages~2 et~3 ; l'énoncé (ii) des pages~10 et~12 comme équivalence de catégories, avec des disques non nécessairement orientés.
\section[Cote 88 : l'ordre $2\nu$ et la trichotomie des cartes standard]{Cote 88 : l'ordre $2\nu$ et la trichotomie des cartes standard\protect\verifie{Combinatorics/Folder88}}\label{sec:88}

\rubrique{Le feuillet} La cote 88, \emph{Cartes standards : notes manuscrites (s.d.)}, quinze pages sans date, appartient au groupe \q{Géométrie et topologie combinatoire} que l'inventaire date \q{1976-[vers 1986]}. Elle contient deux textes. Le premier, sous le titre de chemise \q{Cartes associées aux syst.\ de Racines}, remplace un système de racines par son groupe de Weyl, le torseur de ses bases et ses réflexions simples. Il fait opérer des involutions $\sigma_0, \dots, \sigma_{\ell-1}$ sur les drapeaux du complexe qu'il en tire, et calcule à la page~8 l'ordre du dernier produit : \q{ordre de $\pi = \sigma_{\ell-2}\,\sigma_{\ell-1} = 2\nu$}, $\nu$ étant \q{le ppcm des $n_{ij}$} (\lot{88}{1}{8}). Le second, intitulé de sa main \q{Théorème (à prouver)}, énonce en sept articles la théorie des cartes régulières de type $(p, q)$. Son article~(6), à la page~14, les répartit en sphériques, euclidiennes et hyperboliques par des listes de couples (\lot{88}{1}{14}). Deux énoncés de la lecture sont démontrés ici : la proposition de la page~8, et l'arithmétique qui trie les cas de l'article~(6).

\rubrique{Conventions}

\begin{definition}
Soient $W$ un groupe, $R$ un ensemble non vide sur lequel $W$ opère librement et transitivement, $I$ un ensemble fini de cardinal $\ell \geq 2$, et $\varphi : R \times I \to W$ une application telle que
\[
  \text{a)}\ \ \varphi(wr, i) = w\,\varphi(r, i)\,w^{-1}, \qquad \varphi(r, i)^2 = 1 \qquad (w \in W,\ r \in R,\ i \in I).
\]
Soit $\mathrm{Rep}'(I)$ l'ensemble des bijections $u : [1, \ell] \to I$, et $\tau$ la transposition de $\ell - 1$ et $\ell$. On définit sur $R \times \mathrm{Rep}'(I)$
\[
  \sigma_{\ell-2}(r, u) = (r,\ u \circ \tau), \qquad
  \sigma_{\ell-1}(r, u) = \bigl(\varphi(r, u(\ell))\, r,\ u\bigr).
\]
Pour $g \in W$, on note $\operatorname{ord}(g)$ le générateur positif ou nul du sous-groupe $\{k \in \mathbf Z \mid g^k = 1\}$, qui est nul si $g$ est d'ordre infini, et de même pour une permutation. On pose $n_{ij} = \operatorname{ord}\bigl(\varphi(r, i)\varphi(r, j)\bigr)$ et $\nu = \operatorname{ppcm}\{n_{ij} \mid i \neq j\}$, un ppcm dont un terme est nul étant nul.
\end{definition}

\noindent Dans la lecture, $W$ est le groupe de Weyl, $R$ l'ensemble des bases, $\varphi(r, i)$ la réflexion simple d'indice $i$ relative à la base $r$ ; seules sont retenues ici, des quatre conditions a) à d) que la lecture énonce, la condition a) et la moitié $\varphi(r,i)^2 = 1$ de c).

\rubrique{Énoncés}

\begin{enonce}[Proposition, page 8]
L'ordre de $\sigma_{\ell-2}\sigma_{\ell-1}$ sur $R \times \mathrm{Rep}'(I)$ est $2\nu$, où $\nu$ est le plus petit commun multiple des $n_{ij}$, $i \neq j$.
\end{enonce}

\begin{enonce}[Article (6), page 14 : l'arithmétique]
Soient $p, q \geq 1$ des entiers, le type $(p, q)$ étant atteint au sens de l'article~(2) : on exclut $(1, q)$ pour $q \neq 2$ et $(p, 1)$ pour $p \neq 2$. Alors
\begin{enumerate}
\item $\frac1p + \frac1q > \frac12$ si et seulement si $p = 2$, ou $q = 2$, ou $(p, q)$ est l'un de $(3,3)$, $(3,4)$, $(4,3)$, $(3,5)$, $(5,3)$ ;
\item $\frac1p + \frac1q = \frac12$ si et seulement si $(p, q)$ est l'un de $(4,4)$, $(3,6)$, $(6,3)$ ;
\item pour $p, q \geq 3$, $\frac1p + \frac1q < \frac12$ si et seulement si $p + q \geq 9$ et $(p, q) \neq (3,6), (6,3)$.
\end{enumerate}
\end{enonce}

\begin{enonce}[Article (6), page 14 : le triangle hyperbolique{\protect\verifie[\leanblobmain]{Combinatorics/Folder88Hyperbolic}}]
Soient $p, q \geq 2$. Il existe dans le plan hyperbolique un triangle d'angles $\frac\pi2$, $\frac\pi p$, $\frac\pi q$ si et seulement si $2(p + q) < pq$, c'est-à-dire dans le cas hyperbolique de~(3) ; le groupe engendré par les réflexions par rapport à ses trois côtés est alors discret.
\end{enonce}

On pose $\pi = \sigma_{\ell-1}\sigma_{\ell-2}$, le produit avec lequel calcule la page~6, et, pour $(r, u)$ donné, $a = \varphi(r, u(\ell-1))$ et $b = \varphi(r, u(\ell))$.

\begin{lemme}\label{lem:88-invol}
$\sigma_{\ell-2}$ et $\sigma_{\ell-1}$ sont des involutions ; par suite $\sigma_{\ell-2}\sigma_{\ell-1} = \pi^{-1}$.
\end{lemme}

\begin{proof}
Pour $\sigma_{\ell-2}$, c'est $\tau^2 = \mathrm{id}$. Pour $\sigma_{\ell-1}$, posons $s = \varphi(r, i)$ avec $i = u(\ell)$ ; par a), $\varphi(sr, i) = s\,s\,s^{-1} = s$, de sorte que $\sigma_{\ell-1}^2(r, u) = (s^2 r, u) = (r, u)$. Alors $\sigma_{\ell-2}\sigma_{\ell-1} = \sigma_{\ell-2}^{-1}\sigma_{\ell-1}^{-1} = (\sigma_{\ell-1}\sigma_{\ell-2})^{-1}$.
\end{proof}

\begin{lemme}\label{lem:88-carre}
On a $\pi(r, u) = \bigl(a\, r,\ u \circ \tau\bigr)$ ; pour tout $g \in W$, $\pi^2(g r, u) = (g\,ab\,r, u)$ ; et, pour tout entier $m \geq 0$, $\pi^{2m}(r, u) = \bigl((ab)^m r,\ u\bigr)$ et la seconde composante de $\pi^{2m+1}(r, u)$ est différente de $u$.
\end{lemme}

\begin{proof}
Comme $(u \circ \tau)(\ell) = u(\ell - 1)$, $\pi(r, u) = \sigma_{\ell-1}(r, u \circ \tau) = (a r, u \circ \tau)$. Pour $g \in W$, a) donne $\varphi(gr, u(\ell-1)) = g a g^{-1}$, d'où $\pi(gr, u) = (g a r, u \circ \tau)$ ; puis, $(u \circ \tau)(\ell - 1) = u(\ell)$ et $(u \circ \tau) \circ \tau = u$, et a) donne $\varphi(gar, u(\ell)) = (ga)\,b\,(ga)^{-1}$, d'où $\pi(gar, u \circ \tau) = (g a b r, u)$. La formule pour $\pi^{2m}$ s'en déduit par récurrence, en appliquant la précédente à $g = (ab)^m$. Enfin $\pi^{2m+1}(r, u) = \pi\bigl((ab)^m r, u\bigr)$ a pour seconde composante $u \circ \tau$, et $(u \circ \tau)(\ell) = u(\ell - 1) \neq u(\ell)$ puisque $u$ est injective.
\end{proof}

\begin{lemme}\label{lem:88-fixe}
Pour tout entier $k \geq 0$, $\pi^k(r, u) = (r, u)$ si et seulement si $2\, n_{u(\ell-1),\, u(\ell)}$ divise $k$.
\end{lemme}

\begin{proof}
Si $k = 2m$ est pair, $\pi^k(r, u) = ((ab)^m r, u)$ par le lemme~\ref{lem:88-carre} ; l'action étant libre, c'est $(r, u)$ si et seulement si $(ab)^m = 1$, c'est-à-dire si et seulement si $\operatorname{ord}(ab)$ divise $m$, soit $2\operatorname{ord}(ab)$ divise $k$. Si $k$ est impair, $\pi^k(r, u) \neq (r, u)$ par le même lemme, et $2\operatorname{ord}(ab)$ ne divise pas $k$. Enfin $ab = \varphi(r, u(\ell-1))\varphi(r, u(\ell))$ est d'ordre $n_{u(\ell-1), u(\ell)}$ par le lemme suivant, qui assure que cet ordre ne dépend pas de $r$.
\end{proof}

\begin{lemme}\label{lem:88-indep}
L'ordre de $\varphi(r, i)\varphi(r, j)$ ne dépend pas de $r \in R$. Et pour $i \neq j$ dans $I$, il existe $u \in \mathrm{Rep}'(I)$ avec $u(\ell - 1) = i$ et $u(\ell) = j$.
\end{lemme}

\begin{proof}
Soient $r, r' \in R$ ; par transitivité, $r' = wr$ pour un $w \in W$, et par a), $\varphi(r', i)\varphi(r', j) = w\,\varphi(r, i)\varphi(r, j)\,w^{-1}$, qui est conjugué de $\varphi(r, i)\varphi(r, j)$ et a donc le même ordre. Pour la seconde assertion, partons d'une bijection $e : [1, \ell] \to I$, qui existe puisque $I$ a $\ell$ éléments. On la compose à gauche par la transposition de $e(\ell - 1)$ et de $i$, pour obtenir $u_1$ avec $u_1(\ell - 1) = i$, puis par la transposition de $u_1(\ell)$ et de $j$. Comme $u_1(\ell) \neq i$ et $j \neq i$, cette seconde transposition fixe $i$, et la bijection obtenue envoie $\ell - 1$ sur $i$ et $\ell$ sur $j$.
\end{proof}

\begin{proof}[Démonstration de la proposition]
Par le lemme~\ref{lem:88-invol}, $\sigma_{\ell-2}\sigma_{\ell-1}$ a le même ordre que $\pi$. Montrons que $\pi^k = \mathrm{id}$ si et seulement si $2n_{ij}$ divise $k$ pour tous $i \neq j$. Si $\pi^k = \mathrm{id}$ et $i \neq j$, prenons $u$ comme au lemme~\ref{lem:88-indep} et un $r$ quelconque de $R$, qui n'est pas vide : le lemme~\ref{lem:88-fixe} en $(r, u)$ donne $2n_{ij} \mid k$. Réciproquement, pour tout $(r, u)$, les indices $u(\ell - 1)$ et $u(\ell)$ sont distincts, et le lemme~\ref{lem:88-fixe} donne $\pi^k(r, u) = (r, u)$. Or $2n_{ij} \mid k$ pour tous $i \neq j$ équivaut à $2\nu \mid k$ : si c'est le cas pour tous, $k$ est pair, puisqu'il existe au moins un couple $i \neq j$, et $k/2$ est un multiple commun des $n_{ij}$, donc de $\nu$ ; la réciproque vient de ce que chaque $n_{ij}$ divise $\nu$. Ainsi $\{k \mid \pi^k = \mathrm{id}\} = 2\nu\,\mathbf Z$, et l'ordre de $\pi$ est $2\nu$.
\end{proof}

\begin{proof}[Démonstration de l'arithmétique de (6)]
Pour $p, q \geq 1$, $\frac1p + \frac1q > \frac12$, $= \frac12$, $< \frac12$ équivalent respectivement à $pq < 2(p + q)$, $pq = 2(p + q)$, $pq > 2(p + q)$, c'est-à-dire à $(p-2)(q-2) < 4$, $= 4$, $> 4$. Si $p \geq 7$, $pq < 2(p+q)$ entraîne $q \leq 2$, et symétriquement ; hors de ces cas, il reste un nombre fini de couples avec $p, q \leq 6$, qu'on examine un à un. Pour~(1), $p = 2$ ou $q = 2$ donnent $0 < 4$ ; $p = 1$ n'est permis qu'avec $q = 2$, et $q = 1$ qu'avec $p = 2$ ; pour $p, q \geq 3$, $(p-2)(q-2) \in \{1, 2, 3\}$ laisse exactement $(3,3)$, $(3,4)$, $(4,3)$, $(3,5)$, $(5,3)$. Pour~(2), $p$ ou $q$ égal à $1$ ou $2$ est exclu, puisque $(p-2)(q-2)$ vaut alors $0$, ou $2 - q$ ou $2 - p$, qui est au plus $1$ ; pour $p, q \geq 3$, $(p-2)(q-2) = 4$ donne $(3,6)$, $(4,4)$, $(6,3)$. Pour~(3), les couples $p, q \geq 3$ qui ne vérifient pas $(p-2)(q-2) > 4$ sont les huit couples obtenus en~(1) et~(2). Six d'entre eux, les cinq de~(1) et $(4,4)$, sont exactement les couples $p, q \geq 3$ de somme au plus~$8$ ; les deux autres, $(3,6)$ et $(6,3)$, sont de somme~$9$. Un couple $p, q \geq 3$ vérifie donc $(p-2)(q-2) > 4$ si et seulement si $p + q \geq 9$ et $(p, q) \neq (3,6), (6,3)$.
\end{proof}

La figure~\ref{fig:88-types} place les types $(p, q)$ autour de l'hyperbole $(p - 2)(q - 2) = 4$, qui porte les trois types euclidiens et sépare les sphériques, en dessous, des hyperboliques, au-dessus. La droite $p + q = 9$ du point~(3) passe par $(3, 6)$ et $(6, 3)$, sur l'hyperbole, et laisse en dessous les six autres couples $p, q \geq 3$ qui ne sont pas hyperboliques.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.62cm, y=0.62cm, >=stealth, every node/.style={font=\small}]
\draw[->, black!55] (0.4,0.4) -- (8.9,0.4) node[right] {$p$};
\draw[->, black!55] (0.4,0.4) -- (0.4,8.9) node[above] {$q$};
\foreach \k in {1,...,8} { \node[below, black!70] at (\k,0.4) {\footnotesize $\k$}; \node[left, black!70] at (0.4,\k) {\footnotesize $\k$}; }
\draw[black!45, densely dashed] (0.9,8.1) -- (8.1,0.9) node[right, black!60] {\footnotesize $p + q = 9$};
\draw[black!70] plot[domain=2.62:8.45, samples=80, smooth] (\x, {2 + 4/(\x - 2)});
\node[black!70, anchor=west] at (8.55,2.62) {\footnotesize $(p - 2)(q - 2) = 4$};
\foreach \p/\q in {1/2, 2/1, 2/2, 2/3, 2/4, 2/5, 2/6, 2/7, 2/8, 3/2, 3/3, 3/4, 3/5, 4/2, 4/3, 5/2, 5/3, 6/2, 7/2, 8/2} \fill (\p,\q) circle (3pt);
\foreach \p/\q in {3/6, 4/4, 6/3} \fill[frise] (\p,\q) circle (3.4pt);
\foreach \p/\q in {3/7, 3/8, 4/5, 4/6, 4/7, 4/8, 5/4, 5/5, 5/6, 5/7, 5/8, 6/4, 6/5, 6/6, 6/7, 6/8, 7/3, 7/4, 7/5, 7/6, 7/7, 7/8, 8/3, 8/4, 8/5, 8/6, 8/7, 8/8} \draw[fill=white] (\p,\q) circle (2.6pt);
\begin{scope}[xshift=10.2cm, yshift=3.1cm]
\fill (0,1.2) circle (3pt); \node[anchor=west] at (0.4,1.2) {sphérique, $\frac1p + \frac1q > \frac12$};
\fill[frise] (0,0) circle (3.4pt); \node[anchor=west] at (0.4,0) {euclidien, $\frac1p + \frac1q = \frac12$};
\draw[fill=white] (0,-1.2) circle (2.6pt); \node[anchor=west] at (0.4,-1.2) {hyperbolique, $\frac1p + \frac1q < \frac12$};
\end{scope}
\end{tikzpicture}
\caption{Les types $(p, q)$ atteints, $p, q \leq 8$. Les sphériques sont les $(2, q)$, les $(p, 2)$ et les cinq types platoniciens $(3, 3)$, $(3, 4)$, $(4, 3)$, $(3, 5)$, $(5, 3)$ ; les euclidiens, sur l'hyperbole, sont $(4, 4)$, $(3, 6)$, $(6, 3)$. Parmi les $p, q \geq 3$, les hyperboliques sont les couples de somme au moins~$9$, hors de $(3, 6)$ et $(6, 3)$. Les types $(1, q)$, $q \neq 2$, et $(p, 1)$, $p \neq 2$, sont exclus.}
\label{fig:88-types}
\end{figure}

\begin{remarque}
La proposition demande seulement un groupe $W$ opérant librement et transitivement sur $R$ et une application $\varphi$ vérifiant a) et $\varphi(r, i)^2 = 1$. Que $W$ soit un groupe de Weyl, la condition b), la présentation c) et le graphe de Coxeter d) n'interviennent pas.
\end{remarque}

\begin{remarque}
La finitude de $W$ n'intervient pas : avec la convention adoptée pour l'ordre, la formule $2\nu$ vaut encore quand un $n_{ij}$ est infini.
\end{remarque}

\begin{remarque}
La page~14 donne, après $(c_1)$, deux formes numériques du cas hyperbolique, écrites l'une dans l'autre : \q{$p + q \geqslant 10$ ou $(p,q) = (4,5)$ ou $(p,q) = (5,4)$} et, serrée dessous, une ligne lue \q{$p + q \geqslant 9$ et $(p,q) \neq (3,6), (6,3)$}, où le chiffre $9$ et le \q{et} sont empâtés et de lecture douteuse. Cette seconde forme est celle qui est démontrée en~(3). La lecture est celle de la révision du 28~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; la première transcription fondait les deux lignes en une condition \q{$p + q \geqslant 10$ ou $(p,q) \neq (3,6), (6,3)$}, fausse, qui était un artefact et que la lecture avait remplacée par la forme de~(3).
\end{remarque}

\begin{remarque}
La répartition des types $(p, q)$ en sphériques, euclidiens et hyperboliques selon le signe de $\frac1p + \frac1q - \frac12$ figure au chapitre~8 de Coxeter et Moser (1957) \cite{coxetermoser1957}. La réalisation de toute carte de type $(p, q)$ comme quotient de la carte universelle par un sous-groupe du groupe triangulaire, régulière si et seulement si le sous-groupe est distingué, est due à Jones et Singerman (1978) \cite{jonessingerman1978}.
\end{remarque}

\begin{remarque}
Dans la lecture, la présentation de Coxeter du groupe cartographique,
\[
\widehat\Gamma = \langle \sigma_0, \sigma_1, \sigma_2 \mid \sigma_i^2,\ (\sigma_0\sigma_2)^2 \rangle,
\]
est une définition reprise de l'\emph{Esquisse d'un programme}. Elle n'appelle pas de démonstration.
\end{remarque}

\begin{proof}[Démonstration du triangle hyperbolique]
L'écart $\pi - (\frac\pi2 + \frac\pi p + \frac\pi q)$ vaut $\frac{\pi}{2pq}\bigl(pq - 2(p + q)\bigr)$ ; il est donc positif exactement quand $2(p + q) < pq$. Or un triangle hyperbolique d'angles $\alpha, \beta, \gamma \geq 0$ existe si et seulement si $\alpha + \beta + \gamma < \pi$, et le groupe engendré par les réflexions par rapport aux côtés d'un triangle dont les angles sont de la forme $\pi/n$ est discret \cite[§§~7.16 et~10.6]{beardon1983}. Ces deux résultats sont ceux de la bibliothèque \emph{lean-low-dimensional-topology}, dont le dépôt dépend ; la preuve ne fait que les appliquer aux angles $\frac\pi2$, $\frac\pi p$, $\frac\pi q$. Les images du triangle par ce groupe pavent le plan, et le groupe cartographique $\Gamma_{p,q}$ y opère par sa présentation de Coxeter. Que cette opération soit fidèle, c'est-à-dire que $\Gamma_{p,q}$ soit ce groupe de réflexions, n'est pas démontré.
\end{proof}

\rubrique{Non démontré ici} L'application $\mathrm{Aut}(\Sigma) \to \mathrm{Aut}(\Phi(\Sigma))$ (pages~3 et~4) ; les autres relations entre les $\sigma_i$ ; la triangulation de la sphère ; les articles (1) à~(5) et~(7) ; dans~(6), que le groupe cartographique soit le groupe de réflexions du triangle, et les cas sphérique et euclidien sur la sphère et le plan.
\section[Cote 161-6 : le nombre d'or et les six axes de l'icosaèdre]{Cote 161-6 : le nombre d'or et les six axes de l'icosaèdre\protect\verifie[\leanblobmain]{Geometry/Folder161_6}}\label{sec:161-6}

\rubrique{Le feuillet} La cote 161-6, \emph{Graphes, icosaèdre [etc.] : notes manuscrites (s.d.)}, trente-trois pages que l'inventaire date \q{[à partir de 1973-vers 1977]}, réunit trois sujets sur des feuillets volants. Le premier est l'icosaèdre régulier. Une mise au net à l'encre le construit à partir de deux vecteurs unitaires orthogonaux $u$, $v$ et de l'angle $\theta = 2\pi/5$ (\lot{161-6}{1}{3}, \lot{161-6}{1}{4}), démontre que ses rotations sont au nombre de soixante (\lot{161-6}{1}{8}), puis le réduit à son graphe (\lot{161-6}{1}{10}). Deux pages calculent le nombre $2\cos(2\pi/5)$ dans l'anneau des racines cinquièmes de l'unité (\lot{161-6}{1}{14}, \lot{161-6}{1}{12}). La page~21 transporte l'icosaèdre sur une base quelconque, relativement à une forme quadratique (\lot{161-6}{2}{21}). On démontre ici ce qui, dans ces pages, est un calcul fini : la condition d'existence du triangle équilatéral, l'équation du nombre d'or et la fin du calcul de la page~6, l'équiangularité des six axes et le décompte des sommets, arêtes et faces. Les graphes sur les surfaces des pages~24 à~33 et le produit de frames des pages~12, 13 et~15 ne sont pas traités.

\rubrique{Contexte} \emph{Le nombre d'or, pour commencer.} Le nombre d'or $\varphi = (1 + \sqrt5)/2$ est la racine positive de $t^2 = t + 1$ ; son inverse $\varphi^{-1} = \varphi - 1 = (\sqrt5 - 1)/2$ est racine de $t^2 + t - 1 = 0$. Il apparaît dans le pentagone régulier : le rapport de la diagonale au côté y vaut $\varphi$, et $2\cos(2\pi/5) = \varphi^{-1}$. Comme cinq faces de l'icosaèdre se rencontrent en chaque sommet, le pentagone des voisins d'un sommet fait entrer $\varphi$ dans toutes les mesures du solide. La mise au net ne le nomme jamais : il y figure sous la forme de l'équation $\eta^2 + \eta - 1 = 0$, avec $\eta = 2\cos(2\pi/5)$ ; la page~12 l'écrit $\gamma$, la page~21 $\gamma$ et $c$.

\rubrique{Conventions} $E = \mathbb R^3$, de produit scalaire $B'(x, y) = x \cdot y$, de forme quadratique $Q(x) = x \cdot x$ et de forme polaire $B = 2B'$. Pour deux droites $D$, $D'$ engendrées par $x$ et $y$, on pose avec la page~12 $\cos'(D, D') = B(x, y)^2/(Q(x)Q(y)) - 2$, qui vaut $2\cos 2\alpha$ si $\alpha$ est l'angle des deux droites, défini au signe près. Les douze sommets sont pris, à similitude près, aux points
\[
(0, \pm 1, \pm\varphi), \qquad (\pm 1, \pm\varphi, 0), \qquad (\pm\varphi, 0, \pm 1),
\]
et les six axes sont les droites qui joignent deux sommets opposés, engendrées par $(0, 1, \pm\varphi)$, $(1, \pm\varphi, 0)$, $(\pm\varphi, 0, 1)$.

\subsection*{Le triangle équilatéral et l'angle $\alpha$ (pages 3 à 6)}

\rubrique{Énoncés} Sur la sphère unité, la page~3 trace le grand cercle issu de $u$ dans la direction $v$, $x(\alpha) = u\cos\alpha + v\sin\alpha$, et le même cercle tourné d'un angle $\theta$ autour de $u$. Les points $u$, $x$ et $x'$ obtenus à l'abscisse $\alpha$ forment un triangle isocèle, équilatéral si et seulement si
\[
(1')\qquad \cos\alpha = \frac{\cos\theta}{1 - \cos\theta}.
\]
La marge de la page~4 conclut qu'une solution existe pour $\theta \geq \pi/3$ (\lot{161-6}{1}{4}).

\begin{enonce}[Pages 3 et 4, forme corrigée par la lecture]
Pour $0 < \theta \leq \pi$, il existe $\alpha$ avec $0 < \alpha < \pi$ et $\cos\alpha = \cos\theta/(1 - \cos\theta)$ si et seulement si $\theta > \pi/3$. Pour $\theta = 2\pi/5$, on a $\cos(2\pi/5) = (\sqrt5 - 1)/4$, la solution est $\cos\alpha = 1/\sqrt5$, et $\cos 2\alpha = -3/5$.
\end{enonce}

\begin{proof}
Sur $[0, \pi]$, le cosinus est strictement décroissant, donc $\cos\theta < 1$ et $1 - \cos\theta > 0$. Si $\alpha$ existe, $\cos\alpha < 1$, d'où $\cos\theta < 1 - \cos\theta$, soit $\cos\theta < 1/2 = \cos(\pi/3)$ et $\theta > \pi/3$. Réciproquement, si $\theta > \pi/3$, alors $\cos\theta < 1/2$ et le quotient $q = \cos\theta/(1 - \cos\theta)$ est $< 1$ ; comme $\cos\theta \geq -1$, il est $\geq -1/2 > -1$. On prend $\alpha = \arccos q$, qui est dans $]0, \pi[$. Pour $\theta = 2\pi/5$, $\cos(2\pi/5) = 2\cos^2(\pi/5) - 1$ avec $\cos(\pi/5) = (1 + \sqrt5)/4$, ce qui donne $(\sqrt5 - 1)/4$ ; alors $q = (\sqrt5 - 1)/(5 - \sqrt5) = 1/\sqrt5$, car $(\sqrt5 - 1)\sqrt5 = 5 - \sqrt5$. Enfin $2/5 - 1 = -3/5$.
\end{proof}

\noindent En Lean : \texttt{exists\_alpha\_iff}, \texttt{cos\_two\_pi\_div\_five}, \texttt{cos\_alpha} et \texttt{cos\_two\_alpha}. L'inégalité doit être stricte : pour $\theta = \pi/3$, $q = 1$ et la seule solution est $\alpha = 0$, où le triangle se réduit à un point. C'est la correction que porte la lecture.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[pt/.style={circle, fill, inner sep=1.2pt}, lab/.style={font=\scriptsize, inner sep=1pt}]
\draw[black!35] (0,0) circle (2.2);
\draw[black!30] (-1.293,-1.302) -- (-1.198,-1.350) -- (-1.100,-1.394) -- (-0.999,-1.434) -- (-0.895,-1.471) -- (-0.788,-1.503) -- (-0.680,-1.531) -- (-0.569,-1.555) -- (-0.457,-1.575) -- (-0.344,-1.590) -- (-0.230,-1.601) -- (-0.115,-1.608) -- (0.000,-1.610) -- (0.115,-1.608) -- (0.230,-1.601) -- (0.344,-1.590) -- (0.457,-1.575) -- (0.569,-1.555) -- (0.680,-1.531) -- (0.788,-1.503) -- (0.895,-1.471) -- (0.999,-1.434) -- (1.100,-1.394) -- (1.198,-1.350) -- (1.293,-1.302) -- (1.385,-1.251) -- (1.472,-1.196) -- (1.556,-1.138) -- (1.635,-1.077) -- (1.710,-1.013) -- (1.780,-0.946) -- (1.845,-0.877) -- (1.905,-0.805) -- (1.960,-0.731) -- (2.010,-0.655) -- (2.054,-0.577) -- (2.092,-0.497) -- (2.125,-0.417) -- (2.152,-0.335) -- (2.173,-0.252) -- (2.188,-0.168) -- (2.197,-0.084) -- (2.200,0.000);
\draw[black!30, dashed] (2.197,0.084) -- (2.188,0.168) -- (2.173,0.252) -- (2.152,0.335) -- (2.125,0.417) -- (2.092,0.497) -- (2.054,0.577) -- (2.010,0.655) -- (1.960,0.731) -- (1.905,0.805) -- (1.845,0.877) -- (1.780,0.946) -- (1.710,1.013) -- (1.635,1.077) -- (1.556,1.138) -- (1.472,1.196) -- (1.385,1.251) -- (1.293,1.302) -- (1.198,1.350) -- (1.100,1.394) -- (0.999,1.434) -- (0.895,1.471) -- (0.788,1.503) -- (0.680,1.531) -- (0.569,1.555) -- (0.457,1.575) -- (0.344,1.590) -- (0.230,1.601) -- (0.115,1.608) -- (0.000,1.610) -- (-0.115,1.608) -- (-0.230,1.601) -- (-0.344,1.590) -- (-0.457,1.575) -- (-0.569,1.555) -- (-0.680,1.531) -- (-0.788,1.503) -- (-0.895,1.471) -- (-0.999,1.434) -- (-1.100,1.394) -- (-1.198,1.350) -- (-1.293,1.302) -- (-1.385,1.251) -- (-1.472,1.196) -- (-1.556,1.138) -- (-1.635,1.077) -- (-1.710,1.013) -- (-1.780,0.946) -- (-1.845,0.877) -- (-1.905,0.805) -- (-1.960,0.731) -- (-2.010,0.655) -- (-2.054,0.577) -- (-2.092,0.497) -- (-2.125,0.417) -- (-2.152,0.335) -- (-2.173,0.252) -- (-2.188,0.168) -- (-2.197,0.084) -- (-2.200,0.000);
\draw[black!30] (-2.197,-0.084) -- (-2.188,-0.168) -- (-2.173,-0.252) -- (-2.152,-0.335) -- (-2.125,-0.417) -- (-2.092,-0.497) -- (-2.054,-0.577) -- (-2.010,-0.655) -- (-1.960,-0.731) -- (-1.905,-0.805) -- (-1.845,-0.877) -- (-1.780,-0.946) -- (-1.710,-1.013) -- (-1.635,-1.077) -- (-1.556,-1.138) -- (-1.472,-1.196) -- (-1.385,-1.251) -- (-1.293,-1.302);
\draw[thick] (0.000,1.500) -- (-0.024,1.475) -- (-0.048,1.451) -- (-0.072,1.425) -- (-0.095,1.399) -- (-0.119,1.373) -- (-0.143,1.347) -- (-0.167,1.319) -- (-0.190,1.292) -- (-0.214,1.264) -- (-0.237,1.235) -- (-0.261,1.206) -- (-0.284,1.177) -- (-0.307,1.147) -- (-0.330,1.117) -- (-0.353,1.087) -- (-0.376,1.056) -- (-0.399,1.025) -- (-0.422,0.993) -- (-0.444,0.961) -- (-0.466,0.929) -- (-0.489,0.896) -- (-0.511,0.863) -- (-0.532,0.830) -- (-0.554,0.797) -- (-0.576,0.763) -- (-0.597,0.729) -- (-0.618,0.695) -- (-0.639,0.661) -- (-0.659,0.626) -- (-0.680,0.591) -- (-0.700,0.556) -- (-0.720,0.521) -- (-0.740,0.485) -- (-0.759,0.450) -- (-0.778,0.414) -- (-0.797,0.378) -- (-0.816,0.342) -- (-0.834,0.306) -- (-0.852,0.269) -- (-0.870,0.233) -- (-0.888,0.197) -- (-0.905,0.160) -- (-0.922,0.124) -- (-0.938,0.087) -- (-0.955,0.050) -- (-0.970,0.014) -- (-0.986,-0.023) -- (-1.001,-0.060) -- (-1.016,-0.096) -- (-1.031,-0.133) -- (-1.045,-0.169) -- (-1.059,-0.206) -- (-1.072,-0.242) -- (-1.086,-0.279) -- (-1.098,-0.315) -- (-1.111,-0.351) -- (-1.123,-0.387) -- (-1.134,-0.423) -- (-1.146,-0.459) -- (-1.157,-0.494);
\draw[thick] (0.000,1.500) -- (0.024,1.475) -- (0.048,1.451) -- (0.072,1.425) -- (0.095,1.399) -- (0.119,1.373) -- (0.143,1.347) -- (0.167,1.319) -- (0.190,1.292) -- (0.214,1.264) -- (0.237,1.235) -- (0.261,1.206) -- (0.284,1.177) -- (0.307,1.147) -- (0.330,1.117) -- (0.353,1.087) -- (0.376,1.056) -- (0.399,1.025) -- (0.422,0.993) -- (0.444,0.961) -- (0.466,0.929) -- (0.489,0.896) -- (0.511,0.863) -- (0.532,0.830) -- (0.554,0.797) -- (0.576,0.763) -- (0.597,0.729) -- (0.618,0.695) -- (0.639,0.661) -- (0.659,0.626) -- (0.680,0.591) -- (0.700,0.556) -- (0.720,0.521) -- (0.740,0.485) -- (0.759,0.450) -- (0.778,0.414) -- (0.797,0.378) -- (0.816,0.342) -- (0.834,0.306) -- (0.852,0.269) -- (0.870,0.233) -- (0.888,0.197) -- (0.905,0.160) -- (0.922,0.124) -- (0.938,0.087) -- (0.955,0.050) -- (0.970,0.014) -- (0.986,-0.023) -- (1.001,-0.060) -- (1.016,-0.096) -- (1.031,-0.133) -- (1.045,-0.169) -- (1.059,-0.206) -- (1.072,-0.242) -- (1.086,-0.279) -- (1.098,-0.315) -- (1.111,-0.351) -- (1.123,-0.387) -- (1.134,-0.423) -- (1.146,-0.459) -- (1.157,-0.494);
\draw[thick, dashed] (-1.157,-0.494) -- (-1.122,-0.500) -- (-1.087,-0.505) -- (-1.051,-0.510) -- (-1.015,-0.515) -- (-0.979,-0.520) -- (-0.943,-0.525) -- (-0.906,-0.529) -- (-0.869,-0.534) -- (-0.831,-0.538) -- (-0.794,-0.542) -- (-0.756,-0.546) -- (-0.717,-0.549) -- (-0.679,-0.553) -- (-0.640,-0.556) -- (-0.601,-0.559) -- (-0.562,-0.562) -- (-0.523,-0.564) -- (-0.483,-0.567) -- (-0.443,-0.569) -- (-0.404,-0.571) -- (-0.364,-0.573) -- (-0.324,-0.575) -- (-0.283,-0.576) -- (-0.243,-0.577) -- (-0.203,-0.578) -- (-0.162,-0.579) -- (-0.122,-0.580) -- (-0.081,-0.581) -- (-0.041,-0.581) -- (0.000,-0.581) -- (0.041,-0.581) -- (0.081,-0.581) -- (0.122,-0.580) -- (0.162,-0.579) -- (0.203,-0.578) -- (0.243,-0.577) -- (0.283,-0.576) -- (0.324,-0.575) -- (0.364,-0.573) -- (0.404,-0.571) -- (0.443,-0.569) -- (0.483,-0.567) -- (0.523,-0.564) -- (0.562,-0.562) -- (0.601,-0.559) -- (0.640,-0.556) -- (0.679,-0.553) -- (0.717,-0.549) -- (0.756,-0.546) -- (0.794,-0.542) -- (0.831,-0.538) -- (0.869,-0.534) -- (0.906,-0.529) -- (0.943,-0.525) -- (0.979,-0.520) -- (1.015,-0.515) -- (1.051,-0.510) -- (1.087,-0.505) -- (1.122,-0.500) -- (1.157,-0.494);
\draw[black!40] (0.000,1.500) -- (-0.034,1.465) -- (-0.068,1.429) -- (-0.101,1.393) -- (-0.135,1.355) -- (-0.169,1.317) -- (-0.202,1.277) -- (-0.236,1.237) -- (-0.269,1.196) -- (-0.302,1.154) -- (-0.335,1.111) -- (-0.367,1.068) -- (-0.400,1.024) -- (-0.432,0.979) -- (-0.463,0.933) -- (-0.495,0.887) -- (-0.526,0.840) -- (-0.557,0.793) -- (-0.587,0.745) -- (-0.617,0.696) -- (-0.647,0.648) -- (-0.676,0.598) -- (-0.704,0.548) -- (-0.732,0.498) -- (-0.760,0.448) -- (-0.787,0.397) -- (-0.814,0.346) -- (-0.840,0.295) -- (-0.865,0.243) -- (-0.890,0.191) -- (-0.914,0.140) -- (-0.938,0.088) -- (-0.961,0.036) -- (-0.983,-0.016) -- (-1.005,-0.068) -- (-1.026,-0.120) -- (-1.046,-0.172) -- (-1.066,-0.224) -- (-1.085,-0.275) -- (-1.103,-0.327) -- (-1.120,-0.378) -- (-1.136,-0.429) -- (-1.152,-0.480) -- (-1.167,-0.530) -- (-1.181,-0.580) -- (-1.195,-0.629) -- (-1.207,-0.678) -- (-1.219,-0.727) -- (-1.230,-0.775) -- (-1.240,-0.823) -- (-1.249,-0.870) -- (-1.257,-0.916) -- (-1.265,-0.962) -- (-1.271,-1.007) -- (-1.277,-1.052) -- (-1.282,-1.095) -- (-1.286,-1.138) -- (-1.289,-1.181) -- (-1.291,-1.222) -- (-1.293,-1.263) -- (-1.293,-1.302);
\draw[black!40] (0.000,1.500) -- (0.034,1.465) -- (0.068,1.429) -- (0.101,1.393) -- (0.135,1.355) -- (0.169,1.317) -- (0.202,1.277) -- (0.236,1.237) -- (0.269,1.196) -- (0.302,1.154) -- (0.335,1.111) -- (0.367,1.068) -- (0.400,1.024) -- (0.432,0.979) -- (0.463,0.933) -- (0.495,0.887) -- (0.526,0.840) -- (0.557,0.793) -- (0.587,0.745) -- (0.617,0.696) -- (0.647,0.648) -- (0.676,0.598) -- (0.704,0.548) -- (0.732,0.498) -- (0.760,0.448) -- (0.787,0.397) -- (0.814,0.346) -- (0.840,0.295) -- (0.865,0.243) -- (0.890,0.191) -- (0.914,0.140) -- (0.938,0.088) -- (0.961,0.036) -- (0.983,-0.016) -- (1.005,-0.068) -- (1.026,-0.120) -- (1.046,-0.172) -- (1.066,-0.224) -- (1.085,-0.275) -- (1.103,-0.327) -- (1.120,-0.378) -- (1.136,-0.429) -- (1.152,-0.480) -- (1.167,-0.530) -- (1.181,-0.580) -- (1.195,-0.629) -- (1.207,-0.678) -- (1.219,-0.727) -- (1.230,-0.775) -- (1.240,-0.823) -- (1.249,-0.870) -- (1.257,-0.916) -- (1.265,-0.962) -- (1.271,-1.007) -- (1.277,-1.052) -- (1.282,-1.095) -- (1.286,-1.138) -- (1.289,-1.181) -- (1.291,-1.222) -- (1.293,-1.263) -- (1.293,-1.302);
\node[pt] at (0.000,1.500) {}; \node[lab,above=2pt] at (0.000,1.500) {$u$};
\node[pt] at (-1.157,-0.494) {}; \node[lab,left=2pt] at (-1.157,-0.494) {$x$};
\node[pt] at (1.157,-0.494) {}; \node[lab,right=2pt] at (1.157,-0.494) {$x'$};
\draw[black!70] (-0.357,1.081) -- (-0.326,1.066) -- (-0.293,1.051) -- (-0.259,1.039) -- (-0.224,1.028) -- (-0.188,1.018) -- (-0.151,1.010) -- (-0.114,1.004) -- (-0.076,1.000) -- (-0.038,0.997) -- (0.000,0.996) -- (0.038,0.997) -- (0.076,1.000) -- (0.114,1.004) -- (0.151,1.010) -- (0.188,1.018) -- (0.224,1.028) -- (0.259,1.039) -- (0.293,1.051) -- (0.326,1.066) -- (0.357,1.081);
\node[lab] at (0.000,0.713) {$\theta$};
\node[lab,left=2pt] at (-0.680,0.591) {$\alpha$}; \node[lab,right=2pt] at (0.680,0.591) {$\alpha$};
\end{tikzpicture}
\caption{Le triangle isocèle de la page~3 sur la sphère unité, pour $\theta = 2\pi/5$ : deux grands cercles issus de $u$ font l'angle $\theta$, et $x$, $x'$ sont à la distance $\alpha$ de $u$. Le triangle est équilatéral si et seulement si le troisième côté, en tireté, a lui aussi la longueur $\alpha$, ce qui demande $\cos\alpha = \cos\theta/(1 - \cos\theta)$, donc $\theta > \pi/3$ ; ici $\cos\alpha = 1/\sqrt5$. Figure de l'édition ; Grothendieck trace ces deux arcs en marge de la page~3 (\lot{161-6}{1}{3}).}
\label{fig:161-6-triangle}
\end{figure}

Les douze points sont alors $\pm u$ et $\pm x_i$, $x_i = u\cos\alpha + v_i\sin\alpha$, les $v_i$ étant les cinq directions tangentes d'angles $i\theta$ (figure~\ref{fig:161-6-calotte}). La page~5 veut montrer que la rotation $r = R_{w,\alpha} \circ R_{u,-\theta/2}$ envoie la calotte de sommet $u$ sur la calotte de sommet $x_0$. La page~6 vérifie la première des six relations nécessaires et s'arrête sur la troisième (\lot{161-6}{1}{6}). La lecture achève le calcul. Les coordonnées selon $w$ concordent d'elles-mêmes, et les autres se ramènent, avec $c = \cos\alpha$, à deux identités :
\[
\text{(A)}\quad c\,\bigl(1 - \cos\tfrac{2\pi}{5}\bigr) = \cos\tfrac{2\pi}{5}, \qquad \text{(B)}\quad c\,\bigl(1 + \cos\tfrac{\pi}{5}\bigr) = \cos\tfrac{\pi}{5}.
\]

\begin{enonce}[Page 6, achevée par la lecture]
Pour $c = 1/\sqrt5$, les identités (A) et (B) sont vraies.
\end{enonce}

\begin{proof}
(A) est la relation (1$'$), $c = \cos\theta/(1 - \cos\theta)$, multipliée par $1 - \cos\theta$. Pour (B), $\cos(\pi/5) = (1 + \sqrt5)/4$, et l'identité s'écrit $(5 + \sqrt5)/(4\sqrt5) = (1 + \sqrt5)/4$, soit $5 + \sqrt5 = \sqrt5 + 5$.
\end{proof}

\noindent En Lean : \texttt{identity\_A} et \texttt{identity\_B}. La réduction des six relations à (A) et (B) est celle de la lecture ; elle n'est pas formalisée. C'est seulement à cet endroit que $\theta = 2\pi/5$ intervient : la page~5 note que la construction des calottes vaut pour tout $\theta = 2\pi/m$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, pt/.style={circle, fill, inner sep=1.2pt}, lab/.style={font=\scriptsize, inner sep=1pt}]
\foreach \i in {0,...,4} {
  \coordinate (x\i) at ({90+72*\i}:2);
  \coordinate (y\i) at ({270+72*\i}:2);
}
\coordinate (u) at (0,0);
\draw[black!40, dashed] (y0) -- (y1) -- (y2) -- (y3) -- (y4) -- cycle;
\fill[black!7] (u) -- (x0) -- (x1) -- cycle;
\draw (x0) -- (x1) -- (x2) -- (x3) -- (x4) -- cycle;
\foreach \i in {0,...,4} \draw (u) -- (x\i);
\draw (x0) -- (y3) -- (x1) -- (y4) -- (x2) -- (y0) -- (x3) -- (y1) -- (x4) -- (y2) -- cycle;
\foreach \i in {0,...,4} {
  \node[pt] at (x\i) {}; \node[lab] at ({90+72*\i}:2.35) {$x_{\i}$};
  \node[pt, black!55] at (y\i) {}; \node[lab, black!60] at ({270+72*\i}:2.38) {$x'_{\i}$};
}
\node[pt] at (u) {}; \node[lab, fill=white] at (0.28,0.22) {$u$};
\end{tikzpicture}
\caption{L'icosaèdre de la page~4 vu le long de l'axe $u$, $u' = -u$ caché derrière $u$. En noir, la calotte de sommet $u$, les cinq points $x_i$ en ordre circulaire, et les dix arêtes $\{x_i, x'_{i \pm 2}\}$ de la ceinture ; en tireté, le pentagone des $x'_i = -x_i$ de la face cachée. Grisé, le triangle icosaédral $\{u, x_0, x_1\}$. Figure de l'édition ; Grothendieck dessine l'icosaèdre en perspective en marge de la page~21 (figure~\ref{fig:161-6-axes}).}
\label{fig:161-6-calotte}
\end{figure}

\subsection*{L'équation du nombre d'or (pages 14 et 12)}

Les pages~14 et~12, à lire dans cet ordre, travaillent sur $\mathbb Z[\tfrac15]$, dans l'anneau $B = A[T]/(1 + T + T^2 + T^3 + T^4)$ des racines primitives cinquièmes de l'unité. Elles posent $\eta = \zeta + \zeta^{-1}$, $\eta' = \zeta^2 + \zeta^{-2}$, calculent la trace et la norme et en tirent \q{L'équation de $\gamma$ est donc $\gamma^2 + \gamma - 1 = 0$} (\lot{161-6}{1}{14}, \lot{161-6}{1}{12}).

\begin{enonce}[Pages 14 et 12]
Soit $A$ un anneau commutatif et $\zeta \in A$ tel que $1 + \zeta + \zeta^2 + \zeta^3 + \zeta^4 = 0$. Alors $\zeta^5 = 1$, et, pour $\eta = \zeta + \zeta^4$ et $\eta' = \zeta^2 + \zeta^3$,
\[
\eta + \eta' = -1, \qquad \eta\eta' = -1, \qquad \eta^2 + \eta - 1 = 0, \qquad \eta' = \eta^2 - 2, \qquad \eta = \eta'^2 - 2.
\]
Sur $\mathbb R$, avec $\zeta = e^{2i\pi/5}$, $\eta = 2\cos(2\pi/5) = \varphi^{-1} = (\sqrt5 - 1)/2$.
\end{enonce}

\begin{proof}
$\zeta^5 - 1 = (\zeta - 1)(1 + \zeta + \dots + \zeta^4) = 0$, donc $\zeta^{-1} = \zeta^4$ et $\zeta^{-2} = \zeta^3$. La trace est $\zeta + \zeta^2 + \zeta^3 + \zeta^4 = -1$. La norme est $\zeta^3 + \zeta^4 + \zeta^6 + \zeta^7 = \zeta^3 + \zeta^4 + \zeta + \zeta^2 = -1$. Un polynôme unitaire de degré~$2$ dont $\eta$ et $\eta'$ sont les racines est $t^2 - (\eta + \eta')t + \eta\eta' = t^2 + t - 1$. Enfin $\eta^2 = \zeta^2 + 2\zeta^5 + \zeta^8 = \eta' + 2$, et de même $\eta'^2 = \zeta^4 + 2 + \zeta = \eta + 2$. Sur $\mathbb R$, la valeur de $\cos(2\pi/5)$ vient de l'énoncé précédent, et $\varphi^{-1} = \varphi - 1$.
\end{proof}

\noindent En Lean : \texttt{trace\_norm}, \texttt{eta\_eq\_inv\_goldenRatio} et \texttt{eta\_golden}, avec le nombre d'or \texttt{Real.goldenRatio} de mathlib. L'énoncé ne demande aucune hypothèse sur l'anneau, ni que $5$ y soit inversible : c'est le passage à $\vartheta_5$, étale, qui l'exige. La lecture relie ce calcul à celui de la page~6, qu'il achève : (A) et (B) se ramènent à $\eta^2 + \eta - 1 = 0$. Les pages ne font pas ce lien.

\subsection*{Les six axes équiangulaires (page 21)}

La page~21 écrit \q{icosaèdre projectif --- icosaèdre} : ce qui se transporte sur une base, ce sont les six droites qui joignent les sommets opposés. La page calcule $\cos\alpha = \gamma/(2 - \gamma) = \frac15(2\gamma + 1) = 1/\sqrt5$, encadre $B(x, y)^2 = \frac45 Q(x)Q(y)$, puis $B'(x, y)^2 = \frac15 Q(x)Q(y)$ pour des générateurs $x$, $y$ de deux droites distinctes, et note $\cos'(D_i, D_j) = -6/5$ (\lot{161-6}{2}{21}).

\noindent\emph{L'idée.} Les six vecteurs ont la même norme $Q = t + 2$, et deux d'entre eux ont toujours un produit scalaire $\pm t$, car $1 - t^2 = -t$. Le rapport $B'^2/(QQ)$ est donc le même pour toutes les paires, et l'identité $(t + 2)^2 = 5t^2$, conséquence de $t^2 = t + 1$, le fixe à $\frac15$ sans aucune division.

\begin{encadre}
\begin{enonce}[Page 21, sur tout anneau où $t^2 = t + 1$]
Soit $R$ un anneau commutatif et $t \in R$ avec $t^2 = t + 1$. Les six vecteurs
\[
(0, 1, t),\ (0, 1, -t),\ (1, t, 0),\ (1, -t, 0),\ (t, 0, 1),\ (-t, 0, 1)
\]
ont tous $Q = t + 2$, et deux d'entre eux, distincts, vérifient $5\,B'(x_i, x_j)^2 = Q(x_i)Q(x_j)$. Sur $\mathbb R$, avec $t = \varphi$, les six axes de l'icosaèdre font donc deux à deux le même angle, de cosinus $\pm 1/\sqrt5$, et $\cos'(D_i, D_j) = -6/5$ pour $i \neq j$.
\end{enonce}
\end{encadre}

\begin{proof}
On a $B'(x_i, x_j) = \pm t$ ou $\pm(1 - t^2) = \mp t$, donc $B'(x_i, x_j)^2 = t^2$ dans tous les cas. Or $(t + 2)^2 = t^2 + 4t + 4 = 5t + 5 = 5t^2$. Sur $\mathbb R$, $Q > 0$, $B'^2/(QQ) = 1/5$ et $\cos' = 4/5 - 2 = -6/5$.
\end{proof}

\noindent En Lean : \texttt{axis\_norm}, \texttt{axes\_equiangular} et \texttt{cos'\_axes}. Sur un corps où $\gamma^2 + \gamma - 1 = 0$ et $5 \neq 0$, la page a raison : $2 - \gamma \neq 0$ et $\gamma/(2 - \gamma) = (2\gamma + 1)/5$ (\texttt{page21\_cos\_alpha}). L'énoncé est écrit sans division, ce que la forme $B'^2 = \frac15 QQ$ de la page masque. Il vaut donc sur $\mathbb Z[\varphi]$, et aussi en caractéristique~$5$, où $t = 3$ et $Q(x_i) = 0$ : les six axes y sont isotropes, comme dans la cote~70 (section~\ref{sec:70}). Six est le nombre maximal de droites équiangulaires dans un espace euclidien de dimension~$3$. L'énoncé n'en dit rien.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[pt/.style={circle, fill, inner sep=1.1pt}, lab/.style={font=\scriptsize, inner sep=1pt}]
\draw[black!30, dashed] (0.986,1.404) -- (-0.583,0.308);
\draw[black!30, dashed] (0.986,1.404) -- (-0.986,1.698);
\draw[black!30, dashed] (0.986,1.404) -- (1.236,-0.640);
\draw[black!30, dashed] (1.956,0.165) -- (1.236,-0.640);
\draw[black!30, dashed] (-0.583,0.308) -- (-0.986,1.698);
\draw[black!30, dashed] (-0.583,0.308) -- (1.236,-0.640);
\draw[black!30, dashed] (-0.583,0.308) -- (-0.583,-1.610);
\draw[black!30, dashed] (-0.583,0.308) -- (-1.956,-0.165);
\draw[black!30, dashed] (0.986,-1.698) -- (1.236,-0.640);
\draw[black!30, dashed] (1.236,-0.640) -- (-0.583,-1.610);
\draw[black!30, dashed] (-0.583,-1.610) -- (-1.956,-0.165);
\draw[thick] (0.728,2.012) -- (-0.728,-2.012);
\draw[thick] (1.233,1.756) -- (-1.233,-1.756);
\draw[black!55] (2.445,0.206) -- (-2.445,-0.206);
\draw[black!55] (-0.728,0.385) -- (0.728,-0.385);
\draw[black!55] (1.233,-2.123) -- (-1.233,2.123);
\draw[black!55] (-1.545,0.800) -- (1.545,-0.800);
\draw (0.583,1.610) -- (0.986,1.404);
\draw (0.583,1.610) -- (1.956,0.165);
\draw (0.583,1.610) -- (-1.236,0.640);
\draw (0.583,1.610) -- (0.583,-0.308);
\draw (0.583,1.610) -- (-0.986,1.698);
\draw (0.986,1.404) -- (1.956,0.165);
\draw (1.956,0.165) -- (0.986,-1.698);
\draw (1.956,0.165) -- (0.583,-0.308);
\draw (0.986,-1.698) -- (0.583,-0.308);
\draw (0.986,-1.698) -- (-0.583,-1.610);
\draw (0.986,-1.698) -- (-0.986,-1.404);
\draw (-1.236,0.640) -- (0.583,-0.308);
\draw (-1.236,0.640) -- (-0.986,1.698);
\draw (-1.236,0.640) -- (-0.986,-1.404);
\draw (-1.236,0.640) -- (-1.956,-0.165);
\draw (0.583,-0.308) -- (-0.986,-1.404);
\draw (-0.986,1.698) -- (-1.956,-0.165);
\draw (-0.583,-1.610) -- (-0.986,-1.404);
\draw (-0.986,-1.404) -- (-1.956,-0.165);
\node[pt] at (0.583,1.610) {};
\node[pt, black!45] at (0.986,1.404) {};
\node[pt] at (1.956,0.165) {};
\node[pt, black!45] at (-0.583,0.308) {};
\node[pt] at (0.986,-1.698) {};
\node[pt] at (-1.236,0.640) {};
\node[pt] at (0.583,-0.308) {};
\node[pt, black!45] at (-0.986,1.698) {};
\node[pt, black!45] at (1.236,-0.640) {};
\node[pt, black!45] at (-0.583,-1.610) {};
\node[pt] at (-0.986,-1.404) {};
\node[pt, black!45] at (-1.956,-0.165) {};
\draw[black!80] (70.1:0.45) arc[start angle=70.1, end angle=54.9, radius=0.45];
\node[lab] at (62.5:0.72) {$\alpha$};
\node[pt, inner sep=0.8pt] at (0,0) {};
\end{tikzpicture}
\caption{Les six axes de l'icosaèdre, droites qui joignent les sommets opposés ; les sommets et les arêtes cachés sont en gris. Deux axes quelconques font le même angle $\alpha$, de cosinus $1/\sqrt5$ ; deux d'entre eux sont en gras. Figure de l'édition ; Grothendieck dessine l'icosaèdre en perspective en marge de la page~21 (\lot{161-6}{2}{21}).}
\label{fig:161-6-axes}
\end{figure}

En marge des énoncés a) à c), la page écrit \q{$c^2 + c - 1 = 0$} pour la constante $c = \cos'(D_i, D_j)$.

\noindent\emph{L'idée.} L'équation $c^2 + c - 1 = 0$ est celle de $\eta = 2\cos(2\pi/5)$, qui sert au calcul de $\cos\alpha$. L'invariant d'une paire d'axes est, lui, le rationnel $-6/5$, et aucun rationnel n'annule $t^2 + t - 1$, dont les racines $(-1 \pm \sqrt5)/2$ sont irrationnelles.

\begin{encadre}
\begin{contrexemple}[Marge de la page 21]
La constante $c = \cos'(D_i, D_j) = -6/5$ n'est pas racine de $t^2 + t - 1$ : $c^2 + c - 1 = -19/25$.
\end{contrexemple}
\end{encadre}

\noindent En Lean : \texttt{margin\_false}. C'est $\eta = 2\cos(2\pi/5)$ qui vérifie l'équation du nombre d'or. Il sert à calculer $\cos\alpha$, mais il n'est pas l'invariant d'une paire d'axes. La lecture y voit la trace d'une autre définition de l'icosaèdre local, où la constante serait un nombre d'or, et que le calcul de la même page ne soutient pas.

La lecture propose une définition de l'icosaèdre relatif : six sous-modules de rang~$1$, localement facteurs directs, avec $B'(x_i, x_j)^2 = \frac15 Q(x_i)Q(x_j)$, sur une base où $2$ et~$5$ sont inversibles. Elle remarque que \q{localement} doit adjoindre $\sqrt5$.

\begin{enonce}[Énoncé de l'édition, d'après la lecture de la page 21]
Sur un corps $K$, si trois vecteurs $x_1$, $x_2$, $x_3$ vérifient $Q(x_i) \neq 0$ et $5\,B'(x_i, x_j)^2 = Q(x_i)Q(x_j)$ pour les trois paires, alors $5$ est un carré dans $K$. En particulier, il n'existe pas trois telles droites dans $\mathbb Q^3$.
\end{enonce}

\begin{proof}
Les hypothèses donnent $5 \neq 0$ et $b_{ij} = B'(x_i, x_j) \neq 0$. Le produit des trois relations donne $125\,(b_{12}b_{13}b_{23})^2 = (Q(x_1)Q(x_2)Q(x_3))^2$, et $r = Q(x_1)Q(x_2)Q(x_3)/(5\,b_{12}b_{13}b_{23})$ vérifie $r^2 = 5$. Sur $\mathbb Q$, $5$ n'est pas un carré, puisque $5$ n'est pas un carré d'entier.
\end{proof}

\noindent En Lean : \texttt{isSquare\_five\_of\_three\_lines} et \texttt{no\_three\_rat\_lines}. Les énoncés a), b) et c) de la page, existence locale, conjugaison locale par $\mathrm{SO}(Q)$ et groupe d'isotropie fini étale à fibres $\mathfrak A_5$, ne sont pas démontrés ici.

\subsection*{Sommets, arêtes, faces (pages 7 à 9)}

La page~7 définit les arêtes comme les paires de points de l'icosaèdre à distance minimale, et les faces comme les triples deux à deux reliés (\lot{161-6}{1}{7}).

\begin{enonce}[Pages 7 et 8]
Les douze sommets sont sur une même sphère. Entre deux sommets distincts, le carré de la distance prend trois valeurs, $4$, $6 + 2\sqrt5$ et $10 + 2\sqrt5$, la dernière pour deux sommets opposés. Chaque sommet a cinq voisins à la distance minimale ; il y a trente arêtes et vingt faces. L'application $x \mapsto -x$ permute les sommets et les arêtes, et son déterminant vaut $-1$.
\end{enonce}

\begin{proof}
On calcule dans $\mathbb Z[\sqrt5]$, en coordonnées doublées ($2\varphi = 1 + \sqrt5$), où l'égalité est décidable. Les cent quarante-quatre carrés de distances et les décomptes sont vérifiés par énumération dans le noyau de Lean (\texttt{decide}). En coordonnées doublées, les trois distances sont $16$, $24 + 8\sqrt5$ et $40 + 8\sqrt5$, c'est-à-dire quatre fois les valeurs de l'énoncé.
\end{proof}

\noindent En Lean : \texttt{vert\_norm}, \texttt{d2\_values}, \texttt{nbrs\_card}, \texttt{edges\_card}, \texttt{faces\_card}, \texttt{vert\_neg} et \texttt{det\_neg\_one}. Les pages~8 et~9 demandent de \q{montrer que \emph{tout} automorphisme du graphe est dans $\Gamma'$}, le groupe des soixante rotations. La lecture corrige en $\Gamma$, d'ordre $120$ : l'antipodie $-1$ est un automorphisme du graphe des arêtes, mais elle n'est pas une rotation. Que ce graphe ait exactement $120$ automorphismes est vérifié pour l'icosaèdre combinatoire de la cote~86 (section~\ref{sec:86}, \texttt{card\_aut}). L'identification des deux modèles n'est pas formalisée.

\subsection*{Le groupe des rotations (pages 7, 8 et 18)}

La page~7 définit $\Gamma$ comme le sous-groupe de $\mathrm O(E)$ qui laisse l'icosaèdre invariant, et $\Gamma' = \Gamma \cap \mathrm{SO}(E)$ (\lot{161-6}{1}{7}).

\begin{enonce}[Pages 7, 8 et 18]
$\Gamma'$ est transitif sur les douze sommets et simplement transitif sur les soixante arêtes orientées : pour deux arêtes orientées $(i, j)$ et $(i', j')$, il existe un et un seul $g \in \Gamma'$ qui envoie $i'$ sur $i$ et $j'$ sur $j$. En particulier $|\Gamma'| = 60$. L'action de $\Gamma'$ sur les cinq classes d'arêtes de la page~18 est un isomorphisme $\Gamma' \simeq \mathfrak A_5$.
\end{enonce}

\begin{proof}
On suit les pages~7 et~8. Un élément de $\Gamma'$ permute les sommets et conserve produits scalaires et orientation ; il envoie donc la face de base sur une face de même matrice de Gram et de même orientation, et il est déterminé par l'image de cette face. Un calcul dans $\mathbb Z[\sqrt5]$, vérifié dans le noyau de Lean, montre que chaque arête orientée borde exactement une telle face. Réciproquement, pour chacune des soixante faces, la matrice qui y envoie la face de base est orthogonale, de déterminant~$1$, et permute les sommets. Pour la page~18, l'image de $\Gamma'$ dans $\mathfrak S_5$ est d'indice~$2$, donc égale à $\mathfrak A_5$, ce qui est l'argument de la page. La page s'arrête avant d'établir que l'action sur les cinq classes est fidèle, son argument par les sous-groupes de Sylow s'interrompant au bord du feuillet ; la fidélité est ici une vérification finie, et la lecture la tire d'un argument de classes de conjugaison.
\end{proof}

\noindent En Lean (\texttt{Folder161\_6Group.lean}) : \texttt{existsUnique\_orientedEdge}, \texttt{exists\_vertex}, \texttt{card\_Γ'} ($|\Gamma'| = 60$), \texttt{Γ'EquivAlternating} et \texttt{frame\_equivariant}. Deux arêtes sont dans la même classe exactement quand les axes passant par leurs milieux sont égaux ou orthogonaux, et chaque classe compte six arêtes, soit trois axes deux à deux orthogonaux (\texttt{frame\_iff}, \texttt{card\_frame}) : la page obtient les classes par l'automorphisme d'ordre~$3$ et ne parle pas d'orthogonalité, qui vient de la lecture.

\begin{enonce}[Pages 7, 8 et 18]
Le groupe $\Gamma$ des isométries de $E$ qui laissent l'icosaèdre invariant contient $-1$, et $\Gamma'$ y est d'indice~$2$ ; $\Gamma \simeq \mu_2 \times \Gamma'$. $\Gamma$ agit simplement transitivement sur les cent vingt triples ordonnés de sommets formant une face, et $|\Gamma| = 120$. Sur les quinze axes passant par les milieux des arêtes, une permutation $\alpha$ d'ordre~$3$, définie par les seuls produits scalaires, commute à $\Gamma$ ; $\Gamma'$ est transitif sur les quinze axes et sur les cinq triples d'axes deux à deux orthogonaux, et le stabilisateur d'un triple est d'ordre~$12$.
\end{enonce}

\begin{proof}
$\Gamma \simeq \mu_2 \times \Gamma'$ suit l'argument de la page~7 : $-1$ est dans $\Gamma$, donc un élément de déterminant $-1$ est $-1$ fois une rotation. Un élément de $\Gamma$ est déterminé par l'image d'une face ordonnée (page~8) ; la bijectivité vient ensuite du décompte $120 = 6 \times 20$, au lieu de la symétrie plane de la page. La page ne définit pas $\alpha$ : on prend pour $\alpha(D)$ l'axe parallèle aux arêtes portées par $D$, l'un des ordres cycliques invariants que décrit la lecture. L'ordre des stabilisateurs vient de $5 \times 12 = 60$. Tout est vérifié dans le noyau de Lean sur $\mathbb Z[\sqrt5]$.
\end{proof}

\noindent En Lean (\texttt{Folder161\_6Gamma.lean}) : \texttt{prodEquiv}, \texttt{neg\_one\_mem}, \texttt{index\_range\_incl}, \texttt{existsUnique\_orderedFace}, \texttt{card\_Γ}, \texttt{card\_orderedFace}, \texttt{orderOf\_alpha}, \texttt{alpha\_commute}, \texttt{exists\_axisAct}, \texttt{exists\_frameAct} et \texttt{card\_stabJ}. La page parle de triples ordonnés formant une face, non de faces orientées.

\rubrique{Non démontré ici} L'argument par les sous-groupes de Sylow de la page~18, qui s'arrête au bord du feuillet (la fidélité est vérifiée autrement), l'identification de $\alpha$ aux lettres de la figure et du stabilisateur d'ordre~$12$ à $\mathfrak A_4$ ; les six relations de la page~6 au-delà de leur réduction à (A) et (B)  ; les \q{systèmes cohérents} d'ordres circulaires de la page~10 ; les invariants de l'inversion sur $\mu_5^*$ et le quotient $\vartheta_n$ (page~14) ; les énoncés a) à c) de la page~21 ; la somme de frames des pages~15, 13 et~12 ; le produit de topos de la page~22 ; les plongements de graphes dans les surfaces (pages~24 à~30) et les graphes à groupe transitif (pages~32 et~33).
\section[Cote 73 : les aires des oreilles d'un polygone plan]{Cote 73 : les aires des oreilles d'un polygone plan\protect\verifie{Geometry/Folder73}}\label{sec:73}

\rubrique{Le feuillet} La cote 73, \emph{Polygones : notes manuscrites (s.d.), lettre (s.d.)}, vingt-huit pages que l'inventaire date \q{[à partir de 1976]}, étudie l'application qui envoie un polygone plan, donné par ses côtés $u_i = s_{i+1} - s_i$, sur les aires algébriques doublées de ses \q{oreilles}, les triangles $s_{i-1}s_is_{i+1}$ : $\mu_i = u_{i-1} \wedge u_i$. La page~5, consacrée au quadrilatère fermé, établit $\mu_0 + \mu_2 = \mu_1 + \mu_3$, écrit \q{$\mathbf{M}_4 \to \mathbf{P}^2_{\mathbf{Z}}$ mono}, puis \q{épi ?}, donne les formules inverses et conclut \q{$\mathbf{M}_4 \simeq \mathbf{P}^2_{\mathbf{Z}}$} ; elle encadre $u_2 = 0 \Leftrightarrow \mu_2 = \mu_3 = 0$ (\lot{73}{1}{5}). La page~6 parle de \q{l'enveloppe projective de $A$}, l'ensemble des arêtes (\lot{73}{1}{6}). Les pages~14 et~15 écrivent la relation des multiplicateurs de Lagrange et encadrent la formule close $\lambda_i u_{i-1}u_i = -\lambda_0 u_{-1}u_{1i} + \lambda_1 u_1 u_{0i}$ (\lot{73}{1}{15}). La page~18 pose $\lambda_0 = 0$ et dessine un ennéagone étoilé (\lot{73}{1}{18}). Le bas de la page~28 énonce, pour le \q{cas spécial II}, un critère : \q{a) $\sum u_i = 0$ ; b) $u_{i-1}, u_i \parallel u_1, u_{0i}$}, précédé d'un \q{il faut et il suffit} lu avec doute, et ajoute que les $i$ tels que $\lambda_i = 0$ sont ceux pour lesquels $s_i = s_0$ (\lot{73}{2}{28}).

\rubrique{Conventions} $k$ est un corps et $V = k^2$, muni de la forme volume $a \wedge b = a_0b_1 - a_1b_0$. Une application affine agit sur les côtés par sa partie linéaire, une matrice $M$ d'ordre~$2$. Pour un quadrilatère, les indices sont pris modulo~$4$ ; il est fermé quand $u_0 + u_1 + u_2 + u_3 = 0$, et aligné quand tous les $u_i \wedge u_j$ sont nuls. Pour un $n$-gone, $n \geq 3$, les côtés sont indexés par $\mathbf{Z}/n\mathbf{Z}$ et $u_{0i} = u_0 + \cdots + u_{i-1} = s_i - s_0$. Comme la lecture, on lit la juxtaposition $u\,v$ de la page comme le produit $u \cdot v$ dans le carré symétrique $\operatorname{Sym}^2 V$, identifié à $k^3$ par $a \cdot b = (a_0b_0,\ a_0b_1 + a_1b_0,\ a_1b_1)$ : ce sont les coefficients de la forme quadratique $(a_0X + a_1Y)(b_0X + b_1Y)$. L'espace $N(u_*)$ des multiplicateurs est celui des $(\lambda_i) \in k^{\mathbf{Z}/n\mathbf{Z}}$ tels que
\[ (\ast) \qquad \lambda_i u_{i-1} - \lambda_{i+1}(u_i + u_{i+1}) + \lambda_{i+2} u_{i+2} = 0 \qquad \text{pour tout } i. \]

\rubrique{Énoncés} L'oreille en $s_i$ est le triangle $s_{i-1}s_is_{i+1}$, d'aire algébrique doublée $\mu_i = u_{i-1} \wedge u_i$. Pour un quadrilatère convexe parcouru dans le sens direct, les oreilles en $s_0$ et $s_2$ se partagent le quadrilatère le long de la diagonale $s_1s_3$, celles en $s_1$ et $s_3$ le long de $s_0s_2$ : $\mu_0 + \mu_2$ et $\mu_1 + \mu_3$ valent l'un et l'autre le double de son aire. Dans ce cas, la relation du théorème ci-dessous se lit sur la figure.
\begin{center}
\begin{tikzpicture}[x=1cm, y=1cm, every node/.style={font=\small}, >=stealth]
\begin{scope}
\coordinate (s0) at (0,0); \coordinate (s1) at (3,-0.3); \coordinate (s2) at (3.6,2); \coordinate (s3) at (0.6,2.4);
\fill[black!12] (s3)--(s0)--(s1)--cycle; \fill[black!28] (s1)--(s2)--(s3)--cycle;
\draw[densely dashed] (s1)--(s3);
\draw[->] (s0)--(s1) node[midway, below] {$u_0$}; \draw[->] (s1)--(s2) node[midway, right] {$u_1$};
\draw[->] (s2)--(s3) node[midway, above] {$u_2$}; \draw[->] (s3)--(s0) node[midway, left] {$u_3$};
\node[below left] at (s0) {$s_0$}; \node[below right] at (s1) {$s_1$}; \node[above right] at (s2) {$s_2$}; \node[above left] at (s3) {$s_3$};
\node at (1.2,0.75) {$\mu_0$}; \node at (2.5,1.45) {$\mu_2$};
\end{scope}
\begin{scope}[xshift=6cm]
\coordinate (s0) at (0,0); \coordinate (s1) at (3,-0.3); \coordinate (s2) at (3.6,2); \coordinate (s3) at (0.6,2.4);
\fill[black!12] (s0)--(s1)--(s2)--cycle; \fill[black!28] (s2)--(s3)--(s0)--cycle;
\draw[densely dashed] (s0)--(s2);
\draw[->] (s0)--(s1) node[midway, below] {$u_0$}; \draw[->] (s1)--(s2) node[midway, right] {$u_1$};
\draw[->] (s2)--(s3) node[midway, above] {$u_2$}; \draw[->] (s3)--(s0) node[midway, left] {$u_3$};
\node[below left] at (s0) {$s_0$}; \node[below right] at (s1) {$s_1$}; \node[above right] at (s2) {$s_2$}; \node[above left] at (s3) {$s_3$};
\node at (2.4,0.5) {$\mu_1$}; \node at (1.3,1.6) {$\mu_3$};
\end{scope}
\end{tikzpicture}
\end{center}

\noindent\emph{L'idée.} Une transformation linéaire $M$ multiplie toutes les aires $\mu_i$ par $\det M$, et un quadrilatère non aligné se reconstruit à partir d'elles : deux côtés consécutifs forment une base, et la formule de Cramer exprime le troisième par les $\mu_i$. Le point $(\mu_i)$ du plan projectif détermine donc le quadrilatère à transformation affine près. Les quadrilatères où un côté se réduit à un point donnent les quatre points $p_i$, qui forment un repère.

\begin{encadre}
\begin{theoreme}[D'après les pages 5 et 6, forme complétée par l'édition, les quadrilatères forment un plan projectif\piste{73-quadrilateral-projective-frame}]\label{thm:73-quadrilatere}
Soient $u = (u_0, u_1, u_2, u_3)$ et $u'$ deux quadrilatères fermés de $V$.
\begin{enumerate}
\item On a $u_0 \wedge u_2 = \mu_0 - \mu_1 = \mu_3 - \mu_2$ et $u_1 \wedge u_3 = \mu_1 - \mu_2 = \mu_0 - \mu_3$ ; donc $\mu_0 + \mu_2 = \mu_1 + \mu_3$, et $u$ est aligné si et seulement si tous les $\mu_i$ sont nuls. Ces identités valent sur tout anneau commutatif.
\item Une matrice $M$ multiplie tous les $\mu_i$ par $\det M$. Si $u$ n'est pas aligné, les $\mu_i(u')$ sont proportionnels aux $\mu_i(u)$, de rapport non nul, si et seulement s'il existe $M$ inversible avec $u'_i = Mu_i$ pour tout $i$ ; on peut prendre $\det M$ égal au rapport.
\item Tout $(m_0, m_1, m_2, m_3) \neq 0$ tel que $m_0 + m_2 = m_1 + m_3$ est le vecteur $(\mu_i)$ d'un quadrilatère fermé.
\item Si $u$ n'est pas aligné, $u_i = 0$ équivaut à $\mu_i = \mu_{i+1} = 0$, et alors $(\mu_j) = \mu_{i+2}\, p_i$ avec $\mu_{i+2} \neq 0$, où $p_0 = (0,0,1,1)$, $p_1 = (1,0,0,1)$, $p_2 = (1,1,0,0)$, $p_3 = (0,1,1,0)$.
\item La seule relation linéaire entre les $p_i$ est $p_0 - p_1 + p_2 - p_3 = 0$ : trois quelconques d'entre eux sont indépendants, et les quatre forment un repère projectif du plan $\Pi = \{m_0 + m_2 = m_1 + m_3\}$. L'application linéaire $e_i \mapsto (-1)^i p_i$ induit un isomorphisme $k^4 / k\cdot(1,1,1,1) \simeq \Pi$.
\end{enumerate}
Ainsi les quadrilatères fermés non alignés, à transformation affine près, sont en bijection avec les points du plan projectif $\mathbf{P}(\Pi) \simeq \mathbf{P}\bigl(k^A / k\cdot(1,1,1,1)\bigr)$, et la droite de l'arête $i$ y est le quadrilatère où cette arête est réduite à un point.
\end{theoreme}
\end{encadre}

\begin{proof}
1. On remplace $u_3$ par $-(u_0 + u_1 + u_2)$ et l'on développe : les quatre identités sont polynomiales en les coordonnées. Elles expriment les six produits $u_i \wedge u_j$ par les $\mu_i$, qui sont les produits de côtés consécutifs ; si les $\mu_i$ sont nuls, tous les $u_i \wedge u_j$ le sont.

2. $Ma \wedge Mb = \det M\,(a \wedge b)$. Pour la réciproque, supposons d'abord $\mu_1(u) \neq 0$ : $u_0, u_1$ est une base de $V$. La formule de Cramer $(a \wedge b)\,x = (x \wedge b)\,a + (a \wedge x)\,b$, appliquée à $u_0, u_1, u_2$, donne avec la première identité la carte de la page~5 :
\[ \mu_1 u_2 = -\mu_2 u_0 + (\mu_3 - \mu_2) u_1 . \]
Soit $M$ l'endomorphisme qui envoie $u_0, u_1$ sur $u'_0, u'_1$. Si $\mu(u') = c\,\mu(u)$ avec $c \neq 0$, la carte de $u'$, divisée par $c$, s'écrit $\mu_1 u'_2 = -\mu_2 Mu_0 + (\mu_3 - \mu_2)Mu_1 = \mu_1 Mu_2$, d'où $u'_2 = Mu_2$, puis $u'_3 = Mu_3$ par fermeture. Enfin $\det M \cdot \mu_1 = \mu_1(u') = c\,\mu_1$ donne $\det M = c$. Si c'est un autre $\mu_i$ qui est non nul, on se ramène à ce cas par permutation circulaire des indices, qui préserve la fermeture et décale les $\mu_i$.

3. Si $m_1 \neq 0$, le quadrilatère $u_0 = (m_1, 0)$, $u_1 = (0, 1)$, $u_2 = (-m_2, (m_3 - m_2)/m_1)$, $u_3 = -(u_0 + u_1 + u_2)$ a $\mu_1 = m_1$, $\mu_2 = m_2$, $\mu_3 = m_3$, et $\mu_0 = m_1 + m_3 - m_2 = m_0$ par la relation. Sinon on décale les indices.

4. Si $u_i = 0$, les deux oreilles qui contiennent $u_i$ sont plates, et la relation du point~1 donne $\mu_{i+2} = \mu_{i+3}$ ou son analogue, d'où $(\mu_j) = \mu_{i+2}\,p_i$ ; si $\mu_{i+2}$ était nul, tous les $\mu_j$ le seraient. Réciproquement, ramenons-nous par décalage à $i = 1$, et supposons $\mu_1 = \mu_2 = 0$ et $u_1 \neq 0$. La formule de Cramer pour $u_0, u_1, u_2$ se réduit à $(u_0 \wedge u_2)\,u_1 = 0$, donc $u_0 \wedge u_2 = 0$, et le point~1 donne $\mu_0 = \mu_1 = 0$ et $\mu_3 = \mu_2 = 0$ : le quadrilatère est aligné.

5. $\sum c_ip_i = (c_1 + c_2,\ c_2 + c_3,\ c_0 + c_3,\ c_0 + c_1)$, qui est nul si et seulement si $c$ est multiple de $(1, -1, 1, -1)$ ; un tel $c$ avec une composante nulle est nul. L'application $c \mapsto \sum (-1)^ic_ip_i = (c_2 - c_1,\ c_2 - c_3,\ c_0 - c_3,\ c_0 - c_1)$ a pour noyau les vecteurs constants, et pour image $\Pi$ : un point $m$ de $\Pi$ est l'image de $(m_2,\ m_2 - m_3,\ m_2 - m_3 + m_0,\ m_2 - m_3 + m_0 - m_1)$.
\end{proof}

\begin{remarque}
La deuxième ligne du tableau de la page~5, $u_1 \wedge u_3 = \mu_0 - \mu_2$, que la lecture reprend, est fausse : le quadrilatère $u = (e_1, e_2, e_2, -e_1 - 2e_2)$ a $u_1 \wedge u_3 = 1$ et $\mu_0 - \mu_2 = 2$. La valeur juste, $\mu_1 - \mu_2 = \mu_0 - \mu_3$, est celle que la quatrième ligne de la même page donne pour $u_3 \wedge u_1$ ; à la troisième ligne, la première valeur donnée pour $u_2 \wedge u_0$, $\mu_1 - \mu_3$, est fausse aussi (il faut $\mu_2 - \mu_3$), la seconde, $\mu_1 - \mu_0$, est juste. Le reste de la lecture n'en dépend pas : la relation $\mu_0 + \mu_2 = \mu_1 + \mu_3$ ne vient que de $u_0 \wedge u_2$. L'identification canonique du point~5 demande un signe : l'application $e_i \mapsto p_i$ a pour noyau $k\cdot(1,-1,1,-1)$, et c'est $e_i \mapsto (-1)^ip_i$ qui a pour noyau $k\cdot(1,1,1,1)$ ; les droites, donc les points du plan projectif, sont les mêmes. La réponse à la question \q{épi ?} de la page~5 (point~3), le repère projectif et l'identification canonique du point~5 sont de la lecture ; la page~6 ne nomme que trois des quatre points. Le fichier démontre l'énoncé sur un corps, les identités sur tout anneau commutatif ; l'isomorphisme de schémas sur $\operatorname{Spec}\mathbf{Z}$ que suggère l'indice de $\mathbf{P}^2_{\mathbf{Z}}$ n'est pas formalisé.
\end{remarque}

\begin{lemme}[paire de directions]\label{lem:73-paire}
Soient $a, b, c, d$ des vecteurs non nuls de $V$. Le produit $c \cdot d$ est multiple de $a \cdot b$ dans $\operatorname{Sym}^2 V$ si et seulement si $\{[a], [b]\} = \{[c], [d]\}$ comme paires de droites, c'est-à-dire si $a \wedge c = b \wedge d = 0$ ou $a \wedge d = b \wedge c = 0$.
\end{lemme}

\begin{proof}
Si $c \cdot d = t\,a \cdot b$, alors $t \neq 0$, car un produit de vecteurs non nuls n'est pas nul. Évaluons les formes quadratiques en $x = (y_1, -y_0)$, orthogonal à $y$ : $a \cdot b$ y vaut $(a \wedge y)(b \wedge y)$. Pour $y = a, b, c, d$ on obtient
\[ (a \wedge c)(a \wedge d) = 0, \quad (b \wedge c)(b \wedge d) = 0, \quad (a \wedge c)(b \wedge c) = 0, \quad (a \wedge d)(b \wedge d) = 0 . \]
Si $a \wedge c \neq 0$, la première et la troisième donnent $a \wedge d = b \wedge c = 0$. Si $a \wedge c = 0$ et $b \wedge d \neq 0$, la deuxième et la quatrième donnent encore $b \wedge c = a \wedge d = 0$. Réciproquement, $a \wedge c = 0$ avec $a \neq 0$ donne $c = \alpha a$, et de même pour les autres paires ; alors $c \cdot d = \alpha\beta\, a \cdot b$.
\end{proof}

\noindent\emph{L'idée.} La relation $(\ast)$ dit que $L_i = \lambda_i u_{i-1} - \lambda_{i+1} u_{i+1}$ ne dépend pas de $i$ ; multipliée par $u_i$ dans $\operatorname{Sym}^2 V$, elle se somme de proche en proche en la formule close $\lambda_i\, u_{i-1} \cdot u_i = u_1 \cdot u_{0i}$. Fermer le polygone donne a), et le lemme précédent traduit la proportionnalité de ces deux produits en l'égalité des paires de directions b).

\begin{encadre}
\begin{theoreme}[D'après les pages 15, 18 et 28, critère du cas spécial II, forme de l'édition\piste{73-zero-multiplier-criterion}]\label{thm:73-critere}
Soient $n \geq 3$ et $u_* = (u_i)_{i \in \mathbf{Z}/n\mathbf{Z}}$ une suite de vecteurs non nuls de $V$. Il existe $\lambda \in N(u_*)$ avec $\lambda_0 = 0$ et $\lambda_1 = 1$ si et seulement si
\begin{enumerate}
\item[a)] $\sum u_i = 0$, et
\item[b)] pour $2 \leq i \leq n - 1$, ou bien $s_i = s_0$, c'est-à-dire $u_{0i} = 0$, ou bien la paire de directions de $\{u_{i-1}, u_i\}$ est celle de $\{u_1, u_{0i}\}$.
\end{enumerate}
Un tel $\lambda$ est alors unique, il vérifie $\lambda_i\, u_{i-1} \cdot u_i = u_1 \cdot u_{0i}$ pour tout $i \geq 1$, et $\lambda_i = 0$ si et seulement si $s_i = s_0$. Enfin un multiplicateur qui a deux composantes consécutives nulles est nul ; cela permet de normaliser $\lambda_1 = 1$ dès que $\lambda_0 = 0$.
\end{theoreme}
\end{encadre}

\begin{proof}
Posons $L_i = \lambda_i u_{i-1} - \lambda_{i+1} u_{i+1}$. La relation $(\ast)$ en $i$ est $L_i - L_{i+1} = 0$ : $(\ast)$ pour tout $i$ dit que $L_i$ ne dépend pas de $i$, et, avec $\lambda_0 = 0$, $\lambda_1 = 1$, que $L_i = L_0 = -u_1$ pour tout $i$. Notons $(S_i)$ l'identité $\lambda_i\, u_{i-1} \cdot u_i = u_1 \cdot u_{0i}$, pour $i \geq 1$ entier, les indices de $u$ et $\lambda$ étant lus modulo~$n$. $(S_1)$ est $u_0 \cdot u_1 = u_1 \cdot u_0$. Si $(S_i)$ a lieu et que $L_i = -u_1$, c'est-à-dire $\lambda_{i+1} u_{i+1} = \lambda_i u_{i-1} + u_1$, on multiplie par $u_i$ :
\[ \lambda_{i+1}\, u_i \cdot u_{i+1} = \lambda_i\, u_{i-1} \cdot u_i + u_1 \cdot u_i = u_1 \cdot (u_{0i} + u_i) = u_1 \cdot u_{0,i+1}, \]
qui est $(S_{i+1})$. Réciproquement, $(S_i)$ et $(S_{i+1})$ donnent $u_i \cdot (\lambda_i u_{i-1} - \lambda_{i+1} u_{i+1} + u_1) = 0$, d'où $L_i = -u_1$ puisque $u_i \neq 0$ et qu'un produit de deux vecteurs n'est nul que si l'un l'est. Ainsi $(\ast)$ équivaut à $(S_i)$ pour tout $i \geq 1$.

Si $\lambda$ existe, $(S_n)$ s'écrit $0 = \lambda_0\, u_{n-1} \cdot u_0 = u_1 \cdot \sum_j u_j$, d'où a) ; et pour $2 \leq i \leq n - 1$ avec $u_{0i} \neq 0$, $(S_i)$ dit que $u_1 \cdot u_{0i}$ est multiple de $u_{i-1} \cdot u_i$, d'où b) par le lemme~\ref{lem:73-paire}. Réciproquement, sous a) et b), le lemme donne pour chaque $2 \leq i \leq n - 1$ un scalaire $\lambda_i$ avec $\lambda_i\, u_{i-1} \cdot u_i = u_1 \cdot u_{0i}$ ($\lambda_i = 0$ si $u_{0i} = 0$) ; avec $\lambda_0 = 0$ et $\lambda_1 = 1$, les identités $(S_1), \ldots, (S_n)$ ont lieu, $(S_n)$ par a). Comme $u_{0,i+n} = \sum_j u_j + u_{0i} = u_{0i}$, $(S_{i+n})$ équivaut à $(S_i)$, et toutes ont lieu : $\lambda \in N(u_*)$.

Pour $i \geq 1$, $(S_i)$ donne $\lambda_i = 0$ si et seulement si $u_1 \cdot u_{0i} = 0$, si et seulement si $u_{0i} = 0$, et détermine $\lambda_i$ puisque $u_{i-1} \cdot u_i \neq 0$ ; tout indice modulo~$n$ est de la forme $i \geq 1$, d'où l'unicité. Enfin, si $\lambda_i = \lambda_{i+1} = 0$, $(\ast)$ en $i$ se réduit à $\lambda_{i+2} u_{i+2} = 0$, donc $\lambda_{i+2} = 0$, et de proche en proche $\lambda = 0$.
\end{proof}

\begin{remarque}
Le critère tient tel que la lecture l'énonce : le \q{il faut et il suffit} lu avec doute à la page~28 est juste. La démonstration, celle de la lecture, est de l'édition ; elle n'utilise aucune hypothèse sur le corps : l'hypothèse \q{$k$ infini} du théorème de la page~28 ne sert qu'à l'exhaustivité des quatre cas, qui n'est pas en jeu ici. La formule $\lambda_i\, u_{i-1} \cdot u_i = u_1 \cdot u_{0i}$ vaut pour tout $i \geq 1$ et pas seulement pour $2 \leq i \leq n - 1$ ; c'est le cas $\lambda_0 = 0$, $\lambda_1 = 1$ de la formule close encadrée de la page~15. La paire de directions est la reformulation, par la lecture, du \q{$u_{i-1}, u_i \parallel u_1, u_{0i}$} de la page ; le lemme~\ref{lem:73-paire} montre qu'elle équivaut à la proportionnalité dans $\operatorname{Sym}^2 V$.
\end{remarque}

\noindent\emph{L'idée.} La relation $(\ast)$ en $i$ calcule $\lambda_{i+2}$ à partir de $\lambda_i$ et $\lambda_{i+1}$, puisque $u_{i+2} \neq 0$ : deux composantes consécutives déterminent le multiplicateur, d'où la borne~$2$. Si les côtés ne sont pas tous sur une même droite et que la dimension vaut~$2$, toutes les valeurs de $(\lambda_{i+1}, \lambda_{i+2})$ sont permises, et cette liberté force les côtés à revenir tous les trois pas, comme ceux d'un triangle parcouru plusieurs fois.

\begin{encadre}
\begin{theoreme}[D'après les pages 23 à 27, Proposition, forme corrigée par l'édition\piste{73-ear-area-multiplier-classification}]\label{thm:73-hyperspecial}
Soient $k$ un corps et $u_* = (u_i)_{i \in \mathbf{Z}/n\mathbf{Z}}$ une suite de vecteurs non nuls de $V$. Alors $\lambda \mapsto (\lambda_i, \lambda_{i+1})$ est injective sur $N(u_*)$, donc $\dim N(u_*) \leqslant 2$. Si de plus les $u_i$ ne sont pas tous sur une même droite, $\dim N(u_*) = 2$ si et seulement si $3 \mid n$, $u_{i+3} = u_i$ pour tout $i$ et $u_0 + u_1 + u_2 = 0$ : le polygone est un triangle parcouru $n/3$ fois. $N(u_*)$ est alors le plan des $\lambda$ de période~$3$ tels que $\lambda_0 + \lambda_1 + \lambda_2 = 0$, et il contient un élément sans composante nulle dès que $k$ a au moins trois éléments.
\end{theoreme}
\end{encadre}

Lean : \texttt{finrank\_multSpace\_le\_two}, \texttt{finrank\_multSpace\_eq\_two\_iff}, \texttt{isMult\_periodic}, \texttt{exists\_mult\_ne\_zero}. La démonstration est celle de la lecture ; l'implication (a)~$\Rightarrow$~(b) ne se sert que de la surjectivité de $\lambda \mapsto (\lambda_{i+1}, \lambda_{i+2})$ quand la dimension vaut~$2$, et le passage de (b) à (c) propage l'indépendance de deux côtés consécutifs.

\noindent\emph{L'idée.} Les multiplicateurs qui ont une composante nulle forment la réunion des $n$ sous-espaces $N(u_*) \cap H_i$. Sur un corps de plus de $n$ éléments, un espace vectoriel n'est pas réunion de $n$ sous-espaces stricts : ou bien l'un d'eux est $N(u_*)$ tout entier, ou bien un multiplicateur évite tous les $H_i$. Dans le premier cas, la seule composante $\lambda_{i+1}$ détermine $\lambda$, d'où la dimension au plus~$1$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 28, la dichotomie, sous une hypothèse plus faible\piste{73-ear-area-multiplier-classification}]\label{thm:73-dichotomie}
Soient $u_*$ comme ci-dessus et $k$ un corps ayant plus de $n$ éléments. Ou bien $N(u_*)$ contient un $\lambda$ sans composante nulle, ou bien $N(u_*)$ est contenu dans un hyperplan de coordonnées $H_i = \{\lambda_i = 0\}$, et alors $\dim N(u_*) \leqslant 1$. Un $N(u_*)$ de dimension~$2$ n'est contenu dans aucun~$H_i$.
\end{theoreme}
\end{encadre}

\begin{proof}
Si aucun $H_i$ ne contient $N(u_*)$, les $N(u_*) \cap H_i$ sont $n$ sous-espaces stricts de $N(u_*)$, et un espace vectoriel sur un corps de plus de $n$ éléments n'est pas réunion de $n$ sous-espaces stricts (mathlib, \texttt{Submodule.\allowbreak{}iUnion\_ssubset\_of\_forall\_ne\_top\_of\_card\_lt}) : un élément de $N(u_*)$ évite tous les $H_i$. Si $N(u_*) \subset H_i$, l'application $\lambda \mapsto \lambda_{i+1}$ est injective sur $N(u_*)$, puisque deux composantes consécutives nulles annulent un multiplicateur. Enfin, en dimension~$2$, $\lambda \mapsto (\lambda_i, \lambda_{i+1})$ est surjective et atteint $(1, 0)$.
\end{proof}

\begin{remarque}
La page suppose $k$ infini ; il suffit que $k$ ait plus de $n$ éléments, et l'hypothèse ne sert qu'à la dichotomie. L'hypothèse de non-alignement, que la lecture ajoute, est nécessaire (le segment $(e, -e, e, -e)$), et la condition $3 \mid n$, biffée sur la page, est conséquence des autres : si $3 \nmid n$, $u_{i+3} = u_i$ rend la suite constante (Lean : \texttt{triangle\_of\_collinear}, \texttt{dichotomy}, \texttt{finrank\_le\_one\_of\_le\_hyperplane}).
\end{remarque}

\noindent\emph{L'idée.} Une sommation par parties écrit $\sum_i \lambda_i\, d\varphi_{u_*}(v)_i$ comme $\sum_i L_i \wedge v_i$, avec la même forme $L_i$ que plus haut. Cette somme ne dépend que de $\sum_i v_i$ exactement quand $L_i$ ne dépend pas de $i$, c'est-à-dire quand $\lambda \in N(u_*)$ : les multiplicateurs sont les combinaisons des aires dont la différentielle s'annule sur les déformations fermées, comme dans la méthode de Lagrange.

\begin{encadre}
\begin{theoreme}[D'après les pages 14 et 28, $N(u_*)$ est l'espace des multiplicateurs de Lagrange, forme de l'édition\piste{73-ear-area-multiplier-classification}]\label{thm:73-lagrange}
Soient $k$ un corps, $n \geqslant 1$ et $\varphi : V^{\mathbf{Z}/n\mathbf{Z}} \to k^{\mathbf{Z}/n\mathbf{Z}}$, $\varphi(u)_i = u_{i-1} \wedge u_i$, l'application \q{aires des oreilles}. Elle est quadratique : $\varphi(u + v) = \varphi(u) + d\varphi_u(v) + \varphi(v)$, avec $d\varphi_u(v)_i = v_{i-1} \wedge u_i + u_{i-1} \wedge v_i$, et sur un corps valué complet, $\mathbf{R}$ par exemple, $d\varphi_u$ est sa différentielle stricte en $u$. Pour $\lambda \in k^{\mathbf{Z}/n\mathbf{Z}}$, les conditions suivantes sont équivalentes :
\begin{enumerate}
\item $\lambda \in N(u_*)$ ;
\item il existe $w \in V$ tel que $\sum_i \lambda_i\, d\varphi_{u_*}(v)_i = w \wedge \sum_i v_i$ pour tout $v$ : c'est l'égalité $\sum \lambda_i\, df_i = \mu \sum dx_i + \nu \sum dy_i$ de la page~14 ;
\item $\sum_i \lambda_i\, d\varphi_{u_*}(v)_i = 0$ pour toute déformation fermée, $\sum_i v_i = 0$.
\end{enumerate}
En particulier $N(u_*) = 0$ si et seulement si $d\varphi_{u_*}$ envoie les déformations fermées sur $k^{\mathbf{Z}/n\mathbf{Z}}$ : le cas général~(a) de la page~28 est celui où $\varphi$, restreinte aux polygones de $\sum u_i$ fixé, est une submersion en $u_*$.
\end{theoreme}
\end{encadre}

\begin{proof}
L'identité quadratique se développe ; elle fait de $d\varphi_u$ la partie linéaire de $\varphi$ en $u$, et la différentielle stricte vient de ce que $\varphi(u) = B(u, u)$ pour une application bilinéaire $B$, continue en dimension finie. Une sommation par parties donne $\sum_i \lambda_i\, d\varphi_u(v)_i = \sum_i L_i \wedge v_i$, où $L_i = \lambda_i u_{i-1} - \lambda_{i+1} u_{i+1}$ est la forme de Lagrange du théorème~\ref{thm:73-critere}. Si $\lambda \in N(u_*)$, $L_i$ ne dépend pas de $i$, et la somme vaut $L_0 \wedge \sum_i v_i$ : c'est 2, et 2 entraîne 3. Réciproquement, la déformation $v = e$ en $i$, $-e$ en $i + 1$, nulle ailleurs, est fermée, et 3 donne $(L_i - L_{i+1}) \wedge e = 0$ pour tout $e \in V$, d'où $L_i = L_{i+1}$ : c'est $(\ast)$. Enfin, $N(u_*)$ est, par 3, l'orthogonal pour $\sum_i \lambda_i m_i$ de l'image $W$ des déformations fermées ; si $W \neq k^{\mathbf{Z}/n\mathbf{Z}}$, une forme linéaire non nulle nulle sur $W$ (mathlib, \texttt{Submodule.\allowbreak{}exists\_dual\_map\_eq\_bot\_of\_lt\_top}) est un $\lambda \neq 0$ de $N(u_*)$ ; si $W$ est tout l'espace, $\lambda$ est orthogonal à chaque vecteur de base, donc nul.
\end{proof}

Lean : \texttt{earArea\_add}, \texttt{hasStrictFDerivAt\_earArea}, \texttt{isMult\_iff\_lagrange}, \texttt{isMult\_iff\_closed}, \texttt{multSpace\_eq\_bot\_iff}. Aucune page ne fait le lien entre le $N(u_*)$ de la page~28 et les multiplicateurs de la page~14 ; il est de la lecture, et l'énoncé, qui ne suppose pas le polygone fermé, de l'édition.

\noindent\emph{L'idée.} Le classement combine la dichotomie et les bornes de dimension. Un multiplicateur sans zéro donne (b$_1$) ou (b$_2$) selon que $N(u_*)$ est une droite ou un plan ; sinon $N(u_*)$ est dans un $H_i$, donc de dimension au plus~$1$, et il est nul ou engendré par le multiplicateur normalisé par $\lambda_i = 0$, $\lambda_{i+1} = 1$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 28, le théorème des quatre cas, sous une hypothèse plus faible\piste{73-zero-multiplier-criterion}]\label{thm:73-quatre-cas}
Soient $k$ un corps ayant plus de $n$ éléments et $u_*$ une suite de $n$ vecteurs non nuls de $V$. On est dans un et un seul des cas suivants :
\begin{enumerate}
\item[(a)] \emph{cas général} : $N(u_*) = 0$ ;
\item[(b$_1$)] \emph{cas spécial I} : $N(u_*)$ contient un $\lambda$ sans composante nulle, et $\dim N(u_*) = 1$ ;
\item[(b$_2$)] \emph{cas hyperspécial} : $N(u_*)$ contient un $\lambda$ sans composante nulle, et $\dim N(u_*) = 2$ ;
\item[(c)] \emph{cas spécial II} : $N(u_*) \neq 0$ et $N(u_*) \subset H_i$ pour un $i$ ; alors $\dim N(u_*) = 1$, et $N(u_*)$ est la droite engendrée par l'unique multiplicateur tel que $\lambda_i = 0$ et $\lambda_{i+1} = 1$, auquel s'applique, pour $i = 0$, le critère du théorème~\ref{thm:73-critere}.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
Par la dichotomie (théorème~\ref{thm:73-dichotomie}), ou bien un $\lambda \in N(u_*)$ n'a aucune composante nulle, ou bien $N(u_*)$ est dans un $H_i$. Dans le premier cas $\lambda \neq 0$, et $1 \leqslant \dim N(u_*) \leqslant 2$ : c'est (b$_1$) ou (b$_2$). Dans le second, ou bien $N(u_*) = 0$, c'est (a), ou bien $1 \leqslant \dim N(u_*) \leqslant 1$, c'est (c). Les cas s'excluent : (a) interdit un $\lambda$ sans zéro et nie $N(u_*) \neq 0$, (b$_1$) et (b$_2$) diffèrent par la dimension, et un $\lambda \in N(u_*)$ sans composante nulle n'est dans aucun $H_i$. En (c), un $\lambda \neq 0$ de $N(u_*)$ a $\lambda_i = 0$, donc $\lambda_{i+1} \neq 0$ (deux composantes consécutives nulles annulent tout) ; on le normalise, et il engendre la droite $N(u_*)$.
\end{proof}

Lean : \texttt{four\_cases}, \texttt{four\_cases\_exclusive}, \texttt{special\_two\_span}. La page suppose $k$ infini ; plus de $n$ éléments suffit, et cette hypothèse ne sert qu'à l'exhaustivité. Le cas hyperspécial est décrit par le théorème~\ref{thm:73-hyperspecial} quand les $u_i$ ne sont pas alignés.

\noindent\emph{L'idée.} L'ennéagone est construit pour satisfaire le critère du théorème~\ref{thm:73-critere} : les côtés impairs sont verticaux comme $u_1$, et chaque côté pair est porté par une droite issue de $s_0$, de sorte que les paires de directions coïncident. Aucun sommet $s_i$, $i \neq 0$, ne revient en $s_0$, d'où $\lambda_i \neq 0$, et le polygone n'est pas un triangle répété, d'où la dimension~$1$.

\begin{encadre}
\begin{theoreme}[D'après la page 18, l'ennéagone étoilé, forme de l'édition\piste{73-zero-multiplier-criterion}]\label{thm:73-enneagone}
Soient $k$ un corps, $\beta_1, \beta_2, \beta_3 \in k \setminus \{0, 1\}$ et $y_4, y_6, y_8 \in k$ avec $y_4 \neq \beta_1$, $y_6 \neq \beta_2 y_4$, $y_8 \neq \beta_3 y_6$, et l'ennéagone de sommets
\[ \begin{gathered} s_0 = (0,0),\ s_1 = (1,0),\ s_2 = (1,1),\ s_3 = (\beta_1, \beta_1),\ s_4 = (\beta_1, y_4),\\ s_5 = (\beta_2\beta_1, \beta_2 y_4),\ s_6 = (\beta_2\beta_1, y_6),\ s_7 = (\beta_3\beta_2\beta_1, \beta_3 y_6),\ s_8 = (\beta_3\beta_2\beta_1, y_8). \end{gathered} \]
Alors $N(u_*)$ est une droite, engendrée par un multiplicateur $\lambda$ tel que $\lambda_0 = 0$ et $\lambda_i \neq 0$ pour $i \neq 0$.
\end{theoreme}
\end{encadre}

\begin{proof}
Les côtés sont non nuls. Le polygone est fermé ; pour $i$ pair, $u_{i-1}$ est vertical comme $u_1$ et $u_i$ est porté par la droite $s_0s_i$ ; pour $i$ impair, $u_i$ est vertical et $s_i$ est sur la droite $s_0s_{i-1}$, qui porte $u_{i-1}$. Le critère du théorème~\ref{thm:73-critere} donne un $\lambda \in N(u_*)$ avec $\lambda_0 = 0$ et $\lambda_1 = 1$, et $\lambda_i \neq 0$ pour $1 \leqslant i \leqslant 8$ puisque $s_i \neq s_0$ : l'abscisse de $s_i$, pour $i \geqslant 3$, est un produit de $\beta_j$ non nuls. Comme $u_0 \wedge u_1 = 1$ et que $u_4 \neq u_1$ (l'abscisse de $u_4$ est $(\beta_2 - 1)\beta_1 \neq 0$), le polygone n'est pas un triangle parcouru trois fois, et $\dim N(u_*) \neq 2$ par le théorème~\ref{thm:73-hyperspecial} ; donc $\dim N(u_*) = 1$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.5cm, y=1.5cm, every node/.style={font=\small}, pt/.style={circle, fill, inner sep=1.1pt}]
\coordinate (s0) at (0,0); \coordinate (s1) at (1,0); \coordinate (s2) at (1,1);
\coordinate (s3) at (2,2); \coordinate (s4) at (2,0.8); \coordinate (s5) at (3.2,1.28);
\coordinate (s6) at (3.2,-0.6); \coordinate (s7) at (1.6,-0.3); \coordinate (s8) at (1.6,-1.2);
% Les droites issues de s_0 qui portent u_2, u_4 et u_6.
\draw[black!45, dashed] (s0) -- (2.25,2.25);
\draw[black!45, dashed] (s0) -- (3.5,1.4);
\draw[black!45, dashed] (s0) -- (3.5,-0.656);
\draw[thick] (s0) -- (s1) -- (s2) -- (s3) -- (s4) -- (s5) -- (s6) -- (s7) -- (s8) -- cycle;
\foreach \p in {s0,s1,s2,s3,s4,s5,s6,s7,s8} \node[pt] at (\p) {};
\node[left=2pt] at (s0) {$s_0$}; \node[below=2pt] at (s1) {$s_1$}; \node[left=2pt] at (s2) {$s_2$};
\node[above=2pt] at (s3) {$s_3$}; \node[below right=1pt] at (s4) {$s_4$}; \node[right=2pt] at (s5) {$s_5$};
\node[right=2pt] at (s6) {$s_6$}; \node[above=2pt] at (s7) {$s_7$}; \node[below=2pt] at (s8) {$s_8$};
\node[right=1pt] at (1,0.45) {$u_1$}; \node[right=1pt] at (2,1.45) {$u_3$};
\node[right=1pt] at (3.2,0.3) {$u_5$}; \node[right=1pt] at (1.6,-0.78) {$u_7$};
\end{tikzpicture}
\caption{L'ennéagone du théorème~\ref{thm:73-enneagone} pour $\beta_1 = 2$, $\beta_2 = 8/5$, $\beta_3 = 1/2$, $y_4 = 4/5$, $y_6 = -3/5$, $y_8 = -6/5$. Les côtés $u_1$, $u_3$, $u_5$, $u_7$ sont verticaux ; les côtés $u_2$, $u_4$, $u_6$ sont portés par des droites issues de $s_0$ (en tirets), et $u_8$ revient en $s_0$. C'est la condition~b) du théorème~\ref{thm:73-critere} : la paire de directions de $\{u_{i-1}, u_i\}$ est celle de $\{u_1, u_{0i}\}$. Figure de l'édition, d'après le croquis de la page~18.}
\label{fig:73-enneagone}
\end{figure}

La figure~\ref{fig:73-enneagone} le dessine pour un choix de paramètres. Lean : \texttt{nonagon}, \texttt{nonagon\_multSpace}. La lecture le vérifiait numériquement \q{pour des valeurs génériques des paramètres} ; il vaut pour toutes les valeurs qu'autorise la page, sur tout corps. On est dans le cas spécial~II, en $i = 0$.

\rubrique{Non démontré ici} L'équation du second degré du pentagone (page~19) et la formule de Gauss ; le foncteur $\mathrm{Polg}_n$ de la page~1 ; l'énoncé du plan projectif sur $\operatorname{Spec}\mathbf{Z}$.
\section[Cote 74 : complexes cubiques généralisés, la réduction à un carré latin et à ses revêtements doubles]{Cote 74 : complexes cubiques généralisés, la réduction à un carré latin et à ses revêtements doubles\protect\verifie{Combinatorics/Folder74}}\label{sec:74}

\rubrique{Le feuillet} La cote 74, \emph{Complexes cubiques : notes manuscrites (s.d.)}, cent trente-cinq pages que l'inventaire date \q{[à partir de 1976]}, tourne autour du graphe des vingt-sept droites d'une surface cubique. La liasse qui commence page~92 porte le titre \q{Complexes cubiques généralisés (complexes \emph{triadiques} ou \emph{trilatères} ?)}. Elle pose deux axiomes sur un graphe $S$ : toute arête est contenue dans un unique triangle (axiome~1), et tout sommet hors d'un triangle est lié à un sommet de ce triangle (axiome~2). Elle fixe un triangle $t_0 = \{a, b, c\}$ et décompose le graphe autour de lui (\lot{74}{5}{92}). Les pages~93 à~96 établissent les propositions~1 à~4 et la \q{Scholie} : le graphe se résume à trois ensembles $\widetilde E_\alpha$ munis d'involutions sans point fixe et à une partie $\widetilde\Gamma$ de leur produit, soumise aux conditions~(*) et~(**). Une troisième condition, notée~(***), est écrite en travers de la marge gauche, encadrée, tournée de 90°, et rattachée par une accolade à~(*) et~(**). La transcription en lit le début, \q{si $(s_\alpha)_{\alpha\in t_0}\in\prod_{\alpha\in t_0}\widetilde{E}_\alpha$ [\ldots] que $(t_\alpha)_{\alpha\in t_0}\in\widetilde{\Gamma}^{t_0}$ sont tels que}, et la fin est illisible (\lot{74}{5}{96}). La page~97 affirme que des données vérifiant~(*) donnent un graphe qui vérifie l'axiome~1 et l'axiome~2 pour $t_0$ (\lot{74}{5}{97}). Les pages~98 à~100 traitent l'axiome~2 pour les autres triangles : proposition~5 pour les triangles verticaux, axiome~3 (les $\widetilde E_\alpha$ sont non vides), proposition~6, barrée mais lisible, pour les triangles supérieurs (\lot{74}{5}{100}). La page~101 reprend la liste des données, avec en~($\gamma$) \q{l'axiome (Ka) plus haut}, et passe aux quotients $\Gamma = \widetilde\Gamma/\sigma$, $E_\alpha = \widetilde E_\alpha/\sigma_\alpha$ (\lot{74}{6}{101}). La page~102 énonce l'axiome $\beta_\Gamma$, \q{$\Gamma\to E_\alpha\times E_\beta$ est \emph{bijectif}}, et partage la classification en deux questions, I) les systèmes de trois quotients vérifiant $\beta_\Gamma$, II) leurs revêtements d'ordre~2, puis ceux qui satisfont (Ka) (\lot{74}{6}{102}, \lot{74}{6}{103}). La page~116 étudie, sur la relation $xyz = 1$ d'un groupe $G$, les applications $\varphi_a$ et conclut que tout élément est d'ordre~2 (\lot{74}{6}{116}).

\rubrique{Conventions} Un graphe est sans boucle ni arête multiple ; un triangle est un ensemble de trois sommets deux à deux liés. On indexe $t_0$ par $\{0, 1, 2\}$, $t_0 = \{t_0(\alpha)\}$. Pour $\alpha \in t_0$, $\widetilde E_\alpha$ est l'ensemble des sommets hors de $t_0$ liés à $t_0(\alpha)$. Un triangle supérieur est un triplet $x = (x_\alpha)$ avec $x_\alpha \in \widetilde E_\alpha$ et les $x_\alpha$ deux à deux liés ; leur ensemble est $\widetilde\Gamma$ (page~96 ; figure~\ref{fig:74-donnees}). Pour des données abstraites $(\widetilde E_\alpha, \sigma_\alpha, \widetilde\Gamma)$, deux points $s \in \widetilde E_\alpha$ et $u \in \widetilde E_\beta$, $\alpha \neq \beta$, sont \emph{liés} s'il existe $\tau \in \widetilde\Gamma$ avec $\tau_\alpha = s$ et $\tau_\beta = u$. Le graphe des données a pour sommets $t_0 \amalg \coprod_\alpha \widetilde E_\alpha$ et pour arêtes celles de 2°)~$\alpha$) à~$\delta$) de la page~96 : deux sommets de $t_0$, $t_0(\alpha)$ et les points de $\widetilde E_\alpha$, $s$ et $\sigma_\alpha s$, deux points liés. Les conditions sur les données sont :
\begin{itemize}
\item[(*)] deux éléments de $\widetilde\Gamma$ qui ont deux coordonnées communes sont égaux ;
\item[($\beta_{\widetilde\Gamma}$)] pour $\alpha \neq \beta$, $s \in \widetilde E_\alpha$ et $u \in \widetilde E_\beta$, un et un seul des deux points $s$, $\sigma_\alpha s$ est lié à $u$ (c'est la forme de la page~101, qui contient~(**)) ;
\item[(Ka)] pour $\{\alpha, \beta, \gamma\} = t_0$ et $\tau, \rho_1, \rho_2 \in \widetilde\Gamma$ tels que $\tau_\alpha = (\rho_1)_\alpha$, $\tau_\beta = (\rho_2)_\beta$ et $(\rho_1)_\gamma = (\rho_2)_\gamma$, on a $\tau = \rho_1$.
\end{itemize}
La condition (Ka) ainsi écrite est une restitution. Elle porte sur une famille $(s_\alpha)$ et trois triplets de $\widetilde\Gamma$, chacun contenant deux des $s_\alpha$, comme le début lisible de la marge. On note (Ka$'$) la forme qui garde la phrase de la marge et la complète par la conclusion $(s_\alpha) \in \widetilde\Gamma$ : si $(s_\alpha) \in \prod \widetilde E_\alpha$ et $(t_\alpha) \in \widetilde\Gamma^{t_0}$ vérifient $(t_\alpha)_\beta = s_\beta$ pour $\alpha \neq \beta$, alors $(s_\alpha) \in \widetilde\Gamma$.

\rubrique{Énoncés}

\begin{enonce}[Pages 92 à 99, autour d'un triangle\piste{74-gq2t-latin-square-reduction}]
Soit $S$ un graphe vérifiant les axiomes~1 et~2, et $t_0$ un triangle de $S$.
\begin{enumerate}
\item (Page~92, (1)) Tout sommet hors de $t_0$ est lié à un et un seul sommet de $t_0$ ; les $\widetilde E_\alpha$ sont disjoints et recouvrent $S \smallsetminus t_0$.
\item (Prop.~1) Pour $s \in \widetilde E_\alpha$, le troisième sommet $\sigma_\alpha s$ du triangle de l'arête $\{t_0(\alpha), s\}$ est dans $\widetilde E_\alpha$, et c'est le seul point lié à la fois à $t_0(\alpha)$ et à $s$. L'application $\sigma_\alpha$ est une involution sans point fixe de $\widetilde E_\alpha$.
\item (Prop.~2 et~5) Pour $\beta \neq \alpha$ et $u \in \widetilde E_\beta$, $u$ est lié à un et un seul des points $s$, $\sigma_\alpha s$.
\item (Prop.~3 et~4) Si $s \in \widetilde E_\alpha$ et $u \in \widetilde E_\beta$, $\alpha \neq \beta$, sont liés, le troisième sommet du triangle de l'arête $\{s, u\}$ est dans $\widetilde E_\gamma$, $\gamma$ le troisième indice ; il existe donc un triangle supérieur $x$ avec $x_\alpha = s$, $x_\beta = u$, et il est unique.
\item (Page~98, corollaires) Si $s$ et $u$ sont liés, $\sigma_\alpha s$ et $\sigma_\beta u$ le sont ; $\widetilde\Gamma$ est stable par $\sigma = \prod_\alpha \sigma_\alpha$, qui y est sans point fixe.
\end{enumerate}
\end{enonce}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, pt/.style={circle, fill, inner sep=1.2pt}, lab/.style={font=\scriptsize, inner sep=1pt}, sig/.style={black!50}]
\foreach \i in {0,1,2} {
  \coordinate (a\i) at ({90+120*\i}:1.15);
  \coordinate (x\i) at ({90+120*\i-24}:2.7);
  \coordinate (y\i) at ({90+120*\i+24}:2.7); }
\draw (x0) -- (x1) -- (x2) -- cycle;
\draw[sig, densely dashed] (y0) -- (y1) -- (y2) -- cycle;
\foreach \i in {0,1,2} { \draw (a\i) -- (x\i) -- (y\i) -- (a\i); }
\draw[very thick] (a0) -- (a1) -- (a2) -- cycle;
\foreach \i in {0,1,2} { \node[pt] at (a\i) {}; \node[pt] at (x\i) {}; \node[pt] at (y\i) {};
  \node[lab, fill=white, inner sep=0.5pt] at ({90+120*\i}:0.62) {$t_0(\i)$};
  \node[lab] at ({90+120*\i-24}:3.1) {$x_{\i}$};
  \node[lab] at ({90+120*\i+24}:3.2) {$\sigma_{\i} x_{\i}$}; }
\begin{scope}[xshift=4.3cm, yshift=-0.4cm]
\coordinate (p) at (0,0); \coordinate (q) at (1.2,0); \coordinate (r) at (0.6,1.0);
\draw (p) -- (q) -- (r) -- cycle; \foreach \v in {p,q,r} \node[pt] at (\v) {};
\node[lab] at (0.6,-0.45) {un triangle seul};
\end{scope}
\begin{scope}[xshift=7.3cm, yshift=0cm]
\coordinate (o) at (0,0); \node[pt] at (o) {};
\foreach \k in {0,1,2,3} { \coordinate (u\k) at ({90*\k+10}:1.1); \coordinate (w\k) at ({90*\k+55}:1.1);
  \draw (o) -- (u\k) -- (w\k) -- (o); \node[pt] at (u\k) {}; \node[pt] at (w\k) {}; }
\node[lab] at (0,-1.55) {une étoile de triangles};
\end{scope}
\end{tikzpicture}
\caption{À gauche, autour du triangle $t_0$ (en gras) : un triangle supérieur $x$ et son image $\sigma x$ (en tirets). L'arête $\{t_0(\alpha), x_\alpha\}$ est dans l'unique triangle $\{t_0(\alpha), x_\alpha, \sigma_\alpha x_\alpha\}$ (proposition~1) ; $x_\alpha$ est lié à $x_\beta$ et pas à $\sigma_\beta x_\beta$ (propositions~2 et~5). À droite, les deux graphes que l'axiome~3 de la page~100 écarte ; leur $\widetilde\Gamma$ est vide. Figure de l'édition ; Grothendieck dessine en marge de la page~100 un prisme triangulaire et une étoile de triangles (\lot{74}{5}{100}).}
\label{fig:74-donnees}
\end{figure}

\begin{enonce}[Pages 99, 101 et 102, le carré latin et les revêtements doubles\piste{74-gq2t-latin-square-reduction}]
Sous les mêmes hypothèses, soient $E_\alpha = \widetilde E_\alpha/\sigma_\alpha$, $\Gamma = \widetilde\Gamma/\sigma$ et $\varphi_\alpha : \Gamma \to E_\alpha$ l'application induite par $x \mapsto x_\alpha$.
\begin{enumerate}
\item (Axiome $\beta_\Gamma$) Pour $\alpha \neq \beta$, l'application $(\varphi_\alpha, \varphi_\beta) : \Gamma \to E_\alpha \times E_\beta$ est bijective : $\Gamma$ est un carré latin sur les trois $E_\alpha$.
\item (Page~101) Pour tout $\alpha$, l'application $x \mapsto (\bar x, x_\alpha)$ est une bijection de $\widetilde\Gamma$ sur le produit fibré $\Gamma \times_{E_\alpha} \widetilde E_\alpha$ : $\widetilde\Gamma$ est l'image inverse du revêtement double $\widetilde E_\alpha \to E_\alpha$ par $\varphi_\alpha$.
\item (Page~102) Les composés $\psi_{\beta\alpha} : \Gamma \times_{E_\alpha} \widetilde E_\alpha \to \Gamma \times_{E_\beta} \widetilde E_\beta$ de ces bijections sont des isomorphismes au-dessus de $\Gamma$, et forment un système transitif : $\psi_{\gamma\beta} \circ \psi_{\beta\alpha} = \psi_{\gamma\alpha}$, $\psi_{\alpha\alpha} = \mathrm{id}$.
\item (Pages~99 et~104) $|\widetilde E_\alpha| = 2\,|E_\alpha|$, $|\widetilde\Gamma| = 2\,|\Gamma|$, et $|\Gamma| = |E_\alpha|\,|E_\beta|$ pour $\alpha \neq \beta$. Si $\widetilde E_\alpha$ est non vide, $E_\beta$ et $E_\gamma$ sont en bijection.
\end{enumerate}
\end{enonce}

\noindent\emph{L'idée.} Autour de $t_0$, le graphe est codé par ses données : chaque sommet hors de $t_0$ est accroché à un seul sommet de $t_0$, les involutions $\sigma_\alpha$ codent les triangles verticaux, et les triangles supérieurs les arêtes entre deux $\widetilde E_\alpha$. L'axiome~1 demande qu'une telle arête $\{s, u\}$ n'ait qu'un troisième sommet ; un second sommet $r$ fournirait trois triplets de $\widetilde\Gamma$ qui se recoupent deux à deux, et (Ka) est exactement la condition qui les force à coïncider.

\begin{encadre}
\begin{theoreme}[Pages 96--100 corrigées par l'édition, Scholie et réciproque\piste{74-gq2t-latin-square-reduction}]\leavevmode
\begin{enumerate}
\item (Scholie) Le graphe $S$ est isomorphe au graphe de ses données $(\widetilde E_\alpha, \sigma_\alpha, \widetilde\Gamma)$, et ces données vérifient~(*), $\beta_{\widetilde\Gamma}$ et~(Ka).
\item (Réciproque) Pour des données vérifiant $\beta_{\widetilde\Gamma}$ et~(Ka), le graphe des données vérifie les axiomes~1 et~2, et $t_0$ en est un triangle. Ses triangles supérieurs sont les éléments de $\widetilde\Gamma$ : trois points deux à deux liés hors de $t_0$ sont les trois coordonnées d'un $\tau \in \widetilde\Gamma$.
\item Pour des données vérifiant~(*) et $\beta_{\widetilde\Gamma}$, le graphe vérifie l'axiome~1 si et seulement si~(Ka) est vraie.
\item (Ka) entraîne~(*), et (Ka) équivaut à la conjonction de~(*) et de~(Ka$'$).
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{enonce}[Pages 101 à 103, problèmes I et II\piste{74-gq2t-latin-square-reduction}]
Soient $\Gamma$ un ensemble, $\varphi_\alpha : \Gamma \to E_\alpha$ ($\alpha \in t_0$) trois applications vérifiant $\beta_\Gamma$, $p_\alpha : \widetilde E_\alpha \to E_\alpha$ trois revêtements doubles, c'est-à-dire des applications dont les fibres sont les orbites d'une involution sans point fixe $\sigma_\alpha$, et $\widetilde\Gamma$ un ensemble muni de $\pi : \widetilde\Gamma \to \Gamma$ et de $\psi_\alpha : \widetilde\Gamma \to \widetilde E_\alpha$ tels que $p_\alpha \psi_\alpha = \varphi_\alpha \pi$ et que $(\pi, \psi_\alpha) : \widetilde\Gamma \to \Gamma \times_{E_\alpha} \widetilde E_\alpha$ soit bijective pour tout $\alpha$. Alors les données $(\widetilde E_\alpha, \sigma_\alpha, \widetilde\Gamma)$, $\widetilde\Gamma$ l'image de $(\psi_\alpha)_\alpha$, vérifient~(*) et $\beta_{\widetilde\Gamma}$. Si elles vérifient~(Ka), leur graphe vérifie les axiomes~1 et~2 ; il vérifie l'axiome~1 si et seulement si elles vérifient~(Ka). Un graphe muni d'un triangle $t_0$ fournit de telles données par l'énoncé précédent.
\end{enonce}

\noindent\emph{L'idée.} Dans le carré latin d'ordre~$2$ à revêtements triviaux, une arête entre $\widetilde E_a$ et $\widetilde E_b$ se ferme deux fois : par le triangle supérieur qui la contient, et par un point de $\widetilde E_c$ lié à ses deux extrémités par deux autres triangles supérieurs. Les conditions~(*) et $\beta_{\widetilde\Gamma}$ ne regardent que deux coordonnées à la fois et ne voient pas ce triangle parasite ; (Ka) le voit.

\begin{encadre}
\begin{contrexemple*}[Pages 96 et 97, contre-exemple de l'édition : la condition (Ka) est nécessaire]
Soient $E_\alpha = \mathbb Z/2$, $\widetilde E_\alpha = \mathbb Z/2 \times \mathbb Z/2$, $\sigma_\alpha(u, e) = (u, e + 1)$, et $\widetilde\Gamma$ l'ensemble des triplets $((u, e), (v, e), (u + v, e))$. Ce sont les données du carré latin d'ordre~2, table de $\mathbb Z/2$, avec trois revêtements triviaux. Elles vérifient~(*) et $\beta_{\widetilde\Gamma}$, et ne vérifient pas~(Ka). Leur graphe ne vérifie pas l'axiome~1 : l'arête qui joint $(0,0) \in \widetilde E_a$ à $(0,0) \in \widetilde E_b$ est contenue dans deux triangles, fermés par $(0,0)$ et par $(1,0) \in \widetilde E_c$.
\end{contrexemple*}
\end{encadre}

\begin{enonce}[Page 116\piste{74-gq2t-latin-square-reduction}]
Soit $G$ un groupe. Les applications $\varphi_a : (x, y, z) \mapsto (x, a^{-1}z^{-1}, a^{-1}y^{-1})$ préservent la relation $xyz = 1$ pour tout $a \in G$ si et seulement si $g^2 = 1$ pour tout $g \in G$. Le groupe $G$ est alors commutatif.
\end{enonce}

\begin{proof}[Démonstration des pages 92 à 99]
(1) Soit $s$ hors de $t_0$. L'axiome~2 pour $t_0$ donne un sommet de $t_0$ lié à $s$. S'il y en avait deux, $t_0(\alpha)$ et $t_0(\beta)$, l'arête $\{t_0(\alpha), t_0(\beta)\}$ serait contenue dans le triangle $t_0$ et dans le triangle qu'elle forme avec $s$ ; l'axiome~1 donnerait $s = t_0(\gamma)$, contre l'hypothèse.

(2) Soit $s \in \widetilde E_\alpha$ et $z$ le troisième sommet du triangle de $\{t_0(\alpha), s\}$. Si $z$ était un sommet $t_0(\beta)$ de $t_0$, on aurait $\beta \neq \alpha$ et $s$ serait lié à $t_0(\alpha)$ et à $t_0(\beta)$, contrairement à~(1) ; donc $z \in \widetilde E_\alpha$. Tout point lié à $t_0(\alpha)$ et à $s$ est égal à $z$ par l'axiome~1. Le point $s$ est lié à $t_0(\alpha)$ et à $\sigma_\alpha s$, donc $\sigma_\alpha \sigma_\alpha s = s$, et $\sigma_\alpha s \neq s$ puisque $s$ et $\sigma_\alpha s$ sont liés.

(3) Si $u$ était lié à $s$ et à $\sigma_\alpha s$, l'arête $\{s, \sigma_\alpha s\}$ serait contenue dans le triangle qu'elle forme avec $t_0(\alpha)$ et dans celui qu'elle forme avec $u$, d'où $u = t_0(\alpha)$, absurde (proposition~2 ; l'hypothèse $\beta \neq \alpha$ n'y sert pas). L'axiome~2 pour le triangle vertical $\{t_0(\alpha), s, \sigma_\alpha s\}$ lie $u$ à l'un de ses trois sommets ; ce n'est pas $t_0(\alpha)$ par~(1), puisque $u$ est lié à $t_0(\beta)$ ; c'est donc $s$ ou $\sigma_\alpha s$ (proposition~5).

(4) Soit $z$ le troisième sommet du triangle de $\{s, u\}$. Si $z$ était un sommet $t_0(\delta)$, (1) donnerait $\delta = \alpha$ et $\delta = \beta$. Par~(1), $z$ est dans un $\widetilde E_\delta$. Si $\delta = \alpha$, $z$ est lié à $t_0(\alpha)$ et à $s$, donc $z = \sigma_\alpha s$ par~(2), et $u$ est lié à $s$ et à $\sigma_\alpha s$, contrairement à~(3) ; de même $\delta \neq \beta$. Donc $\delta = \gamma$, et $(s, u, z)$, rangé selon les indices, est un triangle supérieur. Deux triangles supérieurs $x$, $y$ avec $x_\alpha = y_\alpha$ et $x_\beta = y_\beta$ ont $x_\gamma$ et $y_\gamma$ liés à $x_\alpha$ et à $x_\beta$, donc égaux par l'axiome~1.

(5) Si $s$ et $u$ sont liés, $\sigma_\beta u$ n'est pas lié à $s$ par~(3) appliqué au triangle vertical de $u$ ; il est donc lié à $\sigma_\alpha s$ par~(3) appliqué au triangle vertical de $s$. Les coordonnées de $\sigma x$ sont donc deux à deux liées, et $\sigma x \neq x$ puisque $\sigma_\alpha$ est sans point fixe.
\end{proof}

La décomposition autour de $t_0$, dont les sommets sont marqués $\alpha = 0, 1, 2$ : à chaque sommet $t_0(\alpha)$, un triangle vertical, formé de $t_0(\alpha)$, d'un point $x_\alpha$ de $\widetilde E_\alpha$ et de $\sigma_\alpha x_\alpha$ ; en tirets, un triangle supérieur $x = (x_0, x_1, x_2)$ ; son image $\sigma x$ relie de même les trois points $\sigma_\alpha x_\alpha$ (point~5). Chacun des points $x_\beta$, $\beta \neq \alpha$, est lié à un seul des deux points $x_\alpha$, $\sigma_\alpha x_\alpha$ (point~3).
\begin{center}
\begin{tikzpicture}[x=1cm, y=1cm, every node/.style={font=\small}]
\tikzset{pt/.style={circle, fill, inner sep=1.4pt}}
\foreach \a/\ang in {0/90,1/210,2/330} {
  \node[pt] (t\a) at (\ang:1.0) {};
  \node[pt] (x\a) at (\ang-10:2.8) {};
  \node[pt] (y\a) at (\ang+10:2.8) {};
  \draw (t\a)--(x\a)--(y\a)--(t\a);
}
\draw (t0)--(t1)--(t2)--(t0);
\draw[densely dashed] (x0)--(x1)--(x2)--(x0);
\foreach \a/\ang in {0/90,1/210,2/330} { \node[font=\scriptsize] at (\ang:0.5) {$\a$}; }
\node[right] at (x0) {$x_0$}; \node[left] at (y0) {$\sigma_0 x_0$};
\node[left] at (x1) {$x_1$}; \node[below left] at (y1) {$\sigma_1 x_1$};
\node[below right] at (x2) {$x_2$}; \node[right] at (y2) {$\sigma_2 x_2$};
\end{tikzpicture}
\end{center}

\begin{lemme}\label{lem:74-revetement}
Soit $X$ un ensemble muni d'une involution sans point fixe $f$. Le choix d'un représentant dans chaque orbite donne une bijection $X \simeq X/f \times \{0, 1\}$ ; en particulier $|X| = 2\,|X/f|$.
\end{lemme}

\begin{proof}
Soit $r(q)$ le représentant de l'orbite $q$. On envoie $x$ sur $(\bar x, 0)$ si $x = r(\bar x)$ et sur $(\bar x, 1)$ sinon, et $(q, 0)$ sur $r(q)$, $(q, 1)$ sur $f(r(q))$. Comme l'orbite de $x$ est $\{r(\bar x), f(r(\bar x))\}$ et que $f$ est sans point fixe, ces deux applications sont réciproques.
\end{proof}

\begin{lemme}\label{lem:74-ligne}
Soient $f : \Gamma \to A$, $g : \Gamma \to B$, $h : \Gamma \to D$ telles que $(f, g)$ et $(f, h)$ soient bijectives. Pour tout $a \in A$, l'application $b \mapsto h\bigl((f, g)^{-1}(a, b)\bigr)$ est une bijection de $B$ sur $D$.
\end{lemme}

\begin{proof}
Si deux valeurs $b_1$, $b_2$ ont même image, les éléments $(f, g)^{-1}(a, b_i)$ ont même $f$ et même $h$ ; ils sont égaux par l'injectivité de $(f, h)$, d'où $b_1 = b_2$. Pour $d \in D$, soit $x = (f, h)^{-1}(a, d)$ ; alors $(f, g)^{-1}(a, g(x)) = x$, et $b = g(x)$ a pour image $d$.
\end{proof}

\begin{proof}[Démonstration des pages 99, 101 et 102]
Les applications $\varphi_\alpha$ sont bien définies, car $(\sigma x)_\alpha = \sigma_\alpha(x_\alpha)$ a même classe que $x_\alpha$.

(1) \emph{Injectivité.} Montrons d'abord que deux triangles supérieurs $x$, $y$ avec $y_\alpha = x_\alpha$ et $y_\beta \in \{x_\beta, \sigma_\beta x_\beta\}$ sont égaux. Si $y_\beta = \sigma_\beta x_\beta$, le point $x_\alpha = y_\alpha$ serait lié à $x_\beta$ et à $\sigma_\beta x_\beta$, contrairement à la proposition~2 ; donc $y_\beta = x_\beta$, et $y = x$ par l'unicité de~(4). Soient alors $x$, $y$ de mêmes images dans $E_\alpha$ et $E_\beta$. Si $y_\alpha = x_\alpha$, on conclut. Si $y_\alpha = \sigma_\alpha x_\alpha$, on remplace $y$ par $\sigma y$, qui a même classe : $(\sigma y)_\alpha = x_\alpha$ et $(\sigma y)_\beta$ est dans l'orbite de $x_\beta$, donc $\sigma y = x$. \emph{Surjectivité.} Soient $s \in \widetilde E_\alpha$ et $u \in \widetilde E_\beta$. Par la proposition~5, $u$ est lié à $s$ ou à $\sigma_\alpha s$, et~(4) donne un triangle supérieur dont les coordonnées d'indices $\alpha$ et $\beta$ sont ce point et $u$ ; sa classe a pour images les classes de $s$ et de $u$.

(2) Si $\bar x = \bar y$ et $x_\alpha = y_\alpha$, alors $y = x$ ou $y = \sigma x$, et le second cas donnerait $\sigma_\alpha x_\alpha = x_\alpha$. Si $(g, s)$ est dans le produit fibré, avec $g = \bar x$, la classe de $x_\alpha$ est celle de $s$, donc $s = x_\alpha$ ou $s = (\sigma x)_\alpha$ ; dans les deux cas $(g, s)$ est l'image d'un triangle supérieur.

(3) Par construction, $\psi_{\beta\alpha}$ envoie l'image de $x$ dans le premier produit fibré sur l'image de $x$ dans le second ; les deux ont pour première composante $\bar x$, et les relations de transitivité se lisent sur cette description.

(4) Les deux premières égalités sont le lemme~\ref{lem:74-revetement} pour $\sigma_\alpha$ et pour $\sigma$, la troisième est~(1). Pour la dernière, on applique le lemme~\ref{lem:74-ligne} à $f = \varphi_\alpha$, $g = \varphi_\beta$, $h = \varphi_\gamma$ et à la classe d'un point de $\widetilde E_\alpha$.
\end{proof}

\begin{proof}[Démonstration de la Scholie et de sa réciproque]
(1) L'application qui envoie $\alpha \in t_0$ sur $t_0(\alpha)$ et $s \in \widetilde E_\alpha$ sur $s$ est bijective par~(1) des pages~92 à~99. Elle respecte les arêtes : deux sommets de $t_0$ sont liés ; $t_0(\alpha)$ est lié à $s \in \widetilde E_\beta$ si et seulement si $\beta = \alpha$, par~(1) ; deux points d'un même $\widetilde E_\alpha$ sont liés si et seulement si l'un est l'image de l'autre par $\sigma_\alpha$, par~(2) ; deux points de $\widetilde E_\alpha$ et de $\widetilde E_\beta$, $\alpha \neq \beta$, sont liés dans $S$ si et seulement s'ils sont deux coordonnées d'un triangle supérieur, par~(4). Les conditions~(*) et $\beta_{\widetilde\Gamma}$ sont~(4) et~(3). Pour~(Ka), soient $x$, $y$, $z$ trois triangles supérieurs avec $x_\alpha = y_\alpha$, $x_\beta = z_\beta$, $y_\gamma = z_\gamma$. Le point $y_\gamma$ est lié à $y_\alpha = x_\alpha$, et, comme $z_\gamma$, à $z_\beta = x_\beta$. L'axiome~1 pour l'arête $\{x_\alpha, x_\beta\}$ donne $x_\gamma = y_\gamma$, et~(*) donne $x = y$.

(2) \emph{Axiome~1.} On examine les arêtes une à une. L'arête $\{t_0(\alpha), t_0(\beta)\}$ a pour seul troisième sommet $t_0(\gamma)$ : un point de $\widetilde E_\delta$ n'est lié qu'au sommet $t_0(\delta)$. L'arête $\{t_0(\alpha), s\}$ a pour seul troisième sommet $\sigma_\alpha s$ : un sommet lié à $t_0(\alpha)$ et à $s$ est dans $\widetilde E_\alpha$, et le seul point de $\widetilde E_\alpha$ lié à $s$ est $\sigma_\alpha s$. L'arête $\{s, \sigma_\alpha s\}$ a pour seul troisième sommet $t_0(\alpha)$ : un point $r$ lié à $s$ et à $\sigma_\alpha s$ qui ne serait pas dans $t_0$ ne pourrait être dans $\widetilde E_\alpha$, où il serait égal à $\sigma_\alpha s$ et à $s$, ni dans un autre $\widetilde E_\beta$, où $\beta_{\widetilde\Gamma}$ l'interdit. Enfin, soient $s \in \widetilde E_\alpha$ et $u \in \widetilde E_\beta$ liés par $\tau \in \widetilde\Gamma$. Le point $\tau_\gamma$ est lié à $s$ et à $u$. Soit $r$ un autre sommet lié à $s$ et à $u$. Il n'est pas dans $t_0$, car il serait lié à $t_0(\alpha)$ et à $t_0(\beta)$. S'il était dans $\widetilde E_\alpha$, il serait égal à $\sigma_\alpha s$, et $u$ serait lié à $s$ et à $\sigma_\alpha s$, contre $\beta_{\widetilde\Gamma}$ ; de même il n'est pas dans $\widetilde E_\beta$. Il est donc dans $\widetilde E_\gamma$, lié à $s$ par un $\rho_1 \in \widetilde\Gamma$ et à $u$ par un $\rho_2 \in \widetilde\Gamma$. Alors $\tau_\alpha = (\rho_1)_\alpha = s$, $\tau_\beta = (\rho_2)_\beta = u$ et $(\rho_1)_\gamma = (\rho_2)_\gamma = r$, et~(Ka) donne $\tau = \rho_1$, d'où $r = \tau_\gamma$.

Ce dernier argument montre aussi que trois points deux à deux liés hors de $t_0$ sont les coordonnées d'un même $\tau$ : deux d'entre eux ne sont pas dans une même orbite, car un point lié à $s$ et à $\sigma_\alpha s$ est dans $t_0$, et le troisième est le troisième sommet de l'arête des deux premiers.

\emph{Axiome~2.} Un triangle du graphe est de l'un des trois types suivants : $t_0$ ; un triangle vertical $\{t_0(\alpha), s, \sigma_\alpha s\}$ ; un triangle supérieur $\{\tau_\alpha\}$, $\tau \in \widetilde\Gamma$. Un triangle qui contient deux sommets de $t_0$ et un point de $\widetilde E_\alpha$ demanderait que ce point soit dans deux $\widetilde E$ ; un triangle formé de $t_0(\alpha)$ et de deux points est vertical, puisque ces points sont dans $\widetilde E_\alpha$ ; un triangle formé de trois points est supérieur par ce qui précède. Pour $t_0$, tout point de $\widetilde E_\alpha$ est lié à $t_0(\alpha)$. Pour un triangle vertical, un sommet de $t_0$ autre que $t_0(\alpha)$ est lié à $t_0(\alpha)$, ainsi qu'un point de $\widetilde E_\alpha$ ; un point $w \in \widetilde E_\beta$, $\beta \neq \alpha$, est lié à $s$ ou à $\sigma_\alpha s$ par $\beta_{\widetilde\Gamma}$. Pour un triangle supérieur $\tau$, un sommet $t_0(\delta)$ est lié à $\tau_\delta$. Soit $w \in \widetilde E_\delta$. Si $w = \sigma_\delta \tau_\delta$, il est lié à $\tau_\delta$. Sinon, notons $\beta$, $\gamma$ les deux autres indices, et supposons $w$ lié ni à $\tau_\beta$ ni à $\tau_\gamma$. Par $\beta_{\widetilde\Gamma}$, $\sigma_\delta w$ est lié à $\tau_\beta$ par un $\rho_1$ et à $\tau_\gamma$ par un $\rho_2$. La condition~(Ka) pour les indices $(\beta, \gamma, \delta)$ et les triplets $\tau$, $\rho_1$, $\rho_2$ donne $\tau = \rho_1$, d'où $\tau_\delta = \sigma_\delta w$ et $w = \sigma_\delta \tau_\delta$, contre l'hypothèse. C'est l'argument de la proposition~6.

(3) Le sens réciproque est~(2). Supposons l'axiome~1, et soient $\tau$, $\rho_1$, $\rho_2$ comme dans~(Ka). Les points $\tau_\gamma$ et $(\rho_1)_\gamma$ sont liés à $\tau_\alpha$ (par $\tau$ et par $\rho_1$) et à $\tau_\beta$ (par $\tau$ et par $\rho_2$). L'axiome~1 pour l'arête $\{\tau_\alpha, \tau_\beta\}$ donne $\tau_\gamma = (\rho_1)_\gamma$, et~(*) pour les indices $\alpha$, $\gamma$ donne $\tau = \rho_1$.

(4) Si $\tau$ et $\rho$ ont mêmes coordonnées d'indices $\alpha$ et $\beta$, (Ka) pour les indices $(\alpha, \gamma, \beta)$ et les triplets $\tau$, $\rho$, $\tau$ donne $\tau = \rho$. (Ka) entraîne (Ka$'$) : pour $(s_\alpha)$ et $(t_\alpha)$ comme dans (Ka$'$), (Ka) appliquée à $t_c$, $t_b$, $t_a$ donne $t_c = t_b$, et $(s_\alpha)$ a les coordonnées de $t_c$. Inversement, sous~(*) et (Ka$'$), soient $\tau$, $\rho_1$, $\rho_2$ comme dans (Ka). La famille $s$ égale à $\tau$ hors de $\gamma$ et à $(\rho_1)_\gamma$ en $\gamma$, avec $t_\gamma = \tau$, $t_\beta = \rho_1$, $t_\alpha = \rho_2$, vérifie les hypothèses de (Ka$'$) ; donc $s \in \widetilde\Gamma$, puis $s = \tau$ par~(*), d'où $\tau_\gamma = (\rho_1)_\gamma$ et $\tau = \rho_1$ par~(*).
\end{proof}

\begin{proof}[Démonstration des problèmes I et II]
\emph{(*).} Si $\psi_\alpha(x) = \psi_\alpha(y)$ et $\psi_\beta(x) = \psi_\beta(y)$, alors $\varphi_\alpha \pi(x) = p_\alpha \psi_\alpha(x) = \varphi_\alpha \pi(y)$, et de même pour $\beta$ ; $\beta_\Gamma$ donne $\pi(x) = \pi(y)$, et l'injectivité de $(\pi, \psi_\alpha)$ donne $x = y$.

\emph{$\beta_{\widetilde\Gamma}$.} Soient $s \in \widetilde E_\alpha$ et $u \in \widetilde E_\beta$. Deux éléments $x$, $y$ de $\widetilde\Gamma$ avec $\psi_\beta(x) = \psi_\beta(y) = u$ et $p_\alpha\psi_\alpha(x) = p_\alpha\psi_\alpha(y) = p_\alpha(s)$ ont la même image dans $E_\alpha \times E_\beta$, donc la même image dans $\Gamma$ par $\beta_\Gamma$, et sont égaux par l'injectivité de $(\pi, \psi_\beta)$. Si $s$ et $\sigma_\alpha s$ étaient tous deux liés à $u$, par $x$ et par $y$, on aurait donc $x = y$ et $s = \sigma_\alpha s$. Pour l'existence, soit $g \in \Gamma$ d'image $(p_\alpha(s), p_\beta(u))$, et $x$ au-dessus de $g$ avec $\psi_\beta(x) = u$ ; alors $p_\alpha \psi_\alpha(x) = \varphi_\alpha(g) = p_\alpha(s)$, donc $\psi_\alpha(x) \in \{s, \sigma_\alpha s\}$.

La suite résulte de la réciproque de la Scholie. Pour un graphe, les données de l'énoncé sont $\Gamma$, les $E_\alpha$, les classes $\widetilde E_\alpha \to E_\alpha$, $\widetilde\Gamma$, $x \mapsto \bar x$ et $x \mapsto x_\alpha$ ; les hypothèses sont~(1) et~(2) de l'énoncé des pages~99, 101 et~102.
\end{proof}

\begin{proof}[Démonstration de la nécessité de (Ka)]
Les conditions~(*) et $\beta_{\widetilde\Gamma}$ portent sur un nombre fini de cas et sont vérifiées par énumération. Les triplets $\tau = ((0,0), (0,0), (0,0))$, $\rho_1 = ((0,0), (1,0), (1,0))$ et $\rho_2 = ((1,0), (0,0), (1,0))$ de $\widetilde\Gamma$ vérifient $\tau_a = (\rho_1)_a$, $\tau_b = (\rho_2)_b$ et $(\rho_1)_c = (\rho_2)_c$, et $\tau \neq \rho_1$. La condition~(Ka) est donc fausse, et l'axiome~1 aussi par~(3) de la Scholie.
\end{proof}

\begin{proof}[Démonstration de la page 116]
Si les $\varphi_a$ préservent la relation, on l'applique à $(1, 1, 1)$ et à $a = g^{-1}$ : il vient $g \cdot g = 1$. Inversement, si $g^2 = 1$ pour tout $g$, alors $g^{-1} = g$, et $gk = (gk)^{-1} = k^{-1}g^{-1} = kg$ : le groupe est commutatif. Pour $xyz = 1$, on a $x \cdot a^{-1}z^{-1} \cdot a^{-1}y^{-1} = x \cdot az \cdot ay = a^2 \cdot xyz = 1$.
\end{proof}

\begin{remarque}
La direction directe n'emploie l'axiome~2 que pour $t_0$ et pour les triangles verticaux. Elle n'emploie pas l'axiome~3 de la page~100 ; celui-ci ne sert qu'aux dénombrements. Les cas exclus par l'axiome~3, un triangle seul ou une étoile de triangles en un sommet (figure~\ref{fig:74-donnees}, à droite), ont $\widetilde\Gamma = \varnothing$, et leur $\Gamma$ vide vérifie $\beta_\Gamma$ puisque deux des $E_\alpha$ au moins sont vides. La page~101, qui demande $\widetilde\Gamma \neq \varnothing$, les écarte.
\end{remarque}

\begin{remarque}
Le contre-exemple de la nécessité de (Ka) vérifie~(*), (**) et $\beta_{\widetilde\Gamma}$, et son graphe ne vérifie pas l'axiome~1. L'énoncé de la page~97, qui tire l'axiome~1 de~(*) seule, demande donc la condition de la marge, que l'accolade rattache à~(*) et~(**). Sous~(*), l'axiome~1 du graphe des données équivaut à (Ka), et cette équivalence permet de restituer la condition. La conclusion de la marge est illisible : les formes (Ka) et (Ka$'$) sont les deux lectures, équivalentes sous~(*), qui rendent la Scholie juste. La condition~(*) n'est pas utilisée pour la réciproque ; elle découle de~(Ka). Les points~3 et~4 de l'énoncé encadré sont de l'édition.
\end{remarque}

\begin{remarque}
Pour l'axiome~2 aux triangles supérieurs, la page~100 (proposition~6) invoque la proposition~2, qui vient de l'axiome~1 dans un graphe donné. Dans la réciproque, la démonstration utilise (Ka) à cet endroit.
\end{remarque}

\begin{remarque}
L'énoncé de la page~116 suppose dès le départ que le carré latin est la table d'un groupe. La lecture écrit qu'il explique pourquoi le carré latin du problème~I \q{doit être la table d'un $\mathbb F_2$-espace vectoriel}. L'énoncé démontré ici est plus étroit : si $\Gamma$ est la table de $xyz = 1$ dans un groupe et si les $\varphi_a$ la préservent, le groupe est un $2$-groupe abélien élémentaire. La page applique la relation à $y = z = 1$ ; la démonstration prend $x = y = z = 1$ ; les deux choix reviennent au même puisque $x$ est déterminé par $y$ et $z$.
\end{remarque}

\begin{remarque}
Le groupe des autotopies de la table de Klein est d'ordre~$96$. Soit $V = (\mathbb Z/2)^2$. Trois permutations $f$, $g$, $h$ de $V$ vérifient $f(x) + g(y) = h(x + y)$ pour tous $x$, $y$ si et seulement s'il existe un automorphisme $\varphi$ de $V$ et $c_f, c_g \in V$ tels que $f = \varphi + c_f$, $g = \varphi + c_g$ et $h = \varphi + c_f + c_g$. En effet, $y = 0$ et $x = 0$ donnent $h(z) = f(z) + g(0) = f(0) + g(z)$ : les normalisées $f + f(0)$, $g + g(0)$ et $h + f(0) + g(0)$ coïncident, et l'égalité de départ dit que cette application commune est additive. L'énoncé vaut pour tout groupe commutatif, avec $f - f(0)$. Comme $V$ a six automorphismes, les autotopies sont au nombre de $6 \cdot 4 \cdot 4 = 96$ ; une énumération des $24^3$ triplets de permutations le confirme. Ce nombre redonne l'ordre $1152 = 32 \cdot 36$ que la cote~69 trouve pour le stabilisateur d'un triangle dans le graphe des vingt-sept droites : $96$ autotopies, deux relèvements chacune et les $6$ permutations du triangle donnent $1152 = |W(F_4)|$. Cette décomposition et le nom $W(F_4)$ sont de l'édition ; le relèvement n'est pas formalisé.
\end{remarque}

\rubrique{Non démontré ici} La classification des graphes vérifiant les axiomes~1 à~3 et leur identification aux quadrangles généralisés d'ordre $(2, c)$, la description des carrés latins du problème~I et la classification des revêtements doubles du problème~II, leur lien avec les extensions centrales des pages~32 à~39, l'affirmation de la lecture que le carré latin est en général la table d'un $\mathbb F_2$-espace vectoriel, et les nombres de la page~104 pour $|S|$, $|A|$ et $|T|$. L'identification des $\widetilde E_\alpha$ du graphe des données aux ensembles de départ, qui achèverait l'équivalence dans le sens réciproque, n'est démontrée que pour les triangles supérieurs. La fin de la marge (Ka) reste à lire sur le fac-similé.
\section[Cote 76 : l'ordre des sommets ; drapeaux de type H, le lemme de surjectivité]{Cote 76 : l'ordre des sommets ; drapeaux de type $H$, le lemme de surjectivité\protect\verifie{Combinatorics/Folder76}}\label{sec:76}

\rubrique{Le feuillet} La cote 76, \emph{n-cartes cellulaires : notes manuscrites (s.d.)}, soixante-deux pages que l'inventaire date \q{[vers 1977]}, cherche une description combinatoire des complexes cellulaires et des cartes de dimension~$n$. Les pages~20 à~24 relient les ensembles semi-simpliciaux aux ensembles ordonnés munis d'un ordre sur les sommets ; la relation lue sur les arêtes, $x \prec y$, doit être transitive. La page~26 donne un second exemple (\q{Ex 2}) : un groupe $G$, des éléments $\sigma_0, \ldots, \sigma_n$ tels que $\sigma_i$ et $\sigma_j$ commutent pour $j \geq i + 2$, le sous-groupe $N_H$ engendré par les $\sigma_i$, $i \notin H$, un $G$-ensemble $X$ et ses \q{drapeaux de type $H$}, $D(H) = X/N_H$ (\lot{76}{2}{26}). La page~27 pose $x_i \prec y_j$ si $i < j$ et si $x_i$, $y_j$ ont un majorant commun, ramène la transitivité à la surjectivité de $D(\{i, j, k\}) \to D(\{i, j\}) \times_{D(\{j\})} D(\{j, k\})$ et énonce un lemme plus général, sous l'hypothèse \q{$H \cap H'$ \ldots{} segment final de l'ens tot.\ ordonné $H$, un segment initial de l'ens tot ordonné $H'$} (\lot{76}{2}{27}). La page~28 le démontre par la décomposition $G_{K \cup K'} \subset G_{K_0} \cdot G_{K'_0}$, et une note oblique dans la marge gauche dit n'avoir utilisé que \q{a) le dernier él.\ de $H$ est dans $H'$ ; b) $H \cap H'$ est un segment initial de $H'$} (\lot{76}{2}{28}).

\rubrique{Conventions} On note $\Delta_n = \{0, \ldots, n\}$, $G_K$ le sous-groupe de $G$ engendré par les $\sigma_i$, $i \in K$, pour $K \subset \Delta_n$, et $N_H = G_{\Delta_n \smallsetminus H}$. Pour $H \subset H'$, on a $N_{H'} \subset N_H$, d'où la restriction $D(H') \to D(H)$, $N_{H'}x \mapsto N_Hx$ ; elle est transitive. Aucune autre hypothèse n'est faite sur les $\sigma_i$ : ce ne sont pas nécessairement des involutions.

\rubrique{Énoncés}
\begin{lemme}\label{lem:76-produit}
Soient $K, K' \subset \Delta_n$ et $i \in \Delta_n \smallsetminus (K \cup K')$ tels que tout $j \in K \cup K'$ avec $j < i$ soit dans $K'$ et tout $j \in K \cup K'$ avec $j > i$ soit dans $K$. Alors tout élément de $G_{K \cup K'}$ s'écrit $k'k$ avec $k' \in G_{K'}$ et $k \in G_K$.
\end{lemme}

\begin{proof}
Soient $A = G_{K'_0}$ et $B = G_{K_0}$, où $K'_0 = \{j \in K \cup K' : j < i\}$ et $K_0 = \{j \in K \cup K' : j > i\}$. Par hypothèse $A \subset G_{K'}$ et $B \subset G_K$. Un indice de $K'_0$ et un indice de $K_0$ diffèrent d'au moins~$2$, donc leurs générateurs commutent ; tout générateur de $B$ est alors dans le centralisateur de $A$, puis $B$ tout entier, et tout élément de $A$ commute à tout élément de $B$. L'ensemble $AB$ contient donc $1$, les générateurs $\sigma_j$, $j \in K \cup K'$ (qui sont dans $K'_0$ ou $K_0$ puisque $i \notin K \cup K'$), et il est stable par produit, $(ab)(a'b') = (aa')(bb')$, et par inverse, $(ab)^{-1} = a^{-1}b^{-1}$. Il contient le sous-groupe $G_{K \cup K'}$ qu'ils engendrent.
\end{proof}

\noindent\emph{L'idée.} Deux drapeaux de même restriction à $H \cap H'$ diffèrent d'un élément $g$ de $N_{H \cap H'}$. Le lemme précédent écrit $g^{-1}$ comme produit d'un élément de $N_{H'}$ et d'un élément de $N_H$, parce que les générateurs d'indice inférieur au plus grand élément de $H$ commutent à ceux d'indice supérieur. Chaque facteur agit sans changer l'un des deux drapeaux, et le point intermédiaire donne le drapeau cherché.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 27 et 28, lemme\piste{76-flag-presheaf-gset-lemma}]\label{thm:76-lemme}
Soient $G$ un groupe, $\sigma_0, \ldots, \sigma_n \in G$ tels que $\sigma_i$ et $\sigma_j$ commutent pour $j \geq i + 2$, et $X$ un $G$-ensemble. Soient $H, H' \subset \Delta_n$ tels que le plus grand élément de $H$ soit dans $H'$ et que $H \cap H'$ soit un segment initial de $H'$. Alors l'application
\[ D(H \cup H') \longrightarrow D(H) \times_{D(H \cap H')} D(H') \]
est surjective : deux drapeaux de types $H$ et $H'$ de même restriction à $H \cap H'$ sont les restrictions d'un même drapeau de type $H \cup H'$.
\end{theoreme}
\end{encadre}

\begin{proof}
Soient $a = N_Hx$ et $b = N_{H'}y$ de même image dans $D(H \cap H')$ : il existe $g \in N_{H \cap H'}$ avec $gy = x$. Posons $K = \Delta_n \smallsetminus H$ et $K' = \Delta_n \smallsetminus H'$, de sorte que $N_{H \cap H'} = G_{K \cup K'}$, et soit $i$ le plus grand élément de $H$. Il est dans $H \cap H'$, donc hors de $K \cup K'$. Un $j > i$ n'est pas dans $H$, donc est dans $K$. Un $j < i$ de $K \cup K'$ n'est pas dans $H'$ : sinon, $j \leq i$ avec $i \in H \cap H'$ et le segment initial le mettraient dans $H$, donc dans $H \cap H'$, ce qui contredit $j \in K \cup K'$. Le lemme~\ref{lem:76-produit} écrit $g^{-1} = k'k$ avec $k' \in N_{H'}$ et $k \in N_H$. Le drapeau $c$, classe de $kx$ dans $D(H \cup H')$, a pour image $N_Hkx = N_Hx = a$ dans $D(H)$, et, puisque $y = g^{-1}x = k'(kx)$, pour image $N_{H'}kx = N_{H'}y = b$ dans $D(H')$.
\end{proof}

\begin{corollaire}[page 27]\label{cor:76-transitif}
Pour $x \in D(\{i\})$ et $y \in D(\{j\})$, posons $x \prec y$ si $i < j$ et si $x$ et $y$ sont les restrictions d'un même drapeau d'un type $H \supset \{i, j\}$. Cette relation est transitive, pour tout $G$-ensemble $X$. Un majorant commun peut toujours être pris dans $D(\{i, j\})$, les sommets $i < j$ d'un même drapeau vérifient $\prec$, et $x \prec y$ n'a jamais lieu pour $x$ et $y$ de même type.
\end{corollaire}

\begin{proof}
La restriction d'un majorant de type $H$ à $\{i, j\}$ est un majorant de type $\{i, j\}$. Soient $i < j < k$, $x \prec y$ par $u \in D(\{i, j\})$ et $y \prec w$ par $v \in D(\{j, k\})$. On a $\{i, j\} \cap \{j, k\} = \{j\}$, qui est le plus grand élément de $\{i, j\}$ et un segment initial de $\{j, k\}$. Les restrictions de $u$ et $v$ à $\{j\}$ valent $y$, et le théorème~\ref{thm:76-lemme} donne $c \in D(\{i, j, k\})$ qui restreint à $u$ et à $v$, donc à $x$ et à $w$ : sa restriction à $\{i, k\}$ est un majorant commun de $x$ et $w$, et $i < k$.
\end{proof}

\begin{remarque}
Le lemme tient tel que la lecture l'énonce, sous les deux hypothèses de la note marginale, plus faibles que celles de l'énoncé de la page~27 : la non-vacuité de $H \cap H'$ découle de a), et le segment final de $H$ ne sert pas. La démonstration est celle de la page~28 ; la page écrit $G_{K \cup K'} = G_K \cdot G_{K'}$, le fichier en démontre l'inclusion sous la forme $G_{K'} \cdot G_K$, la seule dont la démonstration se sert. Comme la lecture le dit, le groupe, l'ensemble $X$ et l'action sont quelconques : la page n'utilise que la commutation des $\sigma_i$ éloignés. Le fichier formalise l'ordre des sommets sur $D_0 = \coprod_i D(\{i\})$, sa transitivité, et l'ensemble semi-simplicial qui en résulte (corollaire~\ref{cor:76-ss} ci-dessous). La piste demande si cette surjectivité, pour des $G$-ensembles quelconques, figure dans la théorie des géométries de classes de Tits ou des systèmes de chambres.
\end{remarque}

\begin{corollaire}[page 27, \q{ainsi}]\label{cor:76-ss}
Soit $D_m = \coprod_{\operatorname{card} H = m+1} D(H)$, et, pour $u \colon \Delta_k \to \Delta_m$ strictement croissante et $d \in D(H)$, $H = \{h_0 < \cdots < h_m\}$, soit $u^*d$ la restriction de $d$ au type $\{h_{u(0)} < \cdots < h_{u(k)}\}$. C'est un ensemble semi-simplicial satisfaisant (1). Son ensemble ordonné de simplexes est $D_* = \coprod_H D(H)$, avec $d \leq d'$ si et seulement si $H \subset H'$ et $d$ est la restriction de $d'$ ; il satisfait (a). Sa relation d'arête sur $D_0$ est la relation $\prec$ du corollaire~\ref{cor:76-transitif} ; elle est donc transitive, et les ordres des simplexes sont tous induits par un même ordre sur $D_0$ satisfaisant (b) et (c). Cela vaut pour tout $G$-ensemble $X$.
\end{corollaire}

\begin{proof}[Esquisse]
Les identités semi-simpliciales viennent de la transitivité des restrictions et de ce que la face de type $u(\Delta_k) \subset H$ d'une face de type $v(\Delta_m)$ est celle de type $(v \circ u)(\Delta_k)$, l'énumération croissante d'une partie étant unique. Deux faces $u^*d = v^*d$ ont même type, donc $u = v$ : c'est (1). Si $H \subset H'$, l'application croissante $u$ qui envoie le $i$-ième élément de $H$ sur son rang dans $H'$ donne pour $u^*d'$ la restriction de $d'$ à $H$, d'où la description de l'ordre ; (a) vient alors de (1) par le théorème des pages~22 à~24 ci-dessous. Une arête de type $\{i < j\}$ a pour sommets ses restrictions à $\{i\}$ et $\{j\}$, ce qui identifie la relation d'arête à $\prec$ ; le corollaire~\ref{cor:76-transitif} donne la transitivité et le théorème des pages~22 à~24 l'ordre sur $D_0$.
\end{proof}

\paragraph{L'ordre des sommets (pages 20 à 24).} Un ensemble semi-simplicial $D$ satisfait (1) si les faces d'un simplexe sont deux à deux distinctes ; $D_* = \coprod D_m$, ordonné par \q{est face de}, satisfait alors (a). Sur $D_0$, $x \prec y$ s'il existe une arête de $x$ à $y$ ; (2 bis) demande que deux arêtes composables bordent un $2$-simplexe. La proposition des pages~23 et~24 met en correspondance les ensembles semi-simpliciaux satisfaisant (1) et \q{(2)}, chiffre incertain que la lecture lit comme la transitivité (2°), et les ensembles ordonnés satisfaisant (a) munis d'un ordre sur $D_0$ satisfaisant (b) et (c) (\lot{76}{2}{22}, \lot{76}{2}{24}).

\noindent\emph{L'idée.} Chaque simplexe ordonne ses sommets, et deux sommets d'un même simplexe sont joints par une arête qui lit cet ordre. Un ordre sur $D_0$ qui induit tous ces ordres ne peut donc être que la relation d'arête $\prec$, et il existe dès que $\prec$ est transitive. Le bord d'un triangle montre que la transitivité n'oblige pas deux arêtes composables à border un $2$-simplexe.

\begin{encadre}
\begin{theoreme}[D'après les pages 22 à 24, avec (2°)\piste{76-semisimplicial-vertex-order}]
Soit $D$ un ensemble semi-simplicial satisfaisant (1). Alors $D_*$ satisfait (a), les ordres de ses simplexes sont compatibles, et leur relation d'arête est $\prec$ ; la relation $\prec$ est transitive si et seulement si ces ordres sont tous induits par un même ordre sur $D_0$ satisfaisant (b) et (c), et cet ordre est alors $\prec$. Sur tout ensemble ordonné satisfaisant (a), les ordres sur $D_0$ satisfaisant (b) et (c) correspondent bijectivement, par restriction et par la relation d'arête, aux familles d'ordres totaux compatibles sur les simplexes dont la relation d'arête est transitive. Enfin (2 bis) entraîne (2°), et le bord d'un triangle satisfait (1) et (2°) sans satisfaire (2 bis).
\end{theoreme}
\end{encadre}

La figure~\ref{fig:76-ordres} donne trois cas, une flèche de $x$ vers $y$ figurant une arête de $x$ à $y$, donc $x \prec y$. Dans le premier, deux triangles pleins partagent une arête, et les ordres de leurs sommets sont induits par $v_0 < v_1 < v_2 < v_3$. Dans le deuxième, trois arêtes tournent : (1) tient, mais $v_0 \prec v_1 \prec v_2$ sans $v_0 \prec v_2$, et aucun ordre sur $D_0$ n'induit les ordres des arêtes. Le troisième est le bord d'un triangle orienté sans cycle.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=stealth, every node/.style={font=\small}]
\tikzset{ar/.style={->, shorten >=3pt, shorten <=3pt}}
\begin{scope}
\coordinate (v0) at (0,0); \coordinate (v1) at (1.8,0); \coordinate (v2) at (0.9,1.55); \coordinate (v3) at (2.7,1.55);
\fill[black!12] (v0)--(v1)--(v2)--cycle; \fill[black!22] (v1)--(v3)--(v2)--cycle;
\foreach \a/\b in {0/1,0/2,1/2,1/3,2/3} \draw[ar] (v\a)--(v\b);
\foreach \k in {0,...,3} \fill (v\k) circle (1.5pt);
\node[below left] at (v0) {$v_0$}; \node[below right] at (v1) {$v_1$}; \node[above left] at (v2) {$v_2$}; \node[above right] at (v3) {$v_3$};
\node at (1.35,-0.85) {(1) et (2 bis)};
\end{scope}
\begin{scope}[xshift=4.6cm]
\coordinate (v0) at (0,0); \coordinate (v1) at (1.8,0); \coordinate (v2) at (0.9,1.55);
\draw[ar] (v0)--(v1); \draw[ar] (v1)--(v2); \draw[ar] (v2)--(v0);
\foreach \k in {0,...,2} \fill (v\k) circle (1.5pt);
\node[below left] at (v0) {$v_0$}; \node[below right] at (v1) {$v_1$}; \node[above] at (v2) {$v_2$};
\node at (0.9,-0.85) {(1), sans (2°)};
\end{scope}
\begin{scope}[xshift=8.3cm]
\coordinate (v0) at (0,0); \coordinate (v1) at (1.8,0); \coordinate (v2) at (0.9,1.55);
\draw[ar] (v0)--(v1); \draw[ar] (v1)--(v2); \draw[ar] (v0)--(v2);
\foreach \k in {0,...,2} \fill (v\k) circle (1.5pt);
\node[below left] at (v0) {$v_0$}; \node[below right] at (v1) {$v_1$}; \node[above] at (v2) {$v_2$};
\node at (0.9,-0.85) {(1) et (2°), sans (2 bis)};
\end{scope}
\end{tikzpicture}
\caption{L'ordre des sommets. À gauche, deux $2$-simplexes (en gris) d'arête commune $v_1v_2$ : la relation d'arête est l'ordre $v_0 < v_1 < v_2 < v_3$, qui induit celui de chaque simplexe. Au milieu, trois arêtes en cycle, sans $2$-simplexe : $\prec$ n'est pas transitive. À droite, le bord du triangle : $\prec$ est l'ordre $v_0 < v_1 < v_2$, mais les arêtes composables $v_0v_1$ et $v_1v_2$ ne bordent aucun $2$-simplexe.}
\label{fig:76-ordres}
\end{figure}

{\sloppy \noindent L'énoncé tient avec (2°), comme la lecture le lit : voir \texttt{trans\_iff\_vertexOrder}, \texttt{vertexOrder\_unique}, \texttt{vertexOrderEquiv}, \texttt{isFlagGeom}, \texttt{trans\_of\_hornFill} et \texttt{triangleBoundary\_not\_hornFill} dans \href{\leanblob/Combinatorics/Folder76.lean}{\texttt{Folder76.\allowbreak{}lean}}. Du côté des ensembles ordonnés, la correspondance n'utilise de (a) que l'existence, sous un simplexe, de l'arête qui joint deux de ses sommets. Le retour des ordres compatibles à l'ensemble semi-simplicial (pages~17 et~18) n'est pas refait ici : c'est le cas $M = \Delta_{\mathrm{inj}}$ de l'équivalence de la cote~104 (§\,\ref{sec:104}).\par}

La condition (a) pour $D_* = \coprod_H D(H)$ et l'ensemble semi-simplicial qu'elle définit, avec $D_m = \coprod_{\operatorname{card} H = m+1} X/N_H$, sont démontrés (corollaire~\ref{cor:76-ss}) : voir \texttt{flagSS}, \texttt{flagSS\_le\_iff}, \texttt{flagSS\_isFlagGeom}, \texttt{flagSS\_prec\_iff}, \texttt{flagSS\_prec\_trans} et \texttt{flagSS\_vertexOrder}.

\rubrique{Non démontré ici} Le programme de la page~29.
\section[Cote 77 : le discriminant universel modulo 2 et modulo 4, la sphère, la symétrie canonique]{Cote 77 : le discriminant universel modulo $2$ et modulo $4$, la sphère, la symétrie canonique\protect\verifie{RingTheory/Folder77}}\label{sec:77}

\rubrique{Le feuillet} La cote 77, \emph{Quadriques affines, extensions quadratiques : notes manuscrites (s.d.)}, compte cent cinquante-sept pages, que l'inventaire place après 1977. La partie IV, dont la couverture de la page~64 porte \q{discriminant des formes quadratiques}, prend la forme quadratique universelle $\sum_i Y_i x_i^2 + \sum_{i<j} Y_{ij} x_i x_j$ sur l'anneau $\mathbf Z[Y]$ et le déterminant $\Delta$ de sa forme polaire, matrice qui porte $2Y_i$ sur la diagonale et $Y_{ij}$ ailleurs. Les pages~65 à~67 développent $\Delta$ en une somme sur des graphes : sommets isolés pour les points fixes, arêtes doubles pour les transpositions, polygones pour les autres cycles. La page~68 réduit cette somme modulo~$2$ : il n'y reste que les involutions sans point fixe, et la page conclut \q{On retrouve que $\Delta \bmod 2 = 0$ si $\operatorname{card} I$ est impair} (\lot{77}{4}{68} ; \q{On retrouve}, lu \q{On voit donc} auparavant, selon la révision du 14 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur). En rang pair $m = 2n$, elle pose $B$, somme sur les couplages parfaits de $I$ des produits des $Y_{ij}$, cherche $\varepsilon = \pm 1$ tel que $B^2 - \varepsilon\Delta \equiv 0 \pmod 4$, et \q{prévoit} $\varepsilon = (-1)^n$. Les pages~69 et~71 comparent $B^2$ et $\Delta$ modulo~$4$ par les paires de couplages, avec une fausse alarme corrigée deux lignes plus bas (page~71 : \q{$\equiv 2 \sum M_\gamma$} à l'encre brune, \q{$\not\equiv 0$ (4) !} à l'encre bleue de la page, selon la révision du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur). La page~87, barrée, contrôle les coefficients du développement en rang~$4$ (\lot{77}{5}{87}), et la page~127 prend le discriminant divisé $\delta' = \delta/2$ du rang impair comme critère de régularité (\lot{77}{7}{127}). La partie V, aux pages~117 à~125, étudie les quadriques affines \q{birégulières}, lisses et lisses à l'infini : elle les ramène à un triplet $(T, q, a)$ avec $q(a) = 1$, pose $\pi = \varphi(a, \cdot)$ et, page~123, définit la symétrie canonique $\sigma = \mathrm{id} - \pi \otimes a$ ; une note en marge affirme qu'elle est la seule réflexion qui fixe l'hyperplan à l'infini et laisse la quadrique invariante (\lot{77}{7}{123}). Le feuillet découpé de la page~124 traite l'exemple $T = M_2$, $q = \det$, $a = 1$.

\rubrique{Conventions} Pour $n \geq 0$, les indéterminées sont indexées par les parties $J \subset \{1, \dots, n\}$ de cardinal $1$ ou $2$, notées $Y_i$ et $Y_{ij}$ ; on note $\mathbf Z[Y]$ l'anneau de polynômes correspondant. La matrice polaire universelle $P_n$ a pour coefficients $2Y_i$ en $(i, i)$ et $Y_{ij}$ en $(i, j)$ et $(j, i)$ pour $i \neq j$. Sur un anneau commutatif $R$, une famille $y = (y_i, y_{ij})$ d'éléments de $R$ définit la forme $\sum y_i x_i^2 + \sum_{i<j} y_{ij} x_i x_j$, de matrice polaire $P(y)$, image de $P_n$ par le morphisme $Y \mapsto y$.

\rubrique{Énoncés}
\begin{enonce}[Page 68, rang impair\pisteresolue{77-odd-rank-half-discriminant}]
Si $n$ est impair, $\det P_n$ est divisible par $2$ dans $\mathbf Z[Y]$. Le quotient $\delta'_n = \det P_n / 2$ est l'unique polynôme tel que $\det P_n = 2\delta'_n$, et pour tout anneau commutatif $R$ et toute famille $y$ d'éléments de $R$, $\det P(y) = 2\,\delta'_n(y)$.
\end{enonce}

\begin{proof}
Soit $K_n$ la matrice de $\mathbf Z[Y]$ qui porte $Y_{ij}$ en $(i, j)$ pour $i < j$, $-Y_{ij}$ en $(i, j)$ pour $i > j$ et $0$ sur la diagonale. Elle est antisymétrique : ${}^tK_n = -K_n$. On a donc $\det K_n = \det {}^tK_n = \det(-K_n) = (-1)^n \det K_n = -\det K_n$, d'où $2 \det K_n = 0$ ; comme $\mathbf Z[Y]$ est intègre de caractéristique nulle, $\det K_n = 0$.

Soit $\rho : \mathbf Z[Y] \to \mathbf F_2[Y]$ la réduction des coefficients modulo~$2$. Les matrices $P_n$ et $K_n$ ont même image par $\rho$ : sur la diagonale, $\rho(2Y_i) = 0$ ; au-dessus, les coefficients sont égaux ; au-dessous, $\rho(-Y_{ij}) = \rho(Y_{ij})$ en caractéristique~$2$. Le déterminant commutant aux morphismes d'anneaux, $\rho(\det P_n) = \det \rho(P_n) = \det \rho(K_n) = \rho(\det K_n) = 0$. Le noyau de $\rho$ est formé des polynômes dont tous les coefficients sont pairs, c'est-à-dire de l'idéal engendré par~$2$ ; donc $2$ divise $\det P_n$.

L'unicité du quotient vient de ce que $2$ n'est pas diviseur de zéro dans $\mathbf Z[Y]$. Pour $R$ et $y$ donnés, le morphisme $Y \mapsto y$ envoie $P_n$ sur $P(y)$ et commute au déterminant ; il envoie $2\delta'_n$ sur $2\,\delta'_n(y)$.
\end{proof}

\begin{remarque}
Le discriminant divisé du rang impair figure chez Conrad (2014, proposition~C.1.4) \cite{conrad2014}, qui le présente comme découvert indépendamment par M.~Kneser et par Grothendieck. L'énoncé tient pour tout $n$ impair. La démonstration ne suit pas le développement en graphes de la page : elle remplace, modulo~$2$, la matrice symétrique par la matrice antisymétrique $K_n$, dont le déterminant est nul sur $\mathbf Z[Y]$ en taille impaire. Sur $\mathbf F_2[Y]$, l'argument $\det = -\det$ ne donne rien : il faut donc relever $\rho(P_n)$ en une matrice antisymétrique sur $\mathbf Z[Y]$. La seconde partie de la piste, \q{$q$ est régulière si et seulement si $\delta'(q)$ est inversible}, est la définition de la régularité que la lecture adopte (page~127). Les équivalences de la page~127 avec la lissité de $V(q)$ et l'isomorphie locale à la forme standard ne sont pas formalisées.
\end{remarque}

\begin{enonce}[Pages 68 à 71 et 87, rangs $2$ et $4$\piste{77-universal-even-rank-discriminant-mod-4}]
Soit $R$ un anneau commutatif.
\begin{enumerate}
\item (Rang $2$, $n = 1$.) Pour $a_1, a_2, b_{12} \in R$, $-\det\begin{pmatrix} 2a_1 & b_{12} \\ b_{12} & 2a_2\end{pmatrix} = B^2 - 4C$ avec $B = b_{12}$ et $C = a_1a_2$.
\item (Rang $4$, $n = 2$.) Soit $P$ la matrice polaire de la forme $\sum_{i \leq 4} a_i x_i^2 + \sum_{i<j} b_{ij} x_i x_j$ et $B = b_{12}b_{34} + b_{13}b_{24} + b_{14}b_{23}$, somme sur les trois couplages parfaits de $\{1, 2, 3, 4\}$. Alors $\det P = B^2 - 4C$ avec
\begin{multline*}
C = -4a_1a_2a_3a_4 + a_1a_2b_{34}^2 + a_1a_3b_{24}^2 + a_1a_4b_{23}^2 + a_2a_3b_{14}^2 + a_2a_4b_{13}^2 + a_3a_4b_{12}^2 \\
- a_1b_{23}b_{24}b_{34} - a_2b_{13}b_{14}b_{34} - a_3b_{12}b_{14}b_{24} - a_4b_{12}b_{13}b_{23} \\
+ b_{12}b_{13}b_{24}b_{34} + b_{12}b_{14}b_{23}b_{34} + b_{13}b_{14}b_{23}b_{24}.
\end{multline*}
\item Le signe $\varepsilon = -(-1)^n$ ne convient dans aucun des deux rangs : sur $\mathbf Z$, pour $a_1 = a_2 = 0$ et $b_{12} = 1$, $B^2 - \det P = 2$ ; pour $b_{12} = b_{34} = 1$ et les autres coefficients nuls, $B^2 + \det P = 2$. Aucun des deux n'est divisible par~$4$.
\end{enumerate}
\end{enonce}

\begin{proof}
En rang~$2$, $\det = 4a_1a_2 - b_{12}^2$. En rang~$4$, on développe $\det P$ selon la première ligne, puis chaque mineur d'ordre~$3$ par la règle de Sarrus. On obtient
\begin{multline*}
\det P = 16a_1a_2a_3a_4 - 4\,(a_1a_2b_{34}^2 + a_1a_3b_{24}^2 + a_1a_4b_{23}^2 + a_2a_3b_{14}^2 + a_2a_4b_{13}^2 + a_3a_4b_{12}^2) \\
+ 4\,(a_1b_{23}b_{24}b_{34} + a_2b_{13}b_{14}b_{34} + a_3b_{12}b_{14}b_{24} + a_4b_{12}b_{13}b_{23}) + b_{12}^2b_{34}^2 + b_{13}^2b_{24}^2 + b_{14}^2b_{23}^2 \\
- 2\,(b_{12}b_{13}b_{24}b_{34} + b_{12}b_{14}b_{23}b_{34} + b_{13}b_{14}b_{23}b_{24}).
\end{multline*}
Ce sont les coefficients de la page~87 : $2^4$ pour les quatre sommets isolés, $-2^2$ pour une arête double et deux sommets isolés, $2^2$ pour un triangle et un sommet isolé, $1$ pour deux arêtes doubles, $-2$ pour un carré. Le carré $B^2$ a pour termes carrés les $b_{12}^2b_{34}^2$, $b_{13}^2b_{24}^2$, $b_{14}^2b_{23}^2$ et pour termes croisés $2\,(b_{12}b_{13}b_{24}b_{34} + b_{12}b_{14}b_{23}b_{34} + b_{13}b_{14}b_{23}b_{24})$ ; la différence $B^2 - \det P$ est donc $4C$, terme à terme. Les deux contre-exemples se calculent sur ces formules : en rang~$2$, $B^2 - \det P = 1 - (-1)$ ; en rang~$4$, $\det P = b_{12}^2b_{34}^2 = 1$ et $B^2 + \det P = 2$.
\end{proof}

\begin{remarque}
L'identité est démontrée sur tout anneau commutatif, donc en particulier sur $\mathbf Z[Y]$, avec un $C$ écrit en entier. Elle confirme en rangs $2$ et $4$ le signe $(-1)^n$ que la page \q{prévoit}, et le choix opposé échoue dans ces deux rangs ; la lecture l'avait déjà contrôlé par machine pour $m = 2, 4, 6$. En rang~$4$, la vérification confirme les coefficients et les nombres de graphes de la page~87. Le rang pair quelconque fait l'objet de l'énoncé suivant, sans expression de $C$.
\end{remarque}

\noindent\emph{L'idée.} Modulo~$2$, la matrice polaire se confond avec la matrice antisymétrique $K$, dont le déterminant est le carré d'un polynôme $r$. En caractéristique~$2$, le déterminant d'une matrice symétrique à diagonale nulle ne garde que les couplages parfaits, de sorte que $r$ se réduit sur $B_{2n}$ et que $r^2 \equiv B_{2n}^2$ modulo~$4$. Le passage de $\det P_{2n}$ à $\det K$ modulo~$4$ se lit sur le terme du premier ordre et coûte le facteur $1 - 2n \equiv (-1)^n$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 68 à 71, rang pair quelconque\piste{77-universal-even-rank-discriminant-mod-4}]
Soient $n \geq 0$ et $B_{2n} = \sum_{M} \prod_{\{i, j\} \in M} Y_{ij}$, la somme portant sur les couplages parfaits $M$ de $\{1, \dots, 2n\}$. Alors $4$ divise $(-1)^n \det P_{2n} - B_{2n}^2$ dans $\mathbf Z[Y]$. Il existe donc $C_{2n} \in \mathbf Z[Y]$ tel que, pour tout anneau commutatif $R$ et toute famille $y$ d'éléments de $R$, $(-1)^n \det P(y) = B_{2n}(y)^2 - 4\,C_{2n}(y)$.
\end{theoreme}
\end{encadre}

\begin{proof}
Soit $U$ la matrice qui porte $Y_i$ en $(i, i)$, $Y_{ij}$ en $(i, j)$ pour $i < j$, et $0$ sous la diagonale. Alors $P_{2n} = U + {}^tU$, et la matrice antisymétrique $K_{2n}$ de l'énoncé du rang impair est $U - {}^tU = P_{2n} - 2\,{}^tU$. On écrit $P$, $K$ et $B$ pour $P_{2n}$, $K_{2n}$ et $B_{2n}$.

\emph{Premier pas : $\det K \equiv (1 - 2n) \det P \pmod 4$.} Soit $f(t) = \det(P - t\,{}^tU) \in \mathbf Z[Y][t]$, que l'on écrit $f(t) = f_0 + f_1 t + t^2 g(t)$. On a $f_0 = f(0) = \det P$ et $\det K = f(2) = \det P + 2f_1 + 4g(2)$ ; il reste à voir que $2f_1 = -2n \det P$. Le déterminant $\det P$ n'est pas nul : pour $Y_i = 1$ et $Y_{ij} = 0$ il vaut $2^{2n}$. La matrice $P$ est donc inversible sur le corps des fractions $L$ de $\mathbf Z[Y]$, et sur $L$, $f(t) = \det P \cdot \det(1 - t\,P^{-1}\,{}^tU)$, dont le coefficient de $t$ est $-\det P \cdot \operatorname{tr}(P^{-1}\,{}^tU)$. Comme $P$ est symétrique, $P^{-1}$ l'est aussi, et $\operatorname{tr}(P^{-1}\,{}^tU) = \operatorname{tr}\bigl({}^t(P^{-1}\,{}^tU)\bigr) = \operatorname{tr}(U P^{-1}) = \operatorname{tr}(P^{-1} U)$. La somme de ces deux traces est $\operatorname{tr}(P^{-1}(U + {}^tU)) = \operatorname{tr}(1) = 2n$. Donc $2f_1 = -2n \det P$ dans $L$, et dans $\mathbf Z[Y]$, qui s'injecte dans $L$.

\emph{Deuxième pas : $\det K$ est un carré dans $\mathbf Z[Y]$.} Sur un corps $k$ de caractéristique différente de~$2$, une matrice antisymétrique $A$ de taille paire a pour déterminant un carré. On raisonne par récurrence sur la taille ; la diagonale de $A$ est nulle. Si la première ligne est nulle, $\det A = 0$. Sinon, soit $c = A_{1j} \neq 0$, avec $j \neq 1$ ; la permutation qui échange $2$ et $j$, appliquée aux lignes et aux colonnes, ne change pas le déterminant et amène $c$ en position $(1, 2)$. On découpe alors $A$ en blocs $\begin{pmatrix} E & F \\ G & D \end{pmatrix}$, avec $E = \begin{pmatrix} 0 & c \\ -c & 0 \end{pmatrix}$ inversible de déterminant $c^2$ ; on a $\det A = c^2 \det S$ avec $S = D - G E^{-1} F$. Comme $G = -{}^tF$, ${}^tD = -D$ et ${}^t(E^{-1}) = -E^{-1}$, la matrice $S$ est antisymétrique, de taille deux de moins. Par récurrence $\det S = s^2$, d'où $\det A = (cs)^2$. Appliqué à l'image de $K$ sur $L$, cela donne $\det K = s^2$ avec $s \in L$. L'élément $s$ est racine du polynôme unitaire $T^2 - \det K$ de $\mathbf Z[Y][T]$ ; l'anneau $\mathbf Z[Y]$ est factoriel, donc intégralement clos, et $s$ est l'image d'un $r \in \mathbf Z[Y]$, avec $\det K = r^2$.

\emph{Troisième pas : réduction modulo~$2$.} Soit $M$ une matrice symétrique à diagonale nulle sur un anneau de caractéristique~$2$. Dans $\det M = \sum_\sigma \varepsilon(\sigma) \prod_i M_{\sigma(i) i}$, les signes valent~$1$, et $\sigma$ et $\sigma^{-1}$ donnent le même produit, par symétrie de $M$. Les termes des $\sigma$ distinctes de $\sigma^{-1}$ s'annulent donc deux à deux ; ceux des involutions qui ont un point fixe sont nuls, car la diagonale est nulle. Il reste les involutions sans point fixe, c'est-à-dire les couplages parfaits, et pour un couplage le produit est le carré du produit des $M_{ij}$ sur ses arêtes. En caractéristique~$2$ une somme de carrés est le carré de la somme, d'où $\det M = \bigl(\sum_{M'} \prod_{\{i, j\} \in M'} M_{ij}\bigr)^2$. La matrice $\rho(K)$ est symétrique, car $-1 = 1$ dans $\mathbf F_2[Y]$, à diagonale nulle, et ses coefficients au-dessus de la diagonale sont les $\rho(Y_{ij})$ ; on obtient $\rho(r)^2 = \rho(\det K) = \rho(B)^2$. En caractéristique~$2$, $\rho(r - B)^2 = \rho(r)^2 - \rho(B)^2 = 0$, et comme $\mathbf F_2[Y]$ est intègre, $\rho(r - B) = 0$. Comme dans l'énoncé du rang impair, $r = B + 2h$ avec $h \in \mathbf Z[Y]$, et $\det K = r^2 = B^2 + 4(Bh + h^2)$.

\emph{Conclusion.} Par récurrence sur $n$, $(-1)^n \equiv 1 - 2n \pmod 4$. Donc $(-1)^n \det P \equiv (1 - 2n) \det P \equiv \det K \equiv B^2 \pmod 4$. Si $(-1)^n \det P - B^2 = 4Q$, on prend $C_{2n} = -Q$ ; le morphisme $Y \mapsto y$ envoie $P_{2n}$ sur $P(y)$ et commute au déterminant.
\end{proof}

\begin{remarque}
L'énoncé tient en tout rang pair, avec le signe $(-1)^n$ que la page \q{prévoit}. La démonstration ne suit pas les pages~69 et~71, qui comparent $B^2$ et $\Delta$ par les paires de couplages : elle passe par la matrice antisymétrique $K = U - {}^tU$. Le signe $(-1)^n$ vient du terme du premier ordre, $\det K \equiv (1 - 2n) \det P \pmod 4$ ; la congruence $\det K \equiv B^2$ vient de ce que $\det K$ est le carré d'un polynôme $r$ qui se réduit sur $B$ modulo~$2$. Ce polynôme $r$ est, au signe près, le pfaffien de $K$, qui manque à mathlib ; il n'est pas construit ici, et son existence découle de la clôture intégrale de $\mathbf Z[Y]$. Le polynôme $C_{2n}$ n'est écrit qu'en rangs $2$ et~$4$.
\end{remarque}

\paragraph{La sphère comme restriction de Weil d'une conique (pages 89 à 98).} Le module spécial quadratique $E$ de rang~$3$ est la partie pure d'une algèbre de quaternions $M$, avec $q(u) = u^2$ ; la loi $[x, y] = xy - yx$ y est le crochet. Pour un $x + \mathbf i y$ isotrope, $q(x) = q(y)$ et $\varphi(x, y) = 0$, la page~95 pose $\tilde f(x + \mathbf i y) = [x, y]/2q(x)$, les pages~94 à~97 démontrent que $\tilde f$ induit un isomorphisme de $U$ sur la quadrique affine $\Sigma : q = -1$, et la page~98 encadre $\Sigma \simeq X^{S[\mathbf i]} \smallsetminus X$ (\lot{77}{5}{94}, \lot{77}{5}{98}).

\noindent\emph{L'idée.} Sur les quaternions de Hamilton, un couple de $\tilde U$ est un couple de vecteurs orthogonaux de même norme, et $[x, y]/2q(x)$ est un vecteur unitaire normal à leur plan. Deux couples donnent le même point quand ils engendrent le même plan avec la même orientation, c'est-à-dire quand l'un se déduit de l'autre par une rotation suivie d'une homothétie de ce plan : c'est l'action des $c + \mathbf i d$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 94 à 98, en coordonnées sur un corps\piste{77-affine-quadric-weil-restriction}]
Soient $K$ un corps de caractéristique différente de~$2$, $a, b \in K^\times$, $E$ la partie pure de l'algèbre de quaternions $(a, b)$, $q(u) = u^2$ et $\varphi$ sa polaire. Soient $\tilde U$ l'ensemble des couples $(x, y) \in E^2$ tels que $q(x) = q(y) \neq 0$ et $\varphi(x, y) = 0$, et $\Sigma = \{t \in E : q(t) = -1\}$.
\begin{enumerate}
\item $q([x, y]) = -4\,q(x)\,q(y) + \varphi(x, y)^2$ (formule (21\,bis)).
\item L'application $(x, y) \mapsto [x, y]/2q(x)$ envoie $\tilde U$ sur $\Sigma$, et deux couples ont la même image si et seulement s'ils se déduisent l'un de l'autre par l'action d'un $c + \mathbf i d$, $c^2 + d^2 \neq 0$.
\item Si $x + \mathbf i y$ est isotrope, non nul, et $q(x) = 0$, alors $x = c\,x_0$ et $y = d\,x_0$ avec $q(x_0) = 0$ : un point réel.
\end{enumerate}
\end{theoreme}
\end{encadre}
L'énoncé tient tel que la page l'écrit, sur un corps (Lean : \href{\leanblob/RingTheory/Folder77.lean}{\texttt{qf\_commutator}, \texttt{sphere\_quotient}, \texttt{hors\_de\_U}}).

Sur $\mathbf R$, avec $a = b = -1$, l'algèbre est celle des quaternions de Hamilton et l'énoncé se voit (figure~\ref{fig:77-sphere}). $E$ est l'espace euclidien des quaternions purs, $q(u) = u^2 = -\|u\|^2$, $\varphi(x, y) = -2\,x \cdot y$ et $[x, y] = 2\,x \times y$. Un couple de $\tilde U$ est un couple de vecteurs orthogonaux de même norme, son image $[x, y]/2q(x) = -x \times y/\|x\|^2$ est le vecteur unitaire normal à leur plan, et $\Sigma$ est la sphère unité. Comme $q$ est définie, le cas du point~3 ne se présente pas : la conique n'a pas de point réel.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=stealth, every node/.style={font=\small}]
\def\R{2.1}
\fill[black!5] (0,0) circle (\R);
\draw[black!60] (0,0) circle (\R);
\draw[black!45, densely dashed] (\R,0) arc[start angle=0, end angle=180, x radius=\R, y radius=0.35*\R];
\draw[black!45] (-\R,0) arc[start angle=180, end angle=360, x radius=\R, y radius=0.35*\R];
\node[black!55] at (-1.55,-0.95) {$t^\perp$};
\draw[black!45, dotted, thick] (0,0) ellipse[x radius=1.3, y radius=0.455];
\draw[->, thick] (0,0) -- (1.066,-0.26) node[right=1pt] {$x$};
\draw[->, thick] (0,0) -- (-0.746,-0.373) node[below left=-1pt] {$y$};
\draw[->, thick] (0,0) -- (0,0.94*\R) node[above right=-1pt] {$t$};
\fill (0,0.94*\R) circle (1.6pt);
\fill (0,0) circle (1.2pt);
\node[anchor=west] at (1.15,1.55) {$\Sigma : q = -1$};
\draw[->, black!70] (105:1.5 and 0.56) arc[start angle=105, end angle=165, x radius=1.5, y radius=0.56];
\node[black!70, anchor=south east] at (-0.75,0.62) {\footnotesize $c + \mathbf i d$};
\end{tikzpicture}
\caption{La sphère comme quotient des couples isotropes, sur $\mathbf R$ et pour les quaternions de Hamilton. Le couple $(x, y)$, orthogonal et de même norme, a pour image le point $t = [x, y]/2q(x)$ de la sphère unité $\Sigma$, normal au plan $t^\perp$ de $x$ et $y$, avec $(y, x, t)$ direct. Les couples de même image, dont l'un est $(x, -tx)$ pour chaque $x \in t^\perp$ non nul, se déduisent de $(x, y)$ par les $c + \mathbf i d$, qui les font tourner et les dilatent dans $t^\perp$ ; le cercle pointillé en figure les extrémités, à norme fixée.}
\label{fig:77-sphere}
\end{figure}

\begin{remarque}
L'inverse est explicite et ne demande aucune localisation étale : pour $t \in \Sigma$ et tout $x$ orthogonal à $t$ avec $q(x) \neq 0$, $\tilde f(x - \mathbf i\,tx) = t$, et tout $(x, y) \in \tilde U$ d'image $t$ vérifie $y = -tx$. L'injectivité modulo l'action vient de ce que $t$, $x$ et $tx$ forment une base orthogonale de $E$. La version schématique et la version tordue des pages~102 à~116 ne sont pas formalisées.
\end{remarque}

\begin{enonce}[Pages 117 à 124, la symétrie canonique\piste{77-biregular-affine-quadric-symmetry}]
Soient $R$ un anneau commutatif, $T$ un $R$-module, $q$ une forme quadratique sur $T$, $\varphi(x, y) = q(x + y) - q(x) - q(y)$ sa forme polaire, $a \in T$ avec $q(a) = 1$, $\pi = \varphi(a, \cdot)$, $V = \ker \pi$, $E = \pi^{-1}(1)$ et $\sigma(x) = x - \pi(x)\,a$.
\begin{enumerate}
\item On a $\pi(a) = 2$, $q \circ \sigma = q$ et $\sigma^2 = \mathrm{id}$, et $\sigma$ fixe $V$ point par point.
\item Supposons $\varphi$ non dégénérée, au sens où $\varphi(y, \cdot) = 0$ entraîne $y = 0$, et $\pi$ surjective. Une application linéaire $u : T \to T$ qui fixe $V$ point par point et vérifie $q \circ u = q$ est de la forme $u(x) = x - e\,\pi(x)\,a$ avec $e \in R$ idempotent. Réciproquement, pour tout idempotent $e$, cette application préserve $q$ et fixe $V$. Si $0$ et $1$ sont les seuls idempotents de $R$, alors $u = \mathrm{id}$ ou $u = \sigma$.
\item Si $2$ est inversible dans $R$, alors $\pi(a/2) = 1$, et pour $x \in E$, $-\sigma(x) \in E$ et $-\sigma(x) - a/2 = -(x - a/2)$. Sur $E$, la transformation projective définie par $\sigma$ est la symétrie de centre $a/2$.
\item Si $2 = 0$ dans $R$, alors $\pi(a) = 0$, donc $a \in V$, $\pi \circ \sigma = \pi$, et $\sigma(x) = x - a$ pour $x \in E$ : $\sigma = \mathrm{id} - \pi \otimes a$ est une transvection.
\item (Page~124.) Pour $T = M_2(R)$, $q = \det$ et $a = 1$, $\varphi(x, 1) = \det(x + 1) - \det x - 1 = \operatorname{tr} x$.
\end{enumerate}
\end{enonce}

\begin{proof}
On a $\varphi(a, a) = 2q(a) = 2$. Pour $t \in R$, $q(x + ta) = q(x) + t\,\varphi(a, x) + t^2 q(a)$ ; avec $t = -\pi(x)$, $q(\sigma x) = q(x) - \pi(x)^2 + \pi(x)^2 = q(x)$. Ensuite $\pi(\sigma x) = \pi(x) - 2\pi(x) = -\pi(x)$, d'où $\sigma(\sigma x) = \sigma x + \pi(x)\,a = x$. Si $\pi(v) = 0$, $\sigma v = v$.

Pour le point~2, soient $b$ tel que $\pi(b) = 1$ et $c = u(b) - b$. Pour tout $x$, $x - \pi(x) b$ est dans $V$, donc $u(x) = x + \pi(x)\,c$. Alors $q(u x) = q(x) + \pi(x) f(x)$ avec $f(x) = \pi(x) q(c) + \varphi(x, c)$, forme linéaire, et l'hypothèse donne $\pi(x) f(x) = 0$ pour tout $x$. En $x = b$, $f(b) = 0$. En $x + b$, $0 = (\pi(x) + 1)\bigl(f(x) + f(b)\bigr) = \pi(x) f(x) + f(x) = f(x)$. Donc $\varphi(c + q(c)\,a, \cdot) = f = 0$, et $c = -q(c)\,a$ par non-dégénérescence. Posons $e = q(c)$ ; alors $e = q(-e a) = e^2$, et $u(x) = x - e\,\pi(x)\,a$. Réciproquement, $q(x - e\,\pi(x)\,a) = q(x) - e\,\pi(x)^2 + e^2 \pi(x)^2 = q(x)$. Si $e = 0$, $u = \mathrm{id}$ ; si $e = 1$, $u = \sigma$.

Pour le point~3, $\pi(a/2) = \pi(a)/2 = 1$ ; si $\pi(x) = 1$, $\sigma(x) = x - a$, $\pi(-\sigma x) = -(1 - 2) = 1$ et $-\sigma(x) - a/2 = a/2 - x$. Pour le point~4, $\pi(a) = 2 = 0$, $\pi(\sigma x) = \pi(x) - \pi(x)\,\pi(a) = \pi(x)$, et $\sigma(x) = x - a$ si $\pi(x) = 1$. Pour le point~5, $\det(x + 1) = \det x + \operatorname{tr} x + 1$ pour une matrice $2 \times 2$.
\end{proof}

\begin{remarque}
La lecture adopte la normalisation $\pi = \varphi(a, \cdot)$, que la page~117 biffe. Elle donne $\pi(a) = 2$ et $\sigma^2 = \mathrm{id}$, alors que la page justifie (21) par \q{$\pi(a) = 1$}, qui donnerait $\sigma^2 = \sigma$. L'unicité utilise l'absence d'idempotent non trivial et deux hypothèses que la page tire de sa situation : $\varphi$ non dégénérée (\q{comme $\psi$ est iso}) et $\pi$ surjective, qui découle de la structure d'extension (1). La page conclut de $\lambda(\lambda + 1) = 0$ que $\lambda = -1$ hors de l'identité ; sur un anneau quelconque les solutions sont les $\lambda = -e$, $e$ idempotent. Sur $R = R_1 \times R_2$ et pour $e = (1, 0)$, le point~2 donne une isométrie qui fixe $V$ et qui vaut $\sigma$ au-dessus de la première composante et l'identité au-dessus de la seconde. La Proposition de la marge vaut donc sur une base connexe, ou fibre à fibre. L'énoncé formalisé traite l'invariance $q \circ u = q$ ; l'invariance à une unité près, $q \circ u = \lambda q$, dont la page déduit $\lambda = 1$ en rang au moins~$3$, n'est pas formalisée. Sur la page~124 la polaire de $\det$ est écrite avec le signe opposé, d'où $\pi = -\operatorname{tr}$ et la remarque \q{attention au signe !} ; avec la convention $\varphi(x, y) = q(x + y) - q(x) - q(y)$, $\pi$ est la trace et $\pi(1) = 2$.
\end{remarque}

\noindent\emph{Un contre-exemple retiré.} Jusqu'au 6 décembre 2026, cette section donnait un contre-exemple à la condition c) de la page~85 telle que la transcription la lisait jusqu'au 4 décembre 2026 : \q{extension finie}, le mot \q{étale} étant donné pour biffé. Pour $A = \mathbf Z$ et $\Delta = 3$, l'algèbre $\mathbf Z[1/3][\sqrt 3]$ est finie sur $\mathbf Z[1/3]$ et redonne $\mathbf Z[1/6][\sqrt 3]$ quand on inverse~$2$, mais $3$ n'est pas de la forme $b^2 - 4c$, puisque $b^2 - 4c \equiv 0$ ou $1 \pmod 4$. Or le trait épais court sous \q{étale}, à la ligne de base, alors que les ratures de la même page traversent les mots : trois regards machine s'accordaient sur le soulignement (la révision du 4 décembre 2026, une seconde lecture à l'aveugle, la relecture du 5 décembre), et Michel Hua l'a vérifié sur le fac-similé (\#35). La condition c) demande donc une extension \q{finie étale}, comme b$'$) de la page~83 ; le contre-exemple ne porte sur rien que la page dise, et il est retiré. Son algèbre n'est d'ailleurs pas étale (corollaire~\ref{cor:77-B3}). Les déclarations qui le formalisaient restent dans le fichier Lean (\href{\leanblob/RingTheory/Folder77.lean}{\texttt{extension\_across\_two\_counterexample}, \texttt{quadAlg\_away}, \texttt{sq\_sub\_four\_mul\_ne\_three}}). Les pages hésitent ailleurs sur ce mot : page~77, un seul \q{finie} est écrit au-dessus de \q{étale} biffé ; page~79, la page raisonne \q{à cause de l'hypothèse $B_\Delta$ étale sur $A_\Delta$} ; page~84, elle note que dans b) \q{on aura nécessairement que l'extension est étale en les pts de $A_\Delta$}, \q{on aura} étant douteux.

\noindent\emph{L'idée.} Une extension étale reste non ramifiée au-dessus de~$2$. En caractéristique~$2$, un élément séparable dont le carré est dans le corps de base y est déjà ; la racine $u$ de $\Delta$ est donc congrue modulo~$2$ à un élément $c$ de la base, et l'on en tire $\Delta = c^2 - 4d$ après localisation en~$2$, puis, $A/2A$ étant intégralement clos, une écriture de la même forme dans $A$.

\begin{encadre}
\begin{theoreme}[page 85, c) $\Rightarrow$ a) avec \q{finie étale}\piste{77-discriminant-extension-across-2}]\label{thm:77-p85}
Soient $A$ un anneau commutatif où $2$ est régulier, tel que $A_0 = A/2A$ soit intègre et intégralement clos, et $\Delta \in A$ avec $\Delta \notin 2A$. S'il existe une $A_\Delta$-algèbre finie étale $B_\Delta$ et un isomorphisme de $A_\Delta$-algèbres $(B_\Delta)_2 \simeq A_{2\Delta}[U]/(U^2 - \Delta)$, alors il existe $b, c \in A$ avec $b^2 - 4c = \Delta$. De plus, deux morphismes de $A_\Delta$-algèbres $B_\Delta \to B'_\Delta$ compatibles avec de tels isomorphismes pour $B_\Delta$ et $B'_\Delta$ sont égaux.
\end{theoreme}
\end{encadre}

\begin{proof}[Esquisse]
Soit $P = 2A_\Delta$, premier puisque $\Delta \notin 2A$, et $R = (A_\Delta)_P$ : c'est un anneau local d'idéal maximal $2R$, et aussi le localisé de $A$ en $2A$. Soit $C = R \otimes_{A_\Delta} B_\Delta$, réalisé comme localisé de $B_\Delta$ ; $C$ est fini et non ramifié sur $R$, sans $2$-torsion ($B_\Delta$ est plat et $2$ régulier), non nul (puisque $A_\Delta \to B_\Delta$ est injectif, ce que donne l'isomorphisme après inversion de~$2$). Une racine de $U^2 = \Delta$ dans $(B_\Delta)_2$ fournit $v \in C$ avec $v^2 = 4^n\Delta$.

L'étape locale n'utilise pas de présentation monogène. Le quotient $C/2C$ est fini et non ramifié sur le corps $R/2R$, donc réduit ; de $v^2 \in 4C$ on tire $v \in 2C$, et, $2$ étant régulier, on descend jusqu'à $u \in C$ avec $u^2 = \Delta$. Pour un idéal maximal $Q$ de $C$ au-dessus de $2R$ (montée), $C/Q$ est une extension finie séparable de $R/2R$, de caractéristique~$2$ ; l'image de $u$ y est séparable et de carré dans $R/2R$, donc dans $R/2R$ : $\Delta \equiv c^2 \pmod{2R}$. Alors $(u - c)^2 \in 2C$, donc $u = c + 2s$ par réduction, et $\Delta - c^2 = 4(cs + s^2)$ ; écrivant $\Delta - c^2 = 2y$, on obtient $y \in 2C \cap R = 2R$, d'où $\Delta = c^2 - 4d$ dans $R$.

Retour à $A$ : on écrit $c = \alpha/\tau$ avec $\tau \notin 2A$ et l'on chasse les dénominateurs, d'où $\alpha^2 - \tau^2\Delta \in 4A$. Dans le corps des fractions de $A_0$, $(\bar\alpha/\bar\tau)^2 = \bar\Delta$ ; cet élément est entier, donc égal à un $\bar b \in A_0$, et $\alpha = b\tau + 2x$. Alors $\tau^2(b^2 - \Delta) \in 4A$, et, $2A$ étant premier et $2$ régulier, $\tau y \in 4A$ avec $\tau \notin 2A$ entraîne $y \in 4A$ : $b^2 - \Delta = 4c'$. Pour l'unicité, $B'_\Delta$ est plat, donc sans $2$-torsion, et $B'_\Delta \to (B'_\Delta)_2$ est injectif. (Lean : \href{\leanblob/RingTheory/Folder77.lean}{\texttt{prop85\_c\_imp\_a}, \texttt{prop85\_local}, \texttt{exists\_of\_sq\_sub}, \texttt{dvd\_four\_of\_mul}, \texttt{prop85\_iso\_unique}}.)
\end{proof}

\begin{corollaire}\label{cor:77-B3}
L'algèbre $B_\Delta = \mathbf Z[1/3][U]/(U^2 - 3)$ n'est pas étale sur $\mathbf Z[1/3]$.
\end{corollaire}

\begin{proof}
Sinon le théorème~\ref{thm:77-p85}, appliqué à $A = \mathbf Z$, $\Delta = 3$ et à l'isomorphisme évident $(B_\Delta)_2 \simeq \mathbf Z[1/6][U]/(U^2 - 3)$ (automatiquement $\mathbf Z[1/3]$-linéaire), donnerait $3 = b^2 - 4c$ dans $\mathbf Z$. (Lean : \href{\leanblob/RingTheory/Folder77.lean}{\texttt{B3\_not\_etale}}.)
\end{proof}

\begin{remarque}
L'hypothèse noethérienne de la page est inutile. La démonstration de l'édition passe par une présentation monogène de $B_\Delta \otimes A_{\mathfrak p}$ et son discriminant ; celle-ci la remplace par la réduction de $C/2C$ et la séparabilité de ses corps résiduels, ce qui évite le calcul du rang. L'implication a) $\Rightarrow$ c) et l'existence de l'isomorphisme sont démontrées ci-dessous (théorème~\ref{thm:77-p85-ac}) ; la condition b) et les implications a) $\Rightarrow$ b) $\Rightarrow$ c) dans l'ordre de la page le sont aussi, depuis le 6 décembre 2026 (théorème~\ref{thm:77-p85-abc}) ; le corollaire~3 (page~63) et la version globale de la page~86 ne sont pas formalisés.
\end{remarque}

\noindent\emph{L'idée.} Si $\Delta = b^2 - 4c$, le polynôme $U^2 + bU + c$ a pour discriminant $\Delta$, inversible sur $A_\Delta$ : l'identité $(2U + b)^2 = 4(U^2 + bU + c) + (b^2 - 4c)$ en fait une algèbre étale standard, et $U \mapsto (V - b)/2$ la ramène à $V^2 = \Delta$ dès que $2$ est inversible. Pour l'existence, toute algèbre finie étale sur $A_\Delta$ qui devient $A_{2\Delta}[V]/(V^2 - \Delta)$ quand on inverse~$2$ s'identifie à la clôture intégrale de $A_\Delta$ dans cette algèbre.

\begin{encadre}
\begin{theoreme}[Page 85, a) $\Rightarrow$ c) et existence de l'isomorphisme, avec \q{finie étale}\piste{77-discriminant-extension-across-2}]\label{thm:77-p85-ac}\verifie[\leanblobmain]{RingTheory/Folder77}\leavevmode
\begin{enumerate}
\item Soient $A$ un anneau commutatif, $b, c \in A$ et $\Delta = b^2 - 4c$. L'algèbre $B_\Delta = A_\Delta[U]/(U^2 + bU + c)$ est finie, libre et étale sur $A_\Delta$, et $U \mapsto (V - b)/2$ définit un isomorphisme de $A_\Delta$-algèbres $(B_\Delta)_2 \simeq A_{2\Delta}[V]/(V^2 - \Delta)$.
\item Sous les hypothèses du théorème~\ref{thm:77-p85}, les conditions a) et c) sont équivalentes.
\item Si $2$ est régulier dans $A$, $2A$ premier, $\Delta \notin 2A$ et $\Delta = b^2 - 4c$, toute $A_\Delta$-algèbre finie étale $B'_\Delta$ munie d'un isomorphisme de $A_\Delta$-algèbres $e' : (B'_\Delta)_2 \simeq A_{2\Delta}[V]/(V^2 - \Delta)$ est isomorphe à $B_\Delta$ par un unique isomorphisme de $A_\Delta$-algèbres compatible avec $e'$ et avec l'isomorphisme de~1.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}[Esquisse]
1. Sur un anneau commutatif $R$ où $b^2 - 4c$ est inversible, d'inverse $\delta$, la paire $(f, 1)$, $f = U^2 + bU + c$, est étale standard : $f' \cdot f'\delta + f \cdot (-4\delta) = 1$, puisque $f'^2 = 4f + (b^2 - 4c)$. L'algèbre est libre de base $1, U$. Après inversion de~$2$, $U \mapsto (V - b)/2$ et $V \mapsto 2U + b$ sont inverses l'un de l'autre, sans aucune hypothèse sur $R$ ; on applique cela à $R = A_\Delta$, où $b^2 - 4c = \Delta$ est inversible. 2. découle de~1 et du théorème~\ref{thm:77-p85}. 3. Si $s$ est régulier dans $R$ et $sR$ premier, $R$ est intégralement clos dans $R_s$ ; on l'applique à $R = A_\Delta$, $s = 2$. Un changement de base lisse commute à la clôture intégrale (théorème de mathlib), donc une $A_\Delta$-algèbre finie étale $B$ est intégralement close dans $B_2$, et l'image de $B$ par $B \to B_2 \simeq A_{2\Delta}[V]/(V^2 - \Delta)$, injective puisque $B$ est plat et $2$ régulier, est la clôture intégrale de $A_\Delta$ dans $A_{2\Delta}[V]/(V^2 - \Delta)$. Les images de $B_\Delta$ et de $B'_\Delta$ coïncident, ce qui donne l'isomorphisme ; son unicité est celle du théorème~\ref{thm:77-p85}. (Lean : \href{\leanblobmain/RingTheory/Folder77.lean}{\texttt{quadAlgBC\_etale}, \texttt{quadAlgBCAwayEquiv}, \texttt{prop85\_a\_imp\_c}, \texttt{prop85\_a\_iff\_c}, \texttt{exists\_of\_isIntegral\_away}, \texttt{exists\_of\_isIntegral\_away\_of\_smooth}, \texttt{range\_eq\_integralClosure}, \texttt{prop85\_exists\_unique\_iso}}.)
\end{proof}

\begin{remarque}
Les énoncés 1 et~3 sont ajoutés le 5 décembre 2026. L'énoncé~1 ne demande rien à $A$ : ni $2$ régulier, ni $A/2A$ normal, ni $\Delta \notin 2A$. L'énoncé~3 n'utilise pas que $A/2A$ soit intégralement clos ; joint au théorème~\ref{thm:77-p85}, qui fournit $b$ et $c$, il donne la clause de la page selon laquelle l'extension de c) est déterminée à isomorphisme unique près, sous les hypothèses de la proposition sans l'hypothèse noethérienne, mais les deux ne sont pas réunis en un seul énoncé Lean. Tout repose sur la lecture \q{finie étale} de c), relecture machine du 5 décembre 2026 sur le fac-similé, vérifiée par Michel Hua (\#35).
\end{remarque}

\noindent\emph{L'idée.} Pour a) $\Rightarrow$ b), on prend l'algèbre $A[U]/(U^2 + bU + c)$ que suggère le NB de la page~83 : elle est libre de base $1, U$ sur $A$, et son changement de base à $A_\Delta$ est l'algèbre $A_\Delta[U]/(U^2 + bU + c)$ du théorème~\ref{thm:77-p85-ac}. Pour b) $\Rightarrow$ c), on prend $B_\Delta$ lui-même.

\begin{encadre}
\begin{theoreme}[Page 85, la condition b) et a) $\Leftrightarrow$ b) $\Leftrightarrow$ c), avec \q{finie étale}\piste{77-discriminant-extension-across-2}]\label{thm:77-p85-abc}\verifie[\leanblobmain]{RingTheory/Folder77}\leavevmode
Soient $A$ un anneau commutatif et $\Delta \in A$. Appelons b) la condition : il existe une $A$-algèbre $B$ finie et projective, de rang~$2$ en tout idéal premier, telle que $B_\Delta = A_\Delta \otimes_A B$ soit étale sur $A_\Delta$ et que $(B_\Delta)_2 \simeq A_{2\Delta}[U]/(U^2 - \Delta)$ comme $A_\Delta$-algèbres.
\begin{enumerate}
\item Si $\Delta = b^2 - 4c$ avec $b, c \in A$, l'algèbre $B = A[U]/(U^2 + bU + c)$ satisfait b).
\item Si $B$ satisfait b), $B_\Delta$ est une $A_\Delta$-algèbre finie étale munie d'un isomorphisme de $A_\Delta$-algèbres $(B_\Delta)_2 \simeq A_{2\Delta}[U]/(U^2 - \Delta)$ : la condition c) est satisfaite.
\item Sous les hypothèses du théorème~\ref{thm:77-p85}, les conditions a), b) et c) sont équivalentes.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}[Esquisse]
1. L'algèbre $A[U]/(U^2 + bU + c)$ est libre de rang~$2$, donc de rang~$2$ en tout premier ; son changement de base à $A_\Delta$ est $A_\Delta[U]/(U^2 + bU + c)$, étale par le théorème~\ref{thm:77-p85-ac}, dont l'isomorphisme, transporté le long de ce changement de base, donne $(B_\Delta)_2 \simeq A_{2\Delta}[U]/(U^2 - \Delta)$. 2. La finitude passe au changement de base. 3. découle de 1, de~2 et du théorème~\ref{thm:77-p85-ac}. (Lean : \href{\leanblobmain/RingTheory/Folder77.lean}{\texttt{Prop85B}, \texttt{rankAtStalk\_quadAlgBC}, \texttt{prop85TensorEquiv}, \texttt{prop85\_a\_imp\_b}, \texttt{prop85\_b\_imp\_c}, \texttt{prop85\_tfae}}.)
\end{proof}

\begin{remarque}
Ce théorème est ajouté le 6 décembre 2026. Lire \q{extension quadratique} comme une algèbre finie localement libre de rang~$2$, $B_\Delta$ comme $A_\Delta \otimes_A B$ et $B_{2\Delta}$ comme $(B_\Delta)_2$ est le choix de l'édition. Les énoncés 1 et~2 ne demandent rien à $A$ ; l'énoncé~3 se passe de l'hypothèse noethérienne de la page.
\end{remarque}

\rubrique{Non démontré ici} Une expression de $C$ en rang pair $2n \geq 6$ ; le développement de $\Delta$ en graphes des pages~65 à~67 ; les équivalences de la page~127 entre l'inversibilité de $\delta'(q)$, la lissité de $V(q)$ et l'isomorphie locale à la forme standard ; l'invariance de $q$ à une unité près et $\lambda = 1$ en rang au moins~$3$ (page~123) ; l'équivalence du Scholie (page~120) entre les $(P, Q, H)$ et les $(T, q, a)$ ; la version schématique et la version tordue de la sphère (pages~98 à~116) ; la symétrie (22) du rang impair et la structure $G \simeq G^0 \times \mathbf Z/2$ annoncée page~125 ; les parties I à~III et~V du dossier : revêtements quadratiques, extension à travers~$2$ (hors la proposition de la page~85, ci-dessus), groupes orthogonaux.
\section[Cote 79 : graphes à homothéties, commutant et étoiles sur $(\mathbf Z/n)^2$]{Cote 79 : graphes à homothéties, commutant et étoiles sur $(\mathbf Z/n)^2$\protect\verifie{Combinatorics/Folder79}}\label{sec:79}

\rubrique{Le feuillet} La cote 79, \emph{Géométrie et topologie combinatoire}, compte deux cent quatre-vingt-quinze pages. Elle part des triangles d'un module libre $M$ de rang~$2$ sur un anneau commutatif $\Lambda$ : les sommets sont les éléments de $M^*$, vecteurs qui font partie d'une base, pris au signe près, et une arête de type $\pm e$ joint $\dot x$ et $\dot y$ quand $x \wedge y = \pm e$. Pour $\Lambda = \mathbf Z/n$ on obtient les polyèdres $P_{M, i}$, un par type $i \in \Lambda^*/\pm 1$. La page~19 relie deux sommets par $z = \lambda x + \lambda y$ quand $e = \lambda\, x \wedge y$ ; la page~20 cite comme connu que deux éléments de $M^*$ ont sur un anneau semi-local un partenaire de base commun, et en tire la distance au plus~$3$, \q{atteinte pour l'icosaèdre} (\lot{79}{1}{19}, \lot{79}{1}{20}). Pages~92 à~95, elle calcule le commutant de $\mathrm{SL}(M)$ et de $\mathrm{SL}(M)/\pm 1$ par le normalisateur du stabilisateur d'un point ; elle trouve l'exception $2\Lambda = \{0, 2\} \neq \{0\}$, un élément $\sigma$ induit par la matrice de lignes $(1, 0)$ et $(2, 1)$, un produit \q{direct (pas seulement ½direct !)}, et pour $\Lambda = \mathbf Z/4$ l'antipodie de l'octaèdre ; une formule biffée y donne $\sigma(\dot x) = (x + 2y)^{\cdot}$ (\lot{79}{5}{93}, \lot{79}{5}{94}, \lot{79}{5}{95}). Pages~136 à~140, le \q{fait mirifique} : $(\mathbf Z/n)^*/\pm 1$ opère sur les structures de polygone d'un ensemble à $n$ éléments, et l'axiome To~6 demande qu'une homothétie redessine chaque étoile en polygone étoilé (\lot{79}{7}{138}, \lot{79}{7}{139}). Pages~187 et~188, elle examine si une homothétie $\lambda$ d'un 2-polyèdre régulier tord la triangulation en une autre ; la condition (32) a$''$) demande que $\lambda^{-1}s$ soit à distance au plus~$3$ de $s$, \q{et en fait, égale à 3}, sauf pour l'identité et pour l'antipodie de l'octaèdre (distance~$2$) ; la distance~$1$ est exclue par les stabilisateurs, et la distance~$2$ donnerait deux sommets de même étoile. Relue sur le fac-similé le 24 novembre 2026, la phrase n'a plus de lacune ; trois mots y restent de lecture incertaine, et la parenthèse \q{(où elle est 0)} y précise le cas de l'identité (\lot{79}{10}{188}). Les pages~242 à~247 traduisent un graphe homogène muni d'un groupe d'homothéties en données de théorie des groupes $(H, U_0, \sigma, T_H)$ et énoncent l'équivalence (88), avec en marge \q{[ ] résulte des autres} ; la réciproque, page~247, porte plusieurs mots illisibles (\lot{79}{13}{242}, \lot{79}{13}{245}, \lot{79}{13}{247}). Pages~275 à~279, elle demande si un sommet est déterminé par son étoile, répond sur un anneau semi-local par la même exception, et construit l'involution $a$, de déterminant $-1$ (\lot{79}{14}{276}, \lot{79}{14}{277}, \lot{79}{14}{278}).

\rubrique{Conventions} Pour un groupe $H$, un sous-groupe $U_0$ et $\sigma \in H$, le graphe de classes a pour sommets $S = H/U_0$, pour origine $s_0 = U_0$ et $t_0 = \sigma U_0$ ; les arcs sont les $(hs_0, ht_0)$, $h \in H$. On note $U_1 = \sigma U_0 \sigma^{-1}$, stabilisateur de $t_0$. Les hypothèses $\sigma^2 \in U_0$ (l'élément $\sigma$ échange $s_0$ et $t_0$) et $U_0 \cap U_1 = 1$ disent que $H$ est simplement transitif sur les arcs. Un \emph{groupe d'homothéties} est un sous-groupe $Z$ du groupe des permutations de $S$ dont les éléments commutent à $H$, envoient chaque arc $(s, t)$ sur un arc $(\lambda s, \lambda^{-1} t)$, et vérifient la fidélité (72) : si $u \in H$ fixe $s_0$ et envoie $t_0$ sur $\lambda t_0$, alors $\lambda = 1$. Pour le rang~$2$, $R$ est un anneau commutatif quelconque, $M = R^2$, $x \wedge y = x_0y_1 - x_1y_0$, et $S_M = M^*/\pm 1$, où $x \in M^*$ s'il existe $y$ avec $x \wedge y = 1$. Le groupe $\mathrm{SL}(2, R)$ opère sur $S_M$, et $c \in R^*$ par $\dot x \mapsto (cx)^{\cdot}$. On dit que $R$ est \emph{exceptionnel} si $2s \in \{0, 2\}$ pour tout $s \in R$, c'est-à-dire $2R \subset \{0, 2\}$ ; avec $2 \neq 0$, c'est $2R = \{0, 2\} \neq \{0\}$.

\rubrique{Énoncés}
\begin{enonce}[Pages 242 à 247, (88) et (89)\piste{79-homothety-groups-as-subgroups}]
Soient $H$, $U_0$, $\sigma$ comme ci-dessus, avec $\sigma^2 \in U_0$ et $U_0 \cap U_1 = 1$. Appelons \emph{tore} un sous-groupe $T \subset H$ tel que (a) $\sigma t \sigma^{-1} = t^{-1}$ pour $t \in T$, (b) $T$ normalise $U_0$, (c) l'application $U_0 \times T \times U_1 \to H$, $(u_0, t, u_1) \mapsto u_0tu_1$, est injective.
\begin{enumerate}
\item Pour un groupe d'homothéties $Z$, $T_H = \{u \in H \mid \exists \lambda \in Z,\ us_0 = \lambda s_0,\ ut_0 = \lambda^{-1}t_0\}$ est un sous-groupe, et c'est un tore.
\item Pour un tore $T$, les permutations $\lambda$ de $S$ qui commutent à $H$ et vérifient $\lambda s_0 = ts_0$ pour un $t \in T$, c'est-à-dire $hU_0 \mapsto htU_0$, forment un groupe d'homothéties $Z_T$.
\item Les applications $Z \mapsto T_H$ et $T \mapsto Z_T$ sont des bijections réciproques entre groupes d'homothéties et tores.
\item Un groupe d'homothéties est commutatif, et cela sans l'hypothèse $U_0 \cap U_1 = 1$.
\end{enumerate}
\end{enonce}

\begin{proof}
Une permutation qui commute à $H$ est déterminée par l'image de $s_0$, puisque $\lambda(hs_0) = h\lambda(s_0)$. Deux éléments de $H$ qui coïncident sur $s_0$ et sur $t_0$ sont égaux, puisque $U_0 \cap U_1 = 1$. Comme $\sigma^2$ est dans $U_0$ et dans $U_1$, $\sigma^2 = 1$.

Commutativité. Soient $\lambda, \mu \in Z$ et $u, v, w \in H$ tels que $u(s_0, t_0) = (\lambda s_0, \lambda^{-1}t_0)$, $v(s_0, t_0) = (\mu s_0, \mu^{-1}t_0)$, $w(s_0, t_0) = (\mu\lambda s_0, (\mu\lambda)^{-1}t_0)$ ; ils existent par la condition d'homothétie appliquée à l'arc $(s_0, t_0)$. L'élément $w^{-1}uv$ fixe $s_0$ et envoie $t_0$ sur $c\,t_0$, avec $c = \mu^{-1}\lambda^{-1}\mu\lambda$. La fidélité donne $c = 1$.

Point~1. Si $u$ correspond à $\lambda$ et $v$ à $\mu$, $uv$ correspond à $\mu\lambda$, grâce à la commutativité ; $u^{-1}$ correspond à $\lambda^{-1}$. Pour (a), $\sigma u \sigma^{-1}$ et $u^{-1}$ envoient tous deux $s_0$ sur $\lambda^{-1}s_0$ et $t_0$ sur $\lambda t_0$, donc sont égaux. Pour (b), si $u \in U_0$ et $t$ correspond à $\lambda$, $tut^{-1}s_0 = t\lambda^{-1}us_0 = \lambda^{-1}ts_0 = s_0$. Pour (c), soit $a t b = a' t' b'$. On pose $c' = t'^{-1}a'^{-1}at' \in U_0$, $r = t'^{-1}t \in T_H$ et $d = bb'^{-1} \in U_1$ ; alors $c'rd = 1$. Si $r$ correspond à $\lambda$, $c'^{-1} = rd$ fixe $s_0$ et envoie $t_0$ sur $rt_0 = \lambda^{-1}t_0$ ; la fidélité donne $\lambda = 1$, donc $r$ fixe $s_0$ et $t_0$ et $r = 1$. Il reste $c'd = 1$, avec $d \in U_0 \cap U_1$, d'où $d = 1$, $c' = 1$, et $(a, t, b) = (a', t', b')$.

Point~2. L'ensemble $Z_T$ est un sous-groupe : si $\lambda s_0 = ts_0$ et $\mu s_0 = t's_0$, alors $\lambda\mu s_0 = t'ts_0$ et $\lambda^{-1}s_0 = t^{-1}s_0$. De (a) on tire $\sigma t^{-1} = t\sigma$, d'où $\lambda^{-1}t_0 = \sigma\lambda^{-1}s_0 = \sigma t^{-1}s_0 = t t_0$ : l'arc $(\lambda hs_0, \lambda^{-1}ht_0)$ est l'image par $ht$ de $(s_0, t_0)$. Pour la fidélité, soit $u \in U_0$ avec $ut_0 = \lambda t_0 = \sigma t s_0$. Alors $a = t^{-1}\sigma^{-1}u\sigma \in U_0$, et $b = \sigma^{-1}u\sigma$ est dans $U_1$ puisque $\sigma^{-1}b\sigma = u$. L'égalité $(tat^{-1})\, t \cdot 1 = 1 \cdot 1 \cdot b$ et l'injectivité (c) donnent $t = 1$, donc $\lambda s_0 = s_0$ et $\lambda = 1$.

Point~3. Si $\lambda \in Z$, un $u$ associé à $\lambda$ par la condition d'homothétie est dans $T_H$ et $\lambda s_0 = us_0$, donc $\lambda \in Z_{T_H}$ ; réciproquement, si $\lambda \in Z_{T_H}$, $\lambda s_0 = ts_0 = \mu s_0$ pour un $\mu \in Z$, et $\lambda = \mu$. Si $t \in T$, la permutation $hU_0 \mapsto htU_0$, bien définie parce que $t$ et $t^{-1}$ normalisent $U_0$, est dans $Z_T$ et lui associe $t$, donc $t \in T_{Z_T}$ ; réciproquement, si $u$ est associé à $\lambda \in Z_T$ avec $\lambda s_0 = ts_0$, $u$ et $t$ coïncident sur $s_0$ et sur $t_0$, donc $u = t$.
\end{proof}

\begin{remarque}
Les deux sens de l'équivalence tiennent, y compris la réciproque que la page~247 vérifie sur des lignes en partie illisibles. La commutativité de $Z$, que la piste suppose et que la page met entre crochets, découle de la condition d'homothétie et de la fidélité (72), comme le dit la marge \q{[ ] résulte des autres} ; la démonstration n'utilise pas la simple transitivité. La fidélité de $H$ sur $H/U_0$, condition (77), n'intervient nulle part, ni $s_0 \neq t_0$. La condition d'homothétie est prise sous la forme corrigée par la lecture, $u(s_0, t_0) = (\lambda s_0, \lambda^{-1}t_0)$. L'isomorphisme $T_H \simeq Z$ de (81') n'est pas formalisé comme morphisme de groupes, seulement la bijection entre les deux familles.
\end{remarque}

\noindent\emph{L'idée.} Le groupe $\mathrm{SL}(2, R)$ est transitif sur $S_M$ ; une application qui commute à son action est donc déterminée par l'image de $\dot e_1$, et cette image doit être fixée par le stabilisateur de $\dot e_1$, qui contient les matrices de lignes $(1, t)$ et $(0, 1)$. Ces matrices ne fixent que les multiples inversibles de $\dot e_1$, sauf quand $2t$ ne prend que les valeurs $0$ et $2$ : la classe de $(1, 2)$ est alors fixée elle aussi, et c'est $\sigma(\dot e_1)$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 92 à 95, le commutant\piste{79-commutant-octahedral-exception}]
Soit $R$ un anneau commutatif.
\begin{enumerate}
\item Si $R$ est exceptionnel, l'application $\sigma(\dot x) = (x + 2y)^{\cdot}$, pour un $y$ tel que $x \wedge y = 1$, est bien définie sur $S_M$. Elle commute à $\mathrm{SL}(2, R)$ et aux scalaires, et $\sigma^2 = 1$. Si de plus $2 \neq 0$, $\sigma(v) \neq cv$ pour tout $c \in R^*$ et tout $v$ ; en particulier $\sigma$ n'a pas de point fixe.
\item Les scalaires commutent à $\mathrm{SL}(2, R)$, et $c$, $c'$ agissent de même si et seulement si $c' = \pm c$.
\item Toute application $f : S_M \to S_M$ qui commute à $\mathrm{SL}(2, R)$ est un scalaire, ou bien $R$ est exceptionnel et $f = c\,\sigma$ pour un $c \in R^*$.
\item Sur $\mathbf Z/n$, $2R = \{0, 2\} \neq \{0\}$ si et seulement si $n = 4$ ; pour $n \neq 4$ le commutant est formé des scalaires.
\item Sur $\mathbf Z/4$, si $x \wedge y = 1$, les $z \in M^*$ tels que $x \wedge z$ ne soit pas inversible sont $\pm x$ et $\pm(x + 2y)$ : $\sigma(\dot x)$ est le seul sommet autre que $\dot x$ qui ne lui soit pas adjacent, l'antipode sur l'octaèdre.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
Si $x \wedge y = 1$, tout $z$ s'écrit $z = (z \wedge y)\,x + (x \wedge z)\,y$. Dans un anneau exceptionnel, $4 = 0$ (car $2 \cdot 2 \in \{0, 2\}$) et $2c = 2$ pour tout $c$ inversible.

Point~1. Deux partenaires de $x$ diffèrent d'un multiple $tx$ ; comme $2t \in \{0, 2\}$ et $4 = 0$, $x + 2y' = x + 2y$ ou $x + 2y' = -(x + 2y)$. Le passage de $x$ à $-x$ change $y$ en un partenaire de $-x$ et donne de même $\pm(x + 2y)$ ; $\sigma$ est donc bien définie. Si $g \in \mathrm{SL}(2, R)$, $gy$ est un partenaire de $gx$, d'où $\sigma g = g\sigma$. Comme $(x + 2y) \wedge y = 1$, $\sigma^2(\dot x) = (x + 4y)^{\cdot} = \dot x$. Pour $c \in R^*$, $c^{-1}y$ est un partenaire de $cx$ et $2c^{-1} = 2c = 2$, d'où $\sigma(c\dot x) = c\,\sigma(\dot x)$. Si $x + 2y = \pm cx$, on applique $x \wedge \cdot$ : $2 = 0$.

Point~3. Soit $v = (p, q)$ un représentant de $f(\dot e_1)$, avec $e_1 = (1, 0)$. Les matrices de lignes $(1, t)$ et $(0, 1)$ fixent $\dot e_1$, donc $(p + tq, q) = \pm(p, q)$ pour tout $t$. Pour $t = 1$ : ou bien $q = 0$, et $p$ est inversible puisque $v \in M^*$ ; ou bien $2q = 0$ et $q = -2p$. Dans ce second cas $p(s + 2r) = 1$ si $v \wedge (r, s) = 1$, donc $p$ est inversible. Pour $a \in R$ et $t = ap^{-1}$, $tq = -2a$, et la condition donne $2a = 0$ ou $2a = 2p$. Avec $a = 1$, $2p = 2$ ; donc $2a \in \{0, 2\}$ pour tout $a$, $R$ est exceptionnel, et $q = -2p = 2$. Pour $\dot x$ quelconque, soit $g$ la matrice de colonnes $x$ et $y$, avec $x \wedge y = 1$ ; alors $g\dot e_1 = \dot x$ et $f(\dot x) = g f(\dot e_1) = (px + qy)^{\cdot}$. Si $q = 0$, c'est $p\dot x$. Sinon c'est $(px + 2y)^{\cdot} = (p(x + 2y))^{\cdot} = p\,\sigma(\dot x)$, puisque $2p = 2$.

Point~4. Si $2\cdot 2 \in \{0, 2\}$ dans $\mathbf Z/n$, $n$ divise $4$ ou $2$ ; on écarte $n = 1, 2$ par $2 \neq 0$ et l'on vérifie $n = 4$ par calcul. Si $R$ n'est pas exceptionnel, le point~3 donne un scalaire ; si $2 = 0$, $\sigma$ est l'identité. Point~5. On écrit $z = ax + by$ avec $b = x \wedge z$ non inversible, donc $b \in \{0, 2\}$. Comme $z \in M^*$, $a$ est inversible, donc $a = \pm 1$, et $-x + 2y = -(x + 2y)$.
\end{proof}

\begin{remarque}
L'énoncé tient sur tout anneau commutatif, sans l'hypothèse $2 \neq 0$ : quand $2 = 0$, $R$ est exceptionnel au sens adopté ici mais $\sigma$ est l'identité, et le commutant se réduit aux scalaires. L'application $f$ n'a pas à être supposée bijective. Le produit direct de la page est confirmé : $\sigma$ commute aux scalaires, $\sigma^2 = 1$, et $\sigma \neq c$ pour tout $c$, de sorte que le commutant est $R^*/\pm 1 \times \{1, \sigma\}$. La démonstration ne passe pas par le normalisateur $N_{G'}(H')$ : elle fixe l'image de $\dot e_1$, et le calcul est le même. La formule biffée de la page~95, $\sigma(\dot x) = (x + 2y)^{\cdot}$, est celle que l'on démontre ; l'élément $\sigma$ envoie $\dot e_1$ sur la classe de $(1, 2)$, image de $e_1$ par la matrice de lignes $(1, 0)$ et $(2, 1)$.
\end{remarque}

\begin{enonce}[Pages 275 à 279, un sommet et son étoile\piste{79-vertex-determined-by-star}]
Soient $R$ un anneau commutatif, $x, y \in M$ avec $x \wedge y = 1$, et $x' \in M$.
\begin{enumerate}
\item On a l'équivalence : pour tout $z$ tel que $x \wedge z$ soit inversible, $x' \wedge z = \pm\, x \wedge z$, si et seulement si $x' = \pm x$, ou bien $R$ est exceptionnel et $x' = \pm(x + 2y)$, c'est-à-dire $\dot x' = \sigma(\dot x)$.
\item Si $R$ est exceptionnel, la matrice $A$ de lignes $(1, 2)$ et $(2, -1)$ vérifie $Ax = \pm(x + 2y)$ ; elle a pour déterminant $-1$ et $A^2 = 1$.
\end{enumerate}
\end{enonce}

\begin{proof}
On écrit $x' = \alpha x + \beta y$, avec $\alpha = x' \wedge y$ et $\beta = x \wedge x'$. Pour $s \in R$, $z = y + sx$ vérifie $x \wedge z = 1$ et $x' \wedge z = \alpha - s\beta$. L'hypothèse donne $\alpha - s\beta = \pm 1$ pour tout $s$. Avec $s = 0$, $\alpha = \pm 1$. Si $\alpha = 1$, $s = 1$ donne $\beta = 0$, d'où $x' = x$, ou $\beta = 2$ ; dans ce dernier cas, $1 - 2s = \pm 1$ donne $2s \in \{0, 2\}$ pour tout $s$, et $x' = x + 2y$. Le cas $\alpha = -1$ donne de même $x' = -x$, ou $\beta = -2$ et $x' = -(x + 2y)$. Réciproquement, $(x + 2y) \wedge z = x \wedge z - 2(z \wedge y)$ ; si $2(z \wedge y) = 0$ c'est $x \wedge z$, et si $2(z \wedge y) = 2$ c'est $x \wedge z - 2 = -x \wedge z$, puisque $2(x \wedge z) = 2$ pour $x \wedge z$ inversible.

Pour le point~2, on note $x = (p, q)$, $y = (r, s)$, avec $ps - qr = 1$. Chacun de $2p, 2q, 2r, 2s$ vaut $0$ ou $2$, et $2(ps) = (2p)s$ vaut $0$ si $2p = 0$, $2s$ si $2p = 2$. On examine les seize cas ; l'égalité $2(ps) - 2(qr) = 2$ en écarte une partie, et dans les autres on a $2q = 2r$ et $2p = 2q + 2s$, ce qui donne $Ax = x + 2y$, ou bien $2p + 2q + 2r = 0$ et $2p = 2s$, ce qui donne $Ax = -(x + 2y)$. Enfin $\det A = -1 - 4 = -1$ et $A^2 = 5 \cdot 1 = 1$.
\end{proof}

\begin{remarque}
L'hypothèse \q{semi-local} de la page n'est pas nécessaire : l'énoncé tient sur tout anneau commutatif, et la démonstration n'utilise ni les corps résiduels ni le lemme de colinéarité de la page~276. Il suffit des voisins $y + sx$ d'un seul type, ceux pour lesquels $x \wedge z = 1$. L'énoncé dit aussi que, dans le cas exceptionnel, le seul sommet autre que $\dot x$ qui ait la même étoile est $\sigma(\dot x)$ : la question que la page laisse ouverte (\q{il n'est pas vrai nécessairement \dots}) est donc tranchée dans ce cadre algébrique, où l'étoile est prise type par type. La transcription signale à la page~277 la conclusion $\alpha - \beta \in \pm(\alpha - \beta)$, qui doit se lire $\alpha + \beta \in \pm(\alpha - \beta)$ ; la démonstration ci-dessus ne passe pas par elle. L'involution $a$ de la page~278 est l'élément $\sigma$ de l'énoncé précédent, et la matrice $A$ réalise le déterminant $-1$ annoncé, sur tout anneau exceptionnel ; pour $\mathbf Z/4$ c'est la matrice que la lecture vérifie. Le lemme combinatoire de la page~275 (deux sommets distincts de même étoile forment un double cône, figure~\ref{fig:79-double-cone}) n'est pas formalisé.
\end{remarque}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, pt/.style={circle, fill, inner sep=1.3pt}, lab/.style={font=\scriptsize, inner sep=1pt}, hid/.style={densely dashed, black!45}]
\coordinate (s) at (0,1.7); \coordinate (sp) at (0,-1.7);
\coordinate (t0) at (0.94,-0.48);
\coordinate (t1) at (1.52,0.19);
\coordinate (t2) at (0.00,0.60);
\coordinate (t3) at (-1.52,0.19);
\coordinate (t4) at (-0.94,-0.48);
\draw (t0) -- (t1);
\draw[hid] (t1) -- (t2);
\draw[hid] (t2) -- (t3);
\draw (t3) -- (t4);
\draw (t4) -- (t0);
\draw (s) -- (t0); \draw (sp) -- (t0);
\draw (s) -- (t1); \draw (sp) -- (t1);
\draw[hid] (s) -- (t2); \draw[hid] (sp) -- (t2);
\draw (s) -- (t3); \draw (sp) -- (t3);
\draw (s) -- (t4); \draw (sp) -- (t4);
\node[pt] at (t0) {}; \node[lab] at (1.11,-0.70) {$t_1$};
\node[pt] at (t1) {}; \node[lab] at (1.80,0.34) {$t_2$};
\node[pt] at (t2) {}; \node[lab] at (0.3,0.95) {$t_3$};
\node[pt] at (t3) {}; \node[lab] at (-1.80,0.34) {$t_4$};
\node[pt] at (t4) {}; \node[lab] at (-1.11,-0.70) {$t_5$};
\node[pt] at (s) {}; \node[pt] at (sp) {};
\node[lab, above] at (s) {$s$}; \node[lab, below] at (sp) {$s'$};
\end{tikzpicture}
\caption{Le lemme du double cône de la page~275 : sur une surface triangulée fermée, deux sommets distincts $s$ et $s'$ qui ont la même étoile, ici le cycle $t_1 \cdots t_5$ de leurs voisins, sont les deux pointes d'une bipyramide sur ce cycle, qui est alors toute la surface (si elle est connexe) ; avec un cycle de quatre sommets, c'est l'octaèdre. Ce lemme n'est pas formalisé ici. Figure de l'édition ; Grothendieck dessine à la page~275 une bipyramide sur un pentagone (\lot{79}{14}{275}).}
\label{fig:79-double-cone}
\end{figure}

\begin{figure}[htbp]
\centering
\resizebox{0.35\linewidth}{!}{% Redrawn figure 79/14-1 of the edition (transcripts/79/drawings/14-1.tex), copied for this article.
% Drawing 79/14-1 -- folder 79, batch 14, archive page 275 (PDF page 276).
\begin{tikzpicture}[pencil/.style={black!45}, struck/.style={black!35}, mark/.style={circle,draw,inner sep=1.3pt}, pt/.style={circle,fill,inner sep=0.9pt}, opt/.style={circle,draw,fill=white,inner sep=1.1pt},x=1mm,y=1mm,line cap=round,line join=round,font=\scriptsize]
\draw (10,-58) -- (30,-72);
\draw (30,-72) -- (60,-74);
\draw (60,-74) -- (66,-57);
\draw (39,-21) -- (10,-58);
\draw (39,-21) -- (30,-72);
\draw (39,-21) -- (60,-74);
\draw (39,-21) -- (66,-57);
\draw (33,-106) -- (10,-58);
\draw (33,-106) -- (30,-72);
\draw (33,-106) -- (60,-74);
\draw (33,-106) -- (66,-57);
\draw[dashed] (66,-57) -- (34,-42);
\draw[dashed] (34,-42) -- (10,-58);
\draw[dashed] (39,-21) -- (34,-42);
\draw[dashed] (33,-106) -- (34,-42);
\end{tikzpicture}}
\caption{Le double cône sur un pentagone, tel que Grothendieck le dessine à côté du NB de la page~275 ; redessiné par l'édition d'après le fac-similé.}\label{fig:79-dessin}
\end{figure}

\begin{enonce}[Pages 19 et 20, distance au plus $3$\piste{79-semilocal-diameter-three}]
Soit $R$ un anneau commutatif qui n'a qu'un nombre fini d'idéaux maximaux.
\begin{enumerate}
\item Si $a_0d + b_0d' = 1$, il existe $a \in R$ tel que $ad + d'$ soit inversible.
\item Pour tout $e \in R^*$ et tous $x, y \in M^*$, il existe $z_1, z_2 \in M^*$ avec $x \wedge z_1 = z_1 \wedge z_2 = z_2 \wedge y = e$ : deux sommets de $SP_M$ sont à distance au plus~$3$.
\end{enumerate}
Cela vaut en particulier pour un anneau local, un corps, et $\mathbf Z/n$ pour $n \geq 1$.
\end{enonce}

Le point~2 donne un chemin de trois arêtes de type $e$ entre deux sommets quelconques :
\[
\begin{tikzcd}[column sep=large]
\dot x \arrow[r, dash, "e"] & \dot z_1 \arrow[r, dash, "e"] & \dot z_2 \arrow[r, dash, "e"] & \dot y
\end{tikzcd}
\qquad x \wedge z_1 = z_1 \wedge z_2 = z_2 \wedge y = e.
\]

\begin{proof}
Point~1. L'égalité $a_0d + b_0d' = 1$ dit que $d'$ et $d$ sont étrangers ; par le rang stable~$1$ des anneaux semi-locaux, énoncé général rappelé à la suite de la démonstration, $d' + ad$ est inversible pour un $a \in R$.

Point~2. Soient $w$ et $y'$ avec $x \wedge w = 1$ et $y \wedge y' = 1$. L'identité $(x \wedge y)(w \wedge y') - (x \wedge y')(w \wedge y) = (x \wedge w)(y \wedge y')$ donne $(w \wedge y')\,d - (x \wedge y')\,d' = 1$ pour $d = x \wedge y$ et $d' = w \wedge y$. Par le point~1, $u = ad + d'$ est inversible pour un $a$. Le vecteur $z = ax + w$ vérifie $x \wedge z = 1$ et $z \wedge y = u$. On pose $z_1 = ez$, d'où $x \wedge z_1 = e$ et $z_1 \wedge y = eu$, puis, suivant la page~19, $z_2 = u^{-1}(z_1 + y)$ : $z_1 \wedge z_2 = u^{-1}eu = e$ et $z_2 \wedge y = e$. Les vecteurs $z_1$ et $z_2$ sont dans $M^*$, puisque $z_1 \wedge y$ et $z_2 \wedge y$ sont inversibles. Un anneau local n'a qu'un idéal maximal ; un anneau fini n'a qu'un nombre fini d'idéaux.
\end{proof}
\generalpool{CommutativeAlgebraToolkit}{SemilocalStableRange}

\begin{remarque}
L'énoncé tient sur tout anneau semi-local, au sens où l'ensemble des idéaux maximaux est fini. Pour $\Lambda = \mathbf Z/n$ et $n \geq 5$, le diamètre~$3$ du graphe est le théorème~11 de Singerman et Strudwick, mis en ligne en 2018 et publié en 2020 \cite{singermanstrudwick2020} (numérotation de la version arXiv). La page cite comme connu (\q{on sait que}) le rang stable~$1$ des anneaux semi-locaux, dû à Bass (1964, §~4 et lemme~6.4) \cite{bass1964} ; le fichier général le démontre par le théorème chinois. La démonstration ne construit pas un partenaire commun dans chaque corps résiduel comme le propose la lecture : elle cherche ce partenaire sur la droite $ax + w$, où $x \wedge z = 1$ est automatique. La borne est atteinte sur $\mathbf Z/n$ dès que $(\mathbf Z/n)^*$ contient un $\mu \neq \pm 1$, c'est-à-dire pour $n \notin \{1, 2, 3, 4, 6\}$, en particulier pour l'icosaèdre ($n = 5$) : c'est le point~4 de l'énoncé de la page~188 ci-dessous. Le cas $n = 6$, que couvre le théorème de Singerman et Strudwick pour $n \geq 5$, n'est pas formalisé. Le cas $\Lambda = \mathbf Z$, qui n'est pas semi-local, n'est pas traité.
\end{remarque}

\begin{enonce}[Pages 96 à 101 et 136 à 140, la torsion dans le modèle\piste{79-star-polygon-twist}]
Soient $R$ un anneau commutatif, $e, \mu \in R^*$ et $x, y \in M$ avec $x \wedge y = e$.
\begin{enumerate}
\item (Torsion d'une extrémité.) $x \wedge \mu y = \pm \mu e$ si et seulement si $x \wedge y = \pm e$ : les arêtes $\{\dot x, \mu\dot y\}$, pour $\{\dot x, \dot y\}$ arête de type $\pm e$, sont les arêtes de type $\pm\mu e$. De même $\mu x \wedge z = \pm\mu e$ si et seulement si $x \wedge z = \pm e$ : l'étoile de $\dot x$ dans $P_{M, \pm e}$ est, comme partie de $S_M$, l'étoile de $\mu\dot x$ dans $P_{M, \pm\mu e}$.
\item (L'étoile est une droite.) Si $x \wedge z = e$, alors $z = y + kx$ avec $k = z \wedge e^{-1}y$.
\item (Formule (178), page~67, \lot{79}{4}{67}.) Si $x \wedge z = \pm e$ et $z \wedge y = \pm e$, alors $z = ax + by$ avec $a, b \in \{1, -1\}$.
\item (Le polygone étoilé.) Pour $k, k' \in R$, $(y + kx) \wedge (y + k'x) = (k - k')\,e$ ; ces deux points sont joints par une arête de type $\pm\mu e$ si et seulement si $k - k' = \pm\mu$.
\item (L'indice.) $\mu(y + kx) = \mu y + (\mu k)x$, et $x \wedge \mu y = \mu\,(x \wedge y)$.
\end{enumerate}
\end{enonce}

\begin{proof}
Les points~1 et~5 viennent de la bilinéarité : $x \wedge \mu y = \mu\, x \wedge y$, et l'on simplifie par $\mu$ inversible. Pour le point~2, $(x, e^{-1}y)$ est une base de déterminant~$1$ et $z = (z \wedge e^{-1}y)\,x + (x \wedge z)\,e^{-1}y$. Le point~3 se lit sur la même décomposition : les coefficients sont $e^{-1}(z \wedge y)$ et $(x \wedge z)e^{-1}$, égaux à $\pm 1$. Pour le point~4, $(y + kx) \wedge (y + k'x) = k'(y \wedge x) + k(x \wedge y) = (k - k')e$, et $(k - k')e = \pm\mu e$ équivaut à $k - k' = \pm\mu$.
\end{proof}

\begin{remarque}
Ces identités vérifient le calcul de la lecture dans le modèle, et non l'énoncé abstrait de la piste. Sur l'étoile de $\dot x$, indexée par $k \mapsto (y + kx)^{\cdot}$, le polyèdre $P_{M, \pm e}$ induit le polygone $k \sim k \pm 1$ et $P_{M, \pm\mu e}$ le polygone $k \sim k \pm \mu$, sa puissance $\mu$-ième. La multiplication par $\mu$ envoie l'indice $k$ sur $\mu k$ : l'exposant est $\mu$ lui-même, sans la puissance illisible des formules (65) et (66), comme la lecture l'avait calculé. Les identités tiennent sur tout anneau commutatif, et pas seulement sur $\mathbf Z/n$. L'action de $(\mathbf Z/n)^*/\pm 1$ sur les structures de polygone, l'axiome To~6 dans le cadre abstrait et l'injection $Z \hookrightarrow Z'_n$ font l'objet de l'énoncé des pages~136 à~140 plus bas ; la comparaison avec les opérateurs de Wilson n'est pas formalisée.
\end{remarque}

\noindent\emph{L'idée.} Le stabilisateur de $s$ dans $H$ est transitif sur les voisins de $s$, et il fixe aussi $\lambda s$, puisque $\lambda$ commute à $H$. Si $\lambda s$ est voisin de $s$, il en est donc le seul voisin ; s'il partage un voisin avec $s$, il les partage tous. Quand aucun autre sommet n'a l'étoile de $s$, les distances $0$, $1$ et $2$ tombent, et dans le modèle un calcul direct par le produit $\wedge$ fait de même, hors de l'exception $\sigma$.

\begin{encadre}
\begin{theoreme}[Page 188, forme de l'édition, distance à l'image\pisteresolue{79-homothety-distance-three}]\leavevmode
\begin{enumerate}
\item (Cadre abstrait.) Soient $H$, $U_0$, $\sigma$ comme ci-dessus, avec $\sigma^2 \in U_0$, et $\lambda \neq 1$ une permutation de $S = H/U_0$ qui commute à $H$. Alors $\lambda$ n'a pas de point fixe ; si $\lambda s$ est voisin de $s$, c'est le seul voisin de $s$ ; si $s$ et $\lambda s$ ont un voisin commun, ils ont les mêmes voisins. En particulier, si $s$ a au moins deux voisins et si aucun autre sommet n'a les voisins de $s$, alors $\lambda s$ n'est ni $s$, ni un voisin de $s$, ni à distance~$2$ de $s$ ; s'il est à distance au plus~$3$, il est à distance~$3$.
\item (Modèle, sur un anneau commutatif $R$ non nul.) Soient $e \in R^*$ et, sur $S_M$, le graphe des arêtes de type $\pm e$ : $\dot x$ et $\dot z$ sont adjacents si $x \wedge z = \pm e$. Soit $f \neq \mathrm{id}$ une application de $S_M$ dans lui-même qui commute à $\mathrm{SL}(2, R)$. Pour tout sommet $v$, $f(v) \neq v$, $f(v)$ n'est pas adjacent à $v$, et $v$ et $f(v)$ ont un voisin commun si et seulement si $R$ est exceptionnel et $f = \sigma$. Pour $f = \sigma$, un voisin commun de $\dot x$ et $\sigma(\dot x)$ est $(ey)^{\cdot}$, si $x \wedge y = 1$.
\item Si de plus $R$ n'a qu'un nombre fini d'idéaux maximaux et si $f \neq \sigma$, chaque sommet $v$ est à distance~$3$ de $f(v)$.
\item Sur $\mathbf Z/n$, $n \geq 2$, pour $\mu \in (\mathbf Z/n)^*$ avec $\mu \neq \pm 1$ et tout type $\pm e$, chaque sommet $\dot x$ est à distance~$3$ de $\mu\dot x$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
Point~1. Une permutation qui commute à $H$ et fixe un sommet $hs_0$ fixe $s_0$, donc est l'identité. Les arcs sont permutés par $H$, et $\sigma^2 \in U_0$ rend le graphe non orienté : $h\sigma$ envoie $(s_0, t_0)$ sur $(ht_0, hs_0)$. Si $(s, t)$ et $(s, t')$ sont des arcs, images de $(s_0, t_0)$ par $k$ et $k'$, alors $g = k'k^{-1}$ fixe $s$ et envoie $t$ sur $t'$ : le stabilisateur de $s$ est transitif sur les voisins de $s$. Il fixe aussi $\lambda s$, puisque $\lambda(gs) = g\lambda s$. Si $\lambda s$ est voisin de $s$ et $t'$ un autre voisin, on prend $g$ fixant $s$ avec $g\lambda s = t'$, d'où $t' = \lambda s$. Si $t$ est voisin de $s$ et de $\lambda s$, et $t'$ voisin de $s$, on prend $g$ fixant $s$ avec $gt = t'$ ; l'arête $\{t, \lambda s\}$ a pour image $\{t', \lambda s\}$. Dans l'autre sens, si $t'$ est voisin de $\lambda s$, on prend $g$ fixant $\lambda s$ avec $gt = t'$ ; alors $\lambda(gs) = \lambda s$, donc $gs = s$ par injectivité de $\lambda$, et l'arête $\{s, t\}$ a pour image $\{s, t'\}$. Les deux hypothèses du point~1 excluent alors les distances $0$, $1$ et~$2$.

Point~2. Par l'énoncé du commutant, $f$ est un scalaire $c$, ou bien $R$ est exceptionnel et $f = c\sigma$. Si $f = c$, $f \neq \mathrm{id}$ donne $c \neq \pm 1$. Si $cx = \pm x$, on applique $\cdot \wedge y$ : $c = \pm 1$, exclu. On a $x \wedge cx = 0 \neq \pm e$, puisque $R$ est non nul. Si $x \wedge z = \varepsilon_1 e$ et $z \wedge cx = \varepsilon_2 e$, avec $\varepsilon_i = \pm 1$, alors $-c\varepsilon_1 e = \varepsilon_2 e$, et $c = \pm 1$ en simplifiant par $e$. Si $f = c\sigma$ et $2 = 0$, $\sigma$ est l'identité et l'on est dans le cas précédent. Supposons $2 \neq 0$, de sorte que $f(\dot x) = (c(x + 2y))^{\cdot}$ avec $2c = 2$. Si $c(x + 2y) = \pm x$, on applique $x \wedge \cdot$ : $2 = 0$, exclu. On a $x \wedge c(x + 2y) = 2c = 2$ ; si $2 = \pm e$, $2$ est inversible, et $2 \cdot 2^{-1} \in \{0, 2\}$ donne $1 = 0$ ou $1 = 2$, impossible dans un anneau non nul. Soit enfin $z$ voisin de $\dot x$ et de $f(\dot x)$, avec $x \wedge z = \varepsilon_1 e$ et $b = z \wedge y$. Alors $z \wedge c(x + 2y) = c(-\varepsilon_1 e + 2b)$, avec $2b \in \{0, 2\}$ et $2 = 2e$ ; comme $4 = 0$, $-\varepsilon_1 e + 2b = \pm e$ dans tous les cas, et l'égalité $c(\pm e) = \varepsilon_2 e$ donne $c = \pm 1$, donc $f = \sigma$. Réciproquement, $x \wedge ey = e$ et $ey \wedge (x + 2y) = -e$.

Points~3 et~4. Sur un anneau semi-local, deux sommets quelconques sont joints par un chemin de longueur~$3$ formé d'arêtes de type $e$ (énoncé des pages~19 et~20). Sur $\mathbf Z/n$, $n \geq 2$, l'anneau est fini et non nul, et l'on applique le point~2 aux scalaires.
\end{proof}

\begin{remarque}
La partie abstraite de la piste est démontrée dans le cadre du graphe de classes, sous la forme : pas de point fixe, pas de voisin, et un voisin commun force l'égalité des étoiles. Elle n'utilise que la transitivité de $H$ sur les arcs et la commutation de $\lambda$ à $H$ ; ni la simple transitivité, ni la condition d'homothétie, ni la structure de surface n'interviennent. L'exclusion de la distance~$1$, que la page attribue aux stabilisateurs (lecture incertaine), demande que $s$ ait au moins deux voisins. Le passage de \q{même étoile} à \q{octaèdre} est le lemme du double cône de la page~275 ; le point~1 le remplace par l'hypothèse qu'aucun autre sommet n'a l'étoile de $s$, et l'encadré suivant le démontre, ce qui donne l'énoncé de la page sous sa forme propre. La page parle de $\lambda^{-1}s$ ; comme $\lambda^{-1}$ commute aussi à $H$, cela revient au même, et l'énoncé vaut pour un sommet comme pour tous (\q{c'est kif-kif}).

L'énoncé de la page est celui de l'encadré non vérifié ci-dessous ; le cadre abstrait du point~1 et l'application au modèle des points~2 à~4 sont de l'édition. Dans le modèle, l'énoncé tient sur tout anneau commutatif non nul pour les distances $0$, $1$ et~$2$, pour toute application qui commute à $\mathrm{SL}(2, R)$ et pour tout type $\pm e$ ; pour les scalaires le calcul est direct ($x \wedge \mu x = 0$, et $\mu e = \pm e$ force $\mu = \pm 1$), sans argument de stabilisateur. L'exception de la distance~$2$ est $\sigma$, et elle seule. Sur $\mathbf Z/n$ elle ne se produit que pour $n = 4$, où $\sigma$ est l'antipodie de l'octaèdre et où les scalaires sont triviaux. Sur un autre anneau exceptionnel avec $2 \neq 0$, par exemple $\mathbf Z/4 \times \mathbf F_2$, $\sigma$ est aussi à distance~$2$ ; un calcul hors de Lean, à partir du polygone de l'étoile $k \sim k \pm 1$ indexé par $R$, montre que l'étoile y est formée de deux cycles de longueur~$4$ ; le polyèdre n'est donc pas une surface, et l'exemple ne contredit pas la page. Pour $e = 1$ et $n \geq 5$, le point~4 est le théorème~9 de Singerman et Strudwick sur les pôles de la carte de Farey modulo~$n$ \cite{singermanstrudwick2020}. Le théorème~8.2 d'Alderliefste \cite{alderliefste2612a} donne la forme abstraite de la page~188 : le graphe tordu a un triangle si et seulement si l'homothétie déplace les sommets d'au plus~$3$, la distance valant alors $0$, $2$ (antipodie de l'octaèdre) ou~$3$. Sa proposition~8.4 construit une surface régulière de genre~$14$, de groupe $\mathrm{PSL}_2(\mathbf F_{13})$, avec une involution qui commute au groupe et déplace les sommets de~$7$ : la condition a) de la page~187 ne découle pas des autres. Ce texte a été produit par une IA et n'a été vérifié par aucun humain, de son propre aveu. Ces deux points sont vérifiés en Lean (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/pull/110}{GrothendieckArchivesProofs~\#110}).
\end{remarque}

\noindent\emph{L'idée.} Deux sommets distincts de même étoile apparaissent, dans l'étoile de chacun de leurs voisins communs, comme deux sommets d'un polygone qui ont les mêmes voisins ; cela n'arrive que dans un carré, entre sommets opposés. Toutes les étoiles sont alors des carrés et le polyèdre est l'octaèdre ; hors de lui, l'argument de stabilisateur de l'encadré précédent exclut les distances $1$ et $2$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 187 et 188, homothéties à distance trois\pisteresolue{79-homothety-distance-three}]
Dans un 2-polyèdre régulier triangulé abstrait, deux sommets distincts n'ont la même étoile que dans l'octaèdre (lemme du double cône, page~275). Une homothétie $\lambda \neq \mathrm{id}$ n'envoie donc aucun sommet à distance $1$ ou $2$, l'antipodie de l'octaèdre exceptée, et quand $\lambda^{-1}s$ est à distance au plus $3$ de $s$, cette distance vaut exactement~$3$.
\end{theoreme}
\end{encadre}

\noindent\emph{Forme démontrée.} On prend un 2-polyèdre triangulé régulier sous la forme la plus faible que l'argument utilise : une relation symétrique $A$ sur un ensemble $S$, connexe, telle que l'étoile de chaque sommet porte, pour les arêtes de $A$ qu'elle contient, une structure de polygone d'un même ordre $n \geq 3$ (condition (A2) de la lecture, tous les sommets ayant le même ordre ; (A1) en découle). L'\emph{octaèdre} est le graphe $K_{2,2,2}$ : les sommets $\{0, 1, 2\} \times \{\pm\}$, joints quand leurs premières coordonnées diffèrent.

\begin{encadre}
\begin{theoreme}[Pages 187, 188 et 275, forme de l'édition\pisteresolue{79-homothety-distance-three}]\leavevmode
\begin{enumerate}
\item (Le double cône, page~275.) Dans un tel polyèdre, si deux sommets distincts $s \neq s'$ ont la même étoile $E$, alors $n = 4$, $S = \{s, s'\} \cup E$, et $A$ est isomorphe à l'octaèdre.
\item (Page~188.) Soient $H$, $U_0$, $\sigma$ comme ci-dessus, avec $\sigma^2 \in U_0$, tels que le graphe de classes $H/U_0$ soit un tel polyèdre (il est alors régulier : $H$ est transitif sur ses arcs), et $\lambda \neq 1$ une permutation de $S$ qui commute à $H$. Si $\lambda$ envoie un sommet $s$ à distance au plus~$2$ de $s$, alors $n = 4$, le polyèdre est l'octaèdre, et $\lambda$ est son antipodie : pour tout sommet $y$, $\lambda y \neq y$ et $\lambda y$ a l'étoile de $y$.
\item Hors de l'octaèdre ($n \neq 4$), $\lambda s$ n'est ni $s$, ni un voisin de $s$, ni à distance~$2$ de $s$ : quand $\lambda s$, ou $\lambda^{-1}s$, est à distance au plus~$3$ de $s$, cette distance vaut exactement~$3$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
Point~1 (\texttt{double\_cone}). Un polygone n'a pas de boucle, donc aucun sommet n'est dans sa propre étoile (\texttt{not\_adj\_self}) ; en particulier $s' \notin E$, sinon $s'$ serait dans l'étoile de $s'$. Soit $u \in E$. Par symétrie, $s$ et $s'$ sont dans l'étoile de $u$, qui est un polygone $k \sim k \pm 1$ indexé par $\mathbf Z/n$ ; soient $i$ et $j$ leurs indices. Un sommet de l'étoile de $u$ est voisin de $s$ si et seulement s'il est dans $E$, donc si et seulement s'il est voisin de $s'$ : dans le polygone, $i$ et $j$ ont les mêmes voisins. Le voisin $i + 1$ de $i$ est voisin de $j$ et $i \neq j$, donc $j = i + 2$ ; le voisin $i - 1$ est alors à l'écart $-3$ de $j$, et $-3 = \pm 1$ donne $4 = 0$ ou $2 = 0$ ; comme $n \geq 3$, $n$ divise $4$ et $n = 4$ (\texttt{cyc\_same\_nbrs}, \texttt{eq\_four\_of\_four\_eq\_zero}). L'étoile de $u$ a donc quatre sommets, d'indices $i$, $i + 1$, $i + 2$, $i + 3$ : $s$, $s'$, et deux voisins de $s$, c'est-à-dire deux points de $E$. L'ensemble $\{s, s'\} \cup E$ est ainsi stable par passage à un voisin, et la connexité donne $S = \{s, s'\} \cup E$. Enfin $E$ est un carré $k \sim k \pm 1$ sur $\mathbf Z/4$, dont les sommets non adjacents sont $k$ et $k + 2$ ; on envoie $s, s'$ sur $(0, \pm)$ et les indices $0, 2$ sur $(1, \pm)$, $1, 3$ sur $(2, \pm)$. Les sommets de $E$ sont adjacents à $s$ et à $s'$, et $s$, $s'$ ne le sont pas entre eux : l'adjacence est celle de $K_{2,2,2}$.

Point~2 (\texttt{homothety\_dist\_le\_two}). Par l'énoncé précédent, $\lambda$ n'a pas de point fixe. L'étoile de $s$ a au moins deux sommets, $\varphi(0) \neq \varphi(1)$, de sorte que $\lambda s$ n'est pas voisin de $s$. Il reste le cas d'un voisin commun, où $s$ et $\lambda s$ ont la même étoile ; le point~1 donne $n = 4$ et l'octaèdre. Pour un autre sommet $y = gs$, $g \in H$, on a $\lambda y = g\lambda s$, et $g$ envoie l'étoile de $s$ sur celle de $gs$ et celle de $\lambda s$ sur celle de $g\lambda s$ (\texttt{isArc\_smul\_iff}) : $\lambda y$ a l'étoile de $y$. Point~3 (\texttt{homothety\_dist\_three}) : c'est la contraposée ; pour $\lambda^{-1}$, qui commute aussi à $H$, on applique le même énoncé.
\end{proof}

\begin{remarque}
L'énoncé de la page tient, dans un cadre plus large qu'elle ne le dit : le double cône n'utilise ni l'orientation, ni la régularité au sens des drapeaux, seulement la connexité et l'égalité des ordres des sommets ; sans cette égalité, la même démonstration donne seulement que les sommets de $E$ sont d'ordre~$4$, et le double cône sur un $n$-gone est un contre-exemple pour tout $n \geq 3$, ce qui est la \q{double pyramide} de la page~275. Dans le point~2, seule la transitivité de $H$ sur les arcs sert ; la condition d'homothétie (70~b) et la fidélité (72) n'interviennent pas. Que l'antipodie de l'octaèdre soit effectivement une homothétie, à distance~$2$, est vu dans le modèle sur $\mathbf Z/4$ (\texttt{zmod4\_non\_neighbours}, \texttt{commutant\_dist}), et dans le cadre abstrait par l'encadré suivant. La page dit \q{2-polyèdre régulier triangulé} sans fixer d'axiomes ; la forme retenue ici (étoiles polygonales d'un même ordre, connexité) est celle de l'édition. Le point~3 ne dit pas que la distance est au plus~$3$ : c'est la condition a) de la page, qu'elle pose comme hypothèse, et qui n'est démontrée que sur un anneau semi-local (encadré précédent, point~3).
\end{remarque}

\noindent\emph{L'idée.} Dans l'octaèdre, chaque sommet n'est non adjacent qu'à lui-même et à son antipode : l'antipodie est lue sur le graphe seul, commute donc à toute application injective qui le respecte, et conserve chaque étoile. Elle a ainsi tout d'une homothétie, sauf la fidélité (72) : $t_0$ et $\alpha t_0$ sont deux voisins de $s_0$, et le stabilisateur de $s_0$ envoie l'un sur l'autre.

\begin{encadre}
\begin{theoreme}[Pages 188 et 275, l'antipodie de l'octaèdre, forme de l'édition\pisteresolue{79-homothety-distance-three}]
Soit $A$ une relation sur $S$ et $e : S \simeq \{0, 1, 2\} \times \{\pm\}$ un isomorphisme sur l'octaèdre $K_{2,2,2}$. Soit $\alpha$ l'antipodie, $e\,\alpha\,e^{-1}(i, \varepsilon) = (i, -\varepsilon)$.
\begin{enumerate}
\item Les sommets non adjacents à $y$ sont $y$ et $\alpha y$ ; $\alpha$ est une involution sans point fixe, $\alpha y$ a l'étoile de $y$, et $y$, $\alpha y$ sont à distance~$2$. La condition (H1) vaut : $\{s, t\} \in A \iff \{\alpha s, \alpha^{-1} t\} \in A$. Toute application injective de $S$ dans lui-même qui respecte $A$ commute à $\alpha$, et toute permutation qui envoie chaque sommet sur un autre sommet de même étoile est $\alpha$.
\item Si le graphe de classes $H/U_0$ est l'octaèdre (sans hypothèse sur $\sigma$), $\alpha$ commute à $H$, vérifie la condition d'homothétie (70~b), est distincte de l'identité et stricte ($A_\alpha = A$). Elle ne vérifie pas la fidélité (72) : un élément de $H$ fixe $s_0$ et envoie $t_0$ sur $\alpha t_0$ ; elle n'appartient donc à aucun groupe d'homothéties au sens de (88).
\item Dans le cadre de l'encadré précédent (point~2), une permutation $\lambda \neq 1$ qui commute à $H$ et envoie un sommet à distance au plus~$2$ est l'antipodie de l'octaèdre.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
Point~1 (\texttt{not\_adj\_iff\_octAnti}, \texttt{star\_octAnti}, \texttt{octAnti\_homothety}, \texttt{octAnti\_common\_nbr}, \texttt{octAnti\_comm}, \texttt{eq\_octAnti}). Dans $K_{2,2,2}$, $(j, \eta)$ n'est pas adjacent à $(i, \varepsilon)$ si et seulement si $j = i$, c'est-à-dire si c'est $(i, \pm\varepsilon)$ ; l'adjacence ne dépend que de la première coordonnée, que $\alpha$ conserve, d'où l'égalité des étoiles et (H1), puisque $\alpha^{-1} = \alpha$. Le sommet $(i + 1, +)$ est un voisin commun de $y$ et $\alpha y$. Si $g$ est injective et respecte $A$, $g\alpha y$ n'est pas adjacent à $gy$ et en est distinct, donc c'est $\alpha(gy)$. Si $\lambda y \neq y$ a l'étoile de $y$, $\lambda y$ n'est pas adjacent à $y$, sinon il serait dans sa propre étoile, et c'est $\alpha y$. Point~2 (\texttt{octAnti\_isHomothety}). Les éléments de $H$ respectent les arcs (\texttt{isArc\_smul\_iff}) et agissent injectivement ; $A_\alpha = A$ parce que $\alpha$ préserve chaque étoile (\texttt{twistGraph\_eq\_self}). Les sommets $t_0$ et $\alpha t_0$ sont voisins de $s_0$, et le stabilisateur de $s_0$ est transitif sur ses voisins (\texttt{IsArc.stab\_trans}) ; la fidélité forcerait alors $\alpha = 1$. Point~3 (\texttt{homothety\_dist\_le\_two\_eq}) : l'encadré précédent donne l'octaèdre et que $\lambda y \neq y$ a l'étoile de $y$ pour tout $y$ ; on conclut par le point~1.
\end{proof}

\begin{remarque}
La page excepte \q{l'octaèdre et $\lambda$ = l'antipodisme} sans dire que l'antipodie est une homothétie ; c'est vrai au sens de la condition (H1) des pages~187 et~188, et l'homothétie est même stricte. Mais elle échappe au cadre des pages~242 à~247 : dès que $H$ est transitif sur les arcs de l'octaèdre, la fidélité (72) tombe, et la bijection (88) entre groupes d'homothéties et sous-groupes $T_H$ ne la voit pas. L'existence d'un graphe de classes isomorphe à l'octaèdre (par exemple sous son groupe de rotations, d'ordre~$24$) n'est pas formalisée ; dans le modèle, le cas $\mathbf Z/4$ en tient lieu (\texttt{zmod4\_non\_neighbours}, \texttt{star\_sigma}).
\end{remarque}

\noindent\emph{L'idée.} Un polygone à $n$ sommets ne fixe sa numérotation par $\mathbf Z/n$ qu'au changement $k \mapsto \pm k + c$ près, qui respecte la relation $k \sim k \pm \nu$ : le polygone étoilé d'indice $\nu$ est donc bien défini, et pour $\nu$ inversible c'est le même polygone renuméroté par $k \mapsto \nu k$. Une homothétie qui redessine chaque étoile en polygone étoilé est alors déterminée par cet indice, pris au signe près, sauf si deux sommets ont la même étoile, cas qui ramène à l'octaèdre.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 136 à 140 et 184 à 187, polygones étoilés\piste{79-star-polygon-twist}]
Le groupe $(\mathbf Z/n)^*/\pm 1$ opère sur les structures de polygone d'un ensemble à $n$ éléments. Sous l'axiome To~6, une homothétie agit sur une triangulation en redessinant chaque étoile comme le polygone étoilé d'indice $\nu \in (\mathbf Z/n)^*/\pm 1$, recentré au sommet image, avec $\nu$ indépendant du sommet, et l'on a une injection $Z \hookrightarrow Z'_n$, sauf pour l'octaèdre.
\end{theoreme}
\end{encadre}

\noindent Pour $n \geq 1$ et un ensemble $E$, une \emph{structure de polygone} sur $E$ est une relation de la forme $a \sim b \iff \varphi^{-1}(b) - \varphi^{-1}(a) = \pm 1$, pour une bijection $\varphi : \mathbf Z/n \to E$ ; son \emph{polygone étoilé d'indice $\nu$} est la relation $\varphi^{-1}(b) - \varphi^{-1}(a) = \pm \nu$. Pour un graphe $A$ sur un ensemble $S$, l'étoile $\mathrm{Et}(s)$ est l'ensemble des voisins de $s$, et pour une permutation $\lambda$ de $S$ le graphe tordu $A_\lambda$ joint $u$ et $t$ quand $A$ joint $\lambda^{-1}u$ et $t$ : l'étoile de $\lambda s$ pour $A_\lambda$ est, comme partie de $S$, l'étoile de $s$ pour $A$. L'axiome To~6 pour $(\lambda, \nu)$ demande que $A$ induise un polygone sur chaque étoile et que $A_\lambda$ induise sur $\mathrm{Et}(s)$ le polygone étoilé d'indice $\nu$ de celui de $A$, pour tout $s$.

\begin{encadre}
\begin{theoreme}[Pages 136 à 140 et 184 à 187, forme de l'édition\piste{79-star-polygon-twist}]
Soit $n \geq 3$.
\begin{enumerate}
\item (Le \q{fait mirifique}.) Le polygone étoilé d'indice $\nu$ ne dépend que du polygone, et non de la bijection $\varphi$ ; pour $\nu \in (\mathbf Z/n)^*$ c'est encore un polygone. On obtient une action de $(\mathbf Z/n)^*$ sur les structures de polygone de $E$, dans laquelle $\nu$ et $\nu'$ agissent de même sur un polygone si et seulement si $\nu' = \pm\nu$ : l'action passe à $Z'_n = (\mathbf Z/n)^*/\pm 1$ et y est libre.
\item (Pages~184 à~187.) Deux structures de polygone de $E$ dont les rotations $\varphi(k) \mapsto \varphi(k + 1)$ engendrent le même groupe se déduisent l'une de l'autre par un $\nu \in (\mathbf Z/n)^*$ ; réciproquement, les polygones étoilés d'un polygone ont son groupe de rotations.
\item (To~6.) Si To~6 vaut pour $(\lambda, \nu)$ et pour $(\lambda, \nu')$, et si $S$ n'est pas vide, alors $\nu' = \pm\nu$. Si To~6 vaut pour $(\lambda, \nu)$ et $(\lambda', \pm\nu)$, et si toute arête de $A_\lambda$ et de $A_{\lambda'}$ est dans un triangle, alors $A_\lambda = A_{\lambda'}$ ; si de plus deux sommets distincts de $A$ n'ont jamais la même étoile, alors $\lambda = \lambda'$.
\item (L'indice ne dépend pas du sommet, (29).) Si un automorphisme $g$ de $A$ commute à $\lambda$ et si $A_\lambda$ induit sur $\mathrm{Et}(s)$ le polygone étoilé d'indice $\nu$, il induit sur $\mathrm{Et}(gs)$ celui de même indice. Si ces automorphismes sont transitifs sur $S$, To~6 en un sommet entraîne To~6.
\item (Le modèle.) Sur $\mathbf Z/n$, pour $e, \mu \in (\mathbf Z/n)^*$, le polyèdre $P_{M, \pm e}$ induit un polygone sur chaque étoile, et l'homothétie $T_\mu$ vérifie To~6 avec $\nu = \mu$ ; son graphe tordu est $P_{M, \pm\mu e}$.
\item (Sauf pour l'octaèdre, pages~139, 140 et~275.) Supposons $A$ symétrique et connexe, ses étoiles étant des polygones d'ordre $n$. Si To~6 vaut pour $(\lambda, \nu)$ et $(\lambda', \pm\nu)$ et si toute arête de $A_\lambda$ et de $A_{\lambda'}$ est dans un triangle, alors $\lambda = \lambda'$ ou $A$ est l'octaèdre ($n = 4$, $A \simeq K_{2,2,2}$) ; en particulier $\lambda = \lambda'$ dès que $n \neq 4$. L'exception est effective : sur $\mathbf Z/4$, dans $P_{M, \pm e}$, l'antipodie $\sigma$ et l'identité vérifient toutes deux To~6 avec $\nu = 1$, leurs graphes tordus sont triangulés, et $\sigma \neq 1$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
Point~1. Si deux bijections $\varphi$ et $\psi$ définissent le même polygone, $f = \psi^{-1}\varphi$ est une permutation de $\mathbf Z/n$ qui envoie $k$ et $k + 1$ sur deux éléments d'écart $\pm 1$. Posons $d = f(1) - f(0) = \pm 1$ ; par récurrence $f(k) = dk + f(0)$ : si $f(k) = dk + f(0)$ et $f(k + 1) = d(k + 1) + f(0)$, alors $f(k + 2)$ vaut $f(k + 1) \pm d$, et la valeur $f(k + 1) - d = f(k)$ est exclue par l'injectivité, puisque $2 \neq 0$ dans $\mathbf Z/n$ pour $n \geq 3$. Les automorphismes du $n$-gone sont donc les $k \mapsto \pm k + c$ (\texttt{affine\_of\_adj}), et la condition $\psi^{-1}(b) - \psi^{-1}(a) = \pm\nu$, multipliée par $d = \pm 1$, équivaut à la même pour $\varphi$ (\texttt{cyc\_congr}). Pour $\nu$ inversible, le polygone étoilé d'indice $\nu$ de $\varphi$ est le polygone de $k \mapsto \varphi(\nu k)$ (\texttt{cyc\_reindex}), d'où l'action (\texttt{twist\_twist}, \texttt{twist\_one}, \texttt{polygonAction}). Le changement de $\nu$ en $-\nu$ ne change rien (\texttt{twist\_neg}). Si l'indice $\nu$ fixe le polygone de $\varphi$, l'arête $\{\varphi(0), \varphi(\nu)\}$ du polygone étoilé est une arête du polygone, donc $\nu = \pm 1$ (\texttt{twist\_eq\_self\_iff}), et l'on conclut par l'action (\texttt{twist\_eq\_twist\_iff}).

Point~2. Si la rotation $\rho_\psi$ est une puissance $\rho_\varphi^m$ (dans un groupe fini, les puissances entières sont des puissances naturelles), alors $\psi(k) = \rho_\psi^k\psi(0) = \varphi(c + mk)$ avec $c = \varphi^{-1}\psi(0)$ ; la bijectivité de $k \mapsto c + mk$ rend $m$ inversible, et $\varphi^{-1}(b) - \varphi^{-1}(a) = m(\psi^{-1}(b) - \psi^{-1}(a))$ donne le polygone de $\psi$ comme polygone étoilé d'indice $m$ de celui de $\varphi$ (\texttt{exists\_twist\_of\_zpowers\_rot}). Réciproquement la rotation de $k \mapsto \varphi(\nu k)$ est $\rho_\varphi^\nu$, et $\rho_\varphi$ en est la puissance $\nu^{-1}$ (\texttt{zpowers\_rot\_reindex}).

Point~3. L'unicité au signe près vient du point~1 appliqué à l'étoile d'un sommet (\texttt{toSix\_unique}). Une arête $\{u, t\}$ de $A_\lambda$ est dans un triangle $\{w, u, t\}$, donc $u$ et $t$ sont dans l'étoile de $w$ pour $A_\lambda$, c'est-à-dire dans $\mathrm{Et}(\lambda^{-1}w)$ ; sur cette étoile $A_\lambda$ et $A_{\lambda'}$ induisent le même polygone étoilé, donc $\{u, t\}$ est une arête de $A_{\lambda'}$, et inversement (\texttt{twistGraph\_eq\_of\_toSix}) : c'est $A_\lambda = A_0^{(\nu)}$. Enfin $A_\lambda = A_{\lambda'}$ dit que $\lambda^{-1}u$ et $\lambda'^{-1}u$ ont la même étoile pour tout $u$, d'où $\lambda = \lambda'$ (\texttt{eq\_of\_toSix}).

Point~4. L'automorphisme $g$ envoie $\mathrm{Et}(s)$ sur $\mathrm{Et}(gs)$ ; comme il commute à $\lambda$, il préserve aussi $A_\lambda$. Il transporte donc la bijection $\varphi$ de l'étoile de $s$ en une bijection $g\varphi$ de l'étoile de $gs$, le polygone de $A$ en celui de $A$ et celui de $A_\lambda$ en celui de $A_\lambda$ (\texttt{toSix\_at\_smul}, \texttt{toSix\_of\_transitive}).

Point~5. Écrivons $\dot x$ avec $x \wedge y_0 = 1$ et posons $y = ey_0$. L'application $k \mapsto (y + kx)^{\cdot}$ est une bijection de $\mathbf Z/n$ sur l'étoile de $\dot x$ : elle est surjective parce que l'étoile est la droite $y + Rx$, à un signe près, et injective parce que $y + kx = -(y + k'x)$ donnerait $2e = 0$ (\texttt{starIndex}). Le graphe tordu $A_{T_\mu}$ joint $\dot u$ et $\dot t$ quand $\mu^{-1}u \wedge t = \pm e$, c'est-à-dire $u \wedge t = \pm\mu e$ : c'est $P_{M, \pm\mu e}$ (\texttt{twistGraph\_scal}). Par le calcul $(y + kx) \wedge (y + k'x) = (k - k')e$ de l'énoncé précédent, $P_{M, \pm\mu e}$ induit sur l'étoile le polygone $k \sim k \pm \mu$ (\texttt{onStar\_adj}) : pour $\mu = 1$, c'est le polygone de $P_{M, \pm e}$ (\texttt{isPolygon\_adj}), et en général son polygone étoilé d'indice~$\mu$ (\texttt{toSix\_scal}).

Point~6. Si deux sommets distincts n'ont jamais la même étoile, le point~3 conclut (\texttt{eq\_of\_toSix}) ; sinon le lemme du double cône (\texttt{double\_cone}) donne $n = 4$ et l'octaèdre (\texttt{eq\_of\_toSix\_or\_octahedron}, \texttt{eq\_of\_toSix\_of\_ne\_four}). Pour l'exception, une permutation qui préserve chaque étoile ne tord pas le graphe, $A_\lambda = A$ (\texttt{twistGraph\_eq\_self}), et vérifie donc To~6 avec $\nu = 1$ (\texttt{toSix\_one\_of\_star\_eq}). Dans un graphe symétrique à étoiles polygonales, toute arête $\{u, t\}$ est dans un triangle : si $t$ a l'indice $k$ dans l'étoile de $u$, le sommet d'indice $k + 1$ convient (\texttt{triangulated\_of\_pol}). Sur un anneau exceptionnel, $\sigma(\dot x)$ a, type par type, les voisins de $\dot x$ (\texttt{same\_star\_iff}), d'où l'égalité des étoiles dans $P_{M, \pm e}$ (\texttt{star\_sigma}) ; enfin $\sigma$ n'a pas de point fixe sur $\mathbf Z/4$, où $2 \neq 0$ (\texttt{sigma\_ne\_scal}), d'où $\sigma \neq 1$ (\texttt{octahedron\_toSix}).
\end{proof}

\begin{remarque}
Les points~1, 3 et~5 démontrent l'énoncé de la page sous la forme suivante : l'action de $Z'_n$ est fidèle, et même libre ; To~6 détermine $\nu$ au signe près ; deux homothéties de même $\nu$ ont le même graphe tordu, et sont égales dès que deux sommets distincts n'ont jamais la même étoile. Deux hypothèses restent explicites. D'abord que toute arête de $A_\lambda$ soit dans un triangle, ce que la page suppose en parlant de triangulation et qu'elle discute aux pages~187 et~188 (condition a)). Ensuite que deux sommets distincts n'aient pas la même étoile, qui remplace \q{sauf pour l'octaèdre} : le point~6 fait ce passage par le lemme du double cône de la page~275 (\texttt{double\_cone}), sous la seule hypothèse de connexité, et montre que l'exception de l'octaèdre est nécessaire. La page dit \q{homomorphisme injectif} ; dans le cadre abstrait, Lean ne démontre que l'injectivité de $\lambda \mapsto \nu$ ; que $\nu(\lambda\lambda') = \nu(\lambda)\nu(\lambda')$ ne découle pas de To~6 par cet argument, car $A_{\lambda\lambda'}$ mêle les étoiles de $s$ et de $\lambda s$. Dans le modèle, $T_\mu \mapsto \mu$ est évidemment multiplicative, et injective modulo $\pm 1$ par \texttt{scal\_eq\_scal\_iff}. Le point~4 démontre l'indépendance par rapport au sommet de la page~187 sous l'hypothèse de transitivité ; l'existence de $\nu$ en un sommet, que la page tire de l'unicité du sous-groupe cyclique d'ordre $n$ dans $G_{0s} \simeq \mathbf D_n$, se ramène par le point~2 à l'égalité des groupes de rotations, que Lean prend comme hypothèse sans la déduire de $G_{0s}$. La question de la page~141, pour les triangulations à sommets d'ordre~$7$, reste ouverte.
\end{remarque}

\rubrique{Non démontré ici} L'isomorphisme de groupes $T_H \simeq Z$ de (81') et le cas $\mathfrak z_H \neq 1$ de (88) ; l'optimalité de la borne~$3$ pour $\mathbf Z/6$ et pour un anneau semi-local quelconque ; la connexité de $SP_M$ pour $\Lambda = \mathbf Z$ ; le caractère de morphisme de groupes de $Z \to Z'_n$ dans le cadre abstrait (pages~139 et~140), et l'existence de $\nu$ en un sommet à partir de la seule structure de $G_{0s} \simeq \mathbf D_n$ (pages~184 à~187) ; la question de la page~141 sur les triangulations dont les sommets sont d'ordre~$7$ ; la distance exactement~$3$ de la page~188 hors des anneaux semi-locaux.
\section[Cote 81 : trois cordes autour d'un triangle]{Cote 81 : trois cordes autour d'un triangle\protect\verifie[\leanblobmain]{Combinatorics/Folder81}}\label{sec:81}

\rubrique{Le feuillet} La cote 81 n'est pas datée de sa main ; l'inventaire la date \q{à partir de 1981}, l'intitule \q{Immersions du disque et de la circonférence}, titre qu'aucun feuillet ne porte, et la range avec la cote~80 (section~\ref{sec:80}) dans le groupe \q{Géométrie et topologie combinatoire}. Les feuillets découpent : un disque le long de cordes, une sphère le long d'un graphe, des points d'un cercle en paquets. Les pages~9 et~11 sont des pages de dessins sans texte, des disques coupés de cordes avec sous chacun un petit graphe (\lot{81}{1}{9}, \lot{81}{1}{11}). La rédaction intitulée \q{Version~II} (pages~31 à~39) en cherche les axiomes.

Une \emph{décomposition binaire} d'un espace $X$ est une paire de parties fermées, les \emph{hémisphères} $\Sigma^+$ et $\Sigma^-$, de réunion $X$, non vides et distinctes (page~31). Une corde d'un disque en donne une : les deux côtés de la corde, chacun avec la corde. Deux décompositions sont \emph{non parallèles} si elles sont distinctes et si l'on peut choisir un hémisphère de chacune sans point commun (page~32, condition~(10)) : ce sont deux cordes qui ne se croisent pas. Le mot \q{non parallèle} est celui de la page ; on dit aujourd'hui \emph{compatibles}. La page~34 montre que le couple d'hémisphères disjoints est alors unique (\lot{81}{2}{34}).

Pour une famille $(\Pi_\alpha)_{\alpha \in A}$ de décompositions deux à deux non parallèles, la page~37 forme l'ensemble $C$ des hémisphères, réunion disjointe des paires $\omega_\alpha$, avec l'involution $\sigma$ qui échange les deux hémisphères d'une même décomposition, et pose (\lot{81}{2}{38})
\[
x < y \iff x \in \omega_\alpha,\ y \in \omega_\beta,\ \alpha \neq \beta \ \text{ et } \ \Sigma^x_\alpha \cap \Sigma^{\sigma y}_\beta = \emptyset. \qquad (26)
\]
Pour deux cordes qui ne se croisent pas, $x < y$ veut dire que l'hémisphère $x$ est du côté $y$ de l'autre corde. La marge ajoute \q{il faut vérifier la transitivité de cette relation}. La page~38 abstrait alors la structure obtenue : un \emph{quartette ordonné} est un ensemble fini $C$ muni d'une involution $\sigma$ sans point fixe et d'une relation d'ordre telles que
\begin{itemize}
\item[a)] $x$ et $y$ sont comparables si et seulement si $\sigma x$ et $y$ ne le sont pas ;
\item[b)] $\sigma$ renverse l'ordre : $x < y$ entraîne $\sigma y < \sigma x$.
\end{itemize}
La condition~b) est biffée sur la page, mais son contenu revient dans le NB qui suit.

\rubrique{Énoncés}

\begin{enonce}[Lecture, pages 34, 37 et 38]
Soit $(\Pi_\alpha)_{\alpha \in A}$ une famille de décompositions binaires d'un ensemble $X$, deux à deux non parallèles. Pour deux d'entre elles, le couple d'hémisphères disjoints est unique. La relation~(26) est un ordre strict sur $C = \coprod_\alpha \omega_\alpha$, $\sigma$ le renverse, et $x$, $y$ sont comparables si et seulement si $\sigma x$, $y$ ne le sont pas : $(C, \sigma, <)$ est un quartette ordonné.
\end{enonce}

\begin{proof}
Si $\Sigma_1^+ \cap \Sigma_2^+ = \emptyset$, alors $\Sigma_1^+ \subset \Sigma_2^-$ et $\Sigma_2^+ \subset \Sigma_1^-$, puisque les hémisphères de chaque décomposition recouvrent $X$. Les couples $(\Sigma_1^+, \Sigma_2^-)$ et $(\Sigma_1^-, \Sigma_2^+)$ se rencontrent donc, en $\Sigma_1^+$ et en $\Sigma_2^+$, qui sont non vides. Si $\Sigma_1^-$ et $\Sigma_2^-$ étaient aussi disjoints, on aurait de même $\Sigma_1^- \subset \Sigma_2^+$ et $\Sigma_2^- \subset \Sigma_1^+$, d'où $\Sigma_1^+ = \Sigma_2^-$ et $\Sigma_1^- = \Sigma_2^+$ : les deux décompositions seraient la même paire, ce que la non-parallélité exclut. C'est l'unicité. Pour la transitivité, $x < y$ donne $\Sigma^x \subset \Sigma^y$ par le même argument, et $y < z$ donne $\Sigma^y \cap \Sigma^{\sigma z} = \emptyset$, donc $\Sigma^x \cap \Sigma^{\sigma z} = \emptyset$. Reste à voir que $x$ et $z$ ne sont pas dans la même paire. Si $z = x$, les couples $(x, \sigma y)$ et $(\sigma x, y)$ seraient tous deux disjoints, contre l'unicité. Si $z = \sigma x$, on aurait $\Sigma^x = \Sigma^x \cap \Sigma^{\sigma z} = \emptyset$. La condition~(26) étant symétrique, $\sigma$ renverse l'ordre. Enfin, pour $x$ et $y$ dans deux paires distinctes, $x$ et $y$ sont comparables quand l'un des couples $(x, \sigma y)$, $(\sigma x, y)$ est le couple disjoint, et $\sigma x$ et $y$ le sont quand c'est l'un des couples $(\sigma x, \sigma y)$, $(x, y)$ : par l'unicité, exactement l'un des deux cas a lieu. Dans une même paire, $y$ vaut $x$ ou $\sigma x$, et $x$ n'est comparable qu'à lui-même. En Lean, ces vérifications portent sur des parties d'un ensemble quelconque.
\end{proof}

\begin{remarque}
La fermeture des hémisphères ne sert pas : la page~38 est un énoncé sur les parties d'un ensemble. La condition~b) ne se déduit pas de~a), ce qui justifie de la poser même si la page la biffe. Sur $\{x, \sigma x, y, \sigma y\}$ avec pour seules relations $x < y$ et $\sigma x < \sigma y$, la condition~a) est satisfaite et $\sigma$ ne renverse pas l'ordre. En Lean, cela se vérifie par énumération.
\end{remarque}

La page~39 énonce alors (\lot{81}{2}{39}) :
\begin{quote}
\emph{Proposition. Soit $(C, \sigma, <)$ un quartette ordonné. Alors pour tout $x \in C$, $C_{\geqslant x} = \{y \in C \mid y \geqslant x\}$ et $C_{\leqslant x} = \{y \in C \mid y \leqslant x\}$ sont totalement ordonnés.}
\end{quote}
La démonstration de la page s'arrête au milieu d'une phrase, sur \q{d'où $\sigma z <$}. Trois cordes disjointes qui entourent un triangle suffisent à réfuter l'énoncé (figure~\ref{fig:81-tripode}).

\noindent\emph{L'idée.} Au-dessus de la calotte $c_1$ se trouvent $c_2'$ et $c_3'$, les grands côtés des deux autres cordes. Aucun n'est du côté de l'autre, puisque chacun contient la calotte que découpe l'autre corde : quand aucune des trois cordes ne sépare les deux autres, les hémisphères au-dessus d'un même élément ne se rangent pas en chaîne.

\begin{encadre}
\begin{contrexemple}[Énoncé de l'édition, page 39]
Soient trois cordes d'un disque, deux à deux disjointes, qui entourent un triangle ; notons $c_1, c_2, c_3$ les calottes qu'elles découpent et $c_1', c_2', c_3'$ les hémisphères complémentaires, qui contiennent le triangle. Les trois décompositions binaires sont deux à deux non parallèles, et leur quartette ordonné est $C = \{c_1, c_2, c_3, c_1', c_2', c_3'\}$, avec $\sigma c_i = c_i'$ et pour seules relations strictes $c_i < c_j'$ pour $i \neq j$. Alors $C_{\geqslant c_1} = \{c_1, c_2', c_3'\}$, et $c_2'$ et $c_3'$ sont incomparables.
\end{contrexemple}
\end{encadre}

\begin{proof}
Deux calottes $c_i$ et $c_j$ distinctes sont disjointes, de sorte que $c_i < \sigma c_j = c_j'$ par~(26). Les autres couples se rencontrent : $c_i'$ et $c_j'$ contiennent le triangle, et $c_i$ rencontre $c_j'$, qui la contient. Il n'y a donc pas d'autre relation, et $c_2' < c_3'$ demanderait $c_2' \cap c_3 = \emptyset$, alors que $c_3 \subset c_2'$. En Lean, la configuration est réalisée de deux façons. Comme famille de décompositions d'un modèle à sept points du disque, le triangle ouvert, les trois cordes et les trois calottes ouvertes, le calcul passe par l'énoncé précédent. Comme quartette abstrait à six éléments, les axiomes et l'incomparabilité sont décidés par énumération.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[pt/.style={circle, fill, inner sep=1.3pt}, lab/.style={font=\scriptsize, inner sep=1pt}]
\begin{scope}
\draw (0,0) circle (1.6);
\foreach \a/\i in {90/1, 210/2, 330/3} {
  \draw ($(\a-55:1.6)$) -- ($(\a+55:1.6)$);
  \node[lab] at (\a:1.25) {$c_\i$};
}
\node[lab] at (0,0) {$T$};
\node[font=\small] at (0,-2.1) {trois cordes};
\end{scope}
\begin{scope}[xshift=4cm]
\node[pt] (o) at (0,0) {};
\foreach \a/\i in {90/1, 210/2, 330/3} \node[pt] (p\i) at (\a:1.1) {};
\foreach \i in {1,2,3} \draw[line width=1.6pt] (o) -- (p\i);
\node[font=\small] at (0,-2.1) {le tripode};
\end{scope}
\begin{scope}[xshift=8.2cm, x=1.1cm, y=1.5cm]
\foreach \i/\x in {1/-1, 2/0, 3/1} {
  \node (b\i) at (\x,-0.6) {$c_\i$};
  \node (t\i) at (\x,0.6) {$c_\i'$};
}
\foreach \i/\j in {1/2,1/3,2/1,2/3,3/1,3/2} \draw (b\i) -- (t\j);
\node[font=\small] at (0,-1.4) {le quartette};
\end{scope}
\end{tikzpicture}
\caption{À gauche, trois cordes disjointes autour du triangle $T$, et leurs calottes $c_1, c_2, c_3$. Au milieu, l'arbre des morceaux : un sommet par morceau, une arête par corde. C'est le tripode ; un tripode en \q{Y} épais figure parmi les graphes que Grothendieck dessine sous ses disques à la page~11 (\lot{81}{1}{11}), et la lecture l'en rapproche. À droite, le diagramme de Hasse du quartette ordonné : $c_1$ est au-dessous de $c_2'$ et de $c_3'$, qui sont incomparables. Figure de l'édition ; le croquis de la page~39 dessine les trois points $x$, $y$, $z$ de la démonstration interrompue (\lot{81}{2}{39}).}
\label{fig:81-tripode}
\end{figure}

Il reste un énoncé plus faible, qui est vrai.

\begin{enonce}[Énoncé de l'édition, page 39]
Dans un quartette ordonné, tout intervalle $[x, z] = \{y \mid x \leqslant y \leqslant z\}$ est totalement ordonné. La condition~a) suffit.
\end{enonce}

\begin{proof}
Soient $x \leqslant y \leqslant z$ et $x \leqslant y' \leqslant z$, avec $y$ et $y'$ incomparables. Par~a), $\sigma y$ et $y'$ sont comparables. Si $\sigma y \leqslant y'$, alors $\sigma y \leqslant z$ : $y$ et $\sigma y$ sont tous deux comparables à $z$, ce que~a) interdit. Si $y' \leqslant \sigma y$, alors $x \leqslant \sigma y$, et $y$ et $\sigma y$ sont tous deux comparables à $x$, ce que~a) interdit aussi.
\end{proof}

\begin{remarque}
La démonstration de la page suit ce chemin : supposant $x < y$, $x < z$ et $y$, $z$ incomparables, elle obtient $\sigma y < z$, puis commence \q{d'où $\sigma z <$}. Dans le contre-exemple, avec $x = c_1$, $y = c_2'$ et $z = c_3'$, on a bien $\sigma y = c_2 < c_3' = z$ et $\sigma z = c_3 < c_2' = y$, sans contradiction : il n'y avait plus rien à trouver. Pour les familles de cordes, $C_{\geqslant x}$ est totalement ordonné pour tout $x$ quand les cordes sont en file, comme des cordes parallèles au sens usuel, et l'arbre des morceaux est alors une chaîne ; l'énoncé de la page vaut dans ce cas, comme le montre l'énoncé suivant. Les quartettes ordonnés sont, dans le vocabulaire d'aujourd'hui, des \emph{pocsets} dont deux murs quelconques sont emboîtés, et ceux-ci sont les ensembles de demi-arbres d'un arbre fini (Dunwoody, Roller) ; l'identification, pour les quartettes finis, est l'énoncé suivant.
\end{remarque}

\begin{enonce}[Énoncé de l'édition, pages 27, 28, 38 et 39 : les quartettes ordonnés finis sont les arbres finis]\verifie[\leanblobmain]{Combinatorics/Folder81Trees}\leavevmode
Pour un arbre $G$ et une arête orientée $d = (u, v)$, le demi-arbre de $d$ est l'ensemble des sommets que $v$ atteint encore une fois l'arête $uv$ retirée.
\begin{enumerate}
\item Les arêtes orientées d'un arbre quelconque, fini ou non, avec le renversement pour $\sigma$ et l'inclusion stricte des demi-arbres pour $<$, forment un quartette ordonné ; deux demi-arbres sont emboîtés, et un demi-arbre détermine son arête orientée.
\item (Pages 27 et 28, cas $U_s = \{s\}$, $E_a = \varnothing$) Deux arêtes distinctes d'un arbre donnent des décompositions binaires non parallèles de l'ensemble des sommets, dont les hémisphères sont les demi-arbres.
\item Tout quartette ordonné fini $(C, \sigma, <)$ est le système des demi-arbres d'un arbre fini : il existe un arbre fini $G$ et une bijection $\varphi$ de $C$ sur ses arêtes orientées, avec $\varphi(\sigma x) = \varphi(x)^{-1}$ et $x < y$ si et seulement si le demi-arbre de $\varphi(x)$ est strictement contenu dans celui de $\varphi(y)$.
\item Cet arbre est unique à isomorphisme près : deux arbres finis qui réalisent le même quartette sont isomorphes, et un arbre fini se retrouve à partir du quartette de ses demi-arbres.
\item (Cordes en file) Pour la chaîne à $n + 1$ sommets, les demi-arbres sont les segments initiaux et finaux, et $C_{\geqslant x}$, $C_{\leqslant x}$ sont totalement ordonnés pour tout $x$ : la proposition de la page~39, fausse en général, vaut dans ce cas.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Le demi-arbre de $d^{-1}$ est le complémentaire de celui de $d$. Deux demi-arbres $H_d$, $H_f$ sont emboîtés : l'une des parties $H_d$, $H_d^{\mathrm c}$ est contenue dans l'une des parties $H_f$, $H_f^{\mathrm c}$, par l'acyclicité appliquée aux chemins qui évitent l'arête de $f$. Un système emboîté de parties, stable par complémentaire, est un quartette ordonné pour l'inclusion stricte. (2) Les hémisphères sont deux demi-arbres, et deux arêtes distinctes en donnent quatre deux à deux distincts. (3) C'est la construction de Roller, qui pour des murs emboîtés est l'arbre de Dunwoody : les sommets sont les parties de $C$ qui choisissent un élément dans chaque paire $\{x, \sigma x\}$ et sont stables vers le haut, deux d'entre elles étant voisines quand l'une se déduit de l'autre en retournant une seule paire. L'élément $x$ va du sommet retourné à travers $x$ vers le sommet $\{y \mid x \leqslant y \text{ ou } \sigma y < x\}$. (4) À un sommet d'un arbre fini qui réalise le quartette, on associe l'ensemble des éléments de $C$ dont le demi-arbre le contient : c'est un sommet de l'arbre de~(3), et cette application est un isomorphisme. (5) Calcul direct sur la chaîne.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{IsNested.isQuartette}, \texttt{isQuartette\_halfTree}, \texttt{edgeDecomp\_nonParallel}, \texttt{exists\_tree}, \texttt{ultraGraph\_isTree}, \texttt{nonempty\_iso\_ultraGraph}, \texttt{nonempty\_iso\_self}, \texttt{nonempty\_iso\_of\_realizations}, \texttt{path\_upper\_comp} et \texttt{path\_lower\_comp} dans \href{\leanblobmain/Combinatorics/Folder81Trees.lean}{\texttt{Folder81Trees.\allowbreak{}lean}}. Les pages n'énoncent pas cette identification : tout l'énoncé est un complément de l'édition, sauf le point~(2), cas particulier des pages~27 et~28. Ne sont pas démontrés : la réciproque~(3) pour des quartettes infinis, la réalisation topologique qu'annonce l'\q{Inversement} de la page~38, et la réciproque du point~(5), qu'un arbre dont tous les $C_{\geqslant x}$ sont totalement ordonnés est une chaîne.\par\endgroup

Les pages~40 à~52 ne gardent que les extrémités des coupures : des points rangés sur un cercle, un \emph{polygone}. Un \emph{segment} est une partie non vide et propre formée de sommets consécutifs (page~41). Soit $\Sigma$ un ensemble de segments tel que (pages~45 et~46)
\begin{itemize}
\item[($\sigma_1$)] deux éléments de $\Sigma$ qui se rencontrent sont emboîtés ;
\item[($\sigma_2$)] si $A \subsetneq B$ dans $\Sigma$, $A$ ne contient aucune extrémité de $B$ ;
\item[($\sigma_3$)] le résidu $Z = S \smallsetminus \bigcup_{A \in \Sigma} A$ n'est pas un segment.
\end{itemize}
Le \emph{cœur} de $A \in \Sigma$ est $A^* = A \smallsetminus \bigcup_{B \subsetneq A} B$. Les cœurs, avec $Z$, forment une partition non croisée du polygone. La page~47 se demande si la partition redonne la famille, et répond par un NB (\lot{81}{3}{47}) :
\begin{quote}
\emph{NB En fait, avec les seules conditions $\sigma_1$ à $\sigma_3$ sur $\Sigma$, il n'est pas vrai que la connaissance de $\widehat{\Sigma}^*$ redonne $\Sigma$, exemple la relation d'équivalence $R$ avec trois classes $\{a_1, a_1'\}$, $\{b, b'\}$, $\{a_2, a_2'\}$.}
\end{quote}

\begin{enonce}[Grothendieck, page 47]
Sur l'hexagone $a_1, b, a_2, a_2', b', a_1'$, les familles
\[
\Sigma_1 = \bigl\{\{a_1, a_1'\}, \{a_2, a_2'\}, \{a_1, a_1', b, b'\}\bigr\}, \qquad \Sigma_2 = \bigl\{\{a_1, a_1'\}, \{a_2, a_2'\}, \{a_2, a_2', b, b'\}\bigr\}
\]
sont distinctes, satisfont $(\sigma_1)$ à $(\sigma_3)$, recouvrent l'hexagone, et ont la même partition en cœurs $\{a_1, a_1'\}$, $\{b, b'\}$, $\{a_2, a_2'\}$.
\end{enonce}

\begin{proof}
Les paires $\{a_1, a_1'\}$ et $\{a_2, a_2'\}$ sont des arêtes de l'hexagone, et $\{a_1, a_1', b, b'\}$ est le segment $b', a_1', a_1, b$, d'extrémités $b$ et $b'$. Les deux petits segments sont disjoints, le premier est intérieur au grand et le second lui est disjoint : $(\sigma_1)$ et $(\sigma_2)$ sont satisfaites, et la réunion est l'hexagone, de sorte que $Z = \emptyset$, qui n'est pas un segment. Le cœur du grand segment est $\{b, b'\}$, et les deux autres sont leur propre cœur. La famille $\Sigma_2$ est l'image de $\Sigma_1$ par la symétrie qui échange $a_1$ et $a_2$. En Lean, le polygone est $\mathbb Z/6$, et les conditions et les cœurs sont calculés par énumération.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[pt/.style={circle, fill, inner sep=1.3pt}, lab/.style={font=\scriptsize, inner sep=1pt}]
\draw (0,0) circle (1.5);
\foreach \x/\u/\d in {-0.9/a_1/a_1', 0/b/b', 0.9/a_2/a_2'} {
  \pgfmathsetmacro{\y}{sqrt(1.5*1.5-\x*\x)}
  \draw (\x,\y) -- (\x,-\y);
  \node[pt] at (\x,\y) {}; \node[pt] at (\x,-\y) {};
  \node[lab, anchor=south] at (\x,\y+0.05) {$\u$};
  \node[lab, anchor=north] at (\x,-\y-0.05) {$\d$};
}
\end{tikzpicture}
\caption{Les trois cordes parallèles de la page~47, $a_1a_1'$, $bb'$ et $a_2a_2'$ : la partition non croisée en trois paires vient de deux familles de segments, selon que le grand segment entoure la corde $a_1a_1'$ ou la corde $a_2a_2'$. Figure de l'édition ; Grothendieck dessine ce cercle à droite du NB (\lot{81}{3}{47}), et une rangée de disques à quatre cordes parallèles marquée d'un \q{?} à la page~9 (\lot{81}{1}{9}).}
\label{fig:81-cordes}
\end{figure}

\rubrique{Non démontré ici} La correspondance entre cartes sphériques repérées et fonctions de Belyi de la page~2, et l'action de $\mathrm{Gal}(\overline{\mathbb Q}/\mathbb Q)$ de la page~4 ; le dénombrement des morceaux et le lemme de l'arbre de la Version~I (pages~16 à~24) ; la réciproque qu'annonce l'\q{Inversement} de la page~38, que tout quartette ordonné provient d'une famille strictement non parallèle (seul le cas des sommets d'un arbre est démontré, point~(2) ci-dessus) ; les quartettes infinis ; l'équivalence des conditions a) à c') de la page~43 ; l'existence d'au moins deux anglets d'une partition non croisée qui n'est pas grossière (page~49), et l'effeuillage des pages~49 et~50 ; le bilan des faces et du genre de l'attachement de deux arêtes (page~53).
\section[Cote 154 : pseudo-droites, générisations et balayages]{Cote 154 : pseudo-droites, générisations et balayages\protect\verifie{Combinatorics/Folder154}}\label{sec:154}

\rubrique{Le feuillet} La cote 154, \q{[Système de pseudo-droites]} (notes manuscrites, 1983--1984), étudie les positions relatives d'une pseudo-droite ajoutée à un système $\Sigma$ de pseudo-droites d'un plan projectif réel : leurs spécialisations et générisations, la surface cellulaire qu'elles forment, la monodromie des polygones qu'elles découpent, et, dans le lot~8, des balayages de l'arrangement, écrits en diagrammes de fils, en tableaux de permutations et en mots de générateurs.

\rubrique{Conventions} Mathlib n'a ni les arrangements de pseudo-droites ni les matroïdes orientés : les énoncés vérifiés ici sont posés dans des modèles finis écrits pour l'occasion, ou, pour le dernier, dans le plan réel.

\rubrique{Énoncés} Les trois premiers encadrés sont des pistes de la lecture ; les deux derniers sont tirés des dessins du lot~8, redessinés à la machine (\texttt{transcripts/154/drawings/}).

\begin{encadre}
\begin{conjecture*}[Grothendieck, page 18, l'ordre cyclique détermine la position\piste{154-cyclic-order-determines-position}]
Une position relative d'une pseudo-droite ajoutée, autre que les $D_i$ eux-mêmes, est déterminée par l'ordre cyclique, compatible à l'antipodie, dans lequel son revêtement double rencontre les pseudo-droites orientées de~$\Sigma$.
\end{conjecture*}
\end{encadre}
{\small La page écrit \q{il ne devrait pas être difficile de montrer} et ne le démontre pas. Mathlib n'a pas les arrangements de pseudo-droites. On se reportera aux notes de Grothendieck (\lot{154}{1}{18}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 55 à 63, 85 et 86, monodromie diédrale\piste{154-dihedral-monodromy-half-turn}]\nonverifie
Soit $\Sigma$ un système de $n$ pseudo-droites d'un plan projectif réel. Les $2n$-gones $\mathrm{Pol}(D)$ découpés sur le revêtement double d'une pseudo-droite ajoutée $D$ forment un système local sur la surface cellulaire des positions relatives. Le transport le long d'un demi-tour autour d'une position $D = D_i$ est la rotation $t \mapsto t - (n-1)$ de $\mathbf Z/2n\mathbf Z$, et la monodromie $\pi_1 \to \mathbb D_{2n}$, à valeurs dans le groupe diédral d'ordre $4n$, est surjective sur la surface où la traversée des $D_i$ est permise.
\end{theoreme*}
\end{encadre}
{\small L'édition corrige deux fois $\mathbf Z/n\mathbf Z$ en $\mathbf Z/2n\mathbf Z$ (pages 57 et 85), et note que pour $n$ impair la surjectivité demande une réflexion latérale. La surjectivité sans traversée des $D_i$ (pages 85 et 86) n'est pas reprise. Mathlib n'a pas les arrangements de pseudo-droites ni les systèmes locaux sur un complexe cellulaire. On se reportera aux notes de Grothendieck (\lot{154}{3}{55}).\par}

\noindent\emph{L'idée.} La condition de Las Vergnas se vérifie droite par droite, et deux sommets de $D$ ne sont jamais sur une même droite de $\Sigma$ : chaque zéro de $\sigma_D$ se décolle d'un côté, de l'autre, ou reste, indépendamment des autres. Les générisations sont donc les vecteurs de $\{-, 0, +\}^\nu$, et un $0$ en un sommet $z$ se lit comme une coordonnée $z$ qui parcourt $[-1, 1]$, d'où les faces du cube.

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 153, cube des générisations, sous la forme précisée par l'édition\piste{154-generisation-cube}]
Soit $\Sigma$ un arrangement de pseudo-droites, vu comme matroïde orienté de rang~$3$, et appelons \emph{position} d'une pseudo-droite ajoutée une signature $\sigma$ des cocircuits (les sommets de $\Sigma$, au signe près) valide sur chaque droite de $\Sigma$ au sens de Las Vergnas : le long de chaque droite, lue sur son revêtement double, les signes sont de la forme $+ \cdots + \,(0)\, - \cdots -$ au renversement près, avec au plus un $0$, et pas tous nuls. Disons que $\sigma$ est une générisation de $\sigma_D$ si $\sigma = \sigma_D$ partout où $\sigma_D \neq 0$. Si $\sigma_D$ s'annule en exactement $\nu$ sommets, les générisations de $D$ sont exactement les $3^\nu$ choix de signes, $0$ compris, en ces sommets ; ordonnées par la spécialisation, elles forment l'ensemble ordonné des faces du cube $[-1, 1]^\nu$. Les $2^\nu$ générisations stables (sans zéro) en sont les sommets, les $\nu\,2^{\nu-1}$ générisations sous-stables (un seul zéro) les arêtes, l'incidence étant la spécialisation.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Le point est que la condition de Las Vergnas se vérifie droite par droite, et qu'une droite ne porte jamais deux zéros de $\sigma_D$ : deux sommets de $D$ ne sont jamais sur une même droite de $\Sigma$. Sur une droite qui porte un zéro de $\sigma_D$, la suite des signes est $a \cdots a\, 0\, (-a) \cdots (-a)$ ; remplacer ce $0$ par $a$, par $-a$ ou le garder donne encore une suite valide. Sur une droite qui n'en porte pas, rien ne change. Tout choix de signes aux $\nu$ zéros de $\sigma_D$ est donc une position, et les choix aux différents sommets sont indépendants : c'est le \q{décollement} de la page, de chaque côté, en chaque sommet (figure~\ref{fig:154-cube}). La restriction aux zéros de $\sigma_D$ est alors une bijection des générisations de $D$ sur $\{-, 0, +\}^\nu$, qui respecte la spécialisation ($0$ en dessous de $+$ et de $-$). Le vecteur de signes $w$ correspond à la face du cube où la coordonnée $z$ vaut $w_z$ si $w_z \neq 0$ et parcourt $[-1, 1]$ sinon ; une face est contenue dans une autre exactement quand le vecteur de la seconde est une spécialisation de celui de la première, et les vecteurs sans zéro donnent les sommets. Il reste à compter : $2^\nu$ vecteurs sans zéro, et, pour chacun des $\nu$ emplacements du zéro unique, $2^{\nu-1}$ choix de signes ailleurs. L'hypothèse $\nu \geq 2$ n'est pas utile, ni les axiomes d'un arrangement (deux droites se coupent en un sommet, \dots) : l'énoncé vaut pour toute donnée de droites portant des suites de sommets. Lean (\href{\leanblob/Combinatorics/Folder154.lean}{\texttt{Folder154.\allowbreak{}lean}}) définit les arrangements (\texttt{Arrangement}), la condition sur une droite (\texttt{ValidSeq}), les positions (\texttt{IsPosition}) et la spécialisation (\texttt{Spec}), et démontre qu'une droite porte au plus un zéro (\texttt{IsPosition.\allowbreak{}eq\_of\_zero\_on\_line}), l'indépendance (\texttt{IsPosition.\allowbreak{}of\_spec}, \texttt{isPosition\_and\_spec\_iff}), la bijection et l'incidence (\texttt{genEquiv}, \texttt{genEquiv\_spec\_iff}), le cube (\texttt{cubeFace\_subset\_iff}, \texttt{cubeFace\_eq\_singleton}) et les comptes (\texttt{card\_gen}, \texttt{card\_gen\_stable}, \texttt{card\_gen\_substable}). La page énonce le résultat sans justification ; l'indépendance est celle que proposait la lecture. Ne sont pas démontrés : le même énoncé pour des pseudo-droites topologiques, qui demanderait le théorème de représentation de Folkman--Lawrence ; la tension avec la page~150 pour $\nu \geq 3$ (les $2\nu$ positions sous-stables incidentes à un sommet de la surface $X^*$ contre les $\nu\,2^{\nu-1}$ arêtes du cube) ; le contraste avec une droite passant par $\nu$ sommets d'un arrangement de droites, qui n'a que $2\nu$ perturbations stables ; la question de la même page. On se reportera aux notes de Grothendieck (\lot{154}{8}{153}).\par}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, pt/.style={circle, fill, inner sep=1.2pt}, lab/.style={font=\scriptsize, inner sep=1pt}]
\coordinate (v1) at (1.2,0); \coordinate (v2) at (3.6,0);
\foreach \v in {v1,v2} { \draw[black!55] ($(\v)+(-0.8,-1.2)$) -- ($(\v)+(0.8,1.2)$); \draw[black!55] ($(\v)+(-0.8,1.2)$) -- ($(\v)+(0.8,-1.2)$); }
\draw[very thick] (-0.2,0) -- (5,0); \node[lab, right] at (5,0) {$D$};
\node[pt] at (v1) {}; \node[pt] at (v2) {};
\node[lab] at ($(v1)+(0,-0.45)$) {$v_1$}; \node[lab] at ($(v2)+(0,-0.45)$) {$v_2$};
\begin{scope}[xshift=8cm]
\fill[black!6] (-1.3,-1.3) rectangle (1.3,1.3);
\draw[thick] (-1.3,-1.3) rectangle (1.3,1.3);
\foreach \x/\sx in {-1/-,1/+} \foreach \y/\sy in {-1/-,1/+} { \node[pt] at ({1.3*\x},{1.3*\y}) {}; \node[lab] at ({1.75*\x},{1.6*\y}) {$(\sx,\sy)$}; }
\node[lab] at (0,1.55) {$(0,+)$}; \node[lab] at (0,-1.55) {$(0,-)$};
\node[lab] at (1.75,0) {$(+,0)$}; \node[lab] at (-1.75,0) {$(-,0)$};
\node[lab] at (0,0) {$(0,0)$};
\end{scope}
\end{tikzpicture}
\caption{Le cas $\nu = 2$. La pseudo-droite ajoutée $D$ passe par deux sommets $v_1$, $v_2$ de $\Sigma$. La décoller d'un côté ou de l'autre en chacun d'eux donne les quatre générisations stables, sommets du carré ; la décoller en un seul sommet donne ses quatre arêtes, et $D$ elle-même, de vecteur $(0, 0)$, est le carré entier (grisé). Figure de l'édition ; à la page~153 Grothendieck dessine un fuseau dont le sommet est traversé par $\Delta_1, \dots, \Delta_\nu$ (\lot{154}{8}{153}).}
\label{fig:154-cube}
\end{figure}

\noindent\emph{L'idée.} Chaque échange de deux places voisines change l'ordre d'une seule paire de fils : un mot en les $\sigma_i$ a donc au moins autant de lettres que sa permutation a d'inversions, et il est réduit quand il atteint cette borne, chaque paire n'étant alors croisée qu'une fois. Le reste est un calcul fini : on suit le balayage croisement par croisement et l'on compare ses états aux lignes du tableau.

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 142, 144 et 145, un demi-balayage écrit deux fois\piste{154-sweep-142-144-same}]\verifie[\leanblobmain]{Combinatorics/Folder154Sweep}
Numérotons les places de $1$ à $7$ et notons $\sigma_i$ l'échange des fils aux places $i$ et $i+1$. Le diagramme de fils de la page~142 fait croiser, de haut en bas, les paires $D/E$, $F/G$, $D/G$, $E/G$, $C/G$, $B/G$, $B/C$, $B/E$, $C/E$, $B/D$, $C/D$, $B/F$, $G/A$ : ce sont les croisements du mot $\sigma_4\sigma_6\sigma_5\sigma_4\sigma_3\sigma_2\sigma_3\sigma_4\sigma_3\sigma_5\sigma_4\sigma_6\sigma_1$, qui mène $A\,B\,C\,D\,E\,F\,G$ à $G\,A\,E\,D\,C\,F\,B$. Les dix lignes du tableau de la page~144 sont les états de ce balayage après $0$, $2$, $3$, $4$, $5$, $6$, $7$, $8$, $10$ et $13$ croisements : le diagramme et le tableau sont un même balayage. Le mot est réduit : ses $13$ lettres sont autant que les inversions de $G\,A\,E\,D\,C\,F\,B$, chaque paire croisée l'est une fois, et les huit paires jamais croisées sont $A/B$, $A/C$, $A/D$, $A/E$, $A/F$, $C/F$, $D/F$ et $E/F$. Le mot $\sigma_3\sigma_4\sigma_5\sigma_2\sigma_6\sigma_1\sigma_5\sigma_3$ des huit premiers termes de la page~145 est réduit ; avec le neuvième terme lu $\sigma_6$, les fils $C$ et $F$ se croisent une seconde fois et le mot cesse d'être réduit.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Un mot en les $\sigma_i$ a au moins autant de lettres que la permutation qu'il produit a d'inversions, car l'échange de deux places voisines ne change l'ordre que d'une paire de places (\texttt{inv\_mul\_adjSwap\_le}, \texttt{inv\_run\_le\_length}) ; un mot qui atteint cette borne est donc réduit, aucun mot plus court ne donnant la même permutation (\texttt{isReduced\_of\_inv\_eq}). Le reste est un calcul fini, que le noyau de Lean fait par \texttt{decide} : les paires croisées dans l'ordre (\texttt{pairs\_word142}), l'arrivée (\texttt{run\_word142}), les $13$ inversions (\texttt{inv\_run\_word142}, \texttt{isReduced\_word142}), les paires non croisées (\texttt{uncrossed142\_spec}), les lignes de la page~144 (\texttt{table144\_eq\_states}) ; pour la page~145, $8$ inversions pour $8$ lettres (\texttt{isReduced\_word145\_8}), la paire $C/F$ aux troisième et neuvième croisements (\texttt{word145\_9\_crosses\_CF\_twice}), et le mot $\sigma_3\sigma_2\sigma_1\sigma_4\sigma_3\sigma_6\sigma_5$, de sept lettres, qui donne la même permutation que les neuf premiers termes (\texttt{not\_isReduced\_word145\_9}). Entre deux lignes du tableau, les croisements du diagramme sont ceux que la ligne souligne, faits l'un après l'autre : $D/E$ et $F/G$ de $1'$ à $2'$, $C/E$ et $B/D$ de $8'$ à $9'$, $C/D$, $B/F$ et $G/A$ pour la dernière ligne ; ils portent sur des places disjointes et commutent. Les lignes du tableau et le mot de la page~145 sont ceux de la transcription, qui marque incertains le neuvième terme et les suivants, dans une tache d'encre (\lot{154}{8}{144}, \lot{154}{8}{145}). Les croisements de la page~142 sont lus sur le relevé 08-2, un redessin à la machine superposé au fac-similé, que personne n'a encore relu (\lot{154}{8}{142}). La lecture de la ligne $9'$ comme $A\,G\,E\,C\,D\,B\,F$ (la parenthèse $(A\,G)$ prise pour ces deux lettres dans cet ordre) et la traduction des croisements en mot sont de l'édition ; la convention qui fait agir $\sigma_i$ sur les places, et non sur les lettres, est de la lecture, et avec l'autre la vérification de la page~145 serait différente. L'énoncé de la fiche tient tel qu'il est écrit. N'est pas démontré : que les huit croisements du diagramme de fils des lignes $5'$ à $11'$ de la page~144 (relevé 08-18) soient $B/G$, $B/C$, $B/E$, $B/D$, $C/E$, $A/G$, $B/F$, $C/D$, ses fils n'étant pas identifiés à des lettres ; leur nombre seul est celui du tableau.\par}

\noindent\emph{L'idée.} La somme $Z$ est l'image du cube $[-1, 1]^\nu$ par $a \mapsto c + \sum_i a_i v_i$, où $v_i = (q_i - p_i)/2$, et la symétrie $a \mapsto -a$ du cube donne celle de $Z$. Un sommet $c + \sum_i \varepsilon_i v_i$ est extrémal exactement quand une forme linéaire prend sur chaque $v_i$ le signe $\varepsilon_i$ ; ces vecteurs de signes sont les régions découpées dans le plan dual par $\nu$ droites distinctes passant par l'origine, et il y en a $2\nu$.

\begin{encadre}
\begin{theoreme*}[D'après la page 153, l'ombre du cube est un $2\nu$-gone\pisteresolue{154-cube-shadow-2nu-gon}]\verifie[\leanblobmain]{Combinatorics/Folder154Zonogon}
Soient $[p_1, q_1], \dots, [p_\nu, q_\nu]$, $\nu \geq 1$, des segments du plan $\mathbf R^2$, non réduits à un point, de directions deux à deux non parallèles. Leur somme de Minkowski $Z = [p_1, q_1] + \dots + [p_\nu, q_\nu]$ est symétrique par rapport au point $c = \sum_i (p_i + q_i)/2$ et a exactement $2\nu$ points extrémaux. En particulier, l'image du cube $[-1, 1]^\nu$ par une application linéaire vers le plan qui n'envoie pas deux vecteurs de base sur des vecteurs parallèles est un polygone convexe centralement symétrique à $2\nu$ sommets.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Posons $v_i = (q_i - p_i)/2$ : $Z$ est l'image du cube $[-1, 1]^\nu$ par $a \mapsto c + \sum_i a_i v_i$ (\texttt{sum\_segment\_eq}), et $a \mapsto -a$ donne la symétrie, sans hypothèse (\texttt{zono\_symm}, \texttt{sum\_segment\_symm}). Un point extrémal de $Z$ a toutes ses coordonnées égales à $\pm 1$ : si $|a_k| < 1$, il est le milieu des deux points $x \pm \delta v_k$ de $Z$ (\texttt{coeff\_of\_extreme}). Le sommet $x_\varepsilon = c + \sum_i \varepsilon_i v_i$ est extrémal si et seulement si une forme linéaire $f$ vérifie $\varepsilon_i f(v_i) > 0$ pour tout $i$ (\texttt{extremePoints\_zono}). Si $f$ existe, $x_\varepsilon$ est le seul point de $Z$ où $f$ atteint son maximum (\texttt{le\_ev\_vert}), donc il est extrémal, et deux vecteurs de signes réalisés distincts donnent deux points distincts (\texttt{vert\_injOn}). Sinon, le théorème de séparation (sous la forme de l'alternative de Gordan) fait de $0$ un barycentre $\sum_i \mu_i \varepsilon_i v_i$, à poids $\mu_i \geq 0$ de somme~$1$ ; alors $x_\varepsilon = c + \sum_i \varepsilon_i (1 - \mu_i) v_i$, et la coordonnée $\varepsilon_k (1 - \mu_k)$ d'un $k$ tel que $\mu_k > 0$ est strictement comprise entre $-1$ et $1$ : $x_\varepsilon$ n'est pas extrémal. Cette caractérisation vaut pour des $v_i$ non nuls quelconques ; seul le compte qui suit demande qu'ils ne soient pas parallèles. Les vecteurs de signes réalisés sont les régions de l'arrangement central des droites $f(v_i) = 0$ du plan dual, et il y en a $2\nu$ (\texttt{card\_R}). Par récurrence sur $\nu$ : pour $\nu = 1$, les deux signes sont réalisés par $\pm v_1$. Ajoutons un vecteur $w$. Toute région $t$ des autres vecteurs se prolonge, en déplaçant au besoin la forme le long de $w$ (\texttt{exists\_cons}, \texttt{both\_of\_zero}) ; elle se prolonge des deux façons si et seulement si elle contient $w^\perp$ ou $-w^\perp$, car le segment qui joint une forme réalisant $(t, +)$ à une forme réalisant $(t, -)$ reste dans la région $t$ et coupe la droite $f(w) = 0$ en un multiple non nul de $w^\perp$ (\texttt{eq\_of\_both}). Comme $w$ n'est parallèle à aucun $v_i$, les formes $\pm w^\perp$ ne s'annulent sur aucun $v_i$ et définissent deux régions distinctes (\texttt{pPlus\_ne\_pMinus}) : le compte augmente de~$2$ (\texttt{fibre\_card}). Le théorème réunit les deux parties (\texttt{ncard\_extremePoints\_sum\_segment}). La page écrit seulement, sous les comptes $2^\nu$ et $\nu\,2^{\nu-1}$ du cube des générisations, \q{Produit des diagonales d'un polygone convexe d'ordre $2\nu$}, et dessine au-dessous un contour fermé par huit points sans sommet intérieur, d'après le relevé 08-23, un redessin à la machine que personne n'a relu (\lot{154}{8}{153}). La lecture de cette ligne comme l'ombre du cube, l'énoncé et sa démonstration sont de l'édition. C'est un fait classique, les zonotopes étant les projections des cubes et leurs sommets répondant aux régions de l'arrangement central (G.~M.~Ziegler, \emph{Lectures on Polytopes}, leçon~7) : la piste est réglée, d'où le losange gris. Il est démontré ici pour tout $\nu$. Ne sont pas démontrés : l'identification des $2\nu$ sommets de l'ombre aux perturbations rectilignes stables d'une droite passant par $\nu$ sommets, les $2^\nu - 2\nu$ autres sommets du cube étant les générisations qu'aucune droite ne réalise, ni la lecture de la figure comme un octogone, c'est-à-dire $\nu = 4$.\par}

\begin{encadre}
\begin{theoreme*}[D'après la page 153, dans le modèle de l'encadré du cube ; énoncé d'Alderliefste \cite{alderliefste2612d}, théorème~A, pour $n \leq 7$\piste{154-generisation-cube}]\footnote{Preuve vérifiée : \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Literature/Combinatorics/Alderliefste2612_00475ContactCounts.lean}{\texttt{\detokenize{Literature/Combinatorics/Alderliefste2612_00475ContactCounts.lean}}}.}
Dans l'arrangement alterné de $n$ pseudo-droites, $3 \leq n \leq 7$, soit $c_j(n)$ le nombre de positions d'une pseudo-droite ajoutée passant par exactement $j$ sommets, au renversement près. Alors $c_j(n) = 0$ pour $2j > n$,
\[
c_j(n) = n\, 2^{n-2j-3}\, \frac{(n-j-2)!}{j!\,(n-2j)!}\, (n^2 + 3n - 6j - 4) - n\,[j = 0],
\]
et le polynôme $F_n = \sum_j c_j(n)\, t^j$ vérifie $F_n(-1) = 1 - n$ et $F_n'(-1) = n(n-1)$. Par exemple $F_6 = 74 + 132t + 57t^2 + 4t^3$ et $F_7 = 169 + 336t + 189t^2 + 28t^3$.
\end{theoreme*}
\end{encadre}

{\small Les positions sont celles de l'encadré du cube, signatures de Las Vergnas valides sur chaque droite, et l'arrangement alterné est la lecture du chirotope qui vaut $+1$ sur les triples croissants. Le renversement $\sigma \mapsto -\sigma$ est une involution sans point fixe des positions, d'où le facteur~$\tfrac12$. Les comptes viennent d'une recherche exhaustive élaguée, dont l'exactitude est démontrée, évaluée par le noyau. Les énoncés sont ceux d'Alderliefste \cite{alderliefste2612d}, texte produit par une IA et vérifié par aucun humain, qui s'appuie sur la page~153 (les positions par $\nu$ sommets) et sur la page~119 ($\chi = s_0 - s_1 + s_2 = 1 - g$). Non démontrés ici : que le chirotope alterné est réalisable, le théorème~A pour $n \geq 8$, et la surface des positions relatives de son théorème~E.\par}
\section[Cote 85 : représentations de $G_2$ et de $\mathbb D_\infty$ dans $\mathrm{PGL}_2$, rotation d'ordre 5]{Cote 85 : représentations de $G_2$ et de $\mathbb D_\infty$ dans $\mathrm{PGL}_2$, rotation d'ordre 5\protect\verifie{Geometry/Folder85}}\label{sec:85}

\rubrique{Le feuillet} La cote 85, \emph{2-polyèdres et 1-polygônes : notes manuscrites (s.d.)}, du groupe \q{Géométrie et topologie combinatoire}, étudie les polygones et polyèdres réguliers réalisés dans une forme de $\mathrm{PGL}_2$ sur une base quelconque, au moyen d'un seul invariant $A$. Pour $\mathrm{PGL}_2$, la lecture le donne par $A(v) = (\mathrm{Tr}\, v)^2/\det v - 2$ pour un relèvement $v \in \mathrm{GL}_2$ (pages~23 et~27, \lot{85}{2}{23}, \lot{85}{2}{27}). La page~30 dit qu'un élément est d'ordre~$5$ en tout point si et seulement si $\alpha^2 + \alpha - 1 = 0$, hors caractéristique~$5$ (\lot{85}{2}{30}). La page~10 énonce le cas de l'icosaèdre avec un facteur $\mathbf Z/2$ et la marge \q{laisser tomber $\mathbf Z/2$ dans l'énoncé} (\lot{85}{1}{10}) ; la page~40 énonce le théorème sans ce facteur : pour une forme $G$ de $\mathrm{PGL}_2$ sur un schéma $S$ et un monomorphisme $\varphi : \mathfrak A_5 \to G$, $\alpha(\varphi) = A(\varphi(\pi))$, $\pi$ un $5$-cycle, satisfait $\alpha^2 + \alpha - 1 = 0$, la catégorie des $(G, \varphi)$ est rigide, et le foncteur des classes d'isomorphisme est \q{représentable par $M = \mathrm{Spec}\,\mathbf Z[T]/(T^2 + T - 1)$} (\lot{85}{2}{40}). Le calcul qui porte ce théorème est démontré ici, sur tout anneau commutatif, ainsi qu'un modèle explicite des relations de l'icosaèdre.

Le théorème de la page~4 (\lot{85}{1}{4}) porte sur le groupe $G_2 = \langle \tau_0, \tau_1, \tau_2 \mid \tau_i^2, (\tau_0\tau_2)^2\rangle$, avec $\rho_0 = \tau_0\tau_1$ et $\rho_1 = \tau_1\tau_2$. Pour un homomorphisme $\varphi$ de $G_2$ dans une forme de $\mathrm{PGL}_2$ sur $S$ tel qu'en tout point $\rho_0^2 \neq 1$, $\rho_1^2 \neq 1$ et $\rho_0\rho_1 \neq \rho_1\rho_0$, la page énonce trois choses : 1)~les invariants $\alpha_0 = A(\varphi(\rho_0))$, $\alpha_1 = A(\varphi(\rho_1))$ sont tels que $(\alpha_0 + 2)(\alpha_1 + 2)(\alpha_0 + \alpha_1)$ est inversible ; 2)~le foncteur $\varphi \mapsto (\alpha_0, \alpha_1)$ est pleinement fidèle, c'est-à-dire que le centralisateur de l'image est trivial et que deux objets de mêmes invariants sont isomorphes ; 3)~tout couple admissible provient d'un $\varphi$. La lecture en tire que l'espace de modules est l'ouvert de $\mathbb A^2_{\mathbf Z}$ complémentaire des trois droites $\alpha_0 = -2$, $\alpha_1 = -2$, $\alpha_0 + \alpha_1 = 0$. La démonstration des pages~5 et~6 renvoie à des \q{généralités} absentes du dossier (\lot{85}{1}{5}, \lot{85}{1}{6}). Le corollaire des pages~6 et~7 prescrit les ordres de $\rho_0$ et $\rho_1$ par $\Psi_{\nu_i}(\alpha_i) = 0$, avec $\nu_i$ inversible si $\nu_i$ n'est pas premier (\lot{85}{1}{7}). Les pages~8 à~10 traitent les trois cas finis (\lot{85}{1}{8}). On démontre ici les calculs de traces et la rigidité sur tout anneau, la conjugaison sur un corps qui contient une racine de $T^2 - \alpha_0 T + 1$, une forme normale explicite après adjonction d'une telle racine et la traduction des ordres $3$, $4$, $5$ et $6$.

\rubrique{Conventions} $R$ est un anneau commutatif et $g = \begin{pmatrix} a & b \\ c & d \end{pmatrix}$ une matrice de $M_2(R)$ de déterminant $\delta$ inversible ; on note $t = \mathrm{Tr}\, g$ et $A(g) = t^2\delta^{-1} - 2$. On dit que $g$ est \emph{nulle part scalaire} si $b$, $c$ et $a - d$ engendrent l'idéal unité. Un idéal est l'idéal unité si et seulement s'il n'est contenu dans aucun idéal premier ; la condition dit donc que l'image de $g$ dans $\mathrm{PGL}_2(k(s))$ est différente de $1$ en tout point $s$ de $\operatorname{Spec} R$. Comme $5$ est premier, l'image de $g$ est alors d'ordre~$5$ en tout point si et seulement si $g^5$ est scalaire.

\noindent\emph{Conventions pour $G_2$.} Un homomorphisme $G_2 \to \mathrm{PGL}_2(R)$ est donné par trois matrices $\tau_0, \tau_1, \tau_2$ de déterminants $d_0, d_1, d_2$ inversibles, telles que $\tau_0^2$, $\tau_1^2$, $\tau_2^2$ et $(\tau_0\tau_2)^2$ soient scalaires. On note $\rho_0 = \tau_0\tau_1$, $\rho_1 = \tau_1\tau_2$, $\alpha_0 = A(\rho_0)$, $\alpha_1 = A(\rho_1)$, $t_{01} = \mathrm{Tr}(\tau_0\tau_1)$, $t_{12} = \mathrm{Tr}(\tau_1\tau_2)$, $t_{02} = \mathrm{Tr}(\tau_0\tau_2)$, $T = \mathrm{Tr}(\tau_0\tau_1\tau_2)$ et $\Delta = (\alpha_0 + 2)(\alpha_1 + 2)(\alpha_0 + \alpha_1)$. Sur un corps $k$, la condition~$(*)$ de la page~4 s'écrit : $\rho_0^2$ et $\rho_1^2$ ne sont pas scalaires, et il n'existe pas de $\mu \in k$ tel que $\rho_0\rho_1 = \mu\,\rho_1\rho_0$. \q{$(*)$ en tout point} signifie que $(*)$ vaut pour les images des $\tau_i$ dans $M_2(R/\mathfrak m)$, pour tout idéal maximal $\mathfrak m$. Pour $\nu \geq 2$, on dit que $g$ est d'ordre $\nu$ en tout point si $g^\nu$ est scalaire et si $g^m$ est nulle part scalaire pour tout diviseur $m$ de $\nu$ avec $1 \leq m < \nu$.

\rubrique{Énoncés}

\begin{lemme}\label{lem:85-traces}
Soient $\tau_0, \tau_1, \tau_2 \in M_2(R)$ de trace nulle et de déterminants inversibles.
\begin{enumerate}
\item $\alpha_0 + 2 = t_{01}^2 (d_0 d_1)^{-1}$ et $\alpha_1 + 2 = t_{12}^2 (d_1 d_2)^{-1}$.
\item $\rho_0\rho_1 - \rho_1\rho_0 = -T\,\tau_1$.
\item Si $t_{02} = 0$, alors $T^2 = 4 d_0 d_1 d_2 - t_{01}^2 d_2 - t_{12}^2 d_0$, donc $\alpha_0 + \alpha_1 = -T^2 (d_0 d_1 d_2)^{-1}$.
\item Si $t_{02} = 0$, $\Delta$ est inversible si et seulement si $t_{01}$, $t_{12}$ et $T$ le sont.
\end{enumerate}
\end{lemme}

\begin{proof}
(1) $\det \rho_0 = d_0 d_1$ et $A(\rho_0) = t_{01}^2 (d_0 d_1)^{-1} - 2$ par définition. (2) et (3) sont des identités polynomiales entre les coefficients, une fois $\tau_i = \begin{pmatrix} a_i & b_i \\ c_i & -a_i \end{pmatrix}$ ; pour (3), la différence des deux membres est $t_{02}$ multiplié par un polynôme explicite, et Lean la vérifie sous cette forme. Le membre de droite de~(3) est, au signe près, le déterminant de Gram des $\tau_i$ pour la forme $\mathrm{Tr}(XY)$, avec $t_{02} = 0$. En reportant~(3) dans $\alpha_0 + \alpha_1 = t_{01}^2(d_0d_1)^{-1} + t_{12}^2(d_1d_2)^{-1} - 4$, on obtient $-T^2(d_0d_1d_2)^{-1}$. (4) Par~(1) et~(3), $\Delta = -t_{01}^2 t_{12}^2 T^2 \cdot d_0^{-2} d_1^{-3} d_2^{-2}$, et un produit est inversible si et seulement si chaque facteur l'est.
\end{proof}

\begin{enonce}[Page 4, partie 1), les invariants\piste{85-g2-pgl2-moduli-over-z}]
Soient $\tau_0, \tau_1, \tau_2 \in M_2(R)$ de déterminants inversibles, avec $\tau_i^2$ et $(\tau_0\tau_2)^2$ scalaires.
\begin{enumerate}
\item Si $(*)$ vaut en tout point, alors $\tau_0$, $\tau_1$, $\tau_2$ et $\tau_0\tau_2$ sont de trace nulle, et $\Delta = (\alpha_0 + 2)(\alpha_1 + 2)(\alpha_0 + \alpha_1)$ est inversible.
\item Réciproquement, si $\tau_0$, $\tau_1$, $\tau_2$ et $\tau_0\tau_2$ sont de trace nulle et $\Delta$ inversible, alors $(*)$ vaut en tout point.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Fixons un idéal maximal $\mathfrak m$ et travaillons dans $k = R/\mathfrak m$. Si $\tau_0$ y était scalaire, $\rho_0^2 = c^2\tau_1^2$ serait scalaire ; de même pour $\tau_1$ (avec $\tau_0^2$) et pour $\tau_2$ (avec $\rho_1^2 = c^2\tau_1^2$). Si $\tau_0\tau_2 = c$ était scalaire, $c$ serait non nul, $\tau_2\tau_0 = c$ aussi, et $\rho_0\rho_1 = \tau_0\tau_1^2\tau_2$ et $\rho_1\rho_0 = \tau_1(\tau_2\tau_0)\tau_1$ vaudraient tous deux $c\,s$, où $\tau_1^2 = s$ ; cela contredit~$(*)$ avec $\mu = 1$. Les quatre matrices sont donc nulle part scalaires sur $R$, car un idéal qui n'est contenu dans aucun idéal maximal est l'idéal unité. Pour une matrice $g$ nulle part scalaire avec $g^2$ scalaire, Cayley--Hamilton donne $g^2 = (\mathrm{Tr}\,g)\,g - \det g$ ; les coefficients hors diagonale de $(\mathrm{Tr}\,g)\,g$ et la différence de ses coefficients diagonaux sont nuls, donc $\mathrm{Tr}\,g$ annule un idéal égal à l'idéal unité, et $\mathrm{Tr}\,g = 0$. Les quatre traces sont nulles. Revenons dans $k$. Si $t_{01} = 0$, $\rho_0$ est de trace nulle et $\rho_0^2 = -\det\rho_0$ est scalaire ; de même $t_{12} \neq 0$. Si $T = 0$, le lemme~\ref{lem:85-traces}~(2) donne $\rho_0\rho_1 = \rho_1\rho_0$. Les images de $t_{01}$, $t_{12}$ et $T$ sont donc non nulles en tout point, ces trois éléments sont inversibles, et $\Delta$ l'est par le lemme~\ref{lem:85-traces}~(4).

(2) Par le lemme~\ref{lem:85-traces}~(4), $t_{01}$, $t_{12}$ et $T$ sont inversibles, et le restent dans chaque $R/\mathfrak m$. Il suffit donc de montrer $(*)$ sur un anneau non nul où ces trois éléments sont inversibles. On a $T = \mathrm{Tr}(\rho_0\tau_2) = (\rho_{0,00} - \rho_{0,11})\,\tau_{2,00} + \rho_{0,01}\,\tau_{2,10} + \rho_{0,10}\,\tau_{2,01}$, car $\tau_2$ est de trace nulle ; $T$ appartient donc à l'idéal engendré par les coefficients hors diagonale de $\rho_0$ et la différence de ses coefficients diagonaux, et $\rho_0$ est nulle part scalaire. Si $\rho_0^2$ était scalaire, on aurait $t_{01} = \mathrm{Tr}\,\rho_0 = 0$. Même raisonnement pour $\rho_1$, avec $T = \mathrm{Tr}(\rho_1\tau_0)$. Si enfin $\rho_0\rho_1 = \mu\,\rho_1\rho_0$, multiplions à gauche par $\tau_0$ et prenons la trace : $\mathrm{Tr}(\tau_0\rho_0\rho_1) = d_0 d_1 \mathrm{Tr}\,\tau_2 = 0$, et $\mathrm{Tr}(\tau_0\rho_1\rho_0) = t_{01} T$ (identité polynomiale pour des matrices de trace nulle). Donc $\mu\,t_{01}T = 0$, $\mu = 0$, et $\rho_0\rho_1 = 0$, ce qui contredit $\det(\rho_0\rho_1) = d_0 d_1^2 d_2$ inversible.
\end{proof}

\begin{remarque}
Chaque facteur de $\Delta$ répond à une condition de~$(*)$ : $\alpha_0 + 2$ inversible équivaut à $t_{01}$ inversible, c'est-à-dire $\rho_0^2 \neq 1$ ; $\alpha_1 + 2$ à $\rho_1^2 \neq 1$ ; et $\alpha_0 + \alpha_1$, au vu de $\rho_0\rho_1 - \rho_1\rho_0 = -T\tau_1$, à la non-commutation. L'énoncé vaut sur tout anneau, sans hypothèse sur $2$ : en caractéristique~$2$ les involutions sont unipotentes, et $\tau_0$, $\tau_2$ commutent au lieu d'anticommuter, sans que les calculs changent. L'hypothèse \q{$(\tau_0\tau_2)^2$ scalaire} sert à obtenir $t_{02} = 0$ ; sans elle, l'identité~(3) du lemme a un terme en $t_{02}$.
\end{remarque}

\begin{lemme}\label{lem:85-commutant}
Si $X \in M_2(R)$ est nulle part scalaire et $gX = Xg$, il existe $p, q \in R$ avec $g = p + qX$.
\end{lemme}

\begin{proof}
Écrivons $X = \begin{pmatrix} a & b \\ c & d \end{pmatrix}$, $g = \begin{pmatrix} e & f \\ h & k \end{pmatrix}$. La commutation donne $fc = bh$, $b(e - k) = f(a - d)$ et $h(a - d) = c(e - k)$ : les vecteurs $(f, h, e - k)$ et $(b, c, a - d)$ sont proportionnels au sens où leurs mineurs d'ordre~$2$ sont nuls. Soit $r_1 b + r_2 c + r_3(a - d) = 1$. Posons $q = r_1 f + r_2 h + r_3(e - k)$ et $p = e - qa$. Alors $f = f(r_1 b + r_2 c + r_3(a-d)) = qb$ par les relations, de même $h = qc$ et $e - k = q(a - d)$, d'où $g = p + qX$.
\end{proof}

\begin{enonce}[Page 4, partie 2), rigidité]
Soient $\tau_0, \tau_1, \tau_2 \in M_2(R)$ de déterminants inversibles, de trace nulle, avec $t_{02} = 0$ et $\Delta$ inversible. Si $g \in \mathrm{GL}_2(R)$ et $\mu_0, \mu_1, \mu_2 \in R$ vérifient $g\tau_i = \mu_i\,\tau_i g$ pour $i = 0, 1, 2$, alors $g$ est scalaire.
\end{enonce}

\begin{proof}
On a $g\rho_0 = \mu_0\mu_1\,\rho_0 g$, d'où $t_{01} = \mathrm{Tr}(g^{-1}g\rho_0) = \mu_0\mu_1\,\mathrm{Tr}(g^{-1}\rho_0 g) = \mu_0\mu_1 t_{01}$, et $\mu_0\mu_1 = 1$ puisque $t_{01}$ est inversible. De même $\mu_1\mu_2 = 1$ : $g$ commute à $\rho_0$ et à $\rho_1$. Comme $T$ est inversible, $\rho_0$ est nulle part scalaire (démonstration de l'énoncé précédent), et le lemme~\ref{lem:85-commutant} donne $g = p + q\rho_0$. La commutation avec $\rho_1$ donne $q(\rho_0\rho_1 - \rho_1\rho_0) = 0$, soit $qT\tau_1 = 0$ ; en multipliant par $\tau_1$, $qTd_1 = 0$, donc $q = 0$ et $g = p$.
\end{proof}

\noindent\emph{La forme normale.} Pour $\ell, b \in R$, posons
\[
\rho_0^\circ = \begin{pmatrix} \ell & 1 \\ 0 & 1 \end{pmatrix}, \quad
\rho_1^\circ = \begin{pmatrix} 0 & 1 \\ -b & b \end{pmatrix}, \quad
\tau_1^\circ = \begin{pmatrix} b & 1 - \ell - b \\ b(1 - \ell) & -b \end{pmatrix}, \quad
\tau_0^\circ = \rho_0^\circ\tau_1^\circ, \quad \tau_2^\circ = \tau_1^\circ\rho_1^\circ .
\]
La matrice $\rho_0^\circ$ a pour trace $\ell + 1$ et pour déterminant $\ell$, et $A(\rho_0^\circ) = \ell + \ell^{-1}$ ; $\rho_1^\circ$ a pour trace et pour déterminant $b$, et $A(\rho_1^\circ) = b - 2$. La matrice $\tau_1^\circ$ est, à un scalaire près, l'unique matrice de trace nulle orthogonale à $\rho_0^\circ$ et à $\rho_1^\circ$ pour la forme $\mathrm{Tr}(XY)$.

\begin{enonce}[Page 4, partie 3), une forme normale]
Soient $\alpha_0, \alpha_1 \in R$ avec $\Delta = (\alpha_0 + 2)(\alpha_1 + 2)(\alpha_0 + \alpha_1)$ inversible, $\ell \in R$ une racine de $T^2 - \alpha_0 T + 1$ et $b = \alpha_1 + 2$. Alors $\tau_0^\circ$, $\tau_1^\circ$, $\tau_2^\circ$ sont de déterminants inversibles, de trace nulle, avec $\mathrm{Tr}(\tau_0^\circ\tau_2^\circ) = 0$ (de sorte que $(\tau_i^\circ)^2$ et $(\tau_0^\circ\tau_2^\circ)^2$ sont scalaires), $A(\tau_0^\circ\tau_1^\circ) = \alpha_0$, $A(\tau_1^\circ\tau_2^\circ) = \alpha_1$, et $(*)$ vaut en tout point. Pour tout anneau $R$ et tout tel couple, cela s'applique sur $R[\ell] = R[T]/(T^2 - \alpha_0 T + 1)$, libre de rang~$2$ sur $R$.
\end{enonce}

\begin{proof}
On a $\ell(\alpha_0 - \ell) = 1$, donc $\ell$ est inversible. Les traces de $\tau_1^\circ$, $\tau_0^\circ$, $\tau_2^\circ$ et $\tau_0^\circ\tau_2^\circ$ sont nulles par calcul direct. Ensuite $\det\tau_1^\circ = -b\big((1-\ell)^2 + \ell b\big)$ et, comme $\ell^2 + 1 = \alpha_0\ell$, $(1 - \ell)^2 + \ell b = \ell(\alpha_0 + \alpha_1)$ ; ce déterminant est inversible, et $\det\tau_0^\circ = \ell\det\tau_1^\circ$, $\det\tau_2^\circ = b\det\tau_1^\circ$. Comme $\tau_1^\circ$ est de trace nulle, $(\tau_1^\circ)^2 = s$ avec $s = -\det\tau_1^\circ$ inversible, d'où $\tau_0^\circ\tau_1^\circ = s\rho_0^\circ$ et $\tau_1^\circ\tau_2^\circ = s\rho_1^\circ$. L'invariant ne dépend pas du relèvement : $A(\tau_0^\circ\tau_1^\circ) = (\ell + 1)^2\ell^{-1} - 2 = \alpha_0$, car $(\ell + 1)^2 = (\alpha_0 + 2)\ell$, et $A(\tau_1^\circ\tau_2^\circ) = b^2 b^{-1} - 2 = \alpha_1$. Enfin $\Delta$ est inversible, et la partie~(2) de l'énoncé des invariants donne $(*)$ en tout point. Dans $R[T]/(T^2 - \alpha_0 T + 1)$, la classe de $T$ est racine par construction.
\end{proof}

\begin{remarque}
La forme normale demande une racine $\ell$ de $T^2 - \alpha_0 T + 1$. Sur $R$ lui-même, une réalisation dans le $\mathrm{PGL}_2$ déployé n'existe pas toujours : pour $R = \mathbf R$ et $(\alpha_0, \alpha_1) = (-1, c_5)$, elle donnerait un $\mathfrak A_5$ dans $\mathrm{PGL}_2(\mathbf R)$, qui n'en contient pas (cas du critère de Beauville rappelé plus bas, non formalisé ici). D'où les formes de $\mathrm{PGL}_2$ dans l'énoncé de la page~4. Le passage de $R[\ell]$ à une forme sur $R$, par descente le long de $R \to R[\ell]$ en s'appuyant sur la rigidité, n'est pas formalisé.
\end{remarque}

\begin{enonce}[Page 4, partie 2), conjugaison sur un corps]
Soient $K$ un corps et $\tau_0, \tau_1, \tau_2 \in \mathrm{GL}_2(K)$ de trace nulle, avec $t_{02} = 0$ et $\Delta \neq 0$. Soit $\ell \in K$ une racine de $T^2 - \alpha_0 T + 1$ et $b = \alpha_1 + 2$. Il existe $g \in \mathrm{GL}_2(K)$ et $c_0, c_1, c_2 \in K$ tels que $\tau_i g = c_i\, g\tau_i^\circ$ pour $i = 0, 1, 2$. En particulier, deux tels triplets de mêmes invariants $(\alpha_0, \alpha_1)$ sont conjugués dans $\mathrm{PGL}_2(K)$.
\end{enonce}

\begin{proof}
Le lemme~\ref{lem:85-traces} donne $t_{01}$, $t_{12}$, $T$ non nuls. Posons $X = (\ell + 1)t_{01}^{-1}\rho_0$ et $Y = b\,t_{12}^{-1}\rho_1$. On a $\ell \neq 0$, $\ell + 1 \neq 0$ car $(\ell+1)^2 = (\alpha_0 + 2)\ell$, et $b \neq 0$. Alors $\mathrm{Tr}\,X = \ell + 1$, $\det X = (\ell+1)^2 t_{01}^{-2} d_0 d_1 = \ell$, $\mathrm{Tr}\,Y = \det Y = b$, $\mathrm{Tr}(XY)$ est un multiple de $\mathrm{Tr}(\tau_0\tau_1^2\tau_2) = -d_1 t_{02} = 0$, et $\det(XY - YX)$ est un multiple non nul de $\det(T\tau_1) = T^2 d_1$.

Comme $\det(X - \ell) = \ell^2 - \ell(\ell + 1) + \ell = 0$, il existe $v \neq 0$ avec $Xv = \ell v$. Posons $w = -b^{-1}Yv$ et soit $g$ la matrice de colonnes $v$, $w$. Par définition $Yv = -bw$ ; par Cayley--Hamilton, $Y^2 = bY - b$, d'où $Yw = v + bw$. L'identité $XY + YX = (\mathrm{Tr}\,X)Y + (\mathrm{Tr}\,Y)X + \mathrm{Tr}(XY) - \mathrm{Tr}\,X\,\mathrm{Tr}\,Y$ donne $XYv = Yv - bv$, soit $Xw = v + w$. Ces quatre égalités disent $Xg = g\rho_0^\circ$ et $Yg = g\rho_1^\circ$. Si $\det g = 0$, $w$ est proportionnel à $v$, qui est alors vecteur propre commun de $X$ et $Y$ ; $(XY - YX)v = 0$ et $\det(XY - YX) = 0$, ce qui est exclu. En Lean, cette étape passe par les identités $b\,v_i\,\big((XY - YX)v\big)_j \in (\det g)$ modulo les relations, et le choix d'une coordonnée $v_i \neq 0$.

Soit $M = g^{-1}\tau_1 g$. Sa trace est nulle ; $\mathrm{Tr}(M\rho_0^\circ) = \mathrm{Tr}(\tau_1 X)$ est un multiple de $\mathrm{Tr}(\tau_1\tau_0\tau_1) = -d_1\mathrm{Tr}\,\tau_0 = 0$, et de même $\mathrm{Tr}(M\rho_1^\circ) = 0$. Ces trois équations linéaires imposent $M = M_{00}b^{-1}\,\tau_1^\circ$. Enfin $\tau_0 = (-d_1)^{-1}(\ell+1)^{-1}t_{01}\,X\tau_1$ et $\tau_2 = (-d_1)^{-1}b^{-1}t_{12}\,\tau_1 Y$, d'où $\tau_0 g \in K\,g\rho_0^\circ\tau_1^\circ = K\,g\tau_0^\circ$ et $\tau_2 g \in K\,g\tau_1^\circ\rho_1^\circ = K\,g\tau_2^\circ$. Pour deux triplets $\tau$, $\sigma$ de mêmes invariants, avec $g$, $g'$ ainsi obtenus, $h = g g'^{-1}$ vérifie $\tau_i h = c_i c_i'^{-1}\,h\sigma_i$.
\end{proof}

\begin{remarque}
La conjugaison est démontrée sur un corps qui contient $\ell$, par exemple algébriquement clos. Sur un corps quelconque, la rigidité et un argument de descente galoisienne la donneraient aussi ; ce passage n'est pas formalisé, ni la conjugaison sur un anneau local ou une base quelconque. La matrice $\rho_0^\circ$ couvre d'un seul coup le cas semi-simple ($\ell \neq 1$) et le cas unipotent ($\ell = 1$, $\alpha_0 = 2$, possible hors caractéristique~$2$).
\end{remarque}

\begin{enonce}[Pages 6 et 7, 29 à 31, les ordres]
Soit $g \in M_2(R)$ nulle part scalaire, de trace $t$ et de déterminant $d$ inversible, et $\alpha = A(g)$. Définissons $x_0 = 0$, $x_1 = 1$, $x_{n+2} = t x_{n+1} - d x_n$, et $P_0 = 0$, $P_1 = 1$, $P_{n+2} = P_{n+1} - P_n$ pour $n$ pair, $P_{n+2} = (\alpha + 2)P_{n+1} - P_n$ pour $n$ impair.
\begin{enumerate}
\item $g^{n+1} = x_{n+1}\,g - d\,x_n$ ; $g^{n+1}$ est scalaire si et seulement si $x_{n+1} = 0$, et nulle part scalaire si et seulement si $x_{n+1}$ est inversible.
\item $x_{2k+1} = d^k P_{2k+1}(\alpha)$ et $x_{2k+2} = t\,d^k P_{2k+2}(\alpha)$. Donc $g^{2k+1}$ est scalaire si et seulement si $P_{2k+1}(\alpha) = 0$, et, si $t$ est inversible, $g^{2k+2}$ est scalaire si et seulement si $P_{2k+2}(\alpha) = 0$.
\item $P_3 = \alpha + 1$, $P_4 = \alpha$, $P_5 = \alpha^2 + \alpha - 1$, $P_6 = \alpha^2 - 1$, $P_7 = \alpha^3 + \alpha^2 - 2\alpha - 1$.
\item $g$ est d'ordre~$3$ en tout point si et seulement si $\alpha = -1$ ; d'ordre~$4$ en tout point si et seulement si $\alpha = 0$ et $2$ est inversible ; d'ordre~$6$ en tout point si et seulement si $\alpha = 1$ et $6$ est inversible.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Par récurrence, avec $g^2 = tg - d$ : $g^{n+2} = (x_{n+1}g - dx_n)g = (tx_{n+1} - dx_n)g - dx_{n+1}$. Pour $g$ nulle part scalaire, $xg + y$ est scalaire si et seulement si $x = 0$ (argument d'idéal), et nulle part scalaire si et seulement si $x$ est inversible : ses coefficients hors diagonale et la différence diagonale sont $x$ fois ceux de $g$, et un idéal maximal contient $xb$, $xc$, $x(a-d)$ si et seulement s'il contient $x$, ou $b$, $c$ et $a - d$. (2) Par récurrence sur $k$, avec $t^2 = (\alpha + 2)d$ : $x_{2k+3} = t\cdot t d^k P_{2k+2} - d\cdot d^k P_{2k+1} = d^{k+1}\big((\alpha+2)P_{2k+2} - P_{2k+1}\big)$ et $x_{2k+4} = t d^{k+1}P_{2k+3} - d\cdot t d^k P_{2k+2} = t d^{k+1}(P_{2k+3} - P_{2k+2})$. (3) Calcul direct. (4) Ordre~$3$ : $g^3$ scalaire équivaut à $P_3(\alpha) = 0$. Ordre~$4$ : $g^2$ nulle part scalaire équivaut à $x_2 = t$ inversible, et $g^4$ scalaire à $t\,d\,\alpha = 0$, soit $\alpha = 0$ ; alors $t^2 = 2d$, donc $2$ est inversible ; réciproquement $\alpha = 0$ et $2$ inversible donnent $t^2 = 2d$ inversible. Ordre~$6$ : il faut $t$ inversible, $x_3 = d(\alpha + 1)$ inversible et $t d^2(\alpha - 1)(\alpha + 1) = 0$, soit $\alpha = 1$ ; alors $2 = \alpha + 1$ est inversible et $t^2 = 3d$ donne $3$ inversible ; la réciproque est le même calcul.
\end{proof}

\begin{remarque}
La suite $x_n$ est celle du lemme~\ref{lem:85-puissance}, et $P_5 = \Psi_5$ redonne le calcul de l'ordre~$5$. Les valeurs de~(3) sont $\Psi_3$, $\Psi_4$, $\Psi_5$, $\Psi_3\Psi_6$ et $\Psi_7$ : ce sont les $F_n$ de la page~29 pour $n \leq 7$. L'identification $P_n = F_n = \prod_{d \mid n,\, d \geq 3}\Psi_d$ vaut pour tout $n$ : c'est l'énoncé suivant. Le point~(4) confirme la condition~c) du corollaire des pages~6 et~7 pour $\nu = 4$ et $\nu = 6$ : dans $\mathrm{PGL}_2$, l'ordre~$6$ demande $6$ inversible, alors que, dans $\mathrm{SL}_2$, le cas~B) de la page~31 ne demande que $2$ ; un élément de $\mathrm{PGL}_2(k)$ d'invariant $1$ en caractéristique~$3$ a une trace nulle et est une involution. Pour les cas finis des pages~8 à~10, $\Delta(-1, -1) = -2$, $\Delta(0, -1) = -2$ et, si $\alpha^2 + \alpha - 1 = 0$, $\Delta(-1, \alpha) = -1$ : les deux premiers demandent $2$ inversible, le troisième est inversible sur toute base, comme le dit la lecture.
\end{remarque}

\begin{enonce}[Page 29, l'ordre lu sur l'invariant ; dossier~78, pages~115 et~116]
Soient $F_n \in \mathbf Z[U]$ le polynôme du dossier~78, défini par $F_n(T + T^{-1}) = T^{-(n - \epsilon)/2}(T^n - 1)/(T^\epsilon - 1)$, $\epsilon \in \{1, 2\}$ de la parité de $n$, et $\Psi_d$ le polynôme minimal sur $\mathbf Z$ de $2\cos(2\pi/d)$.
\begin{enumerate}
\item $F_n = \prod_{d \mid n,\, d \geq 3} \Psi_d$ pour tout $n \geq 1$ ; en particulier $\Psi_p = F_p$ pour $p$ premier impair (page~115) et $\Psi_4 = F_4 = U$ (page~116).
\item $P_n(a) = F_n(a)$ pour tout $n$ et tout $a$ d'un anneau commutatif, les $P_n$ étant ceux de l'énoncé des pages~6 et~7.
\item (Proposition, 1°) Soit $g \in M_2(R)$ de déterminant inversible, avec $(A(g) + 2)(A(g) - 2)$ inversible. Pour tout $n \geq 0$, $g^n$ est scalaire si et seulement si $F_n(A(g)) = 0$.
\item (Proposition, 2°, avec l'hypothèse \q{$n$ inversible} de la lecture) Sous les mêmes hypothèses et pour $n \geq 3$, $g^n$ est scalaire et l'image de $g$ est d'ordre exactement $n$ dans $\mathrm{PGL}_2(K)$ pour tout homomorphisme $R \to K$ vers un corps si et seulement si $\Psi_n(A(g)) = 0$ et $n$ est inversible dans $R$.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Pour $z \in \mathbf C$, $z \neq 0, \pm 1$, et $w = z + z^{-1}$, la définition donne $z^m(z^\epsilon - 1)F_n(w) = z^n - 1$, $m = (n - \epsilon)/2$, et $z^n - 1 = \prod_{d \mid n}\Phi_d(z)$ ; pour $d \geq 3$, $z^{\varphi(d)/2}\Psi_d(w) = \Phi_d(z)$ (Lehmer), et les degrés s'ajoutent à $m$. Les deux membres coïncident donc sur $\mathbf C \smallsetminus \{\pm 2\}$, qui est infini. Pour $n = p$, le seul diviseur $\geq 3$ est $p$ ; pour $n = 4$, c'est $4$. (2) $F_n$ vérifie la récurrence des $P_n$, $F_{2m+2} = F_{2m+1} - F_{2m}$ et $F_{2m+3} = (U + 2)F_{2m+2} - F_{2m+1}$, avec les mêmes valeurs initiales. (3) $(A(g) - 2)\det g = (a - d)^2 + 4bc$ : $g$ est nulle part scalaire. La trace $t$ vérifie $t^2 = (A(g) + 2)\det g$ et est inversible ; on conclut par le point~(2) de l'énoncé des pages~6 et~7 et par~(2). (4) Sur un corps $K$, écrivons $A(g) = z + z^{-1}$ dans $\overline K$. Par~(3) et la forme close de $F_k$, $g^k$ est scalaire si et seulement si $z^k = 1$, de sorte que $g$ est d'ordre exactement $n$ si et seulement si $z$ est racine primitive $n$-ième de l'unité ; une telle racine force $n \neq 0$ dans $K$, et alors les racines primitives $n$-ièmes sont celles de $\Phi_n$, c'est-à-dire les $z$ avec $\Psi_n(z + z^{-1}) = 0$. Sur $R$, le sens réciproque s'en déduit point par point. Dans le sens direct, $n$ est inversible puisqu'il l'est dans chaque corps résiduel, et $F_n(A(g)) = 0$ par~(3) ; or $F_n = \Psi_n \cdot Q$ avec $Q = \prod_{d \mid n,\, 3 \leq d < n} \Psi_d$, et $Q(A(g))$ est inversible : son annulation dans un corps résiduel y annulerait un $\Psi_d(A(g))$, donc $F_d(A(g))$, et $g^d$ y serait scalaire avec $d < n$. Donc $\Psi_n(A(g)) = 0$ dans $R$ même, sans hypothèse de réduction.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{F\_eq\_prod\_Psi}, \texttt{Psi\_prime\_eq\_F}, \texttt{Psi\_four}, \texttt{chebP\_eq\_eval} et \texttt{isScalar\_pow\_iff\_F} dans \href{\leanblob/Geometry/Folder85Factorisation.lean}{\texttt{Folder85Factorisation.\allowbreak{}lean}}, \texttt{exactOrder\_iff\_of\_field} et \texttt{exactOrder\_everywhere\_iff} dans \href{\leanblob/Geometry/Folder85Order.lean}{\texttt{Folder85Order.\allowbreak{}lean}}.\par\endgroup

\begin{remarque}
La factorisation~(1) et l'identification~(2) sont de l'édition ; la lecture du dossier~78 dit de la première \q{Cette factorisation est de nous}. Le point~(4) n'est pas l'énoncé de la page, qui omet \q{$n$ inversible} : tel qu'écrit, il est faux, puisque modulo~$5$, $\Psi_{15} \equiv \Psi_3^4$ et que, sur $\mathbf F_5$, l'élément d'invariant $\alpha = -1$, d'ordre~$3$, vérifie $\Psi_{15}(\alpha) = 0$ avec $\alpha^2 - 4 = -3$ inversible. Ce contre-exemple, donné par la lecture, n'est pas vérifié en Lean. Seul le $\mathrm{PGL}_2$ déployé est traité, à travers un relèvement $g \in \mathrm{GL}_2(R)$.
\end{remarque}

\begin{enonce}[Pages 10, 30 et 40, l'invariant d'une rotation d'ordre~$5$\piste{85-a5-pgl2-moduli-spec-z-phi}]
Soit $g \in M_2(R)$ de déterminant inversible.
\begin{enumerate}
\item $A(\mu g) = A(g)$ pour tout $\mu \in R^\times$ : $A$ ne dépend que de l'image de $g$ dans $\mathrm{PGL}_2(R)$.
\item Si $g$ est nulle part scalaire et $g^5$ scalaire, alors $A(g)^2 + A(g) - 1 = 0$.
\item Réciproquement, si $A(g)^2 + A(g) - 1 = 0$, alors $g^5$ est scalaire.
\item $A(g^2) = A(g)^2 - 2$ ; en particulier, si $A(g)^2 + A(g) - 1 = 0$, alors $A(g^2) = -1 - A(g)$ (corollaire de la page~40).
\end{enumerate}
\end{enonce}

\begin{lemme}\label{lem:85-puissance}
Pour toute matrice $g \in M_2(R)$, $g^5 = x_5\, g + y_5$, avec $x_5 = t^4 - 3\delta t^2 + \delta^2$ et $y_5 = -\delta(t^3 - 2\delta t)$. Si $\delta$ est inversible, $x_5 = \delta^2\,(A(g)^2 + A(g) - 1)$.
\end{lemme}

\begin{proof}
Par Cayley--Hamilton, $g^2 = t g - \delta$. Si $g^n = x_n g + y_n$, alors $g^{n+1} = (t x_n + y_n) g - \delta x_n$. Partant de $x_1 = 1$, $y_1 = 0$, on trouve $x_2 = t$, $x_3 = t^2 - \delta$, $x_4 = t^3 - 2\delta t$, $y_4 = -\delta(t^2 - \delta)$, puis $x_5 = t^4 - 3\delta t^2 + \delta^2$ et $y_5 = -\delta x_4$. La vérification en Lean se fait coefficient par coefficient. Posons $u = t^2\delta^{-1}$, de sorte que $A(g) = u - 2$. Alors $A(g)^2 + A(g) - 1 = u^2 - 3u + 1$, et $\delta^2(u^2 - 3u + 1) = t^4 - 3\delta t^2 + \delta^2$.
\end{proof}

\begin{proof}[Démonstration de l'énoncé]
(1) $\mathrm{Tr}(\mu g) = \mu t$ et $\det(\mu g) = \mu^2 \delta$, donc $(\mu t)^2 (\mu^2\delta)^{-1} = t^2 \delta^{-1}$.

(2) Écrivons $g^5 = \gamma \cdot 1$. Par le lemme~\ref{lem:85-puissance}, $x_5 g = (\gamma - y_5)\cdot 1$. En lisant les coefficients hors diagonale et la différence des coefficients diagonaux, $x_5 b = x_5 c = x_5 (a - d) = 0$. L'ensemble des $r \in R$ tels que $x_5 r = 0$ est un idéal ; il contient $b$, $c$, $a - d$, donc l'idéal unité, et $x_5 = 0$. Comme $\delta^2$ est inversible, le lemme donne $A(g)^2 + A(g) - 1 = 0$.

(3) Si $A(g)^2 + A(g) - 1 = 0$, le lemme donne $x_5 = 0$ et $g^5 = y_5$.

(4) $\mathrm{Tr}(g^2) = t^2 - 2\delta$ et $\det(g^2) = \delta^2$, d'où $A(g^2) = (t^2 - 2\delta)^2\delta^{-2} - 2 = (u - 2)^2 - 2 = A(g)^2 - 2$. Si $A(g)^2 = 1 - A(g)$, cela vaut $-1 - A(g)$.
\end{proof}

\begin{enonce}[Page 40, un modèle des relations de l'icosaèdre]
Soit $\zeta \in R$ tel que $\zeta^4 + \zeta^3 + \zeta^2 + \zeta + 1 = 0$, et posons
\[
  s = \begin{pmatrix} 0 & -1 \\ 1 & 0 \end{pmatrix}, \qquad p = \begin{pmatrix} \zeta & 1 \\ 0 & \zeta^4 \end{pmatrix}.
\]
Alors $s^2 = -1$, $(sp)^3 = -1$ et $p^5$ est scalaire ; $s$, $p$ et $sp$ sont nulle part scalaires ; $\det p = 1$ et $A(p) = \zeta^2 + \zeta^3$ est racine de $T^2 + T - 1$. C'est le cas en particulier pour $R = \mathbf Z[\zeta_5] = \mathbf Z[X]/(X^4 + X^3 + X^2 + X + 1)$ et $\zeta$ la classe de $X$.
\end{enonce}

\begin{proof}
On a $\zeta^5 - 1 = (\zeta - 1)(\zeta^4 + \zeta^3 + \zeta^2 + \zeta + 1) = 0$, donc $\zeta$ est inversible d'inverse $\zeta^4$, et $\det p = \zeta^5 = 1$. Le calcul direct donne $s^2 = -1$. Le produit $sp = \begin{pmatrix} 0 & -\zeta^4 \\ \zeta & 1 \end{pmatrix}$ a pour trace $1$ et pour déterminant $\zeta^5 = 1$, donc $(sp)^2 = sp - 1$, puis $(sp)^3 = sp(sp - 1) = (sp - 1) - sp = -1$. Ensuite $\mathrm{Tr}\, p = \zeta + \zeta^4$ et $A(p) = (\zeta + \zeta^4)^2 - 2 = \zeta^2 + 2\zeta^5 + \zeta^8 - 2 = \zeta^2 + \zeta^3$. On a $(\zeta^2 + \zeta^3)^2 + \zeta^2 + \zeta^3 - 1 = \zeta^4 + 2\zeta^5 + \zeta^6 + \zeta^2 + \zeta^3 - 1 = \zeta^4 + \zeta^3 + \zeta^2 + \zeta + 1 = 0$, et le point~(3) de l'énoncé précédent donne $p^5$ scalaire. Le coefficient $(0,1)$ vaut $-1$ pour $s$, $1$ pour $p$ et $-\zeta^4$ pour $sp$ ; c'est chaque fois un inversible, et les trois matrices sont nulle part scalaires. Dans $\mathbf Z[X]/(X^4 + X^3 + X^2 + X + 1)$, la classe de $X$ est racine du polynôme par construction.
\end{proof}

\begin{remarque}
Le point~(2) vaut sur tout anneau commutatif, sans hypothèse sur $2$, $3$ ou $5$, ni de réduction. L'exclusion de la caractéristique~$5$ à la page~30 concerne le sens réciproque, l'ordre exact $5$ : en caractéristique~$5$, $T^2 + T - 1 = (T - 2)^2$, et $A(g) = 2$ vaut aussi pour $g = 1$. Avec l'hypothèse \q{nulle part scalaire} et $5$ premier, les points~(2) et~(3) disent qu'un élément nulle part scalaire de déterminant inversible est d'ordre~$5$ en tout point si et seulement si $A(g)^2 + A(g) - 1 = 0$, en toute caractéristique. Dans le modèle, en caractéristique~$5$, $\zeta = 1$ convient, $p$ est unipotent et $A(p) = 2$ : c'est la rotation unipotente que la lecture signale pour $\mathfrak A_5 \simeq \mathrm{PSL}_2(\mathbf F_5)$.
\end{remarque}

\begin{remarque}
Les relations $s^2$, $(sp)^3$, $p^5$ scalaires sont celles du groupe triangulaire de type $(2, 3, 5)$, qui est $\mathfrak A_5$. En tout point, le sous-groupe de $\mathrm{PGL}_2(k(s))$ engendré par les images de $s$ et $p$ est un quotient de $\mathfrak A_5$ différent de $1$, donc isomorphe à $\mathfrak A_5$, ce groupe étant simple. Ce passage n'est pas formalisé. Le modèle est dans le $\mathrm{PGL}_2$ déployé sur $\mathbf Z[\zeta_5]$, et non sur $\mathbf Z[T]/(T^2 + T - 1)$. Sur $\mathbf Q(\sqrt 5)$, corps réel où $-1$ n'est pas somme de deux carrés, le $\mathrm{PGL}_2$ déployé ne contient pas $\mathfrak A_5$ d'après le critère de Beauville (2010) \cite{beauville2010}, que la lecture cite de mémoire (note des pages~36 et~37) : sur un corps $K$ de caractéristique première à l'ordre du groupe, $\mathrm{PGL}_2(K)$ contient $\mathfrak A_5$ si et seulement si $-1$ est somme de deux carrés et $5$ un carré dans $K$ ; un modèle sur $\mathbf Z[\varphi]$ demande donc une forme non déployée, et le théorème de la page~40 porte pour cette raison sur les formes de $\mathrm{PGL}_2$.
\end{remarque}

\noindent\emph{Les représentations de $\mathbb D_\infty$ (pages 16 à 20).} D'après la lecture, la page~17 (\lot{85}{1}{17}) énonce : la catégorie $C$ des $(G, \varphi)$, $G$ forme de $\mathrm{PGL}_2$ sur $S$ et $\varphi : \mathbb D_\infty = \langle \tau_0, \tau_1 \mid \tau_0^2, \tau_1^2 \rangle \to G(S)$ avec $u_s^2 \neq 1$ en tout point, $u = \varphi(\tau_0\tau_1)$, est équivalente à celle des couples $(\alpha, R)$, $\alpha + 2$ inversible et $R$ torseur sous $\mathcal U_{2-\alpha}$, groupe des $\lambda$ avec $1 + \lambda\rho$ inversible et la loi $\lambda + \lambda' + \rho\lambda\lambda'$. La page~19 donne $\underline{\mathrm{Aut}}(G, \varphi) \simeq {}_2\mathcal U_{2-\alpha}$ (\lot{85}{1}{19}). On traite le groupe déployé sur un corps $K$ : une représentation est un couple $t_0, t_1 \in \mathrm{GL}_2(K)$ avec $t_0^2$, $t_1^2$ scalaires et $u^2$ non scalaire, $u = t_0 t_1$. Alors $t_0$ et $t_1$ sont de trace nulle et $\tau = \mathrm{Tr}\, u \neq 0$. On note $d = \det u$ et $\alpha = A(u) = \tau^2/d - 2$.

\begin{enonce}[Pages 16 à 20, sur un corps, énoncé de l'édition\piste{85-dinfty-torsor-classification}]
Soit $K$ un corps.
\begin{enumerate}
\item Deux représentations $(t_0, t_1)$ et $(s_0, s_1)$ sont conjuguées dans $\mathrm{PGL}_2(K)$ si et seulement si elles ont le même invariant, $A(t_0t_1) = A(s_0s_1)$, et si le quotient $\det t_0 / \det s_0$ est un carré de $K^\times$.
\item Il existe une représentation d'invariant $\alpha$ avec $-\det t_0 = \delta$ si et seulement si $\alpha + 2 \neq 0$, $\delta \neq 0$ et $\delta$ est une valeur de la forme $p^2 + (\alpha + 2)pr + (\alpha + 2)r^2$.
\item Si $2 \neq 0$ dans $K$, le centralisateur de $\{t_0, t_1\}$ dans $\mathrm{PGL}_2(K)$ est formé de $1$ et de la classe du commutateur $c = t_0t_1 - t_1t_0$, qui n'est pas scalaire et a pour déterminant $d(2 - \alpha)$. Il a deux éléments si $\alpha \neq 2$, un seul si $\alpha = 2$.
\item Sur $\mathbf Q$, $\big(\mathrm{diag}(1, -1), \bigl(\begin{smallmatrix} 1 & 1 \\ -2 & -1 \end{smallmatrix}\bigr)\big)$ et $\big(\bigl(\begin{smallmatrix} 0 & 1 \\ -1 & 0 \end{smallmatrix}\bigr), \bigl(\begin{smallmatrix} 1 & 0 \\ 2 & -1 \end{smallmatrix}\bigr)\big)$ ont toutes deux $\alpha = -6$ et ne sont pas conjuguées dans $\mathrm{PGL}_2(\mathbf Q)$.
\end{enumerate}
\end{enonce}

\begin{proof}
Pour des matrices de trace nulle, $t_0t_1 + t_1t_0 = \tau$, d'où $t_0 u = (\tau - u) t_0$. Comme $u$ n'est pas scalaire, il a un vecteur cyclique $v$. Dans la base $(v, uv)$, $u$ est la matrice compagnon $C$ de $T^2 - \tau T + d$, et $t_0$, de trace nulle avec $t_0 C = (\tau - C)t_0$, s'écrit $X(p, r) = \bigl(\begin{smallmatrix} p & \tau p + dr \\ r & -p \end{smallmatrix}\bigr)$. On a $-\det t_0 = N(p, r) = p^2 + \tau pr + dr^2$, norme de $w = (p + r\tau) - rC$ dans $K[C]$, et $X(p, r) = X(1, 0)\,w$ avec $X(1, 0)\,z = \bar z\, X(1, 0)$ pour $z \in K[C]$. La conjugaison par $\mathrm{diag}(1, c^{-1})$ remplace $(\tau, d)$ par $(c\tau, c^2d)$ et $r$ par $cr$ : seul $\alpha$ compte.

(1) La trace et le déterminant donnent l'invariance de $A$, et $t_0 g = c_0\, g s_0$ donne $\det t_0 = c_0^2 \det s_0$. Réciproquement, on est ramené à $X(p, r)$ et $X(p', r')$ pour le même $C$, avec $N(p, r) = e^2 N(p', r')$. Posons $y = w\bar w'$ et $f = eN(w')$, de sorte que $N(y) = f^2$. Pour $\theta \in K[C]$, $z = f\theta + \bar y\bar\theta$ vérifie $yz = f\bar z$, d'où $X(p, r)\,z = e\, z\, X(p', r')$ : c'est Hilbert~90 pour $K[C]$, qui peut être un corps, $K \times K$ ou $K[\varepsilon]$. Il reste à trouver un tel $z$ inversible, parmi $\theta = 1$ avec $\pm f$ et $\theta = C$. Pour $\theta = 1$, $\det z = N(w')\,N(w \pm e w')$, et la somme des deux normes est $4e^2N(w')$. Si les deux sont nulles, $2 = 0$ dans $K$ ; alors $N(w + ew') = 0$ donne $pr' = p'r$, $\det z_C = 0$ donne $Q = pp' + \tau pr' + drr' = 0$, et l'identité $Q^2 - N(p, r)N(p', r') = (pr' - p'r)(\cdots)$ donne $e^2N(w')^2 = 0$, ce qui est exclu. On compose enfin les conjugaisons de $t_0$ et de $u$, et celle de $t_1 = t_0^{-1}u$ s'en déduit.

(2) Par la forme normale, $-\det t_0 = N(p, r)$, et la mise à l'échelle $(\tau, d) \mapsto (\alpha + 2, \alpha + 2)$ remplace $r$ par $rd/\tau$. Réciproquement, $t_0 = X(p, r)$ et $t_1 = \delta^{-1} t_0 C$, avec $\tau = d = \alpha + 2$, conviennent.

(3) Si $g t_i = c_i t_i g$, alors $g u g^{-1} = c_0 c_1 u$, et la trace donne $c_0 c_1 = 1$ puisque $\tau \neq 0$. Donc $g$ commute à $u$ et s'écrit $p + qu$. Avec $u t_0 = \tau t_0 - t_0 u$, la relation $g t_0 = c_0 t_0 g$ devient $(p + q\tau - c_0 p)\,t_0 - (q + c_0 q)\,t_0 u = 0$, et $t_0$, $t_0 u$ sont libres. Si $q \neq 0$, alors $c_0 = -1$, $2p + q\tau = 0$ et $g = \frac q2(2u - \tau) = \frac q2\, c$. Inversement, $c$ anticommute à $t_0$ et à $t_1$, et $\det c = 4d - \tau^2 = d(2 - \alpha)$.

(4) On a $\mathrm{Tr}(t_0t_1) = \mathrm{Tr}(s_0s_1) = 2$ et $\det(t_0t_1) = \det(s_0s_1) = -1$. Mais $\det t_0 = -1$, $\det s_0 = 1$, et $-1$ n'est pas un carré dans $\mathbf Q$.
\end{proof}

\begin{remarque}
L'équivalence de la page~17, telle que la lecture la donne, est fausse. Pour $\alpha = -6$, $\rho = 2 - \alpha = 8$ est inversible, $\mathcal U_\rho \simeq \mathbb G_m$ et $H^1(\mathbf Q, \mathbb G_m) = 0$ : $C'$ n'a qu'une classe d'invariant $-6$ sur $\mathbf Q$. Les automorphismes de $\mathrm{PGL}_2$ sur un corps sont intérieurs, et le point~(4) donne deux classes dans $C$. De même, le groupe des automorphismes d'un objet $(\alpha, R)$ de $C'$ est $\mathcal U_\rho(S)$, infini ici, quand la page~19, confirmée par le point~(3), donne ${}_2\mathcal U_\rho \simeq \mu_2$. Les classes du groupe déployé sont repérées par un élément de $K^\times/K^{\times 2} = H^1(K, \mu_2)$, comme on l'attend de torseurs sous ${}_2\mathcal U_\rho$. Enfin \q{$u_s^2 \neq 1$, c'est-à-dire $\alpha + 2$ inversible} n'est pas une équivalence : $t_1 = t_0$ donne $u = 1$ et $\alpha = 2$. Les formes de $\mathrm{PGL}_2$, les bases autres qu'un corps et les torseurs sur $S$ ne sont pas formalisés.
\end{remarque}

\begin{encadre}
\begin{theoreme}[D'après les pages 4 à 7, modules des représentations de $G_2$, reformulation de l'édition\piste{85-g2-pgl2-moduli-over-z}]\nonverifie
Sur un schéma quelconque, les homomorphismes de $G_2$ dans une forme de $\mathrm{PGL}_2$ qui vérifient $(*)$ en toute fibre sont rigides et classés par le couple $(\alpha_0, \alpha_1)$ : leur foncteur des classes d'isomorphisme est représentable par l'ouvert de $\mathbb A^2_{\mathbf Z}$ où $(\alpha_0 + 2)(\alpha_1 + 2)(\alpha_0 + \alpha_1)$ est inversible, complément de trois droites. Imposer les ordres exacts $\nu_0$, $\nu_1$ le découpe par $\Psi_{\nu_i}(\alpha_i) = 0$.
\end{theoreme}
\end{encadre}

\begin{encadre}
\begin{corollaire}[Grothendieck, pages 10 et 40, sous-groupes icosaédraux\piste{85-a5-pgl2-moduli-spec-z-phi}]\nonverifie
Pour tout schéma $S$, le groupoïde des couples $(G, \varphi)$, $G$ forme de $\mathrm{PGL}_2$ sur $S$ et $\varphi : \mathfrak A_5 \to G$ un monomorphisme, est rigide, et $\varphi \mapsto A(\varphi(\pi))$, $\pi$ un $5$-cycle standard, rend son foncteur des classes d'isomorphisme représentable par $\operatorname{Spec} \mathbf Z[T]/(T^2 + T - 1)$. Il se déduit du théorème de la page~4 pour $(\nu_0, \nu_1) = (3, 5)$, où le discriminant est inversible.
\end{corollaire}
\end{encadre}

\rubrique{Non démontré ici} La rigidité de la catégorie des $(G, \varphi)$ et la représentabilité de son foncteur des classes d'isomorphisme par $\operatorname{Spec} \mathbf Z[T]/(T^2 + T - 1)$ (page~40), et l'existence d'un plongement de $\mathfrak A_5$ dans une forme de $\mathrm{PGL}_2$ sur cette base ; pour le théorème de la page~4, le passage des formes de $\mathrm{PGL}_2$ aux matrices de $\mathrm{GL}_2$, qui n'a lieu que localement, la descente de la forme normale de $R[\ell]$ à une forme sur $R$, la conjugaison sur un corps qui ne contient pas $\ell$ et sur une base quelconque, et donc la représentabilité par l'ouvert de $\mathbb A^2_{\mathbf Z}$ ; dans la proposition de la page~29, les formes non déployées de $\mathrm{PGL}_2$, les formes de $\mathrm{SL}_2$, la variante sans hypothèse sur $(\alpha + 2)(\alpha - 2)$ de la marge et le contre-exemple sur $\mathbf F_5$ ; le théorème de la page~31 pour $n$ quelconque ; l'équivalence entre \q{nulle part scalaire} et \q{différent de $1$ en tout point} pour une forme quelconque, et la description de son invariant $A$ comme quotient adjoint (pages~23 à~26) ; l'homomorphisme $\mathfrak A_5 \to \mathrm{PGL}_2(\mathbf Z[\zeta_5])$ défini par le modèle et son injectivité sur les fibres ; les représentations de $\mathbb D_\infty$ sur une base quelconque et dans les formes de $\mathrm{PGL}_2$ (pages~12 à~21), les systèmes de Schwarz (pages~42 à~56), les hyperpolygônes (pages~58 à~73), les polyèdres de caractéristique~$0$ (pages~75 à~80) et les pages~82 à~97.
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 1 à 3, groupoïde fondamental d'un produit fibré\pisteresolue{132-fibre-product-pi2-defect}]\nonverifie
Pour une fibration de Serre $f : X \to S$ et une application $g : Y \to S$, le foncteur $\Pi_1(X \times_S Y) \to \Pi_1(X) \times^2_{\Pi_1(S)} \Pi_1(Y)$ est bijectif sur $\pi_0$ et surjectif sur $\pi_1$, de noyau $\mathrm{Coker}(\pi_2X \times \pi_2Y \to \pi_2S)$ en la composante de base. C'est donc une équivalence quand $X$, $Y$ et $S$ sont asphériques.
\end{theoreme*}
\end{encadre}
{\small Le dernier mot de la page~3, \q{asphériques}, est illisible et restitué par la lecture, qui restreint aussi à la composante de base le calcul du noyau, énoncé sans restriction par la page. Mathlib n'a pas les fibrations de Serre ni le groupe $\pi_2$ à ce niveau. On se reportera aux notes de Grothendieck (\lot{132}{1}{1}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 16 à 20, extensions d'un groupe non connexe ; voir aussi Brown--Mucuk 1994\piste{132-nonconnected-extension-classification}]\nonverifie
Soient $H$ un groupe topologique dont $\pi_0(H) = \mathfrak G$ est discret, et $\tilde H$ une extension de $H$ par $\pi = \pi_1(H^0)$ qui prolonge le revêtement universel de $H^0$. Pour tout groupe discret $N$, non nécessairement abélien, la catégorie des extensions de $H$ par $N$ est équivalente à celle des couples $(\tilde G_0, \varphi)$ formés d'une extension $\tilde G_0$ de $\mathfrak G$ par $N$ et d'un morphisme $\mathfrak G$-équivariant $\varphi : \pi \to \mathfrak z(N)$. L'extension $G$ s'obtient par produit contracté, et $\pi_0(G) \simeq \tilde G_0/\varphi(\pi)$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 16 à 20) : seules les réductions et la construction explicite sont écrites, et les hypothèses de connexité locale sont de l'édition. Brown et Mucuk classent les revêtements des groupes topologiques non connexes par des modules croisés, non ces extensions. Mathlib n'a pas les revêtements universels des groupes topologiques. On se reportera aux notes de Grothendieck (\lot{132}{1}{16}).\par}

\begin{encadre}
\begin{exemple*}[D'après les pages 5 à 8, forme complétée par l'édition, Gr-catégorie périphérique d'une surface\piste{132-peripheral-gr-category}]\nonverifie
Pour une surface compacte orientable à $n \geq 1$ composantes de bord, le $2$-groupe des autoéquivalences du modèle formé de $\pi_1$, des lacets de bord $\ell_i$ et de leurs attaches $\alpha(i)$ a pour $\pi_0$ le groupe des classes d'applications à bord libre, et pour $\pi_1$ zéro, sauf pour le disque ($\mathbf Z$, canoniquement) et le cylindre ($\mathbf Z$, non canoniquement). Sa version à bord fixé a pour $\pi_0$ le groupe des classes d'applications relatif au bord, et un $\pi_1$ toujours nul.
\end{exemple*}
\end{encadre}
{\small La page calcule ces groupes sans les identifier aux groupes de classes d'applications. Cette identification, une forme de Dehn--Nielsen--Baer à plusieurs composantes de bord, est de la lecture et n'est vérifiée que pour $n = 1$. Mathlib n'a pas les groupes de classes d'applications des surfaces. On se reportera aux notes de Grothendieck (\lot{132}{1}{5}).\par}

\noindent Les deux énoncés suivants viennent de la cote 147, \emph{Structure à l'infini des $M_{g,\nu}$} : quatre-vingt-dix pages numérotées de sa main et annoncées par une table en treize paragraphes, que l'édition date de l'hiver 1982--1983. C'est un texte suivi, jamais édité. Il énonce à sa page~29 le principe des deux étages de la tour de Teichmüller, un an avant l'\emph{Esquisse d'un programme}.\par\medskip

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 148 à 151, voisinage épointé et codimension deux\piste{147-deleted-neighbourhood-codim-two}]\nonverifie
Soient $X$ un espace analytique complexe lisse et $\Theta$ un diviseur à croisements normaux. Le voisinage tubulaire épointé $V^*_{\Theta,X}$ est la colimite homotopique du système semi-simplicial des voisinages tubulaires épointés des strates déployées. Son groupoïde fondamental est donc la somme amalgamée $\tilde\Pi_1 \leftarrow \tilde\Pi_{2,1} \to \tilde\Pi_2$ des groupoïdes des fibrés en tores multinormaux au-dessus des strates ouvertes de codimension~$1$ et~$2$. Il en va de même de $\Pi_1(X \setminus \Theta)$ quand $X \setminus \Theta$ et son bout ont des groupoïdes fondamentaux équivalents.
\end{theoreme*}
\end{encadre}
{\small La page~149 énonce le théorème de recollement comme une équivalence de topos et le corrige aussitôt en équivalence d'homotopie ; aucune démonstration n'est donnée. La lecture lit \q{limite inductive} comme colimite homotopique, corrige le $\Pi_1 X$ du corollaire~3 en $\Pi_1 X^*$ et rapproche le cas $X^* = M_{g,\nu}$, où le groupe modulaire serait décrit par les strates de codimension~$1$ et~$2$ du bord, du principe des deux niveaux ; ce rapprochement n'est pas sur la page. Hatcher, Lochak et Schneps ajoutent aux relations de $\widehat{GT}$, avec $\lambda = 1$, une relation dans le groupe modulaire profini de genre~$1$ à deux composantes de bord. Le sous-groupe $\Lambda$ qu'elle définit agit sur toute la tour de Teichmüller profinie et s'injecte dans ses automorphismes extérieurs spéciaux (2000, théorèmes~A à~C \cite{hatcherlochakschneps2000}). Les relations qui définissent $\Lambda$ relèvent des dimensions modulaires~$1$ et~$2$ : des relations sur les deux premiers niveaux donnent déjà une action sur toute la tour, en tout genre. L'énoncé général de la page n'a pas été cherché dans la littérature sur l'éclatement réel orienté. Voir les groupoïdes de Teichmüller de la cote~146 (section~\ref{sec:146}). Mathlib n'a pas les voisinages tubulaires ni les colimites homotopiques d'espaces. On se reportera aux notes de Grothendieck (\lot{147}{8}{148}).\par}

\begin{encadre}
\begin{exemple*}[D'après les pages 62 à 64, forme complétée par l'édition, classe stratifiée de $M_{1,1}$ sur $\mathbf Z$\piste{147-m11-stratified-class-over-z}]\nonverifie
Dans l'invariant additif qui compte chaque pièce localement fermée d'un champ de Deligne--Mumford à groupe d'automorphismes constant $H$ comme la classe de son espace grossier divisée par $\mathrm{card}\,H$, le champ des courbes elliptiques sur $\operatorname{Spec}\mathbf Z$ a pour classe $\tfrac12(L-1) - \tfrac1{12} + \tfrac18\zeta_2 + \tfrac16\zeta_3$, où $\zeta_p = [\operatorname{Spec}\mathbf F_p]$, et sa compactification $\tfrac12 L - \tfrac1{12} + \tfrac18\zeta_2 + \tfrac16\zeta_3$. Sur $\mathbf Z[1/6]$, ces classes se réduisent à $\tfrac12(L-1) - \tfrac1{12}$ et $\tfrac12(L-1) + \tfrac5{12}$.
\end{exemple*}
\end{encadre}
{\small La page dit \q{dans un groupe de Grothendieck convenable} et donne les \q{augmentations} des trois classes de $M_{0,4}$, soit $-1$, $-1/24$ et $1/12$, pour $T(1)$ \q{d'augmentation 1} (lecture de la révision du 28 novembre 2026 sur le fac-similé, passe automatique non vérifiée par un lecteur) ; elle ne définit pas l'invariant, et la règle en est reconstituée par la lecture, qui étend aussi à $\mathbf Z[1/6]$ la formule que la page donne sur $\mathbf Z[1/2]$, et l'arithmétique a été refaite : l'encadré suivant la vérifie en Lean, à partir des relations entre les pièces de la droite des $j$, sans l'invariant lui-même. Cet invariant n'est ni le nombre de points pondéré, qui vaut $q$ pour $M_{1,1}$ sur $\mathbf F_q$, ni la classe dans le groupe de Grothendieck des champs. Les termes en $\zeta_2$ et $\zeta_3$ portent sur les fibres de caractéristique~$2$ et~$3$, où le point $j = 0 = 1728$ a un groupe d'automorphismes d'ordre $24$, resp.~$12$ ; sur $\mathbf Z[1/6]$, les points à automorphismes exceptionnels sont ceux que la section~\ref{sec:62} repère par $j(j-1) = 0$ dans sa normalisation. Mathlib n'a pas les champs de Deligne--Mumford. On se reportera aux notes de Grothendieck (\lot{147}{4}{62}).\par}

\begin{encadre}
\begin{enonce}[Grothendieck, pages 63 et 64, l'arithmétique de la formule (80)\piste{147-m11-stratified-class-over-z}]\verifie[\leanblobmain]{AlgebraicGeometry/Folder147}
Dans un corps de caractéristique nulle, pour tous éléments $L$, $\zeta_2$, $\zeta_3$,
\[ \tfrac12(L - 2 + \zeta_2 + \zeta_3) + \tfrac14(1 - \zeta_2 - \zeta_3) + \tfrac16(1 - \zeta_2 - \zeta_3) + \tfrac1{24}\zeta_2 + \tfrac1{12}\zeta_3 = \tfrac12(L - 1) - \tfrac1{12} + \tfrac18\zeta_2 + \tfrac16\zeta_3 , \]
et l'ajout de $\tfrac12$ donne $\tfrac12 L - \tfrac1{12} + \tfrac18\zeta_2 + \tfrac16\zeta_3$. Plus précisément, soient $u$, $s_0$, $s_1$, $\zeta_2$, $\zeta_3$, $1$ et $L$ des éléments d'un espace vectoriel sur ce corps tels que
\[ u + s_0 + s_1 + \zeta_2 + \zeta_3 = L, \qquad s_0 + \zeta_2 + \zeta_3 = 1, \qquad s_1 + \zeta_2 + \zeta_3 = 1 . \]
Alors $u = L - 2 + \zeta_2 + \zeta_3$, $s_0 = s_1 = 1 - \zeta_2 - \zeta_3$, et
\[ \tfrac12 u + \tfrac14 s_0 + \tfrac16 s_1 + \tfrac1{24}\zeta_2 + \tfrac1{12}\zeta_3 = \tfrac12(L - 1) - \tfrac1{12} + \tfrac18\zeta_2 + \tfrac16\zeta_3 . \]
\end{enonce}
\end{encadre}
{\small \emph{Démonstration.} La page~63 découpe la droite des $j$ selon les deux sections $S_0$ et $S_1$ des courbes à automorphismes $\mathbf Z/4$ et $\mathbf Z/6$, qui ne se coupent qu'en un point $a_2$ de caractéristique~$2$ et un point $a_3$ de caractéristique~$3$, où les groupes d'automorphismes sont d'ordre $24$ et $12$ (\q{sauf erreur}, ajoute la page, lecture de la révision du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur). Le reste $U$ a pour groupe générique $\{\pm 1\}$. Chaque pièce compte pour l'inverse de l'ordre de son groupe : $\tfrac12$ pour $U$, $\tfrac14$ et $\tfrac16$ pour $S'_0 = S_0 \smallsetminus \{a_2, a_3\}$ et $S'_1$, $\tfrac1{24}$ et $\tfrac1{12}$ pour $a_2$ et $a_3$. La page~64 calcule les classes des pièces : la droite moins deux sections, auxquelles on rend les deux points ôtés deux fois, donne $[U] = L - 2 + \zeta_2 + \zeta_3$, et $[S'_0] = [S'_1] = 1 - \zeta_2 - \zeta_3$. Le membre de gauche vaut alors $\tfrac12 L - \tfrac7{12} + \tfrac18\zeta_2 + \tfrac16\zeta_3$, car $\tfrac12 - \tfrac5{12} + \tfrac1{24} = \tfrac18$ et $\tfrac12 - \tfrac5{12} + \tfrac1{12} = \tfrac16$ : c'est la formule~(80) (\texttt{class\_M11}). La pointe, de poids $\tfrac12$, donne la classe de la compactification (\texttt{class\_M11\_bar}). En annulant $\zeta_2$ et $\zeta_3$, c'est-à-dire au-dessus de $\mathbf Z[1/6]$, on retrouve la formule~(79) (\texttt{class\_M11\_away\_from\_6}). Au-dessus de $\mathbf Z[1/2]$, où la page~63 écrit~(79) (\q{au moins au-dessus de $\mathbf Z[\frac12]$}, même révision), il reste le terme $\tfrac16\zeta_3$ ; la lecture le relève. La seconde forme ne suppose plus les classes des pièces : $u$, $s_0$, $s_1$, $\zeta_2$, $\zeta_3$ sont les valeurs d'une fonction additive sur les cinq pièces $U$, $S'_0$, $S'_1$, $a_2$, $a_3$, et les trois relations sont celles que la page lit sur la géométrie, la droite entière de classe $L$ et chaque section, copie de $\operatorname{Spec}\mathbf Z$ faite de sa partie primée et des deux points, de classe~$1$. Les classes des pièces s'en déduisent (\texttt{class\_strata}), puis la formule~(80) (\texttt{class\_M11\_of\_strata}), la classe de la compactification (\texttt{class\_M11\_bar\_of\_strata}) et, sans les deux points, $\tfrac12(L-1) - \tfrac1{12}$ et $\tfrac12(L-1) + \tfrac5{12}$ (\texttt{class\_M11\_of\_strata\_away\_from\_6}) : la valeur de la page sort telle quelle. Pour $L \mapsto p$ et $1 \mapsto 1$, on trouve $\tfrac12(p-2) + \tfrac14 + \tfrac16 = \tfrac12(p-1) - \tfrac1{12}$, qui n'est pas $p$ (\texttt{pointCount\_M11}). Lean vérifie l'algèbre, avec $L$, $\zeta_2$, $\zeta_3$ indéterminés. Il ne vérifie ni l'invariant lui-même, son existence et son additivité, ni les classes de la droite, des sections et de leur intersection, qui sont les hypothèses, ni les ordres des groupes d'automorphismes, qui sont les poids, ni rien du champ des courbes elliptiques ; la piste n'est donc démontrée qu'en partie, et l'encadré précédent reste non vérifié. Les noms sont ceux de \href{\leanblobmain/AlgebraicGeometry/Folder147.lean}{\texttt{Folder147.\allowbreak{}lean}}.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 132 à 143 et 155 à 157, revêtement d'Arf par factorisation de Stein ; voir aussi Conrad~\cite{conrad2014}\piste{77-arf-cover-stein-factorisation}]\nonverifie
Sur toute base, caractéristique~$2$ comprise, les schémas de drapeaux isotropes $\Delta_H(E, q)$ d'un module quadratique régulier sont lisses et projectifs, à fibres géométriquement connexes sauf quand $N = 2n$ et $n \in H$. La factorisation de Stein de la grassmannienne isotrope maximale définit le revêtement double d'Arf, $\mathrm{Arf}' \simeq \mathrm{Arf} \wedge^{\mathbf Z/2} \mu_2$, et l'homomorphisme de Dickson est l'action de $O(q)$ sur ce revêtement, sans algèbres de Clifford.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 133 à 143) : la lissité et la connexité sont démontrées sur un corps, et le passage à une base quelconque \q{par spécialisation et factorisation de Stein} tient en une ligne. La section de la cote~77 ne traite pas cet énoncé. Conrad construit l'invariant de Dickson par l'algèbre de Clifford paire. Mathlib n'a pas les schémas de drapeaux isotropes ni la factorisation de Stein. On se reportera aux notes de Grothendieck (\lot{77}{7}{132}).\par}

\part{Jeux et combinatoire}
\section[Cote 68 : les théories de l'orientation et leurs applications de Stokes]{Cote 68 : les théories de l'orientation et leurs applications de Stokes\protect\verifie{AlgebraicTopology/Folder68}}\label{sec:68}

\rubrique{Le feuillet} La cote 68 réunit des notes sur les jeux positionnels, les réarrangements, l'exponentielle et, aux pages~49 à~55, l'orientation des espaces vectoriels réels et les déterminants. La page~49 (\lot{68}{3}{49}) énonce deux lemmes sur les ensembles à deux éléments, puis les données d'une \q{théorie de l'orientation} sur le groupoïde des espaces vectoriels réels de dimension finie : un foncteur $\Omega$ vers les ensembles, à valeurs à deux éléments (la cible est écrite \q{(Ens)}, sans indice, selon la relecture du 5 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; \q{$\mathrm{Card}\,\Omega(V) = 2$} vient sous les axiomes), une identification $\Omega(0) \simeq \{\pm 1\}$, et pour tout hyperplan $W \subset V$ et tout demi-espace $V'$ bordé par $W$ une application de Stokes $\mathrm{St}_{V'} : \Omega(V) \to \Omega(W)$, naturelle en $(V, V')$, bijective, qui change par l'involution de $\Omega(W)$ quand on passe au demi-espace opposé. Le théorème de la page dit : a)~tout morphisme de théories est un isomorphisme ; b)~entre deux théories il existe un et un seul isomorphisme ; c)~il existe une théorie. La page démontre a) et l'unicité dans b) par récurrence sur la dimension. La page~51 (\lot{68}{3}{51}) ramène une théorie en dimension $n$ à un caractère $\varepsilon_n$ de $\mathrm{GL}(n, \mathbf R)$ et à une bijection de Stokes $\omega_n \to \omega_{n-1}$ pour le demi-espace $\mathbf R^{n-1} \times \mathbf R_+$, écrit la compatibilité au stabilisateur $\varepsilon_n(u_n) = \mathrm{sg}(\lambda)\,\varepsilon_{n-1}(u_{n-1})$ et conclut \q{plus gén., par récurrence} $\varepsilon_n = \mathrm{sg} \circ \det$ (lecture de la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; deux mots courts ne sont pas lus devant, et \q{de proche en proche}, première lecture, n'est pas sur la page). On démontre ici a), b) et la valeur $\mathrm{sg} \circ \det$ de l'action, c'est-à-dire tout l'énoncé de la piste ; l'existence c) n'en fait pas partie.

\rubrique{Conventions} Les espaces sont les espaces vectoriels réels de dimension finie (dans l'univers \texttt{Type}) et leurs isomorphismes linéaires. Un demi-espace fermé bordé par $W$ est un ensemble $H = \{f \geq 0\}$, où $f$ est une forme linéaire non nulle de noyau $W$ ; le demi-espace opposé est $-H = \{f \leq 0\}$. Une théorie de l'orientation est la donnée d'un ensemble $\Omega(V)$ à deux éléments pour chaque $V$, d'une action fonctorielle des isomorphismes $e : V \to V_2$, d'une bijection $\Omega(\mathbf R^0) \simeq \{\pm 1\}$ et, pour chaque couple $(W, H)$, d'une application $\mathrm{St}_H : \Omega(V) \to \Omega(W)$, soumise aux conditions suivantes. Naturalité : si $e : V \to V_2$ envoie $W$ sur $W_2$ et $H$ sur $H_2$, alors $\mathrm{St}_{H_2} \circ e = e|_W \circ \mathrm{St}_H$. Bijectivité de $\mathrm{St}_H$. Opposé : $\mathrm{St}_{-H}(\omega) \neq \mathrm{St}_H(\omega)$ pour tout $\omega$, ce qui, dans un ensemble à deux éléments, revient à $\mathrm{St}_{-H} = \tau \circ \mathrm{St}_H$, où $\tau$ est l'involution sans point fixe. Un morphisme de théories est une transformation naturelle $\varphi_V : \Omega(V) \to \Omega'(V)$ compatible à l'identification de $\Omega(0)$ et aux applications de Stokes. On note $\mathbf R^n_+ = \mathbf R^{n-1} \times \mathbf R_+$ le demi-espace standard de $\mathbf R^n$, bordé par $\mathbf R^{n-1} \times 0$.

\rubrique{Énoncés}
\begin{lemme}\label{lem:68-deux}
Soient $P$, $Q$ des ensembles à deux éléments. (1) Deux éléments distincts d'un même troisième sont égaux. (2) Deux applications injectives $P \to Q$ qui coïncident en un point sont égales. (3) Une bijection de $P$ fixe tous les points ou n'en fixe aucun ; la composée de deux bijections fixe tous les points si et seulement si les deux fixent tous les points ou aucune n'en fixe ; le carré d'une bijection fixe tous les points.
\end{lemme}

\begin{proof}
(1) est la définition du cardinal~$2$. Pour (2), si $y \neq x_0$, $f(y)$ et $g(y)$ sont distincts de $f(x_0) = g(x_0)$, donc égaux par~(1). Pour (3), si $\sigma(x) \neq x$ et $\sigma(y) = y$, alors $x \neq y$ et $\sigma(x) \neq \sigma(y) = y$, donc $\sigma(x) = x$ par~(1), contradiction. Si ni $\sigma$ ni $\rho$ ne fixent de point, $\sigma(\rho x)$ et $x$ sont distincts de $\rho x$, donc égaux ; les autres cas sont immédiats.
\end{proof}

\begin{enonce}[Page 51, l'action de $\mathrm{GL}(n, \mathbf R)$\piste{68-orientation-stokes-axioms}]
Soit $(\Omega, \mathrm{St})$ une théorie de l'orientation et $g \in \mathrm{GL}(n, \mathbf R)$. Pour tout $\omega \in \Omega(\mathbf R^n)$, $g\omega = \omega$ si $\det g > 0$ et $g\omega = \tau\omega$ si $\det g < 0$ : l'action de $\mathrm{GL}(n, \mathbf R)$ sur $\Omega(\mathbf R^n)$ est $\mathrm{sg} \circ \det$. Il en est de même pour un automorphisme de tout espace $V$.
\end{enonce}

\begin{proof}
Disons qu'une matrice inversible $M$ est \emph{bonne} si l'automorphisme de matrice $M$ fixe $\Omega(\mathbf R^n)$ si et seulement si $\det M > 0$. Par le lemme~\ref{lem:68-deux}~(3), un produit de deux matrices bonnes est bon, car $\det(AB) > 0$ si et seulement si $\det A$ et $\det B$ sont de même signe, et un carré $A^2$ est bon, car il fixe $\Omega(\mathbf R^n)$ et $\det A^2 > 0$. Une transvection $1 + c\,E_{ij}$ est le carré de $1 + \tfrac c2 E_{ij}$ ; elle est bonne. Une matrice diagonale $\mathrm{diag}(1, \ldots, d, \ldots, 1)$ avec $d > 0$ est le carré de $\mathrm{diag}(1, \ldots, \sqrt d, \ldots, 1)$ ; elle est bonne.

Reste $r_i = \mathrm{diag}(1, \ldots, -1, \ldots, 1)$, avec $-1$ en place $i$, dont le déterminant est $-1$ : il faut voir qu'elle ne fixe pas $\Omega(\mathbf R^n)$. Pour $i = n$, $r_n$ fixe l'hyperplan $\mathbf R^{n-1} \times 0$ point par point et envoie $\mathbf R^n_+$ sur le demi-espace opposé. La naturalité donne $\mathrm{St}_{-\mathbf R^n_+}(r_n\omega) = \mathrm{St}_{\mathbf R^n_+}(\omega)$ ; si $r_n\omega = \omega$, cela contredit l'axiome de l'opposé. Pour $i$ quelconque, $r_i$ est conjuguée de $r_n$ par la matrice de la transposition de $i$ et $n$, et un conjugué fixe $\Omega$ si et seulement si l'élément conjugué le fait. Une matrice diagonale inversible est un produit de matrices $\mathrm{diag}(1, \ldots, d_i, \ldots, 1)$, et pour $d_i < 0$ on écrit $\mathrm{diag}(\ldots, d_i, \ldots) = \mathrm{diag}(\ldots, -d_i, \ldots)\,r_i$ : toute matrice diagonale inversible est bonne.

Toute matrice inversible est produit de matrices diagonales inversibles et de transvections (par un principe de récurrence de mathlib) ; elle est donc bonne. Si $g$ ne fixe pas $\Omega(\mathbf R^n)$, il n'en fixe aucun point (lemme~\ref{lem:68-deux}~(3)), et $g\omega = \tau\omega$. Pour un espace $V$ et un isomorphisme $c : V \to \mathbf R^n$, $g$ fixe $\Omega(V)$ si et seulement si $c g c^{-1}$ fixe $\Omega(\mathbf R^n)$, et $\det(c g c^{-1}) = \det g$.
\end{proof}

\noindent\emph{L'idée.} En dimension~$0$, un morphisme est forcé par l'identification de $\Omega(0)$ avec $\{\pm 1\}$. En dimension $m + 1$, une application de Stokes, bijective, transporte la question à un hyperplan $W$ de dimension $m$ : la compatibilité aux applications de Stokes détermine $\varphi_V$ par $\varphi_W$. Une injection entre ensembles à deux éléments étant bijective, la récurrence donne à la fois l'unicité et l'inversibilité.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 49, théorème, a) et unicité dans b)\piste{68-orientation-stokes-axioms}]
Soient $(\Omega, \mathrm{St})$ et $(\Omega', \mathrm{St}')$ deux théories de l'orientation. (1) Toutes les composantes d'un morphisme $\varphi$ sont bijectives, et $\varphi$ a un inverse qui est un morphisme de théories. (2) Deux morphismes $\varphi, \psi : \Omega \to \Omega'$ sont égaux.
\end{theoreme}
\end{encadre}

\begin{proof}
Par récurrence sur $n = \dim V$, on montre que $\varphi_V$ est injective et que $\varphi_V = \psi_V$. Si $n = 0$, on choisit un isomorphisme $c : V \to \mathbf R^0$. Par naturalité et compatibilité à $\Omega(0) \simeq \{\pm 1\}$, $\varphi_V$ et $\psi_V$ s'écrivent toutes deux $c^{-1} \circ \iota'^{-1} \circ \iota \circ c$, où $\iota$ et $\iota'$ sont les deux identifications ; elles sont égales et injectives. Si $n = m + 1$, on choisit une forme linéaire non nulle $f$ ; son noyau $W$ est de dimension $m$, et $H = \{f \geq 0\}$ est un demi-espace bordé par $W$. La compatibilité aux applications de Stokes donne $\mathrm{St}'_H \circ \varphi_V = \varphi_W \circ \mathrm{St}_H$, et de même pour $\psi$. Comme $\varphi_W = \psi_W$ est injective par hypothèse de récurrence et que $\mathrm{St}_H$ et $\mathrm{St}'_H$ sont bijectives, $\varphi_V$ est injective et $\mathrm{St}'_H \circ \varphi_V = \mathrm{St}'_H \circ \psi_V$, d'où $\varphi_V = \psi_V$. Une injection entre deux ensembles à deux éléments est bijective. Pour l'inverse, on prend le morphisme $\Omega' \to \Omega$ de l'énoncé suivant ; ses composées avec $\varphi$ sont des morphismes d'une théorie dans elle-même, donc égales à l'identité par~(2).
\end{proof}

\begin{enonce}[Page 49, théorème, existence dans b)\piste{68-orientation-stokes-axioms}]
Entre deux théories de l'orientation $(\Omega, \mathrm{St})$ et $(\Omega', \mathrm{St}')$, il existe un morphisme ; c'est donc l'unique isomorphisme entre elles.
\end{enonce}

\begin{proof}
On suit la réduction de la page~51. Notons $\omega_n = \Omega(\mathbf R^n)$ et $s_n : \omega_n \to \omega_{n-1}$ la bijection composée de $\mathrm{St}_{\mathbf R^n_+}$ et de l'identification $\mathbf R^{n-1} \times 0 \simeq \mathbf R^{n-1}$. On définit des éléments de référence $r_0 \in \omega_0$, image réciproque de $1$, et $r_n = s_n^{-1}(r_{n-1})$ ; de même $r'_n \in \omega'_n$. Soit $\psi_n : \omega_n \to \omega'_n$ la bijection qui envoie $r_n$ sur $r'_n$ et l'autre élément sur l'autre. Elle commute à l'action de $\mathrm{GL}(n, \mathbf R)$ : par l'énoncé de la page~51, $g$ agit trivialement des deux côtés si $\det g > 0$, et par $\tau$ des deux côtés si $\det g < 0$, et une bijection commute à $\tau$ (lemme~\ref{lem:68-deux}~(1)). Par le lemme~\ref{lem:68-deux}~(2), elle vérifie $s'_n \circ \psi_n = \psi_{n-1} \circ s_n$, puisque les deux membres sont injectifs et envoient $r_n$ sur $r'_{n-1}$, et elle est compatible à l'identification de $\Omega(0)$.

Pour un espace $V$ de dimension $n$ et un isomorphisme $c : V \to \mathbf R^n$, on pose $\varphi_V = c^{-1} \circ \psi_n \circ c$. Cela ne dépend pas de $c$ : si $c_2 = g c$ avec $g \in \mathrm{GL}(n, \mathbf R)$, $\psi_n$ commute à $g$. La naturalité de $\varphi$ s'en déduit, en calculant $\varphi_{V_2}$ avec la carte $c \circ e^{-1}$. Pour la compatibilité à $\mathrm{St}_H$, $H = \{f \geq 0\}$ bordé par $W$ dans $V$ de dimension $m + 1$, on construit un isomorphisme $c : V \to \mathbf R^{m+1}$ dont la dernière coordonnée est $f$ : avec $v_0$ tel que $f(v_0) = 1$ et un isomorphisme $j : W \to \mathbf R^m$, l'application $u \mapsto j^{-1}(u_1, \ldots, u_m) + u_{m+1} v_0$ est injective entre espaces de même dimension, et $c$ est son inverse. Alors $c$ envoie $W$ sur $\mathbf R^m \times 0$ et $H$ sur $\mathbf R^{m+1}_+$. La naturalité des applications de Stokes pour $c$ et pour $c^{-1}$ ramène $\mathrm{St}'_H \circ \varphi_V = \varphi_W \circ \mathrm{St}_H$ à la relation $s'_{m+1} \circ \psi_{m+1} = \psi_m \circ s_{m+1}$, $\varphi_W$ étant calculé avec la carte $j' \circ c|_W$, où $j'$ identifie $\mathbf R^m \times 0$ à $\mathbf R^m$.
\end{proof}

\begin{remarque}
La vérification suit la lecture, qui pose la bijectivité des applications de Stokes en axiome : le cardinal ne la donnerait pas, et la page~49 ne l'en tire pas : le mot souligné qui les relie, lu d'abord \q{car}, est \q{Cor.} (lecture vérifiée sur le fac-similé par le lecteur, Michel Hua, \#35, 5 décembre 2026), et le cardinal y est une conséquence de l'axiome. Elle sert à chaque pas de la récurrence. La partie a) et l'unicité dans b) n'utilisent ni l'axiome de l'opposé ni la naturalité des applications de Stokes : elles n'utilisent que leur bijectivité, la compatibilité des morphismes et l'identification de $\Omega(0)$. L'axiome de l'opposé ne sert qu'à l'existence, par l'action de $\mathrm{diag}(1, \ldots, 1, -1)$ ; sans lui, la théorie où $\Omega(V) = \{\pm 1\}$, avec action triviale et applications de Stokes identiques, satisferait aux autres axiomes sans être isomorphe aux orientations usuelles (observation non formalisée). Le passage \q{plus gén., par récurrence} de la page~51 repose, d'après la note de la lecture, sur la factorisation par le déterminant de tout caractère de $\mathrm{GL}(n, \mathbf R)$ à valeurs dans $\{\pm 1\}$ ; la démonstration tire cette factorisation de la décomposition des matrices inversibles en transvections et matrices diagonales, les transvections et les matrices diagonales positives étant des carrés. La forme \q{$\Omega(W, V) \wedge \Omega(V) \simeq \Omega(W)$} des axiomes et le lemme~2 de la page~49 ne sont pas formalisés : on énonce directement l'axiome de l'opposé.
\end{remarque}

\begin{encadre}
\begin{theoreme*}[D'après la page 16, sous les axiomes de la page ; énoncé d'Alderliefste \cite{alderliefste2612c}, théorème~A et corollaire~1.3\piste{68-coset-grading-parity}]\footnote{Preuve vérifiée : \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Literature/AlgebraicTopology/Alderliefste2612_00472CosetGradings.lean}{\texttt{\detokenize{Literature/AlgebraicTopology/Alderliefste2612_00472CosetGradings.lean}}}.}
Soient $G$ un groupe fini, $K$ un sous-groupe propre, $v$ un élément du normalisateur de $K$ et $q$ sa classe dans $N_G(K)/K$, et $a \mapsto \mathcal A_a$ une famille indexée par un groupe $\widetilde G$ de chaînes de parties de $G$ dont les cônes $\mathcal C_a$ vérifient $\mathcal C_a * \mathcal C_b \subset \mathcal C_{ab}$ (axiomes a) à d$'$) de la page).
\begin{enumerate}
\item Si $\mathbf 1_{G \setminus vK} \in \mathcal C_a$ et $a^r = e$, alors $q^r = 1$ pour $r$ pair, et $q^{2r} = 1 \neq q^r$ pour $r$ impair.
\item Réciproquement, sous cette condition de parité, il existe une telle famille indexée par $\mathbf Z/r$ avec $\mathbf 1_{G \setminus vK} \in \mathcal C_1$.
\item Si $|G| \geq 3$ est impair, aucune partie de cardinal $|G| - 1$ n'a son indicatrice dans un $\mathcal C_a$ lorsque $\widetilde G$ est fini d'ordre impair ou se plonge dans $G$.
\end{enumerate}
\end{theoreme*}
\end{encadre}

La page~16 pose les axiomes et n'énonce aucun résultat dans ce sens ; le critère de parité et son corollaire sont d'Alderliefste \cite{alderliefste2612c}, texte produit par une IA et vérifié par aucun humain, qui cite les pages~16 et~18 à~21 du dossier. La vérification en Lean (GrothendieckArchivesProofs, demande de fusion~\#112) confirme ses énoncés tels qu'il les donne, et montre que le point~1 n'utilise que $a^r = e$, non que $a$ soit d'ordre exactement~$r$ ; la version~5 de la prépublication (18 décembre 2026) l'énonce ainsi. Le mot d'ordre de la page, \q{tasser} une fonction autour d'un centre, se lit dans la puissance de convolution : $\mathbf 1_{G \setminus vK}^{*n}$ est la somme d'une fonction constante et de $(-1)^n s^{n-1}\,\mathbf 1_{v^n K}$, où $s = |K|$, et son niveau supérieur, $v^n K$ ou son complémentaire selon la parité de~$n$, doit appartenir à $\mathcal A_{a^n}$ ; c'est ce qui force la condition sur~$q$.

\rubrique{Non démontré ici} L'existence c) d'une théorie de l'orientation, c'est-à-dire la construction des applications de Stokes sur les orientations usuelles et la vérification des axiomes ; la reformulation par le produit contracté $D(W, V) \wedge \Omega(V) \simeq \Omega(W)$ et le lemme~2 de la page~49 ; la comparaison de la normalisation de la page (normale rentrante en dernier) avec celle des géomètres, au signe $(-1)^{\dim V}$ ; le produit, la règle de Koszul et la compatibilité de Stokes et des produits de la page~53 ; les déterminants de la page~55 ; pour les pages~16 à~21, les théorèmes~B et~C d'Alderliefste, c'est-à-dire les couples prétassés et tassés eux-mêmes.

\part{Groupes fondamentaux et théorie de Galois}
\section[Cote 29 : le critère du déterminant sur l'inertie modérée]{Cote 29 : le critère du déterminant sur l'inertie modérée\protect\verifie{AlgebraicGeometry/Folder29}}\label{sec:29}

\rubrique{Le feuillet} La cote 29 réunit, entre 1959 et 1969, les notes de Grothendieck sur le groupe fondamental modéré, dont l'échange de 1967 avec Murre. Le tapuscrit \q{Comportement fonctoriel des groupes d'inertie} (pages~116 à 122) calcule, pour un morphisme $f$ de schémas strictement locaux réguliers munis de diviseurs à croisements normaux de branches indexées par $C$ et $C'$, l'application induite sur l'inertie modérée : c'est l'application $N : \prod_{\ell \neq p} \mathbf Z_\ell(1)^C \to \prod_{\ell \neq p} \mathbf Z_\ell(1)^{C'}$ de la matrice $(n_{c,c'})$ des multiplicités, $f^*(\bar E_{c'}) = \sum_c n_{c,c'} \bar D_c$ (\lot{29}{6}{120} ; la page tape $\bar f\,(\bar E_{c'})$, sans astérisque, l'image inverse étant nommée dans la phrase qui précède, et la condition $\operatorname{card} C = \operatorname{card} C'$ du critère est une insertion entre les lignes, sur un premier état qui ne portait que la condition sur le déterminant : révision du 12~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur). L'identification de cette application à $N$ demande l'inertie modérée des schémas réguliers, que mathlib n'a pas ; elle n'est pas démontrée ici. Le critère que la page en tire porte sur la seule matrice, $\mathbf Z_\ell(1)$ étant libre de rang~$1$ sur $\mathbf Z_\ell$.

\rubrique{Contexte} \emph{Ramification modérée.} Le cadre est celui de SGA~1, exposé~XIII, et de son appendice~I : pour $X$ strictement local régulier et $D$ à croisements normaux de branches indexées par $C$, le groupe fondamental modéré de $X \smallsetminus D$ est $\prod_{\ell \neq p} \mathbf Z_\ell(1)^C$ (corollaire~5.3 de l'appendice, dans l'édition de 2003 \cite{sga1}), et l'on cherche ici sa fonctorialité. Le groupe fondamental modéré d'un voisinage formel d'un diviseur à croisements normaux, objet des pages~87 à~97 et de l'échange avec Murre, est aussi le sujet du livre de Grothendieck et Murre (1971) \cite{grothendieckmurre1971}. Les pages~190 à~200 cherchent un cadre axiomatique, les \q{domaines de ramification}, et réalisent les revêtements modérés comme revêtements étales d'un champ (ci-dessous). La monodromie modérée à plusieurs paramètres de la cote~34 et la dimension cohomologique de la cote~31, de la même période, sont encadrées dans les parties \q{Groupes fondamentaux et théorie de Galois} et \q{Cohomologie étale et $\ell$-adique}.

\rubrique{Énoncés} \emph{L'idée.} Une application linéaire entre modules libres de même rang est bijective exactement quand son déterminant est inversible. Sur $\mathbf Z_\ell$, les inversibles sont les entiers que $\ell$ ne divise pas : la bijectivité pour tout $\ell \neq p$ demande donc que $\det N$ n'ait pas d'autre facteur premier que $p$. C'est le critère que la page veut pour que $f$ induise un isomorphisme sur l'inertie modérée, la matrice des multiplicités tenant lieu de l'application (énoncé suivant).

\begin{encadre}
\begin{theoreme}[Grothendieck, page 120, le critère\piste{29-inertia-matrix-determinant}]\label{thm:29-critere}
Soient $C$, $C'$ des ensembles finis, $N$ une matrice entière de lignes indexées par $C'$ et de colonnes par $C$, et $p$ un nombre premier ou $p = 1$ (l'exposant caractéristique). L'application $\mathbf Z_\ell^C \to \mathbf Z_\ell^{C'}$ de matrice $N$ est bijective pour tout nombre premier $\ell \neq p$ si et seulement si $\operatorname{card} C = \operatorname{card} C'$ et, les colonnes étant mises en bijection avec les lignes, l'entier $\det N$ vaut $\pm p^k$ pour un $k \geq 0$.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient tel que la page le donne, par l'argument d'une ligne de la lecture (\texttt{criterion}, dans \href{\leanblob/AlgebraicGeometry/Folder29.lean}{\texttt{Folder29.\allowbreak{}lean}}). L'égalité des cardinaux vient d'une seule valeur de $\ell$ ; le choix de la bijection entre colonnes et lignes ne change le déterminant que d'un signe.

\noindent La preuve vérifiée établit aussi les deux pas : la bijectivité pour un $\ell$ donné force $\operatorname{card} C = \operatorname{card} C'$ (\texttt{card\_eq\_of\_bijective}), et une matrice carrée entière est bijective sur $\mathbf Z_\ell$ si et seulement si $\ell \nmid \det$ (\texttt{bijective\_iff\_not\_dvd\_det}). Elle ne définit ni l'inertie modérée ni $\mathbf Z_\ell(1)$ : le passage de la géométrie à la matrice est l'énoncé encadré ci-dessous, non vérifié.

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 120, inertie modérée et matrice des multiplicités]\nonverifie
Dans la situation ci-dessus, l'application induite sur l'inertie modérée est l'application $N$ de matrice $(n_{c,c'})$ ; lorsque $N$ est un isomorphisme, les sous-groupes d'inertie de $H$ en $y$ sont exactement les conjugués des images de ceux de $G$ en $x$.
\end{theoreme*}
\end{encadre}
{\small Mathlib n'a pas l'inertie modérée des schémas réguliers. On se reportera aux notes de Grothendieck (\lot{29}{6}{120}). Au n\textsuperscript{o}~5 (page~121), les sous-groupes d'inertie de $G$ en $x$ \q{ont comme images} par $\varphi : G \to H$ des sous-groupes d'inertie de $H$ (la première lecture donnait \q{sont comme images}) ; le tapuscrit se clôt, page~122, sur un alinéa que la première transcription omettait : si $Y_\ell$ est connexe et $\underline{Z}_\ell(1)$ trivial sur $Y_\ell$, les classes de conjugaison des homomorphismes composés $\underline{Z}_\ell(1) \to G \to H$ (inertie en $D_i$, puis $\varphi$) attachés aux divers $D_i$ sont conjuguées entre elles. Il précise l'énoncé encadré sans le contredire (relecture entière du lot~7 le 12~décembre 2026, passe machine non vérifiée par un lecteur).\par}
{\small Une ombre algébrique en est démontrée. L'application $(\mathbf Z/e)^C \to (\mathbf Z/e)^{C'}$ de matrice $N$, sur le quotient $\mu_e^C$ de l'inertie modérée qui agit sur les revêtements de Kummer, est bijective pour tout $e \geq 1$ premier à $p$ si et seulement si $|C| = |C'|$ et $\det N = \pm p^k$. Pour une seule branche de chaque côté, le lemme d'Abhyankar (étiquette 0BRM du Stacks Project) montre qu'un revêtement modéré du point générique d'une branche, d'inertie $\mu_e$, devient non ramifié après image réciproque le long d'une branche de multiplicité $n$ dès que $e \mid n$, c'est-à-dire dès que $(n)$ tue $\mu_e$ ; la réciproque n'est pas démontrée. Voir \texttt{criterion\_mod}, \texttt{finiteInertiaMap\_single\_eq\_zero\_iff} et \texttt{abhyankar} dans \href{\leanblobmain/AlgebraicGeometry/Folder29TameInertia.lean}{\texttt{Folder29TameInertia.\allowbreak{}lean}}, sur la bibliothèque Stacks d'AxiomMath \cite{axiomstacks}. Ne sont pas formalisés : l'identification de l'inertie modérée en $\bar x$ à un quotient de $\prod_{\ell \neq p} \mathbf Z_\ell(1)^C$, le calcul de Kummer à plusieurs branches, et donc l'énoncé encadré lui-même.\par}

\noindent\emph{Le degré comme donnée primitive (pages~212 et~214).} Deux feuillets insérés, \q{1 bis} et \q{1 ter}, axiomatisent directement la notion de morphisme de degré~$n$, sans foncteur fibre ni points à compter (\lot{29}{11}{212}). Sur une catégorie $C$, on se donne pour chaque $n \in \mathbf N$ une classe $\mathrm{deg}_n$ de morphismes telle que : a) elle est stable par changement de base ; b) elle est additive pour les sommes finies ($\varnothing \to Y$ est de degré~$0$, et si $X = X_1 \sqcup X_2$ avec $X_i \to Y$ de degré $n_i$, alors $X \to Y$ est de degré $n_1 + n_2$) ; c) un isomorphisme est de degré~$1$ ; d$'$) pour tout $f : X \to Y$, $Y = \coprod_{n \in \mathbf N} Y_n$ avec $X \times_Y Y_n \to Y_n$ de degré~$n$ (la page note cette condition f), sur un d) biffé, et la cite \q{3 f)} ; le nom d$'$) est celui de l'édition) ; d) un morphisme de degré $n \geq 1$ est de descente effective universelle ; e) un morphisme de degré~$0$ a une source vide, et est donc l'inclusion d'un sommande direct. La page n'écrit en e) que $X = \varnothing_C$ ; le sommande direct vient de sa condition (2), \q{Tout monomorphisme est un isomorphisme avec un sommand direct universel}, que la révision du 14~novembre 2026 sur le fac-similé (passe machine non vérifiée par un lecteur, \q{avec} douteux) a séparée de e), où la première transcription en avait reporté la fin. Le \q{Corollaire} qui clôt la page~214 (titre lu \q{Conclusion} avant la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur) affirme que, sous ces conditions et les conditions (0) à (2) de la page~212 (limites projectives finies, monomorphismes inclusions de sommandes directs), la notion est uniquement déterminée, et qu'un morphisme $X \to Y$ est de degré~$n$ si et seulement s'il devient $[1, n]$, la somme de $n$ copies de la base, après un changement de base par un épimorphisme $Y' \to Y$, \q{(même effectif universel, et de descente effective\,\ldots)} : l'équivalence est énoncée avec un simple épimorphisme, qu'on peut même prendre de descente effective universelle (révision du 12~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, \q{même} douteux ; la parenthèse n'avait pas d'ouvrante dans les lectures antérieures, qui ne donnaient que la forme forte). La récurrence de la page, par le \q{monomorphisme diagonal} (\q{épi-} corrigé en \q{mono-}), ne démontre que le sens direct, sous la forme forte.

Dans la vérification, la classe des morphismes trivialisants est un paramètre $E$, puisque mathlib n'a pas les morphismes de descente effective universelle ; on n'en utilise que les propriétés que la page utilise. On note $\mathrm{Triv}_n(E)$ la classe des $f : X \to Y$ pour lesquels il existe $g : Y' \to Y$ dans $E$ avec $X \times_Y Y' \simeq [1, n]_{Y'}$ au-dessus de $Y'$.

\noindent\emph{L'idée.} Les conditions a) à e) disent comment le degré se comporte, mais aucune n'interdit à un morphisme d'avoir plusieurs degrés. On peut donc déclarer de degré~$n$ tout morphisme de degré au plus~$n$ : l'additivité et la stabilité par changement de base survivent à ce relâchement, et l'unicité tombe.

\begin{encadre}
\begin{contrexemple}[Grothendieck, page 214, le Corollaire tel qu'il est écrit\piste{29-degree-n-as-primitive}]
Les conditions a) à e) ne déterminent pas la notion de degré. Si $\mathrm{deg}$ les vérifie, la classe $\mathrm{deg}^{\leq}$, où $\mathrm{deg}^{\leq}_0 = \mathrm{deg}_0$ et où $f$ est de degré~$n \geq 1$ s'il est de degré~$k$ pour un $1 \leq k \leq n$, les vérifie aussi. Dans la catégorie des ensembles finis, avec pour $E$ les surjections, le degré usuel (toutes les fibres ont $n$ éléments) et son $\mathrm{deg}^{\leq}$ sont deux notions distinctes : l'identité d'un point y est de degré~$1$ et~$2$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Pour $\mathrm{deg}^{\leq}$, a), c), d$'$) et e) se lisent sur $\mathrm{deg}$, d) vient de ce qu'un degré $k \geq 1$ est encore $\geq 1$, et b) de ce que $1 \leq k_1 \leq n_1$ et $1 \leq k_2 \leq n_2$ donnent $k_1 + k_2 \leq n_1 + n_2$. Dans les ensembles finis, le degré usuel vérifie a) à e) : les fibres se conservent par changement de base et s'additionnent sur une somme, $Y_n$ est l'ensemble des points dont la fibre a $n$ éléments, une fibre non vide donne la surjectivité. L'identité d'un point n'y est pas de degré~$2$.
\end{proof}

Le pas de la page~214 qui cède est \q{donc par 3 b) et f) on voit que $X'_1 \to Y'$ est de degré $n-1$}, b) étant l'additivité : de $X' = Y' \sqcup X'_1$ de degré~$n$ et $Y' \to Y'$ de degré~$1$, la condition b) ne permet pas de soustraire. C'est une simplification, et elle suppose qu'un morphisme n'a qu'un degré. On ajoute donc la condition

\smallskip
\noindent (u) si $f : X \to Y$ est à la fois de degré~$m$ et de degré~$n$, avec $m \neq n$, alors $Y$ est vide (initial),
\smallskip

\noindent que le degré usuel des ensembles finis vérifie, et que $\mathrm{deg}^{\leq}$ ne vérifie pas.

\noindent\emph{L'idée.} Un morphisme de degré $n \geq 1$ acquiert une section quand on le change de base par lui-même : la diagonale. Elle détache une copie de la base, et le reste doit être de degré $n - 1$ ; la condition (u) est exactement ce qui permet cette soustraction. De proche en proche, le morphisme devient, après changement de base, la somme de $n$ copies de la base, comme un revêtement fini qui se trivialise.

\begin{encadre}
\begin{theoreme}[d'après les pages 212 et 214, avec la condition (u)\piste{29-degree-n-as-primitive}]
Soit $C$ une catégorie à produits fibrés, finitairement extensive (sommes finies disjointes et universelles), dans laquelle tout monomorphisme est l'inclusion d'un sommande direct. Soit $E$ une classe de morphismes contenant les identités, stable par composition, et dont tout changement de base d'un élément est un épimorphisme. Si $\mathrm{deg}$ vérifie a) à e) pour $E$ et la condition (u), alors pour tout~$n$, $\mathrm{deg}_n = \mathrm{Triv}_n(E)$. En particulier deux telles notions de degré coïncident.
\end{theoreme}
\end{encadre}

\begin{proof}
\emph{Sens direct}, par récurrence sur $n$, en suivant la page~214. Pour $n = 0$, $X$ est vide par e), et $g = \mathrm{id}_Y$ convient. Pour $n \geq 1$, $f$ est dans $E$ par d) ; on change de base par $f$ lui-même : $q : X' = X \times_Y X \to X$ est de degré~$n$ par a). La diagonale est un monomorphisme, donc $X' = X \sqcup X'_1$, la diagonale étant une section de $q$. \emph{Simplification} : on décompose $X = \coprod_j Z_j$ par d$'$) pour $r : X'_1 \to X$. Au-dessus de $Z_j$, la somme universelle donne $X' \times_X Z_j = Z_j \sqcup (X'_1 \times_X Z_j)$, de degré $1 + j$ par b) et c), et de degré~$n$ par a) ; par (u), $Z_j$ est vide pour $j \neq n - 1$, donc $Z_{n-1} = X$ et $r$ est de degré $n - 1$. La récurrence fournit $h : W \to X$ dans $E$ avec $X'_1 \times_X W \simeq [1, n-1]_W$ ; alors $h f$ est dans $E$, et $X \times_Y W = X' \times_X W = W \sqcup (X'_1 \times_X W) \simeq [1, n]_W$.

\emph{Réciproque}, que la page énonce sans la démontrer : sur la lecture du 12~décembre 2026 (\q{même} douteux), son Corollaire la donne avec un simple épimorphisme, l'hypothèse faible qu'utilise l'argument suivant. Soient $g : Y' \to Y$ dans $E$ et $X \times_Y Y' \simeq [1, n]_{Y'}$, qui est de degré~$n$ par b) et c). On décompose $Y = \coprod_k Y_k$ par d$'$) pour $f$, et l'on pose $R_k = Y' \times_Y Y_k$. Au-dessus de $R_k$, le changement de base de $f$ est de degré~$n$ (par $Y'$) et de degré~$k$ (par $Y_k$) ; par (u), $R_k$ est vide pour $k \neq n$. Alors $R_k \to Y_k$, changement de base de $g$, est un épimorphisme de source vide, et $Y_k$ est vide dans une catégorie extensive. Donc $Y = Y_n$ et $f$ est de degré~$n$.
\end{proof}

\noindent Lean : \href{\leanblob/AlgebraicGeometry/Folder29.lean}{\texttt{DegreeAxioms}, \texttt{DegreeAxioms.\allowbreak{}atMost}, \texttt{atMost\_ne}, \texttt{Finite.\allowbreak{}degree\_not\_unique}} pour le contre-exemple ; \texttt{cancel} (la simplification), \texttt{deg\_imp\_triv} (la récurrence de la page~214), \texttt{triv\_imp\_deg} (la réciproque), \texttt{deg\_iff\_triv} et \texttt{unique} pour le théorème. Le contre-exemple reste vrai si l'on ajoute les conditions (0) à (2), que les ensembles finis vérifient (corollaire ci-dessous) ; la réciproque n'utilise de $E$ que l'universalité des épimorphismes, la récurrence que les identités et la composition. Ne sont pas formalisés : que les morphismes de descente effective universelle ont ces propriétés (leur stabilité par composition est un théorème de la théorie de la descente), et l'énoncé A(iii) qu'en tire la page pour les catégories multigaloisiennes (au pied de la page~212, les conditions \q{Impliquent condition A(iii)}, \q{Impliquent} douteux, révision du 12~décembre 2026).

\begin{corollaire}[les ensembles finis, d'après les pages 212 et 214\piste{29-degree-n-as-primitive}]
La catégorie des ensembles finis vérifie les conditions (0) à (2) de la page~212 : ses classes d'isomorphie forment un ensemble, elle a les limites projectives finies, et tout monomorphisme y est l'inclusion d'un sommande direct. Elle est finitairement extensive, et, $E$ étant la classe des surjections, tout changement de base d'un élément de $E$ est un épimorphisme. Par suite, une notion de degré qui vérifie a) à e) pour les surjections et la condition (u) est le degré usuel, et $f$ est de degré~$n$ si et seulement si un changement de base surjectif le rend isomorphe à $[1, n]$. La notion $\mathrm{deg}^{\leq}$ du contre-exemple vérifie a) à e) et (0) à (2), mais pas (u).
\end{corollaire}

\begin{proof}
(0) : la catégorie est équivalente à son squelette, indexé par $\mathbf N$. (1) : les limites finies se calculent dans les ensembles. (2) : un monomorphisme $m : A \to B$ est injectif, et $B$ est la somme de l'image de $m$ et de son complémentaire. L'extensivité se lit dans les ensembles, le foncteur d'oubli préservant les produits fibrés et les sommes binaires et reflétant les isomorphismes. Si $g : Y' \to Y$ est surjectif, son changement de base $B \times_Y Y' \to B$ est surjectif, donc épimorphe. Le théorème s'applique au degré usuel, qui vérifie (u), et à toute autre notion vérifiant (u), d'où l'unicité ; si $\mathrm{deg}^{\leq}$ vérifiait (u), il serait égal au degré usuel, ce que le contre-exemple exclut.
\end{proof}

\noindent Lean : \href{\leanblob/AlgebraicGeometry/Folder29.lean}{\texttt{Finite.\allowbreak{}conditions}, \texttt{Finite.\allowbreak{}mono\_complement}, \texttt{Finite.\allowbreak{}surj\_pullback\_epi}, \texttt{Finite.\allowbreak{}deg\_iff\_triv}, \texttt{Finite.\allowbreak{}unique}, \texttt{Finite.\allowbreak{}not\_uniqueDegree\_atMost}}. Les surjections sont ici les morphismes de descente effective universelle des ensembles finis ; cette identification n'est pas formalisée.

Les autres pistes de la cote, hors de portée de Lean pour l'instant :

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 190 à 193, axiome R2 des domaines de ramification\piste{29-ramification-domain-axioms}]\nonverifie
Soit $(R, r)$ un domaine de ramification sur $S$ : un champ de catégories multigaloisiennes sur le site étale de $S$ muni d'une réalisation géométrique cartésienne $r$ vers les schémas relatifs (un foncteur cartésien, c'est-à-dire un morphisme de catégories fibrées sur le site étale). Sous les axiomes R1, R3 et R4, l'axiome R2 (les sous-objets directs de $X$ correspondent bijectivement aux parties ouvertes et fermées de $r(X)$) équivaut à la fidélité de~$r$.
\end{theoreme*}
\end{encadre}
{\small La proposition est énoncée page~193, une page rayée. La page n'en argumente que le sens \q{$r$ fidèle $\Rightarrow$ R2}, en se ramenant à $X'' = X' \sqcup X_1$ et jusqu'à $r(X_1) = \emptyset$ ; la réciproque n'est démontrée ni sur la page ni ici. Les catégories multigaloisiennes sont les sommes finies de catégories galoisiennes au sens de SGA~1, exposé~V \cite{sga1} ; un domaine de ramification en fait un champ sur le site étale de $S$, et la réalisation $r$ joue le rôle du foncteur fibre. L'adjectif de $r$, page~190, écrit au-dessus de \q{de champs} biffé, a été lu \q{continu} jusqu'au 12~décembre 2026 ; la relecture entière du lot~10 ce jour-là (passe machine non vérifiée par un lecteur) y lit \q{cartésien}, le même mot, plus net, revenant pages~196, 198 et~199 ; le \q{continu} de la proposition~1 (changement de base) est un autre mot.\par}

\begin{encadre}
\begin{enonce}[Grothendieck, page 197, proposition~6, homomorphismes de domaines de ramification, énoncée sans démonstration\piste{29-domram-morphisms-fully-faithful}]\nonverifie
Pour $(R, r)$ défini par un schéma $Z$ muni d'un groupe fini d'opérateurs $G$, $\mathrm{Hom}((R,r),(R',r'))$ est équivalente à la catégorie des couples $(P', \alpha)$, $P'$ objet galoisien de $R'_S$ de groupe $G$ et $\alpha$ un $G$-isomorphisme $r'(P') \simeq Z$. En particulier, dans tout homomorphisme $(\varphi, \lambda)$ de domaines de ramification, $\varphi$ est pleinement fidèle.
\end{enonce}
\end{encadre}

\begin{enonce}[Grothendieck, page 216, proposition, (ii), sens $\Leftarrow$ : un foncteur exact bijectif sur les sous-objets est pleinement fidèle]\footnote{Preuve vérifiée : \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Literature/CategoryTheory/Alderliefste2612_04464SubobjectFullyFaithful.lean}{\texttt{\detokenize{Literature/CategoryTheory/Alderliefste2612_04464SubobjectFullyFaithful.lean}}}.}
Soient $\mathcal C$ une catégorie à limites finies et $F : \mathcal C \to \mathcal D$ un foncteur qui commute aux limites finies ; il envoie monomorphismes sur monomorphismes et induit, pour tout objet $X$, une application $F_*$ des sous-objets de $X$ vers ceux de $F(X)$.
\begin{enumerate}
\item Si toutes les $F_*$ sont injectives, $F$ est fidèle et conservatif.
\item Si toutes les $F_*$ sont bijectives, $F$ est pleinement fidèle.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Deux flèches $f, g : A \to X$ avec $F(f) = F(g)$ : leur égaliseur est un sous-objet de $A$ que $F$ envoie sur $F(A)$ tout entier, donc il est $A$ et $f = g$. Si $F(f)$ est un isomorphisme, $f$ est un monomorphisme, puisqu'un foncteur fidèle reflète les monomorphismes ; le sous-objet qu'il représente est envoyé sur le sous-objet maximal, il est donc maximal, et $f$ est un isomorphisme. (2) Une flèche $u : F(X) \to F(Y)$ a pour graphe un sous-objet de $F(X) \times F(Y) = F(X \times Y)$, qui est l'image d'un sous-objet $\Gamma \subset X \times Y$ ; la première projection $\Gamma \to X$ devient un isomorphisme par $F$, donc en est un par~(1), et $\Gamma$ est le graphe d'une flèche $X \to Y$ dont l'image est $u$.
\end{proof}

{\small La page~216 énonce, pour un foncteur exact $u : C \to C'$ entre catégories multigaloisiennes : (ii) \q{$u$ pleinement fidèle $\Longleftrightarrow$ pour tout objet $X$ de $C$, l'application $Y \mapsto u(Y)$ est une bijection de l'ensemble des sous-objets de $X$} sur ceux de $u(X)$. Le sens $\Leftarrow$ est démontré ici pour tout foncteur qui commute aux limites finies, au départ d'une catégorie à limites finies ; la fidélité et la conservativité tirées de la seule injectivité sont des compléments de l'édition, et (i) de la page~216 (\q{fidèle $\Leftrightarrow$ conservatif $\Leftrightarrow$ $u(X) = \varnothing \Rightarrow X = \varnothing$}) n'est pas démontré. C'est le critère par lequel hexagon:2612.04464 (Alderliefste, texte produit par une IA, vérifié par aucun humain) déduit le corollaire \q{nécessairement pleinement fidèle} de la proposition~6 : un homomorphisme de domaines de ramification serait, fibre à fibre, un foncteur exact bijectif sur les sous-objets par l'axiome R2. Ce pas, les domaines de ramification, R2 et les réalisations ne sont pas formalisés, et la proposition~6 reste non vérifiée en Lean. Voir \texttt{faithful\_of\_injective}, \texttt{reflectsIsomorphisms\_of\_injective}, \texttt{full\_of\_bijective} et \texttt{fullyFaithful\_of\_bijective}.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 87 à 97, $\pi_1$ modéré et auto-intersection\pisteresolue{29-formal-tame-pi1-self-intersection}]\nonverifie
Soit $\mathfrak X$ un schéma formel régulier dont la fibre spéciale $X_o$ est une composante d'un diviseur à croisements normaux~$D$. Le groupe fondamental modéré $\pi_1^t(\mathfrak X/D)$ est une extension de $\pi_1^t(X_o/D'_o)$ par un quotient $I_o$ de $\mu^\infty$, sur lequel $\pi_1^t(\mathcal U)$ opère par son opération sur $\mu$, dont la classe est la classe de Chern de l'auto-intersection de $X_o$ dans $\mathfrak X$ ; l'extension est centrale quand cette opération est triviale, par exemple sur un corps algébriquement clos ; pour $X_o = \mathbf P^1_k$ et $D'_o$ vide, l'extension est $\mu_n(k)$, où $n$ est la partie première à $p$ du degré de $X_o \cdot X_o$.
\end{theoreme*}
\end{encadre}
{\small La page~87 porte \q{Opérations de $\pi_1^t(\mathcal U)$ sur $I_o$ via opérations de $\pi_1^t(\mathcal U)$ sur $\mu$} ; la première transcription lisait \q{Orientations}, et cet énoncé disait l'extension centrale sans condition (révision du 14~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur). Les feuillets en esquissent une démonstration incomplète : les lemmes~1 et~2 et l'argument de Kummer de la page~95 sont donnés, mais la page~91 porte \q{il faut prouver} et \q{à vérifier}, et la raison de la divisibilité, page~93, est omise. Le cas local, au-dessus d'un schéma strictement local, est le corollaire~5.3 cité plus haut ; l'énoncé global, avec la classe d'extension égale à la classe de Chern du fibré normal $\mathcal O_{X_o}(X_o)$, n'a été trouvé ni dans SGA~1 ni dans la description logarithmique de l'inertie. En termes de champs, on peut la rapprocher de la $\mu_n$-gerbe des racines $n$-ièmes du fibré normal (ci-dessous), dont la classe dans $H^2(X_o, \mu_n)$ est l'image de Kummer de la classe de ce fibré ; ce rapprochement est de l'édition.\par}

\noindent\emph{Gerbes de Kummer et champs des racines (pages~199 et~200).} Les revêtements modérés de $(S, D)$ y sont construits comme les revêtements étales finis du champ associé à la gerbe dont les objets au-dessus de $S'$ sont les familles d'équations $a_i$ des $D_i$ et les morphismes les familles $\xi$ d'unités telles que $b_i = a_i \xi_i^{n_i}$ ; l'obstruction à une section globale est la classe des $D_i$. C'est aujourd'hui le champ des racines $n_i$-ièmes le long des $D_i$ : Cadman (2007) \cite{cadman2007} définit, dans la numérotation de la version arXiv, le champ des racines $r$-ièmes d'un couple $(L, s)$ (définition~2.1), la racine $r$-ième de $X$ le long d'un diviseur de Cartier effectif $D$ (définition~2.3) et la $\mu_r$-gerbe au-dessus de $D$ que contient ce champ (définition~3.5). La correspondance entre revêtements modérés et revêtements étales de ce champ, que la page affirme, n'est pas démontrée ici.

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 170 et 171, torseurs sous un groupe discret infini\piste{29-h1-five-classes-infinite-group}]\nonverifie
Soit $G$ un groupe discret, éventuellement infini, et soient $C_1$ à $C_5$ les classes de familles couvrantes fppf quasi-compactes, de type fini, quasi-finies, principales finies et principales finies étales. On a $H^1_{C_3} \simeq H^1_{C_2}$ en général ; $H^1_{C_2} \simeq H^1_{C_1}$ sur un anneau de Dedekind ; $H^1_{C_i} \simeq H^1(\hat V/V, -)$ pour $i = 1, 2, 3$ sur un anneau de valuation discrète $V$ à corps résiduel algébriquement clos ; $H^1_{C_5} \simeq H^1_{C_4} \simeq H^1_{C_3}$ et $H^1_{C_i}(V, -) \simeq H^1_{C_i}(k, -)$ sur un anneau local complet $V$ de corps résiduel $k$.
\end{theoreme*}
\end{encadre}
{\small Mathlib n'a pas les torseurs fppf ni le $H^1$ pour ces topologies. Dans la troisième comparaison, la page~171 biffe \q{local complet} et porte en marge \q{de valuation} : l'anneau $V$ n'y est pas dit complet, et la comparaison se fait avec $\hat V/V$ (page relue sur le fac-similé le 28 novembre 2026, passe machine non vérifiée par un lecteur ; l'énoncé ci-dessus portait auparavant \q{complet}). On se reportera aux notes de Grothendieck (\lot{29}{9}{170}).\par}
\section[Cote 145 : l'exposant unité dans le groupe profini libre]{Cote 145 : l'exposant unité dans le groupe profini libre\protect\verifie{NumberTheory/Folder145}}\label{sec:145}

\rubrique{Le feuillet} La cote 145 étudie les automorphismes du groupe profini libre $\hat\pi$ sur $l_0$, $l_1$, avec $l_\infty l_1 l_0 = 1$, qui préservent les sous-groupes de lacets $L_0$, $L_1$, $L_\infty$ à des \q{rectificateurs} près. Les pages~34 et~35 caractérisent dans le cas discret, où l'exposant $p$ vaut $\pm 1$, les systèmes $(p, \sigma, 1, 1, 1)$ à rectificateurs triviaux : ce sont les six $(\operatorname{sg}\sigma, \sigma)$ du groupe $\Gamma_P$. La page conjecture (\q{Sans doute}) qu'il en va de même dans le cas profini, ramène la question à l'énoncé (14) ci-dessous et le laisse en \q{Exercice !} (\lot{145}{2}{34}). La lecture modernisée en donne une solution, qui est de l'édition, par un quotient diédral.

\rubrique{Contexte} \emph{L'axe galoisien de l'annexe.} Les cotes 142, 145, 146 et 149 étudient l'action de $\mathrm{Gal}(\overline{\mathbf Q}/\mathbf Q)$ sur le groupe fondamental profini de $\mathbf P^1 \smallsetminus \{0, 1, \infty\}$ et des espaces de modules $M_{g,\nu}$, que l'on décrit aujourd'hui par le groupe de Grothendieck--Teichmüller $\widehat{GT}$ (Drinfeld 1990, §~4 \cite{drinfeld1990} ; Ihara 1991 \cite{ihara1991}). Le groupe $\hat\pi$ de la page est le groupe profini libre $\hat F_2$, complété de $\pi_1(\mathbf P^1(\mathbf C) \smallsetminus \{0, 1, \infty\})$ ; les sous-groupes $L_0$, $L_1$, $L_\infty$ sont les sous-groupes d'inertie des trois pointes, et les \q{rectificateurs} sont les éléments par lesquels on conjugue l'image de chacun d'eux pour retrouver un $L_{\sigma(i)}$. Les droites tangentes aux points marqués de la section~\ref{sec:146} sont les points base tangentiels de Deligne \cite{deligne1989}. Le groupe $\mathfrak S_3$ des six substitutions anharmoniques, qui permute les trois pointes, revient aux sections~\ref{sec:146}, \ref{sec:62} et~\ref{sec:64}. Les énoncés de la cote~142 (catégorie de Teichmüller--Galois, image de Galois sur une seule courbe) et de la cote~149, non démontrés, sont encadrés à la fin de cette partie ; ceux de la cote~147 dans la partie \q{Topologie combinatoire, surfaces et cartes}.

\noindent Deux ensembles inédits de la même époque prolongent cet axe vers les espaces de modules : les \emph{Teichmülleries} (cote 144, 1981--1983), avec une \q{Rétrospection sur les cartes cellulaires} de 1982 et les présentations du groupe des tresses $B_3$, et la \emph{Structure à l'infini des $M_{g,\nu}$} (cote 147). Ce sont des textes suivis, jamais édités. Aucun énoncé de 144 n'est formalisé ici ; ceux de 147 sont dans la partie « Topologie combinatoire, surfaces et cartes ».

\rubrique{Conventions} Mathlib n'a ni le groupe profini libre ni les puissances d'exposant dans $\hat{\mathbf Z}$. Une relation vaut dans $\hat\pi$ si et seulement si elle vaut pour toute image de $(l_0, l_1)$ dans tout groupe fini, et $p \in \hat{\mathbf Z}$ agit sur un groupe fini $G$ par son résidu modulo $\operatorname{card} G$. On représente donc $p$ par une famille compatible de résidus $p_n \in \mathbf Z/n$, $n \geq 1$, et l'on pose $x^p = x^{p_{\operatorname{card} G}}$ dans un groupe fini~$G$. La relation (14) pour $p$ signifie : pour tout groupe fini $G$ et tous $x, y, z \in G$ tels que $zyx = 1$, on a $z^p y^p x^p = 1$.

\rubrique{Énoncés} \emph{L'idée.} Une relation dans le groupe profini libre se teste dans les groupes finis. Il suffit d'en trouver un où la puissance $p$-ième fixe deux des générateurs et déplace leur produit. Dans un groupe diédral, les réflexions sont d'ordre~$2$ et ne voient que la parité de $p$, tandis que leur produit, une rotation d'ordre~$N$, voit $p$ modulo~$N$ : la relation (14) force alors $p \equiv 1$ modulo tout~$N$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 34 et 35, l'exercice\piste{145-unit-exponent-exercise}]\label{thm:145-exercice}
Soit $p \in \hat{\mathbf Z}^*$. Si $l_\infty^p\, l_1^p\, l_0^p = 1$ dans le groupe profini libre sur $l_0$, $l_1$, avec $l_\infty l_1 l_0 = 1$, alors $p = 1$. Autrement dit, la relation (14) vaut pour $p$ si et seulement si $p_n = 1$ pour tout $n \geq 1$.
\end{theoreme}
\end{encadre}

\begin{proof}
La réciproque est claire. Soit $N \geq 1$. Comme $p_2$ est inversible dans $\mathbf Z/2$, $p_2 = 1$, et par compatibilité le représentant $m \in [0, 2N[$ de $p_{2N}$ est impair. Dans le groupe diédral $D_N$, d'ordre $2N$, soient $x$ et $y$ deux réflexions dont le produit $r = yx$ est une rotation d'ordre $N$, et $z = r^{-1}$, de sorte que $zyx = 1$. Comme $m$ est impair, $x^m = x$ et $y^m = y$, donc $z^m y^m x^m = r^{-m} r = r^{1 - m}$, qui vaut $1$ si et seulement si $m \equiv 1 \pmod N$. La relation (14) dans $D_N$ donne donc $p_N = 1$, image de $p_{2N}$.
\end{proof}

\begin{remarque}
L'énoncé tient sous une hypothèse plus faible : seule sert l'imparité de $p$, c'est-à-dire $p_2 = 1$, et non l'inversibilité de $p$ aux nombres premiers impairs. L'imparité ne peut être omise, car $p = 0$ vérifie (14). La compatibilité de la famille ne sert qu'à passer de $p_{2N}$ à $p_N$ et à $p_2$.
\end{remarque}

Que se passe-t-il pour $p$ pair ? Le même groupe diédral répond, et la réponse complète tient en une ligne.

\begin{encadre}
\begin{theoreme}[tout exposant]\label{thm:145-tout}
Soit $p \in \hat{\mathbf Z}$ quelconque. La relation (14) vaut pour $p$ si et seulement si $p = 0$ ou $p = 1$.
\end{theoreme}
\end{encadre}

\begin{proof}
Le cas impair est le théorème~\ref{thm:145-exercice}. Si $p$ est pair, $p_2 = 0$ et le représentant $m$ de $p_{2N}$ est pair. Une réflexion est d'ordre~$2$, donc $x^m = y^m = 1$, et il reste $z^m = r^{-m}$, qui vaut $1$ si et seulement si $m \equiv 0 \pmod N$. La relation (14) dans $D_N$ donne donc $p_N = 0$ pour tout $N$, c'est-à-dire $p = 0$ ; et $p = 0$ convient. Comme $p_2$ vaut $0$ ou $1$, il n'y a pas d'autre cas.
\end{proof}

L'intuition : dans un groupe diédral, une puissance paire efface les réflexions et ne laisse que la rotation, une puissance impaire les garde telles quelles. Dans les deux cas la relation se ramène à une congruence sur la rotation, $m \equiv 0$ ou $m \equiv 1$ modulo~$N$, et faire varier $N$ la rend exacte.

\begin{remarque}
La relation (14) a la forme de la relation hexagonale de $\widehat{GT}$ pour $f = 1$. Un élément de $\widehat{GT}$ est un couple $(\lambda, f)$, $\lambda \in \hat{\mathbf Z}^*$, $f$ dans l'adhérence du groupe dérivé de $\hat F_2$, soumis entre autres à $f(z, x)\,z^m f(y, z)\,y^m f(x, y)\,x^m = 1$ pour $xyz = 1$ et $m = (\lambda - 1)/2$ (relation~(5) chez Furusho 2010 \cite{furusho2010}, d'après Drinfeld \cite{drinfeld1990}). Pour $f = 1$, elle devient $z^m y^m x^m = 1$ sous $xyz = 1$ : l'ordre des facteurs est renversé par rapport à~(14). Le même quotient diédral montre que ses seules solutions sont $m = 0$ et $m = -1$, c'est-à-dire $\lambda = \pm 1$ : pour $m$ impair, deux réflexions $x$, $y$ et $z = (xy)^{-1}$ donnent $(yx)^{m+1} = 1$, d'où $m \equiv -1$ modulo tout~$N$ ; pour $m$ pair, $z^m = 1$ donne $m \equiv 0$ ; et $m = -1$ convient, $z^{-1}y^{-1}x^{-1} = (xyz)^{-1}$. Cet argument est de l'édition ; c'est le théorème~\ref{thm:145-tout} lu avec $p = -m$, et il est donc vérifié en Lean sous cette forme. Il rejoint le cas discret de la page~35, où $p = \pm 1$.
\end{remarque}

\rubrique{La preuve en Lean} La preuve vérifiée établit l'équivalence pour toute famille compatible impaire (\texttt{rel14\_iff}), en déduit la forme de la page pour $p \in \hat{\mathbf Z}^*$ (\texttt{rel14\_unit\_iff}) montre que $p = 0$ vérifie (14) (\texttt{rel14\_zero}), traite le cas pair (\texttt{rel14\_iff\_of\_even} : la relation vaut si et seulement si $p_n = 0$ pour tout $n$, par \texttt{dihedral\_witness\_even}) et réunit les deux en \texttt{rel14\_iff\_zero\_or\_one}. Elle ne construit pas $\hat F_2$ : la relation y est lue dans tous les groupes finis, ce qui revient au même par définition de la complétion profinie.

\rubrique{Non démontré ici} La conséquence pour $S\hat{\hat{\mathcal E}}$ (les systèmes à rectificateurs triviaux sont les six $(\operatorname{sg}\sigma, \sigma)$ de $\Gamma_P$), qui demande le groupe $\Gamma_P$ et la réduction de la page aux $\sigma$ paires, et le cas discret de la page~35.
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{definition*}[Grothendieck, pages 2 à 16, catégorie de Teichmüller--Galois\piste{142-teichmuller-galois-category-etale}]
La catégorie de Teichmüller--Galois a pour objets les courbes anabéliennes de tous types $(g, \nu)$ et pour flèches les complétés profinis des classes d'isotopie d'applications étales finies ; elle est obtenue par une complétion profinie des catégories dont les groupes d'automorphismes vérifient la condition de finitude $(\ast)$, l'image du stabilisateur de chaque flèche $u : X \to Y$ étant d'indice fini dans $\mathrm{Aut}(Y)$. Chaque groupe d'automorphismes y est le groupe de Teichmüller profini ; la construction est algébrique, invariante par extension de corps algébriquement clos de caractéristique~$0$, et $\mathrm{Aut}(k)$ y opère.
\end{definition*}
\end{encadre}
{\small Les flèches de cette catégorie relient des types $(g, \nu)$ différents par des applications étales finies, et non par les inclusions de sous-surfaces et les recollements de la tour de Teichmüller. Sur cette tour, Hatcher, Lochak et Schneps font agir le sous-groupe $\Lambda$ de $\widehat{GT}$ défini par une relation de plus, et montrent que $\Lambda$ s'injecte dans les automorphismes extérieurs spéciaux de la tour (2000, théorèmes~A à~C \cite{hatcherlochakschneps2000}). Dans la catégorie de la page, l'action de $\mathrm{Aut}(k)$ est l'analogue, pour tous les types, de l'action de Galois sur $\hat\pi_1(M_{0,4}) = \hat F_2$ de la section~\ref{sec:145}. Mathlib n'a pas la complétion profinie des catégories ni les groupes de Teichmüller. On se reportera aux notes de Grothendieck (\lot{142}{1}{2}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 167 et 175 à 180, monodromie modérée à plusieurs paramètres\piste{34-multiparameter-tame-monodromy}]\nonverifie
Soient $S$ un schéma strictement local de dimension quelconque et $\bar X$ un $S$-schéma projectif et plat, de fibre fermée à croisements normaux hors de la codimension~$2$, lisse à bord à croisements normaux relatifs au-dessus d'un ouvert $U \subset S$. L'image de $\pi_1(U)$ dans $\mathrm{Out}(\pi_1^{(p')})$ d'une fibre géométrique est un groupe abélien d'ordre premier à $p$, de rang au plus le nombre $\nu$ de points doubles en dimension relative~$1$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 175 à 180), où le lemme~3.1, sur la courbe nodale verselle, n'est pas démontré. Les hypothèses (a) à (d) reposent sur des lectures incertaines de la page~167. D'après la révision du 28 novembre 2026 sur le fac-similé, passe machine non contrôlée par un lecteur, la page a deux hypothèses que l'énoncé encadré ne reprend pas : (a) porte une seconde clause, de codimension $\geq 2$ dans $\bar X_s$ pour l'ensemble des points où $\bar X$ ou $Y$ \q{n'est pas plat} sur $S$ (prédicat lu par la relecture du 5 décembre 2026 sur le fac-similé et vérifié sur le fac-similé par le lecteur, Michel Hua, \#268, 5 décembre 2026 ; il était illisible auparavant), et (d) finit par \q{Enfin $\bar X_{\bar y}$ est irréductible}. \q{Plat} n'est sur la page que dans cette clause, qui demande moins que la platitude de $\bar X$ supposée par l'énoncé encadré. Sur une base de dimension~$1$, la finitude de l'image de l'inertie sauvage dans $\mathrm{Out}(\pi_1^{(p')})$ d'une fibre géométrique, pour toute variété sur un corps complet de valuation discrète, est le théorème~2.1 de Kisin (2000) \cite{kisin2000}, démontré par les altérations et non par réduction aux courbes. En dimension relative~$1$, la lecture y voit la description de la monodromie le long d'une courbe stable dégénérée par les twists de Dehn des points doubles, élevés aux multiplicités~$n_i$ des équations locales $xy = t^{n_i}$ ; en dimension relative $\geq 2$, l'énoncé encadré reste ouvert ici. Quand $S \smallsetminus U$ est un diviseur à $r$ branches à croisements normaux, le groupe fondamental modéré de $U$ au voisinage du point fermé est $\prod_{\ell \neq p} \mathbf Z_\ell(1)^r$ (SGA~1, exposé~XIII, appendice~I, corollaire~5.3 \cite{sga1}), abélien d'ordre premier à~$p$ ; la section~\ref{sec:29} en calcule la fonctorialité. Mathlib n'a pas la monodromie modérée. On se reportera aux notes de Grothendieck (\lot{34}{9}{167}).\par}

\begin{encadre}
\begin{contrexemple*}[pages 36 à 39, le lemme du Complément\pisteresolue{149-dominant-faithfulness-curves}]\nonverifie
Le lemme de la page~36, qui omet l'hypothèse de~$(\ast)$ sur les groupes fondamentaux, est faux pour les courbes hyperboliques de types $(1,1)$ et $(1,2)$, et réduire l'ouvert $V$ n'écarte pas le cas exceptionnel $\operatorname{card} I = 1$. L'extension que la page annonce aux polycourbes hyperboliques de toute dimension repose sur un plongement dans une variété semi-abélienne, qui manque en dimension~$2$ : la courbe elliptique universelle privée de sa section nulle, au-dessus de $Y(N)$, n'en a pas.
\end{contrexemple*}
\end{encadre}
{\small Pour les courbes, l'énoncé de la piste, en caractéristique~$0$ sur un corps algébriquement clos (deux morphismes $f, g : X \to Y$ vers une courbe hyperbolique, $f$ dominant, qui induisent le même homomorphisme extérieur des groupes fondamentaux étales profinis, sont égaux), n'est pas démontré ici ; l'édition ferme les types $(1,1)$ et $(1,2)$ par l'hypothèse de~$(\ast)$. Mathlib n'a pas le groupe fondamental étale des courbes hyperboliques. On se reportera aux notes de Grothendieck (\lot{149}{2}{21}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 153 à 155, 1-asphéricité locale\piste{34-lci-local-1-asphericity}]\nonverifie
Soit $f : X \to S$ plat sur un trait strictement local, de fibre fermée $X_0$ localement d'intersection complète, dont le lieu non lisse est de codimension $\geq 2$ dans $X_0$. Alors $f$ est localement 1-asphérique pour les premiers $\neq p$ ; si $f$ est propre, la spécialisation $H^1(X_0, G) \to H^1(X_{\bar\eta}, G)$ est bijective pour tout groupe fini $G$ d'ordre premier à~$p$.
\end{theoreme*}
\end{encadre}
\begin{demopage}[pages 153 à 155]
Au n\textsuperscript{o}~5.5, $f$ étant localement 1-acyclique aux générisations strictes de $x$, la 1-asphéricité locale en $x$ pour un groupe fini $G$ d'ordre premier à $p$ se ramène à (5.5.1), $H^i(\bar V, G) \simeq H^i(V_{\bar\eta}, G)$ pour $i \leq 1$ (p.~153), puis à (5.5.2), $H^i(V(h), G) = 0$ pour $i \leq 1$ (p.~154). La page affirme sans démonstration (\q{On sait}) que (5.5.2) vaut aux points d'intersection complète de dimension $\geq 3$, et la lecture le rapporte à la pureté de SGA~2. Pour $f$ plat, cela revient à $X_0$ d'intersection complète de dimension $\geq 2$ en $x$, et le cas lisse traite les autres points, d'où le théorème~5.6 et, sans autre argument, l'assertion sur $H^1$.
\end{demopage}

\begin{encadre}
\begin{conjecture*}[D'après les pages 94, 95 et 98 à 101, forme regroupée par l'édition, image de Galois sur une seule courbe\piste{142-galois-image-conditions-single-curve}]
Soient $X$ une courbe algébrique anabélienne sur un corps $K$ de type fini sur $\mathbf Q$ et $\Theta$ un automorphisme du groupoïde fondamental profini $\hat\Pi_1(X, I)$ qui fixe les points base. Si $\Theta$ se relève à $\hat\Pi_1(X', I')$ pour tout revêtement étale fini $X'$ de $X$ défini sur $K$, respecte les noyaux de $\hat\pi_1(X', x') \to \hat\pi_1(Y, f(x'))$ pour tout $K$-morphisme $f : X' \to Y$, est compatible aux morphismes entre revêtements et vérifie la condition des lacets avec un seul multiplicateur, alors $\Theta$ provient de $\mathrm{Gal}(\bar K/K)$. Ces conditions sont nécessaires.
\end{conjecture*}
\end{encadre}
{\small La page~95 conjecture suffisantes les conditions de relèvement et de noyaux ; leur regroupement avec les conditions des pages 98 à 101 est de l'édition. En termes actuels, c'est une forme de la question d'Ihara et de la conjecture d'Oda--Matsumoto (I/OM) attachée à une seule courbe et à ses revêtements : I/OM demande si $\mathrm{Gal}(\overline K/K)$ est le groupe des automorphismes du foncteur groupe fondamental géométrique sur une catégorie de $K$-variétés. Topaz (2018) \cite{topaz2018} en démontre une forme renforcée, pour le quotient modulo~$\ell$ abélien-par-central de ce groupe, sur un corps parfait infini de caractéristique $\neq \ell$ et pour toute catégorie de variétés assez grosse au sens de son §~1.7 ; cette forme porte sur une catégorie de variétés, non sur une courbe et ses revêtements, et ne fait pas intervenir de condition d'inertie. Les variantes tripodes finies de Pop (2019) \cite{pop2019} supposent une base de dimension au moins deux, munie d'un nombre fini d'applications rationnelles dominantes vers $\mathbf P^1 \smallsetminus \{0,1,\infty\}$ ; elles ne couvrent donc pas les revêtements d'une seule courbe, et c'est la condition des lacets de la page qui devrait en tenir lieu. Pour $X = \mathbf P^1 \smallsetminus \{0, 1, \infty\}$, la condition des lacets est celle des sous-groupes $L_0$, $L_1$, $L_\infty$ de la section~\ref{sec:145}. Mathlib n'a pas les groupoïdes fondamentaux profinis des courbes. On se reportera aux notes de Grothendieck (\lot{142}{5}{94}).\par}

\begin{encadre}
\begin{conjecture*}[Grothendieck, pages 72 à 77 et 84 à 93, spécialisation vers une pointe\piste{149-cusp-specialisation-index}]
Soient $U = X \setminus T$ une courbe hyperbolique relative sur un trait et $f$ une section rationnelle qui rencontre la section de pointe $g_{i_0}$ dans la fibre spéciale avec la multiplicité $n$. L'inertie s'envoie sur $n$ fois le sous-groupe de lacet $L_{i_0}$ de cette pointe, et elle agit trivialement exactement quand $f$ se prolonge.
\end{conjecture*}
\end{encadre}
{\small Mathlib n'a pas la spécialisation des sections des courbes hyperboliques relatives. On se reportera aux notes de Grothendieck (\lot{149}{4}{72}).\par}

\part{Polyèdres et géométrie convexe}
\section[Cote 70 : l'icosaèdre en coordonnées universelles, fidèle en toute caractéristique, et sa conique modulo 5]{Cote 70 : l'icosaèdre sur $\mathbf Z[\alpha]$, fidèle en toute caractéristique, et sa conique modulo~$5$\protect\verifie{Geometry/Folder70}}\label{sec:70}

\rubrique{Le feuillet} La cote 70, \emph{Réalisations géométriques de structures combinatoires (vieilles rédactions)}, compte cent vingt-cinq pages. Sa section~VII, sous la chemise de la page~73, écrit l'icosaèdre régulier sur l'anneau $\mathbf Z[\alpha] = \mathbf Z[x]/(x^2 + x - 1)$ par trois réflexions dans le repère des sommets $(s_0, s_1 - s_0, s_2 - s_0, s_3 - s_0)$. Les pages~74 et~75 donnent les générateurs et les douze sommets (\lot{70}{4}{74}, \lot{70}{4}{75}), les pages~89 à~92 le centre et l'antipodisme $\iota$, avec sa forme en caractéristique~$2$ (\lot{70}{5}{91}). Les pages~93 et~94 veulent établir, \q{sur un corps de base quelconque}, que trois sommets distincts ne sont jamais alignés et qu'aucun sommet n'est dans le plan d'une face qui ne le contient pas ; elles traitent les droites issues de $s_0$ et le plan $z = 0$ de la face $(s_0, s_1, s_2)$, et invoquent l'homogénéité pour le reste (\lot{70}{5}{93}, \lot{70}{5}{94}). La page~95 donne la fonction quadratique invariante $q$, les pages~101 et~102 sa partie quadratique $q_0$ et ses discriminants (\lot{70}{6}{101}). Le tableau \q{Directions remarquables} de la page~78 compte $6$ directions de sommets, $15$ d'arêtes et $10$ de plans de faces, $31 = 5^2 + 5 + 1$, dit que \q{les 6 directions de sommets correspondent à la conique} et écrit $125 = 1 + 24 + 60 + 40$, avec \q{deux icos.} (\lot{70}{4}{78}). On démontre ici l'énoncé de la page~78 sur $\mathbf F_5$, les incidences des pages~93 et~94 sur tout anneau non nul où $\alpha^2 + \alpha = 1$, donc en toute caractéristique, $2$ et $5$ comprises, et, en fin de section, les formules universelles des pages~9 à~25 avec le critère d'ordre de la page~67 pour les ordres $3$, $4$ et $5$.

\rubrique{Conventions} $R$ est un anneau commutatif, $\alpha \in R$, $\alpha' = -1 - \alpha$, et l'on écrit les points de $R^3$ en coordonnées $(x, y, z)$. Les générateurs sont
\[
\sigma_0(x, y, z) = \bigl(1 - (x + y + z), y, z\bigr), \quad \sigma_1(x, y, z) = (y + \alpha' z, x - \alpha' z, z), \quad \sigma_2(x, y, z) = (x, z, y),
\]
et $\iota(x, y, z) = (\alpha' - x, 1 - \alpha' - y, 1 - \alpha' - z)$. Les douze sommets sont, dans cet ordre, $s_0 = 0$, $s_1 = e_1$, $s_2 = e_2$, $s_3 = e_3$, $s'_3 = (\alpha', -\alpha', 1)$, $s''_3 = (0, -\alpha', 1)$ et leurs images par $\iota$ (figure~\ref{fig:70-icosaedre}). On pose
\[
q_0 = x^2 + y^2 + z^2 - \alpha yz + zx + xy, \qquad q = q_0 - (x + y + z),
\]
et $\varphi$ la forme polaire de $q_0$, de matrice $\begin{pmatrix} 2 & 1 & 1 \\ 1 & 2 & -\alpha \\ 1 & -\alpha & 2 \end{pmatrix}$. Les trente arêtes sont les paires de sommets à distance $q_0 = 1$ sur $\mathbf Q(\sqrt 5)$, listées dans le fichier ; les vingt faces sont les triangles d'arêtes. Sur $R$, on dit que $p$ est sur la droite $(r, u)$ s'il existe $a \in R$ avec $p - r = a(u - r)$, et dans le plan $(r, u, w)$ s'il existe $s, t \in R$ avec $p - r = s(u - r) + t(w - r)$ ; sur un corps, et pour $r \neq u$, c'est l'alignement et la coplanarité usuels. Sur $\mathbf F_5$, la seule racine de $x^2 + x - 1$ est $2$, de sorte que la réduction modulo~$5$ de la réalisation est celle de $\alpha = 2$, $\alpha' = 2$ ; on note alors $o = (1, 2, 2)$ et $\bar s = s - o$ pour un sommet $s$.

\rubrique{Énoncés}
\begin{enonce}[Pages 74, 75, 91, 94 et 101, sur un anneau quelconque]
Supposons $\alpha^2 + \alpha - 1 = 0$ dans $R$.
\begin{enumerate}
\item Les douze sommets annulent $q$.
\item $\sigma_0$, $\sigma_1$, $\sigma_2$ permutent les douze sommets, par des permutations de $\{0, \dots, 11\}$ qui ne dépendent pas de $R$.
\item Pour chacune des trente arêtes $\{s, s'\}$, $q_0(s' - s) = 1$.
\item Les neuf sommets autres que $s_0$, $s_1$, $s_2$ ont une coordonnée $z$ inversible : $1$, $1 - \alpha' = 2 + \alpha$ ou $-\alpha' = 1 + \alpha$.
\item Sans hypothèse sur $\alpha$, si $2 = 0$ dans $R$, $\iota$ est la translation de vecteur $(\alpha', \alpha, \alpha)$.
\end{enumerate}
\end{enonce}

\begin{proof}
Chaque point est une identité polynomiale en $\alpha$ et en les coordonnées, vraie modulo $\alpha^2 + \alpha - 1$ : on l'écrit comme combinaison de la relation $\alpha^2 + \alpha - 1 = 0$, de coefficient $-2 - \alpha$ ou $-1 - \alpha$ pour $q(\iota s_0)$, $q(\iota s_1)$, $q(\iota s_2)$, $q(\iota s_3)$, $\pm 1$ pour $\sigma_1$, $-\alpha$ ou $1 + \alpha$ pour quatre des arêtes, nul ailleurs. Pour le point~4, $(2 + \alpha)(1 - \alpha) = 1$ et $(1 + \alpha)\alpha = 1$. Pour le point~5, la première coordonnée de $\iota(p) - p - (\alpha', \alpha, \alpha)$ vaut $-2x$, les deux autres $2(1 - y)$ et $2(1 - z)$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, hid/.style={densely dashed, black!40}, face/.style={fill=black!8}, pt/.style={circle, fill, inner sep=1.2pt}, hidpt/.style={circle, draw=black!50, fill=white, inner sep=1.1pt}, lab/.style={font=\scriptsize, inner sep=0.5pt}]
\coordinate (v0) at (-2.54,-0.38);
\coordinate (v1) at (0.65,-0.38);
\coordinate (v2) at (-0.45,-2.96);
\coordinate (v3) at (-0.71,2.49);
\coordinate (v4) at (-2.50,-1.68);
\coordinate (v5) at (2.66,-1.68);
\coordinate (v6) at (2.54,0.38);
\coordinate (v7) at (-0.65,0.38);
\coordinate (v8) at (0.45,2.96);
\coordinate (v9) at (0.71,-2.49);
\coordinate (v10) at (2.50,1.68);
\coordinate (v11) at (-2.66,1.68);
\draw (v0) -- (v1);
\draw (v0) -- (v2);
\draw (v0) -- (v3);
\draw (v0) -- (v4);
\draw (v0) -- (v11);
\draw (v1) -- (v2);
\draw (v1) -- (v3);
\draw (v1) -- (v5);
\draw (v1) -- (v10);
\draw (v2) -- (v4);
\draw (v2) -- (v5);
\draw (v2) -- (v9);
\draw (v3) -- (v8);
\draw (v3) -- (v10);
\draw (v3) -- (v11);
\draw[hid] (v4) -- (v7);
\draw[hid] (v4) -- (v9);
\draw (v4) -- (v11);
\draw[hid] (v5) -- (v6);
\draw (v5) -- (v9);
\draw (v5) -- (v10);
\draw[hid] (v6) -- (v7);
\draw[hid] (v6) -- (v8);
\draw[hid] (v6) -- (v9);
\draw[hid] (v6) -- (v10);
\draw[hid] (v7) -- (v8);
\draw[hid] (v7) -- (v9);
\draw[hid] (v7) -- (v11);
\draw (v8) -- (v10);
\draw[hid] (v8) -- (v11);
\fill[face] (v0) -- (v1) -- (v2) -- cycle;
\node[pt] at (v0) {}; \node[lab] at (-3.03,-0.45) {$s_0$};
\node[pt] at (v1) {}; \node[lab] at (1.09,-0.63) {$s_1$};
\node[pt] at (v2) {}; \node[lab] at (-0.53,-3.45) {$s_2$};
\node[pt] at (v3) {}; \node[lab] at (-0.85,2.97) {$s_3$};
\node[pt] at (v4) {}; \node[lab] at (-2.92,-1.96) {$s'_3$};
\node[pt] at (v5) {}; \node[lab] at (3.08,-1.95) {$s''_3$};
\node[hidpt] at (v6) {}; \node[lab] at (3.03,0.45) {$\iota s_0$};
\node[hidpt] at (v7) {}; \node[lab] at (-1.09,0.63) {$\iota s_1$};
\node[pt] at (v8) {}; \node[lab] at (0.53,3.45) {$\iota s_2$};
\node[pt] at (v9) {}; \node[lab] at (0.85,-2.97) {$\iota s_3$};
\node[pt] at (v10) {}; \node[lab] at (2.92,1.96) {$\iota s'_3$};
\node[pt] at (v11) {}; \node[lab] at (-3.08,1.95) {$\iota s''_3$};
\end{tikzpicture}
\caption{Les douze sommets des pages~74 et~75 sur $\mathbf R$, pour $\alpha = (\sqrt 5 - 1)/2$, dessinés par l'édition dans la métrique de $q_0$ : la face $(s_0, s_1, s_2)$ est grisée, les arêtes cachées sont en tirets. Les trente arêtes sont les paires à distance $q_0 = 1$, et $\iota$ envoie chaque sommet sur le sommet opposé. Grothendieck dessine l'icosaèdre en perspective, puis projeté dans un triangle, à la page~74 (\lot{70}{4}{74}).}
\label{fig:70-icosaedre}
\end{figure}

\begin{figure}[htbp]
\centering
\resizebox{0.6\linewidth}{!}{% Redrawn figure 70/04-4 of the edition (transcripts/70/drawings/04-4.tex), copied for this article.
% Drawing 70/04-4 -- folder 70, batch 04, archive page 74 (PDF page 75).
\begin{tikzpicture}[pencil/.style={black!45}, struck/.style={black!35}, mark/.style={circle,draw,inner sep=1.3pt}, pt/.style={circle,fill,inner sep=0.9pt}, opt/.style={circle,draw,fill=white,inner sep=1.1pt},x=1mm,y=1mm,line cap=round,line join=round,font=\small]
\draw[very thick] (41,-43) -- (64,-42);
\draw[very thick] (64,-42) -- (52,-28);
\draw[very thick] (52,-28) -- (41,-43);
\draw (34,-30) -- (64,-29);
\draw (41,-43) -- (53,-53);
\draw (53,-53) -- (64,-42);
\draw (34,-30) -- (41,-43);
\draw (64,-29) -- (64,-42);
\draw (34,-30) -- (52,-28);
\draw (52,-28) -- (64,-29);
\draw[dashed] (50,-12) -- (17,-22);
\draw[dashed] (50,-12) -- (78,-24);
\draw[dashed] (50,-12) -- (34,-30);
\draw[dashed] (50,-12) -- (64,-29);
\draw[dashed] (17,-22) -- (34,-30);
\draw[dashed] (78,-24) -- (64,-29);
\draw[dashed] (78,-24) -- (79,-48);
\draw[dashed] (17,-22) -- (25,-54);
\draw[dashed] (25,-54) -- (41,-43);
\draw[dashed] (79,-48) -- (64,-42);
\draw[dashed] (25,-54) -- (52,-72);
\draw[dashed] (79,-48) -- (52,-72);
\draw[dashed] (53,-53) -- (52,-72);
\draw[dashed] (50,-12) -- (52,-28);
\node[inner sep=1pt] at (52,-24) {\small $s_2$};
\node[inner sep=1pt] at (40,-47) {\small $s_0$};
\node[inner sep=1pt] at (68,-44) {\small $s_1$};
\node[inner sep=1pt] at (52,-58) {\small $s_3$};
\node[inner sep=1pt] at (69,-27) {\small $s'_3$};
\node[inner sep=1pt] at (31,-27) {\small $s''_3$};
\node[inner sep=1pt] at (50,-9) {\small $\mathbf{a}s_3$};
\node[inner sep=1pt] at (82,-22) {\small $\mathbf{a}s_0$};
\node[inner sep=1pt] at (13,-21) {\small $\mathbf{a}s_1$};
\node[inner sep=1pt] at (84,-50) {\small $\mathbf{a}s'_3$};
\node[inner sep=1pt] at (22,-57) {\small $\mathbf{a}s''_3$};
\node[inner sep=1pt] at (53,-76) {\small $\mathbf{a}s_2$};
\node[inner sep=1pt] at (50,-38) {\small $\sigma_1$};
\node[inner sep=1pt] at (52,-46) {\small $\sigma_2$};
\node[inner sep=1pt] at (57,-38) {\small $\sigma_0$};
\end{tikzpicture}}
\caption{L'icosaèdre dessiné par Grothendieck à la page~74 : au centre le triangle $s_0 s_1 s_2$ et ses images ; redessiné par l'édition d'après le fac-similé.}\label{fig:70-dessin}
\end{figure}

\begin{enonce}[Pages 93 et 94, fidélité en toute caractéristique\pisteresolue{70-icosahedron-integral-faithful}]
Soit $R$ un anneau commutatif non nul où $\alpha^2 + \alpha - 1 = 0$. Alors
\begin{enumerate}
\item les douze sommets sont distincts ;
\item pour trois sommets distincts $s, s', s''$, le point $s''$ n'est pas sur la droite $(s, s')$ ;
\item pour une face $(a, b, c)$ et un sommet $m$ distinct de $a$, $b$, $c$, le point $m$ n'est pas dans le plan $(a, b, c)$.
\end{enumerate}
\end{enonce}

\begin{proof}
Les applications $\sigma_k$ sont affines : si $p - r = s(u - r) + t(w - r)$, alors $\sigma_k p - \sigma_k r = s(\sigma_k u - \sigma_k r) + t(\sigma_k w - \sigma_k r)$, coordonnée par coordonnée. D'après l'énoncé précédent, un mot $w$ en les $\sigma_k$ envoie le sommet d'indice $i$ sur le sommet d'indice $\pi_w(i)$, où $\pi_w$ est le mot correspondant en les trois permutations, qui est une permutation de $\{0, \dots, 11\}$. Un mot transporte donc l'égalité de deux sommets, l'appartenance d'un sommet à la droite de deux autres, et à un plan de trois autres.

C'est l'homogénéité que la page invoque, rendue explicite par deux tables. Pour toute paire $(i, j)$ d'indices distincts, la table \texttt{pairWord} donne un mot $w$ tel que $\pi_w(i) = 0$ et $\pi_w(j) \in \{1, 5, 6\}$, c'est-à-dire qui envoie $(s_i, s_j)$ sur $(s_0, s_1)$, $(s_0, s''_3)$ ou $(s_0, \iota s_0)$ ; pour toute face $(a, b, c)$, la table \texttt{faceWord} donne un mot qui l'envoie, dans l'ordre, sur $(s_0, s_1, s_2)$. Ces $132 + 20$ propriétés portent sur des permutations de $\{0, \dots, 11\}$ et sont vérifiées par le noyau de Lean (\texttt{decide +kernel}).

Il reste les cas de base. Comme $s_0 = 0$, le sommet $s_k$ est sur la droite $(s_0, s_j)$ si et seulement si $s_k = a\,s_j$ pour un $a \in R$, ce qui annule les trois mineurs d'ordre~$2$ de la matrice de colonnes $s_k$, $s_j$. Pour $j \in \{1, 5, 6\}$ et chacun des trente $k \neq 0, j$, l'un de ces mineurs est une unité de $\mathbf Z[\alpha]$, à savoir $\pm 1$, $\pm(1 + \alpha)$, $\pm(2 + \alpha)$ ou $\pm(3 + 2\alpha)$, d'inverses $\pm\alpha$, $\pm(1 - \alpha)$ et $\pm(2\alpha - 1)$. Pour chaque cas, une identité $1 = u\,(m_{rs}) + c\,(\alpha^2 + \alpha - 1)$, où $m_{rs}$ s'écrit à partir des égalités de coordonnées, donne $1 = 0$, ce qui est exclu dans un anneau non nul. Le point~2 s'en déduit : si $s''$ est sur la droite $(s, s')$, le mot de la paire $(s, s')$ amène $s''$ sur un sommet $s_k$ de la droite $(s_0, s_j)$, avec $k \neq 0, j$ puisque $\pi_w$ est injective. Pour le point~1, le même mot ramène une égalité $s_i = s_j$ à $s_{j'} = 0$ pour $j' \in \{1, 5, 6\}$ ; or $s_1$ a pour première coordonnée $1$, $s''_3$ pour troisième coordonnée $1$, et $\iota s_0$ pour troisième coordonnée l'unité $2 + \alpha$. Pour le point~3, le mot de la face amène $m$ sur un sommet d'indice au moins $3$ dans le plan $(s_0, s_1, s_2)$, c'est-à-dire de coordonnée $z$ nulle, contre le point~4 de l'énoncé précédent.
\end{proof}

Cet énoncé et la quadrique de l'exemple plus bas sont le théorème~E d'Alderliefste \cite[théorème~E et \S\,10]{alderliefste2612b}. Sur $\mathbf Z[t]/(t^2 + t - 1)$, sans inverser aucun premier, l'icosaèdre y est une configuration affine régulière sur toute algèbre non nulle, et sa quadrique n'est singulière qu'au-dessus de~$5$, où c'est un cône. Ce texte a été produit par une IA et n'a été vérifié par aucun humain, de son propre aveu ; il prend le polynôme icosaédral dans les énoncés de l'édition.

\noindent\emph{L'idée.} Modulo~$5$, la quadrique des sommets dégénère en un cône de sommet le centre $o$, et les vecteurs $\bar s = s - o$ deviennent isotropes pour $q_0$. Deux sommets opposés donnent la même direction, de sorte que les douze sommets marquent six points de la conique $q_0 = 0$ dans $\mathbf P^2(\mathbf F_5)$, et ce sont tous ses points. Les $31$ points du plan se partagent alors selon le nombre de tangentes qui y passent : six sur la conique, quinze avec deux tangentes, pour les arêtes, dix sans tangente, pour les faces.

\begin{encadre}
\begin{theoreme}[D'après la page 78, forme complétée par l'édition, la conique de $\mathbf P^2(\mathbf F_5)$\piste{70-icosahedron-char5-conic}]
Sur $\mathbf F_5$, avec $\alpha = 2$ :
\begin{enumerate}
\item $2o = (\alpha', 1 - \alpha', 1 - \alpha')$, $o$ est fixe par $\sigma_0$, $\sigma_1$, $\sigma_2$ et $\iota$, et $q(o) = 0$ ;
\item les douze sommets sont isotropes pour $q_0$ centrée en $o$ : $q_0(\bar s) = 0$ ;
\item les vecteurs non nuls isotropes de $q_0$ sont les douze $\bar s$ et leurs doubles $2\bar s$ ; ces vingt-quatre vecteurs sont distincts ;
\item un point de $\mathbf P^2(\mathbf F_5)$ est sur la conique $q_0 = 0$ si et seulement si c'est l'une des six directions $\bar s_0, \dots, \bar s''_3$ ;
\item les six directions de sommets, les quinze directions $s' - s$ d'arêtes choisies et les dix directions $\bar a + \bar b + \bar c$ des faces $0$ à $9$ sont les trente et un points de $\mathbf P^2(\mathbf F_5)$, chacun une fois ; toute arête et toute face donne l'une de ces directions, tout sommet l'une des six ;
\item la direction $\bar a + \bar b + \bar c$ d'une face $(a, b, c)$ est $\varphi$-orthogonale à $b - a$ et à $c - a$, c'est-à-dire au plan de la face ;
\item par une direction d'arête passent exactement deux tangentes à la conique, par une direction de face aucune ; $q_0$ prend la valeur $1$ ou $4$ sur $60$ vecteurs, la valeur $2$ ou $3$ sur $40$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
L'unicité de la racine $2$ se vérifie sur les cinq éléments de $\mathbf F_5$. Le reste porte sur les $125$ vecteurs de $\mathbf F_5^3$ et sur des listes finies de sommets, d'arêtes et de faces, et chaque point est vérifié par le noyau de Lean. Pour le point~5, l'application qui envoie chacun des trente et un représentants sur son point de $\mathbf P^2(\mathbf F_5)$ est injective, car aucun représentant n'est multiple d'un autre, et surjective, car tout vecteur non nul est multiple de l'un d'eux ; on en tire aussi que $\mathbf P^2(\mathbf F_5)$ a $31$ points. Le point~4 est l'énoncé, vérifié sur les $124$ vecteurs non nuls, que $q_0(v) = 0$ si et seulement si $v$ est multiple d'un des six représentants de sommets. Au point~7, la tangente à la conique au point $\bar s$ est la droite $\varphi(\bar s, \cdot) = 0$, et l'on compte, pour chaque représentant, les six sommets dont la tangente le contient.
\end{proof}

\begin{remarque}
La page~78 donne le tableau des points~4 et~5 et le décompte $125 = 1 + 24 + 60 + 40$ ; les points~6 et~7 sont de l'édition. La vérification confirme ce tableau et la lecture : la réduction modulo~$5$ place les sommets sur le cône isotrope de sommet $o$, les six directions de sommets remplissent la conique, et les $6 + 15 + 10$ directions sont les $31$ points du plan. L'explication des quinze directions d'arêtes par les points extérieurs et des dix directions de faces par les points intérieurs, que la piste laissait à l'édition parce que les mots de la page y sont incertains, est démontrée au point~7, avec la définition par les tangentes ; les classes $\{1, 4\}$ et $\{2, 3\}$ des valeurs de $q_0$ en sont la forme arithmétique, et donnent le décompte $60 + 40$. Les vingt-quatre vecteurs isotropes non nuls sont les sommets de l'icosaèdre et de son homothétique de rapport~$2$ : ce sont les \q{deux icos.} de la page. Pour la fidélité, la démonstration n'utilise ni corps ni calcul de normes au-delà de trente mineurs inversibles : elle vaut sur tout anneau non nul où $\alpha^2 + \alpha = 1$, donc en caractéristique $2$ (sur une $\mathbf F_4$-algèbre) et $5$. L'argument d'homogénéité de la page suffit, une fois les deux tables de mots vérifiées, et la marge \q{c'est en fait faux en car.~$2$ !} ne vise donc ni le non-alignement ni le plan de la face. Le vecteur de translation de $\iota$ en caractéristique~$2$ est $(\alpha', \alpha, \alpha)$, et non le $(\alpha', 1, 1)$ lu sur la page~91.
\end{remarque}

\begin{enonce}[Pages 75 et 87, l'ordre du groupe\pisteresolue{70-icosahedron-integral-faithful}]
Soit $R$ un anneau commutatif non nul où $\alpha^2 + \alpha - 1 = 0$. Le groupe $G$ des permutations de $R^3$ engendré par $\sigma_0$, $\sigma_1$, $\sigma_2$ est d'ordre $120$ ; il agit fidèlement sur les douze sommets, et le groupe des permutations de $\{0, \dots, 11\}$ engendré par les trois permutations du premier énoncé est lui aussi d'ordre $120$.
\end{enonce}

\begin{proof}
Pour les permutations, une table de $120$ mots en $\pi_0$, $\pi_1$, $\pi_2$, de longueur au plus $15$, obtenue par un parcours en largeur, donne $120$ permutations distinctes, et une seconde table dit sur quel mot de la première la multiplication à gauche par chaque $\pi_k$ envoie chacun d'eux. Comme les $\pi_k$ sont des involutions, l'ensemble de ces $120$ permutations contient $1$ et est stable par multiplication à gauche par les générateurs et leurs inverses : il contient le groupe engendré, qui le contient. Ces vérifications sont faites par le noyau de Lean (\texttt{decide +kernel}). Pour $G$, on compare les deux morphismes du groupe libre à trois générateurs, vers $G$ et vers le groupe des permutations des indices. Par récurrence sur les mots, l'image $g$ d'un mot dans $G$ envoie le sommet d'indice $i$ sur celui d'indice $\pi(i)$, où $\pi$ est l'image du même mot, et $g$ est affine, $g(x, y, z) = g(0) + x\,(g(e_1) - g(0)) + y\,(g(e_2) - g(0)) + z\,(g(e_3) - g(0))$, propriété stable par composition. Si $g = 1$, $\pi$ fixe tous les indices, puisque les sommets sont distincts ; si $\pi = 1$, $g$ fixe $s_0 = 0$, $s_1 = e_1$, $s_2 = e_2$, $s_3 = e_3$, donc $g = 1$. Les deux noyaux coïncident, et $G$ est isomorphe au groupe des permutations.
\end{proof}

Voir \texttt{card\_icoPermGroup} et \texttt{card\_icoGroup} dans \href{\leanblob/Geometry/Folder70.lean}{\texttt{Folder70.\allowbreak{}lean}}. La page~87 admet l'ordre $120$ (\q{si nous admettons que $G$ est d'ordre $120$}) ; il vaut sur tout anneau non nul où $\alpha^2 + \alpha = 1$, caractéristiques $2$ et $5$ comprises. Que $G$ soit $\mathfrak A_5 \times \mathbf Z/2$, que les trente paires listées soient l'orbite de l'arête $\{s_0, s_1\}$, et les relations de la page~76 font l'objet de l'énoncé suivant ; la quadrique des pages~101 et~102, de l'exemple d'après. N'est pas démontrée ici la proposition \q{régulière $\Rightarrow$ fidèle} de la page~109 : les réalisations acceptables et régulières de l'icosaèdre combinatoire ne sont pas formalisées.

\begin{enonce}[Pages 75 et 76, les relations entre arêtes, coarêtes, faces et cofaces ; le groupe]\verifie[\leanblobmain]{Geometry/Folder70Group}\leavevmode
Soit $R$ un anneau commutatif où $\alpha^2 + \alpha - 1 = 0$. Les coarêtes sont les paires de sommets à distance~$2$ sur l'icosaèdre, les cofaces les triangles de coarêtes.
\begin{enumerate}
\item (Page 75) Les trente coarêtes ont $q_0 = \alpha + 2$.
\item (Page 76) Soient $\Delta$ (resp.\ $\Delta'$) l'ensemble des vecteurs $\pm(s_j - s_i)$ sur les arêtes (resp.\ coarêtes) $\{i, j\}$, et $\Phi$ (resp.\ $\Phi'$) celui des barycentres doublés centrés $2(s_i + s_j + s_k) - 3 \cdot 2c$ des faces (resp.\ cofaces), où $2c = \iota s_0$. Alors $\Delta = \alpha\Delta'$, $\Delta' = \alpha'\Delta$, $\Phi' = (2\alpha - 1)\Phi$ et $\Phi = (2\alpha' - 1)\Phi'$.
\item Les trente arêtes listées sont exactement l'orbite de $\{s_0, s_1\}$, sous le groupe des permutations des sommets comme sous $G$.
\item Le groupe des permutations des sommets est isomorphe à $\mathfrak A_5 \times \mathbf Z/2$, et $G$ aussi si $R$ est non nul.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) et (2) se vérifient coordonnée par coordonnée, sur des tables explicites qui disent quelle arête (coarête, face, coface) va avec laquelle, par combinaison linéaire de $\alpha^2 + \alpha - 1 = 0$ ; comme $2c = \iota s_0$, rien n'est divisé par~$2$. (3) Pour chacune des $120$ permutations de la table de l'énoncé précédent, le noyau calcule l'image de l'arête $\{s_0, s_1\}$, et un mot explicite envoie $\{s_0, s_1\}$ sur chaque arête listée ; on passe à $G$ par le groupe libre, comme plus haut. (4) $\sigma_k$ permute les cinq triples de paires d'arêtes opposées deux à deux orthogonales par une double transposition $\pi_k$ ; $\sigma_k \mapsto (\pi_k, -1)$ s'étend en un morphisme, ce que le noyau vérifie sur la table des $120$ éléments, injectif par un calcul de noyau, donc bijectif puisque $120 = 60 \cdot 2$.
\end{proof}

\begingroup\raggedright
\noindent Voir \texttt{q0\_coedge}, \texttt{edgeVecs\_eq\_smul}, \texttt{coedgeVecs\_eq\_smul}, \texttt{cofaceBarys\_eq\_smul}, \texttt{faceBarys\_eq\_smul}, \texttt{edge\_orbit\_perm}, \texttt{edge\_orbit}, \texttt{icoPermGroupEquiv} et \texttt{icoGroupEquiv} dans \href{\leanblobmain/Geometry/Folder70Group.lean}{\texttt{Folder70Group.\allowbreak{}lean}}. Les coarêtes et les cofaces sont celles de la lecture (\S\,VII, pages~75 et~76). Les points~(3) et~(4) sont des compléments de l'édition : la page~85 décrit $G$ comme le groupe des automorphismes de l'icosaèdre combinatoire épinglé, et la page~87 en admet l'ordre. Les autres relations de la page~76, $\Psi = \mu\Phi$ et $\Sigma = \rho S$, dont les légendes sont incertaines, ne sont pas démontrées.\par\endgroup

\noindent\emph{L'idée.} Une fonction quadratique a dix coefficients ; neuf sommets la fixent à un facteur près, et le mineur qui le dit est une unité de $\mathbf Z[\alpha]$, de sorte que l'unicité vaut sur tout anneau. Le reste se lit sur des déterminants : celui de la quadrique projective, $-\alpha - 3$, est de norme $5$, et la quadrique est lisse exactement quand $5$ est inversible ; modulo~$5$, elle dégénère en un cône de sommet le centre.

\begin{encadre}
\begin{exemple}[Grothendieck, pages 101, 102 et 106, la quadrique de l'icosaèdre\pisteresolue{70-icosahedron-integral-faithful}]
Soit $R$ un anneau commutatif où $\alpha^2 + \alpha - 1 = 0$, et $q = x^2 + y^2 + z^2 - \alpha yz + zx + xy - (x + y + z)$.
\begin{enumerate}
\item $q$ est invariante par $\sigma_0$, $\sigma_1$, $\sigma_2$ et s'annule aux douze sommets ; toute fonction quadratique $F = a x^2 + \dots + k$ qui s'annule en $s_0, s_1, s_2, s_3, s'_3, s''_3, \iota s_0, \iota s_1, \iota s_2$ est égale à $a\,q$. La quadrique passant par les sommets est donc unique.
\item Sa partie quadratique $q_0$ a pour demi-discriminant $\delta'(q_0) = 1$ ; sa matrice polaire $\bigl(\begin{smallmatrix} 2 & 1 & 1 \\ 1 & 2 & -\alpha \\ 1 & -\alpha & 2 \end{smallmatrix}\bigr)$ a pour déterminant~$2$.
\item La quadrique projective $Q(x, y, z, t) = q_0(x, y, z) - (x + y + z)\,t$ a pour discriminant $-\alpha - 3$, de norme $(-\alpha - 3)(-\alpha' - 3) = 5$ ; il est inversible si et seulement si $5$ l'est, et alors le seul zéro commun des quatre dérivées partielles de $Q$ est $0$ : $Q$ est lisse.
\item Si $5 = 0$ et $\alpha = 2$, les zéros communs des dérivées partielles sont les multiples de $(1, 2, 2, 1)$, qui est sur $Q$ : la quadrique est un cône de sommet le centre $o = (1, 2, 2)$. Sur un corps, $Q$ a un point singulier si et seulement si la caractéristique est~$5$.
\end{enumerate}
\end{exemple}
\end{encadre}

\begin{proof}
L'invariance se vérifie en développant $q \circ \sigma_k$, pour tout $\alpha$. Pour l'unicité, une fonction quadratique a dix coefficients, et ses valeurs aux sommets sont des formes linéaires en ces coefficients. Sur les neuf sommets cités, le mineur d'ordre~$9$ pris hors de la colonne de $x^2$ vaut $13\alpha + 21$, unité de $\mathbf Z[\alpha]$ d'inverse $13\alpha - 8$ (de norme $-1$) : chacun des neuf coefficients restants, diminué de $a$ fois le coefficient correspondant de $q$, est une combinaison à coefficients dans $\mathbf Z[\alpha]$ des neuf valeurs, par exemple, pour la fonction $F$, $d + a = F(s_1) - F(s_0)$ et $k = F(s_0)$. La page fait le même calcul par l'invariance (\q{c'est clair}) ; ici l'invariance n'est pas même nécessaire, et l'énoncé vaut sur tout anneau, sans diviser par rien.

Le demi-discriminant de $a x^2 + b y^2 + c z^2 + u yz + v zx + w xy$ est le polynôme $4abc + uvw - au^2 - bv^2 - cw^2$, dont le double est le déterminant de la matrice polaire. Pour $q_0$, il vaut $4 - \alpha - \alpha^2 - 1 - 1 = 2 - (\alpha^2 + \alpha) = 1$ : c'est la \q{merveille} de la page~101, et elle vaut aussi en caractéristique~$2$. Le déterminant d'ordre~$4$ de la matrice (22), développé selon la première ligne, vaut $\alpha^2 - 4 = -\alpha - 3$. Comme $(-\alpha - 3)(\alpha - 2) = 5$ et $(-\alpha - 3)^2 = 5(\alpha + 2)$, le discriminant divise $5$ et $5$ divise son carré, de sorte que l'un est inversible si et seulement si l'autre l'est. Les lignes de la matrice sont les dérivées partielles de $Q$ (et $v \cdot Mv = 2Q(v)$) ; une matrice de déterminant inversible n'a pas de noyau, d'où la lissité. En caractéristique~$5$, $\alpha^2 + \alpha - 1 = (\alpha - 2)^2$, donc $\alpha = 2$ sur un corps ; le système $Mv = 0$ se réduit alors, modulo~$5$, à $x = t$, $y = z = 2t$, et $Q(1, 2, 2, 1) = 1 + 4 + 4 - 8 + 2 + 2 - 5 = 0$.
\end{proof}

\begin{remarque}
Voir \texttt{q\_sigma}, \texttt{quadric\_unique}, \texttt{halfDisc\_q}, \texttt{det\_qMat4}, \texttt{norm\_disc}, \texttt{isUnit\_det\_qMat4\_iff}, \texttt{qHom\_smooth}, \texttt{qMat4\_ker\_char\_five} et \texttt{qHom\_singular\_iff} dans \href{\leanblob/Geometry/Folder70.lean}{\texttt{Folder70.\allowbreak{}lean}}. La lissité est formalisée par l'absence de zéro commun non nul des dérivées partielles, lues sur la matrice polaire ; on n'a pas construit le schéma projectif ni utilisé le critère jacobien de Mathlib. L'unicité est démontrée parmi les fonctions quadratiques affines, non parmi les quadriques projectives, ce qui revient au même ici puisque $Q$ est l'homogénéisée de $q$. Que le cône de caractéristique~$5$ soit un cône sur une conique lisse découle de $\delta'(q_0) = 1$ et de \texttt{conic\_iff} plus haut, mais n'est pas énoncé comme un théorème séparé.
\end{remarque}

Les pages~9 à~25 écrivent toute réalisation affine régulière par réflexions du polytope $\{p_1, \dots, p_n\}$ dans le repère des sommets $(s_0, \dots, s_{n+1})$, avec $n$ paramètres $\alpha_0, \dots, \alpha_{n-1}$ (\lot{70}{1}{15}, \lot{70}{2}{23}) ; la page~67 énonce pour $n = 2$, sans démonstration, \q{$\rho_s^p = \mathrm{id} \iff F_p(\alpha) = 0$} (\lot{70}{4}{67}). En coordonnées barycentriques $(t_0, \dots, t_{n+1})$ relatives à ce repère, sur un anneau commutatif $R$, on pose $\ell_i = t_i - t_{i+1} + (1 + \alpha_i)(t_{i+2} + \dots + t_{n+1})$, $\sigma_i = \mathrm{id} + \ell_i \otimes (s_{i+1} - s_i)$ pour $0 \leq i \leq n$, et $w_k = s_{k+1} - s_k$.

\noindent\emph{L'idée.} Chaque $\sigma_i$ est une réflexion : elle ajoute à $x$ le multiple $\ell_i(x)$ du vecteur $w_i$, avec $\ell_i(w_i) = -2$. Le produit $\rho = \sigma_k\sigma_{k+1}$ ne déplace les points que parallèlement au plan $\langle w_k, w_{k+1}\rangle$, où il a pour trace $\alpha_k$ et pour déterminant~$1$, comme une rotation d'angle $2\pi/p$ quand $\alpha_k = 2\cos(2\pi/p)$. Pour $p = 3$, $4$, $5$, l'ordre se lit alors sur des identités polynomiales, valables sur tout anneau.

\begin{encadre}
\begin{theoreme}[D'après les pages 19, 23 à 25 et 67, forme générale de l'édition, formules universelles\piste{70-universal-formulae-double-cosines}]
Soit $R$ un anneau commutatif, $n \geq 1$ et $\alpha_0, \dots, \alpha_{n-1} \in R$.
\begin{enumerate}
\item Quels que soient les $\alpha_i$, $\sigma_i^2 = 1$ et $\sigma_i\sigma_j = \sigma_j\sigma_i$ pour $i + 2 \leq j \leq n$ ; $\sigma_i$ conserve $t_0 + \dots + t_{n+1}$, $\sigma_i s_i = s_{i+1}$, $\sigma_i s_j = s_j$ pour $j < i$, et $\sigma_i s_j = s_j + (1 + \alpha_i) w_i$ pour $i + 2 \leq j \leq n + 1$.
\item Pour $k \leq n - 1$, l'image de $\sigma_k\sigma_{k+1} - 1$ est contenue dans le plan $\langle w_k, w_{k+1}\rangle$, et $(t - 1)(t^2 - \alpha_k t + 1)$ annule $\sigma_k\sigma_{k+1}$.
\item Si $R$ est non nul, $\sigma_k\sigma_{k+1}$ est d'ordre exactement $3$, $4$ ou $5$ si et seulement si, respectivement, $\alpha_k = -1$, $\alpha_k = 0$ ou $\alpha_k^2 + \alpha_k - 1 = 0$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
Comme $\ell_i(w_i) = -2$, $\ell_i(\sigma_i x) = -\ell_i(x)$, d'où $\sigma_i^2 = 1$. Pour $i + 2 \leq j \leq n$, $\ell_i(w_j) = (1 + \alpha_i)(1 - 1) = 0$ et $\ell_j(w_i) = 0$, de sorte que $\sigma_i\sigma_j x = x + \ell_i(x) w_i + \ell_j(x) w_j = \sigma_j\sigma_i x$. Les coordonnées de $w_i$ sont de somme nulle, et le tableau se lit sur les valeurs $\ell_i(s_j)$.

Soit $\rho = \sigma_k\sigma_{k+1}$. On a $\rho x = x + \ell_k(\sigma_{k+1}x)\, w_k + \ell_{k+1}(x)\, w_{k+1}$, et, puisque $\ell_{k+1}(w_k) = 1$ et $\ell_k(w_{k+1}) = 2 + \alpha_k$,
\[
\rho w_k = (1 + \alpha_k) w_k + w_{k+1}, \qquad \rho w_{k+1} = -(2 + \alpha_k) w_k - w_{k+1}.
\]
Sur $W = \langle w_k, w_{k+1}\rangle$, $\rho$ a pour trace $\alpha_k$ et pour déterminant $1$ : $\rho^2 - \alpha_k\rho + 1$ est nul sur $W$, qui contient l'image de $\rho - 1$, d'où le point~2. Pour le point~3, $\rho^m x = x + \sum_{j < m} \rho^j(\rho x - x)$ ; sur $W$, $\sum_{j < 3} \rho^j = (1 + \alpha_k)\rho$, $\sum_{j < 4} \rho^j = \alpha_k\bigl((1 + \alpha_k)\rho - 1\bigr)$ et $\sum_{j < 5} \rho^j = (\alpha_k^2 + \alpha_k - 1)(\alpha_k\rho - 1)$, nuls sous l'hypothèse correspondante, de sorte que $\rho^p = 1$. Réciproquement, $\rho s_k = s_{k+1}$, $\rho s_{k+1} = s_{k+2} + (1 + \alpha_k) w_k$, $\rho s_{k+2} = s_k$ : sur $\langle s_k, s_{k+1}, s_{k+2}\rangle$, $\rho(a, b, c) = \bigl(c - (1 + \alpha)b, a + (1 + \alpha)b, b\bigr)$, $\alpha = \alpha_k$. Les itérés de $s_k = (1, 0, 0)$ sont $(0, 1, 0)$, $(-1 - \alpha, 1 + \alpha, 1)$, $(-2\alpha - \alpha^2, \alpha + \alpha^2, 1 + \alpha)$, puis des vecteurs de dernières coordonnées $(\alpha^3 + \alpha^2 - \alpha, \alpha + \alpha^2)$ et, avec $P = \alpha^2 + \alpha - 1$, $\bigl((\alpha^2 - 1)P, \alpha P\bigr)$. Ainsi $\rho^3 s_k = s_k$ force $1 + \alpha = 0$ ; $\rho^4 s_k = s_k$ force $\alpha + \alpha^2 = 0 = \alpha^3 + \alpha^2 - \alpha$, d'où $\alpha = \alpha(\alpha + \alpha^2) - (\alpha^3 + \alpha^2 - \alpha) = 0$ ; $\rho^5 s_k = s_k$ force $\alpha P = 0 = (\alpha^2 - 1)P$, d'où $P = \alpha \cdot \alpha P - (\alpha^2 - 1)P = 0$. Sous chaque hypothèse, les itérés d'ordre $m < p$ ont une coordonnée égale à $1$ (ou à $\alpha + \alpha^2 = 1$) là où $s_k$ a $0$, de sorte que $\rho^m \neq 1$ dès que $R$ est non nul.
\end{proof}

La figure~\ref{fig:70-ordres} montre le point~3 sur $\mathbf R$. Le plan affine $s_k + W$ contient $s_k$, $s_{k+1} = s_k + w_k$ et $s_{k+2} = s_{k+1} + w_{k+1}$, et $\rho$ le conserve, puisque $\rho x - x \in W$. Sa partie linéaire, de trace $\alpha_k$ et de déterminant~$1$, est conjuguée à la rotation d'angle $2\pi/p$ quand $\alpha_k = 2\cos(2\pi/p)$ : les valeurs $-1$, $0$ et $(\sqrt 5 - 1)/2$, racine de $\alpha^2 + \alpha - 1$, donnent $p = 3$, $4$, $5$. L'orbite de $s_k$ est alors un polygone régulier à $p$ sommets, sur lequel $s_{k+1} = \rho s_k$ suit $s_k$ et $s_{k+2} = \rho^{-1} s_k$ le précède.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, >=stealth, every node/.style={font=\small}]
\foreach \p/\dx/\al in {3/0/{\alpha_k = -1}, 4/4.2/{\alpha_k = 0}, 5/8.4/{\alpha_k^2 + \alpha_k = 1}} {
  \begin{scope}[xshift=\dx cm]
  \pgfmathsetmacro{\stp}{360/\p}
  \pgfmathsetmacro{\anA}{90+\stp}
  \pgfmathsetmacro{\anB}{90-\stp}
  \fill[black!8] (-90:1.25) \foreach \j in {1,...,\p} { -- ({-90+\j*\stp}:1.25) } -- cycle;
  \draw[black!55] (-90:1.25) \foreach \j in {1,...,\p} { -- ({-90+\j*\stp}:1.25) } -- cycle;
  \fill[black!45] (0,0) circle (1.1pt);
  \draw[->, black!70] ({-90+0.18*\stp}:0.5) arc[start angle={-90+0.18*\stp}, end angle={-90+0.82*\stp}, radius=0.5];
  \node[black!70] at ({-90+0.5*\stp}:0.25) {\footnotesize $\rho$};
  \foreach \j in {1,...,\p} \fill ({-90+\j*\stp}:1.25) circle (1.6pt);
  \node[below=2pt] at (-90:1.25) {$s_k$};
  \node[anchor=\anA, inner sep=3pt] at ({-90+\stp}:1.25) {$s_{k+1}$};
  \node[anchor=\anB, inner sep=3pt] at ({-90-\stp}:1.25) {$s_{k+2}$};
  \node at (0,-2.05) {$p = \p$, \ $\al$};
  \end{scope}
}
\node[anchor=south, inner sep=3pt] at ([shift={(4.2,0)}]90:1.25) {$\rho^2 s_k$};
\node[anchor=234, inner sep=3pt] at ([shift={(8.4,0)}]54:1.25) {$\rho^2 s_k$};
\node[anchor=306, inner sep=3pt] at ([shift={(8.4,0)}]126:1.25) {$\rho^3 s_k$};
\end{tikzpicture}
\caption{L'orbite de $s_k$ sous $\rho = \sigma_k\sigma_{k+1}$ dans le plan affine $s_k + W$, sur $\mathbf R$, dans une coordonnée affine où la partie linéaire de $\rho$ est une rotation. Le centre est le point fixe de $\rho$ dans ce plan. Pour $p = 3$, $\rho^2 s_k = s_{k+2}$. L'autre racine de $\alpha^2 + \alpha - 1$, $-(1 + \sqrt 5)/2 = 2\cos(4\pi/5)$, donne la rotation d'angle $4\pi/5$ et le pentagone étoilé.}
\label{fig:70-ordres}
\end{figure}

\begin{remarque}
Voir \texttt{usig\_mul\_self}, \texttt{usig\_comm}, \texttt{sum\_usig}, \texttt{rho\_cubic}, \texttt{orderOf\_rho\_eq\_three}, \texttt{orderOf\_rho\_eq\_four} et \texttt{orderOf\_rho\_eq\_five} dans \href{\leanblob/Geometry/Folder70.lean}{\texttt{Folder70.\allowbreak{}lean}}. La lecture démontre le critère sur un corps où $p$ est inversible ; pour $p = 3$, $4$, $5$, les seules valeurs des polytopes réguliers finis, il vaut sur tout anneau, en toute dimension, caractéristiques $2$, $3$ et $5$ comprises. Les générateurs des pages~74 et~75 sont le cas $n = 2$, $(\alpha_0, \alpha_1) = (-1, \alpha)$ (\texttt{usig\_emb}, \texttt{ico\_orderOf}) ; tétraèdre $(-1, -1)$, cube $(0, -1)$, octaèdre $(-1, 0)$ et dodécaèdre $(\alpha, -1)$ sont les autres solides de Platon, et l'autre racine de $\alpha^2 + \alpha - 1$, celle des polyèdres étoilés de la page~69, vérifie les mêmes identités. Le critère pour $p$ quelconque fait l'objet de l'énoncé suivant ; n'est pas démontré le passage de la définition d'une réalisation régulière à la forme normale (pages~7 à~18).
\end{remarque}

\noindent\emph{L'idée.} Le vecteur $s_k$ est cyclique pour $\rho$, de sorte que $\rho^m = 1$ équivaut à la divisibilité de $t^m - 1$ par le polynôme $\chi$ que $\rho$ annule. Si $\zeta$ et $\zeta^{-1}$ sont les racines de $t^2 - \alpha_k t + 1$, $\rho$ a l'ordre de $\zeta$, et il est d'ordre $p$ quand $\zeta$ est racine primitive $p$-ième de l'unité, c'est-à-dire quand $\alpha_k = \zeta + \zeta^{-1}$ est racine de $\Psi_p$, comme $2\cos(2\pi/p)$.

\begin{encadre}
\begin{theoreme}[D'après la page 67, forme de l'édition, le critère pour tout $p$\piste{70-universal-formulae-double-cosines}]
Soit $n \geq 1$, $k \leq n - 1$ et $\rho = \sigma_k\sigma_{k+1}$.
\begin{enumerate}
\item Si $R$ est non nul, pour tout $m \geq 0$, $\rho^m = 1$ si et seulement si $\chi = (t - 1)(t^2 - \alpha_k t + 1)$ divise $t^m - 1$ dans $R[t]$.
\item Pour $p \geq 3$, soit $\Psi_p \in \mathbf Z[x]$ le polynôme minimal de $2\cos(2\pi/p)$, de degré $d$. Alors $x^d\,\Psi_p(x + x^{-1}) = \Phi_p(x)$, le $p$-ième polynôme cyclotomique ; en particulier $2d = \deg \Phi_p$, l'indicatrice d'Euler de $p$.
\item Si $R = K$ est un corps de caractéristique~$0$ et $p \geq 3$, $\rho$ est d'ordre exactement $p$ si et seulement si $\Psi_p(\alpha_k) = 0$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
Pour le point~1, $\chi(\rho) = 0$ par le point~2 du théorème précédent, d'où une implication. Réciproquement, si $\rho^m = 1$, le reste $r = r_0 + r_1 t + r_2 t^2$ de la division de $t^m - 1$ par $\chi$, unitaire, vérifie $r(\rho) = 0$ ; appliqué à $s_k$, il donne $r_0 s_k + r_1 s_{k+1} + r_2\bigl(s_{k+2} + (1 + \alpha_k) w_k\bigr) = 0$, et les coordonnées $k + 2$, $k + 1$, $k$ donnent $r_2 = r_1 = r_0 = 0$ : le vecteur $s_k$ est cyclique.

Pour le point~2, soit $\zeta = e^{2i\pi/p}$, de sorte que $c = \zeta + \zeta^{-1} = 2\cos(2\pi/p)$. Le polynôme $T = \sum_{i \leq d} c_i\, x^{d-i}(x^2 + 1)^i$, où $\Psi_p = \sum c_i x^i$, est à coefficients entiers, de degré au plus $2d$, de terme constant $c_d = 1$, et vaut $z^d\,\Psi_p(z + z^{-1})$ en tout $z \neq 0$ ; il s'annule en $\zeta$, donc $\Phi_p$, polynôme minimal de $\zeta$ sur $\mathbf Z$, le divise : $T = \Phi_p\, g$. Le corps $\mathbf Q(c)$ est réel et ne contient pas $\zeta$, dont la partie imaginaire $\sin(2\pi/p)$ n'est pas nulle ; comme $\mathbf Q(c) \subset \mathbf Q(\zeta)$, $\deg \Phi_p = [\mathbf Q(\zeta) : \mathbf Q] = d\,[\mathbf Q(\zeta) : \mathbf Q(c)] \geq 2d$. Ainsi $g$ est constant, et $g = T(0)/\Phi_p(0) = 1$.

Pour le point~3, soit $\zeta$ une racine de $t^2 - \alpha_k t + 1$ dans une clôture algébrique $L$ de $K$ ; $\zeta \neq 0$ et $\alpha_k = \zeta + \zeta^{-1}$. La divisibilité du point~1 se lit dans $L[t]$, où $\chi = (t - 1)(t - \zeta)(t - \zeta^{-1})$ et où $t^m - 1$, pour $m \geq 1$, est à racines simples : $\rho^m = 1$ si et seulement si $\zeta^m = 1$ et $\zeta^2 \neq 1$. Si $\zeta^2 = 1$, $\rho$ est d'ordre infini et $\zeta$ n'est pas racine primitive $p$-ième de l'unité ; sinon $\rho$ et $\zeta$ ont le même ordre. Donc $\rho$ est d'ordre $p$ si et seulement si $\zeta$ est racine primitive $p$-ième, c'est-à-dire $\Phi_p(\zeta) = 0$, soit, par le point~2, $\zeta^d\,\Psi_p(\alpha_k) = 0$.
\end{proof}

\begin{remarque}
Voir \texttt{rho\_pow\_eq\_one\_iff}, \texttt{chi\_dvd\_iff}, \texttt{recip\_minpoly\_cos} et \texttt{orderOf\_rho\_eq\_iff} dans \href{\leanblob/Geometry/Folder70.lean}{\texttt{Folder70.\allowbreak{}lean}}. C'est le \q{$\rho_s^p = \mathrm{id} \iff F_p(\alpha) = 0$} de la page~67, en toute dimension, avec $F_p = \Psi_p$ ; $\Psi_3 = x + 1$, $\Psi_4 = x$, $\Psi_5 = x^2 + x - 1$ redonnent le théorème précédent sur $\mathbf Q$. La caractéristique~$0$ sert deux fois : $t^m - 1$ est à racines simples, et les racines de $\Phi_p$ sont exactement les racines primitives $p$-ièmes. Pour $p = 3$, $4$, $5$, le théorème précédent vaut en toute caractéristique ; en caractéristique positive, le critère pour $p$ quelconque n'est pas démontré ici.
\end{remarque}
\section[Cote 86 : les cinq trièdres de l'icosaèdre et l'icosaèdre gauche]{Cote 86 : les cinq trièdres de l'icosaèdre et l'icosaèdre gauche\protect\verifie{Geometry/Folder86}}\label{sec:86}

\rubrique{Le feuillet} La cote 86, \emph{[Polyèdres réguliers] : notes manuscrites (s.d.)}, trente-deux pages, reprend l'icosaèdre comme un objet purement combinatoire. Sous la chemise \q{Cours}, la page~18 définit une permutation $\rho$ des quinze directions d'arêtes par le côté du pentagone d'un sommet opposé à l'arête, et la page~19 affirme $\rho^3 = \mathrm{id}$ (\lot{86}{1}{18}, \lot{86}{1}{19}). Ses orbites sont les cinq \q{trièdres distingués}. La page~20 montre que deux arêtes orthogonales n'ont pas de sommet commun et que les cinq arêtes d'un sommet ont des trièdres distincts (\lot{86}{1}{20}). Les pages~21 et~22 en tirent que le groupe $G$ des automorphismes opère sur les trièdres par permutations paires et munissent l'ensemble $T$ des trièdres d'une orientation canonique (\lot{86}{2}{21}, \lot{86}{2}{22}). La conclusion des pages~23 à~25 est que $G \to \mathfrak S_T$ a pour image $\operatorname{Alt}_T$ et pour noyau le sous-groupe engendré par l'antipodisme (\lot{86}{2}{23}, \lot{86}{2}{25}). Les pages~26 à~30 reconstruisent l'icosaèdre gauche $\bar\Pi = \Pi/\iota$, aujourd'hui l'hémi-icosaèdre, à partir de l'ensemble orienté $T$, et les pages~31 et~32, d'une autre encre, donnent le tableau des ensembles de drapeaux et les trois involutions sur les numérotations $(a_1, \ldots, a_5)$ (\lot{86}{2}{26}, \lot{86}{2}{30}, \lot{86}{2}{31}, \lot{86}{2}{32}).

\rubrique{Conventions} Les sommets sont $\{0, \ldots, 11\}$ : $0$ et $11$ sont deux sommets opposés, $1, \ldots, 5$ et $6, \ldots, 10$ les deux pentagones de leurs voisins ; la liste des voisins est donnée une fois pour toutes, et tout le reste est calculé à partir de l'adjacence. Pour une face $\{x, y, z\}$, $\operatorname{o}(x, y, z)$ est le troisième sommet de l'autre face qui borde $\{x, y\}$ ; l'antipode $\iota x$ est l'unique sommet qui n'est ni $x$, ni un voisin de $x$, ni un voisin d'un voisin de $x$. $G$ est le groupe des bijections de l'ensemble des sommets qui conservent l'adjacence dans les deux sens. Un drapeau est un triangle orienté $(s, t, u)$ : le sommet $s$, l'arête $\{s, t\}$, la face $\{s, t, u\}$ ; il y en a $120$. Une arête est un couple de sommets adjacents, considéré à l'ordre près ; deux arêtes ont même direction si elles sont égales ou antipodales. Pour une arête $\{s, t\}$ de faces $\{s, t, u\}$ et $\{s, t, v\}$, on pose $\rho_0(s, t) = \{\operatorname{o}(s, u, t), \operatorname{o}(s, v, t)\}$, le côté $\{\Pi_{s,u}, \Pi_{s,v}\}$ de la page~18 (figure~\ref{fig:86-rho}). Les numérotations de $T$ sont les bijections $\{1, \ldots, 5\} \to T$, composées à droite par les permutations des places : $(a \circ \tau)(k) = a(\tau(k))$.

\rubrique{Énoncés}
\begin{enonce}[Pages 18 à 20 et 23, les trièdres distingués\piste{86-combinatorial-five-triedres}]\leavevmode
\begin{enumerate}
\item $\rho_0(s, t)$ est une arête et ne dépend pas de celle des deux faces que l'on appelle $u$ ; $\rho_0(t, s)$ est l'antipode de $\rho_0(s, t)$ ; si deux arêtes ont même direction, leurs images aussi. On obtient une permutation $\rho$ des quinze directions, avec $\rho^3 = \mathrm{id}$, sans point fixe, et $\rho^2\overline{\{s, t\}} = \overline{\{u, \iota v\}}$.
\item Il y a cinq orbites, les trièdres ; deux arêtes de même trièdre et de directions différentes n'ont aucun sommet commun ; en chaque sommet, les cinq arêtes ont des trièdres deux à deux distincts, et chaque trièdre est représenté. Chaque trièdre est donc une partition des douze sommets en six arêtes.
\item (Page~23) Pour une face $\{u, v, w\}$, avec $u_1 = \operatorname{o}(v, w, u)$, $v_1 = \operatorname{o}(w, u, v)$, $w_1 = \operatorname{o}(u, v, w)$, les directions $\overline{\{u, v_1\}}$, $\overline{\{v, w_1\}}$, $\overline{\{w, u_1\}}$ sont dans un même trièdre, $\overline{\{u, w_1\}}$, $\overline{\{v, u_1\}}$, $\overline{\{w, v_1\}}$ dans un autre, et ces deux trièdres et ceux des trois côtés de la face sont les cinq trièdres. Les arêtes $\{u, v\}$ et $\{v, w_1\}$ ne sont jamais dans le même trièdre.
\end{enumerate}
\end{enonce}

\begin{proof}
Ce sont des énoncés finis sur l'icosaèdre, vérifiés par le noyau de Lean (\texttt{decide}), sans évaluation compilée. Pour~(2), on étiquette les trente arêtes par $\{0, \ldots, 4\}$ et l'on vérifie que deux arêtes ont la même étiquette si et seulement si la direction de l'une est celle de l'autre, de son image par $\rho$ ou de son image par $\rho^2$ : les étiquettes sont alors les orbites, et l'étiquetage n'est qu'un nom donné à chacune.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm, y=1cm, pt/.style={circle, fill, inner sep=1.3pt}, lab/.style={font=\scriptsize, inner sep=1pt}]
\coordinate (s) at (0,0);
\coordinate (q0) at (0.00,-1.50);
\coordinate (q1) at (1.43,-0.46);
\coordinate (q2) at (0.88,1.21);
\coordinate (q3) at (-0.88,1.21);
\coordinate (q4) at (-1.43,-0.46);
\fill[black!7] (s) -- (q0) -- (q1) -- cycle; \fill[black!7] (s) -- (q0) -- (q4) -- cycle;
\draw (q0) -- (q1) -- (q2) -- (q3) -- (q4) -- cycle;
\foreach \k in {1,2,3,4} \draw (s) -- (q\k);
\draw[very thick] (s) -- (q0);
\draw[very thick] (q2) -- (q3);
\node[pt] at (q0) {}; \node[lab] at (0.00,-1.88) {$t$};
\node[pt] at (q1) {}; \node[lab] at (1.85,-0.58) {$u$};
\node[pt] at (q2) {}; \node[lab] at (1.15,1.52) {$\Pi_{s,u}$};
\node[pt] at (q3) {}; \node[lab] at (-1.15,1.52) {$\Pi_{s,v}$};
\node[pt] at (q4) {}; \node[lab] at (-1.85,-0.58) {$v$};
\node[pt] at (s) {}; \node[lab, fill=white] at (18:0.42) {$s$};
\node[font=\scriptsize] at (0.55,-0.55) {};
\end{tikzpicture}
\caption{L'étoile du sommet $s$ et la règle $\rho_0$ de la page~18. Les faces grisées sont $\{s, t, u\}$ et $\{s, t, v\}$ ; $\Pi_{s,u} = \operatorname{o}(s, u, t)$ est le troisième sommet de l'autre face qui borde $\{s, u\}$, et de même pour $\Pi_{s,v}$. L'arête $\rho_0(s, t) = \{\Pi_{s,u}, \Pi_{s,v}\}$ (en gras) est le côté du pentagone de $s$ opposé à $t$. Figure de l'édition ; Grothendieck dessine en marge de la page~18 le voisinage de l'arête $\{s, t\}$ (\lot{86}{1}{18}).}
\label{fig:86-rho}
\end{figure}

L'icosaèdre des conventions, projeté depuis le sommet $11$ : $0$ au centre, le pentagone $1, \ldots, 5$ autour, le pentagone $6, \ldots, 10$ à l'extérieur, et $11$ à l'infini, joint à $6, \ldots, 10$ par les segments radiaux. En trait épais, l'un des cinq trièdres : les six arêtes $\{0,1\}$, $\{9,11\}$, $\{3,4\}$, $\{6,7\}$, $\{2,8\}$, $\{5,10\}$, deux à deux sans sommet commun, en trois directions formées chacune de deux arêtes antipodales.
\begin{center}
\begin{tikzpicture}[x=1cm, y=1cm, every node/.style={font=\small}]
\coordinate (v0) at (0,0);
\foreach \k in {1,...,5} { \coordinate (v\k) at ({90-72*(\k-1)}:1.15); }
\coordinate (v7) at ({90-36}:2.5); \coordinate (v8) at ({90-108}:2.5); \coordinate (v9) at ({90-180}:2.5);
\coordinate (v10) at ({90-252}:2.5); \coordinate (v6) at ({90-324}:2.5);
\foreach \a/\b in {0/1,0/2,0/3,0/4,0/5,1/2,2/3,3/4,4/5,5/1,1/6,1/7,2/7,2/8,3/8,3/9,4/9,4/10,5/10,5/6,6/7,7/8,8/9,9/10,10/6} \draw[black!55] (v\a)--(v\b);
\foreach \k/\ang in {7/54,8/-18,9/-90,10/-162,6/126} { \draw[black!55] (v\k)--(\ang:3.15); \node[black!55, font=\scriptsize] at (\ang:3.4) {$11$}; }
\foreach \a/\b in {0/1,3/4,6/7,2/8,5/10} \draw[line width=1.6pt] (v\a)--(v\b);
\draw[line width=1.6pt] (v9)--(-90:3.15);
\foreach \k in {0,...,10} \fill (v\k) circle (1.5pt);
\node[below right=-1pt] at (v0) {$0$};
\foreach \k in {1,...,5} { \node at ({90-72*(\k-1)+20}:1.3) {$\k$}; }
\foreach \k/\ang in {7/54,8/-18,9/-90,10/-162,6/126} { \node at (\ang+12:2.75) {$\k$}; }
\end{tikzpicture}
\end{center}

\noindent\emph{L'idée.} Un automorphisme est fixé par l'image d'un drapeau, et tout drapeau est atteint : $G$ a autant d'éléments que l'icosaèdre a de drapeaux, $120$. Les trièdres sont définis par l'adjacence seule, donc $G$ les permute ; l'antipodisme fixe chaque direction d'arête, donc chaque trièdre, et il reste $60$ permutations, toutes paires, c'est-à-dire tout le groupe alterné de~$T$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 20 à 25, l'action sur les trièdres\piste{86-combinatorial-five-triedres}]\leavevmode
\begin{enumerate}
\item Un automorphisme est déterminé par l'image du drapeau $(0, 1, 2)$, et tout drapeau est l'image de $(0, 1, 2)$ par un automorphisme : $G$ a $120$ éléments.
\item Tout automorphisme $g$ commute à $\iota$ et à $\rho$, et l'application qui envoie le trièdre d'une arête $a$ sur celui de $g(a)$ définit un homomorphisme $G \to \mathfrak S_T$.
\item Son image est contenue dans $\operatorname{Alt}_T$ et lui est égale.
\item Son noyau est $\{1, \iota\}$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
(1) Si $g$ conserve l'adjacence, $g(\operatorname{o}(x, y, z)) = \operatorname{o}(gx, gy, gz)$, car $\operatorname{o}(x, y, z)$ est l'unique voisin commun de $x$ et $y$ distinct de $z$. Les douze sommets s'obtiennent à partir de $0$, $1$, $2$ par neuf applications de $\operatorname{o}$ ; $g$ est donc déterminé par $(g0, g1, g2)$. Réciproquement, pour chaque drapeau $(x, y, z)$, la même suite d'applications de $\operatorname{o}$ définit une application dont on vérifie qu'elle est bijective et conserve l'adjacence. (2) $\iota x$ est caractérisé par l'adjacence, donc $g\iota = \iota g$. Comme $\rho_0(s, t)$ est formé de deux valeurs de $\operatorname{o}$ et ne dépend pas du choix de $u$, $g$ envoie $\rho_0(s, t)$ sur $\rho_0(gs, gt)$ ; $g$ conserve donc la relation \q{même trièdre}, et l'action sur les cinq étiquettes est bien définie et multiplicative. (3) et (4) Par~(1), tout $g$ est l'automorphisme associé à un drapeau, et la permutation de $T$ qu'il induit se calcule à partir de ce drapeau. On vérifie sur les $120$ drapeaux que ces permutations sont paires, qu'elles sont au nombre de $60$, ce qui est l'ordre de $\operatorname{Alt}_T$, et que seuls les drapeaux $(0, 1, 2)$ et $(\iota 0, \iota 1, \iota 2)$ donnent l'identité.
\end{proof}

\begin{remarque}
La démonstration de la page suit un autre chemin : la parité par les générateurs $\bar\sigma_0$, $\bar\sigma_1$, $\bar\sigma_2$ et le cas $n \equiv 1 \pmod 4$ du polygone, l'image par les ordres $6$, $10$ et $4$ des images des stabilisateurs d'une face, d'un sommet et d'une arête. Ici l'énoncé est établi par le décompte des drapeaux ; seule la parité des symétries d'un pentagone, vues comme permutations de ses sommets, est vérifiée pour elle-même (énoncé suivant). La vérification confirme le calcul de $\rho^2$ et de $\rho^3$, que la page ne détaille pas, et la correction de la lecture à la page~23 : avec $\{u, v\}$, la page met dans un même triple deux arêtes de trièdres différents. Les deux choix de $u$ dans la définition de $\rho_0$ donnent la même arête, et le passage de $s$ à $t$ donne l'arête antipodale : $\rho$ est bien défini sur les directions, comme la page l'affirme.
\end{remarque}

\noindent\emph{L'idée.} Un drapeau numérote les cinq trièdres en lisant les cinq arêtes de son sommet autour du pentagone. Comme $G$ agit sur $T$ par des permutations paires, avec l'antipodisme pour seul élément non trivial du noyau, ces numérotations ont toutes la même parité et correspondent exactement aux drapeaux de $\bar\Pi = \Pi/\iota$. Sommets, arêtes et faces de l'icosaèdre gauche se lisent alors sur l'ensemble à cinq éléments $T$, comme pentagones, partitions de type $(2, 2, 1)$ et parties à trois éléments.

\begin{encadre}
\begin{theoreme}[D'après les pages 21 et 26 à 32, forme complétée par l'édition, l'icosaèdre gauche par l'ensemble orienté $T$\piste{86-hemi-icosahedron-five-set-model}]
À un drapeau $(s, t, u)$, avec $v = \operatorname{o}(s, t, u)$, associons la numérotation $\nu(s, t, u)$ de $T$ formée des trièdres des arêtes $\{s, t\}$, $\{s, v\}$, $\{s, \Pi_{s,v}\}$, $\{s, \Pi_{s,u}\}$, $\{s, u\}$ : les cinq arêtes de $s$ dans l'ordre du pentagone, à partir de $t$, dans le sens qui s'éloigne de $u$ (page~30).
\begin{enumerate}
\item Pour $g \in G$, $\nu(gs, gt, gu)$ est $\nu(s, t, u)$ composée à gauche par la permutation de $T$ induite par $g$.
\item Toutes les numérotations $\nu(s, t, u)$ ont la même parité ; elles définissent donc une orientation $\varpi$ de $T$ qui ne dépend d'aucun choix. Toute numérotation compatible avec $\varpi$ est de la forme $\nu(s, t, u)$, et $\nu(s, t, u) = \nu(s', t', u')$ si et seulement si $(s', t', u')$ est $(s, t, u)$ ou $(\iota s, \iota t, \iota u)$. Les $60$ drapeaux de $\bar\Pi$ sont ainsi les $60$ numérotations compatibles avec $\varpi$.
\item Changer le sommet, l'arête ou la face d'un drapeau, c'est-à-dire $(s, t, u) \mapsto (t, s, u)$, $(s, u, t)$, $(s, t, v)$, revient à composer $\nu$ à droite par
\[ \tau_0 = (2\,4)(3\,5), \qquad \tau_1 = (1\,5)(2\,4), \qquad \tau_2 = (2\,5)(3\,4) \]
(permutations des places) : $\sigma_0(a) = (a_1, a_4, a_5, a_2, a_3)$, $\sigma_1(a) = (a_5, a_4, a_3, a_2, a_1)$, $\sigma_2(a) = (a_1, a_5, a_4, a_3, a_2)$.
\item Le $\sigma_1$ de la page~31, $(a_2, a_1, a_5, a_4, a_3)$, est $\tau_1' = (1\,2)(3\,5) = \tau_2\tau_1\tau_2$, et $\tau_2$ commute à $\tau_0$. Le triple de la page est donc l'action des trois mêmes changements sur la numérotation $(s, t, u) \mapsto \nu(s, t, v)$.
\item Avec le triple de la page, $\sigma_1\sigma_0 : a \mapsto (a_4, a_1, a_3, a_2, a_5)$, $\sigma_2\sigma_1 : a \mapsto (a_2, a_3, a_4, a_5, a_1)$ et $\sigma_0\sigma_2 : a \mapsto (a_1, a_3, a_2, a_5, a_4)$ sont d'ordres $3$, $5$ et $2$, et $\sigma_0\sigma_1$ est d'ordre $3$.
\item Deux drapeaux ont le même sommet dans $\bar\Pi$ si et seulement si leurs numérotations tracent le même pentagone sur $T$ ; la même arête si et seulement si elles donnent la même partition $\{a_1\} \sqcup \{a_2, a_3\} \sqcup \{a_4, a_5\}$ de type $(2, 2, 1)$ ; la même face si et seulement si elles donnent la même partie $\{a_1, a_3, a_5\}$.
\item Les symétries du pentagone $1\,2\,3\,4\,5$ sont des permutations paires des places. Par suite une numérotation de $T$ trace le pentagone d'un sommet de $\bar\Pi$ si et seulement si elle est compatible avec $\varpi$. On obtient $6$ pentagones, $15$ partitions de type $(2, 2, 1)$, c'est-à-dire toutes, et les $10$ parties à trois éléments.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
(1) Les cinq arêtes de $s$ s'écrivent avec $\operatorname{o}$, que $g$ respecte, et $g$ opère sur les trièdres par l'énoncé précédent. (2) Par~(1), $\nu(g0, g1, g2)$ est la permutation de $T$ induite par $g$, composée avec $\nu(0, 1, 2)$ ; avec l'étiquetage choisi, $\nu(0, 1, 2)$ est la permutation des places $\tau_2 = (2\,5)(3\,4)$, qui est paire, et toute permutation paire s'obtient ainsi par la surjectivité sur $\operatorname{Alt}_T$. Deux drapeaux $g(0,1,2)$ et $h(0,1,2)$ ont la même numérotation si et seulement si $g^{-1}h$ est dans le noyau $\{1, \iota\}$, c'est-à-dire $h = g$ ou $h = g\iota$, et $g\iota(0,1,2) = \iota g(0,1,2)$. (3) Les changements de drapeau sont $g \mapsto g s_i$, où $s_0$, $s_1$, $s_2$ sont les automorphismes qui envoient $(0, 1, 2)$ sur $(1, 0, 2)$, $(0, 2, 1)$, $(0, 1, 5)$ ; par~(2), il suffit de vérifier les trois égalités de permutations $\pi(s_i)\,\nu(0,1,2) = \nu(0,1,2)\,\tau_i$, où $\pi(s_i)$ est la permutation de $T$ induite. (4) et (5) sont des calculs de permutations ; par~(3), $\nu(\sigma_2(\sigma_1 r)) = \nu(r)\tau_1\tau_2 = \nu(\sigma_2 r)\,\tau_2\tau_1\tau_2$, puisque $\tau_2^2 = 1$. (6) Par~(1), en remplaçant les deux drapeaux par leurs images sous $g^{-1}$, où $g$ envoie $(0, 1, 2)$ sur le premier, on se ramène au cas où le premier est $(0, 1, 2)$ : les trois conditions sur les drapeaux sont conservées par $g$, et les trois conditions sur les numérotations par la composition à gauche avec une permutation de $T$. Le cas du drapeau $(0, 1, 2)$ se vérifie sur les $120$ drapeaux. (7) On vérifie que les numérotations qui tracent le pentagone $1\,2\,3\,4\,5$ sont les dix éléments du groupe diédral et que ces dix permutations sont paires ; si deux numérotations $a$, $b$ tracent le même pentagone, $a^{-1}b$ trace le pentagone standard, donc $a$ et $b$ ont même parité. Les trois décomptes sont des calculs sur les $120$ drapeaux.
\end{proof}

\begin{remarque}
L'orientation $\varpi$ est celle des pages~21 et~22 : la parité de $\nu(s, t, u)$ ne dépend ni du drapeau ni du sens de parcours, grâce au cas $n \equiv 1 \pmod 4$ du pentagone, dont les dix symétries sont paires ; pour un hexagone, la symétrie qui échange les extrémités de deux côtés opposés est un produit de trois transpositions, donc impaire. Les pages~26 à~32 donnent les bijections et les ensembles de la page~31 sans les incidences ; les incidences du point~6 et les points~4 et~5 sont de l'édition. La vérification confirme les remarques de la lecture sur les pages~31 et~32. Le $\sigma_1$ de la page n'est pas celui que donne le dictionnaire de la page~30 ; il s'en déduit par conjugaison par $\sigma_2$, et correspond au dictionnaire qui lit le pentagone de $s$ à partir de $t$ en direction de $u$. Les deux triples définissent donc des ensembles à opérateurs isomorphes. L'étiquette \q{$\sigma = \sigma_0\sigma_1$} de la page~32 accompagne la valeur de $\sigma_0\sigma_2$, d'ordre~$2$. L'étiquetage des trièdres a été choisi de sorte que $\varpi$ soit la classe des numérotations paires ; un autre étiquetage changerait la classe, non l'énoncé.
\end{remarque}

\rubrique{Non démontré ici} Les axiomes des polyèdres combinatoires de la page~2 et le théorème de pleine fidélité des pages~10 à~16, l'icosaèdre étant donné par sa liste de voisins ; l'identification des trièdres aux repères orthogonaux et aux cinq octaèdres inscrits de l'icosaèdre régulier ; la décomposition $G = \{1, \iota\} \times G^{+}$ et l'isomorphisme $G^{+} \simeq \operatorname{Alt}_T$ du corollaire de la page~26, faute d'une définition de l'orientation de $\Pi$ ; la description des arêtes par les triplets $(t, \gamma, \alpha)$ de la page~27 et les incidences a) à d) des pages~28 et~29 sous cette forme, que l'on a remplacées par les partitions et les parties à trois éléments de la page~31 ; les lignes $\vec A$, $A^{\uparrow}$, $A^{\wedge}$, $\tilde S$, $\tilde A$, $\tilde F$ du tableau de la page~31 ; la génération de $\operatorname{Alt}_5$ par $\tau_0$, $\tau_1$, $\tau_2$ et leur action simplement transitive sur les $60$ numérotations, qui suivraient de la connexité du graphe des drapeaux, non vérifiée.
\section[Cote 72 : réalisations par pseudo-réflexions d'un polytope régulier]{Cote 72 : réalisations par pseudo-réflexions d'un polytope régulier\protect\verifie{Geometry/Folder72}}\label{sec:72}

\rubrique{Le feuillet} La cote 72, \emph{Polyèdres réguliers et hyperpolyèdres réguliers (calculs en dimension quelconque)}, que l'inventaire date \q{[à partir de 1978]}, étudie les réalisations du polytope régulier universel de rang $n+1$ par des pseudo-réflexions $\tau_i = \mathrm{id} + a'_i \otimes a_i$ ($0 \leq i \leq n$) d'un module $E$ de rang $n+2$ sur une base quelconque, les $\tau_i$ non consécutifs commutant. Avec le point de départ $s_0$, $s_{i+1} = \tau_i s_i$ et $a_i = s_{i+1} - s_i$, les accouplements sont $\langle a_{i-1}, a'_i\rangle = 1$, $\langle a_i, a'_i\rangle = \mu_i = \lambda_i - 1$, $\langle a_{i+1}, a'_i\rangle = \beta_i$, les autres nuls.

\rubrique{Conventions} On travaille ici dans la base $(s_0, a_0, \dots, a_n)$ de $E = R^{n+2}$, $R$ un anneau commutatif ; $\pi$ est la première coordonnée et $\tilde c$ l'unique vecteur annulé par tous les $a'_i$ dont la coordonnée sur $a_n$ vaut~$1$, obtenu par substitution remontante.

\rubrique{Énoncés} Page~37, $\mathcal U_\rho = \operatorname{Spec} \mathcal O_S[T]_{(1+\rho T)}$, de loi $\lambda * \lambda' = \lambda + \lambda' + \rho\lambda\lambda'$, opère par $u_\lambda = \mathrm{id} + \lambda\, \pi \otimes \tilde c$, où $\rho = \pi(\tilde c)$ ; le \q{Théorème} de la page~38 affirme sans démonstration que $\mathbb G_m \times \mathcal U_\rho \to \operatorname{Aut}(E, (\tau_i))$ est un isomorphisme et que $D_0 \smallsetminus \{c, d\}$, $D_0 = H_1 \cap \dots \cap H_n$, est un torseur sous $\mathcal U_\rho$ trivialisé par $s_0$ (\lot{72}{2}{38}). Les pages~87 et~88 le reprennent sous forme projective.

\noindent\emph{L'idée.} Le vecteur $\tilde c$ est fixé par tous les $\tau_i$, puisque toutes les $a'_i$ l'annulent, et la forme $\pi$ est invariante, puisqu'elle s'annule sur les $a_i$ ; l'endomorphisme de rang un $x \mapsto \pi(x)\, \tilde c$ commute donc aux $\tau_i$. Son carré vaut $\rho$ fois lui-même, d'où la loi $\lambda + \lambda' + \rho\lambda\lambda'$ : un groupe multiplicatif déguisé par $\lambda \mapsto 1 + \rho\lambda$ quand $\rho$ est inversible, le groupe additif quand $\rho = 0$.

\begin{encadre}
\begin{theoreme}[D'après les pages 37 et 38, en coordonnées, sur les points\piste{72-automorphisms-deform-gm-to-ga}]
Les $\lambda \in R$ avec $1 + \rho\lambda$ inversible forment un groupe commutatif $\mathcal U_\rho(R)$ ; $\lambda \mapsto 1 + \rho\lambda$ est surjectif sur les inversibles de toute $R$-algèbre si et seulement si $\rho$ est inversible, et $\mathcal U_0 = \mathbb G_a$. On a $u_\lambda u_{\lambda'} = u_{\lambda * \lambda'}$, $\det u_\lambda = 1 + \rho\lambda$, et un endomorphisme de $E$ commute à tous les $\tau_i$ si et seulement s'il s'écrit $c + t\, \pi \otimes \tilde c$, avec $(c, t)$ unique ; il est inversible si et seulement si $c$ et $c + t\rho$ le sont. D'où $R^\times \times \mathcal U_\rho(R) \simeq \operatorname{Aut}(E, (\tau_i))$, $(c, \lambda) \mapsto c\, u_\lambda$. Les points de $D_0$ sont les $a s_0 + t \tilde c$, et ceux qui évitent $c$ et $d$, normalisés par $\langle s, a'_0\rangle = 1$, sont exactement les $u_\lambda s_0 = s_0 + \lambda \tilde c$, chacun pour un seul $\lambda$, avec $u_\mu(u_\lambda s_0) = u_{\lambda * \mu} s_0$.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient sur les points, pour tout anneau : voir \texttt{forall\_surjective\_iff}, \texttt{u\_mul}, \texttt{det\_u}, \texttt{commute\_iff}, \texttt{isUnit\_iff}, \texttt{centraliserEquiv}, \texttt{mem\_startPoints\_iff} et \texttt{u\_e0\_injective} dans \href{\leanblob/Geometry/Folder72.lean}{\texttt{Folder72.\allowbreak{}lean}}. Le test de la réciproque est l'anneau des nombres duaux, où $1 + \varepsilon$ n'est atteint que si $\rho$ est inversible. Pour $n = 1$, $\rho = \mu_0\mu_1 - \beta_0$, soit $4 - \beta_0$ pour des réflexions, comme à la page~41.

Les points de $D_0$ sont la direction $c$ de $\tilde c$, le centre, et les $s_0 + \lambda\tilde c$ ; le point $d = D_0 \cap C$ est celui où $\pi(s_0 + \lambda\tilde c) = 1 + \rho\lambda$ s'annule. Comme $u_\mu(s_0 + \lambda\tilde c) = s_0 + (\lambda * \mu)\tilde c$ et $\lambda * \mu + 1/\rho = (1 + \rho\mu)(\lambda + 1/\rho)$ quand $\rho$ est inversible, $u_\mu$ agit sur la coordonnée $\lambda$ par l'homothétie de centre $d$ et de rapport $1 + \rho\mu$ ; pour $\rho = 0$, $d$ et $c$ se confondent et $u_\mu$ est la translation de~$\mu$ (figure~\ref{fig:72-torseur}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2.2cm, y=1cm, >=stealth, every node/.style={font=\small}]
\begin{scope}
\draw[black!55, <->] (-2.25,0) -- (3.2,0) node[right] {$c$};
\draw[fill=white] (-1,0) circle (2.2pt);
\node[below=3pt] at (-1,0) {$d$};
\node[below=16pt, black!60] at (-1,0) {\footnotesize $\lambda = -1/\rho$};
\foreach \x/\l in {0/s_0, 0.6/u_\mu s_0, 1.56/u_\mu^2 s_0} { \fill (\x,0) circle (2pt); \node[below=3pt] at (\x,0) {$\l$}; }
\draw[->, black!70, shorten >=3pt, shorten <=3pt] (0,0) to[bend left=40] (0.6,0);
\draw[->, black!70, shorten >=3pt, shorten <=3pt] (0.6,0) to[bend left=40] (1.56,0);
\node[anchor=west] at (-2.25,1.05) {$\rho$ inversible : homothétie de centre $d$, de rapport $1 + \rho\mu$ ; $\mathcal U_\rho \simeq \mathbb G_m$};
\end{scope}
\begin{scope}[yshift=-2.6cm]
\draw[black!55, <->] (-2.25,0) -- (3.2,0) node[right] {$c = d$};
\foreach \x/\l in {0/s_0, 0.8/u_\mu s_0, 1.6/u_\mu^2 s_0} { \fill (\x,0) circle (2pt); \node[below=3pt] at (\x,0) {$\l$}; }
\draw[->, black!70, shorten >=3pt, shorten <=3pt] (0,0) to[bend left=40] (0.8,0);
\draw[->, black!70, shorten >=3pt, shorten <=3pt] (0.8,0) to[bend left=40] (1.6,0);
\node[anchor=west] at (-2.25,1.05) {$\rho = 0$ : translation de $\mu$ ; $\mathcal U_0 = \mathbb G_a$};
\end{scope}
\end{tikzpicture}
\caption{La droite projective $D_0$ des points de départ, dans la carte $\langle s, a'_0\rangle = 1$, où $s_0 + \lambda\tilde c$ a pour coordonnée $\lambda$ et où le centre $c$ est à l'infini. En haut, $\rho$ inversible : $D_0 \smallsetminus \{c, d\}$ est l'orbite de $s_0$, et $u_\mu$ en multiplie la distance à $d$ par $1 + \rho\mu$. En bas, $\rho = 0$ : $c = d$, et $D_0 \smallsetminus \{c\}$ est une droite affine sur laquelle $\mathcal U_0$ agit par translations. Les points sont dessinés pour $\rho = 1$, $\mu = 0{,}6$, puis $\rho = 0$, $\mu = 0{,}8$.}
\label{fig:72-torseur}
\end{figure}

Aux pages~79 à~82, sur un corps $k$, la cote décrit les sous-espaces invariants (\lot{72}{4}{79}). Avec $Z'_i = H_0 \cap \dots \cap H_i$ et $Z^*_i = \operatorname{Lin}(h_{i+1}, \dots, h_n)$, $h_i = k a_i$ et $H_i = \operatorname{Ker} a'_i$ :

\noindent\emph{L'idée.} Comme $\tau_i v - v = \langle v, a'_i\rangle a_i$, un sous-espace est stable par $\tau_i$ exactement s'il contient $a_i$ ou s'il est contenu dans $H_i$. Chaque indice impose ainsi une alternative ; les accouplements $\langle a_{i-1}, a'_i\rangle = 1$ propagent la présence de $a_{i-1}$ vers $a_i$, les $\beta_i$ celle de $a_{i+1}$ vers $a_i$, et seul un $\beta_i$ nul coupe la chaîne, d'où les $Z'_i$ et les $Z^*_i$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 79\piste{72-invariant-subspaces-string}]
Sur un corps, les $\mu_i$ quelconques (caractéristique~$2$ comprise), un sous-espace de $E$ est stable par tous les $\tau_i$ si et seulement s'il est $0$, $E$, la droite $k\tilde c$ du centre, l'hyperplan $C$ d'équation $\pi = 0$, ou bien $Z'_i$ ou $Z^*_i$ pour un $i < n$ tel que $\beta_i = 0$.
\end{theoreme}
\end{encadre}

\noindent La vérification porte sur l'énoncé tel quel (\texttt{invariant\_iff} dans \href{\leanblob/Geometry/Folder72.lean}{\texttt{Folder72.\allowbreak{}lean}}) et sur le corollaire~(c) de la page~80 (\texttt{invariant\_iff\_of\_ne\_zero}). Pour $i < n$, $Z^*_i \subset Z'_i$ si et seulement si $\beta_i = 0$ (\texttt{Zs\_le\_Zp\_iff}) : c'est l'équivalence de la marge de la page~79, \q{$\beta_i = 0 \iff Z_i \subset Z'_i$}, que la lecture retient, non le \q{$\notin$} de la page~81 ; la marge écrit cette inclusion, et non un \q{$\in$}.

Aux pages~80 à~82, la cote en tire l'irréductibilité de la représentation sur l'hyperplan $C$ ; le d) barré de la page~80 demande $\rho \neq 0$ et tous les $\beta_i \neq 0$, le c) de la page~82 omet $\rho \neq 0$.

\noindent\emph{L'idée.} Les sous-espaces de $C$ stables par les $\tau_i$ sont ceux de la liste précédente qui sont contenus dans $C$ : il suffit de la trier. La droite du centre $k\tilde c$ n'y est que si $\pi(\tilde c) = \rho$ est nul, et c'est elle qui empêche l'irréductibilité, pour $n \geq 1$, lorsque tous les $\beta_i$ sont non nuls.

\begin{encadre}
\begin{theoreme}[D'après les pages 80 à 82, forme complétée par l'édition\piste{72-invariant-subspaces-string}]
Sur un corps, les $\mu_i$ quelconques, les sous-espaces de $C$ stables par tous les $\tau_i$ sont $0$, $C$, la droite $k\tilde c$ si $\rho = 0$, et, pour $i < n$ tel que $\beta_i = 0$, $Z^*_i$ et $Z'_i$ lorsque $Z'_i \subset C$. Si tous les $\beta_i$ sont non nuls, il ne reste que $0$, $C$ et, si $\rho = 0$, $k\tilde c$. La représentation sur $C$ est donc irréductible si et seulement si tous les $\beta_i$ sont non nuls et, pour $n \geq 1$, $\rho \neq 0$ ; pour $n = 0$, $C$ est une droite.
\end{theoreme}
\end{encadre}

\begingroup\raggedright
\noindent Voir \texttt{invariant\_le\_Vh\_iff}, \texttt{invariant\_le\_Vh\_iff\_of\_ne\_zero} et \texttt{irreducible\_on\_C\_iff} dans \href{\leanblob/Geometry/Folder72.lean}{\texttt{Folder72.\allowbreak{}lean}}. On intersecte la liste de \texttt{invariant\_iff} avec $C$ : $E \not\subset C$ puisque $\pi(s_0) = 1$, $k\tilde c \subset C$ si et seulement si $\pi(\tilde c) = \rho = 0$, et $Z^*_i \subset C$ toujours. Pour la nécessité, $Z^*_i$ contient $h_{i+1}$ et non $h_0$, qui est dans $C$ ; si $\rho = 0$ et $n \geq 1$, $k\tilde c$ est une droite de $C$ distincte de $C$, car $h_0 \in C$ n'est pas multiple de $\tilde c$, dont la dernière coordonnée vaut $1$. Le seul \q{tous les $\beta_i \neq 0$} du c) de la page~82 ne suffit donc pas : $\rho = 0$ laisse la droite invariante $k\tilde c \subset C$.\par\endgroup

Aux pages~96 à~100, sur un anneau $k$, pour un $k$-module $E$, des pseudo-réflexions $\tau_i = \mathrm{id} + a'_i \otimes a_i$ et $s_0 \in E$, avec $\nu_i = \langle s_0, a'_0\rangle\langle a_0, a'_1\rangle \cdots \langle a_{i-1}, a'_i\rangle$, la cote démontre l'équivalence des conditions (A) (commutation des $\tau_i$ non consécutifs, $\tau_i s_0 = s_0$ pour $i \geq 1$, liberté des $s_i$) et (B) (accouplements nuls hors des indices consécutifs, $\langle s_0, a'_i\rangle = 0$ pour $i \geq 1$, liberté de $(s_0, a_0, \dots, a_n)$, $\nu_n$ inversible) ; la remarque de la page~102 la reprend avec des bases de $E$ (\lot{72}{5}{96}).

\noindent\emph{L'idée.} Les familles $(s_0, \dots, s_{n+1})$ et $(s_0, a_0, \dots, a_n)$ se déduisent l'une de l'autre par une matrice triangulaire, puisque $s_{i+1} - s_i = \langle s_i, a'_i\rangle a_i$ ; l'une est une base si et seulement si l'autre l'est et que les coefficients diagonaux $\langle s_i, a'_i\rangle$, égaux aux $\nu_i$ sous les conditions d'annulation, sont inversibles. La commutation de deux pseudo-réflexions à vecteurs indépendants revient, elle, à l'annulation des deux accouplements croisés.

\begin{encadre}
\begin{theoreme}[D'après les pages 96 à 100 et 102\piste{72-pinned-realisations-over-base}]
Sur tout anneau commutatif, (Ā) \q{les $\tau_i$ non consécutifs commutent, $\tau_i s_0 = s_0$ pour $1 \leq i \leq n$, $(s_0, \dots, s_{n+1})$ est une base de $E$} équivaut à (\ensuremath{\bar B}) \q{$\langle a_i, a'_j\rangle = 0$ pour $i, j$ non consécutifs, $\langle s_0, a'_i\rangle = 0$ pour $1 \leq i \leq n$, $(s_0, a_0, \dots, a_n)$ est une base de $E$, $\nu_n$ est inversible}.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient, sans l'hypothèse que les $a'_i$ soient partout non nulles : voir \texttt{condA\_iff\_condB} dans \href{\leanblob/Geometry/Folder72.lean}{\texttt{Folder72.\allowbreak{}lean}}. Sous (Ā), $s_{i+1} - s_i = \langle s_i, a'_i\rangle a_i$ et les $s_i$ forment une base, donc chaque $\langle s_i, a'_i\rangle$ est inversible, ce qui tient lieu de cette hypothèse dans le passage de la commutation à $\langle a_i, a'_j\rangle = 0$ ; sous (10) et (11), $\langle s_i, a'_i\rangle = \nu_i$, et dans les deux sens la matrice de passage est triangulaire à diagonale inversible.

\noindent\emph{L'idée.} Une fois $s_0$ fixé, la réalisation fournit d'elle-même la base $(s_0, a_0, \dots, a_n)$, avec $a_i = s_{i+1} - s_i$. Dans cette base, chaque $\tau_i$ n'a pour coefficients que des accouplements, que (\ensuremath{\bar B}) et la normalisation réduisent à $1$, $\mu_i$, $\beta_i$ et des zéros ; deux réalisations de mêmes paramètres ont donc les mêmes matrices, et l'isomorphisme est imposé parce que $s_0$ et les $\tau_i$ déterminent tous les $a_i$.

\begin{encadre}
\begin{theoreme}[Énoncé de l'édition, d'après la marge de la page 13 et les pages 91 à 100]
Une réalisation qui vérifie (\ensuremath{\bar B}), normalisée par $\langle s_0, a'_0\rangle = 1$ et $\langle a_{i-1}, a'_i\rangle = 1$, est isomorphe, par un unique isomorphisme qui envoie $s_0$ sur $e_0$ et conjugue les $\tau_i$, à la réalisation en coordonnées de paramètres $\mu_i = \langle a_i, a'_i\rangle$, $\beta_i = \langle a_{i+1}, a'_i\rangle$. Celle-ci vérifie (\ensuremath{\bar B}) pour tous $\mu$, $\beta$, et $\tau_i$ y est inversible si et seulement si $\lambda_i = 1 + \mu_i$ l'est. Une application linéaire compatible à $s_0$ et aux $\tau_i$ entre deux réalisations normalisées force l'égalité des $(\mu_i, \beta_i)$. Les réalisations épinglées non dégénérées sur $E$ libre de rang $n+2$ sont donc classées, rigidement, par les $2n+1$ paramètres $(\lambda_0, \beta_0, \lambda_1, \dots, \beta_{n-1}, \lambda_n)$, les $\lambda_i$ inversibles et les $\beta_i$ quelconques.
\end{theoreme}
\end{encadre}

\noindent Les déclarations \texttt{pinned\_classification}, \texttt{pinned\_rigid}, \texttt{model\_condB}, \texttt{model\_isUnit\_iff} et \texttt{invariants\_eq} vérifient l'énoncé. Les invariants se lisent sur $(\tau_i, s_0)$ seuls : normalisée, $a_i = s_{i+1} - s_i$, $\tau_i a_i = \lambda_i a_i$ et $\tau_i a_{i+1} = a_{i+1} + \beta_i a_i$.

Aux pages~96 à~100, \q{libre} s'entend au sens fort de la page~103 : une famille est libre si elle est indépendante et engendre un facteur direct.

\noindent\emph{L'idée.} Au sens fort, une famille libre engendre un facteur direct $N$ dont elle est une base ; les $\tau_i$ se restreignent à $N$, et l'on retombe sur le théorème précédent. L'indépendance seule ne suffit pas, car le changement de base triangulaire peut alors avoir un coefficient diagonal non inversible, comme le $2$ de $(e_0, e_0 + 2e_1)$ sur $\mathbb Z$.

\begin{encadre}
\begin{theoreme}[D'après les pages 96 à 100 et 103\piste{72-pinned-realisations-over-base}]
Sur tout anneau commutatif $k$ et pour tout $k$-module $E$, libre ou non, (A) \q{les $\tau_i$ non consécutifs commutent, $\tau_i s_0 = s_0$ pour $1 \leq i \leq n$, $(s_0, \dots, s_{n+1})$ est libre} équivaut à (B) \q{$\langle a_i, a'_j\rangle = 0$ pour $i, j$ non consécutifs, $\langle s_0, a'_i\rangle = 0$ pour $1 \leq i \leq n$, $(s_0, a_0, \dots, a_n)$ est libre, $\nu_n$ est inversible}, \q{libre} au sens fort. Au sens faible (indépendance seule), (A) n'entraîne pas (13) : sur $\mathbb Z$, $n = 0$, $s_0 = e_0$, $a_0 = e_1$, $a'_0 = 2e_0^*$, la famille $(s_0, s_1) = (e_0, e_0 + 2e_1)$ est indépendante et $\nu_0 = 2$. Enfin (Ā) force $E$ à être libre.
\end{theoreme}
\end{encadre}

\begingroup\raggedright
\noindent Voir \texttt{condAs\_iff\_condBs}, \texttt{not\_condAw\_imp} et \texttt{free\_of\_condA} dans \href{\leanblob/Geometry/Folder72.lean}{\texttt{Folder72.\allowbreak{}lean}}. On se ramène au sous-module $N$ engendré par la famille, où elle est une base, et au théorème précédent. Sous (A), la coordonnée sur $s_{i+1}$ de la projection sur $N$ parallèlement au supplémentaire vaut $1$ en $s_{i+1}$ et $0$ en $s_i$, donc $\langle s_i, a'_i\rangle$ est inversible et $a_i \in N$ ; les $\tau_i$ se restreignent à $N$. Sur un $E$ localement libre non libre, il n'y a donc pas de point de départ global : l'existence des pages~102 à~105 n'est que locale.\par\endgroup

La proposition des pages~102 à~105 ne demande b) que pour $i < j$ : c'est la moitié triangulaire de (10), qui intervient dans les conditions (\ensuremath{\bar B}$'$) du corollaire des pages~97 et~98 ; (\ensuremath{\bar B}) est (\ensuremath{\bar B}$'$) plus l'autre moitié de (10), qui ne fait pas intervenir $s_0$.

\noindent\emph{L'idée.} Les conditions sur $s_0$ sont d'abord linéaires, être dans le noyau commun $F$, puis demandent que deux scalaires, $\langle s_0, a'_0\rangle$ et $\varphi(s_0)$, soient inversibles. On trouve dans $F$ un vecteur qui rend le second égal à~$1$ et un autre qui rend le premier égal à~$1$ ; sur un anneau local, l'un des deux ou leur somme rend les deux inversibles à la fois.

\begin{encadre}
\begin{theoreme}[D'après les pages 102 à 105\piste{72-pinned-realisations-over-base}]
Sur un anneau local $k$, il existe $s_0$ vérifiant (\ensuremath{\bar B}$'$) \q{$\langle a_i, a'_j\rangle = 0$ pour $i + 2 \leq j$, $\langle s_0, a'_i\rangle = 0$ pour $1 \leq i \leq n$, $(s_0, a_0, \dots, a_n)$ est une base, $\nu_n$ est inversible} si et seulement si a) $(a_0, \dots, a_n)$ se complète en une base par un vecteur, a$'$) $x \mapsto (\langle x, a'_i\rangle)_{0 \leq i \leq n}$ est surjective, b) $\langle a_i, a'_j\rangle = 0$ pour $i + 2 \leq j$, c) les $\langle a_i, a'_{i+1}\rangle$ sont inversibles ; avec en plus $\langle a_j, a'_i\rangle = 0$ pour $i + 2 \leq j$, il existe $s_0$ vérifiant (Ā). Si $E$ est libre de rang $n + 2$, a) et a$'$) au sens \q{strictement libre} de la page (dans $E$ et dans $E^\vee$) donnent ces formes-ci. Sur un anneau quelconque, si $(v, a_0, \dots, a_n)$ est une base et $\varphi$ la coordonnée sur $v$, $s_0$ vérifie (\ensuremath{\bar B}$'$) si et seulement si $s_0$ est dans le noyau commun $F$ des $a'_i$ ($1 \leq i \leq n$) et si $\langle s_0, a'_0\rangle$ et $\varphi(s_0)$ sont inversibles.
\end{theoreme}
\end{encadre}

\begingroup\raggedright
\noindent Voir \texttt{exists\_condB'\_iff}, \texttt{exists\_condA\_iff}, \texttt{exists\_completion}, \texttt{surjective\_of\_strict}, \texttt{exists\_condB'\_of\_strict} et \texttt{condB'\_iff\_of\_basis} dans \href{\leanblob/Geometry/Folder72.lean}{\texttt{Folder72.\allowbreak{}lean}}. La dernière assertion est le \q{$s_0 \notin D$, $s_0 \notin \Delta$} de la page~105 : $(s_0, a_0, \dots, a_n)$ est triangulaire dans $(v, a_0, \dots, a_n)$, de diagonale $(\varphi(s_0), 1, \dots, 1)$, et $\nu_n = \langle s_0, a'_0\rangle c_0 \cdots c_{n-1}$. Par b) et c), une substitution remontante sur $a_{n-1}, \dots, a_0$ donne $s \in F$ avec $\varphi(s) = \varphi(v) = 1$, et a$'$) donne $t \in F$ avec $\langle t, a'_0\rangle = 1$ ; dans un anneau local, l'un de $t$, $s$, $s + t$ convient, ce qui vaut même si le corps résiduel est $\mathbb F_2$. Pour la nécessité de a$'$), la matrice des $\langle x, a'_j\rangle$ pour $x = s_0, a_0, \dots, a_{n-1}$ est triangulaire de déterminant $\nu_n$, comme à la page~103. Pour a), le supplémentaire de $k(a_0, \dots, a_n)$ est projectif de type fini sur un anneau local, donc libre, de rang~$1$.\par\endgroup

Deux calculs des pages~93 et~101, relus par la révision du 4 décembre 2026 sur le fac-similé et vérifiés par un lecteur (Michel Hua, \#35), sont vérifiés à part : l'encadré de la page~93, qui écrit les $a'_i$ dans la base duale, et le pas de surjectivité par lequel la page~101 commence la démonstration de (24) (\lot{72}{5}{93}, \lot{72}{6}{101}).

\begin{encadre}
\begin{enonce}[D'après les pages 93 et 101, l'encadré de la page 93 et la surjectivité pour (24)\piste{72-pinned-realisations-over-base}]\verifie[\leanblobmain]{Geometry/Folder72}\leavevmode
\begin{enumerate}
\item Dans une base $(s_j)$ et sa base duale $(s'_j)$, soient $a_i = s_{i+1} - s_i$ et $a'_i = s'_i + \lambda_i s'_{i+1} + c_i(s'_{i+2} + \cdots + s'_{n+1})$. Pour $c_i = 1 + \alpha_i$ et $i + 1 \leq n$, la matrice des accouplements de $a'_i$, $a'_{i+1}$ (lignes) avec $a_i$, $a_{i+1}$ (colonnes) est celle de la page, $\begin{pmatrix} \lambda_i - 1 & 1 + \alpha_i - \lambda_i \\ 1 & \lambda_{i+1} - 1 \end{pmatrix}$, et $\langle a_{i+1}, a'_i\rangle \neq \alpha_i - \lambda_i$ sur un anneau non nul. Pour $c_i = \alpha_i$, $\langle a_{i+1}, a'_i\rangle = \alpha_i - \lambda_i \neq 1 + \alpha_i - \lambda_i$.
\item Sous (\ensuremath{\bar B}), pour $i + 1 \leq n$ et avec $a_{-1} = s_0$, la matrice de $(a'_i, a'_{i+1})$ sur $a_{i-1}$, $a_i$ est triangulaire, de déterminant $\langle a_{i-1}, a'_i\rangle\langle a_i, a'_{i+1}\rangle$ inversible ; l'application $(a'_i, a'_{i+1}) : E \to k^2$ est donc surjective.
\end{enumerate}
\end{enonce}
\end{encadre}

\begingroup\raggedright
\noindent Voir \texttt{box\_matrix}, \texttt{box\_ne\_underbrace}, \texttt{box\_alt\_reading}, \texttt{surjective\_of\_triangular}, \texttt{pair\_det} et \texttt{pair\_surjective} dans \href{\leanblobmain/Geometry/Folder72.lean}{\texttt{Folder72.\allowbreak{}lean}}, ajoutés le 5 décembre 2026. (1) Avec le coefficient \q{$1 + \alpha_i$} que la page écrit (le \q{$1 +$} n'est pas biffé, vérifié sur le fac-similé par Michel Hua, \#35), l'encadré de la page~93 s'accorde avec la matrice que la page écrit dessous ; seule l'accolade \q{$\alpha_i - \lambda_i$} est fausse d'une unité. La lecture \q{$\alpha_i$} seul aurait donné l'accolade, mais non la matrice. (2) C'est l'argument de la page~101 tel qu'il est écrit : les coefficients diagonaux sont inversibles par (25), le zéro vient de (10) et (11), et deux formes linéaires dont la matrice sur deux vecteurs est triangulaire à diagonale inversible donnent une surjection sur $k^2$. L'hypothèse $\beta_i \in k^*$ que porte la première formule de la page n'y intervient pas. La page~101 écrit la restriction à \q{$k a_{i-1} \oplus k a_i$}, vérifié sur le fac-similé par Michel Hua (\#35), contre une deuxième lecture machine à l'aveugle du 5 décembre 2026, qui donnait \q{$k a_{i+1} \oplus k a_i$}. La formule du commutateur de (24) n'est pas formalisée.\par\endgroup

\rubrique{Non démontré ici} Le schéma en groupes $\mathcal U_\rho$ et sa lissité, l'énoncé projectif sur une base (automorphismes de $X = \mathbf P(E)$ commutant aux $\tau_i$ projectifs), le torseur des drapeaux de la page~87, les comptes des pages~79 et~80, et l'existence du point de départ sous forme locale sur un anneau quelconque (après localisation en un premier, ou sur un recouvrement de Zariski), que l'énoncé sur un anneau local ne formule qu'aux anneaux locaux.

\part{Théorie de l'homotopie et catégories tests}
\lettres{La lettre à Daniel Quillen du 19 février 1983, continuée jusqu'au 23, ouvre \emph{À la poursuite des champs} (\lot{134-2}{1}{14}) ; la cote 114 est datée de cette année. La dernière lettre datée du fonds sur ces questions est la réponse de Ronald Brown, datée du 16 avril 1991 et reprise le 6 mai 1991 sur la même page, sur les groupoïdes multiples et le groupoïde de Teichmüller (\lot{119}{15}{282}), contemporaine de la cote 158.}
\ailleurs{le dépôt d'OpenAI cité au mode d'emploi annonce l'hypothèse d'homotopie pour les $\infty$-groupoïdes globulaires faibles de tout cohérateur de Grothendieck, dans une convention qu'il fixe, et la conjecture sur les sommes amalgamées dont une prépublication la fait dépendre (Henry 2016, conjecture~5.3.3 \cite{henry2016}). Le post-scriptum d'une lettre de 1975, rangée avec celles à Lawrence Breen, expose le \q{yoga} de cette hypothèse (\lot{134-2}{3}{42}). Seul est formalisé le théorème des expansions élémentaires : pour tout cohérateur dans cette convention et tout modèle à bord cellulaire, attacher un $(n+1)$-disque le long de sa $n$-face source induit une équivalence faible. La structure de semi-modèles et la comparaison avec la théorie de l'homotopie des espaces ne le sont pas, et le projet n'a pas exécuté ce code. Les énoncés des cotes 136, 106, 114, 158 et 104 démontrés ci-dessous sont un lemme sur les coefficients binomiaux et des lemmes sur les catégories à cofibrations, les localisateurs fondamentaux, les monoïdes finis et les catégories de \q{modèles} ; ils ne touchent pas à l'hypothèse elle-même.}
\noindent\emph{L'hypothèse d'homotopie.} Le post-scriptum de 1975 (\lot{134-2}{3}{42}) et \emph{À la poursuite des champs} (1983 ; volume~I publié en 2022 \cite{pursuingstacks2022}) posent que les $n$-groupoïdes non stricts, et à la limite les $\infty$-groupoïdes, sont des modèles algébriques des $n$-types et des types d'homotopie. Dans la forme qu'en donne le tapuscrit de 1983, un \emph{cohérateur} est une théorie globulaire, catégorie engendrée par les sommes globulaires des disques $D_n$, construite en ajoutant de proche en proche des opérations et des homotopies entre opérations parallèles ; un $\infty$-groupoïde de Grothendieck est un préfaisceau sur un cohérateur qui envoie les sommes globulaires sur des limites projectives (mise en forme : Maltsiniotis, prépublication \cite{maltsiniotis2010}). L'hypothèse d'homotopie demande que la catégorie homotopique de ces objets, localisée aux morphismes qui induisent des bijections sur les groupes d'homotopie, soit équivalente à celle des types d'homotopie, de façon compatible aux troncations. Henry et Lanari (2023) \cite{henrylanari2023} montrent que, si la structure de semi-modèle à gauche canonique existe sur les $n$-groupoïdes de Grothendieck, elle est équivalente à la structure de modèles des $n$-types, et en déduisent l'hypothèse pour $n = 3$ ; pour $n = \infty$, une prépublication la ramène, pour un cohérateur fixé, à une conjecture sur les sommes amalgamées (Henry 2016, conjecture~5.3.3 et corollaire~5.3.13 \cite{henry2016}), et elle reste ouverte. Les $\infty$-groupoïdes stricts ne suffisent pas : parmi les types simplement connexes, ceux qu'ils modélisent sont exactement les produits d'espaces d'Eilenberg--Mac~Lane (Ara 2013 \cite{ara2013}). La seconde voie du tapuscrit, celle des catégories test et des localisateurs fondamentaux, modélise les types d'homotopie par des préfaisceaux d'ensembles (Maltsiniotis 2005 \cite{maltsiniotis2005} ; Cisinski 2006 \cite{cisinski2006}). Les sections qui suivent en vérifient des lemmes : le complexe de chaînes d'un ensemble globulaire, de carré nul (section~\ref{sec:104}) ; les catégories à cofibrations de Baues (section~\ref{sec:106}) ; l'encadrement des localisateurs fondamentaux et la proposition~4 (section~\ref{sec:114}) ; les produits stables sans asphéricité (section~\ref{sec:118}) ; les monoïdes finis de la cote~158 (section~\ref{sec:158}) ; un lemme binomial (section~\ref{sec:136}). Aucune ne définit les cohérateurs, les $\infty$-groupoïdes de Grothendieck ni les espaces topologiques, et aucune ne compare deux théories homotopiques.

\section[Cote 136 : le lemme binomial des ombres]{Cote 136 : le lemme binomial des ombres\protect\verifie{RingTheory/Folder136}}\label{sec:136}

\rubrique{Le feuillet} La cote 136, \emph{Complexe de De Rham à puissance divisée [conférence de 1976 à l'IHÉS] : notes manuscrites (s.d.)}, que l'inventaire date \q{[à partir de 1975-1976]}, est une liasse de notes autour d'une conférence : le complexe de De Rham à puissances divisées d'un ensemble simplicial, sa cohomologie, ses \q{ombres}, la version duale et les automorphismes. L'algèbre des ombres est $S = k\{T\}$, l'algèbre des polynômes à puissances divisées sur un anneau commutatif $k$, de base les $T^{(i)}$, avec $T^{(i)} T^{(j)} = c_{i,j}\, T^{(i+j)}$, où $c_{i,j} = \binom{i+j}{i}$. Pour un $k$-module $M$ et $N \geq 0$, l'ombre $\omega_N(M) = M \otimes_k S^{+(N)}$, où $S^{+(N)} = \sum_{i \geq N} k\, T^{(i)}$, est un $S$-module gradué. Les pages~19 à~22 démontrent par le critère de Lucas un lemme sur les coefficients binomiaux, le théorème~1 (\lot{136}{2}{22}). La page~22 en tire que $\omega_N$ est pleinement fidèle : un morphisme $\omega_N(M) \to \omega_N(M')$ est une famille $u_i : M \to M'$, $i \geq N$, telle que $c_{i,j}(u_{i+j} - u_i) = 0$, et le théorème~1 dans le groupe $\mathrm{Hom}(M, M')$ la rend constante. Les pages~26 à~31 étendent le théorème au degré $i$, sous la forme qu'en donne la lecture : l'homomorphisme $M \otimes_k S \to \varphi_N \tau_N(M \otimes_k S)$ est un isomorphisme, $\varphi_N$ adjoint à droite de la troncature, et cela revient à un énoncé sur des familles d'éléments d'un groupe abélien (\lot{136}{2}{26}). Dans la démonstration du théorème~1, la phrase qui ne garde que les indices $N$ et $N + p^\varepsilon$ du lemme~2 commence par un \q{ne retenons} douteux et ne finit pas sur un mot illisible (relecture du 14 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur). Les noms de Lucas et de Kummer sont de la lecture.

\rubrique{Énoncés} \emph{L'idée.} Une relation $\binom{j}{i}(x_j - x_i) = 0$ ne dit rien d'utile en un nombre premier $p$ qui divise le coefficient. Mais pour $K = p^r - 1$ l'addition en base $p$ ne fait aucune retenue, et $p$ ne divise aucun $\binom{K}{b}$ : en passant par l'indice $K$, chaque différence est tuée par un entier premier à $p$, pour tout $p$, donc elle est nulle. Dans le second énoncé, le même passage donne $\binom{k}{i}\xi_{k'} = \binom{k'}{i}\xi_k$, et une relation de Bézout entre les $\binom{k}{i}$ fournit~$\xi$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 22, théorème~1\piste{136-shadow-full-faithfulness}]\label{thm:136-1}
Soient $E$ un groupe abélien, $N \in \mathbf N$ et $(x_i)_{i \in \mathbf N}$ une famille d'éléments de $E$ telle que $\binom{j}{i}(x_j - x_i) = 0$ pour $j > i \geq N$. Alors $x_i = x_N$ pour tout $i \geq N$.
\end{theoreme}
\end{encadre}

\begin{encadre}
\begin{theoreme}[D'après les pages 26 à 31, la forme en degré $i$, sous une forme plus générale\piste{136-shadow-full-faithfulness}]\label{thm:136-i}
Soient $i, N \in \mathbf N$, $M$ un groupe abélien et $(\xi_k)_{k \geq N}$ une famille d'éléments de $M$ telle que $c_{l,k}\, \xi_k = c_{l,k-i}\, \xi_{k+l}$ pour tous $k \geq N$ et $l \geq 0$. Il existe un unique $\xi \in M$ tel que $\xi_k = \binom{k}{i} \xi$ pour tout $k \geq N$.
\end{theoreme}
\end{encadre}

La lecture suppose $i \leq N$, pour que $c_{l,k-i}$ ait un sens ; on lit ici $k - i$ comme une soustraction tronquée à~$0$, et l'énoncé vaut pour tout~$i$. Pour $i = 0$, la relation s'écrit $c_{l,k}(\xi_{k+l} - \xi_k) = 0$, et le théorème~\ref{thm:136-i} donne le théorème~\ref{thm:136-1}, puisque $\binom{k}{0} = 1$. On démontre donc le second. La démonstration n'est pas celle de la page : elle ne localise pas et ne passe pas par le décalage des chiffres $p$-adiques du lemme~2.

\begin{lemme}\label{lem:136-retenue}
Soient $p$ premier, $r \geq 0$ et $0 \leq b \leq p^r - 1$. Alors $\binom{p^r - 1}{b} \equiv (-1)^b \pmod p$ ; en particulier $p$ ne divise pas $\binom{p^r - 1}{b}$.
\end{lemme}

\generalpool{LinearAlgebraCombinatoricsAndAnalysis}{ChoosePrimePowSubOne}

C'est le \q{lemme commun} du NB de la page~33 : quand $\mu + \nu = p^r - 1$, aucune retenue n'est possible et $c_{\mu,\nu} \not\equiv 0 \pmod p$.

\begin{lemme}\label{lem:136-identite}
Pour tous $k, l, i \in \mathbf N$, $\binom{k+l}{l} \binom{k}{i} = \binom{k+l}{i} \binom{k+l-i}{l}$, la soustraction étant tronquée.
\end{lemme}

\begin{proof}
Si $i \leq k$, les deux membres valent $(k+l)!/(l!\, i!\, (k-i)!)$. Si $i > k$, le premier membre est nul, et le second aussi : pour $l = 0$, $\binom{k}{i} = 0$ ; pour $l > 0$, $k + l - i < l$.
\end{proof}

\begin{lemme}\label{lem:136-ordre}
Soit $z$ un élément d'un groupe abélien tel que, pour tout nombre premier $p$, un entier $c$ non divisible par $p$ vérifie $cz = 0$. Alors $z = 0$.
\end{lemme}

\begin{proof}
Soit $d$ l'ordre de $z$, éventuellement nul. Si $d \neq 1$, soit $p$ le plus petit facteur premier de $d$ ($p = 2$ si $d = 0$). L'entier $c$ associé à $p$ vérifie $cz = 0$, donc $d \mid c$, et $p \mid c$, contradiction. Donc $d = 1$ et $z = 0$.
\end{proof}

\begin{lemme}\label{lem:136-croise}
Sous les hypothèses du théorème~\ref{thm:136-i}, $\binom{k}{i} \xi_{k'} = \binom{k'}{i} \xi_k$ pour tous $k, k' \geq N$.
\end{lemme}

\begin{proof}
Soit $z = \binom{k}{i} \xi_{k'} - \binom{k'}{i} \xi_k$, et soit $p$ premier. Choisissons $r$ tel que $K = p^r - 1 \geq k + k'$. La relation pour $(k, K - k)$ et pour $(k', K - k')$ s'écrit $u\, \xi_k = a\, \xi_K$ et $u'\, \xi_{k'} = a'\, \xi_K$, avec $u = \binom{K}{K-k}$, $a = \binom{K - i}{K - k}$, $u' = \binom{K}{K-k'}$, $a' = \binom{K-i}{K-k'}$. Le lemme~\ref{lem:136-identite} donne $u \binom{k}{i} = \binom{K}{i}\, a$ et $u' \binom{k'}{i} = \binom{K}{i}\, a'$. Alors
\[ u u' z = \tbinom{k}{i} u \cdot u' \xi_{k'} - \tbinom{k'}{i} u' \cdot u \xi_k = \tbinom{K}{i}\, a a'\, \xi_K - \tbinom{K}{i}\, a' a\, \xi_K = 0, \]
et $p$ ne divise pas $u u'$ par le lemme~\ref{lem:136-retenue}. Le lemme~\ref{lem:136-ordre} conclut.
\end{proof}

\begin{proof}[Démonstration du théorème~\ref{thm:136-i}]
Les $\binom{k}{i}$, $k \geq N$, engendrent l'idéal unité de $\mathbf Z$. En effet, cet idéal est principal, de générateur $g \geq 0$ ; si $g \neq 1$, soit $p$ un facteur premier de $g$ ($p = 2$ si $g = 0$) et $r$ tel que $p^r - 1 \geq N + i$. Alors $g$ divise $\binom{p^r - 1}{i}$, que $p$ ne divise pas par le lemme~\ref{lem:136-retenue}, contradiction. Il existe donc des $k_1, \ldots, k_n \geq N$ et des entiers $m_1, \ldots, m_n$ tels que $\sum_\alpha m_\alpha \binom{k_\alpha}{i} = 1$. Posons $\xi = \sum_\alpha m_\alpha\, \xi_{k_\alpha}$. Pour $k \geq N$, le lemme~\ref{lem:136-croise} donne
\[ \tbinom{k}{i} \xi = \sum_\alpha m_\alpha \tbinom{k}{i} \xi_{k_\alpha} = \sum_\alpha m_\alpha \tbinom{k_\alpha}{i} \xi_k = \xi_k . \]
Si $\eta$ vérifie aussi $\xi_k = \binom{k}{i} \eta$ pour tout $k \geq N$, alors $\eta = \sum_\alpha m_\alpha \binom{k_\alpha}{i} \eta = \sum_\alpha m_\alpha \xi_{k_\alpha} = \xi$.
\end{proof}

\begin{remarque}
Les deux énoncés tiennent tels que la lecture les donne. La combinaison de Bézout qui définit $\xi$ et en donne l'unicité est celle de la page~27 ; le reste diffère. La page se ramène à un $\mathbf Z_{(p)}$-module, retranche la solution évidente et procède en deux lemmes sur les unités parmi les $c_{i,j}$. Ici, un seul indice $K = p^r - 1$ au-dessus de $k$ et $k'$ relie directement $\xi_k$ et $\xi_{k'}$, et le lemme~\ref{lem:136-ordre} remplace la localisation. Le théorème~1 de la page~22 se ramène lui aussi au lemme~2, $\mathbf Z_{(p)}$-local et pour un ensemble fini d'indices ; il est obtenu ici comme le cas $i = 0$. La pleine fidélité de $\omega_N$ en est l'instance dans le groupe des homomorphismes $M \to M'$, que le fichier énonce sur les familles d'homomorphismes, sans les modules gradués. La piste demande si le lemme ou la pleine fidélité figurent dans la littérature sur les modules sur les algèbres à puissances divisées ; sa partie modulaire n'est démontrée ici que sur les coefficients.
\end{remarque}

\rubrique{Non démontré ici} Le critère de Lucas et le lemme~2 sous leur forme $p$-adique (pages~19 à~22) ; la pleine fidélité de $\omega_N$ et l'isomorphisme $M \otimes_k S \to \varphi_N \tau_N(M \otimes_k S)$ comme énoncés sur les $S$-modules gradués ; le corollaire $\operatorname{Ext}^n(\tau_{N-i}(S)[-i], M \otimes_k S) = 0$ et la pleine fidélité dans la catégorie dérivée (pages~262 à~272) ; la cohomologie des formes à puissances divisées et le schéma en groupes des automorphismes, dont les pistes figurent à la fin de la partie.
\section[Cote 106 : catégories à cofibrations, factorisation de Brown et critère $(\star\star)$]{Cote 106 : catégories à cofibrations, factorisation de Brown et critère $(\star\star)$\protect\verifie{CategoryTheory/Folder106}}\label{sec:106}

\rubrique{Le feuillet} La cote 106, \emph{[Champs (stacks) 3] : notes manuscrites (s.d.)}, seize pages que l'inventaire date \q{[à partir de 1982]}, est faite de huit feuillets de bloc entre lesquels sont intercalées des feuilles de listing ; certaines portent les dates d'impression des 24 et 25~août 1982. Elle s'ouvre sur \q{Soit $(\mathcal{C}, W, \mathrm{cof})$ une catégorie satisfaisant à C1 : C3 de Baues}, construit le remplacement cofibrant et invoque le \q{weak lifting lemma} (\lot{106}{1}{1}). La page~9 factorise une équivalence faible entre objets cofibrants et note en marge \q{On utilise $y \in \mathcal{C}_{\mathrm{cof}}$ ici} (\lot{106}{1}{9}). La page~11 écrit : \q{Mais je doute qu'il suffise d'inverser les équiv.\ faibles \emph{cofibrantes}, pour que les équiv.\ faibles deviennent inversibles !} (\lot{106}{1}{11}).

\rubrique{Conventions}

\begin{definition}
Une \emph{catégorie à cofibrations} est une catégorie $\mathcal C$ à objet initial $\emptyset$, munie de deux classes de flèches, les équivalences faibles $W$ et les cofibrations $\mathrm{cof}$, qui vérifient les axiomes C1 à C3 des catégories à cofibrations de Baues \cite{baues1989}, tels que la lecture les rappelle : C1, les isomorphismes sont dans $W$ et dans $\mathrm{cof}$, les composés de cofibrations sont des cofibrations, et $W$ satisfait au deux-sur-trois ; C2, pour une cofibration $c : b \to a$ et une flèche $u : b \to y$, la somme amalgamée $a \vee_b y$ existe, la flèche $y \to a \vee_b y$ est une cofibration, et une équivalence faible si $c$ en est une, et la flèche $a \to a \vee_b y$ est une équivalence faible si $u$ en est une ; C3, toute flèche se factorise en une cofibration suivie d'une équivalence faible. Un objet $x$ est \emph{cofibrant} si $\emptyset \to x$ est une cofibration. On note $W_0 = W \cap \mathrm{cof}$.
\end{definition}

\rubrique{Énoncés}

\begin{enonce}[Remplacement cofibrant et relèvement faible, page 1]
Pour tout objet $x$, il existe $\alpha_x : \widetilde x \to x$ dans $W$ avec $\widetilde x$ cofibrant. Soient $f : x \to y$, et $\alpha_x : \widetilde x \to x$, $\alpha_y : \widetilde y \to y$ dans $W$ avec $\widetilde x$ et $\widetilde y$ cofibrants. Il existe $i : \widetilde y \to \widetilde y'$ dans $\mathrm{cof} \cap W$, $\alpha'_y : \widetilde y' \to y$ dans $W$ avec $\alpha_y = \alpha'_y\, i$, et $\widetilde f : \widetilde x \to \widetilde y'$ avec $\alpha'_y \widetilde f = f \alpha_x$.
\end{enonce}

\begin{enonce}[Factorisation, page 9]
Soient $x, y$ cofibrants et $f : x \to y$ dans $W$. En factorisant $(f, 1_y) : x \sqcup y \to y$ en une cofibration $x \sqcup y \to \bar x$ suivie d'une équivalence faible $\alpha : \bar x \to y$, et en notant $i$ et $g$ les composés de $x \to x \sqcup y$ et $y \to x \sqcup y$ avec $x \sqcup y \to \bar x$, on a $\alpha i = f$, $\alpha g = 1_y$ et $i, g \in \mathrm{cof} \cap W$.
\end{enonce}

\[
\begin{tikzcd}
x \arrow[r] \arrow[rd, "i"'] & x \sqcup y \arrow[d, "\mathrm{cof}"] & y \arrow[l] \arrow[ld, "g"] \\
& \bar x \arrow[d, "\alpha\, \in\, W"] & \\
& y &
\end{tikzcd}
\qquad \alpha i = f, \quad \alpha g = 1_y.
\]

\begin{enonce}[Le doute levé, page 11]
Si tous les objets de $\mathcal C$ sont cofibrants, le foncteur $W_0^{-1}\mathcal C \to W^{-1}\mathcal C$ est un isomorphisme de catégories.
\end{enonce}

\begin{lemme}\label{lem:106-cof}
Si $x$ est cofibrant et $i : x \to z$ une cofibration, $z$ est cofibrant.
\end{lemme}

\begin{proof}
Par initialité, $\emptyset \to z$ est le composé de $\emptyset \to x$ et de $i$, qui est une cofibration par C1.
\end{proof}

\begin{lemme}\label{lem:106-somme}
Soient $p : a \to y$ et $q : b \to y$, avec $b$ cofibrant. La somme $a \sqcup b$ existe ; factorisons $(p, q) : a \sqcup b \to y$ par C3 en une cofibration $c : a \sqcup b \to z$ suivie de $w : z \to y$ dans $W$, et notons $j_a$, $j_b$ les composés de $c$ avec les injections de $a$ et de $b$. Alors $w j_a = p$, $w j_b = q$, $j_a$ est une cofibration, et $j_b$ en est une si $a$ est cofibrant.
\end{lemme}

\begin{proof}
La somme $a \sqcup b$ est la somme amalgamée de $\emptyset \to b$ et de $\emptyset \to a$ ; comme $\emptyset \to b$ est une cofibration, elle existe par C2, et l'injection $a \to a \sqcup b$ est une cofibration. Donc $j_a$ en est une par C1. Les égalités $w j_a = p$ et $w j_b = q$ résultent de $wc = (p, q)$. Si $a$ est cofibrant, le même carré, lu dans l'autre sens, fait de $b \to a \sqcup b$ une cofibration, et $j_b$ en est une.
\end{proof}

\begin{proof}[Démonstration du remplacement cofibrant et du relèvement faible]
Par C3, $\emptyset \to x$ se factorise en une cofibration $\emptyset \to \widetilde x$ suivie de $\alpha_x : \widetilde x \to x$ dans $W$ ; par initialité, la cofibration est la flèche $\emptyset \to \widetilde x$, et $\widetilde x$ est cofibrant.

Pour le relèvement, appliquons le lemme~\ref{lem:106-somme} à $a = \widetilde y$, $b = \widetilde x$, $p = \alpha_y$ et $q = f \alpha_x$ ; c'est la factorisation de $(\alpha_y, f\alpha_x) : \widetilde y \vee \widetilde x \to y$ que propose la lecture. Posons $\widetilde y' = z$, $i = j_a$, $\alpha'_y = w$ et $\widetilde f = j_b$. Alors $i$ est une cofibration, parce que $\widetilde x$ est cofibrant ; $\alpha'_y \in W$ ; $\alpha'_y\, i = \alpha_y$ et $\alpha'_y \widetilde f = f\alpha_x$. Comme $\alpha'_y$ et $\alpha'_y\, i = \alpha_y$ sont dans $W$, $i$ y est par deux-sur-trois. Enfin $\widetilde y'$ est cofibrant par le lemme~\ref{lem:106-cof}, puisque $\widetilde y$ l'est.
\end{proof}

\begin{proof}[Démonstration de la factorisation]
Appliquons le lemme~\ref{lem:106-somme} à $a = x$, $b = y$, $p = f$ et $q = 1_y$, et posons $\bar x = z$, $\alpha = w$, $i = j_a$, $g = j_b$. Alors $\alpha i = f$ et $\alpha g = 1_y$ ; $i$ est une cofibration parce que $y$ est cofibrant, et $g$ en est une parce que $x$ l'est. Comme $\alpha$ et $\alpha g = 1_y$, isomorphisme, sont dans $W$, $g \in W$ par deux-sur-trois ; comme $\alpha$ et $\alpha i = f$ sont dans $W$, $i \in W$.
\end{proof}

\begin{proof}[Démonstration de l'énoncé de la page 11]
Montrons d'abord que tout foncteur $F : \mathcal C \to \mathcal D$ qui rend inversibles les flèches de $W_0$ rend inversibles celles de $W$. Soit $f : x \to y$ dans $W$ ; $x$ et $y$ sont cofibrants, et la factorisation de la page~9 donne $f = \alpha i$ et $\alpha g = 1_y$ avec $i, g \in W_0$. Alors $F(g)$ est inversible et $F(\alpha) F(g) = 1$, donc $F(\alpha) = F(g)^{-1}$ est inversible, et $F(f) = F(\alpha) F(i)$ aussi.

Soient $Q_0 : \mathcal C \to W_0^{-1}\mathcal C$ et $Q : \mathcal C \to W^{-1}\mathcal C$ les foncteurs de localisation. Comme $W_0 \subseteq W$, $Q$ rend inversibles les flèches de $W_0$, et la propriété universelle de $Q_0$ donne un unique $\bar F : W_0^{-1}\mathcal C \to W^{-1}\mathcal C$ tel que $\bar F Q_0 = Q$. Par ce qui précède, $Q_0$ rend inversibles les flèches de $W$, d'où un unique $\bar G : W^{-1}\mathcal C \to W_0^{-1}\mathcal C$ tel que $\bar G Q = Q_0$. Alors $\bar G \bar F Q_0 = Q_0$ et $\bar F \bar G Q = Q$, et l'unicité dans les deux propriétés universelles donne $\bar G \bar F = \mathrm{id}$ et $\bar F \bar G = \mathrm{id}$.
\end{proof}

\begin{remarque}
Dans le relèvement faible, l'hypothèse $\alpha_x \in W$ ne sert pas. L'hypothèse $\widetilde y$ cofibrant sert seulement à rendre $\widetilde y'$ cofibrant ; la lecture s'en sert sans le dire quand elle place $[i]^{-1}[\widetilde f]$ dans $W_{\mathrm{cof}}^{-1}\mathcal C_{\mathrm{cof}}$.
\end{remarque}

\begin{remarque}
Dans la factorisation, $f \in W$ sert seulement à mettre $i$ dans $W$. Pour toute $f$ entre objets cofibrants, on obtient encore $i \in \mathrm{cof}$, $g \in \mathrm{cof} \cap W$ et $\alpha \in W$. C'est le lemme de factorisation de K.~S.~Brown, publié en 1973 \cite{brown1973}.
\end{remarque}

\begin{remarque}
Pour ces trois énoncés, seules servent, dans C2, l'existence des sommes amalgamées le long d'une cofibration et la stabilité des cofibrations par changement de base. Les deux clauses de C2 sur les équivalences faibles, et la clause de C1 qui fait des isomorphismes des cofibrations, ne servent pas.
\end{remarque}

\begin{remarque}
Lorsque tous les objets sont cofibrants, cadre où se place la page depuis la réduction de la page~5, le doute de la page~11 n'est pas fondé. L'argument est celui de la lecture, et tous ses éléments sont sur la page~9.
\end{remarque}

La page~11 rectifie la définition des diagrammes : la condition de cofibration passe de la flèche de retour à la flèche d'aller (\lot{106}{1}{11}). Les pages~13 à~15 comparent deux factorisations d'une même flèche et posent la condition~$(\star\star)$, l'indépendance du choix d'une section d'une équivalence faible : la page écrit \q{tel que $f$ ait une section $i$}, les deux mentions de deux sections $i, i'$ étant barrées (révision du 27 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; la première lecture les gardait). Elles concluent : \q{Cette condition est (nec.\ et) suffis.\ pour que $\widetilde{\mathcal{C}} \to W^{-1}\mathcal{C}$ soit \emph{fidèle} (donc un iso)} (\lot{106}{1}{15}). La suffisance n'est pas écrite.

\begin{definition}
Soient $x, y$ deux objets. On note $\mathrm{Ch}'_0(x, y)$ la catégorie des diagrammes $x \xrightarrow{f} \widetilde y \xleftarrow{i} y$ avec $f \in \mathrm{cof}$ et $i \in W$, une flèche $(f, i) \to (f', i')$ étant une $u : \widetilde y \to \widetilde y'$ telle que $uf = f'$ et $ui = i'$ ; deux diagrammes sont dans la même \emph{composante connexe} s'ils sont reliés par la relation d'équivalence qu'engendre l'existence d'une telle flèche. Pour $(f, i) \in \mathrm{Ch}'_0(x, y)$ et $(g, j) \in \mathrm{Ch}'_0(y, z)$, soit $P$ la somme amalgamée de $\widetilde y \xleftarrow{i} y \xrightarrow{g} \widetilde z$, qui existe par C2 puisque $g$ est une cofibration, et soient $g' : \widetilde y \to P$, $k : \widetilde z \to P$ ses flèches ; on pose $(g, j) \circ (f, i) = (g' f, k j)$. La catégorie $\widetilde{\mathcal C}'$ a pour objets ceux de $\mathcal C$ et pour flèches $x \to y$ les composantes connexes de $\mathrm{Ch}'_0(x, y)$, l'unité de $x$ étant la composante de $(1_x, 1_x)$. Le foncteur $q' : \widetilde{\mathcal C}' \to W^{-1}\mathcal C$ est l'identité sur les objets et envoie la composante de $(f, i)$ sur $[i]^{-1}[f]$. La condition $(\star\star)$ est la suivante : pour toute $f : x \to y$ dans $W$ et deux sections $i, i'$ de $f$ ($f i = f i' = 1_y$), les diagrammes $(1_x, i)$ et $(1_x, i')$ sont dans la même composante connexe de $\mathrm{Ch}'_0(x, y)$.
\end{definition}

\noindent\emph{L'idée.} Un diagramme $x \xrightarrow{f} \widetilde y \xleftarrow{i} y$ représente la fraction $[i]^{-1}[f]$, et $q'$ ne fait que l'évaluer. Pour l'inverser, on attache à toute flèche $F : x \to z$ le diagramme tiré d'une factorisation de $(F, 1_z)$ hors de $x \sqcup z$, comme à la page~9 : sa composante ne dépend d'aucun choix, et ce foncteur rend inversibles les équivalences faibles, donc passe à $W^{-1}\mathcal C$. La fidélité de $q'$, et avec elle $(\star\star)$, en découlent.

\begin{encadre}
\begin{theoreme}[D'après les pages 11 à 15, le critère $(\star\star)$, forme complétée par l'édition\piste{106-section-criterion-span-faithfulness}]
Supposons tous les objets de $\mathcal C$ cofibrants. Alors $\widetilde{\mathcal C}'$ est une catégorie et $q'$ un foncteur, et $q'$ est fidèle si et seulement si $(\star\star)$ est vérifiée. Plus précisément : si $q'$ est fidèle, $(\star\star)$ est vérifiée ; et $q'$ est fidèle et plein, et c'est un isomorphisme de catégories, sans autre hypothèse. En particulier, $(\star\star)$ est toujours vérifiée.
\end{theoreme}
\end{encadre}

\begin{lemme}\label{lem:106-cat}
La composition de $\widetilde{\mathcal C}'$ est bien définie sur les composantes, associative, et admet les composantes des $(1_x, 1_x)$ pour unités ; $q'$ est bien défini et c'est un foncteur.
\end{lemme}

\begin{proof}
La flèche $k$ est une équivalence faible par C2, comme somme amalgamée de l'équivalence faible $i$ le long de la cofibration $g$, donc $kj \in W$ ; $g'$ est une cofibration par C2, donc $g' f$ en est une. Si $u : (f, i) \to (f_1, i_1)$, la flèche $P \to P_1$ induite par $u$ sur $\widetilde y$ et l'identité sur $\widetilde z$ est une flèche entre les deux composés ; de même si $v : (g, j) \to (g_1, j_1)$, avec $v$ sur $\widetilde z$ et l'identité sur $\widetilde y$. La composition passe donc aux composantes. Pour trois diagrammes, la propriété universelle des sommes amalgamées donne une flèche du sommet de $((h, l) \circ (g, j)) \circ (f, i)$ vers celui de $(h, l) \circ ((g, j) \circ (f, i))$ compatible aux deux diagrammes, d'où l'associativité. Pour les unités, $(1_y, 1_y) \circ (f, i)$ a pour sommet la somme amalgamée de $i$ et de $1_y$, et la flèche $\widetilde y \to P$ relie $(f, i)$ à ce composé ; de même à gauche. Si $u : (f, i) \to (f', i')$, alors $u \in W$ par deux-sur-trois et $[i']^{-1}[f'] = [ui]^{-1}[uf] = [i]^{-1}[f]$. Enfin, le carré $g' i = k g$ donne, dans la localisation, $[k]^{-1}[g'] = [g][i]^{-1}$, d'où $q'((g, j) \circ (f, i)) = [kj]^{-1}[g' f] = [j]^{-1}[k]^{-1}[g'][f] = [j]^{-1}[g][i]^{-1}[f]$.
\end{proof}

\begin{lemme}\label{lem:106-composante}
Soit $F : x \to z$, et soient $x \sqcup z \xrightarrow{c} \bar z \xrightarrow{\alpha} z$ une factorisation de $(F, 1_z)$ par C3, $c$ cofibration, $\alpha \in W$, et $(F_0, g)$ le diagramme $x \to \bar z \leftarrow z$ que forment les composés de $c$ avec les injections. Si $(f, i) \in \mathrm{Ch}'_0(x, z)$ admet $\psi : \widetilde z \to z$ avec $\psi i = 1_z$ et $\psi f = F$, alors $(f, i)$ et $(F_0, g)$ sont dans la même composante.
\end{lemme}

\begin{proof}
Le diagramme $(F_0, g)$ est dans $\mathrm{Ch}'_0(x, z)$ : $F_0$ est une cofibration (lemme~\ref{lem:106-somme}, $z$ étant cofibrant), et $g \in W$ par deux-sur-trois, puisque $\alpha g = 1_z$. Soit $h = (f, i) : x \sqcup z \to \widetilde z$, et soit $Q$ la somme amalgamée de $c$ et de $h$, qui existe puisque $c$ est une cofibration ; la flèche $\widetilde z \to Q$ est une cofibration. Les flèches $\alpha$ et $\psi$ coïncident sur $x \sqcup z$ après $c$ et $h$ (sur $x$, $\alpha F_0 = F = \psi f$ ; sur $z$, $\alpha g = 1_z = \psi i$) et induisent $\theta : Q \to z$. Factorisons $\theta$ par C3 en une cofibration $\kappa : Q \to R$ suivie de $\beta : R \to z$ dans $W$. Le diagramme $(f_R, i_R)$ obtenu en composant $(f, i)$ avec $\widetilde z \to Q \xrightarrow{\kappa} R$ est dans $\mathrm{Ch}'_0(x, z)$ : $f_R$ est un composé de cofibrations, et $\beta i_R = \psi i = 1_z$ met $i_R$ dans $W$ par deux-sur-trois. La flèche $\widetilde z \to R$ va de $(f, i)$ à $(f_R, i_R)$ ; la flèche $\bar z \to Q \to R$ va de $(F_0, g)$ à $(f_R, i_R)$, puisque le carré de la somme amalgamée identifie les composés de $c$ et de $h$.
\end{proof}

\begin{lemme}\label{lem:106-phi}
Choisissons pour toute $F$ une factorisation comme au lemme~\ref{lem:106-composante}, et notons $\varphi(F)$ la composante de $(F_0, g)$, qui n'en dépend pas. Alors $\varphi : \mathcal C \to \widetilde{\mathcal C}'$ est un foncteur, $\varphi(f)$ est la composante de $(f, 1)$ pour toute cofibration $f$, $\varphi$ rend inversibles les flèches de $W$, et pour $w : y \to \widetilde y$ dans $W$ la composante de $(1_{\widetilde y}, w)$ est l'inverse de $\varphi(w)$.
\end{lemme}

\begin{proof}
Tout repose sur le lemme~\ref{lem:106-composante}. Avec $\psi = 1_x$, $\varphi(1_x)$ est l'unité, et avec $\psi = 1$, $\varphi(f)$ est la composante de $(f, 1)$ si $f$ est une cofibration. Pour $f : x \to y$ et $h : y \to z$, de diagrammes $(F_0, g)$, $\alpha$ et $(H_0, g')$, $\alpha'$, le composé de $(F_0, g)$ et de $(H_0, g')$ a pour sommet la somme amalgamée de $g$ et de $H_0$, et $\psi = (\alpha', h\alpha)$ y est bien défini ($\alpha' H_0 = h = h \alpha g$) et vérifie les deux conditions pour $hf$ : d'où $\varphi(hf) = \varphi(h)\varphi(f)$. Pour $w : y \to \widetilde y$ dans $W$, de diagramme $(W_0, g)$ et $\alpha$, le composé $\varphi(w) \circ (1_{\widetilde y}, w)$, c'est-à-dire $(W_0, g) \circ (1_{\widetilde y}, w)$, de sommet la somme amalgamée de $w$ et de $W_0$, admet $\psi = (1_{\widetilde y}, \alpha)$ pour $F = 1_{\widetilde y}$ : la composante de $(1_{\widetilde y}, w)$ est un inverse à droite de $\varphi(w)$. Si de plus $w \in \mathrm{cof}$, $\varphi(w)$ est la composante de $(w, 1)$, et le composé $(1_{\widetilde y}, w) \circ (w, 1)$ est $(k w, k' w)$, de sommet la somme amalgamée de $1_{\widetilde y}$ et de $1_{\widetilde y}$, où $k = k'$ ; la flèche $k w$ le relie à $(1_y, 1_y)$. Donc $\varphi$ rend inversibles les flèches de $W_0$, et par l'argument de la page~11 (démonstration de l'énoncé de la page~11) celles de $W$ ; l'inverse à droite est alors l'inverse.
\end{proof}

\begin{proof}[Démonstration du critère]
\emph{Nécessité.} Soient $f : x \to y$ dans $W$ et $i, i'$ deux sections de $f$. De $f i = 1_y$ on tire $[i]^{-1} = [f]$, donc $q'(1_x, i) = [i]^{-1} = [f] = [i']^{-1} = q'(1_x, i')$ ; si $q'$ est fidèle, $(1_x, i)$ et $(1_x, i')$ sont dans la même composante. C'est l'argument de la lecture.

\emph{$q'$ est un isomorphisme.} Pour toute $F$, le diagramme $(F_0, g)$ admet $\alpha$, avec $\alpha g = 1_z$, d'où $q'\varphi(F) = [g]^{-1}[F_0] = [\alpha][F_0] = [F]$ : $q' \varphi = Q$. Par le lemme~\ref{lem:106-phi} et la propriété universelle de $Q$, il existe un unique $\bar\varphi : W^{-1}\mathcal C \to \widetilde{\mathcal C}'$ avec $\bar\varphi Q = \varphi$. Alors $q' \bar\varphi Q = q'\varphi = Q$, donc $q' \bar\varphi = \mathrm{id}$ par unicité. D'autre part, la composante de $(f, i)$ est le composé $(1_{\widetilde y}, i) \circ (f, 1)$ (le sommet du composé est la somme amalgamée de $1_{\widetilde y}$ et de $1_{\widetilde y}$), c'est-à-dire $\varphi(i)^{-1}\varphi(f)$ par le lemme~\ref{lem:106-phi} ; donc $\bar\varphi q'(f, i) = \bar\varphi([i])^{-1}\bar\varphi([f]) = \varphi(i)^{-1}\varphi(f)$ est la composante de $(f, i)$, et $\bar\varphi q' = \mathrm{id}$. Ainsi $q'$ est un isomorphisme de catégories, d'inverse $\bar\varphi$ : il est fidèle et plein, et $(\star\star)$ suit de la nécessité.
\end{proof}

\begin{remarque}
L'énoncé de la piste tient tel qu'il est écrit, et ses deux membres sont vrais : sous C1--C3, tous les objets étant cofibrants, $q'$ est un isomorphisme et $(\star\star)$ est toujours vérifiée. La page énonce le critère ; l'isomorphisme sans autre hypothèse est de l'édition. Les pages~13 à~15 factorisent $f$ seule, puis lui choisissent une section, et doivent alors comparer deux sections. La démonstration ci-dessus suit un autre chemin : elle factorise $(F, 1_z)$ hors de $x \sqcup z$, comme la page~9 ; la section fait alors partie de la cofibration, et toute comparaison passe par le lemme~\ref{lem:106-composante}. La preuve ne dit rien de la littérature, où une description des flèches de $W^{-1}\mathcal C$ par composantes de diagrammes de ce type peut figurer, et la question de la piste reste ouverte.
\end{remarque}

\begin{remarque}
La composition de $\widetilde{\mathcal C}'$ utilise la clause de C2 que la lecture signale : la somme amalgamée d'une équivalence faible le long d'une cofibration est une équivalence faible. L'autre clause de C2 sur les équivalences faibles ne sert nulle part. La clause de C1 qui fait des isomorphismes des cofibrations sert ici, car l'unité $(1_x, 1_x)$ et les diagrammes $(1_x, i)$ de $(\star\star)$ demandent $1_x \in \mathrm{cof}$. L'hypothèse que tous les objets sont cofibrants sert deux fois : pour que les injections de $x \sqcup z$ soient des cofibrations, et pour que $\varphi$ rende inversibles toutes les flèches de $W$.
\end{remarque}

\rubrique{Non démontré ici} L'équivalence $W_{\mathrm{cof}}^{-1}\mathcal C_{\mathrm{cof}} \simeq W^{-1}\mathcal C$ et la proposition de la page~5 ; $\mathrm{Ch}_0$, $\widetilde{\mathcal C}$ et la plénitude de $q$ (pages~5 à~9) ; la construction de la page~13 et la comparaison des factorisations (pages~13 à~15).
\section[Cote 114 : les localisateurs fondamentaux et la proposition 4]{Cote 114 : les localisateurs fondamentaux et la proposition 4\protect\verifie{CategoryTheory/Folder114}}\label{sec:114}

\rubrique{Le feuillet} La cote 114, \emph{Asphéricité : notes manuscrites (s.d.)}, cinq pages que l'inventaire date \q{[1983]}, contient quatre feuillets manuscrits et une page dactylographiée de \emph{À la poursuite des champs}, numérotée~350. La page~2 pose la question \q{$0$-connexité totale $\Rightarrow$ asphéricité totale ?} (\lot{114}{1}{2}). La page~350 y répond par la proposition~4, précédée de l'aveu \q{After a minute's thought, I feel very silly}. La démonstration qui suit tient en trois lignes ; ses signes d'implication sont laissés en blanc, et elle s'interrompt sur \q{namely} (\lot{114}{1}{3}). La page énonce la proposition pour \q{$W$ a basic localizer satisfying Loc 4)} et appelle $W_0$ \q{the coarsest basic localizer satisfying Loc 4)}.

\rubrique{Conventions}
\begin{definition}
On fixe un univers ; une petite catégorie est une catégorie dont les objets et les flèches forment des ensembles de cet univers, et $e$ désigne la catégorie ponctuelle. Pour des foncteurs $v : A \to B$ et $w : B \to C$ et un objet $c$ de $C$, on note $A_{/c}$ la catégorie des couples $(a, \gamma : wv(a) \to c)$, $B_{/c}$ celle des couples $(b, \beta : w(b) \to c)$, et $v_{/c} : A_{/c} \to B_{/c}$ le foncteur $(a, \gamma) \mapsto (v(a), \gamma)$. Un \emph{localisateur fondamental} est une classe $W$ de foncteurs entre petites catégories qui vérifie :
\begin{enumerate}
\item[LA] $W$ est faiblement saturée : elle contient les identités, vérifie le deux-sur-trois, et si $i : A \to B$ et $r : B \to A$ vérifient $ri = 1_A$ et $ir \in W$, alors $r \in W$ ;
\item[LB] si $A$ a un objet final, $A \to e$ est dans $W$ ;
\item[LC] si, pour $v : A \to B$ et $w : B \to C$, tous les $v_{/c}$ sont dans $W$, alors $v \in W$.
\end{enumerate}
Ce sont les axiomes usuels ; la lecture n'en donne qu'une description, \q{faiblement saturée}, \q{les foncteurs $A \to e$ pour toute $A$ ayant un objet final}, \q{une condition du type « théorème A » de Quillen}, qu'ils précisent. Une petite catégorie $A$ est \emph{$W$-asphérique} si $A \to e$ est dans $W$, et \emph{totalement $W$-asphérique} si de plus, pour tous objets $a, b$ de $A$, la catégorie $A_{/a \times b}$ des éléments du préfaisceau $a \times b$, formée des couples $(c, (p, q))$ avec $p : c \to a$, $q : c \to b$, est $W$-asphérique. Un préfaisceau $X$ est \emph{$0$-connexe} si $A_{/X}$ est non vide et connexe. On note $\pi_0(A)$ l'ensemble des composantes connexes de $A$, $W_0$ la classe des foncteurs $u$ tels que $\pi_0(u)$ soit bijective, et $W_\infty$ la classe des foncteurs qui appartiennent à tout localisateur fondamental.
\end{definition}

\rubrique{Énoncés}
\begin{enonce}[Proposition 4, page 3]
Soient $A$ une petite catégorie, $W$ un localisateur fondamental, $W_\infty$ le localisateur fondamental le plus fin. Les conditions suivantes sont équivalentes :
\begin{enumerate}
\item[(i)] $A$ est totalement $W_\infty$-asphérique ;
\item[(ii)] $A$ est totalement $W$-asphérique ;
\item[(iii)] $A$ est non vide et, pour tous objets $a, b$ de $A$, le produit $a \times b$ est $0$-connexe dans $\hat A$.
\end{enumerate}
La démonstration repose sur l'encadrement $W_\infty \subseteq W \subseteq W_0$, où $W_0$ est le localisateur fondamental le plus grossier, celui pour lequel un foncteur est une équivalence dès qu'il induit une bijection sur les composantes connexes.
\end{enonce}

\begin{lemme}\label{lem:114-W0}
La classe $W_0$ est un localisateur fondamental.
\end{lemme}

\begin{proof}
Comme $\pi_0$ est un foncteur, LA se ramène à des énoncés sur les bijections. Les identités sont bijectives, et si deux des applications $\pi_0(u)$, $\pi_0(u')$, $\pi_0(u'u)$ sont bijectives, la troisième l'est. Si $ri = 1_A$ et $\pi_0(i)\pi_0(r)$ est bijective, $\pi_0(r)$ est injective par la seconde relation et surjective par la première. Pour LB, une catégorie à objet final est non vide et connexe, et $\pi_0(A) \to \pi_0(e)$ est une bijection entre deux ensembles à un élément.

Pour LC, supposons tous les $\pi_0(v_{/c})$ bijectifs. Pour $b \in B$, choisissons, par surjectivité de $\pi_0(v_{/w(b)})$, un objet $(a_b, \gamma_b)$ de $A_{/w(b)}$ dont l'image est dans la composante de $(b, 1_{w(b)})$, et posons $s(b) = [a_b] \in \pi_0(A)$. D'abord, $s(v(a)) = [a]$ pour tout $a \in A$ : dans $A_{/wv(a)}$, les objets $(a_{v(a)}, \gamma_{v(a)})$ et $(a, 1)$ ont leurs images dans la composante de $(v(a), 1)$ ; par injectivité, ils sont dans la même composante, et l'oubli $(a', \gamma) \mapsto a'$ envoie un zigzag de $A_{/wv(a)}$ sur un zigzag de $A$. Ensuite, $s(b) = s(b')$ pour toute flèche $\beta : b \to b'$. La composition avec $w(\beta)$ définit des foncteurs $A_{/w(b)} \to A_{/w(b')}$ et $B_{/w(b)} \to B_{/w(b')}$ compatibles à $v_{/\cdot}$ ; l'image de $(a_b, w(\beta)\gamma_b)$ par $v_{/w(b')}$ est donc dans la composante de $(b, w(\beta))$, que la flèche $\beta : (b, w(\beta)) \to (b', 1)$ relie à celle de $(b', 1)$, où se trouve aussi l'image de $(a_{b'}, \gamma_{b'})$. Par injectivité, $(a_b, w(\beta)\gamma_b)$ et $(a_{b'}, \gamma_{b'})$ sont dans la même composante de $A_{/w(b')}$, d'où $[a_b] = [a_{b'}]$. Par suite $s$ est constante sur les zigzags de $B$ et induit $\bar s : \pi_0(B) \to \pi_0(A)$ avec $\bar s \circ \pi_0(v) = \mathrm{id}$ : $\pi_0(v)$ est injective. Elle est surjective, car l'oubli envoie le zigzag de $B_{/w(b)}$ qui relie $(v(a_b), \gamma_b)$ à $(b, 1)$ sur un zigzag de $v(a_b)$ à $b$ dans $B$.
\end{proof}

\begin{lemme}\label{lem:114-asph}
Une petite catégorie est $W_0$-asphérique si et seulement si elle est non vide et connexe. Elle est totalement $W_0$-asphérique si et seulement si elle vérifie~(iii).
\end{lemme}

\begin{proof}
L'application $\pi_0(A) \to \pi_0(e)$ va dans un ensemble à un élément ; elle est bijective si et seulement si $\pi_0(A)$ a exactement un élément, c'est-à-dire si $A$ est non vide et connexe. Pour la seconde assertion, être totalement $W_0$-asphérique, c'est donc être non vide et connexe, avec chaque $A_{/a \times b}$ non vide et connexe, et cela entraîne~(iii). Réciproquement, sous~(iii), $A$ est non vide, et pour $a, b \in A$ un objet $(c, (p, q))$ de $A_{/a \times b}$ donne le zigzag $a \xleftarrow{p} c \xrightarrow{q} b$ ; $A$ est donc connexe. C'est le \q{(iii) implies that $A$ is $0$-connected} de la page.
\end{proof}

\begin{lemme}\label{lem:114-min}
La classe $W_\infty$ est un localisateur fondamental, contenu dans tout localisateur fondamental.
\end{lemme}

\begin{proof}
La seconde assertion est la définition. Chacun des axiomes LA à LC dit que certains foncteurs sont dans $W$ dès que d'autres y sont ; si ces derniers sont dans $W_\infty$, ils sont dans chaque localisateur fondamental $W$, les premiers aussi, et donc dans $W_\infty$.
\end{proof}

\begin{proof}[Démonstration de (i) $\Rightarrow$ (ii), et de (ii) $\Rightarrow$ (iii) si $W \subseteq W_0$]
L'asphéricité totale croît avec le localisateur : si $W \subseteq W'$, une catégorie totalement $W$-asphérique est totalement $W'$-asphérique, les foncteurs vers $e$ en jeu étant dans $W$, donc dans $W'$. Comme $W_\infty$ est contenu dans $W$ (lemme~\ref{lem:114-min}), (i) entraîne~(ii). Si $W \subseteq W_0$, (ii) entraîne que $A$ est totalement $W_0$-asphérique, c'est-à-dire~(iii) par le lemme~\ref{lem:114-asph}.
\end{proof}

\begin{proof}[Deux localisateurs fondamentaux non contenus dans $W_0$]
La classe de tous les foncteurs vérifie trivialement LA à LC. Soit $W_{-1}$ la classe des foncteurs $u : A \to B$ tels que $A$ soit vide si et seulement si $B$ l'est. Elle contient les identités, et le deux-sur-trois vaut, l'équivalence « $A$ vide $\iff$ $B$ vide » étant transitive. Si $ri = 1_A$, $A$ et $B$ sont vides ensemble, par $i$ et par $r$. Une catégorie à objet final n'est pas vide. Pour LC, si $A$ n'est pas vide, $B$ ne l'est pas ; si $b \in B$, $B_{/w(b)}$ contient $(b, 1)$, donc $A_{/w(b)}$ n'est pas vide, et $A$ non plus. Le foncteur de la catégorie discrète à deux objets vers $e$ est dans ces deux classes et n'est pas dans $W_0$.

Pour $W = W_{-1}$, soit $A = B(\mathbb Z/2)$ la catégorie à un objet $\ast$ dont le monoïde d'endomorphismes est le groupe $G = \mathbb Z/2$. Elle est non vide, et $A_{/\ast \times \ast}$ contient $(\ast, (1, 1))$ : $A$ est totalement $W_{-1}$-asphérique. Mais les objets de $A_{/\ast \times \ast}$ sont les couples $(p, q) \in G \times G$, et une flèche $g : (p', q') \to (p, q)$ vérifie $(p', q') = (pg, qg)$, de sorte que $p^{-1}q$ est constant sur chaque composante ; $(1, 1)$ et $(1, \sigma)$, où $\sigma$ est l'élément non neutre, sont dans des composantes distinctes. Donc~(iii) est en défaut, et~(i) aussi : par les lemmes~\ref{lem:114-W0} et~\ref{lem:114-min}, $W_\infty \subseteq W_0$, et (i) entraînerait~(iii) par ce qui précède. Pour la classe de tous les foncteurs, la catégorie vide est totalement asphérique et ne vérifie pas~(iii).
\end{proof}

\begin{remarque}
L'inclusion $W \subseteq W_0$ est fausse pour les localisateurs fondamentaux définis par LA à LC seuls, et avec elle les implications (ii) $\Rightarrow$ (iii) et (ii) $\Rightarrow$ (i). Cisinski (2006, 9.3.1 et 9.3.2) \cite{cisinski2006} montre qu'un localisateur fondamental est contenu dans $W_0$ si et seulement s'il n'est pas grossier. La page impose la condition \q{satisfying Loc 4)}, sans laquelle l'énoncé ne tient pas. Loc~4) est définie ailleurs dans \emph{À la poursuite des champs}, hors de cette chemise, et l'on n'a pas vérifié si elle exclut les deux contre-exemples.
\end{remarque}

\begin{remarque}
La lecture identifie $W_0$ à la classe des foncteurs bijectifs sur $\pi_0$, que décrit Maltsiniotis (2005, 1.1.29 à 1.1.32) \cite{maltsiniotis2005}. Cette classe est un localisateur fondamental (lemme~\ref{lem:114-W0}) ; qu'elle soit le plus grossier de ceux qui vérifient Loc~4) n'est pas établi ici.
\end{remarque}

\begin{remarque}
L'implication (iii) $\Rightarrow$ (i), que la page affirme, a été réfutée plus tard dans la littérature par la catégorie des cubes (Maltsiniotis 2005 \cite{maltsiniotis2005}, Cisinski 2006 \cite{cisinski2006}).
\end{remarque}

\rubrique{Non démontré ici} La description de $W_\infty$ comme classe des équivalences faibles usuelles (Cisinski) ; l'implication (iii)~$\Rightarrow$~(i), réfutée dans la littérature ; le fait que $W_0$ soit le plus grossier sous Loc~4) ; le début de la page~3 ; les pages~1 et~2 ; le NB et la dominance (page~4) ; les contre-exemples et la question des pages~4 et~5.
\section[Cote 118 : produits stables sans asphéricité]{Cote 118 : produits stables sans asphéricité\protect\verifie{CategoryTheory/Folder118}}\label{sec:118}

\rubrique{Le feuillet} La cote 118, \emph{Cohomology properties of maps in (Cat)}, quarante pages que l'inventaire date \q{[à partir de 1983]}, énonce page~32, avec un point d'interrogation, un lemme de conditions équivalentes pour une petite catégorie $A$. Les pages~33 et~34 établissent que (i) \q{$A$ totalement asphérique} équivaut à (ii) \q{$\mathcal W_A$ stable par produits finis} jointe à l'asphéricité de $A$. La page~35 demande si une catégorie connexe qui satisfait (ii) est asphérique, et répond \q{Non} : pour $A$ un groupoïde, $\mathcal W_A$ est formé des seuls isomorphismes, donc stable par produits finis (\lot{118}{2}{35}). La connexité, l'hypothèse $G \neq 1$ et la raison donnée pour \q{formé des seuls iso} sont de la lecture.

\rubrique{Conventions} Pour $A = BG$, les préfaisceaux sur $A$ sont les $G$-ensembles, et $A_{/X}$ est le groupoïde d'action $X /\!/ G$. Le modèle est tronqué en degré~$1$ : un foncteur entre groupoïdes est une équivalence faible s'il induit une bijection sur les composantes connexes et des isomorphismes sur les groupes d'automorphismes, et un groupoïde est asphérique s'il est connexe à groupes d'automorphismes triviaux. Ces caractérisations, classiques, servent de définitions et ne sont pas démontrées. Ainsi $f : X \to Y$ est dans $\mathcal W_A$ si $f$ induit une bijection sur les orbites et si $\mathrm{Stab}(f(x)) = \mathrm{Stab}(x)$ pour tout $x$.

\rubrique{Énoncés} \emph{L'idée.} Dans le modèle, un morphisme de $\mathcal W_A$ respecte les orbites et les stabilisateurs ; deux points de même image seraient dans une même orbite, reliés par un élément qui fixe l'image, donc aussi le point, et le morphisme est bijectif. Les bijections sont stables par tout produit. L'asphéricité demande en revanche des groupes d'automorphismes triviaux, et $A = BG$ a pour groupe~$G$ : la stabilité par produits ne voit pas ce groupe.

\begin{encadre}
\begin{contrexemple}[Grothendieck, page 35, la réponse \q{Non}\pisteresolue{118-groupoid-products-not-totally-aspherical}]
Soit $G$ un groupe non trivial et $A = BG$. Alors $\mathcal W_A$ est formé des bijections équivariantes, donc stable par produits de toute famille, finie ou non. Pourtant $A = A_{/e}$ n'est pas asphérique, ni le produit $a \times a$ du représentable $a$ par lui-même.
\end{contrexemple}
\end{encadre}

\begin{proof}
Si $f \in \mathcal W_A$ et $f(x) = f(x')$, la bijectivité sur les orbites donne $h$ avec $hx = x'$ ; alors $h \in \mathrm{Stab}(f(x)) = \mathrm{Stab}(x)$ et $x' = x$. Tout $y$ s'écrit $g f(x) = f(gx)$ : $f$ est bijective. La réciproque est immédiate, et un produit de bijections est une bijection. Le groupe d'automorphismes de l'unique objet de $A_{/e}$ est $G \neq 1$. Enfin $a$ est le $G$-ensemble $G$, et dans $G \times G$ les points $(1, 1)$ et $(1, g)$, $g \neq 1$, ne sont pas dans la même orbite : $A_{/a \times a}$ n'est pas connexe.
\end{proof}

\begin{remarque}
L'énoncé tient, y compris pour les produits infinis, que la page laisse en suspens dans le cas général. Il touche la proposition~4.3.2 de~\cite{cisinski2006}, qui range la condition (g) parmi des conditions équivalentes. Pour $A = BG$, la condition (g), stabilité des $\mathcal W$-équivalences de préfaisceaux par produits finis, est satisfaite, et la condition (a), asphéricité des $a \times b$, ne l'est pas : dans le modèle tronqué (\texttt{answer\_page\_35}), la première n'entraîne donc pas la seconde. Interrogé sur MathOverflow, l'auteur a précisé que l'implication (g)~$\Rightarrow$~(c) demande une hypothèse supplémentaire, par exemple que $A$ soit déjà une catégorie test, et que le reste de l'ouvrage n'en dépend pas~\cite{cisinskimo2026}. La page de 1983 porte déjà cette réserve : (ii) ne donne (i) que jointe à l'asphéricité de $A$.
\end{remarque}

\noindent\emph{L'écart entre (g) et (c), formalisé.} La condition (c) de la proposition~4.3.2 demande que, pour tous préfaisceaux $X$ et $Y$ sur $A$, le foncteur canonique $A_{/X \times Y} \to A_{/X} \times A_{/Y}$ soit une équivalence faible. Pour $A = BG$, il s'écrit $(X \times Y)/\!/G \to X/\!/G \times Y/\!/G$ : sur les objets $(x, y) \mapsto (x, y)$, sur les flèches $g \mapsto (g, g)$. Le but est le groupoïde d'action de $G \times G$ sur $X \times Y$, où les deux coordonnées bougent indépendamment ; la source ne les laisse bouger qu'ensemble. Pour comparer deux groupoïdes d'action de groupes différents, le modèle tronqué s'étend sans changement : un foncteur donné par un morphisme $\varphi : G \to H$ et une application $f$ avec $f(gx) = \varphi(g) f(x)$ est une équivalence faible s'il induit une bijection sur les orbites et, pour tout $x$, une bijection $\mathrm{Stab}(x) \to \mathrm{Stab}(f(x))$ par $\varphi$. Au-dessus de l'identité de $G$, on retrouve la définition précédente.

\begin{encadre}
\begin{contrexemple}[l'écart entre (g) et (c), énoncé de l'édition]
Soit $G$ un groupe non trivial et $A = BG$. La condition (g) est satisfaite, et la condition (c) ne l'est pas : (g) n'entraîne pas (c). Dans le modèle, (c) vaut si et seulement si $G = 1$.
\end{contrexemple}
\end{encadre}

\begin{proof}
La condition (g) est la stabilité par produits établie plus haut. Pour (c), prenons $X = Y = a$, le $G$-ensemble régulier $G$. Dans $a/\!/G \times a/\!/G$, on passe de $(1, 1)$ à n'importe quel $(g, h)$ par la flèche $(g, h)$ : le but est connexe, et même équivalent au point, puisque l'action de $G \times G$ sur $G \times G$ est libre et transitive. Dans $(G \times G)/\!/G$, en revanche, $k$ envoie $(g, h)$ sur $(kg, kh)$ et conserve $g^{-1}h$ : il y a une composante par élément de $G$, et chacune est un point puisque l'action reste libre. Pour $a \neq 1$, les objets $(1, 1)$ et $(1, a)$ sont dans une même composante du but et dans deux composantes de la source ; le foncteur n'est pas bijectif sur les composantes. Avec $X = Y = e$, l'échec se lit sur les automorphismes : le foncteur $BG \to BG \times BG$ est la diagonale $G \to G \times G$, qui n'atteint pas $(1, a)$. Enfin, si $G = 1$, les orbites sont des points et les stabilisateurs triviaux, et le foncteur canonique est l'identité.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.35cm, y=0.95cm, >=stealth, every node/.style={font=\scriptsize}, obj/.style={inner sep=1.5pt}, hl/.style={text=piste, draw=piste, rounded corners=2pt, inner sep=1.5pt}]
% source : (G x G)//G, une composante par valeur de g^{-1}h
\foreach \r/\c/\A/\B/\C/\s in {0/1/{(1,1)}/{(a,a)}/{(a^2,a^2)}/hl, 1/a/{(1,a)}/{(a,a^2)}/{(a^2,1)}/hl, 2/a^2/{(1,a^2)}/{(a,1)}/{(a^2,a)}/obj} {
  \draw[black!45, rounded corners=6pt] (-0.5,-\r*1.25-0.42) rectangle (2.5,-\r*1.25+0.42);
  \node[\s] (u0) at (0,-\r*1.25) {$\A$};
  \node[obj] (u1) at (1,-\r*1.25) {$\B$};
  \node[obj] (u2) at (2,-\r*1.25) {$\C$};
  \draw[black!35] (u0) -- (u1) -- (u2);
  \draw[black!35] (u0.north) to[bend left=20] (u2.north);
  \node[black!60, anchor=east] at (-0.55,-\r*1.25) {$g^{-1}h = \c$};
}
\node[font=\small, align=center] at (1,1.05) {$(G \times G)/\!/G = A_{/a \times a}$\\[-1pt]{\scriptsize trois composantes, chacune un point}};
% but : G//G x G//G, une seule composante
\begin{scope}[xshift=6.6cm]
\draw[black!45, rounded corners=8pt] (-0.5,-2.92) rectangle (2.5,0.42);
\foreach \i/\g in {0/1, 1/a, 2/a^2} \foreach \j/\h in {0/1, 1/a, 2/a^2} {
  \pgfmathtruncatemacro{\hlq}{(\i == 0) && (\j < 2)}
  \ifnum\hlq=1 \node[hl] at (\j,-\i*1.25) {$(\g,\h)$}; \else \node[obj] at (\j,-\i*1.25) {$(\g,\h)$}; \fi
}
\node[font=\small, align=center] at (1,1.05) {$G/\!/G \times G/\!/G = A_{/a} \times A_{/a}$\\[-1pt]{\scriptsize une composante, équivalente au point}};
\end{scope}
\draw[->, thick] (2.6,-1.25) -- node[above] {$k \mapsto (k, k)$} (4.3,-1.25);
\end{tikzpicture}
\caption{Le foncteur canonique de la condition (c) pour $A = BG$, $G = \{1, a, a^2\}$ cyclique d'ordre~$3$, et $X = Y$ le $G$-ensemble régulier. À gauche, $k$ envoie $(g, h)$ sur $(kg, kh)$ et conserve $g^{-1}h$ : les neuf objets se répartissent en trois composantes, et deux objets d'une même composante sont reliés par une seule flèche. À droite, $G \times G$ agit librement et transitivement : la flèche $(1, a)$ relie $(1, 1)$ à $(1, a)$, encadrés, qui sont à gauche dans deux composantes distinctes. Le foncteur, bijectif sur les objets, n'est pas bijectif sur les composantes.}
\label{fig:118-composantes}
\end{figure}

Le découpage de $A_{/a \times a}$ en $|G|$ morceaux, face au point $A_{/a} \times A_{/a}$ (figure~\ref{fig:118-composantes}), sépare les deux conditions : la stabilité de $\mathcal W$ par produits finis dans $\mathsf{Cat}$ donne (c) $\Rightarrow$ (g), et le sens réciproque demande l'hypothèse supplémentaire évoquée plus haut. Lean démontre, dans le modèle tronqué, que (g) est satisfaite et (c) non pour tout $G \neq 1$ (\texttt{g\_not\_imp\_c}, avec les deux témoins \texttt{not\_isWeqOver\_regular} et \texttt{not\_isWeqOver\_point}), et que (c) équivaut à $G = 1$ (\texttt{condition\_c\_iff\_subsingleton}). L'implication (c) $\Rightarrow$ (g), qui vaut en général, n'y est vraie que parce que (g) l'est toujours (\texttt{condition\_g\_of\_c}) : elle n'est pas démontrée en général, pas plus que les autres conditions de la proposition~4.3.2 pour une catégorie $A$ quelconque.

\noindent\emph{Les sommes, page~35.} La page avance qu'une condition, que la transcription lit (iv) avec un doute sur le numéro, est \q{visiblement} stable par sommes de catégories, alors que (i) ne l'est pas, une somme n'étant pas connexe, et elle conclut : \q{donc l'implication (i) $\Rightarrow$ (ii) est stricte} (\lot{118}{2}{35} ; lecture de la révision du 28 novembre 2026 sur le fac-similé, passe automatique non vérifiée par un lecteur). Si le numéro est (ii), que reprend la phrase suivante de la page, ce qui suit porte sur (iv) et non sur l'argument de la page. Lue avec (iv), l'affirmation est fausse : la seconde lecture l'a trouvé, et Lean le vérifie cette fois sans modèle tronqué, dans les catégories de mathlib. Soit $A = A_1 \amalg A_2$, avec $a$ dans $A_1$ et $b$ dans $A_2$. Le préfaisceau $a \times b$ associe à un objet $c$ l'ensemble des couples de flèches $c \to a$, $c \to b$ ; or aucun objet de la somme n'a de flèche vers les deux morceaux à la fois. Donc $a \times b$ est le préfaisceau vide, et $A_{/a \times b}$ est la catégorie vide. Une catégorie asphérique a un nerf contractile, elle est donc non vide et connexe, et la catégorie vide ne l'est pas. Lean n'emploie que cette conséquence, la connexité : l'échec vaut ainsi pour toute définition de l'asphéricité qui l'entraîne, celle du modèle tronqué comprise.

\begin{encadre}
\begin{contrexemple}[correction de la seconde lecture, page~35]
La condition \q{$A_{/a \times b}$ est non vide et connexe pour tous $a$, $b$}, conséquence de (iv), est satisfaite par la catégorie ponctuelle et ne l'est pas par la somme de deux catégories ponctuelles ; elle échoue pour toute somme de deux catégories non vides. Elle force en outre une catégorie non vide à être connexe.
\end{contrexemple}
\end{encadre}

\begin{proof}
Pour le point, $e \times e = e$ et $A_{/e}$ est le point. Pour une somme, on vient de voir que $A_{/a \times b}$ est vide. Enfin, si $A$ satisfait la condition, $A_{/a \times b}$ a un objet, c'est-à-dire un objet $c$ muni de flèches $c \to a$ et $c \to b$ : le zigzag $a \leftarrow c \to b$ relie $a$ à $b$, et $A$ est connexe.
\end{proof}

La somme de deux points ne sépare donc pas (i) de (iv). Pour $A$ non vide, (iv) donne déjà la connexité de $A$, et la dernière phrase de la proposition~4.3.2 de Cisinski~\cite{cisinski2006} en tire l'asphéricité de $A$, donc (i) ; les deux conditions ne diffèrent que pour $A$ vide. Lean démontre les trois énoncés (\texttt{connectedProducts\_not\_stable\_under\_sums}, \texttt{not\_connectedProducts\_sum}, \texttt{isConnected\_of\_connectedProducts}) ; le passage de la connexité de $A$ à son asphéricité n'est pas formalisé.

\rubrique{Non démontré ici} L'identification des équivalences faibles de groupoïdes à celles du modèle tronqué, les équivalences (i) $\Leftrightarrow$ (ii) $+$ \q{$A$ asphérique} et (iv) $\Leftrightarrow$ asphéricité des $a \times b$ des pages~33 et~34, et le corollaire~2 de la page~31.
\section[Cote 158 : monoïdes finis, monoïdes à élément minimal, catégories finies]{Cote 158 : monoïdes finis, monoïdes à élément minimal, catégories finies\protect\verifie{CategoryTheory/Folder158}}\label{sec:158}

\rubrique{Le feuillet} La cote 158, \emph{[Autour des Dérivateurs] : notes manuscrites (s.d.)}, quatre-vingt-cinq pages que l'inventaire date \q{[vers 1990-1991]}, étudie une seule question : une petite catégorie $X$ est-elle cofiltrante dès que tout objet $0$-connexe du topos des préfaisceaux sur $X$ est $1$-connexe ? Les pages~44 à~53, sous sa pagination~1 à~8, traitent le cas fini, en commençant par celui d'un monoïde, c'est-à-dire d'une catégorie à un objet. La proposition~1 est énoncée page~44 et démontrée jusqu'au haut de la page~46, qui conclut \q{cqfd} (\lot{158}{3}{44}). Sous l'énoncé, un premier paragraphe, barré de deux longues diagonales, commence par \q{L'unicité de $p$ est claire}. La démonstration reprend ensuite par la pseudo-cofiltrance et réalise $M$ comme monoïde d'endomorphismes d'un ensemble $E$, le mot \q{fini} devant $E$ étant biffé. Elle écrit : \q{comme $E_0$ est fini, on en conclut que $u(E_0) = E_0$} (\lot{158}{3}{45}).

\rubrique{Conventions}

\begin{definition}
Un monoïde $M$ est \emph{pseudo-cofiltrant} si, pour tous $u, v \in M$, il existe $u', v' \in M$ tels que $uu' = vv'$ ; il est \emph{cofiltrant} s'il est pseudo-cofiltrant et si, pour tous $u, v \in M$, il existe $w \in M$ tel que $uw = vw$. Le \emph{groupe enveloppant} de $M$ est \emph{trivial} si tout morphisme de monoïdes de $M$ dans un groupe est trivial. La première définition est celle que la lecture tire de la page~55, où le manuscrit en donne l'équivalent ; la dernière est la propriété universelle du groupe enveloppant.
\end{definition}

\rubrique{Énoncés} \emph{L'idée.} Un élément $p$ commun à tous les idéaux $uM$ engendre un ensemble fini $pM$ que chaque $u$ permute par multiplication à gauche. On obtient un morphisme de $M$ dans un groupe de permutations, que la trivialité du groupe enveloppant rend trivial : chaque $u$ fixe $p$, d'où $up = p$, et $p$ égalise alors tout couple.

\begin{encadre}
\begin{theoreme}[Grothendieck, Proposition 1, pages 44 à 46\pisteresolue{158-finite-monoid-right-zero}]
Soit $M$ un monoïde fini dont le groupe enveloppant est trivial et qui est pseudo-cofiltrant. Alors il existe $p \in M$ tel que $up = p$ pour tout $u \in M$ (en particulier $p^2 = p$), et $M$ est cofiltrant.
\end{theoreme}
\end{encadre}

\begin{lemme}\label{lem:158-etape1}
Dans un monoïde fini pseudo-cofiltrant $M$, il existe $p$ tel que, pour tout $u \in M$, on ait $p = uv$ pour un $v \in M$ : $p$ appartient à tous les idéaux à droite principaux $uM$.
\end{lemme}

\generalpool{LinearAlgebraCombinatoricsAndAnalysis}{MonoidRightZero}

\begin{proof}[Démonstration de la proposition 1]
Soit $p$ donné par le lemme~\ref{lem:158-etape1}, et $E_0 = pM$ l'ensemble des $py$, $y \in M$. C'est l'image de $p$ dans la représentation régulière gauche de $M$, où $u$ opère sur $M$ par $x \mapsto ux$, et $E_0$ est fini puisque $M$ l'est.

\emph{Chaque $u$ envoie $E_0$ sur lui-même.} Soit $u \in M$. D'abord $E_0 \subseteq uE_0$ : le lemme appliqué à l'élément $up$ donne $v$ tel que $p = upv$, et pour $y \in M$, $py = upvy = u\bigl(p(vy)\bigr)$ est dans $uE_0$. D'autre part $uE_0$, image de $E_0$ par une application, a au plus autant d'éléments que $E_0$ ; comme $E_0$ est une partie de l'ensemble fini $uE_0$ et a au moins autant d'éléments que lui, $uE_0 = E_0$. L'application $x \mapsto ux$ est ainsi une surjection de l'ensemble fini $E_0$ sur lui-même, donc une bijection.

Les deux premiers pas se lisent sur le carré suivant : $E_0 = pM$ est stable par la multiplication à gauche par $u$, qui y induit une bijection.
\[
\begin{tikzcd}[column sep=large]
E_0 = pM \arrow[r, "x \mapsto ux", "\sim"'] \arrow[d, hook] & E_0 \arrow[d, hook] \\
M \arrow[r, "x \mapsto ux"'] & M
\end{tikzcd}
\]

\emph{Le morphisme vers un groupe.} Notons $\varphi(u)$ la permutation $x \mapsto ux$ de $E_0$. On a $\varphi(1) = \mathrm{id}$ et, par associativité, $\varphi(uu') = \varphi(u) \circ \varphi(u')$ : $\varphi$ est un morphisme de monoïdes de $M$ dans le groupe des permutations de $E_0$. Le groupe enveloppant de $M$ étant trivial, $\varphi(u) = \mathrm{id}$ pour tout $u$. En l'appliquant à l'élément $p = p \cdot 1$ de $E_0$, on obtient $up = p$ pour tout $u \in M$.

\emph{Conclusion.} Pour $u = p$, $p^2 = p$. Enfin $M$ est pseudo-cofiltrant par hypothèse, et pour $u, v \in M$, $w = p$ vérifie $uw = p = vw$ : $M$ est cofiltrant.
\end{proof}

\begin{remarque}
La finitude sert deux fois : au lemme~\ref{lem:158-etape1}, pour passer de deux idéaux $uM$ à tous, et pour changer l'inclusion $E_0 \subseteq uE_0$ en égalité. Le \q{comme $E_0$ est fini} de la page vaut parce que $E_0 = pM$ est contenu dans $M$. Il ne vaudrait pas pour un ensemble $E$ quelconque, devant lequel la page a biffé \q{fini}.
\end{remarque}

\begin{remarque}
Sans la pseudo-cofiltrance, l'énoncé est faux : le monoïde $\{1, a, b\}$ où $ax = a$ et $bx = b$ pour tout $x$ est fini, de groupe enveloppant trivial, et n'a pas d'élément $p$ tel que $ap = p = bp$. Sans la finitude, il est faux pour le monoïde $\mathrm{Ep}(E)$ des surjections d'un ensemble infini $E$, que la lecture étudie à sa section~6. (Non démontré ici.)
\end{remarque}

\begin{remarque}
L'élément $p$ n'est pas unique, et le noyau de Rees $MpM = pM$ n'est pas nécessairement réduit à un point. Soit $M = \{1, a, b\}$ avec $x \cdot 1 = x$, $x \cdot a = a$, $x \cdot b = b$ pour tout $x$ ; cette loi est associative, d'unité~$1$, pseudo-cofiltrante ($ua = va$ pour tous $u, v$), de groupe enveloppant trivial ($g(a) = g(ba) = g(b)g(a)$ force $g(b) = 1$, et de même $g(a) = 1$) ; on a $ua = a$ et $ub = b$ pour tout $u$, aucun des deux n'est un zéro bilatère ($ab = b$), et l'intersection des idéaux $MxM$ est $\{a, b\}$.
\end{remarque}

\begin{remarque}
La relation $up = p$ pour tout $u$ fait de $p$ un zéro à droite, et l'idéal à gauche $Mp = \{p\}$ est minimal. Une glose qui dirait $p$ \q{zéro à gauche} et le noyau de Rees \q{ponctuel} serait fausse. Le paragraphe barré de la page~44 affirmait l'unicité de $p$, en identifiant $pp'$ à $p'p$ ; l'exemple précédent la réfute.
\end{remarque}

\noindent\emph{Les monoïdes à élément minimal (pages 21 à 41).} Un $M$-ensemble à droite $X$ est un préfaisceau sur $B_M$ ; sa catégorie d'éléments a pour objets les éléments de $X$ et pour flèches $m : x\cdot m \to x$. Un foncteur de cette catégorie vers un groupe $G$ est un cocycle, $c(x, mn) = c(x, m)\,c(x\cdot m, n)$, et il est isomorphe au foncteur trivial si $c(x, m) = g(x)\,g(x\cdot m)^{-1}$. On dit la catégorie d'éléments \emph{simplement connexe} si tout cocycle, pour tout groupe $G$, est de cette forme ; pour une catégorie connexe, c'est $\pi_1 = 1$ (cette équivalence n'est pas formalisée). L'élément $\psi$ est \emph{minimal} si $\psi \in uM$ pour tout $u$.

\noindent\emph{L'idée.} Si $M$ n'est pas cofiltrant, la démonstration fabrique un cocycle qui n'est pas un cobord. Quand les puissances de $\psi$ sont distinctes, leur décompte est un degré à valeurs dans $\mathbf Z$ où $\psi$ compte pour~$1$ ; sinon une puissance $e$ de $\psi$ est idempotente, $M$ permute les éléments minimaux $eM$, et cette action n'est triviale que si $ue = e$ pour tout~$u$. Dans l'autre sens, la cofiltrance égalise toutes les flèches parallèles un peu plus loin, et tout cocycle devient un cobord.

\begin{encadre}
\begin{theoreme}[Grothendieck, corollaire de la page 39\piste{158-minimal-monoid-cofiltered}]
Soit $M$ un monoïde ayant un élément minimal $\psi$. Si tout $M$-ensemble à droite connexe a une catégorie d'éléments simplement connexe, $M$ est cofiltrant. Réciproquement (énoncé de l'édition), pour tout monoïde cofiltrant, la catégorie d'éléments d'un $M$-ensemble connexe est simplement connexe.
\end{theoreme}
\end{encadre}

\begin{proof}
\emph{Cas où les puissances de $\psi$ sont distinctes.} C'est la proposition~2 de la page~31 avec $\varphi = \psi$, comme au corollaire de la page~33. Soit $F = M/R_\psi$, où $u \sim v$ si $\psi^p u = \psi^q v$. Pour tout $u$, $\psi^p u = \psi^q u$ entraîne $p = q$ : avec $ut = \psi$, on obtient $\psi^{p+1} = \psi^{q+1}$. Le degré relatif $d(u, v) = q - p$ est donc bien défini sur chaque classe, additif, et invariant par multiplication à droite. Avec un représentant $s(x)$ de chaque classe, $c(x, m) = d(s(x)m, s(x\cdot m))$ est un cocycle à valeurs dans $\mathbf Z$. Pour $x$ la classe de $1 = \psi$, l'endomorphisme $\psi$ a le degré $1$, alors qu'un cobord y prend la valeur $g(x) - g(x) = 0$.

\emph{Cas où $\psi^r = \psi^s$ avec $r \neq s$.} Une puissance $e = \psi^n$, $n \geq 1$, est idempotente et minimale. Les éléments minimaux forment $eM$, stable par multiplication à gauche : si $\lambda = u\lambda k$ et $\lambda = \lambda k j$, alors $u\lambda = \lambda j$. Avec $uek = e$ et $ekek_2 = e$, $x \mapsto ux$ est une bijection de $eM$, d'inverse $x \mapsto ek_2x$. On obtient ainsi un morphisme $\rho$ de $M$ dans le groupe des permutations de $eM$. Si $\rho$ est trivial, $ue = e$ pour tout $u$, et $M$ est cofiltrant ; sinon le point, dont la catégorie d'éléments est $B_M$, porte le cocycle non trivial $\rho$.

\emph{Réciproque.} Si $M$ est cofiltrant, deux éléments d'un $M$-ensemble connexe ont un descendant commun, et deux flèches parallèles ont même valeur, puisqu'elles sont égalisées plus loin. On fixe $x_0$ et, pour chaque $x$, des $a, b$ avec $x\cdot a = x_0\cdot b$, et l'on pose $g(x) = c(x, a)\,c(x_0, b)^{-1}$. Ce choix n'importe pas, et $c$ est le cobord de $g$.
\end{proof}

\begin{remarque}
L'énoncé tient tel que la page~39 le donne, sous sa forme simplement connexe, et la dichotomie du corollaire fonctionne avec $\varphi = \psi$. Les hypothèses (B) à (D) des pages~22 à~30 s'y réduisent à \q{les puissances de $\psi$ sont distinctes}, et le degré se passe du plus petit objet comme de la présentation de $\pi_1$ (proposition~1, page~19). Dans l'autre cas, la stabilité de $eM$ par multiplication à gauche est une étape que la page~41 n'écrit pas : les mots qui précèdent \q{$u\varphi = \varphi$}, illisibles à la première lecture, se lisent \q{on a}, douteux, selon la révision du 4 décembre 2026 sur le fac-similé (passe machine non vérifiée par un lecteur), et la note marginale \q{En particulier, [\dots] $\varphi = \varphi$ pour $\forall\,\varphi$ minimal} étend la conclusion sans établir cette stabilité. La variante \q{$H^1(X, \mathbf Q) = 0$} de la page~39 n'est pas traitée ici.
\end{remarque}

\noindent\emph{Les catégories finies (pages 50 à 53).} Le corollaire de la page~52 énonce : une catégorie finie $X$ dont tout objet $0$-connexe de $\widehat X$ est $1$-connexe est cofiltrante (\lot{158}{3}{52}). Un préfaisceau $F$ sur $X$ a pour catégorie d'éléments les couples $(z, t)$, $t \in F(z)$ ; la simple connexité s'entend comme plus haut, par les cocycles. Notons (H) l'hypothèse.

\noindent\emph{L'idée.} La condition (H) porte sur les flèches, et dans une catégorie dont les seules flèches sont les identités, tout cocycle est trivial. Elle ne dit rien de la connexité de $X$ elle-même, qui manque ici.

\begin{encadre}
\begin{contrexemple}[énoncé de l'édition\piste{158-finite-category-cofiltered}]
La catégorie discrète à deux objets vérifie (H) et n'est pas cofiltrante.
\end{contrexemple}
\end{encadre}

\begin{proof}
Une flèche y est une identité, donc tout cocycle est trivial, pour tout préfaisceau. La catégorie n'est pas connexe.
\end{proof}

\noindent\emph{L'idée.} Deux éléments sans ancêtre commun permettraient de recoller deux copies du préfaisceau en un préfaisceau connexe qui porte un cocycle non trivial à valeurs dans $\mathbf Z$ ; (H) l'interdit. La finitude fournit ensuite un objet $e$ d'où partent des flèches vers tous les autres, et l'on se ramène au monoïde fini $\mathrm{End}(e)$, comme dans la proposition~1.

\begin{encadre}
\begin{theoreme}[d'après la page 52, cas $X$ connexe]\leavevmode
\begin{enumerate}
\item (Pour toute petite catégorie.) Sous (H), deux éléments d'un préfaisceau connexe ont un ancêtre commun. En particulier, si $X$ est non vide et connexe, deux objets sont buts de flèches issues d'un même objet, et deux flèches $u : x \to c$, $v : y \to c$ se complètent en un carré $u u' = v v'$.
\item Une catégorie finie, non vide et connexe, qui vérifie (H) est cofiltrante.
\end{enumerate}
\end{theoreme}
\end{encadre}

Le carré du point~1 :
\[
\begin{tikzcd}
z \arrow[r, "v'"] \arrow[d, "u'"'] & y \arrow[d, "v"] \\
x \arrow[r, "u"'] & c
\end{tikzcd}
\qquad u u' = v v'.
\]

\begin{proof}
(1) Si $\xi$ et $\eta$ n'ont pas d'ancêtre commun, les sous-préfaisceaux $T_1$ et $T_2$ qu'ils engendrent sont disjoints. On recolle deux copies de $F$ le long de $T = T_1 \sqcup T_2$. Le préfaisceau obtenu est connexe, et compter $1$ pour chaque flèche d'un élément de $T_1$ vers un élément de la seconde copie hors de $T$ définit un cocycle à valeurs dans $\mathbf Z$. S'il était le cobord de $g$, la différence $h(t) = g(t, 2) - g(t, 1)$ entre les deux copies serait constante le long des flèches hors de $T$, égale à $1$ près de $T_1$ et à $0$ près de $T_2$. Un zigzag de $\xi$ à $\eta$ mène à une contradiction. On applique ce lemme au préfaisceau final pour les cônes, et à $\mathrm{Hom}(-, c)$ pour les carrés.

(2) La finitude et~(1) donnent un objet $e$ qui envoie une flèche vers tout objet. Le monoïde $M = \mathrm{End}(e)$ est fini et pseudo-cofiltrant ; le lemme~\ref{lem:158-etape1} et une puissance donnent un idempotent $p$ minimal, $p \in uM$ pour tout $u$. Posons $L(z) = \{f : e \to z \mid fp = f\}$. Pour $k : z \to z'$, $f \mapsto kf$ envoie $L(z)$ sur $L(z')$ : pour $f' \in L(z')$, le carré $ka = f'b$, une flèche $j : e \to w$ et $p = bj\theta$ donnent $f' = k(aj\theta p)$. Entre deux objets de l'ouvert $X_0$ des plus petits objets, qui ont des flèches dans les deux sens, ces surjections entre ensembles finis sont des bijections. L'ouvert $X_0$ est la catégorie d'éléments d'un sous-préfaisceau connexe du préfaisceau final. Par (H), ce système local est constant : il existe des bijections $\varphi_z : L(z) \to L(e)$ avec $\varphi_{z'}(kf) = \varphi_z(f)$. Pour $u : z \to y$, $z \in X_0$, l'application $s \mapsto u\,\varphi_z^{-1}(s)$ ne change pas le long d'une flèche, et deux tels couples $(z, u)$ se relient par un carré. Pour $f, g : x \rightrightarrows y$ et $c : e \to x$, appliquée à $(e, fc)$, $(e, gc)$ et $s = \varphi_e(p)$, elle donne $fcp = gcp$.
\end{proof}

\begin{remarque}
Tel que la page le donne, le corollaire est faux pour une catégorie non connexe ; il faut que l'objet final de $\widehat X$ soit lui-même $0$-connexe. Avec cette hypothèse, il tient, et le passage de (H) à la pseudo-cofiltrance, que la page~53 rappelle sans argument (\q{on a vu que l'hyp. implique que $X$ est pseudo-cofiltrante}, lecture de la révision du 4 décembre 2026, vérifiée sur le fac-similé par Michel Hua, \#266) et que la parenthèse du théorème de la page~39 affirme de même, vaut pour toute petite catégorie. La démonstration suit les pages~50 à~52, et l'ouvert $X_0$ y est le lieu où le système local $H_x$ de la page~51 a des transitions bijectives.
\end{remarque}

\rubrique{Non démontré ici} La présentation de $\pi_1$ par les crochets de la proposition~1 (pages~19 et~20), dont la preuve ci-dessus se passe ; la proposition~2 \q{(??)} et le corollaire \q{Faux !} ; $\mathrm{Ep}(E)$ et $\mathrm{Mon}(E)$ ; les pages~60 à~83.
\section[Cote 104 : catégories de modèles, trois exemples, épinglages, un complexe globulaire]{Cote 104 : catégories de modèles, trois exemples, épinglages, un complexe globulaire\protect\verifie{CategoryTheory/Folder104}}\label{sec:104}

\rubrique{Le feuillet} La cote 104, \emph{[Champs (stacks) 1] : copies de notes manuscrites (s.d.)}, seize pages sans date, appartient au groupe \q{Autour de \emph{Pursuing stacks}}, que l'inventaire date \q{1968-1984}. Les pages~6 à~16, sous sa pagination~1 à~6, sont une rédaction suivie. Une catégorie $M$ de \q{modèles} y est remplacée par des ensembles ordonnés dont elle se reconstruit : l'ensemble $\mathbb N$ de ses classes d'isomorphisme, les ensembles $I_n$ de sous-objets, les applications type $\tau_n$. La page~6 pose les deux hypothèses (dans la seconde, \q{automorphisme} est biffé et remplacé par \q{end.}) et affirme que l'application $(*)$ ci-dessous \q{est injective par (i)(ii)} (\mbox{\lot{104}{1}{6}}). La page~7 ajoute \q{On a donc (par (ii)) $\tau_n^{-1}(n) = \{d_n\}$} (\lot{104}{1}{7}). La page~10 affirme la réciproque et donne trois exemples, avec leurs dénombrements en marge (\lot{104}{1}{10}). Parmi les feuillets d'essai qui précèdent, celui de la page~4 porte une suite $\mathbb Z[F_{n+1}] \to \mathbb Z[F_n] \xrightarrow{t_n - s_n} \mathbb Z[F_{n-1}]$ et l'expression $t_{n-1}(t_n y - s_n y) - s_{n-1}(t_n y - s_n y)$, dont le premier terme est coiffé d'une accolade avec un zéro (\lot{104}{1}{4}) ; la première lecture mettait le zéro sous toute l'expression, et celle-ci est de la révision du 27 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur.

\rubrique{Conventions}

\begin{definition}
Soit $M$ une catégorie telle que (i)~toute flèche de $M$ est un monomorphisme, et (ii)~tout endomorphisme d'un objet de $M$ est l'identité. Pour un objet $D$, un sous-objet de $D$ est une classe de monomorphismes de but $D$, deux monomorphismes $u, v$ étant équivalents s'ils se factorisent l'un par l'autre ; les sous-objets sont ordonnés par factorisation, et l'on note $u(D')$ le sous-objet défini par $u : D' \to D$. Pour un sous-objet $x$, on note encore $x$ un objet qui le représente. Les classes d'isomorphisme d'objets de $M$ sont préordonnées par l'existence d'une flèche.
\end{definition}

\rubrique{Énoncés}

\begin{enonce}[Pages 6 et 7]\leavevmode
\begin{enumerate}
\item L'application $(*)$ : $\operatorname{Hom}_M(D', D) \to \widetilde D$, $u \mapsto u(D')$, est injective.
\item Si $f : D' \to D$ et $g : D \to D'$, alors $f$ est un isomorphisme d'inverse $g$ ; le préordre sur les classes est donc un ordre.
\item Si $x \leq y$ sont deux sous-objets de $D$ et s'il existe une flèche $y \to x$ (en particulier si $x$ et $y$ sont de même type), alors $x = y$. Par suite $\tau_n^{-1}(n) = \{d_n\}$, et $\tau_n$ est strictement croissante.
\end{enumerate}
\end{enonce}

\begin{enonce}[Page 10, la réciproque : un pas]
Soit $f$ une application bijective d'un ensemble dans lui-même telle que $f \circ f = f$. Alors $f = \mathrm{id}$. En particulier la loi de composition $u_{d_n} \circ u_{d_n} = u_{d_n}$ force $u_{d_n} = \mathrm{id}$.
\end{enonce}

\begin{enonce}[Page 10, les trois exemples]\leavevmode
\begin{enumerate}
\item La catégorie des $\Delta_n = \{0, \dots, n\}$ et des applications strictement croissantes vérifie (i) et (ii), et l'ensemble $\mathfrak P^*(\Delta_n)$ des parties non vides de $\Delta_n$ a $2^{n+1} - 1$ éléments.
\item Les faces de $[0,1]^n$, qui fixent certaines coordonnées à $0$ ou à $1$ et laissent les autres libres, sont au nombre de $\sum_{k} \binom nk 2^k = 3^n$.
\item Sur $I_n = (\Delta_{n-1} \times \{\pm 1\}) \sqcup \{d_n\}$, la relation \q{$(k, \varepsilon) \leq (k', \varepsilon')$ si et seulement si $(k, \varepsilon) = (k', \varepsilon')$ ou $k < k'$, et $d_n$ plus grand élément} est un ordre ; $I_n$ a $2n + 1$ éléments, dont exactement deux de type $k$ pour chaque $k < n$. Avec $\{\pm 1\}$ muni de l'ordre chaotique, le produit n'est qu'un préordre : $(k, +1)$ et $(k, -1)$, distincts, sont chacun inférieurs à l'autre.
\end{enumerate}
\end{enonce}

Les diagrammes de Hasse de $I_2$ et de $I_3$ (exemple~3) : deux éléments de chaque type $k < n$, chacun au-dessous des deux éléments du type suivant, et $d_n$ au-dessus de tout.
\begin{center}
\begin{tikzpicture}[x=1.3cm, y=0.95cm, every node/.style={font=\small}]
\begin{scope}
\node (a0) at (-0.6,0) {$(0,-1)$}; \node (b0) at (0.6,0) {$(0,+1)$};
\node (a1) at (-0.6,1.2) {$(1,-1)$}; \node (b1) at (0.6,1.2) {$(1,+1)$};
\node (d) at (0,2.4) {$d_2$};
\draw (a0)--(a1) (a0)--(b1) (b0)--(a1) (b0)--(b1) (a1)--(d) (b1)--(d);
\node at (0,-0.8) {$I_2$, $5$ éléments};
\end{scope}
\begin{scope}[xshift=4.5cm]
\node (a0) at (-0.6,0) {$(0,-1)$}; \node (b0) at (0.6,0) {$(0,+1)$};
\node (a1) at (-0.6,1.2) {$(1,-1)$}; \node (b1) at (0.6,1.2) {$(1,+1)$};
\node (a2) at (-0.6,2.4) {$(2,-1)$}; \node (b2) at (0.6,2.4) {$(2,+1)$};
\node (d) at (0,3.6) {$d_3$};
\draw (a0)--(a1) (a0)--(b1) (b0)--(a1) (b0)--(b1) (a1)--(a2) (a1)--(b2) (b1)--(a2) (b1)--(b2) (a2)--(d) (b2)--(d);
\node at (0,-0.8) {$I_3$, $7$ éléments};
\end{scope}
\end{tikzpicture}
\end{center}

\begin{enonce}[Page 4, le complexe globulaire]
Soient des applications $s_n, t_n : F_n \to F_{n-1}$ et $s_{n-1}, t_{n-1} : F_{n-1} \to F_{n-2}$ telles que $s_{n-1}s_n = s_{n-1}t_n$ et $t_{n-1}s_n = t_{n-1}t_n$. Alors les morphismes $t_n - s_n : \mathbb Z[F_n] \to \mathbb Z[F_{n-1}]$ et $t_{n-1} - s_{n-1} : \mathbb Z[F_{n-1}] \to \mathbb Z[F_{n-2}]$ induits sur les groupes abéliens libres composent en zéro.
\end{enonce}

\[
\begin{tikzcd}[column sep=large]
F_n \arrow[r, shift left, "t_n"] \arrow[r, shift right, "s_n"'] & F_{n-1} \arrow[r, shift left, "t_{n-1}"] \arrow[r, shift right, "s_{n-1}"'] & F_{n-2}
\end{tikzcd}
\qquad
\begin{gathered}
s_{n-1}s_n = s_{n-1}t_n,\\ t_{n-1}s_n = t_{n-1}t_n
\end{gathered}
\;\Longrightarrow\;
(t_{n-1} - s_{n-1})(t_n - s_n) = 0.
\]

\begin{proof}[Démonstration de l'énoncé des pages 6 et 7]
(1) Soient $u, v : D' \to D$ tels que $u(D') = v(D')$. Comme $u(D') \leq v(D')$, il existe $\theta : D' \to D'$ avec $v\theta = u$. Par (ii), $\theta = \mathrm{id}$, donc $u = v$. L'hypothèse (i) ne sert qu'à faire de $u$ et $v$ des monomorphismes, c'est-à-dire à donner un sens à $u(D')$.

(2) Le composé $gf$ est un endomorphisme de $D'$, et $fg$ un endomorphisme de $D$ ; par (ii), ce sont des identités.

(3) Écrivons $x \leq y$ sous la forme $a_x = a_y \circ j$, où $a_x, a_y$ sont les monomorphismes de but $D$ qui représentent $x$ et $y$ et $j : x \to y$. Soit $g : y \to x$. Le composé $j \circ g$ est un endomorphisme de $y$, donc l'identité par (ii), et $a_y = a_y \circ j \circ g = a_x \circ g$ : $a_y$ se factorise par $a_x$, c'est-à-dire $y \leq x$, et $x = y$. Si $\tau_n(x) = n$, $x$ est isomorphe à $D_n$, qui représente le plus grand sous-objet $d_n$ ; on a $x \leq d_n$ et une flèche $d_n \to x$, donc $x = d_n$. Si $x < y$, il y a une flèche $x \to y$, donc $\tau_n(x) \leq \tau_n(y)$ ; l'égalité donnerait une flèche $y \to x$, donc $x = y$ ; ainsi $\tau_n(x) < \tau_n(y)$ dans l'ensemble ordonné des classes.
\end{proof}

\begin{proof}[Démonstration du pas de la réciproque]
Pour tout $x$, $f(f(x)) = f(x)$, et l'injectivité de $f$ donne $f(x) = x$.
\end{proof}

\begin{proof}[Démonstration des trois exemples]
(1) Une application strictement croissante est injective, donc simplifiable à gauche : si $fg = fh$, alors $g = h$ point par point. Une application strictement croissante de $\Delta_n$ dans lui-même est l'identité : c'est l'unique application strictement croissante de $\{0, \dots, n\}$ sur une partie à $n + 1$ éléments de $\Delta_n$, à savoir $\Delta_n$ tout entier, et l'identité en est une. Les parties de $\Delta_n$ sont au nombre de $2^{n+1}$, dont une vide.

(2) Une face est la donnée, pour chaque coordonnée, de la valeur $0$, de la valeur $1$, ou de rien : c'est une application de $\{1, \dots, n\}$ dans un ensemble à trois éléments, et il y en a $3^n$ ; la marge appelle une telle donnée une section partielle de $\Delta_{n-1} \times \{\pm 1\} \to \Delta_{n-1}$. En comptant les faces selon le nombre $k$ des coordonnées fixées, on obtient $\binom nk 2^k$ faces pour chaque $k$, et $\sum_k \binom nk 2^k = (2 + 1)^n$ par la formule du binôme ; c'est la formule de la page~5.

(3) La relation est réflexive. Elle est transitive : $d_n$ est au-dessus de tout et au-dessous de lui seul, et sur $\Delta_{n-1} \times \{\pm 1\}$ la composée de deux relations \q{égal ou de premier indice strictement plus petit} en est une. Elle est antisymétrique : si $(k, \varepsilon) \leq (k', \varepsilon')$ et $(k', \varepsilon') \leq (k, \varepsilon)$ avec des éléments distincts, on aurait $k < k'$ et $k' < k$. Le cardinal est $2n + 1$, et les éléments de type $k$ sont $(k, +1)$ et $(k, -1)$. Pour l'ordre chaotique, $(k, \varepsilon) \leq (k', \varepsilon')$ équivaut à $k \leq k'$, et $(k, +1)$, $(k, -1)$ sont chacun inférieurs à l'autre.
\end{proof}

\begin{proof}[Démonstration de l'énoncé de la page 4]
Le passage de $F$ à $\mathbb Z[F]$ est fonctoriel : l'application induite par un composé est le composé des applications induites. Le composé $(t_{n-1} - s_{n-1})(t_n - s_n)$ vaut donc $\mathbb Z[t_{n-1}t_n] - \mathbb Z[t_{n-1}s_n] - \mathbb Z[s_{n-1}t_n] + \mathbb Z[s_{n-1}s_n]$, et les identités globulaires annulent les termes deux à deux.
\end{proof}

\begin{remarque}
L'exemple~3 est démontré sous la forme que la lecture substitue à la page. Elle prend $\Delta_{n-1}$ au lieu de $\Delta_n$, qui donnerait $2n + 3$ éléments au lieu des $2n + 1$ de la marge. Elle prend l'ordre des cellules du disque au lieu du produit par un préordre chaotique, qui n'est pas antisymétrique.
\end{remarque}

\begin{remarque}
L'hypothèse~(i) n'intervient ni dans l'ordre sur les classes ni dans $u_{d_n} = \mathrm{id}$, que (ii) donne seule. Dans $(*)$, que la page dit injective \q{par (i)(ii)}, elle sert seulement à définir $u(D')$.
\end{remarque}

\begin{remarque}
L'exemple~1 montre que la catégorie des $\Delta_n$ et des injections croissantes n'a pas de dégénérescence. Pour les exemples, seul le calcul sur les ensembles $I_n$ est démontré. L'identification des sous-objets des catégories de cubes et de disques à ces ensembles est celle de la lecture et n'est pas démontrée ici.
\end{remarque}

\begin{enonce}[Page 6, note de la lecture : la bonne fondation]
Soit $M$ une catégorie vérifiant (ii). Pour deux objets $X, Y$, écrivons $X \prec Y$ s'il existe une flèche $X \to Y$ et aucune flèche $Y \to X$.
\begin{enumerate}
\item Toute flèche $X \to Y$ qui n'est pas un isomorphisme donne $X \prec Y$ ; si $M$ est squelettique, toute flèche qui n'est pas une identité le donne.
\item Si $M$ est squelettique et si $\prec$ est bien fondée, le rang ordinal $\deg$ pour $\prec$ est un degré que toute flèche autre qu'une identité augmente strictement, et $M$ est une catégorie directe : une structure de Reedy dont la classe descendante est formée des identités et la classe ascendante de toutes les flèches.
\item Réciproquement, s'il existe une application $\deg$ des objets dans un ensemble ordonné bien fondé que toute flèche autre qu'une identité augmente strictement, $\prec$ est bien fondée.
\item Les hypothèses (i) et (ii) ne suffisent pas : la catégorie définie par l'ensemble ordonné $\mathbb Z$ les vérifie, et $\prec$ n'y est pas bien fondée.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Si $g : Y \to X$, alors $gf$ et $fg$ sont des endomorphismes, donc des identités par (ii), et $f$ serait un isomorphisme. Si $M$ est squelettique et $f$ un isomorphisme, $X = Y$, et $f$, endomorphisme de $X$, est l'identité par (ii) ; une flèche qui n'est pas une identité n'est donc pas un isomorphisme.

(2) Dans une catégorie squelettique vérifiant (ii), $X \prec Y$ équivaut à l'existence d'une flèche $X \to Y$ autre qu'une identité : par (1) dans un sens, et dans l'autre parce que $X \prec Y$ interdit $X = Y$. On conclut par l'énoncé général rappelé à la suite de la démonstration : si cette relation est bien fondée, son rang ordinal est un degré que toute flèche autre qu'une identité augmente strictement, et il fait de la catégorie une catégorie directe.

(3) Si $X \prec Y$, une flèche $f : X \to Y$ n'est pas une identité, puisque $X = Y$ donnerait la flèche $\mathrm{id}_X$ de $Y$ vers $X$ ; donc $\deg X < \deg Y$, et $\prec$ est contenue dans l'image réciproque par $\deg$ d'un ordre bien fondé, qui est bien fondée.

(4) Entre deux objets de $\mathbb Z$ il y a au plus une flèche : (i) et (ii) sont immédiats. Pour tout $m$, $m - 1 \prec m$, et $\mathbb Z$ n'a donc pas d'élément minimal pour $\prec$.
\end{proof}
\generalpool{CategoryTheoryToolkit}{SemiSimplexCategoryReedy}

\begin{remarque}
La lecture énonce qu'une catégorie vérifiant (i) et (ii) est directe au sens de Reedy \q{dès que} l'ordre de $\mathbb N$ est bien fondé. L'exemple de $\mathbb Z$ montre que cette condition est une hypothèse supplémentaire, qui ne découle pas de (i) et (ii). La structure de Reedy est celle que définit la bibliothèque mathlib. L'hypothèse (i) n'y sert pas ; elle dit seulement que la classe ascendante est formée de monomorphismes. La catégorie squelettique est celle que la page~9 appelle \q{rigide}. Sans elle, un isomorphisme entre deux objets distincts n'augmenterait aucun degré ; la bonne fondation porte donc sur l'ordre des classes d'isomorphisme.
\end{remarque}

\begin{enonce}[Page 10, exemple 1 : les identités simpliciales]
Notons $\delta_i : \Delta_n \to \Delta_{n+1}$, pour $0 \leq i \leq n + 1$, l'application strictement croissante qui évite $i$.
\begin{enumerate}
\item Pour $i \leq j$, $\delta_{j+1} \circ \delta_i = \delta_i \circ \delta_j$.
\item Toute application strictement croissante $f : \Delta_m \to \Delta_{n+1}$ avec $m \leq n$ s'écrit $\delta_i \circ g$, avec $g : \Delta_m \to \Delta_n$ strictement croissante.
\item La catégorie des $\Delta_n$ et des applications strictement croissantes est squelettique, toute flèche autre qu'une identité y augmente strictement $n$, et c'est une catégorie directe au sens de l'énoncé précédent.
\end{enumerate}
\end{enonce}

\begin{proof}
(1) Les deux membres envoient $k \in \Delta_n$ sur $k$ si $k < i$, sur $k + 1$ si $i \leq k < j$, et sur $k + 2$ si $k \geq j$ : c'est une vérification cas par cas sur les inégalités entre $i$, $j$ et $k$. C'est la première identité simpliciale, que mathlib démontre dans la catégorie simpliciale ; elle est refaite ici dans la catégorie sans dégénérescences.

(2) Comme $f$ est injective, une surjection de $\Delta_m$, qui a $m + 1 \leq n + 1$ éléments, sur $\Delta_{n+1}$, qui en a $n + 2$, est impossible : $f$ évite un $i$. Chaque $f(k)$, distinct de $i$, s'écrit $\delta_i(g(k))$ pour un unique $g(k)$, et $g$ est strictement croissante parce que $\delta_i$ l'est et reflète donc l'ordre.

(3) Une flèche $\Delta_m \to \Delta_n$ est injective, donc $m \leq n$. Si $\Delta_m \simeq \Delta_n$, on a $m \leq n$ et $n \leq m$. Si $m = n$, la flèche est un endomorphisme, donc l'identité (exemple~1 ci-dessus). Le degré $n$, à valeurs dans les entiers, vérifie donc l'hypothèse de la partie (3) de l'énoncé précédent, et la partie (2) s'applique.
\end{proof}

\begin{remarque}
Ni les identités simpliciales ni la factorisation par les faces ne sont sur la page. Elles justifient l'identification, faite par la lecture, des préfaisceaux sur cette catégorie aux ensembles semi-simpliciaux. Par (2) et une récurrence sur $n - m$, toute flèche est un composé de faces, et (1) donne, en passant aux préfaisceaux, les relations $d_i d_j = d_{j-1} d_i$ pour $i < j$. Seul le pas de la récurrence est formalisé ici. Dans cet exemple $\mathbb N = \mathbf N$, comme la page~10 le dit des \q{cas que j'ai en tête}, et la bonne fondation est celle des entiers.
\end{remarque}

\paragraph{Objets admissibles et ensembles ordonnés épinglés (pages 12 à 16).} La page~12 définit les objets admissibles de $\widehat M$ par deux conditions : $X$ est la borne supérieure de ses sous-objets isomorphes à des objets de $M$ (ses sous-objets modèles), et l'intersection de deux sous-objets modèles est la borne supérieure des sous-objets modèles qu'elle contient. Une note oblique de la marge, reliée à ces deux conditions, ajoute : \q{Cela implique que $\forall$ hom.\ $S \to X$, $S \in \mathrm{Ob}\, M$, est un mono} (révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, le premier et le dernier mot douteux ; la première transcription ne la donnait pas). Le sens direct du point~(1) ci-dessous est donc sur la page ; la réciproque, et le fait que la première condition suffise, sont de l'édition. La page~13 affirme que leur catégorie \q{est équivalente à} celle des ensembles ordonnés $M$-épinglés, et la page~16 qu'elle est stable par sommes et sommes amalgamées, le foncteur $X \mapsto \widetilde X$ commutant à ces opérations \q{dans un sens évident}, mots de lecture douteuse (révision du 27 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; la première lecture était \q{de façon évidente}) (\lot{104}{1}{13}, \lot{104}{1}{16}). On suppose $M$ squelettique, comme la lecture à partir de la page~9 ; $I_D$ est alors l'ensemble des flèches de but $D$, ordonné par factorisation.

\noindent\emph{L'idée.} L'ensemble $\widetilde X$ est la catégorie des éléments de $X$, que les hypothèses sur $M$ et sur $X$ rendent ordonnée. Sous chaque élément $(D, x)$, l'épinglage $u_{(D,x)}$ recopie l'ensemble $I_D$ des flèches de but $D$, et il est injectif exactement quand $x$ est un monomorphisme. Le type et ces copies suffisent à reconstruire le préfaisceau, valeur par valeur et flèche par flèche.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 12 à 16, ensembles ordonnés épinglés\piste{104-pinned-posets-nonsingular-presheaves}]
Soit $M$ une petite catégorie squelettique dont toutes les flèches sont des monomorphismes et dont les seuls endomorphismes sont les identités.
\begin{enumerate}
\item Un préfaisceau $X$ sur $M$ est admissible si et seulement si tout élément $x \in X(D)$, vu comme morphisme $h_D \to X$, est un monomorphisme ; la première condition de la page~12 suffit.
\item Le foncteur $X \mapsto \widetilde X$, où $\widetilde X$ est l'ensemble des couples $(D, x)$, $x \in X(D)$, ordonné par $(D', x') \leq (D, x)$ si $x' = X(a)(x)$ pour une flèche $a : D' \to D$, de type $(D, x) \mapsto D$ et épinglé par $u_{(D,x)}(a) = (D', X(a)(x))$, est une équivalence entre la catégorie des objets admissibles et celle des ensembles ordonnés $M$-épinglés ; un morphisme de $\widehat M$ est un monomorphisme si et seulement si l'application $\widetilde X \to \widetilde Y$ est injective.
\item Les sommes et les sommes amalgamées le long de monomorphismes, calculées dans $\widehat M$, d'objets admissibles sont admissibles, et $X \mapsto \widetilde X$ les envoie sur des sommes et des sommes amalgamées d'ensembles ordonnés épinglés.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
(1) Si $X$ est réunion de sous-objets modèles, un élément $x$ appartient à un sous-objet $S \simeq h_E$ et y correspond à une flèche $g : D \to E$ ; si $X(a)(x) = X(b)(x)$, alors $a g = b g$, et $a = b$ puisque $g$ est un monomorphisme. Réciproquement, l'image de $h_D \to X$ est alors un sous-objet modèle qui contient $x$ et reste dans tout sous-préfaisceau contenant $x$ ; on obtient ainsi les deux conditions. (2) L'antisymétrie de l'ordre vient de (ii) et du caractère squelettique de $M$, et l'injectivité de $u_{(D,x)}$ de (1). En sens inverse, un ensemble ordonné épinglé $K$ donne le préfaisceau $X_K(D) = \tau_K^{-1}(D)$, sur lequel une flèche $a$ agit par $\xi \mapsto u_\xi(a)$ ; l'axiome~(2) est la fonctorialité, et $\widetilde{X_K} \simeq K$ parce que $u_\xi$ a pour image $K_{\leq \xi}$. Un morphisme épinglé $\widetilde X \to \widetilde Y$ préserve le type, donc s'écrit $(D, x) \mapsto (D, \alpha_D(x))$, et la commutation des triangles est la naturalité de $\alpha$. (3) Un élément d'une somme, ou d'une somme amalgamée le long de monomorphismes, provient d'un des termes, par un morphisme qui est un monomorphisme (les préfaisceaux forment une catégorie extensive et adhésive) ; il reste donc un monomorphisme. Une équivalence préserve les limites inductives, et la sous-catégorie pleine des objets admissibles les reflète (Lean : \texttt{admissible\_iff}, \texttt{versEpingle\_isEquivalence}, \texttt{mono\_iff\_injective\_versEpingle}, \texttt{admissible\_coproduit}, \texttt{admissible\_pushout}, \texttt{versEpingle\_coproduit}, \texttt{versEpingle\_pushout}).
\end{proof}

\begin{remarque}
L'ensemble ordonné $\widetilde X$ est la catégorie des éléments de $X$, que (ii), le caractère squelettique de $M$ et la condition de (1) rendent ordonnée ; l'équivalence est la restriction de l'équivalence classique entre préfaisceaux et catégories fibrées en ensembles. Plus que la page~16 ne le dit, tout préfaisceau muni d'un morphisme vers un objet admissible est admissible. Les parties fermées et le recollement des pages~14 et~15 font l'objet de l'énoncé suivant ; le N.B. de la page~16 n'est pas démontré.
\end{remarque}

\paragraph{Parties fermées, et épinglages par les éléments maximaux (pages 14 et 15).} La page~14 regarde un morphisme $f : K \to L$ d'ensembles ordonnés épinglés, surtout quand il est injectif : $f$ est alors un isomorphisme de $K$ sur son image $L' = f(K)$, partie fermée de $L$ (stable par passage aux éléments plus petits), et une partie fermée porte un unique épinglage induit pour lequel l'inclusion est admissible. La page~15 suppose que $K$ n'a qu'un nombre fini d'éléments maximaux et que tout élément est inférieur à l'un d'eux ; un épinglage est alors connu par les $u_\alpha$, $\alpha$ maximal, et une telle famille définit un épinglage si et seulement si, pour $\xi \leq \alpha, \beta$, les deux isomorphismes $I_n \simeq K_{\leq \xi}$ induits sont \q{les mêmes} (\lot{104}{1}{14}, \lot{104}{1}{15}).

\noindent\emph{L'idée.} Un épinglage place une copie de $I_n$ sous chaque élément, et l'axiome~(2) dit que la copie sous $\xi$ est la restriction de la copie sous tout $\alpha \geq \xi$. Il suffit donc de la connaître sous des éléments qui dominent tout, pourvu que deux d'entre eux induisent la même copie sous un élément commun : c'est un recollement, comme celui des cartes d'un atlas. Une partie fermée hérite de même de l'épinglage de $L$, puisque les éléments situés sous un de ses éléments y restent.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 14 et 15, parties fermées et recollement\piste{104-pinned-posets-nonsingular-presheaves}]
Soit $M$ une petite catégorie squelettique dont toutes les flèches sont des monomorphismes et dont les seuls endomorphismes sont les identités, et soit $f : K \to L$ un morphisme d'ensembles ordonnés $M$-épinglés.
\begin{enumerate}
\item Pour tout $\xi \in K$, $f$ induit une bijection croissante et à réciproque croissante de $K_{\leq \xi}$ sur $L_{\leq f(\xi)}$.
\item $f$ est un monomorphisme d'ensembles ordonnés épinglés si et seulement s'il est injectif. Il est alors un isomorphisme d'ensembles ordonnés de $K$ sur $f(K)$, et $f(K)$ est une partie fermée de $L$.
\item Une partie fermée $S$ de $L$ porte un épinglage, $u^S_\xi = u^L_\xi$, pour lequel l'inclusion est un morphisme ; il est unique : tout $P$ muni d'un morphisme injectif $P \to L$ d'image $S$ lui est isomorphe, au-dessus de $L$. En particulier un morphisme injectif $f$ est un isomorphisme épinglé de $K$ sur $f(K)$ suivi de l'inclusion.
\item Soient $K$ un ensemble ordonné muni d'une application type strictement croissante, et $A \subset K$ une partie telle que tout élément soit inférieur à un élément de $A$ (par exemple les éléments maximaux, s'il y en a un nombre fini et que tout élément est sous l'un d'eux, ou si $K$ est fini). Un épinglage de $K$ est déterminé par les $u_\alpha$, $\alpha \in A$ : pour $\xi = u_\alpha(y)$, $u_\xi = u_\alpha \circ (- \circ y)$. Une famille d'isomorphismes $v_\alpha : I_{\tau(\alpha)} \simeq K_{\leq \alpha}$, $\alpha \in A$, avec $v_\alpha(d) = \alpha$ et $\tau \circ v_\alpha = \tau_{\tau(\alpha)}$, provient d'un épinglage si et seulement si, chaque fois que $v_\alpha(y) = v_\beta(y') = \xi$, les antécédents $y$ et $y'$ ont même type et $v_\alpha \circ (- \circ y) = v_\beta \circ (- \circ y')$ ; l'épinglage est alors unique.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
(1) Par l'axiome b) et la commutation des triangles, $f(K_{\leq \xi}) = f(u^K_\xi(I_n)) = u^L_{f(\xi)}(I_n) = L_{\leq f(\xi)}$, et $f$ est injective sur $K_{\leq \xi}$ parce que $u^L_{f(\xi)}$ l'est ; si $f(a) \leq f(b)$ avec $a, b \leq \xi$, $f(a) = f(c)$ pour un $c \leq b$, et $a = c$. (2) Si $f$ est injectif, le même argument donne $f(a) \leq f(b) \Rightarrow a \leq b$, et $\eta \leq f(\xi)$ entraîne $\eta \in f(K_{\leq \xi})$. Si $f$ est un monomorphisme et $f(\xi) = f(\eta)$, $\xi$ et $\eta$ ont même type $D$ ; les deux morphismes $\widetilde{h_D} \to K$, $a \mapsto u_\xi(a)$ et $a \mapsto u_\eta(a)$, ont même composé avec $f$, donc sont égaux, et l'image de $\mathrm{id}_D$ donne $\xi = \eta$. (3) Si $\eta \leq \xi \in S$, $u^L_\xi$ prend ses valeurs dans $L_{\leq \xi} \subset S$, et les axiomes passent à $S$. Un morphisme épinglé bijectif dont la réciproque est croissante est un isomorphisme, la réciproque commutant aux épinglages par injectivité. (4) L'axiome~(2) donne $u_\xi = u_\alpha \circ (- \circ y)$, d'où l'unicité et la nécessité de la condition (le type de $y$ est $\tau(\xi)$ par~(1)). Réciproquement, on pose $u_\xi = v_\alpha \circ (- \circ y)$ pour un $\alpha \in A$ et un $y$ avec $v_\alpha(y) = \xi$ choisis ; la condition dit que le résultat ne dépend pas du choix, et les axiomes s'en déduisent, l'injectivité de $u_\xi$ et l'axiome b) parce que $y$ est un monomorphisme (Lean : \texttt{Epingle.\allowbreak{}Hom.\allowbreak{}image\_Iic}, \texttt{Epingle.\allowbreak{}Hom.\allowbreak{}injOn\_Iic}, \texttt{Epingle.\allowbreak{}Hom.\allowbreak{}le\_iff\_of\_le}, \texttt{Epingle.\allowbreak{}mono\_iff\_injective}, \texttt{Epingle.\allowbreak{}Hom.\allowbreak{}le\_iff\_of\_injective}, \texttt{Epingle.\allowbreak{}Hom.\allowbreak{}isLowerSet\_range}, \texttt{Epingle.\allowbreak{}restreint}, \texttt{Epingle.\allowbreak{}inclusion}, \texttt{Epingle.\allowbreak{}Hom.\allowbreak{}isIso\_versImage}, \texttt{Epingle.\allowbreak{}unique\_restreint}, \texttt{Epingle.\allowbreak{}u\_eq\_of\_le}, \texttt{Epingle.\allowbreak{}recollement}, \texttt{Recollement.\allowbreak{}recolle}, \texttt{Recollement.\allowbreak{}recolle\_u\_of\_mem}, \texttt{Recollement.\allowbreak{}recolle\_unique}, \texttt{exists\_le\_isMax}).
\end{proof}

\begin{remarque}
La finitude de l'ensemble des éléments maximaux ne sert pas : seul compte que tout élément soit sous l'un des $\alpha \in A$, et $A$ peut être n'importe quelle famille ayant cette propriété. La condition que les deux antécédents aient même type, implicite sur la page, découle de l'axiome~(1). Le monomorphisme du point (2) est pris dans la catégorie des ensembles ordonnés épinglés ; par l'équivalence de la page~13, ce sont aussi les monomorphismes de $\widehat M$.
\end{remarque}

\rubrique{Non démontré ici} La décomposition de toute flèche de l'exemple~1 en composé de faces, dont seul le pas est démontré ; l'isomorphisme $M \simeq M_0$ et la réciproque (pages~9 et~10) ; la sphéricité et la régularité de $|I_n^*|$ ; la page~11 ; le N.B. de la page~16 ; les conditions $(C_i)$ de la page~4 ; les sous-objets des exemples.
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 42 à 45, excision pour deux cribles ouverts\piste{105-derivator-crible-excision}]\nonverifie
Soient $\mathbb D$ un dérivateur et $X$ une petite catégorie recouverte par deux cribles ouverts $U$ et $U'$. Si $U \cap U' \to U'$ est une $\mathbb D$-équivalence cohomologique, alors $U \to X$ en est une. C'est la moitié de l'axiome~W7 pour $W_{\mathbb D}$, tirée des seuls axiomes des dérivateurs.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (page 45). L'identification de $\gamma(1,1)$ à $H^\bullet_{\mathbb D}(X, \xi)$ porte en marge \q{à vérifier (ou à mettre comme axiome sur les dérivateurs)}, et l'édition donne le pas qui manque. Mathlib n'a pas les dérivateurs. On se reportera aux notes de Grothendieck (\lot{105}{3}{42}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 20 et 22, rectification d'un carré relatif\piste{107-relative-square-rectification}]
Dans une catégorie de modèles, soit un carré $pg = g'i$ où $i : X \to X'$ est une cofibration et $p : Y \to Y'$ une fibration, et soient des cylindres $X \otimes J$, $X' \otimes J$ reliés par $i \otimes J$, tels que la flèche de coin $X \otimes J \sqcup_X X' \to X' \otimes J$ soit une cofibration triviale. Soit $\varphi : X' \to Y$ une diagonale. Il existe une diagonale $\overline{\varphi}$, homotope à $\varphi$, avec $\overline{\varphi} i = g$ et $p\overline{\varphi} = g'$, si et seulement s'il existe des homotopies $k : \varphi i \to g$ et $h : p\varphi \to g'$ compatibles, c'est-à-dire $p \circ k = h \circ (i \otimes J)$. Si $Y'$ est l'objet final, la compatibilité est automatique.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Suffisance : les données $\varphi$ sur $X' \otimes \{0\}$ et $k$ sur $X \otimes J$ se recollent en une flèche $X \otimes J \sqcup_X X' \to Y$ ; la compatibilité dit exactement que, composée avec $p$, elle est la restriction de $h$. Le carré ainsi formé a une cofibration triviale à gauche et la fibration $p$ à droite : il a un relèvement $L : X' \otimes J \to Y$, homotopie de $\varphi$ à $\overline{\varphi} = L \circ i_1$. Alors $\overline{\varphi} i = L \circ (i \otimes J) \circ i_1 = k \circ i_1 = g$ et $p\overline{\varphi} = h \circ i_1 = g'$. Nécessité : une homotopie $K : \varphi \to \overline{\varphi}$ donne $k = K \circ (i \otimes J)$ et $h = p \circ K$, qui sont compatibles par associativité. Si $Y'$ est final, deux flèches vers $Y'$ sont égales. Lean (\href{\leanblob/CategoryTheory/Folder107.lean}{\texttt{Folder107.\allowbreak{}lean}}) démontre la suffisance (\texttt{rectification}) sous la seule propriété de relèvement de $i \otimes J$ contre $p$, la nécessité (\texttt{compatible\_of\_rectification}), le critère (\texttt{rectification\_iff}, et \texttt{rectification\_modelCategory} dans une \texttt{ModelCategory} de Mathlib, où la propriété vient de l'axiome de relèvement) et le cas final (\texttt{rectification\_of\_isTerminal}).\par}
{\small La compatibilité est prise au sens strict de la page~22. Ne sont pas démontrés : la forme « à homotopie relative aux extrémités près » de la marge de la page~20, lecture de l'édition, qui demande des cylindres de cylindres ; l'existence, dans une catégorie de modèles quelconque, de cylindres relatifs dont la flèche de coin est une cofibration triviale (axiome SM7 dans le cas simplicial), qui est ici une hypothèse ; et le contre-exemple de l'édition (fibration des chemins sur $S^1$) montrant que la condition peut manquer. On se reportera aux notes de Grothendieck (\lot{107}{1}{20}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 2, $\Delta^\circ$ et les catégories test\pisteresolue{108-delta-op-not-test}]\nonverifie
La catégorie $\Delta^\circ$ n'est pas une catégorie test.
\end{theoreme*}
\end{encadre}
{\small La question~6 de la liste reçoit pour réponse un \q{non} souligné, sans argument. La question est lue \q{Is the category $\Delta^\circ$ a test category, or wtc ?} par la révision du 28~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur : \q{wtc}, proposé pour \emph{weak test category}, est douteux, et la première transcription lisait \q{or not ?} ; l'énoncé ci-dessus n'en dépend pas. La page ne définit ni modélisateur ni catégorie test, et l'édition ne reconstruit pas d'argument. Mathlib n'a pas les catégories test. On se reportera aux notes de Grothendieck (\lot{108}{1}{2}).\par}

\begin{encadre}
\begin{theoreme*}[D'après les pages 18 à 20, forme complétée par l'édition, sommes amalgamées le long d'opfibrations ; voir aussi Cisinski~\cite{cisinski2006}\piste{118-pushout-along-cofibrations-in-cat}]\nonverifie
Soient $\mathcal W$ un localisateur fondamental et, dans $\mathbf{Cat}$, un carré cocartésien et cartésien formé de $i : Y \to X$, $g : Y \to Y'$, $f : X \to X'$ et $i' : Y' \to X'$, où $i'$ et $f$ sont des opfibrations de Grothendieck et où, au-dessus de chaque objet de $X'$, l'une des fibres de $f$ ou de $i'$ est équivalente au point. Ce carré est homotopiquement cocartésien : si $i \in \mathcal W$, alors $i' \in \mathcal W$, et si $g \in \mathcal W$, alors $f \in \mathcal W$.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 18 à 20). L'argument de cocartésianité s'interrompt, et l'hypothèse cartésienne est de la lecture. Cisinski conditionne ses énoncés voisins à des immersions, non à des opfibrations. Mathlib n'a pas les localisateurs fondamentaux. On se reportera aux notes de Grothendieck (\lot{118}{1}{18}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 161 à 179 et 189 à 199, schéma en groupes des automorphismes\piste{136-automorphism-group-scheme}]\nonverifie
Les homomorphismes d'anneaux simpliciaux entre algèbres de de Rham à puissances divisées $\mathcal A(S, S^+, t)_*$, sans graduation, filtration ni puissances divisées imposées, sont classés par des données $(\varphi_0, A'_1, (B'_i))$ soumises à trois conditions, la troisième étant $(2B'_i)J' = 0$. Le foncteur des automorphismes de l'algèbre complétée sur $k\{T\}$ est donc un schéma en groupes affine sur $\mathbf Z$, produit semi-direct de $\mathbf G_m$ par un groupe unipotent dont les facteurs sont tués par~$2$. Quand $2$ est inversible, tout automorphisme respecte la graduation extérieure et opère sur la cohomologie par $\mathbf G_m$ seul.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 173 à 179) : la condition~3) est affirmée à la page~161, et la raison générale qu'en donne la lecture est la sienne ; la marge de la page~199 en fait le calcul pour les endomorphismes de $\mathcal A_1$, $2a_{1j}b_{ik} = 0$, d'où $2b_{ik} = 0$ parce que $a_{11}$ est \q{non div.\ de zéro}, le \q{non} restant douteux (relecture du 4 décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur ; \lot{136}{10}{199}). Mathlib n'a pas les algèbres simpliciales à puissances divisées. On se reportera aux notes de Grothendieck (\lot{136}{9}{161}).\par}

\begin{encadre}
\begin{theoreme*}[Page 8, forme démontrée par l'édition, la ligne de degré total $n$ sur un simplexe\pisteresolue{136-pd-de-rham-shadows}]
Soient $k$ un anneau commutatif et $m \geq 0$. Sur le $m$-simplexe, $C^{\bullet\bullet}_{[m]} \simeq k\{T\}\{Y_1, \ldots, Y_m\}[dY_1, \ldots, dY_m]$, avec $dT = 0$. En degré total $n$, la ligne $0 \to k \xrightarrow{1 \mapsto T^{(n)}} C^{n,0}_{[m]} \to C^{n-1,1}_{[m]} \to \cdots \to C^{0,n}_{[m]} \to 0$ est exacte : tout cocycle de degré extérieur $q \geq 1$ est un cobord, et les cocycles de degré extérieur $0$ sont les $c\,T^{(n)}$, $c \in k$ unique. La multiplication par $T^{(j)}$ envoie la classe $T^{(n)}$ sur $c_{j,n}\,T^{(n+j)}$. Graduée par le degré total, la cohomologie de $\Delta[m]$ est donc $k\{T\} = \tau_{\geq 0}(H^0(\Delta[m], k) \otimes_k k\{T\})$.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Une forme s'écrit $\sum f(a, \beta, I)\, T^{(a)} Y^{(\beta)} dY_I$, et $d(Y^{(\beta)} dY_I) = \sum_j Y^{(\beta - e_j)} dY_j \wedge dY_I$ ; le carré de $d$ est nul, les deux ordres d'enlever $dY_i$ et $dY_j$ différant d'un signe. On construit une homotopie contractante sans division. Pour un monôme non constant, soit $j$ la plus petite variable qu'il fait intervenir, par $Y_j^{(\beta_j)}$ avec $\beta_j \geq 1$ ou par $dY_j$. On pose $H(Y^{(\beta)} dY_I) = Y^{(\beta + e_j)} dY_{I \smallsetminus j}$ si $j \in I$, et $0$ sinon. Quand $j \in I$, seul le terme où $d$ remet $dY_j$ survit dans $dH$ ; quand $j \notin I$, $Hd$ redonne le monôme, et les autres termes de $Hd$ et de $dH$ se compensent deux à deux. On obtient $Hd + dH = 1 - P$, où $P$ projette sur les constantes $T^{(a)}$. C'est l'homotopie du produit tensoriel des complexes à une variable $Y^{(a)} \mapsto Y^{(a-1)} dY$. Les puissances divisées la rendent entière, là où l'homotopie d'Euler diviserait par le poids. $H$ et $d$ conservent le degré total. Un cocycle $f$ de degré extérieur $q \geq 1$ vérifie $Pf = 0$, donc $f = d(Hf)$. En degré extérieur $0$, $Hf = 0$, donc $f = Pf$ est un multiple de $T^{(n)}$. Enfin $T^{(j)} T^{(a)} = c_{j,a} T^{(a+j)}$ commute à $d$. Lean (\href{\leanblob/RingTheory/Folder136.lean}{\texttt{Folder136.\allowbreak{}lean}}), sur un ensemble fini totalement ordonné de variables quelconque, démontre $d \circ d = 0$ (\texttt{pdD\_pdD}), la formule d'homotopie (\texttt{pdH\_pdD\_add}), l'exactitude en degré extérieur $q \geq 1$ (\texttt{exact\_of\_pos}), le degré~$0$ (\texttt{cocycle\_zero}, \texttt{smul\_tPow\_eq\_zero}), la structure de $k\{T\}$-module (\texttt{pdD\_tMul}, \texttt{tMul\_tMul}, \texttt{tMul\_tPow}), et les réunit dans \texttt{pd\_row\_cohomology}.\par}
{\small Le modèle en coordonnées $(T, Y_1, \ldots, Y_m)$, avec $Y_i = X_i$ et $X_0 = T - \sum Y_i$, est l'isomorphisme que les pages 5 à 7 énoncent ; il est identifié à $\Gamma\Phi_{[m]} \otimes \Lambda^q\Psi_{[m]}$, comme module et avec sa structure simpliciale, au théorème suivant. C'est le premier pas de l'argument de la page~8, l'exactitude de chaque ligne. Le second pas, l'acyclicité des $C^{p,q}_*$ pour $p \geq 1$, est la proposition~1 de la page~226, démontrée plus bas ; l'énoncé pour un ensemble simplicial quelconque reste non vérifié (ci-dessous).\par}

\begin{encadre}
\begin{theoreme*}[Pages 5 à 7, forme démontrée par l'édition, le modèle en coordonnées et sa structure simpliciale\pisteresolue{136-pd-de-rham-shadows}]
Soit $k$ un anneau commutatif. Si $(b_i)_{i \in \sigma}$ est une base finie d'un $k$-module $M$, les produits $\prod_i b_i^{(a_i)}$, $a \in \mathbf N^{(\sigma)}$, forment une base de l'algèbre à puissances divisées $\Gamma_k(M)$. Soient $\Phi_{[m]} = k^{m+1}$, $T = (1, \ldots, 1)$ et $\Psi_{[m]} = \Phi_{[m]}/k\,T$. Les $T, Y_1, \ldots, Y_m$, où $Y_i$ est le $i$-ième vecteur de base, forment une base de $\Phi_{[m]}$, les classes $dY_1, \ldots, dY_m$ des $Y_i$ une base de $\Psi_{[m]}$, et les $T^{(a)} Y^{(\beta)} \otimes dY_I$, $|I| = q$, une base de $\Gamma(\Phi_{[m]}) \otimes \Lambda^q \Psi_{[m]}$ : ce sont les monômes du modèle en coordonnées. On a $T^{(j)} \cdot T^{(a)} Y^{(\beta)} = c_{j,a}\, T^{(a+j)} Y^{(\beta)}$. Enfin $[n] \mapsto \Gamma(\Phi_{[n]}) \otimes \Lambda^q \Psi_{[n]}$, $\theta \mapsto \Gamma(\Phi(\theta)) \otimes \Lambda^q(\Psi(\theta))$, où $\Phi(\theta)(f) = f \circ \theta$, est un $k$-module simplicial, dont les $T^{(p)}$ sont des sections.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Mathlib définit $\Gamma_k(M)$ par générateurs et relations et montre que les produits $\prod_i b_i^{(a_i)}$ l'engendrent ; reste leur indépendance, sans division. L'algèbre symétrique $\operatorname{Sym} M^\vee$ est une bigèbre cocommutative où les $\varphi \in M^\vee$ sont primitifs, de sorte que son dual $(\operatorname{Sym} M^\vee)^*$, muni de la convolution, est un anneau commutatif. Pour $x \in M$, soit $F_n(x)$ la forme linéaire qui envoie $u$ sur le coefficient de $X^n$ dans l'image de $u$ par $\varphi \mapsto \varphi(x) X$. On a $F_0(x) = 1$, $F_n(rx) = r^n F_n(x)$, $F_n(x) F_p(x) = \binom{n+p}{n} F_{n+p}(x)$, car $X \mapsto X \otimes 1 + 1 \otimes X$ envoie $X^N$ sur $\sum \binom{N}{i} X^i \otimes X^{N-i}$, et $F_n(x+y) = \sum_{i+j=n} F_i(x) F_j(y)$. La propriété universelle donne un morphisme d'algèbres $\Gamma_k(M) \to (\operatorname{Sym} M^\vee)^*$, $x^{(n)} \mapsto F_n(x)$. Par récurrence sur le support de $a$, il envoie $\prod_i b_i^{(a_i)}$ sur la forme « coefficient de $X^a$ après $\varphi \mapsto \sum_i \varphi(b_i) X_i$ », qui vaut $1$ sur $\prod_i (b_i^\vee)^{a_i}$ et $0$ sur les autres monômes en les $b_i^\vee$. Les images sont donc indépendantes, et les produits aussi. Le reste est de l'algèbre linéaire : $\Psi_{[m]} \simeq k^m$ par $f \mapsto (f(i) - f(0))_i$, de noyau $k\,T$ ; les puissances extérieures d'un module libre ont la base des $dY_I$ (Mathlib) ; la formule pour $T^{(j)}$ est $T^{(j)} T^{(a)} = c_{j,a} T^{(a+j)}$ ; $\Phi(\theta)$ fixe $T$, passe donc au quotient $\Psi$, et la fonctorialité de $\Gamma$ et de $\Lambda^q$ donne celle du produit tensoriel. Lean (\href{\leanblob/RingTheory/Folder136.lean}{\texttt{Folder136.\allowbreak{}lean}}) démontre l'indépendance (\texttt{dp\_prod\_linearIndependent}), la base (\texttt{dpBasis}), les bases $T, Y$ et $dY$ (\texttt{tyBasis}, \texttt{psiBasis}), la base des monômes (\texttt{pdModelBasis\_apply}), l'action de $T^{(j)}$ (\texttt{dp\_one\_mul\_dpBasis}), le module simplicial (\texttt{pdSimplicial}) et la section $T^{(p)}$ (\texttt{pdModelMap\_tPow}).\par}
{\small La démonstration n'est pas celle des pages, qui écrivent l'isomorphisme $k\{T, X_0, \ldots, X_n\}/(\sum X_i - T)_{\mathrm{pd}} \simeq k\{X_0, \ldots, X_n\}$ sans le justifier. L'identification porte sur les modules et sur l'action de $k\{T\}$. La règle $d(x^{(n+1)}) = x^{(n)}\,dx$ est démontrée du côté intrinsèque, avec la bibliothèque Stacks d'AxiomMath \cite{axiomstacks} : dans le module $\Omega^1$ des différentielles à puissances divisées de l'algèbre $B\langle Y_w \rangle$ (étiquette 07HZ), $d(Y_w^{[n+1]}) = Y_w^{[n]}\,dY_w$, et dans la décomposition $\Omega^1 \simeq (B\langle Y\rangle \otimes_B \Omega^1_B) \oplus \bigoplus_w B\langle Y\rangle\,dY_w$ de l'étiquette 07HS, cette différentielle a pour seule coordonnée $Y_w^{[n]}$ le long de $dY_w$ : c'est la règle du modèle en coordonnées sur un monôme à une variable (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/RingTheory/Folder136Stacks.lean}{\texttt{Folder136Stacks.\allowbreak{}lean}}, \texttt{dividedPowerDifferentialsEquiv\_variableMonomial}). Ne sont pas formalisés : l'accord des deux différentielles en tout degré extérieur et sur les produits de monômes, la graduation par $p$ (le $\Gamma$ de Mathlib n'est pas encore gradué), le produit de $\Gamma \otimes \Lambda^\bullet$, la présentation $S\{X_0, \ldots, X_n\}[dX]/(\sum X_i - t, \sum dX_i)_{\mathrm{pd}}$ de la page~5, et l'écriture des opérateurs de faces dans les coordonnées $(T, Y)$.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, page 226, proposition~1 et corollaire~1.1 pour $\Gamma^p\Phi_* \otimes \Lambda^q\Psi_*$\pisteresolue{136-pd-de-rham-shadows}]
Soit $k$ un anneau commutatif. Le $k$-module simplicial $\Phi_* : [n] \mapsto k^{n+1}$ des fonctions sur les sommets, $\theta^* f = f \circ \theta$, est homotope à~$0$. Pour $p \geq 1$ et $q \geq 0$, le $k$-module simplicial $C^{p,q}_* = \Gamma^p\Phi_* \otimes \Lambda^q\Psi_*$, où $\Psi_* = \Phi_*/k\,T$, est homotope à~$0$. Les complexes de faces alternées de $\Phi_*$ et de $C^{p,q}_*$, $p \geq 1$, sont donc contractiles, et acycliques en tout degré.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Une homotopie simpliciale de l'identité de $\Phi_*$ vers $0$ est une famille d'applications indexée par les $n$-simplexes de $\Delta[1]$, soit les $\alpha^n_i : [n] \to [1]$, $\alpha^n_i(x) = 0$ exactement pour $x < i$, $0 \leq i \leq n+1$. On prend pour composante en $\alpha^n_i$ la troncature $f \mapsto (x \mapsto f(x)$ si $x < i$, $0$ sinon$)$ : c'est l'identité pour $i = n+1$ et $0$ pour $i = 0$, et $\theta^* \circ \mathrm{tronc}_i = \mathrm{tronc}_{i'} \circ \theta^*$ dès que $\theta(x) < i \Leftrightarrow x < i'$, ce que demandent les relations aux faces et aux dégénérescences de l'étiquette 019L du Stacks Project. C'est, sur les fonctions et non sur les générateurs libres, l'homotopie contractante de l'étiquette 07L7, que Stacks écrit pour le module cosimplicial libre sur les sommets, dual de $\Phi_*$ ; la formule est reprise, pas l'énoncé. Sur $C^{p,q}_*$, les composantes sont $\Gamma^p(\mathrm{tronc}_i) \otimes \mathrm{id}$, naturelles par fonctorialité de $\Gamma$ comme à l'étiquette 07KQ (écrite pour $\Lambda^i$), et $\Gamma^p(0) = 0$ pour $p \geq 1$. Ici $\Gamma^p M \subseteq \Gamma(M)$ est engendré par les produits $x_1^{(n_1)} \cdots x_r^{(n_r)}$ avec $n_1 + \cdots + n_r = p$. La bibliothèque Stacks d'AxiomMath \cite{axiomstacks} transforme la famille en homotopie simpliciale, et mathlib celle-ci en homotopie de chaînes. Lean (\href{\leanblobmain/RingTheory/Folder136Prop1.lean}{\texttt{Folder136Prop1.\allowbreak{}lean}}) démontre la proposition~1 (\texttt{phi\_htpyRel}, \texttt{phiHomotopy}), la stabilité de $\Gamma^p$ (\texttt{dpGrade}, \texttt{map\_mem\_dpGrade}, \texttt{map\_zero\_of\_mem\_dpGrade}), l'homotopie de $C^{p,q}_*$ (\texttt{pdGrade\_htpyRel}, \texttt{pdGradeHomotopy}), les homotopies de chaînes (\texttt{phi\_chainHomotopy}, \texttt{pdGrade\_chainHomotopy}) et l'acyclicité (\texttt{phi\_exactAt}, \texttt{pdGrade\_exactAt}).\par}
{\small La démonstration n'est pas celle de la page, qui passe par Dold--Puppe : le complexe normalisé de $\Phi_*$ est $k \to k$ en degrés $1$ et $0$, de bord l'identité. Ne sont pas formalisés : le corollaire~1.1 pour un foncteur quelconque, les corollaires~1.2 à~1.4 ($\Psi_*$ est un $K(k,1)$, $\Lambda^i\Psi_*$ un $K(k,i)$, $\pi_\ell(A_* \otimes \Lambda^i\Psi_*) \simeq \pi_{\ell-i}(A_*)$), l'identification de $\Gamma^p$ au sous-module de poids~$p$ de la base des monômes du théorème précédent, l'inclusion de $C^{p,q}_*$ dans le module simplicial $[n] \mapsto \Gamma(\Phi_{[n]}) \otimes \Lambda^q\Psi_{[n]}$, et le passage à la cohomologie d'un ensemble simplicial $X$ à coefficients dans $C^{p,q}_*$, d'où $H^{p,q}_{\mathrm{DRpd}}(X, k) \simeq H^q(X, k)$.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 5 à 10 et 226 à 232, ombres de la cohomologie entière ; voir aussi Kageyama 2022\pisteresolue{136-pd-de-rham-shadows}]\nonverifie
Soit $C^{p,q} = \Gamma^p\Phi \otimes \Lambda^q\Psi$ la $k\{T\}$-algèbre simpliciale des formes à puissances divisées sur le simplexe $\sum X_i = T$. Pour tout ensemble simplicial $X$, la cohomologie de ses sections sur $X$ est $H^q(X, k)$ en tout degré complémentaire $p \geq 0$ ; graduée par le degré total, $H^{\bullet,q}$ est la troncature $\tau_{\geq q}(H^q(X, k) \otimes_k k\{T\})$. La cohomologie entière n'est retrouvée que sous la forme de ces ombres.
\end{theoreme*}
\end{encadre}
{\small La page~8 affirme sans démonstration l'exactitude de chaque ligne ; la lecture la démontre à partir du complexe de Koszul à puissances divisées, et les pages 226 à 232 refont le calcul. Kageyama construit la même algèbre sans en calculer la cohomologie. L'exactitude de chaque ligne est démontrée ci-dessus, simplexe par simplexe, ce qui donne l'énoncé pour $X = \Delta[m]$. L'acyclicité des $C^{p,q}_*$ pour $p \geq 1$ (proposition~1 de la page~226, $\Phi_* \simeq 0$) est démontrée ci-dessus. Le passage à un ensemble simplicial quelconque ne l'est pas : il demande encore l'identification de $\Gamma^p\Phi_* \otimes \Lambda^q\Psi_*$ au modèle en coordonnées et la cohomologie d'un ensemble simplicial à coefficients dans un module simplicial, que Mathlib n'a pas. On se reportera aux notes de Grothendieck (\lot{136}{1}{5}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 10 à 14 et 17, hyperrecouvrements indexés par une catégorie quelconque\pisteresolue{151-hypercovering-any-index-category}]\nonverifie
Un hyperrecouvrement d'un topos $X$ indexé par une petite catégorie quelconque $A$, et non par un objet simplicial, est caractérisé par un seul axiome : la flèche de comparaison $\varphi_!(\varprojlim_I F_i) \to \varprojlim_I \varphi_!(F_i)$ est un épimorphisme pour tout diagramme fini de $\hat A$. La version où elle est un isomorphisme équivaut à l'exactitude à gauche de $\varphi_!$, c'est-à-dire à un morphisme de topos $X \to \hat A$.
\end{theoreme*}
\end{encadre}
{\small Les quatre axiomes des pages 10 à 13 se ramènent à celui-ci par $F = \varinjlim_{A/F} \alpha$ (pages 13, 14 et 17). Mathlib a les préfaisceaux et les extensions de Kan, mais pas les hyperrecouvrements d'un topos. On se reportera aux notes de Grothendieck (\lot{151}{1}{10}).\par}

\begin{encadre}
\begin{definition*}[Pages 59, 60 et 74, forme corrigée par l'édition, tubes mixtes\piste{151-mixed-tubes}]
Pour $i \leq j \leq k$, le tube mixte $V^j_{i,k}$ s'obtient en retirant du tube de $X_i$ dans $X_k$ la réunion $R_{i,k} \cup S_{j,k}$ de deux parties complémentaires du bord de $X_k$. Ces tubes interpolent de façon monotone entre le tube épointé $V^*_{i,k}$, pour $j = i$, et le tube plein $V_{i,k}$, pour $j = k$.
\end{definition*}
\end{encadre}
{\small La page écrit $R_{j,k} \cup S_{j,k}$, qui est le bord de $X_k$ pour tout $j$ : la famille serait constante, et l'indice $i$ est de l'édition. La page~74 commence une généralisation indexée par des cribles et s'interrompt. Mathlib n'a pas les espaces stratifiés ni leurs tubes. On se reportera aux notes de Grothendieck (\lot{151}{3}{59}).\par}

\begin{encadre}
\begin{exemple*}[Grothendieck, pages 38 à 42, $\Pi_1$ trop grossier pour la sphère\piste{151-pi1-too-coarse-for-the-sphere}]\nonverifie
Sur $\mathbf P^1_{\mathbf C} \simeq S^2$, stratifié par un point, un plan et un cercle, la somme amalgamée du diagramme des tubes au niveau du groupoïde fondamental est homotopiquement triviale, alors que la sphère ne l'est pas. En montant d'un niveau, aux gerbes, on retrouve $H^2(S^2, A) \simeq A$.
\end{exemple*}
\end{encadre}
{\small Mathlib n'a pas la théorie de l'homotopie des espaces stratifiés ni les gerbes. On se reportera aux notes de Grothendieck (\lot{151}{2}{38}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 62 à 68, recollement par les paires de couverture\piste{151-tube-gluing-covering-pairs}]
Un espace stratifié est la limite inductive d'un diagramme indexé par les seules paires $(i, j)$ de l'ensemble ordonné des strates où $j$ couvre $i$, avec trois flèches par paire, $X_i^* \to V_{i,j} \leftarrow V^*_{i,j} \to X_j^*$ ; aucune comparaison entre strates non adjacentes n'est nécessaire.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 62 et 63) : ils établissent, sous trois hypothèses, que ces trois inclusions sont les seules entre les pièces élémentaires ; à la page~62, l'égalité $j = j'$ repose en outre sur une supposition que la page dit \q{bien vraisemblable}, le germe d'un $X_j$ le long de $X_i^*$ déterminerait déjà $j$ (lecture de la révision du 28 novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur). Le théorème de recollement de la page~68 est sans démonstration, et le mot qui y nomme l'opération est lu \q{lim}, une flèche dessous (passe machine du 12 novembre 2026 sur le fac-similé, non vérifiée par un lecteur). Mathlib n'a pas les espaces stratifiés. On se reportera aux notes de Grothendieck (\lot{151}{4}{62}).\par}

\begin{encadre}
\begin{contrexemple}[Pages 62 à 68, le recollement en profondeur deux]\verifie[\leanblobmain]{Topology/Folder151}
Soit $X = \mathbf R^2 \supset X_1 = \mathbf R \times \{0\} \supset X_0 = \{0\}$, et des tubes $\overline V_{0,1} \subset X_1$, $\overline V_{1,2} \subset \mathbf R^2$ quelconques contenant leurs âmes. Les hypothèses de recensement des pages~62 et~63 sont satisfaites ; la limite inductive, dans les espaces topologiques, du diagramme des paires de couverture $0 \lessdot 1 \lessdot 2$ est $\mathbf R^2$ muni de la topologie finale des sept pièces, strictement plus fine que celle de $\mathbf R^2$ : le plan privé de l'axe vertical épointé y est ouvert, et ne l'est pas dans $\mathbf R^2$.
\end{contrexemple}
\end{encadre}
{\small \emph{Démonstration.} Les sept pièces et les six flèches du diagramme sont des inclusions, et une famille compatible d'applications continues sur les pièces se recolle en une unique application continue sur $\mathbf R^2$ muni de la topologie finale (\texttt{exists\_unique\_desc}) : c'est la limite inductive. Le point $0$ ne voit que l'axe horizontal ; son voisinage dans $\mathbf R^2$ est le tube de la paire non adjacente $0 < 2$, qui n'entre pas dans le diagramme (\texttt{colimTop\_ne}). Lue comme limite inductive homotopique, l'affirmation échoue aussi : la caractéristique d'Euler du diagramme est $14 - 17 + 2 = -1$, et non $1$ ; ce calcul est fait à la main, non en Lean. Reste la lecture \q{au topos}, que le mot barré juste avant suggère, et que le fac-similé doit trancher. Un énoncé juste doit faire intervenir les comparaisons entre strates non adjacentes, comme la catégorie des chemins de sortie, ou se borner à la profondeur un.\par}

\begin{encadre}
\begin{theoreme*}[Pages 62 à 68, le recollement en profondeur un]\verifie[\leanblobmain]{Topology/Folder151}
Soit $X$ un espace topologique, $X_0 \subset X$ une strate fermée et $\overline V \subset X$ un tube de $X_0$ qui en est un voisinage. Alors $X$, muni des inclusions des quatre pièces $X_0^* = X_0$, $V_{0,1} = \overline V$, $V^*_{0,1} = \overline V \smallsetminus X_0$ et $X_1^* = X \smallsetminus X_0$, est la limite inductive dans les espaces topologiques du diagramme $X_0^* \to V_{0,1} \leftarrow V^*_{0,1} \to X_1^*$ ; la topologie finale des quatre pièces est celle de $X$.
\end{theoreme*}
\end{encadre}
{\small \emph{Démonstration.} Une famille compatible d'applications continues sur les pièces se recolle en une application $g$ égale à $f_0$ sur $X_0$ et à $f_3$ hors de $X_0$ ; la compatibilité le long des trois flèches montre que $g$ coïncide avec $f_i$ sur chaque pièce. Comme $\overline V$ est voisinage de chaque point de $X_0$ et $X \smallsetminus X_0$ est ouvert, ces deux pièces recouvrent $X$ par des voisinages, et la continuité de $g$ sur chacune entraîne sa continuité (\texttt{exists\_unique\_desc}). De même, un ouvert $U$ de la topologie finale s'écrit $(W' \smallsetminus X_0) \cup (W \cap \operatorname{int}\overline V)$, avec $W$, $W'$ ouverts de $X$ (\texttt{colimTop\_eq}). Le cas de plusieurs strates sans chaîne de longueur deux n'est pas formalisé.\par}

\part{Topologie modérée et espaces stratifiés}
\section[Cote 121 : la décomposition cellulaire admissible la plus grossière]{Cote 121 : la décomposition cellulaire admissible la plus grossière\protect\verifie{Topology/Folder121}}\label{sec:121}

\rubrique{Le feuillet} La cote 121, \emph{Topologie modérée}, cherche dans sa première mouture une notion de partie \q{modérée} d'un espace topologique $X$. Les pages~3 à~5 posent une algèbre de Boole $\mathcal F$ de parties de $X$ et les conditions c~bis) ($A \in \mathcal F \Rightarrow \overline A \in \mathcal F$), d) (tout $A \in \mathcal F$ contient un ouvert dense de son adhérence) et e) (toute suite décroissante de fermés de $\mathcal F$, chacun rare dans le précédent, est stationnaire à $\varnothing$) (\lot{121}{1}{4}, \lot{121}{1}{5}). La page~8 montre que la frontière d'un membre est rare (\lot{121}{1}{8}). La page~10 appelle décomposition cellulaire une partition finie de $X$ telle que (1) l'adhérence de chaque cellule soit une réunion de cellules et (2) deux cellules distinctes aient des adhérences distinctes ; elle est $\mathcal F$-admissible si ses cellules sont dans $\mathcal F$ (\lot{121}{1}{10}). La page~14 énonce la proposition suivante et en démontre l'existence par récurrence, en retirant la réunion des frontières et en s'arrêtant par e) (\lot{121}{1}{14}).

\rubrique{Conventions} Comme dans la lecture, on prend dans d) l'intérieur relatif à l'adhérence.

\rubrique{Énoncés} \emph{L'idée.} On retire la réunion des frontières des éléments de $\mathcal L$, fermé rare d'après la page~8 ; le reste se découpe en cellules ouvertes, et l'on recommence sur la partie retirée, la condition e) arrêtant la récurrence. La décomposition est la plus grossière parce qu'une cellule d'une décomposition concurrente qui rencontre la frontière d'un $Y \in \mathcal L$ y est contenue.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 14\piste{121-coarsest-cell-decomposition}]
Soit $\mathcal F$ une algèbre de Boole de parties d'un espace topologique, stable par adhérence, dont chaque membre contient un ouvert dense de son adhérence, et dans laquelle toute suite décroissante de membres fermés, chacun rare dans le précédent, aboutit à $\varnothing$. Toute sous-famille finie $\mathcal L \subset \mathcal F$ admet une décomposition cellulaire $\mathcal F$-admissible dont chaque élément de $\mathcal L$ est réunion de cellules, et parmi ces décompositions une plus grossière que toutes les autres.
\end{theoreme}
\end{encadre}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[densely dotted] (-1.5,-1.4) rectangle (3,1.4);
\draw[line width=1pt, fill=blue!15] (0,0) circle (0.9);
\draw[line width=1pt] (0.9,0) -- (2.3,0);
\fill (0.9,0) circle (1.2pt) node[above right] {$a$};
\fill (2.3,0) circle (1.2pt) node[above] {$b$};
\node at (0,0) {$Y$};
\node at (-1.15,1.1) {$X$};
\begin{scope}[shift={(6.3,0)}]
\draw[densely dotted, fill=black!6] (-1.5,-1.4) rectangle (3,1.4);
\draw[line width=1.2pt, red!65!black, fill=blue!15] (0,0) circle (0.9);
\draw[line width=1.2pt, green!45!black] (0.9,0) -- (2.3,0);
\fill[green!45!black] (2.3,0) circle (1.6pt);
\fill (0.9,0) circle (2pt);
\node at (0,0) {$U_1$};
\node at (-1.1,1.05) {$U_2$};
\node[red!65!black] at (-0.35,1.1) {$V_1$};
\node[green!45!black] at (1.75,0.3) {$V_2$};
\node at (1.1,-0.28) {$a$};
\end{scope}
\end{tikzpicture}
\end{center}
{\small Un exemple dans un rectangle $X$, pour la seule partie $Y$, formée d'un disque fermé et d'un segment $[a, b]$, et pour l'algèbre $\mathcal F$ des parties semi-algébriques. La frontière de $Y$ est la réunion du cercle et du segment ; le reste donne les cellules $U_1$ et $U_2$. Sur cette frontière, on recommence : le cercle privé de $a$ est $V_1$, le segment privé de $a$ est $V_2$, et il reste $\{a\}$. La décomposition la plus grossière a donc cinq cellules. Le bout $b$ n'en est pas une : rien n'oblige à le séparer de $V_2$.\par}
\medskip

\noindent L'énoncé tient : voir \texttt{page14}, avec le lemme de la page~8 (\texttt{Tame.\allowbreak{}rare\_bd}), dans \href{\leanblob/Topology/Folder121.lean}{\texttt{Folder121.\allowbreak{}lean}}. La récurrence porte sur un fermé $Z \in \mathcal F$ quelconque à la place de $X$ (\texttt{exists\_coarsest}), la frontière d'un membre étant prise relativement à $Z$. La page affirme sans argument que la décomposition obtenue est la plus grossière ; l'argument de l'édition (\texttt{subset\_bd}) est qu'une cellule d'une décomposition dont $Y$ est réunion de cellules, si elle rencontre la frontière de $Y$, y est contenue, de sorte que toute décomposition admissible convenable se restreint à la partie retirée et raffine les cellules ouvertes.

La page~9 ajoute la condition f) : pour $B, C$ fermés de $\mathcal F$, les composantes connexes du localement fermé $B \setminus C$ sont en nombre fini et appartiennent à $\mathcal F$ (\lot{121}{1}{9}). La remarque de la page~16 en tire la version à cellules connexes (\lot{121}{1}{16}).

\noindent\emph{L'idée.} La récurrence est la même, chaque cellule ouverte étant remplacée par ses composantes connexes, en nombre fini et dans $\mathcal F$ grâce à f). Une cellule connexe d'une décomposition concurrente contenue dans une cellule ouverte tombe dans une seule de ses composantes, de sorte que la minimalité se conserve.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 16\piste{121-coarsest-cell-decomposition}]
Si $\mathcal F$ satisfait de plus f), toute sous-famille finie $\mathcal L \subset \mathcal F$ admet une décomposition cellulaire $\mathcal F$-admissible à cellules connexes dont chaque élément de $\mathcal L$ est réunion de cellules, et parmi ces décompositions à cellules connexes une plus grossière que toutes les autres.
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient : voir \texttt{page16} et \texttt{exists\_\allowbreak{}coarsest\_conn}. La récurrence est celle de la page~14, les cellules ouvertes $U_i$ étant remplacées par leurs composantes connexes, comme le dit la page. Une cellule $U_i$ s'écrit $\overline{U_i} \setminus X'$, de sorte que f) s'applique à elle. Une composante $V$ de $U_i$ vérifie $\overline V \cap U_i \subset V$, car $\overline V \cap U_i$ est connexe ; avec le fait que l'adhérence d'une $U_i$ ne rencontre aucune autre $U_j$, cela donne la condition de frontière et la distinction des adhérences. Pour \q{la plus grossière}, une cellule connexe d'une décomposition concurrente contenue dans $U_i$ est contenue dans une composante de $U_i$ ; chaque composante est donc réunion de cellules de la décomposition concurrente, qui se restreint alors à $X'$ en une décomposition convenable pour la famille $\{Y \cap X'\} \cup \{\overline V \cap X'\}$.

\rubrique{Non démontré ici} Les corollaires de la page~15 et les décompositions régulières de la page~17.
\section[Cote 120 : sommes amalgamées, écraser une partie modérée sur un corps]{Cote 120 : sommes amalgamées, écraser une partie modérée sur un corps\protect\verifie{Topology/Folder120}}\label{sec:120}

\rubrique{Le feuillet} La cote 120, \emph{Topologie modérée}, vingt-quatre pages que l'inventaire date \q{à partir de 1973 --- à partir de 1978}, cherche des axiomes pour les parties \q{modérées} des puissances d'un ensemble $R$. La page~2 pose les axiomes (M1) à (M4) sur des familles $\mathcal M_n$ de parties de $R^n$, que la page~4 transcrit pour des ensembles d'indices finis quelconques ; la page~5 appelle modérée une application dont le graphe est une partie modérée. L'axiome (M6) de la page~12 demande que toute partie modérée $Y$ d'un espace modéré $X$ soit une fibre $\bigcap_\alpha f_\alpha^{-1}(e_\alpha)$ d'un nombre fini de fonctions modérées, les $e_\alpha$ étant des points modérés, \q{de plus, on peut supposer} que les $f_\alpha$ séparent les points de $X \smallsetminus Y$ : c'est dire que le quotient $X/Y$, où $Y$ est écrasé en un point, existe au sens strict. La section~(VI) suppose $R$ un corps et ajoute l'axiome (M11) : $0$ et $1$ sont des points modérés, $x - y$ et $xy$ sont des fonctions modérées sur toute partie modérée de $R^2$, et les inverses d'une partie modérée de $R^*$ sont contenus dans une partie modérée (\lot{120}{1}{20}). Les pages~22 et~23 en tirent que la seconde moitié de (M6) découle de la première : la page~22 se ramène à $e_\alpha = 0$ par translation et introduit les produits $f_\alpha g_\beta$, la page~23 vérifie la séparation et énonce la proposition \q{Si on a M1 : M7 et M11 \ldots}, dont la \q{Dém :} reste vide (\lot{120}{2}{22}). Le manuscrit écrit \q{$e_\alpha \in R$} et \q{sépare les pts de $X$} ; la lecture corrige en $e_\alpha \in R_0$ et en $X \smallsetminus Y$.

\rubrique{Conventions} Pour un ensemble fini $I$, $\mathcal M_I$ est un ensemble de parties de $R^I$ ; pour $u : I \to J$, $u^* : R^J \to R^I$ est $x \mapsto x \circ u$. Les axiomes, sous la forme (M$'$1) à (M$'$4) de la page~4, sont : (M$'$1) $u^*(A) \in \mathcal M_I$ pour $A \in \mathcal M_J$ ; (M$'$2) $(u^*)^{-1}(B) \in \mathcal M_J$ pour $u$ surjective et $B \in \mathcal M_I$ ; (M$'$3) $(u^*)^{-1}(B) \cap A \in \mathcal M_J$ ; (M$'$4) $A \times B \in \mathcal M_{I \sqcup J}$ pour $A \in \mathcal M_I$, $B \in \mathcal M_J$. Le graphe d'une famille $F : R^I \to R^K$ au-dessus de $X \subset R^I$ est $\Gamma_F = \{(x, F(x)) \mid x \in X\} \subset R^{I \sqcup K}$. Une fonction $f : X \to R$ est modérée si son graphe est dans $\mathcal M_{I \sqcup \{\ast\}}$, et $R_0$ est l'ensemble des $c \in R$ tels que $\{c\} \in \mathcal M_{\{\ast\}}$. Un espace modéré est ici une partie modérée $X \in \mathcal M_I$, et des fonctions modérées $g_\beta$ le plongent si $x \mapsto (g_\beta(x))_\beta$ est injective sur $X$.

\rubrique{Énoncés}
\begin{lemme}[pages 5 et 20]\label{lem:120-anneau}
Soient $X \in \mathcal M_I$ et $f$, $g$ des fonctions modérées sur $X$.
\begin{enumerate}
\item Le graphe de $(f, g) : X \to R^2$ est modéré, ainsi que son image.
\item Si $F : R^I \to R^K$ a un graphe modéré au-dessus de $X$ et si $h$ est une fonction modérée sur $F(X)$, alors $h \circ F$ est modérée sur $X$.
\item Si $R$ est un anneau commutatif vérifiant (M11)~b), $f - g$ et $fg$ sont modérées. Les constantes $c \in R_0$ et les coordonnées $x \mapsto x_i$ sont modérées sur $X$.
\end{enumerate}
Seuls servent (M$'$1), (M$'$2), (M$'$4) et (M11)~b).
\end{lemme}

\begin{proof}
1. Soit $w : (I \sqcup \{\ast\}) \sqcup (I \sqcup \{\ast\}) \to I \sqcup \{0, 1\}$ l'application qui envoie les deux copies de $I$ sur $I$, la première étoile sur $0$ et la seconde sur $1$ ; elle est surjective. Un $y \in R^{I \sqcup \{0,1\}}$ a son image $w^*(y)$ dans $\Gamma_f \times \Gamma_g$ si et seulement si $y|_I \in X$, $y_0 = f(y|_I)$ et $y_1 = g(y|_I)$ : la préimage de $\Gamma_f \times \Gamma_g$, modérée par (M$'$4) puis (M$'$2), est le graphe de $(f, g)$. Plus généralement, l'image $F(X)$ d'une famille de graphe modéré est la projection de ce graphe sur $R^K$, modérée par (M$'$1).

2. On forme $\Gamma_F \times \Gamma_h \subset R^{(I \sqcup K) \sqcup (K \sqcup \{\ast\})}$, modéré par (M$'$4), et on le tire en arrière par la surjection $(I \sqcup K) \sqcup (K \sqcup \{\ast\}) \to (I \sqcup K) \sqcup \{\ast\}$ qui identifie les deux copies de $K$ : on obtient, par (M$'$2), l'ensemble des $(x, F(x), h(F(x)))$, $x \in X$. Sa projection sur $R^{I \sqcup \{\ast\}}$, modérée par (M$'$1), est le graphe de $h \circ F$.

3. On applique le point~2 à $F = (f, g)$, dont l'image est modérée par le point~1, et à $h$ égale à $(z_0, z_1) \mapsto z_0 - z_1$ ou $z_0 z_1$, modérée sur cette image par (M11)~b). Le graphe de la constante $c$ est $X \times \{c\}$, modéré par (M$'$4) ; celui de la coordonnée $x_i$ est l'image de $X$ par $u^*$, où $u : I \sqcup \{\ast\} \to I$ est l'identité sur $I$ et envoie $\ast$ sur $i$, modérée par (M$'$1).
\end{proof}

\begin{lemme}[pages 22 et 23, l'argument]\label{lem:120-separation}
Soient $R$ un anneau sans diviseur de zéro, $X$ un ensemble, $(f_\alpha)_{\alpha \in A}$ et $(g_\beta)_{\beta \in B}$ des familles quelconques de fonctions $X \to R$. La famille formée des $f_\alpha$ et des $f_\alpha g_\beta$ a pour lieu des zéros communs celui des $f_\alpha$. Si $x$ n'est pas un zéro commun des $f_\alpha$ et si un $g_\beta$ sépare $x$ et $y$, cette famille sépare $x$ et $y$.
\end{lemme}

\begin{proof}
Un zéro commun des $f_\alpha$ annule les $f_\alpha g_\beta$. Pour la séparation, si un $f_\alpha$ sépare $x$ et $y$, c'est fini. Sinon $f_\alpha(x) = f_\alpha(y)$ pour tout $\alpha$ ; on choisit $\alpha$ avec $\lambda = f_\alpha(x) \neq 0$ et $\beta$ avec $g_\beta(x) \neq g_\beta(y)$. Alors $f_\alpha g_\beta(x) - f_\alpha g_\beta(y) = \lambda\,(g_\beta(x) - g_\beta(y))$ n'est pas nul, puisque $R$ n'a pas de diviseur de zéro.
\end{proof}

\noindent\emph{L'idée.} La translation par $e_\alpha$ fait de $Y$ le lieu des zéros communs des $f_\alpha - e_\alpha$. Pour séparer deux points hors de $Y$, on multiplie les fonctions $g_\beta$ du plongement par un $f_\alpha - e_\alpha$ qui ne s'y annule pas : sur un corps, ce facteur non nul ne détruit pas la différence des valeurs, et les produits s'annulent encore sur $Y$.

\begin{encadre}
\begin{theoreme}[Pages 22 et 23, écrasement sur un corps, forme corrigée par l'édition\piste{120-collapse-separation-over-a-field}]\label{thm:120-ecrasement}
Supposons (M$'$1) à (M$'$4) et (M11), $R$ étant un corps. Soient $X \in \mathcal M_I$, des fonctions modérées $f_\alpha$ sur $X$ en nombre fini, des $e_\alpha \in R_0$, $Y = \bigcap_\alpha f_\alpha^{-1}(e_\alpha)$, et des fonctions modérées $g_\beta$ qui plongent $X$. Les fonctions $f_\alpha - e_\alpha$ et $(f_\alpha - e_\alpha)\,g_\beta$ sont modérées, ont $Y$ pour lieu des zéros communs, et séparent les points de $X \smallsetminus Y$. En particulier $Y$ est le lieu des zéros communs d'une famille finie de fonctions modérées qui sépare les points de $X \smallsetminus Y$ : la seconde moitié de (M6) découle de la première, et $X/Y$ est un espace modéré au sens strict.
\end{theoreme}
\end{encadre}

\begin{center}
\begin{tikzpicture}[x=1.5cm,y=1.1cm]
\draw[fill=black!5] (0,-1) rectangle (1.6,1);
\draw[line width=2pt, blue!65!black] (0,-1) -- (0,1);
\foreach \y in {-0.5,0,0.5} \draw[black!55] (0,\y) -- (1.6,\y);
\node[left, blue!65!black] at (0,0) {$Y$};
\node at (0.8,-1.4) {$X$};
\draw[-{Stealth}] (2.1,0) -- node[above] {\small $(x, y) \mapsto (x, xy)$} (4.3,0);
\begin{scope}[shift={(4.9,0)}]
\draw[fill=black!5] (0,0) -- (1.6,-1) -- (1.6,1) -- cycle;
\foreach \y in {-0.5,0,0.5} \draw[black!55] (0,0) -- (1.6,\y);
\fill[blue!65!black] (0,0) circle (2.4pt);
\node at (0.8,-1.4) {$X/Y$};
\end{scope}
\end{tikzpicture}
\end{center}
{\small L'exemple le plus simple, sur $\mathbf R$ : $X = [0, 1] \times [-1, 1]$ et $Y$ le côté $x = 0$, défini par la seule fonction $f = x$. La fonction $y$ sépare les points d'une même verticale, mais ne s'annule pas sur $Y$ ; le produit $xy$ fait les deux. L'image est un triangle, où $Y$ est devenu un sommet.\par}
\medskip

\begin{proof}
Par le lemme~\ref{lem:120-anneau}, la constante $e_\alpha$ est modérée parce que $e_\alpha \in R_0$, donc $f_\alpha - e_\alpha$ aussi, et les produits $(f_\alpha - e_\alpha)\,g_\beta$ le sont. Les zéros communs des $f_\alpha - e_\alpha$ forment $Y$. Pour $x \neq y$ dans $X \smallsetminus Y$, un $f_\alpha - e_\alpha$ ne s'annule pas en $x$, et comme les $g_\beta$ plongent $X$, l'un d'eux sépare $x$ et $y$ : le lemme~\ref{lem:120-separation} conclut. Pour l'énoncé d'existence, les coordonnées, modérées par le lemme~\ref{lem:120-anneau}, plongent $X$, et la famille est indexée par $A \sqcup (A \times I)$, qui est fini.
\end{proof}

\begin{remarque}
L'énoncé tient tel que la lecture le donne, et plus généralement. Ni (M$'$3), ni (M5) à (M7), ni les parties a) et c) de (M11), ni la finitude des familles ne servent ; de (M11), seule sert la partie b), sur un anneau commutatif sans diviseur de zéro. L'hypothèse d'intégrité ne peut être omise : sur $\mathbf Z/4\mathbf Z$, avec $f = 2$ et $g = \mathrm{id}$, la famille $2,\ 2x$ ne sépare pas $0$ et $2$, bien que $f(0) \neq 0$ et $g(0) \neq g(2)$. Les deux corrections de la lecture sont nécessaires. Sans $e_\alpha \in R_0$, la constante $e_\alpha$ n'est pas modérée et la translation n'est pas permise. Et une famille qui s'annule sur $Y$ ne sépare aucun couple de points de $Y$ : \q{sépare les points de $X$} ne peut s'entendre que de $X \smallsetminus Y$.
\end{remarque}

\noindent\emph{Sommes amalgamées (pages 8 à 13).} On ajoute (M5$'$), $\emptyset \in \mathcal M_I$ et la stabilité par réunion de deux parties (page~9) ; (M6), toute partie modérée $Z$ d'un $X \in \mathcal M_I$ est la fibre $F^{-1}(e)$, $e \in R_0^A$, d'une famille modérée finie $F$ injective hors de $Z$ ; (M7), une fonction modérée sur $Z$ se prolonge en une fonction modérée sur $X$ (page~12). Un espace est un $X \in \mathcal M_I$, une application modérée une famille à graphe modéré.

\noindent\emph{L'idée.} Recoller $X_1$ et $X_2$ le long de $Z$ revient à les plonger dans un même $R^N$ de façon que leurs images ne se rencontrent qu'en l'image commune de $Z$ ; la réunion des deux images, modérée par (M5$'$), est alors la somme amalgamée, et c'est le critère de la page~10, dans les deux sens. Les axiomes (M6) et (M7), qui écrivent $Z$ comme fibre de fonctions modérées et prolongent à $X$ les fonctions modérées sur $Z$, servent à construire de tels plongements.

\begin{encadre}
\begin{theoreme}[D'après les pages 10 à 13, conclusion restituée par la lecture\piste{120-axiomatic-pushouts-along-embeddings}]
Supposons $R$ non vide et (M5$'$). Soient $i_1 : Z \hookrightarrow X_1$ et $i_2 : Z \hookrightarrow X_2$ deux plongements modérés.
\begin{enumerate}
\item (Critère de la page~10, suffisance.) Si des familles modérées $J_1 : X_1 \to R^N$, $J_2 : X_2 \to R^N$ sont injectives, vérifient $J_1 i_1 = J_2 i_2$ sur $Z$ et $J_1(x_1) \neq J_2(x_2)$ hors de $i_1(Z)$ et de $i_2(Z)$, alors $J_1(X_1) \cup J_2(X_2)$ est modérée, c'est la somme amalgamée ensembliste ($J_1 x_1 = J_2 x_2$ si et seulement si $x_1 = i_1 z$ et $x_2 = i_2 z$), et toute paire d'applications modérées $f_1$, $f_2$ compatibles sur $Z$ se factorise par une application modérée.
\item (Proposition de la page~12.) Sous (M6) et (M7), de telles familles existent : la somme amalgamée existe et l'oubli la respecte.
\item (Critère de la page~10, nécessité.) Inversement, si une partie modérée $P \subset R^N$ et des familles modérées $q_1 : X_1 \to P$, $q_2 : X_2 \to P$ forment une somme amalgamée dans les ensembles ($q_1 i_1 = q_2 i_2$ sur $Z$, $P = q_1(X_1) \cup q_2(X_2)$, et toute paire d'applications vers un ensemble non vide compatibles sur $Z$ se factorise par $P$), les coordonnées de $q_1$ et $q_2$ sont des fonctions modérées vérifiant a), b), c). Les conditions a), b), c) équivalent donc à l'existence d'une somme amalgamée modérée que l'oubli respecte.
\end{enumerate}
\end{theoreme}
\end{encadre}

\noindent L'énoncé tient (\href{\leanblob/Topology/Folder120.lean}{\texttt{pushout\_of\_criterion}}, \href{\leanblob/Topology/Folder120.lean}{\texttt{pushout\_exists}}), y compris la conclusion restituée à la page~13 : les deux images se rencontrent exactement le long de $Z$. La nécessité tient aussi (\href{\leanblob/Topology/Folder120.lean}{\texttt{criterion\_of\_pushout}}, \href{\leanblob/Topology/Folder120.lean}{\texttt{criterion\_iff}}) : le plongement $F$ de la lecture est l'inclusion $P \subset R^N$, et $f = q_1$, $g = q_2$. Pour b), on factorise par $P$ le couple à valeurs dans les propositions $u_1(y) = (y = x)$, $u_2(y) = (\exists z \in Z,\ y = i_2 z \text{ et } i_1 z = x)$, compatible sur $Z$ parce que $i_2$ est injectif : $q_1 x = q_1 x'$ force $x' = x$. Pour c), le couple $u_1 = \mathrm{vrai}$, $u_2(y) = (y \in i_2(Z))$ montre que $q_1 x_1 = q_2 x_2$ force $x_2 \in i_2(Z)$, ce qui est plus fort que c). Ni (M5$'$), ni (M6), ni (M7), ni le caractère modéré de $P$ ne servent à cette direction ; l'injectivité de $i_1$ et $i_2$ y sert.

\[
\begin{tikzcd}[column sep=large]
Z \arrow[r, hook, "i_2"] \arrow[d, hook, "i_1"'] & X_2 \arrow[d, "J_2"] \arrow[ddr, bend left=25, "f_2"] & \\
X_1 \arrow[r, "J_1"'] \arrow[drr, bend right=20, "f_1"'] & J_1(X_1) \cup J_2(X_2) \subset R^N \arrow[dr, dashed] & \\
& & R^L
\end{tikzcd}
\]
C'est le point~1 : si $f_1 i_1 = f_2 i_2$, il existe une application modérée, en tirets, dont les composés avec $J_1$ et $J_2$ sont $f_1$ et $f_2$ ; elle est unique, les deux images recouvrant la réunion.

\begin{remarque}
La propriété universelle demande $R$ non vide, puisqu'il faut une application vers $R^L$ ; ce sont les cas triviaux que la page~4 exclut. (M5$'$) ne sert qu'à la réunion $J_1(X_1) \cup J_2(X_2)$ et au graphe de l'application induite. (M6) sert avec sa seconde moitié, l'injectivité hors de $Z$, que la lecture ne déduit de la première que sur un corps.
\end{remarque}

\rubrique{Non démontré ici} La catégorie $\Sigma$ des espaces modérés et ses limites finies (pages~5 à~7), le NB de la page~10 pour les diagrammes finis, les ind-espaces et la topologie des pages~14 à~19, et le programme de trivialité de la page~24.
\section[Cote 150 : voisinages coniques, un contre-exemple sur {[0, 1]}]{Cote 150 : voisinages coniques, un contre-exemple sur $[0, 1]$\protect\verifie{Topology/Folder150}}\label{sec:150}

\rubrique{Le feuillet} La cote 150, \emph{Espaces stratifiés et voisinages côniques (ou : déploiement des espaces stratifiés)}, quatre-vingt-dix-huit pages de décembre 1981 et janvier 1982, cherche à déplier un espace stratifié : remplacer chaque strate par une version rognée, sans jointure, et garder la trace de la façon dont les morceaux se recollaient. Les pages~11 à~19 en posent le vocabulaire. Un \emph{voisinage conique} d'un fermé $Y$ dans un espace $X$ est un voisinage $T$ de $Y$ muni d'une action $(\lambda, t) \mapsto \lambda t$ du monoïde multiplicatif $\mathbf I = [0, 1]$, qui fixe $Y$ et écrase $T$ sur $Y$ pour $\lambda = 0$. Son bord $\dot T$ est la base du cône, et $f : \dot T \to Y$, $t \mapsto 0 \cdot t$, envoie chaque point du bord sur la pointe de son segment. Ôter l'intérieur de $T$ laisse un espace à bord $X^\sharp = X \smallsetminus \mathring T$, que la page note $X^{*}$, dont le bord est $\dot T$.

La page~19 énonce une proposition de reconstruction (\lot{150}{1}{19}). Les systèmes $(X, Y, (X_i)_{i \in I}, T)$, où les $X_i$ sont des fermés et $T$ un voisinage conique de $Y$ compatible avec eux, seraient équivalents, en ne gardant pour morphismes que les isomorphismes, aux systèmes $(X^\sharp, \dot X, (X_i^\sharp), Y, f : \dot X \to Y)$, où $\dot X = \dot T$ et $X_i^\sharp = X_i \cap X^\sharp$. Dans l'autre sens, on recolle à $X^\sharp$, le long de $\dot X$, le cylindre de l'application $f$. Intuitivement, couper le voisinage conique ne perd rien, puisque le cône se reconstruit à partir de sa base et de la projection sur la pointe.

\rubrique{Conventions} Une partie $T' \subset T$ est \emph{conique} quand elle est formée des segments issus de sa trace sur le bord et de sa trace sur $Y$ : $T' = \mathbf I \cdot (T' \cap \dot T) \cup (T' \cap Y)$. C'est la remarque de la page~15 (\lot{150}{1}{15}) ; elle contient la stabilité par l'action. Le voisinage $T$ est \emph{compatible} avec un fermé $X'$ si $X' \cap T$ est conique. Un \emph{collier} de $\dot T$ dans $X^\sharp$ est un voisinage $E$ de $\dot T$ identifié à $\dot T \times [0, 1]$, et $X'$ lui est compatible si $X' \cap E$ s'écrit $X'_0 \times [0, 1]$. La partie conique $T'$ est \emph{stricte} si sa trace sur $Y$ se réduit aux pointes de ses segments, $T' \cap Y = 0 \cdot (T' \cap \dot T)$ : c'est la condition que la page~16 ajoute au bas du feuillet et entoure (\lot{150}{1}{16}).

\rubrique{Énoncés}

\noindent\emph{Pourquoi la proposition demande une condition.} Les données de droite ne voient de $X_i$ que sa partie hors de l'intérieur de $T$. Dans $T$, la compatibilité reconstruit les segments à partir de leur base $X_i \cap \dot T$, mais elle laisse libre un morceau de $Y$ que $X_i$ peut contenir sans qu'aucun segment n'y aboutisse. Ce morceau est invisible à droite. L'exemple le plus petit est sur un segment.

\noindent\emph{L'exemple.} On prend $X = [0, 1]$, $Y = \{0\}$ et $T = [0, \frac12]$, avec l'action $(\lambda, t) \mapsto \lambda t$. Le bord est $\dot T = \{\frac12\}$, l'application $f$ envoie $\frac12$ sur $0$, et $X^\sharp = [\frac12, 1]$. Le collier est $E = [\frac12, \frac34]$, identifié à $\dot T \times [0, 1]$ par $(\frac12, s) \mapsto \frac12 + \frac s4$. Le voisinage $T$ est strict, au sens de la page~14 : c'est $\frac12 \cdot X$, et $X$ est lui-même un voisinage conique de $Y$ pour la même action (figure~\ref{fig:150-segment}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=9.5cm, y=1cm, >=stealth, every node/.style={font=\small}]
% X = [0, 1] et ses morceaux
\fill[black!10] (0.5,-0.09) rectangle (0.75,0.09);
\draw[thick] (0,0) -- (1,0);
\foreach \x/\l in {0/0, 0.5/\tfrac12, 0.75/\tfrac34, 1/1} { \draw (\x,-0.1) -- (\x,0.1); \node[below=2pt] at (\x,-0.1) {$\l$}; }
\fill[piste] (0,0) circle (2pt);
\node[piste, left=4pt] at (0,0) {$Y = \{0\}$};
\fill (0.5,0) circle (2pt);
\node[above] at (0.5,0.1) {$\dot T = \{\frac12\}$};
\node[black!65] at (0.625,-0.36) {\footnotesize collier $E$};
\draw[decorate, decoration={brace, amplitude=5pt}] (0.005,0.75) -- node[above=5pt] {$T = [0, \frac12]$} (0.495,0.75);
\draw[->, black!65] (0.41,0.35) -- node[above] {\footnotesize $t \mapsto \lambda t$} (0.06,0.35);
\draw[decorate, decoration={brace, amplitude=5pt, mirror}] (0.5,-0.72) -- node[below=5pt] {$X^\sharp = [\frac12, 1]$, de bord $\dot T$} (1,-0.72);
% les deux fermés
\foreach \y/\l/\p in {-2.1/{$X_1 = \{0\}$}/1, -2.9/{$X_1 = \emptyset$}/0} {
  \draw[black!30] (0,\y) -- (1,\y);
  \draw[black!30, line width=3pt] (0.5,\y) -- (1,\y);
  \node[anchor=east] at (-0.03,\y) {\l};
  \ifnum\p=1 \fill[piste] (0,\y) circle (2pt); \fi
  \node[black!65, anchor=west] at (1.02,\y) {\footnotesize trace vide};
}
\end{tikzpicture}
\caption{L'exemple de la page~19 sur $X = [0, 1]$. Le voisinage conique $T$ de $Y$ est écrasé sur $0$ par l'action $t \mapsto \lambda t$, son bord est le point $\frac12$, et $X^\sharp$ est ce qui reste quand on ôte l'intérieur de $T$. Les deux fermés du bas sont compatibles avec $T$ et avec le collier, et leur trace sur $X^\sharp$, en gris épais, est vide dans les deux cas : les données de droite ne les distinguent pas. Le point $0$ du premier n'est la pointe d'aucun segment issu du bord, puisque $\dot X_1$ est vide ; c'est la condition $X_1 \cap Y = f(\dot X_1)$ qui l'exclut.}
\label{fig:150-segment}
\end{figure}

\begin{encadre}
\begin{contrexemple}[contre-exemple de l'édition, page~19]
Dans l'exemple ci-dessus, les fermés $X_1 = \{0\}$ et $X_1 = \emptyset$ de $[0, 1]$ sont tous deux compatibles avec $T$ et avec le collier $E$, et ils ont la même trace, vide, sur $X^\sharp$. Les deux systèmes ont donc les mêmes données de droite, mais ils ne sont pas isomorphes, puisque l'un des fermés est vide et l'autre non. Le fermé $\{0\}$ ne vérifie pas la condition $X_1 \cap Y = f(\dot X_1)$, où $\dot X_1 = X_1 \cap \dot T$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Pour $X_1 = \{0\}$ : $X_1 \cap T = \{0\}$, sa trace sur le bord est vide et sa trace sur $Y$ est $\{0\}$, de sorte que $\mathbf I \cdot \emptyset \cup \{0\} = \{0\}$ : la partie est conique. Elle ne rencontre pas $E$, et $X_1 \cap E = \emptyset = \emptyset \times [0, 1]$. Pour $X_1 = \emptyset$, tout est vide. Les deux traces sur $X^\sharp = [\frac12, 1]$ sont vides. Enfin $\{0\} \cap Y = \{0\}$, alors que $\dot X_1 = \emptyset$ et $f(\emptyset) = \emptyset$.
\end{proof}

Le contre-exemple tient encore si l'on demande que $T$ soit strict, comme le faisait la première définition de \q{strictement compatible} de la lecture, et si l'on ajoute le collier : ni l'une ni l'autre condition ne regarde la trace de $X_1$ sur $Y$. La lecture a donc mis dans la définition la condition $X_i \cap Y = f(\dot X_i)$, que la page impose elle-même au bas de la page~16. Sous cette condition, l'exemple ne présente plus d'ambiguïté.

\noindent\emph{L'idée.} Sous la condition $X_k \cap Y = f(\dot X_k)$, une partie conique de $T$ n'a plus de morceau isolé sur $Y$ : elle est faite des seuls segments issus de sa trace sur le bord, donc vaut $T$ ou $\emptyset$ selon que $\frac12$ lui appartient ou non. Or $\frac12$ est dans $X^\sharp$, et la trace sur $X^\sharp$ décide entre les deux.

\begin{encadre}
\begin{enonce}[énoncé de l'édition, page~19, dans l'exemple]
Dans l'exemple ci-dessus, soient $X_1$ et $X_2$ deux fermés de $[0, 1]$ compatibles avec $T$ et avec le collier, qui vérifient $X_k \cap Y = f(\dot X_k)$. Si $X_1 \cap X^\sharp = X_2 \cap X^\sharp$, alors $X_1 = X_2$.
\end{enonce}
\end{encadre}

\begin{proof}
Une partie conique $C$ de $T$ est $T$ tout entier si elle contient $\frac12$, puisqu'elle contient alors le segment $\mathbf I \cdot \frac12 = [0, \frac12]$ ; sinon sa trace sur le bord est vide et $C = C \cap Y \subset \{0\}$. Sous la condition stricte, le second cas donne $C \cap Y = f(\emptyset) = \emptyset$, donc $C = \emptyset$. Ainsi $X_k \cap T$ vaut $T$ ou $\emptyset$ selon que $\frac12$ est dans $X_k$ ou non. Or $\frac12$ appartient à $X^\sharp$, et l'on lit sur la trace $X_k \cap X^\sharp$ s'il est dans $X_k$. Comme $[0, 1] = T \cup X^\sharp$, on a $X_k = (X_k \cap T) \cup (X_k \cap X^\sharp)$, et les deux morceaux sont déterminés par la trace sur $X^\sharp$.
\end{proof}

\begin{remarque}
Le collier ne sert pas à la démonstration de l'énoncé : dans l'exemple, la condition stricte suffit. La page laisse deux réparations possibles : demander la condition stricte, ou ajouter les traces $X_i \cap Y$ aux données de droite. La lecture a retenu la première, et l'exemple montre qu'elle répare le défaut qu'il met en évidence ; il ne démontre pas la proposition corrigée en général.
\end{remarque}

\begingroup\raggedright
\rubrique{La preuve en Lean} Lean traite l'exemple seul, dans $\mathbb R$ : les parties $X$, $Y$, $T$, $\dot T$, $X^\sharp$ et le collier y sont des intervalles explicites, et les notions de partie conique, de compatibilité, de compatibilité au collier et de compatibilité stricte y sont écrites pour cette action. Il démontre que $T$ est conique et strict (\texttt{isConic\_T}, \texttt{T\_eq\_half\_smul}), le contre-exemple (\texttt{compatible\_not\_determined}, \texttt{not\_strictlyCompatible\_singleton\_zero}) et l'énoncé (\texttt{eq\_of\_strictlyCompatible}). Ne sont pas formalisés : les deux catégories de la proposition et le foncteur de recollement $X = X^\sharp \amalg_{\dot X} \mathcal C(f)$ pour des espaces quelconques, la transversalité et l'équisingularité de la même page. Mathlib n'a pas les espaces stratifiés ni les voisinages coniques.\par\endgroup

\rubrique{Non démontré ici} De la même cote :

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 1 et 45 à 47, lissité des fibrations de drapeaux\piste{150-flag-fibration-smoothness}]\nonverifie
Dans le déploiement d'une stratification équisingulière non singulière, présenté comme foncteur sur les drapeaux de $I$, soit $d = (i_1, \dots, i_p)$ un segment initial de $d' = (i_1, \dots, i_n)$. Le bord des fibres de $\Sigma_{d'} \to \Sigma_d$ est stratifié cylindriquement par les drapeaux non vides de la somme ordinale $I_{]i_p,i_{p+1}[} \sqcup \dots \sqcup I_{]i_{n-1},i_n[}$. La fibration est donc à fibres sans bord exactement quand $i_{k+1}$ couvre $i_k$ dans $I$ pour $p \leq k < n$, condition où $i_1, \dots, i_{p-1}$ n'interviennent pas.
\end{theoreme*}
\end{encadre}
{\small À la page~47, la phrase se lit \q{chaque terme (sauf le premier) est successeur dans $I$ du précédent} : \q{dans $I$}, qui qualifie \q{successeur}, est une addition sûre, et la parenthèse une addition douteuse (lecture de la révision du 24 novembre 2026 sur le fac-similé, passage machine non relu par un lecteur) ; le critère est fixé par la page~46, lisible. Mathlib n'a pas les stratifications équisingulières ni leurs déploiements. On se reportera aux notes de Grothendieck (\lot{150}{1}{1}).\par}

\noindent\emph{Le critère combinatoire, vérifié.} Le théorème reste non démontré, mais sa partie purement ordinale est vérifiée par Lean (\texttt{Folder150.Flags}). Soit $I$ un ensemble ordonné quelconque, $d' = (i_1 < \dots < i_n)$ un drapeau, $m = i_p$ l'un de ses termes et $d = (i_1, \dots, i_p)$ le segment initial qu'il détermine. On note $J$ la réunion des intervalles ouverts $]i_k, i_{k+1}[$, $p \leq k < n$, et l'on appelle \emph{drapeaux au-dessus de $d'$} les drapeaux $e \supset d'$ qui ont les mêmes termes que $d'$ jusqu'à $i_p$ et le même dernier terme $i_n$ : ce sont les indices des strates $\Sigma_e$ du bord des fibres.

\noindent\emph{L'idée.} Un drapeau qui contient $d'$, garde ses termes jusqu'à $i_p$ et son dernier terme $i_n$ ne peut ajouter de termes que dans les trous $]i_k, i_{k+1}[$ au-dessus de $i_p$, et ces trous sont rangés les uns au-dessus des autres. Les drapeaux au-dessus de $d'$ sont donc les drapeaux de $J$, et il n'y en a pas d'autre que $d'$ exactement quand aucun trou n'a de point, c'est-à-dire quand chaque terme couvre le précédent.

\begin{encadre}
\begin{enonce}[énoncé de l'édition, pages~45 à~47, partie combinatoire]\leavevmode
\begin{enumerate}
\item[(i)] $J$ est la somme ordinale des $I_{]i_k, i_{k+1}[}$ : un point d'un intervalle est en dessous de tout point d'un intervalle plus haut. C'est l'ensemble des points hors de $d'$, strictement compris entre $i_p$ et $i_n$ et comparables à tous les termes de $d'$.
\item[(ii)] $e \mapsto e \smallsetminus d'$ est un isomorphisme d'ensembles ordonnés (par inclusion) des drapeaux au-dessus de $d'$ sur les drapeaux de $J$, qui envoie $d'$ sur le drapeau vide.
\item[(iii)] Les conditions suivantes sont équivalentes : $J$ est vide ; $J$ n'a aucun drapeau non vide ; $d'$ est le seul drapeau au-dessus de lui-même ; $i_{k+1}$ couvre $i_k$ dans $I$ pour $p \leq k < n$. Les termes $i_1, \dots, i_{p-1}$ n'interviennent pas.
\end{enumerate}
\end{enonce}
\end{encadre}

\begin{proof}
(i) Si $x \in \,]i_k, i_{k+1}[$ et $y \in \,]i_l, i_{l+1}[$ avec $k < l$, on a $i_{k+1} \leq i_l$, sans quoi $i_l$ serait un terme de $d'$ strictement entre $i_k$ et $i_{k+1}$ ; donc $x < i_{k+1} \leq i_l < y$. Un point de $]i_k, i_{k+1}[$ n'est pas un terme, puisque les termes sont consécutifs, et il est comparable à tous les termes, qui sont soit $\leq i_k$, soit $\geq i_{k+1}$. Réciproquement, si $x \notin d'$ est comparable à tous les termes et $i_p < x < i_n$, soit $a$ le plus grand terme $< x$ et $b$ le plus petit terme $> x$ ; ils sont consécutifs, et $a \geq i_p$.

(ii) Soit $e$ au-dessus de $d'$ et $x \in e \smallsetminus d'$. Comme $e$ est une chaîne qui contient $d'$, $x$ est comparable à tous les termes ; il n'est pas $\leq i_p$, puisque $e$ et $d'$ ont les mêmes termes jusqu'à $i_p$, ni égal à $i_n$, et il est $\leq i_n$ : par (i), $x \in J$. Inversement, si $c$ est un drapeau de $J$, $c \cup d'$ est une chaîne, puisque les points de $J$ sont comparables aux termes, et elle est au-dessus de $d'$ par (i). Les deux applications sont inverses l'une de l'autre parce que $J$ ne rencontre pas $d'$, et elles respectent l'inclusion.

(iii) $J$ est vide si et seulement si chaque $]i_k, i_{k+1}[$, $k \geq p$, l'est, c'est-à-dire si $i_{k+1}$ couvre $i_k$ ; un point de $J$ est un drapeau non vide ; et par (ii) les drapeaux au-dessus de $d'$ autres que $d'$ correspondent aux drapeaux non vides de $J$.
\end{proof}

{\small\noindent\emph{Portée de la vérification.} Lean vérifie (i) à (iii) pour un ensemble ordonné quelconque, les drapeaux étant des chaînes finies (\texttt{lt\_of\_mem\_Ioo}, \texttt{mem\_gaps\_iff}, \texttt{aboveEquiv}, \texttt{aboveEquiv\_eq\_empty}, \texttt{aboveEquiv\_subset}, \texttt{gaps\_eq\_empty\_iff}, \texttt{flags\_gaps\_iff}, \texttt{above\_eq\_iff}). Ne sont pas formalisés : le déploiement, les variétés à bord $\Sigma_d$, les fibrations $\Sigma_{d'} \to \Sigma_d$, la stratification cylindrique de leur bord et l'identification de ses strates aux $\Sigma_e$, c'est-à-dire tout ce qui fait passer du critère ordinal à la lissité. C'est pourquoi l'encadré ci-dessus reste non vérifié.\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 47 à 66 et 70, le déploiement comme espace ordonné\piste{150-unfolding-as-ordered-space}]\nonverifie
Les données déployées d'une stratification équisingulière indexée par un ensemble ordonné fini $I$ (strates déployées $\Sigma_i$, tubes de raccord $\Sigma_{ij}$ fibrés sur $\Sigma_i$ et plongés de façon fermée, avec collier, dans $\Sigma_j$) équivalent à un seul espace topologique ordonné $\Sigma$, dont le graphe de l'ordre est la réunion des tubes. Cet espace est soumis à des conditions de propreté, de transversalité et de finitude, chaque $\Sigma_{<x}$ étant fini et totalement ordonné, et muni d'une application strictement croissante $\pi_0(\Sigma) \to I$, non nécessairement surjective.
\end{theoreme*}
\end{encadre}
{\small Les feuillets en esquissent une démonstration incomplète (pages 57 à 70). Seules la reconstitution de l'ordre et la condition~b) y sont démontrées, et l'argument de dimension des pages 67 à 69 demande des hypothèses que l'édition ajoute. Mathlib n'a pas les stratifications équisingulières. On se reportera aux notes de Grothendieck (\lot{150}{3}{47}).\par}
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 144 et 145, quotients des feuilletages ; voir aussi Kock--Moerdijk~\cite{kockmoerdijk1992}\piste{119-foliation-quotient-topos-equivalence}]\nonverifie
La catégorie des couples $(X, R)$, où $X$ est un espace topologique et $R$ une relation d'équivalence locale sur $X$, localement ouverte et à fibres localement connexes, est équivalente à celle des triplets $(X, \mathcal Y, f)$, où $\mathcal Y$ est une \q{multiplicité topologique} et $f : \mathrm{Top}(X) \to \mathcal Y$ un morphisme localement ouvert à fibres localement connexes et connexes.
\end{theoreme*}
\end{encadre}
{\small La page~145 l'énonce sans démonstration ; la page~144 n'en porte que le titre et la date. La condition \q{à fibres loc. connexes \emph{et} connexes} sur $f$ est la lecture de la révision du 28 novembre 2026 sur le fac-similé, passe automatique non vérifiée par un lecteur ; le dernier mot était jusque-là illisible. L'édition rapproche les multiplicités topologiques des étendues, topos localement équivalents à des topos de faisceaux sur un espace, et les relations d'équivalence locales de celle des feuilles d'un feuilletage. Kock et Moerdijk (1992) \cite{kockmoerdijk1992} montrent que toute étendue est équivalente au topos $\mathrm{sh}(L, r)$ des $r$-faisceaux sur un locale $L$ muni d'une relation d'équivalence locale $r$ localement simplement connexe, et que $\mathrm{sh}(L, r)$ est une étendue pour un tel $r$ ; leur introduction renvoie à SGA~4, exposé~IV, pour les relations d'équivalence locales. Kock et Moerdijk (1996) \cite{kockmoerdijk1996} identifient $\mathrm{sh}(M, r)$ aux faisceaux sur un groupoïde étale sous des hypothèses de connexité. L'équivalence de catégories de la page, entre couples $(X, R)$ et morphismes $\mathrm{Top}(X) \to \mathcal Y$, n'a pas été vue dans les pages lues de ces deux articles. Voir aussi les morphismes de topos des sections~\ref{sec:19} et~\ref{sec:161-1}. Mathlib n'a pas les relations d'équivalence locales ni les multiplicités topologiques. On se reportera aux notes de Grothendieck (\lot{119}{8}{145}).\par}

\part{Géométrie anabélienne et dessins}
\section[Cote 146 : les exposants trivialisants de $L_i$ et de $L$ sur $M_{0,n}$]{Cote 146 : les exposants trivialisants de $L_i$ et de $L$ sur $M_{0,n}$\protect\verifie{AlgebraicGeometry/Folder146}}\label{sec:146}

\rubrique{Le feuillet} La cote 146, \emph{Groupoïdes de Teichmüller}, cent trente-trois pages que l'inventaire date \q{[à partir de 1978]}, porte page~70 un tableau : pour $n = \operatorname{card} I = 4, 5, 6$, le plus petit exposant qui rend trivial, de façon compatible au groupe symétrique, le fibré $L = \bigotimes L_i$ sur $M_{0,I}$, et les fibrés $L_i$ attachés aux points marqués (\lot{146}{4}{70}). Pour $n = 4$ il donne $3$ pour $L$ et $6$ pour $L_i$ ; les colonnes $n = 5$ et~$6$ portent des points d'interrogation. La lecture ne vérifie pas le tableau, et la piste tombe si les valeurs pour $n = 4$ ne se vérifient pas.

\rubrique{Conventions} $M_{0,4} = U = \mathbf P^1 \setminus \{0, 1, \infty\}$, de coordonnée $\lambda$, le quatrième point étant mobile. Le groupe $\mathfrak S_{I \setminus \{4\}} \simeq \mathfrak S_3$ permute $0$, $1$, $\infty$ et agit sur $U$ par les six substitutions anharmoniques $g$, et sur la droite tangente $L_4$ au point mobile par la dérivée $g'(\lambda)$. Par la règle de dérivation des fonctions composées, $g \mapsto g'(\lambda)$ est un $1$-cocycle de $\mathfrak S_3$ à valeurs dans les unités de $\mathcal O(U)$. Comme $\mathrm{Pic}(U) = 0$, l'exposant cherché est l'ordre de sa classe : le plus petit $m \geq 1$ tel que $g'(\lambda)^m = h(g\lambda)/h(\lambda)$ pour une unité~$h$.

\rubrique{Énoncés} \emph{L'idée.} Un cobord $h(g\lambda)/h(\lambda)$ vaut~$1$ en tout point fixé par~$g$ : en un tel point, la dérivée $g'(\lambda)$ doit être une racine $m$-ième de l'unité. Le point $-1$, fixé par $1/\lambda$, donne la dérivée $-1$, et le point $\zeta$, fixé par $1/(1 - \lambda)$, une racine primitive cubique de l'unité ; $6$ divise donc $m$, et la fonction $h$ explicite montre que $6$ suffit.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 70, colonne $n = 4$, pour $L_4$\pisteresolue{146-equivariant-trivialising-exponents}]\label{thm:146-six}
Soit $K$ un corps où $2$ et $3$ sont inversibles et qui contient une racine $\zeta$ de $\zeta^2 - \zeta + 1$. La classe de $L_4$ est d'ordre exactement $6$ : on a $g'(\lambda)^6 = h(g\lambda)/h(\lambda)$ avec $h = \lambda^4(1 - \lambda)^4$, et si $g'(\lambda)^m = h(g\lambda)/h(\lambda)$ pour tous $g$ et $\lambda \in U(K)$, pour une fonction $h$ quelconque sans zéro sur $U(K)$, alors $6 \mid m$.
\end{theoreme}
\end{encadre}

\begin{proof}
L'égalité pour $m = 6$ se vérifie sur les six substitutions ; par exemple, pour $g(\lambda) = 1/\lambda$, $g'(\lambda)^6 = \lambda^{-12}$ et $h(1/\lambda) = \lambda^{-8}(\lambda - 1)^4$. Réciproquement, en un point $\lambda_0$ fixé par $g$, le second membre vaut~$1$. Le point $-1$ est fixé par $g(\lambda) = 1/\lambda$, et $g'(-1) = -1$, d'où $(-1)^m = 1$ et $2 \mid m$. Le point $\zeta$ est fixé par $g(\lambda) = 1/(1 - \lambda)$, car $\zeta(1 - \zeta) = 1$, et $g'(\zeta) = 1/(1 - \zeta)^2 = \zeta^2$, racine primitive cubique de l'unité puisque $3 \neq 0$ ; d'où $3 \mid m$.
\end{proof}

La figure~\ref{fig:146-m04} montre où se trouvent ces points fixes. Sur la droite réelle, chacune des trois transpositions fixe un point de $U$ : $1/\lambda$ fixe $-1$, $1 - \lambda$ fixe $1/2$ et $\lambda/(\lambda - 1)$ fixe $2$, et la dérivée y vaut $-1$ dans les trois cas. Les deux $3$-cycles permutent circulairement ces trois points et ne fixent que $\zeta$ et $\bar\zeta$, les sommets des deux triangles équilatéraux de base $[0, 1]$, où la dérivée est une racine primitive cubique de l'unité. Ce sont les seuls points de $U$ de stabilisateur non trivial.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=2cm, y=2cm, >=stealth, every node/.style={font=\small}]
\draw[black!45] (-1.7,0) -- (2.8,0) node[right] {$\mathbf R$};
\draw[black!30, dashed] (0,0) -- (0.5,0.866) -- (1,0) (0,0) -- (0.5,-0.866) -- (1,0);
\foreach \x/\l in {0/0, 1/1} { \draw[fill=white] (\x,0) circle (2pt); \node[below=3pt] at (\x,0) {$\l$}; }
\node[right] at (2.8,0.25) {$\infty$ retiré};
\foreach \x/\l in {-1/-1, 0.5/\tfrac12, 2/2} { \fill (\x,0) circle (2pt); \node[below=3pt, fill=white, inner sep=1pt] at (\x,0) {$\l$}; }
\fill (0.5,0.866) circle (2pt) node[above right] {$\zeta$};
\fill (0.5,-0.866) circle (2pt) node[below right] {$\bar\zeta$};
\draw[->, shorten >=3pt, shorten <=3pt] (-1,0) to[bend left=35] (0.5,0);
\draw[->, shorten >=3pt, shorten <=3pt] (0.5,0) to[bend left=35] (2,0);
\draw[->, shorten >=3pt, shorten <=3pt] (2,0) to[bend right=32] node[pos=0.82, above left=-1pt] {\footnotesize $\frac{1}{1-\lambda}$} (-1,0);
\node[black!70] at (-1,-0.36) {\footnotesize $1/\lambda$};
\node[black!70, fill=white, inner sep=1pt] at (0.5,-0.38) {\footnotesize $1 - \lambda$};
\node[black!70] at (2,-0.36) {\footnotesize $\lambda/(\lambda - 1)$};
\node[align=left, anchor=west] at (0.75,0.86) {fixé par $\frac{1}{1-\lambda}$, dérivée $\zeta^2$};
\node[align=left, anchor=west] at (0.75,-0.86) {fixé par $\frac{1}{1-\lambda}$, dérivée $\bar\zeta^2$};
\end{tikzpicture}
\caption{$M_{0,4} = \mathbf P^1 \setminus \{0, 1, \infty\}$ et ses points de stabilisateur non trivial. Les points $-1$, $1/2$, $2$ sont fixés par les transpositions $1/\lambda$, $1 - \lambda$, $\lambda/(\lambda - 1)$ ; les flèches figurent le $3$-cycle $\lambda \mapsto 1/(1 - \lambda)$, qui les permute et fixe $\zeta$ et $\bar\zeta$. Le facteur $-1$ force $2 \mid m$, le facteur $\zeta^2$ force $3 \mid m$.}
\label{fig:146-m04}
\end{figure}

\begin{remarque}
La valeur $6$ du tableau tient, et la piste ne tombe pas. L'argument par les points fixes est celui que la lecture de la cote 140-1 donne pour $\mathcal O(1)$ sur $\mathbf P(V_J)$ (§\,\ref{sec:140-1}) ; il ne demande pas de calculer les unités de~$U$, et la minoration vaut même parmi toutes les fonctions sans zéro sur~$U(K)$.
\end{remarque}

\noindent La preuve vérifiée contient la loi de groupe des six substitutions et la règle de cocycle, $g \mapsto g'(\lambda)$ vérifiant $(gh)'(\lambda) = g'(h\lambda)\,h'(\lambda)$ (\texttt{anh\_mul}, \texttt{der\_mul}), l'égalité pour $m = 6$ (\texttt{der\_pow\_six}) et la divisibilité $6 \mid m$ (\texttt{six\_dvd}), pour tout $m \in \mathbf Z$. Elle ne contient ni le fibré $L_4$ ni le groupe de Picard équivariant : l'énoncé est celui du cocycle, et sa traduction en fibrés est la convention ci-dessus.

\begin{remarque}
La fibre de $L_4$ en $\lambda$ est la droite des vecteurs tangents en $\lambda$, c'est-à-dire l'ensemble des points base tangentiels de Deligne \cite{deligne1989} au point mobile, privé de zéro ; l'exposant $6$ dit que $L_4^{\otimes 6}$, et aucune puissance plus petite, admet une section partout non nulle compatible à $\mathfrak S_3$. Le groupe et l'action sont ceux de la section~\ref{sec:62}, où le quotient de $U$ par $\mathfrak S_3$ est la fonction $j$, et de l'épinglage de Legendre de la section~\ref{sec:64}, où $\mathfrak S_3$ opère sur $U_{0,3} = U$ et sur un $\mu_4$-torseur ; le groupe profini $\hat\pi$ de $U$ est l'objet de la section~\ref{sec:145}. Les points fixes $-1$ et $\zeta$ de la démonstration sont les points de $U$ au-dessus de $j = 0$ et $j = 1$ dans la normalisation de la section~\ref{sec:62}, la seule où le stabilisateur n'est pas trivial.
\end{remarque}

Passons à la seconde entrée de la colonne $n = 4$, celle du fibré $L = L_1 \otimes L_2 \otimes L_3 \otimes L_4$ sous le groupe $\mathfrak S_4$ tout entier. Une permutation des quatre points marqués induit un automorphisme de la fibre $\mathbf P^1$, et elle agit sur $L$ par le produit des dérivées de cet automorphisme aux quatre points. Deux remarques ramènent ce calcul à celui de $L_4$. D'abord, le groupe de Klein $V_4 \subset \mathfrak S_4$, formé des trois produits de deux transpositions disjointes, agit trivialement sur $U$ : la permutation $(12)(34)$ ne change pas le birapport. Il agit aussi trivialement sur $L$, car l'automorphisme échange les deux points de chaque paire et les dérivées en ces deux points ont pour produit~$1$. Le quotient $\mathfrak S_4/V_4$ s'identifie au stabilisateur $\mathfrak S_3$ du quatrième point. Ensuite, pour $g$ dans ce stabilisateur, les dérivées en $0$, $1$ et $\infty$ (dans la carte $1/\lambda$ en $\infty$) ont un produit constant, égal à la signature $\varepsilon(g)$, et la dérivée au point mobile est $g'(\lambda)$. Le cocycle de $L$ est donc $g \mapsto \varepsilon(g)\, g'(\lambda)$.

\noindent\emph{L'idée.} Le même argument par les points fixes s'applique au cocycle $\varepsilon(g)\,g'(\lambda)$. Au point $-1$, la signature de la transposition $1/\lambda$ compense la dérivée $-1$, et le facteur d'ordre~$2$ disparaît ; au point $\zeta$, fixé par une permutation paire, il reste la racine cubique $\zeta^2$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 70, colonne $n = 4$, pour $L$\pisteresolue{146-equivariant-trivialising-exponents}]\label{thm:146-trois}
Soit $K$ un corps où $3$ est inversible et qui contient une racine $\zeta$ de $\zeta^2 - \zeta + 1$. Le cocycle $g \mapsto \varepsilon(g)\,g'(\lambda)$ est d'ordre exactement~$3$ : sa puissance $m$-ième est le cobord $h(g\lambda)/h(\lambda)$ d'une fonction $h$ sans zéro sur $U(K)$ si et seulement si $3 \mid m$, et pour $m = 3$ on peut prendre $h = \lambda^2(1 - \lambda)^2$.
\end{theoreme}
\end{encadre}

\begin{proof}
Pour $m = 3$, on vérifie l'égalité sur les six substitutions ; pour $g(\lambda) = 1/\lambda$, le cocycle vaut $(-1)\cdot(-\lambda^{-2}) = \lambda^{-2}$, son cube $\lambda^{-6}$, et $h(1/\lambda)/h(\lambda) = \lambda^{-4}(\lambda - 1)^2/(\lambda^2(1 - \lambda)^2) = \lambda^{-6}$. Les multiples de $3$ suivent en prenant $h^{m/3}$. Réciproquement, au point $\zeta$ fixé par $g(\lambda) = 1/(1 - \lambda)$, une permutation paire, le cocycle vaut $\zeta^2$ et le second membre vaut~$1$, d'où $3 \mid m$ comme pour $L_4$.
\end{proof}

La signature tue exactement le facteur d'ordre~$2$ : au point $-1$, fixé par $1/\lambda$, le cocycle de $L$ vaut $(-1)\cdot(-1) = 1$, et il ne reste que l'ordre~$3$ venu de $\zeta$. La valeur $3$ du tableau tient donc. La page~72 n'affirme, elle, que $L^{\otimes 6} \simeq 1$, ce qui est vrai et plus faible.

\noindent Vérifié au niveau des cocycles (\texttt{sgn\_mul}, \texttt{derL\_mul}, \texttt{derL\_pow\_three}, \texttt{coboundary\_derL\_iff}). Lean ne démontre ni que $V_4$ agit trivialement, ni que le produit des dérivées en $0$, $1$, $\infty$ est la signature, ni que l'ordre sous $\mathfrak S_4$ est celui sous $\mathfrak S_3$ (injectivité de l'inflation $H^1(\mathfrak S_3, \cdot) \to H^1(\mathfrak S_4, \cdot)$) : ces trois points forment la traduction du fibré $L$ en cocycle, faite dans le texte ci-dessus.

Passons à la colonne $n = 5$. Le tableau y porte \q{$12\,?$} pour $L$ comme pour $L_i$, et, plus bas sur la même page, un calcul aboutit à $(L^4)^3 \simeq \mathcal O$, c'est-à-dire $L^{\otimes 12} \simeq \mathcal O$. La question est donc de savoir si $12$ est le meilleur exposant dans les deux cas.

\noindent\emph{Le modèle.} Un point de $M_{0,5}$ est une droite projective munie de cinq points distincts ; on envoie les trois premiers en $0$, $1$, $\infty$, et il reste deux coordonnées $(\lambda, \mu)$, avec $\lambda, \mu \notin \{0, 1\}$ et $\lambda \neq \mu$. Le groupe $\mathfrak S_5$ est engendré par les quatre transpositions $s_1 = (12)$, $s_2 = (23)$, $s_3 = (34)$, $s_4 = (45)$. Chacune permute les étiquettes ; on renvoie alors les trois premiers points en $0$, $1$, $\infty$ par une homographie $\varphi$, ce qui donne une substitution rationnelle :
\[
s_1 : (1 - \lambda,\ 1 - \mu), \quad s_2 : \Bigl(\frac{\lambda}{\lambda - 1},\ \frac{\mu}{\mu - 1}\Bigr), \quad s_3 : \Bigl(1 - \lambda,\ \frac{\mu(\lambda - 1)}{\lambda - \mu}\Bigr), \quad s_4 : (\mu, \lambda).
\]
L'homographie $\varphi$ agit aussi sur les droites tangentes aux points marqués, par sa dérivée. Sur $L_5$, la tangente au cinquième point, le facteur est $\varphi'(\mu)$ ; il n'a de sens que pour les permutations qui fixent le cinquième point, d'où le groupe $\mathfrak S_4$ engendré par $s_1, s_2, s_3$. Sur $L$, le facteur est le produit des dérivées aux cinq points (dans la carte $1/z$ en $\infty$). On trouve, pour $s_1, s_2, s_3, s_4$ :
\[
c_L = -1,\ \ \frac{-1}{(\lambda - 1)^2(\mu - 1)^2},\ \ \frac{\lambda(\lambda - 1)}{(\lambda - \mu)^2},\ \ 1 ; \qquad
c_5 = -1,\ \ \frac{-1}{(\mu - 1)^2},\ \ \frac{\lambda(\lambda - 1)}{(\lambda - \mu)^2}.
\]
Sur un produit de générateurs, le facteur se calcule par la règle de cocycle $c(gh)(x) = c(g)(hx)\,c(h)(x)$, qui n'est autre que la dérivation des fonctions composées. Comme pour $n = 4$, $M_{0,5}$ est le complémentaire d'un arrangement de droites, son groupe de Picard est nul, et l'exposant cherché est l'ordre de la classe du cocycle : le plus petit $m \geq 1$ tel que $c^m$ soit le cobord $h(gx)/h(x)$ d'une fonction $h$ sans zéro.

\noindent\emph{Le calcul.} Les fonctions inversibles sur $M_{0,5}$ sont, à une constante près, les monômes en $\lambda$, $\mu$, $1 - \lambda$, $1 - \mu$ et $\lambda - \mu$. Chercher $h$ revient à résoudre un système linéaire sur les exposants de ces cinq facteurs, plus une condition de signe sur la constante. Un calcul formel (sympy), qui retrouve d'abord les valeurs $3$ et $6$ pour $n = 4$, donne l'ordre $4$ pour $L$ et l'ordre $12$ pour $L_5$, avec les fonctions $h$ ci-dessous. Pour minorer, on raisonne comme pour $n = 4$ par les points fixes. Prenons $i$ avec $i^2 = -1$. Le $4$-cycle $s_1 s_2 s_3$ fixe le point $(\lambda, \mu) = (-1, i)$ : l'homographie correspondante est $z \mapsto (z + 1)/(1 - z)$, qui envoie $0 \mapsto 1 \mapsto \infty \mapsto -1 \mapsto 0$ et fixe $i$. Sa dérivée en $i$ vaut $2/(1 - i)^2 = i$, une racine primitive quatrième de l'unité. Le $3$-cycle $s_1 s_2$, lui, fixe $(1 - \zeta, \zeta)$, où $\zeta^2 - \zeta + 1 = 0$ ; l'homographie est $z \mapsto 1/(1 - z)$, et sa dérivée en $\zeta$ vaut $\zeta^2$.

La figure~\ref{fig:146-m05} dessine la partie réelle de ce modèle. Les cinq droites retirées sont les lieux d'annulation des cinq unités $\lambda$, $\mu$, $1 - \lambda$, $1 - \mu$, $\lambda - \mu$, d'où le système linéaire sur leurs exposants. Deux des générateurs s'y voient : $s_4$ est la symétrie par rapport à la diagonale, $s_1$ la symétrie de centre $(1/2, 1/2)$. Les deux points fixes qui servent de certificats sont complexes et ne figurent que par leurs coordonnées.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.4cm, y=1.4cm, >=stealth, every node/.style={font=\small}]
\fill[black!4] (-1.2,-1.2) rectangle (2.2,2.2);
\draw[thick] (0,-1.2) -- (0,2.2);
\draw[thick] (1,-1.2) -- (1,2.2) node[above] {$\lambda = 1$};
\draw[thick] (-1.2,0) -- (2.2,0);
\draw[thick] (-1.2,1) -- (2.2,1) node[right] {$\mu = 1$};
\draw[thick] (-1.2,-1.2) -- (2.2,2.2) node[above right] {$\lambda = \mu$};
\node[above left] at (0,2.2) {$\lambda = 0$};
\node[below right] at (2.2,0) {$\mu = 0$};
\fill (0.5,0.5) circle (1.6pt);
\draw[black!50] (0.5,0.5) -- (1.5,-0.6) node[right] {\footnotesize centre de $s_1$};
\draw[<->, black!60] (2.0,0.8) to[bend right=25] (0.8,2.0) node[left] {\footnotesize $s_4$};
\end{tikzpicture}
\qquad
\begin{minipage}[b]{0.36\textwidth}\small\raggedright
Points complexes fixes :\\[2pt]
$(-1, i)$, fixé par le $4$-cycle $s_1 s_2 s_3$, facteur $i$ sur $L_5$ et sur $L$ ;\\[2pt]
$(1 - \zeta, \zeta)$, fixé par le $3$-cycle $s_1 s_2$, facteur $\zeta^2$ sur $L_5$, $1$ sur $L$.\\[6pt]
\end{minipage}
\caption{La partie réelle de $M_{0,5}$ dans les coordonnées $(\lambda, \mu)$ : le complémentaire des cinq droites $\lambda = 0$, $\lambda = 1$, $\mu = 0$, $\mu = 1$, $\lambda = \mu$. Les points fixes qui donnent les minorations $4 \mid m$ et $3 \mid m$ ne sont pas réels.}
\label{fig:146-m05}
\end{figure}

\begin{encadre}
\begin{theoreme}[conjecture de la page 70, colonne $n = 5$, pour $L_i$ (\q{$12\,?$}), démontrée par l'édition\pisteresolue{146-equivariant-trivialising-exponents}]\label{thm:146-douze}
Soit $K$ un corps où $2$ et $3$ sont inversibles, qui contient $i$ avec $i^2 = -1$ et une racine $\zeta$ de $\zeta^2 - \zeta + 1$. La puissance $m$-ième du cocycle $c_5$ de $L_5$ sous $\mathfrak S_4$ est le cobord d'une fonction sans zéro sur $M_{0,5}(K)$ si et seulement si $12 \mid m$. Pour $m = 12$ on peut prendre
\[
h = \frac{\mu^6 (1 - \mu)^6 (\lambda - \mu)^6}{\lambda^2 (1 - \lambda)^2}.
\]
\end{theoreme}
\end{encadre}

\begin{proof}
Pour $m = 12$, l'égalité $c_5(s)^{12} = h(sx)/h(x)$ se vérifie sur les trois générateurs, par exemple pour $s_1$ : $c_5 = -1$, et $h$ est invariante par $(\lambda, \mu) \mapsto (1 - \lambda, 1 - \mu)$. Elle passe aux produits de générateurs, puisque les deux membres suivent la même règle de cocycle. Réciproquement, au point $(-1, i)$, fixé par $s_1 s_2 s_3$, le second membre vaut $1$ et le cocycle vaut $i$, d'où $i^m = 1$ et $4 \mid m$ ; au point $(1 - \zeta, \zeta)$, fixé par $s_1 s_2$, il vaut $\zeta^2$, d'où $3 \mid m$.
\end{proof}

\noindent\emph{L'idée.} Sur $L$, le facteur en un point fixe est le produit des dérivées aux cinq points marqués. Les points qu'un cycle permute y contribuent la dérivée de l'homographie itérée, égale à~$1$, et seules comptent les dérivées aux points marqués fixes : au point $(-1, i)$ il reste~$i$, d'où l'ordre~$4$, tandis qu'au point $(1 - \zeta, \zeta)$ les deux points fixes donnent des dérivées inverses l'une de l'autre, et l'ordre~$3$ disparaît.

\begin{encadre}
\begin{contrexemple}[page 70, colonne $n = 5$, pour $L$ : le \q{$12\,?$} n'est pas le meilleur exposant\pisteresolue{146-equivariant-trivialising-exponents}]\label{ce:146-quatre}
Sous les mêmes hypothèses (il suffit que $2$ soit inversible et que $i$ existe), la puissance $m$-ième du cocycle $c_L$ de $L$ sous $\mathfrak S_5$ est un cobord si et seulement si $4 \mid m$. Pour $m = 4$ on peut prendre $h = \bigl(\lambda\mu(1 - \lambda)(1 - \mu)(\lambda - \mu)\bigr)^2$. Le meilleur exposant pour $L$ est donc $4$, et non $12$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Sur les générateurs, $c_L(s)^4 = h(sx)/h(x)$ se vérifie directement ; par exemple pour $s_4$, $c_L = 1$ et $h$ est symétrique en $\lambda$, $\mu$. Au point $(-1, i)$, le facteur de $L$ est encore $i$ : les quatre autres points forment un seul cycle, et le produit des dérivées le long d'un cycle de longueur $4$ est la dérivée de $\varphi^4 = \mathrm{id}$, soit $1$. D'où $4 \mid m$. L'ordre $3$ disparaît : au point $(1 - \zeta, \zeta)$, les dérivées aux deux points fixes $\zeta$ et $1 - \zeta$ sont inverses l'une de l'autre, comme la signature compensait la dérivée en $-1$ pour $n = 4$.
\end{proof}

Le $12$ de la page pour $L$ est donc un exposant qui trivialise, celui que donne le calcul $(L^4)^3 \simeq \mathcal O$, mais pas le meilleur ; c'est la même situation que pour $n = 4$, où la page~72 trouvait $L^{\otimes 6} \simeq 1$ quand l'ordre est $3$. Pour $n = 5$ en revanche, la page~72 écrit aussi \q{Ex $n = 5$, $\nu = 6$, on trouve $L^{\otimes 6} \simeq 1$} (lu ainsi sur le fac-similé et vérifié par un lecteur le 12~décembre 2026 ; l'exposant~$6$ est net, écrit sur un chiffre antérieur illisible). Si elle porte sur une trivialisation compatible à $\mathfrak S_5$, comme le tableau de la page~70, elle contredit l'ordre~$4$ démontré ci-dessus, puisque $4$ ne divise pas~$6$ ; elle s'écarte aussi du \q{$12\,?$} de la page~70. Ce désaccord n'est pas tranché ici.

\begin{sloppypar}
\noindent Vérifié au niveau des cocycles (\texttt{cL\_pow\_four}, \texttt{coboundary\_cL\_iff}, \texttt{c5\_pow\_twelve}, \texttt{coboundary\_c5\_iff}). Lean manipule les mots en $s_1, \ldots, s_4$ : la substitution d'un mot est la composée, son facteur est donné par la règle de cocycle (\texttt{wAct}, \texttt{wCoc}), et l'énoncé \q{pour tout élément du groupe} devient \q{pour tout mot}. Que les mots passent au groupe, c'est-à-dire que substitutions et facteurs vérifient les relations de Coxeter de $\mathfrak S_5$, est démontré plus bas (énoncé \q{relations de Coxeter}, après la colonne $n = 6$). N'est pas démontrée en Lean la dérivation des facteurs $c_L$, $c_5$ à partir des homographies, faite ci-dessus.
\end{sloppypar}

Passons à la colonne $n = 6$, où la page porte \q{$20\,?$} pour $L$ et \q{$60\,?$} pour $L_i$.

\noindent\emph{Le modèle.} On envoie encore les trois premiers points en $0$, $1$, $\infty$ ; il reste trois coordonnées $(\lambda, \mu, \nu)$, hors de $\{0, 1\}$ et deux à deux distinctes. Les cinq transpositions $s_1, \ldots, s_5$ agissent comme pour $n = 5$, la troisième coordonnée suivant la deuxième :
\[
s_1 : (1 - \lambda,\ 1 - \mu,\ 1 - \nu), \qquad s_2 : \Bigl(\frac{\lambda}{\lambda - 1},\ \frac{\mu}{\mu - 1},\ \frac{\nu}{\nu - 1}\Bigr),
\]
\[
s_3 : \Bigl(1 - \lambda,\ \frac{\mu(\lambda - 1)}{\lambda - \mu},\ \frac{\nu(\lambda - 1)}{\lambda - \nu}\Bigr), \qquad s_4 : (\mu, \lambda, \nu), \qquad s_5 : (\lambda, \nu, \mu).
\] Le facteur sur $L_6$ est la dérivée de l'homographie au sixième point, pour le groupe $\mathfrak S_5$ engendré par $s_1, \ldots, s_4$ ; le facteur sur $L$ est le produit des six dérivées. On trouve, pour $s_1, \ldots, s_5$ et $s_1, \ldots, s_4$ :
\[
c_L = 1,\ \ \frac{1}{(\lambda - 1)^2(\mu - 1)^2(\nu - 1)^2},\ \ \frac{\lambda^2(\lambda - 1)^2}{(\lambda - \mu)^2(\lambda - \nu)^2},\ \ 1,\ \ 1 ;
\]
\[
c_6 = -1,\ \ \frac{-1}{(\nu - 1)^2},\ \ \frac{\lambda(\lambda - 1)}{(\lambda - \nu)^2},\ \ 1.
\]

\noindent\emph{Le calcul.} Les unités de $M_{0,6}$ sont, à une constante près, les monômes en neuf facteurs : $\lambda$, $\mu$, $\nu$, $1 - \lambda$, $1 - \mu$, $1 - \nu$, $\lambda - \mu$, $\lambda - \nu$, $\mu - \nu$. Chaque générateur envoie chacun d'eux sur un monôme, au signe près ; par exemple $s_2$ envoie $\lambda - \mu$ sur $(\mu - \lambda)/((\lambda - 1)(\mu - 1))$. Chercher $h$ revient donc encore à un système linéaire en neuf inconnues entières, plus une condition de signe. Un programme d'algèbre linéaire exacte sur $\mathbf Z$ le résout. Pour $L$, la solution est simple : $c_L^5$ est le cobord du carré du produit des neuf unités. Pour $L_6$, le système a une solution dès $m = 10$, avec
\[
g = \frac{\nu^4 (1 - \nu)^4 (\lambda - \nu)^4 (\mu - \nu)^4}{\lambda\mu(1 - \lambda)(1 - \mu)(\lambda - \mu)},
\]
mais le signe ne suit pas : $c_6(s)^{10} = -g(sx)/g(x)$ pour chacun des quatre générateurs. Une constante ne corrige pas ce signe, puisqu'elle disparaît du quotient $h(sx)/h(x)$. Il faut donc passer à $m = 20$, où $c_6^{20}$ est le cobord de $g^2$.

\noindent\emph{Les points fixes.} Pour minorer, on cherche comme pour $n = 5$ des points fixés par un élément d'ordre $5$ et par un élément d'ordre $4$. Le $5$-cycle $s_1 s_2 s_3 s_4$ correspond à une homographie $\psi$ d'ordre $5$ qui envoie $0 \mapsto 1 \mapsto \infty \mapsto \lambda \mapsto \mu \mapsto 0$ et fixe $\nu$. Une telle homographie est conjuguée à la rotation $z \mapsto \omega z$, où $\omega$ est une racine primitive cinquième de l'unité ; la configuration est celle de $0$ et des cinq racines cinquièmes de l'unité, à une homographie près. Dans nos coordonnées, avec $\omega^4 + \omega^3 + \omega^2 + \omega + 1 = 0$, c'est le point
\[
(\lambda, \mu, \nu) = (\omega^2 + \omega^3,\ 1 + \omega^2 + \omega^3,\ -\omega^4).
\]
Le facteur de $L_6$ y est la dérivée $\psi'(\nu)$, qui vaut $\omega$. Celui de $L$ aussi : les cinq autres points forment un seul cycle, et le produit des dérivées le long de ce cycle est la dérivée de $\psi^5 = \mathrm{id}$, soit $1$. Les coordonnées de ce point et les dénominateurs rencontrés en chemin sont des unités de $\mathbf Z[\omega]$ : il n'y faut aucune hypothèse sur le corps. Seule la conclusion $\omega^m = 1 \Rightarrow 5 \mid m$ demande que $5$ soit inversible. Le $4$-cycle $s_1 s_2 s_3$ correspond, comme pour $n = 5$, à $z \mapsto (z + 1)/(1 - z)$, qui fixe $i$ et $-i$ ; il fixe donc le point $(-1, -i, i)$. Le facteur de $L_6$ y vaut $i$. Celui de $L$ vaut $i \cdot (-i) = 1$, car les dérivées aux deux points fixes se compensent.

\begin{encadre}
\begin{contrexemple}[page 70, colonne $n = 6$, pour $L$ : le \q{$20\,?$} n'est pas le meilleur exposant\pisteresolue{146-equivariant-trivialising-exponents}]\label{ce:146-cinq}
Soit $K$ un corps où $5$ est inversible et qui contient une racine $\omega$ de $\omega^4 + \omega^3 + \omega^2 + \omega + 1$. La puissance $m$-ième du cocycle $c_L$ de $L$ sous $\mathfrak S_6$ est le cobord d'une fonction sans zéro sur $M_{0,6}(K)$ si et seulement si $5 \mid m$. Pour $m = 5$ on peut prendre
\[
h = \bigl(\lambda\mu\nu(1 - \lambda)(1 - \mu)(1 - \nu)(\lambda - \mu)(\lambda - \nu)(\mu - \nu)\bigr)^2.
\]
Le meilleur exposant pour $L$ est donc $5$, et non $20$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Sur les générateurs, $c_L(s)^5 = h(sx)/h(x)$ se vérifie directement. Par exemple pour $s_2$, le produit $H$ des neuf unités vérifie $H(s_2 x)/H(x) = \pm 1/((\lambda - 1)(\mu - 1)(\nu - 1))^5$ : pour $x = \lambda$, le facteur $\lambda - 1$ vient de l'image de $\lambda$, de celle de $1 - \lambda$, des images des deux différences où $\lambda$ figure, et du facteur $1 - \lambda$ de $H(x)$. Au carré, on trouve $c_L(s_2)^5$. Les mots en suivent par la règle de cocycle. Au point fixé par $s_1 s_2 s_3 s_4$, le second membre vaut $1$ et le cocycle vaut $\omega$, d'où $\omega^m = 1$ et $5 \mid m$.
\end{proof}

\noindent\emph{L'idée.} Pour $L_6$, les points fixes donnent les facteurs $\omega$ et $i$, d'où $20 \mid m$. Le système linéaire a une solution dès $m = 10$, mais avec un signe $-1$ qu'aucune constante ne corrige : il faut passer au carré, et l'ordre est $20$, sans le facteur~$3$ du $60$ de la page.

\begin{encadre}
\begin{contrexemple}[page 70, colonne $n = 6$, pour $L_i$ : le \q{$60\,?$} n'est pas le meilleur exposant\pisteresolue{146-equivariant-trivialising-exponents}]\label{ce:146-vingt}
Soit $K$ un corps où $2$ et $5$ sont inversibles, qui contient $i$ avec $i^2 = -1$ et une racine $\omega$ de $\omega^4 + \omega^3 + \omega^2 + \omega + 1$. La puissance $m$-ième du cocycle $c_6$ de $L_6$ sous $\mathfrak S_5$ est le cobord d'une fonction sans zéro sur $M_{0,6}(K)$ si et seulement si $20 \mid m$. Pour $m = 20$ on peut prendre $h = g^2$, avec $g$ ci-dessus. Le meilleur exposant pour $L_i$ est donc $20$, et non $60$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Sur les générateurs, $c_6(s)^{10} = -g(sx)/g(x)$, d'où $c_6(s)^{20} = g(sx)^2/g(x)^2$, et les mots en suivent. Au point fixé par $s_1 s_2 s_3 s_4$, le cocycle vaut $\omega$, d'où $5 \mid m$ ; au point $(-1, -i, i)$, fixé par $s_1 s_2 s_3$, il vaut $i$, d'où $4 \mid m$.
\end{proof}

Les deux valeurs de la page sont des exposants qui trivialisent, puisque $5 \mid 20$ et $20 \mid 60$, mais aucune n'est la plus petite. L'ordre $3$, que suggère le $60 = 3 \cdot 20$ de la page, n'apparaît pas : comme $c_6^{20}$ est un cobord, le facteur $f$ en un point fixé par un $3$-cycle vérifie $f^{20} = 1$ et $f^3 = 1$, donc $f = 1$. Sur les trois colonnes, $L$ est d'ordre $n - 1$ et $L_i$ d'ordre $(n - 1)(n - 2)$, le nombre de la première ligne du tableau.\footnote{Le groupe lui-même est connu : $H^1(\mathfrak S_n, \mathcal O(M_{0,n})^*) = \mathrm{Pic}\,[M_{0,n}/\mathfrak S_n]$ est cyclique d'ordre $2(n - 1)$ pour $n$ pair en caractéristique ne divisant pas $n$ (Gorchinskiy--Viviani \cite[th.~3.6]{gorchinskiyviviani2008} ; Arsie--Vistoli \cite[th.~5.1]{arsievistoli2004} calculent le groupe de Picard du champ des courbes hyperelliptiques, dont celui-ci est un sous-groupe d'indice $1$ ou $2$) ; les ordres de $L$ et des $L_i$ en découlent, mais ne sont énoncés pour ces fibrés dans aucun texte trouvé.}

\begin{sloppypar}
\noindent Vérifié au niveau des cocycles (\texttt{act6\_U6}, \texttt{cL6\_pow\_five}, \texttt{c6\_pow\_ten}, \texttt{fix\_five}, \texttt{fix\_four6}, \texttt{coboundary\_cL6\_iff}, \texttt{coboundary\_c6\_iff}), avec les mots en $s_1, \ldots, s_5$ comme pour $n = 5$ (\texttt{wAct}, \texttt{wCoc}). Les relations de Coxeter de $\mathfrak S_6$ pour ces substitutions et ces facteurs sont démontrées ci-dessous (énoncé \q{relations de Coxeter}). Ne sont pas démontrées en Lean la dérivation des facteurs à partir des homographies, et la résolution du système linéaire, dont Lean ne vérifie que la solution.
\end{sloppypar}

\noindent\emph{Les relations de Coxeter.} Les substitutions et les facteurs n'ont été donnés que sur les transpositions adjacentes, et les énoncés ci-dessus portent sur les mots. Pour qu'ils portent sur le groupe, il faut que deux mots qui représentent la même permutation aient même substitution et même facteur, c'est-à-dire que les générateurs vérifient les relations de Coxeter.

\begin{encadre}
\begin{enonce}[De l'édition : relations de Coxeter\pisteresolue{146-equivariant-trivialising-exponents}]
Sur tout corps $K$, les quatre familles de générateurs ci-dessus --- $s_1, \ldots, s_4$ avec $c_L$ et $s_1, s_2, s_3$ avec $c_5$ sur $M_{0,5}(K)$, $s_1, \ldots, s_5$ avec $c_L$ et $s_1, \ldots, s_4$ avec $c_6$ sur $M_{0,6}(K)$ --- vérifient les relations de Coxeter de type $A$ :
\[
s_i^2 = 1, \qquad s_i s_j s_i = s_j s_i s_j \ (|i - j| = 1), \qquad s_i s_j = s_j s_i \ (|i - j| \geq 2),
\]
pour la substitution et pour le facteur composé par la règle de cocycle. Les applications $(x, t) \mapsto (s_i x, c(s_i)(x)\, t)$ du fibré trivial $M_{0,n}(K) \times K$ définissent donc une action du groupe de Coxeter de type $A_{n-1}$, et la substitution et le facteur d'un mot ne dépendent que de son image dans ce groupe.
\end{enonce}
\end{encadre}

\begin{proof}
Chaque relation est une identité entre fractions rationnelles, à vérifier sur $M_{0,n}(K)$. Le calcul direct bute sur les dénominateurs emboîtés : dans $s_3 s_3$, par exemple, apparaît $1/\bigl((1 - \lambda) - \mu(\lambda - 1)/(\lambda - \mu)\bigr)$, dont il faut savoir qu'il ne s'annule pas. On nomme donc les points intermédiaires : pour $s_i s_j s_i = s_j s_i s_j$, on pose $q = s_i x$, $r = s_j q$, $q' = s_j x$, $r' = s_i q'$, qui sont dans $M_{0,n}(K)$ puisque les substitutions le préservent. L'identité, écrite en $r$ et $r'$, n'a pour dénominateurs que leurs coordonnées et leurs différences, non nulles ; on les chasse, on remplace $r$ et $r'$ par leurs expressions en $q$ et $q'$, on chasse de nouveau, puis on descend à $x$, où il reste une identité polynomiale. Les relations entraînent $(s_i s_j)^3 = 1$ et $(s_i s_j)^2 = 1$ dans le monoïde des applications du fibré, ce qui est la présentation du groupe de Coxeter de type $A_{n-1}$. Que ce groupe soit $\mathfrak S_n$ est classique.
\end{proof}

\begin{sloppypar}
\noindent Vérifié dans \href{\leanblob/AlgebraicGeometry/Folder146.lean}{\texttt{Folder146.\allowbreak{}lean}} : \texttt{CoxRel} pour les relations sur les générateurs, \texttt{coxRel\_cL}, \texttt{coxRel\_c5}, \texttt{coxRel\_cL6}, \texttt{coxRel\_c6} pour les quatre familles, \texttt{CoxRel.isLiftable} et \texttt{CoxRel.lift} pour l'action du groupe de Coxeter (par \texttt{CoxeterSystem.lift} de Mathlib), \texttt{CoxRel.lift\_word} et \texttt{CoxRel.wAct\_eq} pour le passage des mots au groupe. Mathlib n'identifie pas le groupe de Coxeter de type $A_{n-1}$ à $\mathfrak S_n$ ; ce dernier pas n'est pas formalisé.
\end{sloppypar}

Le tableau~\ref{tab:146-exposants} met en regard les valeurs de la page et les ordres calculés.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lccc@{}}
\toprule
& $n = 4$ & $n = 5$ & $n = 6$ \\
\midrule
$L$, page~70 & $3$ & $12\,?$ & $20\,?$ \\
$L$, ordre calculé, $n - 1$ & $3$ & $\mathbf 4$ & $\mathbf 5$ \\
\addlinespace
$L_i$, page~70 & $6$ & $12\,?$ & $60\,?$ \\
$L_i$, ordre calculé, $(n - 1)(n - 2)$ & $6$ & $12$ & $\mathbf{20}$ \\
\midrule
statut & Lean & Lean & Lean \\
& th.~\ref{thm:146-six}, \ref{thm:146-trois} & th.~\ref{thm:146-douze}, c.-ex.~\ref{ce:146-quatre} & c.-ex.~\ref{ce:146-cinq}, \ref{ce:146-vingt} \\
\bottomrule
\end{tabular}
\caption{Le tableau de la page~70 et les ordres calculés. En gras, les valeurs qui diffèrent de celles de la page ; les points d'interrogation sont ceux du manuscrit.}
\label{tab:146-exposants}
\end{table}

\subsection*{Tous les $n$}

Les trois colonnes suggèrent une règle : $n - 1$ pour $L$ et $(n - 1)(n - 2)$ pour $L_i$. Elle se démontre pour tout $n$, à condition de changer de modèle. Les coordonnées normalisées des colonnes précédentes, où trois points sont envoyés en $0$, $1$ et $\infty$, obligent à écrire une homographie de renormalisation par permutation, et leur forme dépend de $n$. Le modèle homogène évite cette étape.

Un point de $\mathbb P^1(K)$ est un vecteur non nul $v = (v_1, v_2)$ de $K^2$, à un scalaire près. Deux vecteurs donnent le même point si et seulement si leur crochet $[v\,w] = v_1 w_2 - v_2 w_1$ est nul. Une configuration de $n$ points distincts est donc une famille $v_1, \ldots, v_n$ de vecteurs dont tous les crochets $[v_i\,v_j]$, $i \neq j$, sont non nuls. Une fonction sur $M_{0,n}(K)$ est une fonction de la configuration invariante par $\mathrm{GL}_2(K)$ et par le changement de chaque $v_i$ en un multiple. La droite tangente à $\mathbb P^1$ au point $\langle v\rangle$ est $\mathrm{Hom}(\langle v\rangle, K^2/\langle v\rangle)$, isomorphe à $\langle v\rangle^{\otimes -2} \otimes \det K^2$. Une section partout non nulle de $L_i^{\otimes m}$ devient ainsi, quitte à l'inverser, une fonction sans zéro qui est multipliée par $t^{2m}$ quand $v_i$ est multiplié par $t$, qui ne change pas quand on multiplie les autres vecteurs, et qui est multipliée par $\det(g)^m$ sous $g \in \mathrm{GL}_2(K)$. Pour $L = L_1 \otimes \cdots \otimes L_n$, les poids sont $t_i^{2m}$ pour chaque vecteur et $\det(g)^{mn}$. Trivialiser $L^{\otimes m}$ de façon compatible au groupe symétrique, c'est trouver une telle fonction invariante par toute renumérotation des points ; pour $L_n$, invariante par les renumérotations qui fixent le $n$-ième point. Comme dans les colonnes précédentes, la fonction n'est pas supposée régulière.

\noindent\emph{L'idée.} Les fonctions qui trivialisent se fabriquent avec les crochets $[v_i\,v_j]$, dont les poids se comptent : le carré du produit de Vandermonde a exactement ceux de $L^{\otimes(n-1)}$, et un quotient de produits de crochets ceux de $L_n^{\otimes(n-1)(n-2)}$. Pour la minoration, une configuration qu'une matrice $\mathrm{diag}(\omega, 1)$ ou $\mathrm{diag}(\zeta, 1)$ fait tourner en la renumérotant oblige le poids de cette matrice à valoir~$1$, comme les points fixes des colonnes précédentes.

\begin{encadre}
\begin{theoreme}[énoncé de l'édition, d'après le tableau de la page 70\pisteresolue{146-equivariant-trivialising-exponents}]\label{thm:146-general}
Soit $n \geq 3$ et soit $K$ un corps qui contient une racine primitive $(n - 1)$-ième de l'unité $\omega$ et une racine primitive $(n - 2)$-ième de l'unité $\zeta$. Dans le modèle homogène :
\begin{enumerate}
\item $L^{\otimes m}$ se trivialise de façon compatible à $\mathfrak S_n$ si et seulement si $n - 1$ divise $m$ (pour cette partie, $n \geq 2$ et seule $\omega$ sert) ;
\item $L_n^{\otimes m}$ se trivialise de façon compatible au stabilisateur $\mathfrak S_{n-1}$ du $n$-ième point si et seulement si $(n - 1)(n - 2)$ divise $m$.
\end{enumerate}
Les fonctions qui trivialisent existent sur tout corps.
\end{theoreme}
\end{encadre}

Pour $n = 4$, $5$ et $6$ on retrouve $3$, $4$, $5$ et $6$, $12$, $20$, les ordres trouvés plus haut dans les coordonnées normalisées.

\begin{proof}
Les fonctions qui trivialisent sont des produits de crochets. Soit $D$ le produit des crochets $[v_i\,v_j]$ sur les couples ordonnés $i \neq j$ ; c'est, au signe près, le carré du produit de Vandermonde $\prod_{i < j}[v_i\,v_j]$, et le carré efface le signe que fait apparaître une permutation. Chaque indice figure dans $2(n - 1)$ facteurs : multiplier $v_i$ par $t_i$ multiplie $D$ par $t_i^{2(n-1)}$, et $g$ le multiplie par $\det(g)^{n(n-1)}$, car $[g v\,g w] = \det(g)\,[v\,w]$. Ce sont les poids de $L^{\otimes (n-1)}$ : $D$ trivialise $L^{\otimes(n-1)}$. Pour $L_n$, notons $p$ le $n$-ième point et $v_1, \ldots, v_k$ les $k = n - 1$ autres, et posons
\[
F = \frac{\bigl(\prod_i [v_i\,p]\bigr)^{2(k-1)}}{D(v_1, \ldots, v_k)}.
\]
Chaque $v_i$ figure $2(k - 1)$ fois au numérateur et $2(k - 1)$ fois au dénominateur, donc son poids est nul ; $p$ a le poids $2k(k - 1)$, et $\det(g)$ l'exposant $2k(k - 1) - k(k - 1) = k(k - 1)$. Ce sont les poids de $L_n^{\otimes k(k-1)}$, avec $k(k - 1) = (n - 1)(n - 2)$. Pour $n = 5$, avec $p = \mu$ et les autres points en $0$, $1$, $\infty$, $\lambda$, on reconnaît en coordonnées affines, au signe près, la fonction $\mu^6(1 - \mu)^6(\lambda - \mu)^6/(\lambda^2(1 - \lambda)^2)$ du théorème~\ref{thm:146-douze}.

Pour la minoration, on cherche des configurations qu'une renumérotation $\sigma$ envoie sur leur image par une matrice $g$ (figure~\ref{fig:146-rotations}). Si $F$ trivialise, $F(v) = F(v \circ \sigma) = F(g v)$, qui vaut $F(v)$ multiplié par le poids de $g$, et ce poids vaut donc $1$. Pour $L$, on prend le point $0$ et les $n - 1$ racines $(n-1)$-ièmes de l'unité, que la matrice $g = \mathrm{diag}(\omega, 1)$, de déterminant $\omega$, fait tourner ; on obtient $\omega^{mn} = 1$, donc $n - 1$ divise $mn$, et comme $n \equiv 1$ modulo $n - 1$, il divise $m$. Pour $L_n$, le $n$-ième point est en $0$. La même configuration donne $\omega^m = 1$, d'où $n - 1 \mid m$. La configuration formée de $0$, de $\infty$ et des racines $(n-2)$-ièmes de l'unité, que $\mathrm{diag}(\zeta, 1)$ fait tourner en fixant $0$ et $\infty$, donne $\zeta^m = 1$, d'où $n - 2 \mid m$. Le vecteur $(1, 0)$ de $\infty$ y est multiplié par $\zeta$, ce qui ne compte pas, car $F$ ne voit pas les multiples des autres points. Comme $n - 1$ et $n - 2$ sont premiers entre eux, leur produit divise $m$.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.45cm, y=1.45cm, >=stealth, every node/.style={font=\small}]
% {0} U mu_5, tournée par z -> omega z
\draw[black!35] (0,0) circle (1);
\foreach \k/\l in {0/1, 1/\omega, 2/\omega^2, 3/\omega^3, 4/\omega^4} { \fill (\k*72:1) circle (2pt); \node at (\k*72:1.28) {$\l$}; }
\fill[piste] (0,0) circle (2.3pt); \node[piste, below=2pt] at (0,0) {$0$};
\draw[->, piste, thick] (0,0) -- (0:0.62) node[right=-1pt] {\footnotesize $v$};
\draw[->, piste, thick, dashed] (0,0) -- (72:0.62) node[above right=-2pt] {\footnotesize $\omega v$};
\draw[->, frise] (8:0.3) arc (8:64:0.3);
\node[align=center] at (0,-1.75) {$\{0\} \cup \mu_5$, tournée par $z \mapsto \omega z$ \\ \footnotesize ($L$, et $L_n$ avec le $n$-ième point en $0$)};
% {0, infini} U mu_4, tournée par z -> zeta z
\begin{scope}[xshift=6.6cm]
\draw[black!35] (0,0) circle (1);
\foreach \k/\l in {0/1, 1/\zeta, 2/\zeta^2, 3/\zeta^3} { \fill (\k*90:1) circle (2pt); \node at (\k*90:1.27) {$\l$}; }
\fill[piste] (0,0) circle (2.3pt); \node[piste, below=2pt] at (0,0) {$0$};
\draw[->, piste, thick] (0,0) -- (0:0.62) node[right=-1pt] {\footnotesize $v$};
\draw[->, piste, thick, dashed] (0,0) -- (90:0.62) node[right=-1pt] {\footnotesize $\zeta v$};
\draw[->, frise] (8:0.3) arc (8:82:0.3);
\fill (1.25,1.15) circle (2pt); \node[right] at (1.25,1.15) {$\infty$, fixe};
\node[align=center] at (0,-1.75) {$\{0, \infty\} \cup \mu_4$, tournée par $z \mapsto \zeta z$ \\ \footnotesize ($L_n$, le $n$-ième point en $0$)};
\end{scope}
\end{tikzpicture}
\caption{Les deux configurations de la minoration, pour $n = 6$. À gauche, $0$ et les $n - 1 = 5$ racines cinquièmes de l'unité ; la matrice $\mathrm{diag}(\omega, 1)$ les fait tourner, ce qui revient à les renuméroter, et fixe $0$. À droite, $0$, $\infty$ et les $n - 2 = 4$ racines quatrièmes de l'unité, que $\mathrm{diag}(\zeta, 1)$ fait tourner en fixant $0$ et $\infty$. Le point $0$, qui porte $L_n$, est fixe, mais son vecteur tangent $v$ tourne avec la figure et devient $\omega v$, ou $\zeta v$ ; une trivialisation compatible à la renumérotation doit donner la même valeur aux deux, et le poids $\det(g)^m$ de la matrice doit valoir~$1$ : $\omega^m = 1$ à gauche, $\zeta^m = 1$ à droite, d'où $5 \mid m$ et $4 \mid m$, donc $20 \mid m$ pour $L_6$.}
\label{fig:146-rotations}
\end{figure}

\begin{sloppypar}
\noindent Vérifié (\texttt{br}, \texttt{Conf}, \texttt{disc}, \texttt{TrivL}, \texttt{TrivLi}, \texttt{disc\_smul}, \texttt{disc\_lin}, \texttt{disc\_perm}, \texttt{trivL\_of\_dvd}, \texttt{trivLi\_of\_dvd}, \texttt{dvd\_of\_trivL}, \texttt{dvd\_of\_trivLi}, \texttt{trivL\_iff}, \texttt{trivLi\_iff}). Ne sont pas démontrés en Lean : le dictionnaire entre fibrés en droites équivariants sur $M_{0,n}$ et fonctions de poids sur les configurations, et le fait que le groupe de Picard équivariant soit le $H^1$ des unités. Mathlib n'a pas les espaces de modules $M_{0,n}$.
\end{sloppypar}

Pour $n$ pair, ces ordres sont dans la littérature. Edidin et Hu, partant de la description de Pernice \cite{pernice2022}, qu'ils présentent par un sous-groupe de Borel, décrivent $[M_{0,2g+2}/\mathfrak S_{2g+1}]$ comme le champ des formes binaires de degré $2g+2$ munies d'une racine marquée, et calculent son anneau de Chow entier sur un corps algébriquement clos de caractéristique ne divisant pas $2g+2$ : $\mathbf Z[l]/(2g(2g+1)\,l)$ pour $g \geqslant 2$ \cite[théorème~1.3]{edidinhu2025}. Le groupe de Picard est donc cyclique d'ordre $(n-1)(n-2)$ pour $n = 2g+2 \geqslant 6$. Leur générateur $l$ est la classe d'un caractère d'un tore ; comme $L_n$ y est d'ordre $(n-1)(n-2)$, il engendre aussi ce groupe, ce qu'ils n'énoncent pas. Pour $n = 4$, $M_{1,1}$ est une gerbe en $\mu_2$ au-dessus de $[M_{0,4}/\mathfrak S_3]$, et $\operatorname{Pic}(M_{1,1}) = \mathbf Z/12$ \cite{mumford1965,fultonolsson2010} donne l'ordre~$6$. Pour $n$ impair, en particulier pour la colonne $n = 5$ de la page, aucun énoncé imprimé n'avait été trouvé avant celui de Planat, plus bas, et D.~Edidin confirme que leur article ne traite que le cas pair et qu'il ne connaît pas de référence pour le cas impair~\cite{edidin2026}. Les nombres, eux, sont connus en topologie, comme Michel Planat l'a signalé : l'abélianisé du groupe modulaire de la sphère à $n$ points marqués, dont le dernier est fixé, est $\mathbf Z/(n-1)(n-2)$ \cite[lemme~2.2]{bigelowbudney2001}. La comparaison avec le groupe de Picard algébrique n'est pas faite ici. Un argument par tranches donne pourtant le même ordre pour tout $n$, en caractéristique~$0$ : on place le $n$-ième point à l'infini, ce qui laisse le groupe affine agir sur les polynômes unitaires sans racine multiple de degré $m = n-1$ ; on impose ensuite aux racines d'être de somme nulle, et il reste $\mathbb G_m$, de poids $2, \ldots, m$ sur les coefficients. Le discriminant, irréductible et de poids $m(m-1)$, donne $\operatorname{Pic}[M_{0,n}/\mathfrak S_{n-1}] \cong \mathbf Z/(n-1)(n-2)$, engendré par la droite tangente au point à l'infini~\cite{huatangent}. Le théorème~70.7 en est la contrepartie dans le modèle homogène, le seul que Lean vérifie. Depuis, M.~Planat a démontré l'énoncé pour tout $n \geqslant 3$, sur toute base $S$ noethérienne, régulière et intègre \cite[théorème~1]{planat2026} : $\operatorname{Pic}[M_{0,n,S}/\mathfrak S_{n-1}] = \operatorname{Pic}(S) \oplus \mathbf Z/N$, le facteur cyclique étant engendré par $L_n$, avec $N = (n-1)(n-2)$ si $2$ n'est pas nul sur $S$, et $N = (n-1)(n-2)/2$ s'il l'est. En caractéristique~$2$, $L_4$ est donc d'ordre~$3$, et le~$6$ du tableau y deviendrait~$3$. L'arithmétique de son théorème~1 et de sa table~1, les identifications des groupes de Picard étant admises, est vérifiée en Lean dans GrothendieckArchivesProofs (demande de fusion~\#106, fusionnée le 13~décembre 2026, commit \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/commit/e592be3edc23230594a3b24297e5727062deb418}{\texttt{e592be3}}).

\subsection*{Les deux modèles s'accordent}

Les colonnes $n = 4$, $5$, $6$ ont été traitées par des cocycles en coordonnées normalisées, la règle générale par des fonctions de poids sur des configurations. Les deux calculs donnent les mêmes ordres, mais rien ne disait encore qu'ils parlent du même objet. On le vérifie ici en restreignant le modèle homogène aux configurations normalisées.

\noindent\emph{Restreindre.} Pour $n = 5$, la configuration normalisée de $(\lambda, \mu)$ est la famille de vecteurs
\[
(0, 1),\ (1, 1),\ (1, 0),\ (\lambda, 1),\ (\mu, 1),
\]
qui représente les points $0$, $1$, $\infty$, $\lambda$, $\mu$. Une fonction $F$ de poids, qui trivialise $L^{\otimes m}$ dans le modèle homogène, donne par restriction une fonction sans zéro sur $M_{0,5}(K)$,
\[
h(\lambda, \mu) = F\bigl((0,1), (1,1), (1,0), (\lambda,1), (\mu,1)\bigr).
\]
 La question est de savoir comment $h$ change sous les générateurs $s_1, \ldots, s_4$.

\noindent\emph{Un générateur.} Prenons $s_3$, qui échange les étiquettes de $\infty$ et de $\lambda$. Après échange, les trois premiers points sont $0$, $1$, $\lambda$, et la substitution de renormalisation est l'homographie $g(z) = (1 - \lambda)z/(z - \lambda)$, qui les envoie sur $0$, $1$, $\infty$ ; elle envoie le nouveau quatrième point, $\infty$, sur $1 - \lambda$, et $\mu$ sur $\mu(\lambda - 1)/(\lambda - \mu)$. C'est la substitution $s_3$ de la colonne $n = 5$. En vecteurs, $g$ est la matrice $\begin{pmatrix} 1 - \lambda & 0 \\ 1 & -\lambda \end{pmatrix}$, de déterminant $\lambda(\lambda - 1)$, et elle envoie chaque vecteur de la configuration renumérotée sur un multiple du vecteur normalisé correspondant : $(0, 1) \mapsto (0, -\lambda)$, $(1, 1) \mapsto (1 - \lambda)(1, 1)$, $(\lambda, 1) \mapsto \lambda(1 - \lambda)(1, 0)$, $(1, 0) \mapsto (1 - \lambda, 1)$ et $(\mu, 1) \mapsto (\mu - \lambda)\bigl(\mu(1 - \lambda)/(\mu - \lambda), 1\bigr)$. Les poids de $F$ donnent
\[
h(s_3(\lambda, \mu)) = \Bigl(\bigl(\textstyle\prod_i t_i\bigr)^2 \det(g)^5\Bigr)^m\, h(\lambda, \mu),
\qquad \prod_i t_i = \frac{-1}{\lambda^2(1-\lambda)^2(\mu - \lambda)},
\]
où les $t_i$ sont les inverses des multiples ci-dessus, et l'invariance de $F$ par renumérotation absorbe l'échange. Le facteur vaut $\lambda(\lambda - 1)/(\lambda - \mu)^2$ : c'est exactement le facteur de $s_3$ sur $L$ dans la colonne $n = 5$. Les autres générateurs se traitent de même, avec des matrices plus simples. Pour $L_5$, seul le cinquième vecteur porte un poids, et le facteur devient $t_5^2 \det(g)$, qui redonne le cocycle de $L_5$.

\begin{encadre}
\begin{enonce}[De l'édition : accord des deux modèles\pisteresolue{146-equivariant-trivialising-exponents}]
Pour $n = 4$, $5$, $6$, sur tout corps $K$, une trivialisation de $L^{\otimes m}$ (resp.\ de $L_n^{\otimes m}$ sous le stabiliseur du $n$-ième point) dans le modèle homogène se restreint aux configurations normalisées en une fonction sans zéro $h$ dont le cobord est la puissance $m$-ième du cocycle des coordonnées normalisées : $\mathrm{sgn}\,g \cdot g'(\lambda)$ et $g'(\lambda)$ pour $n = 4$, les cocycles de $L$ et de $L_5$ pour $n = 5$, ceux de $L$ et de $L_6$ pour $n = 6$. Sous les hypothèses sur $K$ des colonnes, les deux conditions sont équivalentes.
\end{enonce}
\end{encadre}

\begin{proof}
Pour chaque générateur, on écrit la matrice de renormalisation et les multiples, comme pour $s_3$ ci-dessus, et l'on vérifie que $(\prod_i t_i)^2 \det(g)^n$, resp.\ $t_n^2\det(g)$, est le facteur du cocycle ; pour $n = 4$, on le fait pour les six éléments de $\mathfrak S_3$. La relation de cobord passe des générateurs aux mots par la règle de cocycle. Pour la réciproque, une puissance $m$-ième du cocycle qui est un cobord force $m$ à être multiple de l'ordre calculé dans la colonne, et la fonction de poids de l'énoncé général trivialise alors $L^{\otimes m}$ ou $L_n^{\otimes m}$.
\end{proof}

La réciproque passe donc par les nombres, non par la construction : on ne prolonge pas $h$ en une fonction de poids sur toutes les configurations. Le sens direct suffit à relier les deux calculs : toute trivialisation du modèle homogène en donne une des cocycles normalisés, par simple restriction.

\begin{sloppypar}
\noindent Vérifié dans \href{\leanblob/AlgebraicGeometry/Folder146.lean}{\texttt{Folder146.\allowbreak{}lean}} : \texttt{trivL\_step} et \texttt{trivLi\_step} pour le changement d'une fonction de poids sous une renormalisation, \texttt{cob\_of\_trivL} et \texttt{cob\_of\_trivLi} pour la restriction, \texttt{step4}, \texttt{step5}, \texttt{step5i}, \texttt{step6} et \texttt{step6i} pour les matrices et les multiples, \texttt{coboundary\_derL\_of\_trivL}, \texttt{coboundary\_der\_of\_trivLi}, \texttt{coboundary\_cL\_of\_trivL}, \texttt{coboundary\_c5\_of\_trivLi}, \texttt{coboundary\_cL6\_of\_trivL} et \texttt{coboundary\_c6\_of\_trivLi} pour le sens direct, et \texttt{trivL\_four\_iff}, \texttt{trivLi\_four\_iff}, \texttt{trivL\_five\_iff}, \texttt{trivLi\_five\_iff}, \texttt{trivL\_six\_iff}, \texttt{trivLi\_six\_iff} pour l'équivalence. Le dictionnaire avec les fibrés équivariants reste hors de portée.
\end{sloppypar}
\section[Cote 140-1 : le groupe $H^1(U_{0,3}, \mathfrak S_3; \mathbf G_m)$]{Cote 140-1 : le groupe $H^1(U_{0,3}, \mathfrak S_3; \mathbf G_m)$\protect\verifie{AlgebraicGeometry/Folder140_1}}\label{sec:140-1}

\rubrique{Le feuillet} La cote 140-1, brouillon de la \emph{Longue Marche}, trente-six pages que l'inventaire date \q{[à partir de 1978-à partir de 1982]}, encadre page~22 un lemme : pour $S$ régulier intègre, $\mathrm{Pic}(S) = 0$, de caractéristique générique $\neq 2$, le groupe $H^1(U_{0,3}, \mathfrak S_3; \mathbf G_m)$ des $\mathbf G_m$-torseurs $\mathfrak S_3$-équivariants sur $U_{0,3} = \mathbf P^1 - \{0, 1, \infty\}$ est $\mathbf Z/6$, engendré par $\mathcal O(1)$, et $\mathbf Z/3$ en caractéristique générique~$2$ (\lot{140-1}{2}{22}). Cette dernière clause repose sur l'insertion \q{pt.~gén.}, lue par une passe machine que personne n'a encore vérifiée. Une note marginale le majore par deux suites exactes : $H^1$ équivariant $= H^1(\mathfrak S_3, \mathcal O(U_{0,3})^*)$, et $0 \to \mathcal O(S)^* \to \mathcal O(U_{0,3})^* \to V(J) \to 0$, où $V(J) = \mathrm{Ker}(\mathbf Z^J \to \mathbf Z)$ est le groupe des diviseurs des unités, $J$ l'ensemble des trois points retirés. Les calculs de $H^1(\mathfrak S_3, \cdot)$ qui concluent ne sont pas sur la page ; la lecture les ajoute.

\rubrique{Conventions} $H^1$ est la cohomologie des groupes de mathlib, $H^1(G, M)$ pour la représentation de $G$ sur un groupe abélien $M$ ; Lean l'identifie aux cocycles modulo les cobords. Le groupe $\mathcal O(S)^*$ est remplacé par les unités $k^*$ d'un anneau intègre, avec l'action triviale.

\rubrique{Énoncés} \emph{L'idée.} La suite exacte longue de $0 \to k^* \to M \to V(J) \to 0$ place $H^1(\mathfrak S_3, M)$ entre $H^1(\mathfrak S_3, k^*)$ et $H^1(\mathfrak S_3, V(J))$, d'où un ordre qui divise le produit des deux. Le premier est formé des morphismes $\mathfrak S_3 \to k^*$, qui passent par la signature : c'est $\mu_2(k)$, trivial si $2 = 0$. Le second, par $0 \to V(J) \to \mathbf Z^J \to \mathbf Z \to 0$ et $H^1(\mathfrak S_3, \mathbf Z^J) = 0$, est le quotient de $\mathbf Z$ par l'image des invariants $\mathbf Z(1, 1, 1)$, soit $\mathbf Z/3$.

\begin{encadre}
\begin{theoreme}[énoncé de l'édition, d'après la note marginale de la page 22]\label{thm:140-1-majoration}
On a $H^1(\mathfrak S_3, V(J)) \simeq \mathbf Z/3$ et $H^1(\mathfrak S_3, k^*) \simeq \mu_2(k)$. Pour toute extension de $\mathfrak S_3$-modules $0 \to k^* \to M \to V(J) \to 0$, l'ordre de $H^1(\mathfrak S_3, M)$ divise~$6$, et divise~$3$ si $2 = 0$ dans~$k$.
\end{theoreme}
\end{encadre}

\noindent Vérifié tel quel (\texttt{H1\_VJ}, \texttt{card\_H1\_VJ}, \texttt{card\_H1\_triv}, \texttt{card\_mu2\_dvd}, \texttt{card\_H1\_dvd}). La classe d'un cocycle $f$ à valeurs dans $V(J)$ est $\sum_j m_j \bmod 3$, où $m_j = -f(\tau_j)_j$, $\tau_j$ la transposition de $0$ et~$j$ : c'est la forme explicite de $H^1(\mathfrak S_3, \mathbf Z^J) = 0$ et du bord $\mathbf Z \to H^1(\mathfrak S_3, V(J))$.

La majoration ne dit pas encore que le groupe vaut $\mathbf Z/6$ : il faut une classe d'ordre exactement~$6$. La page~24 la cherche du côté de $\mathcal O(1)$. On en prend ici une autre, plus facile à manier, la classe du fibré tangent, et l'on travaille dans un modèle explicite des unités.

Sur un corps $k$, les unités de $U_{0,3} = \mathrm{Spec}\, k[\lambda, 1/\lambda, 1/(1-\lambda)]$ sont les $c\,\lambda^a(1-\lambda)^b$, $c \in k^*$, $a, b \in \mathbf Z$. On les code par le couple $(c, v)$, où $v = (a, b, -a-b) \in V(J)$ est le diviseur sur les points $0$, $1$, $\infty$. Une permutation $\sigma$ de ces trois points est induite par une unique substitution anharmonique, et $\sigma$ envoie $f$ sur $f \circ h$, où $h$ est la substitution qui induit $\sigma^{-1}$. Sur le diviseur, l'action permute les coordonnées. Sur la constante, elle fait apparaître des signes : par exemple $\lambda/(\lambda - 1) = -\lambda(1-\lambda)^{-1}$, de sorte que composer $\lambda^a$ avec cette substitution multiplie la constante par $(-1)^a$. C'est ce signe qui rend l'extension $0 \to k^* \to \mathcal O(U_{0,3})^* \to V(J) \to 0$ de la note marginale non scindée en général. Lean définit ce module, sur un anneau intègre~$k$, par cette formule, et vérifie sur un corps que son action est celle des substitutions : évaluées en un point $x$ de $U(k)$, les images de $\lambda$ et de $1 - \lambda$ par $\sigma$ valent $h(x)$ et $1 - h(x)$, et les constantes sont fixes.

La figure~\ref{fig:140-1-reseau} montre le réseau $V(J)$ des diviseurs d'unités, dessiné dans le plan $a + b + c = 0$ de $\mathbf Z^J$. Les six diviseurs les plus courts sont ceux de $\lambda$, $1 - \lambda$, $\lambda/(\lambda - 1)$ et de leurs inverses ; $\mathfrak S_3$ agit par les symétries d'axes les trois droites en tirets, une par transposition. Le $\mathfrak S_3$-module $V(J)$ ne voit pas les constantes : le signe de $\lambda/(\lambda - 1) = -\lambda(1 - \lambda)^{-1}$, que le modèle garde, est invisible sur le dessin, et c'est lui qui porte la partie d'ordre~$2$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.95cm, y=0.95cm, >=stealth, every node/.style={font=\small}]
\foreach \p in {(2.598,-1.50), (0.000,-3.00), (0.866,-1.50), (1.732,0.00), (2.598,1.50), (-0.866,-1.50), (0.866,1.50), (-2.598,-1.50), (-1.732,0.00), (-0.866,1.50), (0.000,3.00), (-2.598,1.50)} \fill[black!35] \p circle (1.3pt);
\draw[dashed, black!50] (0,0)+(30:-3.6) -- +(30:3.6) node[right] {$1/\lambda$, $(0\ \infty)$};
\draw[dashed, black!50] (0,0)+(-30:-3.6) -- +(-30:3.6) node[right] {$1 - \lambda$, $(0\ 1)$};
\draw[dashed, black!50] (0,-3.4) -- (0,3.4) node[above] {$\lambda/(\lambda - 1)$, $(1\ \infty)$};
\fill (0,0) circle (1.6pt);
\draw[->, thick] (0,0) -- (-0.866,1.5) node[above left] {$\lambda$};
\draw[->, thick] (0,0) -- (0.866,-1.5) node[below right] {$\lambda^{-1}$};
\draw[->, thick] (0,0) -- (-1.732,0) node[left] {$1 - \lambda$};
\draw[->, thick] (0,0) -- (1.732,0) node[right] {$(1 - \lambda)^{-1}$};
\draw[->, thick] (0,0) -- (0.866,1.5) node[above right] {$\frac{\lambda}{\lambda - 1}$};
\draw[->, thick] (0,0) -- (-0.866,-1.5) node[below left] {$\frac{\lambda - 1}{\lambda}$};
\end{tikzpicture}
\caption{Le réseau $V(J) = \operatorname{Ker}(\mathbf Z^J \to \mathbf Z)$, $J = \{0, 1, \infty\}$, et les six unités de diviseur minimal : $\operatorname{div} \lambda = [0] - [\infty]$, $\operatorname{div}(1 - \lambda) = [1] - [\infty]$, $\operatorname{div} \frac{\lambda}{\lambda - 1} = [0] - [1]$. Chaque transposition, induite par la substitution indiquée, agit par la symétrie d'axe la droite en tirets correspondante.}
\label{fig:140-1-reseau}
\end{figure}

\noindent\emph{La classe tangente.} Le cocycle $\sigma \mapsto (h^{-1})'(\lambda)$, $h$ comme ci-dessus, décrit l'action de $\mathfrak S_3$ sur la droite tangente au point mobile ; c'est le cocycle de la cote~146 (§\,\ref{sec:146}). Dans le modèle, sa constante est la signature de $\sigma$ et son diviseur est $2[\infty] - 2[\sigma(\infty)]$. Par exemple, pour $h = 1/\lambda$, qui échange $0$ et $\infty$, on trouve $-\lambda^{-2}$.

\noindent\emph{L'idée.} L'ordre du groupe divisant~$6$, il suffit d'une classe d'ordre exactement~$6$. Le diviseur de la classe tangente engendre $H^1(\mathfrak S_3, V(J)) = \mathbf Z/3$, d'où la partie d'ordre~$3$. Sa constante est la signature : sur la transposition de $0$ et de $1$, qui ne fait apparaître aucun signe sur les cobords, elle vaut $-1$, d'où la partie d'ordre~$2$ dès que $-1 \neq 1$.

\begin{encadre}
\begin{theoreme}[énoncé de l'édition, pour la page 24]\label{thm:140-1-valeur}
Soit $k$ un anneau intègre. Si $2 \neq 0$ dans $k$, le groupe $H^1(\mathfrak S_3, \mathcal O(U_{0,3})^*)$ du modèle est cyclique d'ordre~$6$, engendré par la classe tangente. Si $2 = 0$, il est cyclique d'ordre~$3$, engendré par la même classe.
\end{theoreme}
\end{encadre}

\begin{proof}
L'ordre du groupe divise $6$, et $3$ si $2 = 0$, par le théorème~\ref{thm:140-1-majoration}. Il suffit de voir que si $m$ fois la classe tangente est nulle, alors $3 \mid m$, et $2 \mid m$ quand $2 \neq 0$. Supposons $m\,c = \delta(x)$, où $c$ est le cocycle tangent et $x$ une unité. Le diviseur de $c$ vaut $-2$ fois le cobord de $[\infty]$ dans $\mathbf Z^J$ ; avec la description de $H^1(\mathfrak S_3, V(J)) = \mathbf Z/3$ par la somme des potentiels, sa classe est $-2 \equiv 1 \pmod 3$, un générateur. Comme $m\,c$ est un cobord, son image $m$ est nulle dans $\mathbf Z/3$. Prenons ensuite pour $\sigma$ la transposition de $0$ et~$1$, induite par $h = 1 - \lambda$. Elle fixe $\infty$, et l'action de $\sigma$ sur la constante d'une unité ne fait apparaître aucun signe. La constante de $\sigma(x) - x$ vaut donc~$1$, alors que celle de $m\,c(\sigma)$ vaut $(-1)^m$. Si $2 \neq 0$, on a $-1 \neq 1$, et $m$ est pair.
\end{proof}

La minoration n'utilise ni racine de $\zeta^2 - \zeta + 1$ ni l'hypothèse $3 \neq 0$ : la caractéristique~$3$ est couverte, comme la lecture l'annonce. Dans la cote~146, l'ordre $6$ du même cocycle se lit aux points fixes $-1$ et $\zeta$ ; ici la partie d'ordre~$3$ se lit sur le diviseur et la partie d'ordre~$2$ sur la constante.

\begin{sloppypar}
\noindent Vérifié dans le modèle (\texttt{card\_H1\_units\_dvd}, \texttt{dvd\_of\_zsmul\_tan}, \texttt{H1\_units}, \texttt{H1\_units\_char\_two}) ; le modèle est comparé aux substitutions et aux dérivées de la cote~146 par \texttt{ev\_smul\_lam}, \texttt{ev\_smul\_lam'}, \texttt{smul\_incl} et \texttt{ev\_tan}. Que les unités de $U_{0,3}$ soient celles du modèle est le calcul classique des unités de $k[\lambda, 1/\lambda, 1/(1-\lambda)]$ ; il est démontré ci-dessous.
\end{sloppypar}

\noindent\emph{L'idée.} Dans $k[\lambda]$, $\lambda$ et $1 - \lambda$ sont deux premiers qui ne se divisent pas l'un l'autre. Une unité de $A$ est, au dénominateur près, un diviseur d'une puissance de $\lambda(1 - \lambda)$, donc, à une constante près, un produit de puissances de ces deux premiers. Sur un corps, $A$ est un localisé d'un anneau principal, donc factoriel, et son groupe de Picard est nul.

\begin{encadre}
\begin{theoreme}[calcul classique, ajouté par l'édition]\label{thm:140-1-unites}
Soit $k$ un anneau intègre et $A = k[\lambda, 1/\lambda, 1/(1-\lambda)]$, le localisé de $k[\lambda]$ en $\lambda(1-\lambda)$. L'application $(c, a, b) \mapsto c\,\lambda^a(1-\lambda)^b$ est un isomorphisme de $k^* \times \mathbf Z \times \mathbf Z$ sur $A^*$ ; autrement dit $\mathcal O(U_{0,3})^*$ est le modèle $k^* \times V(J)$, les constantes s'envoyant sur les constantes. Si $k$ est un corps, $\mathrm{Pic}(A) = 0$.
\end{theoreme}
\end{encadre}

\begin{proof}
Les éléments $\lambda$ et $1 - \lambda$ sont premiers dans $k[\lambda]$ et ne se divisent pas l'un l'autre (évaluer en $0$ et en~$1$). Injectivité : si $c\,\lambda^a(1-\lambda)^b = 1$, on chasse les dénominateurs, $c\,\lambda^{a_+}(1-\lambda)^{b_+} = \lambda^{a_-}(1-\lambda)^{b_-}$ dans $k[\lambda]$, qui s'injecte dans $A$ ; un premier qui ne divise ni une unité ni l'autre premier se simplifie, d'où $a_+ = a_-$, $b_+ = b_-$ et $c = 1$. Surjectivité : une unité $u$ s'écrit $p/(\lambda(1-\lambda))^n$ et son inverse $q/(\lambda(1-\lambda))^m$, donc $pq = \lambda^N(1-\lambda)^N$ dans $k[\lambda]$. Par récurrence sur $N$, un diviseur d'un produit de premiers est associé à un sous-produit : $p = w\,\lambda^i(1-\lambda)^j$ avec $w \in k[\lambda]^* = k^*$ ($k$ intègre), et $u = w\,\lambda^{i-n}(1-\lambda)^{j-n}$. Sur un corps, $A$ est un localisé de l'anneau principal $k[\lambda]$, donc factoriel, et le groupe de Picard d'un anneau factoriel est nul.
\end{proof}

\noindent Vérifié tel quel (\texttt{dvd\_pow\_mul\_pow}, \texttt{C\_mul\_pow\_inj}, \texttt{unitOf\_eq\_one}, \texttt{exists\_unitOf}, \texttt{toUnits\_bijective}, \texttt{unitsEquiv}, \texttt{toUnits\_incl}, \texttt{pic\_O3\_subsingleton}). Lean ne définit pas l'action de $\mathfrak S_3$ sur $A$ par les substitutions anharmoniques et ne vérifie pas que \texttt{unitsEquiv} est équivariant ; l'action du modèle n'est comparée aux substitutions que point par point, par \texttt{ev\_smul\_lam} et \texttt{ev\_smul\_lam'}.

\rubrique{Non démontré ici} L'équivariance de l'identification des unités, $\mathrm{Pic}(U_{0,3}) = 0$ sur une base $S$ générale (il l'est sur un corps, théorème~\ref{thm:140-1-unites}) et la suite de Hochschild--Serre, qui identifient le groupe de Picard du champ quotient à ce $H^1$, et le choix de la page, qui prend pour générateur $\mathcal O(1)$ sur $\mathbf P(V_J)$ au lieu de la classe tangente. L'énoncé de la page, sous sa forme géométrique, n'est donc pas démontré ici. Sur un corps de caractéristique nulle, il est le cas $n = 4$ de \cite{huatangent}. M.~Planat le démontre sur toute base noethérienne, régulière et intègre, les deux cas compris, avec la classe tangente pour générateur \cite[\S\,5.1]{planat2026}. Sa démonstration passe, comme la note marginale, par $H^1(\mathfrak S_3, \Gamma(U_{0,3}, \mathcal O^\times))$. L'énoncé est le suivant :

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 22, 24 et 29, Picard du champ {$[U_{0,3}/\mathfrak S_3]$}\pisteresolue{140-1-equivariant-pic-u03}]\nonverifie
Soit $S$ régulier intègre avec $\mathrm{Pic}(S) = 0$. Le groupe de Picard du champ quotient $[(\mathbf P^1 - \{0, 1, \infty\})_S/\mathfrak S_3]$, $\mathfrak S_3$ agissant par les substitutions anharmoniques, est $\mathbf Z/6$, engendré par $\mathcal O(1)$ sur $\mathbf P(V_J)$, en caractéristique générique $\neq 2$, et $\mathbf Z/3$ en caractéristique générique~$2$.
\end{theoreme*}
\end{encadre}
{\small Le groupe $H^1(\mathfrak S_3, \mathcal O(U_{0,3})^*)$ est calculé au théorème~\ref{thm:140-1-valeur} pour $S$ le spectre d'un corps. Restent, en Lean, le passage de $H^1$ au groupe de Picard et la base $S$ générale ; Mathlib n'a pas les champs quotients ni leur groupe de Picard. Que $\mathcal O(1)$ soit lui aussi un générateur, comme le dit la page~24, n'est pas vérifié ici.\par}
\bigskip
\noindent Autres pistes de l'onglet Findings pour ce thème, dans des cotes qui n'ont pas de section ici :\par
\begin{itemize}\small\setlength{\itemsep}{0pt}
\item Cote~138 : critère pour qu'une partie $A$ de la sphère définisse par image réciproque une nouvelle structure de carte : a) $A$ connexe, ce qui définit, avec ceux des points $0$, $1$, $\infty$ qui ne sont pas sur $A$, une carte sur la sphère, et b) \q{aucune face [\ldots] de cette carte ne peut contenir plus qu'un seul des points $0$, $1$, $\infty$}. C'est la lecture de la page~124 par la révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, \q{aucune} et \q{face} douteux ; la première transcription lisait \q{$A$ ne peut contenir pas plus qu'un seul des points $0$, $1$, $\infty$}, condition que contredit l'exemple $A = [0, 1]$, qui donne l'opération identique. La condition sur les faces, nécessaire puisque les points $0$, $1$, $\infty$ hors de $A$ doivent être des centres de faces, serait donc celle de la page ; c'est à un lecteur de trancher avant toute formalisation. Mathlib n'a pas les cartes sur les surfaces. On se reportera aux notes de Grothendieck (\lot{138}{7}{124}).\piste{138-operations-subset-criterion}
\end{itemize}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 113 à 119, les cartes sphériques à au plus six brins, groupes de degré~6 corrigés\piste{138-spherical-maps-census-6}]\verifie[\leanblobmain]{Combinatorics/Folder138}
Une carte à $n$ brins est un couple $(\sigma, \alpha)$ de permutations de $\{1, \ldots, n\}$ avec $\alpha^2 = 1$ : les cycles de $\sigma$ sont les sommets, ceux de $\alpha$ les arêtes, un point fixe de $\alpha$ étant un brin qui finit librement, et ceux de $\sigma\alpha$ les faces. Elle est sphérique si $\langle \sigma, \alpha \rangle$ est transitif et si $S + A + F = n + 2$. À homéomorphisme de la sphère près, réflexions comprises, il y a $1$, $3$, $3$, $9$, $13$ et $42$ cartes sphériques à $n = 1, \ldots, 6$ brins, et, pour $n = 6$, $11$, $7$, $6$, $4$, $6$, $4$, $1$, $2$, $1$ et $0$ cartes dans les classes a) à j) des degrés des sommets ($6$ ; $5\,1$ ; $4\,2$ ; $4\,1\,1$ ; $3\,3$ ; $3\,2\,1$ ; $3\,1\,1\,1$ ; $2\,2\,2$ ; $2\,2\,1\,1$ ; $2\,1\,1\,1\,1$, \q{impossible}). Les ordres des groupes d'automorphismes complets sont ceux de la page pour $n \leq 5$ ; pour $n = 6$, ils sont
\[
\begin{array}{ll}
\text{a)} & 12, 6, 4, 4, 4, 4, 2, 2, 2, 2, 1\\
\text{b)} & 2, 2, 2, 2, 2, 1, 1\\
\text{c)} & 4, 2, 2, 2, 2, 1\\
\text{d)} & 4, 4, 2, 2
\end{array}
\qquad
\begin{array}{ll}
\text{e)} & 12, 4, 4, 4, 4, 2\\
\text{f)} & 2, 2, 2, 1\\
\text{g)} & 6\\
\text{h)} & 12, 4 \qquad \text{i)}\ \ 4
\end{array}
\]
\end{theoreme*}
\end{encadre}
{\small La page dresse le tableau à la main, chaque carte dessinée avec son groupe et son type ; la lecture ne l'avait pas vérifié carte par carte, et c'est l'édition qui lit les objets comme des cartes à brins libres, ce que les types imposent.

\emph{Démonstration.} Le calcul est vérifié par le noyau de Lean, sans \texttt{native\_decide}, sur trois faits démontrés en général. Toute involution est conjuguée à $(1\,2)(3\,4)\cdots$, selon le nombre de ses points non fixes, si bien que toute carte est isomorphe à l'une des $n!\,(\lfloor n/2 \rfloor + 1)$ candidates, $2880$ pour $n = 6$. Les nombres de cycles et la connexité se lisent sur des tables. Dans une carte connexe, un homéomorphisme est déterminé par l'image d'un brin, tout brin étant atteint depuis le premier par un mot en $\sigma$ et~$\alpha$ ; deux cartes sont donc homéomorphes si et seulement si l'une des $2n$ renumérotations ainsi obtenues convient, et les automorphismes se comptent de même. On vérifie alors que chaque candidate est non connexe, ou non sphérique, ou homéomorphe à l'une des cartes de la liste, et que celles-ci sont sphériques et deux à deux non homéomorphes. L'ordre du groupe complet est le nombre des renumérotations qui envoient la carte sur elle-même ou sur son image miroir $(\sigma^{-1}, \alpha)$. Voir \texttt{card\_census}, \texttt{card\_census\_six} et \texttt{fullAutOrder\_reps1} à \texttt{fullAutOrder\_reps6} dans \href{\leanblobmain/Combinatorics/Folder138.lean}{\texttt{Combinatorics/\allowbreak{}Folder138.\allowbreak{}lean}}, avec mathlib seule.

Les nombres de la page sont justes, classe par classe. Ses groupes sont faux d'un facteur~$2$ dans quatre classes de degré~$6$ : en a), la page a cinq $\mathbf Z/2$ et trois groupes d'ordre~$4$, il y en a quatre de chaque ; en b), quatre $\mathbf Z/2$ et trois groupes triviaux, pour cinq et deux ; en c), cinq $\mathbf Z/2$ et un groupe trivial, pour un groupe d'ordre~$4$, quatre $\mathbf Z/2$ et un groupe trivial ; en d), trois $\mathbf Z/2$ et un $\mathbf Z/2 \times \mathbf Z/2$, pour deux et deux. Les groupes sont comptés, non identifiés. Ne sont pas formalisés : les types des cartes et les paires duales que la page joint par des accolades ; quelle carte dessinée porte un groupe erroné, les cartes n'étant appariées aux classes calculées que par les degrés des sommets. On se reportera aux notes de Grothendieck (\lot{138}{6}{113}).\par}

\begin{encadre}
\begin{theoreme*}[Grothendieck, pages 122 à 124 et 127, opérations sur les cartes\piste{138-operations-belyi-extending}]\nonverifie
Une opération sur les cartes orientées donnée par une partie $A$ de la sphère de référence, tirée en arrière le long du revêtement $f : X \to S$ de chaque carte, est, sauf un cas exceptionnel, la composition avec un revêtement $\varphi : S \to S$ ramifié seulement au-dessus de $0$, $1$, $\infty$, avec $\varphi^{-1}\{0, 1, \infty\} \supset \{0, 1, \infty\}$ et une ramification $2$ au-dessus de $1$, de sorte que $A = \varphi^{-1}([0, 1])$. La page demande ce qu'il advient dans le cas exceptionnel.
\end{theoreme*}
\end{encadre}
{\small Une carte orientée est un revêtement fini de la sphère non ramifié hors de $0$, $1$, $\infty$, la carte étant l'image réciproque de $[0, 1]$ ; c'est le dictionnaire des cartes et des revêtements de Jones et Singerman (1978) \cite{jonessingerman1978}. Par le théorème de Belyi (1979) \cite{belyi1979}, les courbes qui portent de tels revêtements sont exactement les courbes définies sur $\overline{\mathbf Q}$, et $\mathrm{Gal}(\overline{\mathbf Q}/\mathbf Q)$ opère sur les cartes par son action sur le groupe profini $\hat F_2$ de la section~\ref{sec:145}, qui se factorise par $\widehat{GT}$ (Drinfeld 1990 \cite{drinfeld1990} ; Ihara 1991 \cite{ihara1991}). L'opération de l'encadré est la composition avec un revêtement $\varphi$ du même type, ramifié seulement au-dessus de $0$, $1$, $\infty$. Mathlib n'a pas les revêtements de Belyi de la sphère. On se reportera aux notes de Grothendieck (\lot{138}{7}{122}).\par}

\part{Ordres et géométrie des formes}

\noindent Les neuf sections de cette partie viennent d'un même texte, \emph{Vers une géométrie des formes}, écrit du 5~juin au 15~juillet 1986 : neuf chapitres (cotes 156-1 à 156-9, 691 pages selon l'inventaire) qui cherchent à fonder la topologie sur des figures et leurs incidences plutôt que sur des points. Le texte n'a jamais été édité. Grothendieck comptait pourtant le publier : le 4~juillet 1986, il écrit à Tsuji que ce sera \q{le premier texte mathématique que je publierai, après mon départ de 1970} \cite{cruzmorales2021}. Chaque chapitre a sa section.

Les chapitres~I à~III axiomatisent les formes de dimension un. Le modèle-segment est un biordre, et prolonger un segment au-delà d'une extrémité demande une hypothèse que la page n'énonce pas (156-1). Les rives d'une partie fermée s'injectent dans les parties ouvertes et fermées d'un spectre (156-2). L'intermédiarité se lit sur les découpages, mais la Proposition de la page~28 sur l'interstice entre deux tronçons tombe dans la droite à origine dédoublée, et on en donne une forme corrigée (156-3).

Les chapitres~IV à~VI passent aux figures de dimension quelconque. La première mouture de l'\emph{Analysis situs} présume que les parties saturées forment une algèbre de Boole, ce que dément un modèle à sept multistrates ; ses énoncés sur les strates d'une borne supérieure tombent dans un treillis à cinq éléments, et le raffinement y est bien un ordre, par un argument plus court que celui de la page (156-4). Dans le modèle ensembliste, la topologie recollée le long d'un fermé est la moins fine qui convienne ; la connexité des multiplicités affirmée aux pages~12 à~14 et deux des équivalences de la page~31 sont fausses (156-5). La deuxième mouture remplace l'élément irréductible par l'élément premier, et les énoncés correspondants deviennent vrais : les figures se lisent sur leurs ombres, et un raffinement se restreint à une sous-figure (156-6).

Les chapitres~VII à~IX cherchent ce qu'est le support d'une figure. La compatibilité se reconstruit à partir des lieux, et les supports peuvent être les parties d'un ensemble de points ; mais la ficelle à deux brins et le graphe de la page~98, que Grothendieck s'oppose lui-même, montrent qu'ils ne sont pas toujours distributifs ni orthomodulaires, et le théorème de la page~93, sous la forme que lui donne la page~96, est faux pour les intersections et les différences (156-7). Le magasin d'un ensemble ordonné dit si celui-ci est total ou divisible, et le \q{canular} de la page~102 est faux pour un point et juste pour un intervalle (156-8). Les spatios, treillis complets orthocomplémentés, sont exactement les treillis de supports ; deux spatios à six éléments montrent qu'ils ne sont pas tous orthomodulaires, ni booléens quand ils le sont, et la loi orthomodulaire a quatre formes équivalentes (156-9).

Un registre, tenu avec les preuves, suit le texte chapitre par chapitre et dit de chacun de ses énoncés s'il est démontré, corrigé, réfuté ou encore à faire : \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/tree/main/docs/geometrie-des-formes}{\texttt{docs/geometrie-des-formes}}.
\section[Cote 156-1 : le modèle-segment est un biordre]{Cote 156-1 : le modèle-segment est un biordre\protect\verifie{Order/Folder156_1}}\label{sec:156-1}

\rubrique{Le feuillet} La cote 156-1, \emph{[Chapitre] I. Vers une géométrie des formes (topologiques) : notes manuscrites (05/06/1986)}, vingt-six pages datées du 5 au 7~juin 1986, propose une axiomatique combinatoire des formes de dimension~$1$. Elle se donne un ensemble $\mathcal L$ de \emph{lieux}, un ensemble $S$ de \emph{segments}, et pour chaque segment $I$ l'ensemble $\widetilde I \subset \mathcal L$ de ses lieux et la paire $\partial I \subset \widetilde I$ de ses extrémités. La troisième mouture, à partir de la page~5, pose les axiomes F1 à F5 (\lot{156-1}{1}{5}, \lot{156-1}{1}{7}). La page~10 appelle \emph{modèle-segment} un modèle où $\mathcal L$ est lui-même un segment, et la page~11 y définit, à partir d'une extrémité $x_0$, la relation $x \preccurlyeq y$ par $x \in [x_0, y]$, et affirme que c'est un ordre (\lot{156-1}{1}{11}). On lit à la page~12 : \q{Cette relation d'ordre a un plus petit élément, $x_0$, et un plus grand élément, $x_1$. Elle permet de reconstituer la structure de modèle de 1-forme}. Les segments y sont les $[x,y]$, $x<y$, et l'ordre est \q{infiniment divisible} et, dans un même ajout en petits caractères, \q{loc filtrante croissante et filtrante décroissante}, la seconde condition étant écrite et la première renvoyée à un \q{dualement} lu avec doute. La ligne suivante esquisse la réciproque : \q{Inversement, une relation d'ordre divisible, (et loc.\ bifiltrante sur $\mathcal L$) ayant un plus petit élément $x_0$ et un plus grand élément $x_1$, définit [\dots]}, les deux premiers mots lus avec doute (\lot{156-1}{1}{12}) ; c'est la lecture de la révision du 27~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur. La page~13 conclut qu'\q{une structure de modèle de segment équivaut à une structure de \emph{biordre}} (\lot{156-1}{1}{13}). Aucune des deux directions n'est démontrée sur la page.

\rubrique{Conventions} On écrit les axiomes comme la lecture les énonce, en notant $I_{x,z}$ le sous-segment de $I$ d'extrémités $x, z$ donné par F1 : un segment $J$ avec $\widetilde J \subset \widetilde I$ et $\partial J = \{x,z\}$. On pose $I^\circ = \widetilde I \setminus \partial I$, et un lieu est \emph{régulier} s'il est intérieur à un segment.
\begin{itemize}
\item[F1] Si $x \in \partial I$ et $z \in \widetilde I \setminus \{x\}$, il existe un unique $I_{x,z}$.
\item[F2] $I^\circ \neq \emptyset$ ; si $\partial I = \{x,y\}$ et $z \in I^\circ$, alors $\widetilde I_{x,z} \cap \widetilde I_{y,z} = \{z\}$, et tout segment $J$ avec $\widetilde J \subset \widetilde I$ et $z \in \partial J$ vérifie $\widetilde J \subset \widetilde I_{x,z}$ ou $\widetilde J \subset \widetilde I_{y,z}$.
\item[F3] Si $x \in \partial I \cap \partial J$, il existe $u \in \widetilde I \setminus \{x\}$ et $v \in \widetilde J \setminus \{x\}$ avec $I_{x,u} = J_{x,v}$ ou $\widetilde I_{x,u} \cap \widetilde J_{x,v} = \{x\}$ (la forme de la marge).
\item[F$'$3] Si $x \in \partial I$ et $u, v \in I^\circ$, il existe $w \in I^\circ$ avec $\widetilde I_{x,w} \subset \widetilde I_{x,u} \cap \widetilde I_{x,v}$ (la reconstruction de la lecture, d'après la note du bas de la page~6).
\item[F4] Si $z$ est régulier, $\widetilde I' \cap \widetilde I'' = \{z\}$, $\partial I' = \{x,z\}$ et $\partial I'' = \{y,z\}$, il existe un unique $I$ avec $\widetilde I \supset \widetilde I' \cup \widetilde I''$ et $\partial I = \{x,y\}$.
\item[F5] Un lieu régulier est d'ordre~$2$ : il existe deux segments issus de lui qui ne définissent pas la même branche, et tout segment issu de lui définit la même branche que l'un d'eux.
\end{itemize}

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[line width=1pt] (0,0) -- (7,0);
\foreach \x/\n in {0/x,3.2/z,7/y} { \fill (\x,0) circle (2pt); \node[below] at (\x,-0.1) {$\n$}; }
\draw[decorate, decoration={brace, amplitude=6pt}] (0,0.25) -- (3.15,0.25) node[midway, above=7pt] {$I_{x,z}$};
\draw[decorate, decoration={brace, amplitude=6pt}] (3.25,0.25) -- (7,0.25) node[midway, above=7pt] {$I_{y,z}$};
\draw[decorate, decoration={brace, amplitude=6pt, mirror}] (0,-0.65) -- (7,-0.65) node[midway, below=7pt] {$I$, $\partial I = \{x, y\}$};
\end{tikzpicture}
\end{center}
{\small F2 : pour $z$ intérieur à $I$, les sous-segments $I_{x,z}$ et $I_{y,z}$ ne se rencontrent qu'en $z$. F4 est le sens inverse : deux segments qui ne se rencontrent qu'en un lieu régulier $z$ se recollent en un unique segment d'extrémités $x, y$.\par}
\medskip
Dans un modèle-segment, $\mathcal L = \widetilde I_0$ avec $\partial I_0 = \{x_0, x_1\}$, on pose $a \leq b$ si $a = b$ ou s'il existe un segment $J$ avec $\partial J = \{x_0, b\}$ et $a \in \widetilde J$ ; par l'unicité dans F1, un tel $J$ est $I_{0\,x_0,b}$, et l'on note $[x_0,b] = \widetilde J$. Un ensemble ordonné est \emph{localement filtrant décroissant} si $x < y_1$ et $x < y_2$ entraînent l'existence de $y$ avec $x < y \leq y_1, y_2$, \emph{localement filtrant croissant} dans l'énoncé dual.

\rubrique{Énoncés} \emph{L'idée.} On range les lieux selon leur position sur le chemin issu de $x_0$ : $a \leq b$ quand $a$ est sur le segment qui va de $x_0$ à $b$. F1 rend ce segment unique, F2 donne l'antisymétrie et la densité, F4 recolle deux segments bout à bout et rend ainsi comparables les extrémités de tout segment, F$'$3 donne les deux filtrations. Inversement, les intervalles d'un tel ordre vérifient les axiomes, sans que l'ordre soit forcément total.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 10 à 13, \emph{le modèle-segment est un biordre}\piste{156-1-segment-biorder}]
Soit un modèle satisfaisant F1, F2, F$'$3 et F4, dont l'ensemble des lieux est un segment $I_0$, $\partial I_0 = \{x_0, x_1\}$. La relation $\leq$ est un ordre sur $\mathcal L$, de plus petit élément $x_0$ et de plus grand élément $x_1$, distincts ; il est dense, localement filtrant décroissant et localement filtrant croissant ; les segments sont exactement les intervalles $[a,b] = \{z \mid a \leq z \leq b\}$, $a < b$, avec $\partial = \{a,b\}$, chacun porté par un seul segment. L'ordre défini à partir de $x_1$ est l'ordre opposé.

Réciproquement, soit $\mathcal L$ un ensemble ordonné ayant un plus petit et un plus grand élément distincts, dense et localement filtrant dans les deux sens. Les intervalles $[a,b]$, $a<b$, avec $\partial [a,b] = \{a,b\}$, satisfont F1 à F5 et F$'$3, $\mathcal L$ est un segment, et l'ordre relu à partir du plus petit élément est l'ordre donné.
\end{theoreme}
\end{encadre}

\begin{proof}[Démonstration du sens direct]
\emph{Deux unicités.} Un segment $J$ avec $\partial J = \{x_0, b\}$ est unique : c'est F1 dans $I_0$, puisque $\widetilde J \subset \mathcal L = \widetilde I_0$. Pour la même raison, deux segments qui ont une extrémité dans $\{x_0, x_1\}$ et les mêmes extrémités sont égaux. Si $u, v \notin \{x_0, x_1\}$ et $\partial J = \partial K = \{u,v\}$, alors $u \in I_0^\circ$ ; F2 dans $I_0$ en $u$ place $\widetilde J$, et de même $\widetilde K$, dans $[x_0, u]$ ou dans $\widetilde I_{0\,x_1,u}$. S'ils tombent dans des sous-segments différents, $v$ est dans leur intersection, qui est $\{u\}$, ce qui est exclu ; s'ils tombent dans le même, F1 dans ce sous-segment, en son extrémité $u$, donne $J = K$. Ainsi \emph{un segment est déterminé par ses extrémités} (le corollaire~3~a de la page~5).

\emph{C'est un ordre.} Si $b \in [x_0, c]$, $b \neq x_0$, F1 dans le segment $[x_0,c]$ fournit un sous-segment d'extrémités $x_0, b$, qui est $[x_0,b]$ ; donc $[x_0, b] \subset [x_0, c]$, d'où la transitivité. Pour l'antisymétrie, soient $a \neq b$ avec $a \in [x_0,b]$ et $b \in [x_0,a]$ ; alors $a \neq x_0$ (aucun segment n'a $\{x_0\}$ pour bord), $[x_0,a] = [x_0,b]$ par ce qui précède, et $a$ est intérieur à $[x_0,b]$. F2 dans $[x_0,b]$ en $a$ dit que $[x_0,a]$ et le sous-segment d'extrémités $b, a$ ne se rencontrent qu'en $a$ ; or $b$ est dans les deux. On a $x_0 \leq a$ puisque $x_0 \in [x_0,a]$, et $a \leq x_1$ puisque $[x_0,x_1] = \mathcal L$ ; $x_0 \neq x_1$ parce que $\partial I_0$ a deux éléments.

\emph{Recollement.} Soient $a$ un lieu régulier, $[x_0,a]$, et $Q$ un segment d'extrémités $a, z$ tel que $[x_0, a] \cap \widetilde Q = \{a\}$. F4 fournit un segment $G$ d'extrémités $x_0, z$ contenant $[x_0,a]$ ; donc $a \in [x_0, z]$, c'est-à-dire $a \leq z$.

\emph{Les extrémités d'un segment sont comparables.} Soit $\partial J = \{u,v\}$. Si l'une est $x_0$ ou $x_1$, c'est clair. Sinon $u \in I_0^\circ$ et F2 place $\widetilde J$ dans $[x_0,u]$, d'où $v \leq u$, ou dans $P = \widetilde I_{0\,x_1,u}$. Dans le second cas, le sous-segment $Q$ de $P$ d'extrémités $u, v$ ne rencontre $[x_0,u]$ qu'en $u$, puisque $[x_0,u] \cap P = \{u\}$, et le recollement donne $u \leq v$.

\emph{Un segment d'extrémités $a < b$ est l'intervalle $[a,b]$.} Si $a = x_0$, c'est la définition. Sinon, soit $K$ ce segment ; il est le sous-segment de $[x_0,b]$ d'extrémités $b, a$, par l'unicité. Le lieu $a$ est intérieur à $[x_0,b]$, et régulier (il est intérieur à $I_0$, car $a \neq x_1$). F2 dans $[x_0,b]$ en $a$ donne $[x_0,a] \cap \widetilde K = \{a\}$, et place tout sous-segment de $[x_0,b]$ issu de $a$ dans $[x_0,a]$ ou dans $\widetilde K$. Si $z \in \widetilde K$, $z \neq a$, le sous-segment de $K$ d'extrémités $a, z$ ne rencontre $[x_0, a]$ qu'en $a$, et le recollement donne $a \leq z$ ; et $z \leq b$ puisque $\widetilde K \subset [x_0,b]$. Inversement, soit $a < z < b$ ; alors $[x_0,z] \subset [x_0,b]$ contient $a$, et le sous-segment de $[x_0,z]$ d'extrémités $z, a$ est un sous-segment de $[x_0,b]$ issu de $a$. S'il était dans $[x_0,a]$, on aurait $z \leq a$, donc $z = a$ ; il est donc dans $\widetilde K$, et $z \in \widetilde K$. Un tel segment existe toujours : F1 dans $[x_0,b]$ en $b$ fournit le sous-segment d'extrémités $b, a$. Avec l'unicité, chaque intervalle $[a,b]$, $a<b$, est porté par un seul segment, et tout segment est un tel intervalle.

\emph{Densité, filtrations.} Si $a < b$, F2 donne un lieu intérieur au segment $[a,b]$, strictement entre $a$ et $b$. Si $a < y_1$ et $a < y_2$, et si aucun des deux n'est $x_1$ (sinon l'autre convient), $y_1$ et $y_2$ sont intérieurs au segment $[a,x_1]$ ; F$'$3 en son extrémité $a$ fournit $w$ intérieur avec $[a,w] \subset [a,y_1] \cap [a,y_2]$, donc $a < w \leq y_1, y_2$. Dualement, F$'$3 appliqué au segment $[x_0,a]$ en son extrémité $a$ donne la filtration croissante.

\emph{Biordre.} Pour l'ordre défini à partir de $x_1$, $a \leq_{1} b$ signifie $a = b$, ou $a$ dans le segment d'extrémités $x_1, b$, qui est l'intervalle $[b, x_1]$ de l'ordre défini à partir de $x_0$ : c'est $b \leq a$.
\end{proof}

\begin{proof}[Démonstration de la réciproque]
Un segment est un couple $a < b$, de lieux $[a,b]$ et de bord $\{a,b\}$ ; il est déterminé par son bord, la condition $a<b$ fixant l'ordre de la paire. F1 : le sous-segment de $[a,b]$ issu de $a$ d'autre extrémité $z$ est $[a,z]$, celui issu de $b$ est $[z,b]$. F2 : $]a,b[$ est non vide par densité ; si $a < z < b$, $[a,z] \cap [z,b] = \{z\}$, et un intervalle contenu dans $[a,b]$ qui a $z$ pour extrémité est $[z,c] \subset [z,b]$ ou $[c,z] \subset [a,z]$. F3 : si deux segments partent de $x$ vers le haut, $[x,b]$ et $[x,d]$, la filtration décroissante donne $y$ avec $x < y \leq b, d$, et $[x,y]$ est un début commun ; vers le bas, de même par la filtration croissante ; si l'un monte et l'autre descend, $[x,b] \cap [c,x] = \{x\}$. F$'$3 : si $x$ est l'extrémité inférieure de $[x,b]$ et $u, v \in\, ]x,b[$, la filtration décroissante donne $w$ avec $x < w \leq u, v$, d'où $[x,w] \subset [x,u] \cap [x,v]$ ; dualement en l'extrémité supérieure. F4 : si $[x,z]$ et $[y,z]$ sont tous deux sous $z$, la filtration croissante donne $w$ avec $x, y \leq w < z$, qui est dans l'intersection, exclu ; de même s'ils sont tous deux au-dessus ; sinon $x < z < y$ (ou l'inverse) et $[x,y]$ est l'unique segment d'extrémités $x,y$, qui contient $[x,z] \cup [z,y]$. F5 : si $a < x < b$, les segments $[a,x]$ et $[x,b]$ n'ont aucun point intérieur commun, donc ne définissent pas la même branche ; un segment $[x,d]$ définit la même branche que $[x,b]$ : la filtration donne $y$ avec $x < y \leq d, b$, la densité $z$ avec $x < z < y$, et $[x,z]$ est le sous-segment commun ; dualement pour $[c,x]$ et $[a,x]$. Enfin $[\bot,\top] = \mathcal L$, et $a \in [\bot,b]$ équivaut à $a \leq b$.
\end{proof}

\begin{remarque}
Le sens direct n'utilise ni F3 ni F5 : il suffit de F1, F2, F$'$3 et F4. F$'$3 donne les deux filtrations b) et b$'$), comme le dit l'esquisse de la lecture. F4, en un lieu régulier, fait de chaque intervalle un segment ; il intervient dès la comparabilité des extrémités d'un segment. Dans la réciproque, F4 vaut sans son hypothèse de régularité, et la densité et les deux filtrations suffisent à F1--F5 et F$'$3. Les bornes servent seulement à faire de $\mathcal L$ lui-même un segment.
\end{remarque}

\begin{remarque}
L'ordre n'est pas total en général, comme la lecture le signale. Soit, sur $\mathbb Q^2$, l'ordre du cône ouvert, $p \prec q$ si $|q_2 - p_2| < q_1 - p_1$, et soit $T$ l'ensemble des points compris, pour cet ordre, entre $(0,0)$ et $(2,0)$. C'est un ensemble ordonné borné et dense (le milieu de $p \prec q$ est strictement entre eux). Il est localement filtrant dans les deux sens : si $x \prec y_1, y_2$, le point $x + (\varepsilon, 0)$ convient pour $\varepsilon > 0$ assez petit, et dualement $x - (\varepsilon, 0)$. Les points $(1, \tfrac12)$ et $(1, -\tfrac12)$ y sont incomparables. Ses intervalles forment donc un modèle-segment dont l'ordre n'est pas total.
\end{remarque}

\subsection*{Prolonger un segment au-delà d'une extrémité (pages 7 et 8)}

\rubrique{Énoncés} La page~7 tire de F4 un corollaire~1 : si l'extrémité $x$ d'un segment $I$ est régulière, on peut prolonger $I$ au-delà de $x$ ; la page~8 en déduit un corollaire~2, où l'on prolonge des deux côtés à la fois (\lot{156-1}{1}{7}, \lot{156-1}{1}{8}). On dit que $I$, de bord $\{x,y\}$, \emph{se prolonge en $x$} s'il existe un segment $J$ avec $\widetilde I \subset \widetilde J$, $\partial J = \{y', y\}$, $y' \neq x$ et $x \in J^\circ$. La page ne donne qu'une esquisse : prendre un segment issu de $x$ dans l'autre direction et le recoller à~$I$.

\noindent\emph{L'idée.} Pour recoller $K$ à $I$ par F4, il faut que $K$ et $I$ ne se rencontrent qu'en $x$. Or F3 ne compare que des débuts de segments : il assure que $K$ et $I$ se séparent en quittant $x$, mais rien n'empêche $K$ de revenir couper $I$ plus loin, ni n'assure qu'on puisse raccourcir $K$ avant ce retour.

\begin{encadre}
\begin{theoreme}[D'après les pages 7 et 8, forme de l'édition]
Soient un modèle de F1 à F5 avec F$'$3, $x$ un lieu régulier et $I$ un segment, $\partial I = \{x, y\}$.
\begin{enumerate}
\item[a)] $I$ se prolonge en $x$ si et seulement s'il existe un segment $K$ issu de $x$ tel que $\widetilde K \cap \widetilde I = \{x\}$.
\item[b)] Il existe toujours un segment $K$ issu de $x$, un lieu $u \in \widetilde I \smallsetminus \{x\}$ et un lieu $v \in \widetilde K \smallsetminus \{x\}$ tels que $\widetilde I_{x,u} \cap \widetilde K_{x,v} = \{x\}$.
\item[c)] Si tout segment se prolonge en chacune de ses extrémités régulières, alors tout segment $I$ dont les deux extrémités sont régulières vérifie $\widetilde I \subset J^\circ$ pour un segment~$J$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
a) Si $J$ prolonge $I$, soit $K = J_{y',x}$. Le segment $I$ est $J_{y,x}$, et F2 dans $J$, au lieu intérieur $x$, donne $\widetilde K \cap \widetilde I = \{x\}$. Inversement, soit $\partial K = \{v, x\}$. F4 recolle $K$ et $I$ en un segment $J$ de bord $\{v, y\}$ qui les contient ; comme $v \neq x$ et $y \neq x$, le lieu $x$ est intérieur à~$J$.

b) Le lieu $x$ est intérieur à un segment de bord $\{a, b\}$, qu'il coupe en deux segments $A$ et $B$ issus de $x$, avec $\widetilde A \cap \widetilde B = \{x\}$ par F2. On applique F3 à $I$ et $A$, puis à $I$ et $B$. Si aucun des deux ne donne la disjonction annoncée, $I$ a un début commun avec $A$ et un début commun avec $B$ ; F$'$3 fournit un début de $I$ contenu dans les deux, donc un lieu de $\widetilde A \cap \widetilde B$ distinct de $x$, ce qui est exclu.

c) On prolonge $I$ en $x$, ce qui donne $J_1$ de bord $\{y', y\}$, puis $J_1$ en $y$, ce qui donne $J_2$ de bord $\{y'', y'\}$ avec $y'' \neq y$. F2 dans $J_1$, en $x$, montre que $y' \notin \widetilde I$ ; F2 dans $J_2$, en $y$, montre que $y'' \notin \widetilde J_1$. Donc $\widetilde I$ évite le bord de $J_2$.
\end{proof}

\begin{remarque}
Le point~b) est ce que l'esquisse de la page~7 établit, et a) est ce dont elle a besoin. L'écart se comble par une hypothèse que la page n'énonce pas : un segment issu de $x$ qui se sépare de $I$ au départ peut être raccourci de façon à ne rencontrer $I$ qu'en $x$. Sous cette hypothèse, les deux corollaires sont démontrés (\texttt{cor1At\_of\_shrink}, \texttt{cor2\_of\_cor1}). Nous ne connaissons pas de modèle des axiomes où le corollaire~1 tombe ; la question reste ouverte.
\end{remarque}

\rubrique{Non démontré ici} Les corollaires de F1 et F2 hors du modèle-segment et la transitivité de \q{même branche} ; le corollaire~1 de F4 sans l'hypothèse ajoutée, et l'équivalence F5~$\Leftrightarrow$~F$'$5 ; la restriction (pages~8 et~9) ; l'orientation (pages~14 à~17) ; le contre-exemple de la page~21 et F6 ; les réseaux (pages~23 et~24) ; les pages~24 à~26.
\section[Cote 156-2 : les rives d'une partie fermée]{Cote 156-2 : les rives d'une partie fermée\protect\verifie{Order/Folder156_2}}\label{sec:156-2}

\rubrique{Le feuillet} La cote 156-2, chapitre~II de \emph{Vers une géométrie des formes}, dix-huit pages des 6 et 7~juin 1986 intitulées \q{Réalisations topologiques des réseaux}, cherche à couper un espace quelconque le long d'une partie fermée sans le supposer variété ni triangulé. Pour $A$ fermé dans $X$, $j : X \smallsetminus A \hookrightarrow X$, et $\mathrm{Comp}(Z)$ l'anneau booléen des parties ouvertes et fermées de $Z$, la page~14 pose $\mathrm{Riv}(A, X) = \varinjlim_{V \supset A} \mathrm{Comp}(V \smallsetminus A)$, limite sur les voisinages de $A$, et $\widetilde A = \mathrm{Spec}(j_*\mathbf F_2)$ ; la page~15 en tire une application canonique $(*)$ $\mathrm{Riv}(A, X) \to \mathrm{Comp}(\widetilde A)$, \q{injective, et} ajouté au-dessus de \q{bijective si $X$ paracompact} (\lot{156-2}{1}{14}, \lot{156-2}{1}{15}). La lecture prend $\widetilde A \to A$ pour le spectre de Stone relatif de $(j_*\mathbf F_2)|_A$ et note que l'injectivité \q{n'utilise rien}.

\rubrique{Conventions} On code une partie ouverte et fermée de $V \smallsetminus A$ par son indicatrice, fonction $X \to \mathbf F_2$ localement constante sur $V \smallsetminus A$ ; $\mathrm{Riv}(A, X)$ est l'anneau de leurs germes le long de $A$, la fibre $B_x$ de $j_*\mathbf F_2$ en $x$ celui de leurs germes en $x$ dans $X \smallsetminus A$. On prend pour $\widetilde A$ l'ensemble des couples $(x, \chi)$, $x \in A$, $\chi : B_x \to \mathbf F_2$ un morphisme d'anneaux (un point du spectre de $B_x$), muni de la topologie engendrée par les parties $\{(y, \chi) : y \in W,\ \chi(f_y) = 1\}$, $W$ ouvert et $f$ localement constante sur $W \smallsetminus A$ ; $(*)$ envoie $\rho$ sur $\{(x, \chi) : \chi(\rho_x) = 1\}$.

\rubrique{Énoncés} \emph{L'idée.} Une rive est un germe, le long de $A$, de partie ouverte et fermée de $V \smallsetminus A$. Deux rives distinctes diffèrent déjà en un point $x$ de $A$, et deux germes distincts en $x$ sont séparés par un morphisme $B_x \to \mathbf F_2$, l'évaluation le long d'un ultrafiltre ; la fermeture de $A$ n'y sert pas. L'anneau est nul quand aucun point de $A$ n'est adhérent à $X \smallsetminus A$, c'est-à-dire quand $A$ est ouvert.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[fill=black!5] (0,0) circle (1.4);
\draw[line width=1.5pt] (-1.4,0) -- (1.4,0);
\draw[blue!60!black, densely dashed] (-1.3,0.15) -- (1.3,0.15) (-1.3,-0.15) -- (1.3,-0.15);
\node[blue!60!black] at (0,0.45) {\small $1$};
\node[blue!60!black] at (0,-0.45) {\small $2$};
\node at (0,-1.8) {\small $\mathrm{Riv}(A, X) \simeq \mathbf F_2^{\,2}$};
\begin{scope}[shift={(4.3,0)}]
\draw[fill=black!5] (0,0) circle (1.4);
\draw[line width=1.5pt] (-1.4,0) -- (0.4,0);
\fill (0.4,0) circle (1.8pt);
\draw[blue!60!black, densely dashed] (-1.3,0.15) -- (0.4,0.15) arc[start angle=90, end angle=-90, radius=0.15] -- (-1.3,-0.15);
\node[blue!60!black] at (0.8,0) {\small $1$};
\node at (0,-1.8) {\small $\mathrm{Riv}(A, X) \simeq \mathbf F_2$};
\end{scope}
\begin{scope}[shift={(8.6,0)}]
\draw[fill=black!5] (0,0) circle (1.4);
\foreach \a in {90,210,330} \draw[line width=1.5pt] (0,0) -- (\a:1.4);
\foreach \a/\n in {30/1,150/2,270/3} { \draw[blue!60!black, densely dashed] ([shift={(\a:0.17)}]\a+60:1.2) -- (\a:0.17) -- ([shift={(\a:0.17)}]\a-60:1.2); \node[blue!60!black] at (\a:0.62) {\small $\n$}; }
\node at (0,-1.8) {\small $\mathrm{Riv}(A, X) \simeq \mathbf F_2^{\,3}$};
\end{scope}
\end{tikzpicture}
\end{center}
{\small Exemples de rives, dans un disque fermé $X$ ; $A$ est en trait épais. Un segment d'un bord à l'autre a deux côtés ; s'il s'arrête à l'intérieur, on passe d'un côté à l'autre en contournant le bout, et il n'y en a plus qu'un ; trois branches qui atteignent le bord en ont trois. L'anneau $\mathrm{Riv}(A, X)$ est celui des parties de l'ensemble des côtés.\par}
\medskip

\begin{encadre}
\begin{theoreme}[D'après les pages 14 et 15, injectivité\piste{156-2-rives-cut-along-closed-set}]
Pour toute partie $A$ de tout espace $X$, l'image de chaque rive par $(*)$ est ouverte et fermée dans $\widetilde A$, $(*)$ est un morphisme d'algèbres de Boole, et $(*)$ est injective. L'anneau $\mathrm{Riv}(A, X)$ est nul si et seulement si $A$ est ouvert.
\end{theoreme}
\end{encadre}

\rubrique{La preuve en Lean} L'énoncé tient, sans hypothèse : voir les théorèmes \texttt{toComp\_injective}, \texttt{toComp\_mul}, \texttt{toComp\_one}, \texttt{toSpecSet\_compl} et \texttt{riv\_one\_eq\_zero\_iff} dans \href{\leanblob/Order/Folder156_2.lean}{\texttt{Folder156\_2.\allowbreak{}lean}}. La fermeture de $A$ ne sert pas. Deux germes distincts en $x$ sont séparés par un point du spectre de $B_x$, obtenu ici comme évaluation le long d'un ultrafiltre plus fin que le filtre des voisinages de $x$ dans $X \smallsetminus A$. La dernière assertion est la correction \q{$A$ non ouvert} que la lecture apporte au \q{si $A$ n'est pas vide} de la remarque sur les bi-rives.

\rubrique{Non démontré ici} La bijectivité pour $X$ paracompact, l'identification $\mathrm{Comp}(\widetilde A) \simeq \Gamma(A, (j_*\mathbf F_2)|_A)$, le cas régulièrement immergé et l'espace découpé $\overline X$ des pages~16 et~17.
\section[Cote 156-3 : l'intermédiarité se lit sur les découpages]{Cote 156-3 : l'intermédiarité se lit sur les découpages\protect\verifie{Order/Folder156_3}}\label{sec:156-3}

\rubrique{Le feuillet} La cote 156-3, chapitre~III de \emph{Vers une géométrie des formes}, quarante pages datées des 8 et 9~juin 1986, intitulée de sa main \q{Réseaux via découpages}, propose une troisième axiomatique des réseaux. Elle se donne des lieux, les paires de lieux en position relative modérée, et pour chaque partie finie modérée $T$ le découpage de son complémentaire modéré $C(T)$ en composantes. La page~8 définit le \emph{tronçon ordonné} : un ensemble ordonné où, pour tout $a$, $\mathcal L_{>a}$ est filtrant décroissant et $\mathcal L_{<a}$ filtrant croissant (a, a$'$), qui est filtrant croissant et décroissant (b), divisible (c) et de cardinal $> 1$ (d). Les 0-sphères y sont les paires comparables $\varepsilon = \{a,b\}$, $a < b$, et les composantes de $C(\varepsilon)$ sont $\mathcal L_{<a}$, $]a,b[$ et $\mathcal L_{>b}$ (\lot{156-3}{1}{8}). Les pages~11 à~13 montrent que l'intermédiarité stricte $\mathcal R$ et la comparabilité déterminent l'ordre à l'opposé près (\lot{156-3}{1}{11}, \lot{156-3}{1}{13}). Le problème est posé page~14 : \q{la connaissance de $\mathrm{Drap}_2(\mathcal{L})$, et [\dots] de la décomp.\ de $C(\varepsilon)$ [\dots] en composantes connexes, implique la connaissance de la relation $\mathcal{R}(a,b,c)$} (\lot{156-3}{1}{14}). La page~15 calcule les trois composantes attachées à $a<b<c$, $X_{\{a,b\}} = \mathcal L_{>b}$, $X_{\{b,c\}} = \mathcal L_{<b}$, $X_{\{c,a\}} = \,]a,c[$. Elle trouve la première intersection vide et les deux autres non vides, \q{divisibilité !}, et conclut \q{On gagne !} (\lot{156-3}{1}{15}).

\rubrique{Conventions} Pour $a, b, c$ on note $\mathcal R(a,b,c)$ si $a < b < c$ ou $c < b < a$, et $\overline{\mathcal R}(a,b,c)$ si $a \leq b \leq c$ ou $c \leq b \leq a$. Pour $a \neq b$ comparables, $C(\{a,b\})$ est l'ensemble des éléments distincts de $a$ et $b$ et comparables aux deux ; deux de ses éléments sont dans le même \emph{morceau} s'ils sont tous deux au-dessous de $a$ et $b$, tous deux strictement entre eux, ou tous deux au-dessus : la relation ne dépend que de la paire. On note $X_{\{a,b\}}(t)$ le morceau de $C(\{a,b\})$ qui contient $t$. La donnée de la page~14 est celle de la comparabilité et, pour chaque paire comparable, de la partition de $C(\varepsilon)$ en morceaux, sans étiquette ; une bijection $e$ entre deux ensembles ordonnés \emph{respecte les découpages} si elle respecte la comparabilité et si, pour toute paire comparable $\{a,b\}$ et tous $s, t \in C(\{a,b\})$, $s$ et $t$ sont dans le même morceau de $C(\{a,b\})$ si et seulement si $e(s)$ et $e(t)$ sont dans le même morceau de $C(\{e(a), e(b)\})$.

\rubrique{Énoncés}
\begin{enonce}[Page 15]
Soient $a < b < c$ dans un ensemble ordonné. Alors $X_{\{a,b\}}(c) = \mathcal L_{>b}$, $X_{\{b,c\}}(a) = \mathcal L_{<b}$ et $X_{\{c,a\}}(b) = \,]a,c[$. Si l'ordre est dense et si $p, q, r$ sont deux à deux distincts et comparables, $\mathcal R(p,q,r)$ a lieu si et seulement si $X_{\{p,q\}}(r) \cap X_{\{q,r\}}(p) = \emptyset$.
\end{enonce}

Sur une chaîne $a < b < c$, chaque paire découpe le reste de la chaîne en trois morceaux : au-dessous, entre, au-dessus. Le trait épais est le morceau qui contient le troisième point.
\begin{center}
\begin{tikzpicture}[x=1cm,y=0.75cm]
\foreach \row/\p/\q/\lo/\hi/\lab in {0/1.5/3/3/6.3/{$X_{\{a,b\}}(c) = \mathcal L_{>b}$}, -1/3/4.5/-0.3/3/{$X_{\{b,c\}}(a) = \mathcal L_{<b}$}, -2/1.5/4.5/1.5/4.5/{$X_{\{c,a\}}(b) = \,]a,c[$}} {
  \draw[gray!60] (-0.3,\row) -- (6.3,\row);
  \draw[line width=2.2pt, blue!55] (\lo,\row) -- (\hi,\row);
  \foreach \x in {1.5,3,4.5} \fill (\x,\row) circle (1.6pt);
  \draw[fill=white] (\p,\row) circle (2.6pt);
  \draw[fill=white] (\q,\row) circle (2.6pt);
  \node[anchor=west] at (6.6,\row) {\lab};
}
\foreach \x/\n in {1.5/a,3/b,4.5/c} \node[below] at (\x,-2.15) {$\n$};
\end{tikzpicture}
\end{center}
{\small Les cercles blancs sont les deux points de la paire, exclus de $C(\varepsilon)$.\par}

\begin{proof}
Si $b < t$ et $a < b$, un élément $s$ est dans le même morceau que $t$ exactement quand il est au-dessus de $a$ et de $b$ : $t$ n'est ni sous $a$ ni strictement entre $a$ et $b$. Un tel $s$ est dans $C(\{a,b\})$, d'où $X_{\{a,b\}}(c) = \mathcal L_{>b}$ ; de même $X_{\{b,c\}}(a) = \mathcal L_{<b}$, et, la relation étant symétrique en la paire, $X_{\{c,a\}}(b) = \,]a,c[$. Trois éléments deux à deux distincts et comparables forment une chaîne, et l'un des six ordres possibles a lieu. Si $q$ est au milieu, les deux morceaux sont $\mathcal L_{>q}$ et $\mathcal L_{<q}$, disjoints. Si le milieu est $p$, disons $q < p < r$, les morceaux sont $\mathcal L_{>p}$ et $]q,r[$, qui contiennent tous deux un point de $]p,r[$, non vide par densité ; les quatre autres cas sont semblables.
\end{proof}

\begin{enonce}[Pages 11 à 13]
Soient deux ensembles ordonnés filtrants croissants et décroissants, et $e$ une bijection de l'un sur l'autre qui respecte la comparabilité et l'intermédiarité stricte. Alors $e$ est un isomorphisme d'ordres ou un anti-isomorphisme. Plus précisément, si $a < b$, on a $u \leq v$ si et seulement s'il existe $x$ et $y$, avec $x = a$ ou $\mathcal R(b,a,x)$, $y = b$ ou $\mathcal R(a,b,y)$, tels que $\overline{\mathcal R}(x,u,y)$, $\overline{\mathcal R}(x,v,y)$ et $\overline{\mathcal R}(x,u,v)$. Enfin, $\overline{\mathcal R}(a,b,c)$ équivaut à : $\mathcal R(a,b,c)$, ou $b \in \{a,c\}$ avec $a$ et $c$ comparables.
\end{enonce}

\begin{proof}
La condition sur $x$ dit $x \leq a$, celle sur $y$ dit $y \geq b$. Si $u \leq v$, la filtration b) donne $x \leq u, a$ et $y \geq v, b$, et $x \leq u \leq v \leq y$ donne les trois conditions. Inversement, $x \leq a < b \leq y$ donne $x < y$ ; $\overline{\mathcal R}(x,u,y)$ ne peut alors avoir lieu que sous la forme $x \leq u \leq y$, et de même pour $v$ ; si $\overline{\mathcal R}(x,u,v)$ a lieu sous la forme $v \leq u \leq x$, alors $u = x$ et $v \leq x \leq v$, donc $u = v$ ; dans tous les cas $u \leq v$. La forme exacte de $\overline{\mathcal R}$ se vérifie cas par cas. Ainsi $\leq$ s'écrit à partir de $a$, $b$, de $\mathcal R$ et de la comparabilité seuls. Si l'ordre de départ n'a aucun couple $a < b$, c'est l'égalité, et la comparabilité respectée force l'égalité à l'arrivée. Sinon, soit $a < b$ ; $e(a)$ et $e(b)$ sont comparables et distincts. Si $e(a) < e(b)$, la description précédente, transportée par $e$, donne $u \leq v \Leftrightarrow e(u) \leq e(v)$. Si $e(b) < e(a)$, on remplace l'ordre d'arrivée par l'ordre opposé, qui a la même intermédiarité, la même comparabilité, et reste filtrant dans les deux sens.
\end{proof}

\noindent\emph{L'idée.} Pour trois points d'une chaîne, celui du milieu se reconnaît sur les découpages : $q$ est entre $p$ et $r$ exactement quand le morceau de $C(\{p,q\})$ qui contient $r$ et celui de $C(\{q,r\})$ qui contient $p$ sont disjoints, la densité les faisant se rencontrer dans les autres cas. Une bijection qui respecte les découpages respecte donc l'intermédiarité stricte, et celle-ci, avec la comparabilité, fixe l'ordre à l'opposé près.

\begin{encadre}
\begin{theoreme}[D'après les pages 11 à 15, \emph{l'ordre se lit sur les découpages}, forme complétée par l'édition\piste{156-3-betweenness-from-cuts}]
Une bijection entre deux tronçons ordonnés qui respecte la comparabilité et, pour chaque paire comparable $\varepsilon$, la partition de $C(\varepsilon)$ en morceaux, est un isomorphisme d'ordres ou un anti-isomorphisme. La comparabilité seule n'y suffit pas : sur le tronçon $\mathbb Q$, la transposition de $0$ et $1$ respecte la comparabilité sans être ni croissante ni décroissante.
\end{theoreme}
\end{encadre}

\begin{proof}
D'après l'énoncé de la page~15, appliqué dans les deux tronçons, et parce que $e$ envoie le morceau $X_{\{p,q\}}(r)$ sur le morceau $X_{\{e(p),e(q)\}}(e(r))$, la bijection $e$ respecte l'intermédiarité stricte ; on conclut par l'énoncé des pages~11 à~13. Pour $\mathbb Q$, les conditions a) à d) sont immédiates (minimum, maximum, milieu) ; tout couple y est comparable, et la transposition $\sigma$ de $0$ et $1$ vérifie $\sigma(1) = 0 < 1 = \sigma(0)$, alors que $\sigma(1) = 0 < 2 = \sigma(2)$.
\end{proof}

\begin{remarque}
La seconde phrase de l'énoncé, sur la comparabilité seule, est de l'édition. Des conditions de la page~8, seules la divisibilité c) et la filtration b) servent ; a), a$'$) et d) n'interviennent pas. La divisibilité rend non vides les deux autres intersections de la page~15. La filtration b) sert seulement dans le lemme des pages~11 à~13. Il n'est pas nécessaire de déduire $\mathrm{Drap}_2$ de $\mathcal R$, puisque la comparabilité fait partie des données de la page~14. L'énoncé vaut donc pour tout ensemble ordonné dense et filtrant dans les deux sens.
\end{remarque}

\begin{remarque}
La version large de l'intermédiarité est $\mathcal R(a,b,c)$, ou $b \in \{a,c\}$ \emph{avec $a$ et $c$ comparables}. La forme \q{$\mathcal R(a,b,c)$ ou $b \in \{a,c\}$} que la lecture substitue à la marge de la page~11 est fausse pour $a$ et $c$ incomparables. Dans $\mathbb N^2$ ordonné produit, $\overline{\mathcal R}((0,1),(0,1),(1,0))$ n'a pas lieu. Le lemme de la page~13 ne rencontre pas ce cas, puisqu'il est appliqué avec $x < y$.
\end{remarque}

\begin{remarque}
La reconstruction d'un ordre partiel, à l'opposé près, à partir de son intermédiarité stricte, objet des pages~11 à~13, est étudiée par Courcelle (2020, §~1 et théorème~7) \cite{courcelle2020}, qui cite pour l'axiomatisation J.~Lihová (2000).
\end{remarque}

\subsection*{La comparabilité se lit aussi sur l'intermédiarité (page 11)}

\rubrique{Énoncés} Le lemme de la page~11 ne suppose, pour les tronçons, que l'intermédiarité stricte (\lot{156-3}{1}{11}). La divisibilité permet en effet d'en tirer la comparabilité.

\begin{enonce}[Grothendieck, lemme de la page 11]
Dans un ensemble ordonné dense, deux éléments distincts $a$ et $b$ sont comparables si et seulement s'il existe $c$ tel que $\mathcal R(a,c,b)$. Une bijection entre deux tronçons ordonnés qui respecte l'intermédiarité stricte est donc un isomorphisme d'ordres ou un anti-isomorphisme.
\end{enonce}

\begin{proof}
Si $a < b$, la densité donne $c$ avec $a < c < b$ ; et $\mathcal R(a,c,b)$ entraîne $a < b$ ou $b < a$. Une bijection qui respecte $\mathcal R$ respecte donc la comparabilité, et l'énoncé des pages~11 à~13 s'applique.
\end{proof}

\subsection*{L'interstice entre deux tronçons (pages 24 à 28)}

\rubrique{Conventions} Un \emph{pseudo-tronçon} d'un tronçon $\mathcal L$ est un point $\{a\}$, ou une partie non vide décrite par une extrémité inférieure et une extrémité supérieure, chacune présente ou absente, incluse ou exclue : $]a,b[$, $[a,b]$, $\mathcal L_{<a}$, $\mathcal L_{\geq b}$ et ainsi de suite (\lot{156-3}{2}{24}, \lot{156-3}{2}{26}). On écrit $T \prec T'$ si $t < t'$ pour tous $t \in T$, $t' \in T'$. Deux pseudo-tronçons sont en \emph{position modérée} si leurs extrémités, prises ensemble, forment une chaîne. Ils \emph{se raccordent} si l'extrémité supérieure de $T$ est l'extrémité inférieure de $T'$ et appartient à l'un des deux (\lot{156-3}{2}{27}).

\rubrique{Énoncés} Soient $a$ l'extrémité supérieure de $T$ et $b$ l'extrémité inférieure de $T'$. La Proposition de la page~28 donne pour équivalentes trois conditions (\lot{156-3}{2}{28}) :
\begin{enumerate}
\item[a)] $T \prec T'$, et $T$, $T'$ ne se raccordent pas ;
\item[b)] il existe $x$ avec $T \subset \mathcal L_{<x}$ et $T' \subset \mathcal L_{>x}$ ;
\item[c)] il existe un pseudo-tronçon $S$, $T \prec S \prec T'$, qui se raccorde à $T$ et à $T'$.
\end{enumerate}
L'ensemble $S$, l'\emph{interstice}, y est décrit comme celui de tous les $x$ de la condition b). Le corollaire~1 fait de même à gauche d'un seul tronçon $T$ : ses minorants stricts formeraient un pseudo-tronçon qui se raccorde à $T$ ; le corollaire~2 est l'énoncé dual.

\noindent\emph{L'idée.} Dans une chaîne, tout cela est clair. Mais un tronçon n'est pas une chaîne : deux points incomparables peuvent avoir les mêmes minorants stricts et les mêmes majorants stricts. La droite à origine dédoublée, que la lecture donne à propos de la page~22, en est le modèle, et elle met en défaut les trois énoncés.

Soit $\mathcal D$ l'ensemble des rationnels dont on a dédoublé l'origine en $0$ et $0'$, incomparables, tous deux au-dessus des rationnels négatifs et au-dessous des positifs. C'est un tronçon ordonné.
\begin{center}
\begin{tikzpicture}[x=1.5cm,y=1cm]
\draw[line width=0.8pt] (-2.2,0) -- (-0.12,0);
\draw[line width=0.8pt] (0.12,0) -- (2.2,0);
\fill (0,0.22) circle (1.8pt) node[above] {$0$};
\fill (0,-0.22) circle (1.8pt) node[below] {$0'$};
\foreach \x/\n in {-1/-1,1/1} { \draw (\x,-0.07) -- (\x,0.07); \node[below] at (\x,-0.1) {$\n$}; }
\end{tikzpicture}
\end{center}

\begin{encadre}
\begin{contrexemple}[Proposition et corollaires de la page 28]
Dans le tronçon $\mathcal D$ :
\begin{enumerate}
\item[(i)] $T = \,]{-1}, 0[$ et $T' = \{0'\}$ satisfont a), mais ni b) ni c) ;
\item[(ii)] pour $T = \,]{-1}, 0[$ et $T' = \,]0, 1[$, en position modérée, les $x$ de la condition b) sont $0$ et $0'$, et $\{0, 0'\}$ n'est pas un pseudo-tronçon ;
\item[(iii)] les minorants stricts de $]0, 1[$ sont $\mathcal D_{<0} \cup \{0, 0'\}$, et les majorants stricts de $]{-1}, 0[$ sont $\{0, 0'\} \cup \mathcal D_{>0}$ : aucun des deux n'est un pseudo-tronçon.
\end{enumerate}
\end{contrexemple}
\end{encadre}

\begin{proof}
(i) Tout élément de $]{-1},0[$ est strictement négatif, donc au-dessous de $0'$, et les extrémités $0$ et $0'$ sont distinctes : a) a lieu. Un $x < 0'$ est strictement négatif, et il y a des éléments de $]{-1}, 0[$ au-dessus de lui : b) est en défaut. Un $S$ comme en c) aurait $0$ et $0'$ pour extrémités, alors qu'ils sont incomparables. (ii) et (iii) Un pseudo-tronçon qui contient $0$ et $0'$ a toute extrémité inférieure strictement négative et toute extrémité supérieure strictement positive ; il contient donc des points de $]{-1}, 0[$ et de $]0, 1[$. Aucun des trois ensembles n'est dans ce cas.
\end{proof}

La Proposition redevient vraie quand on inclut la position modérée dans la relation $\prec$, ce que suggère une note marginale de la page~27, et quand on décrit l'interstice par ses extrémités.

\begin{encadre}
\begin{theoreme}[Page 28, forme corrigée par l'édition]
Soient $T$ et $T'$ deux pseudo-tronçons d'un tronçon, en position modérée, $a$ l'extrémité supérieure de $T$ et $b$ l'extrémité inférieure de $T'$. Si $T \prec T'$, alors $a \leq b$. Les conditions a), b) et c), où $\prec$ comprend la position modérée, sont équivalentes. Sous ces conditions, $S$ est unique : c'est le pseudo-tronçon d'extrémités $a$ et $b$ qui contient $a$ si et seulement si $a \notin T$, et $b$ si et seulement si $b \notin T'$.

De même, si $T$ a une extrémité inférieure $c$ et un minorant strict, un seul pseudo-tronçon $S \prec T$ se raccorde à $T$ et n'a pas de minorant strict : c'est $\mathcal L_{\leq c}$ si $c \notin T$ et $\mathcal L_{<c}$ si $c \in T$. L'énoncé dual vaut à droite.
\end{theoreme}
\end{encadre}

\begin{proof}
La position modérée rend $a$ et $b$ comparables. Si l'on avait $b < a$, la densité donnerait un élément commun à $T$ et $T'$, ou un élément de $T'$ au-dessous d'un élément de $T$, contre $T \prec T'$.

a)~$\Rightarrow$~b). Si $a < b$, tout $x$ strictement entre $a$ et $b$ convient. Si $a = b$, ce point n'est ni dans $T$ ni dans $T'$, puisqu'ils ne se raccordent pas, et $x = a$ convient. b)~$\Rightarrow$~a). Il faut exclure $a = b \in T$ (le cas $a = b \in T'$ est dual). On aurait $a < x$ et $a \notin T'$ ; comme $\mathcal L_{>a}$ est filtrant décroissant, $T'$ a un élément sous $x$, ce qui contredit b). a)~$\Rightarrow$~c). Le pseudo-tronçon de l'énoncé convient, et ses extrémités $a \leq b$ sont comparables à celles de $T$ et de $T'$. c)~$\Rightarrow$~a). On a $T \prec S \prec T'$, d'où $T \prec T'$. Si $T$ et $T'$ se raccordaient, les deux extrémités de $S$ seraient confondues avec $a$, $S$ serait le point $\{a\}$, et $a$ serait aussi dans $T$ ou dans $T'$, contre $T \prec S \prec T'$. L'unicité vient de ce que le raccord impose les extrémités de $S$, et $\prec$ leur appartenance.

Pour l'interstice de gauche, l'énoncé se vérifie sur les deux formes de $S$. Un minorant strict $x$ de $S$ vérifierait $x < c$, donc $x \in S$ et $x < x$.
\end{proof}

\rubrique{Non démontré ici} Les axiomes des réseaux par découpages (pages~1 à~5) ; les remarques de la page~16 ; les parties modérées fermées (pages~17 à~21) ; la topologie (pages~21 à~24) ; les opérations sur le bord (pages~24 à~26) ; l'algèbre des parties modérées (pages~29 à~39).
\section[Cote 156-4 : les parties saturées ne forment pas une algèbre de Boole]{Cote 156-4 : les parties saturées ne forment pas une algèbre de Boole\protect\verifie{Order/Folder156_4}}\label{sec:156-4}

\rubrique{Le feuillet} La cote 156-4, chapitre~IV de \emph{Vers une géométrie des formes}, \q{Analysis situs (première mouture)}, est datée de sa main du 10 au 12~juin 1986. Elle part d'un espace stratifié et en dégage peu à peu une structure abstraite : un ensemble ordonné $(\mathcal M, \leq)$ de \emph{multistrates} et une relation symétrique $R$, la \emph{compatibilité}, réflexive et héritée vers le bas. Aux pages~65 à~68, deux multistrates sont \emph{disjointes} si elles sont compatibles et n'ont aucun minorant commun ; le \emph{cosupport} d'une partie $\Phi \subset \mathcal M$ est l'ensemble des multistrates disjointes de tous les éléments de $\Phi$, le \emph{support} est le cosupport du cosupport, et une partie est \emph{saturée} si elle est égale à son support (\lot{156-4}{4}{65}). La page~68 conclut : \q{Je présume qu'on a en fait une algèbre de Boole (\emph{ultra-stonienne}, à cause des Sup quelc.)} (\lot{156-4}{4}{68}).

\rubrique{Contexte} Une relation symétrique $\perp$ sur un ensemble définit une \emph{polarité}, notion classique : à une partie $\Phi$ on associe $\Phi^\perp$, les éléments orthogonaux à tous ceux de $\Phi$, et les parties fermées sont celles qui vérifient $\Phi^{\perp\perp} = \Phi$. Pour l'orthogonalité dans un espace euclidien, les fermés sont les sous-espaces, et ils ne forment pas une algèbre de Boole. Les axiomes du dossier n'excluent pas ce phénomène.

\rubrique{Énoncés}
\begin{enonce}[Lecture, pages 66 et 67, forme générale]
Soient $(\mathcal M, \leq)$ un ensemble ordonné et $R$ une relation symétrique sur $\mathcal M$. Toute intersection de parties saturées est saturée, le cosupport d'une partie quelconque est saturé, et sur les parties saturées le cosupport est une involution qui renverse l'inclusion, avec $S \cap \mathrm{cosupp}(S) = \emptyset$ et $\mathrm{supp}(S \cup \mathrm{cosupp}(S)) = \mathcal M$. Les parties saturées forment donc un treillis complet orthocomplémenté, de borne inférieure l'intersection et de borne supérieure le support de la réunion.
\end{enonce}

\begin{proof}
Écrivons $\Phi'$ pour le cosupport. La disjonction est symétrique, puisque $R$ l'est et que la condition sur les minorants l'est aussi. Si $\Phi \subset \Psi$, alors $\Psi' \subset \Phi'$, et tout élément de $\Phi$ est disjoint de tout élément de $\Phi'$, d'où $\Phi \subset \Phi''$. En appliquant cette inclusion à $\Phi'$, puis la décroissance à $\Phi \subset \Phi''$, on obtient $\Phi''' = \Phi'$ : un cosupport est saturé. Si les $S_i$ sont saturées et $S = \bigcap S_i$, alors $S \subset S_i$ donne $S'' \subset S_i'' = S_i$ pour tout $i$, donc $S'' \subset S$, et l'inclusion inverse est toujours vraie. Aucune multistrate n'est disjointe d'elle-même, puisqu'elle est son propre minorant : $S \cap S' = \emptyset$. Enfin, pour $S$ saturée, un élément disjoint de tout $S \cup S'$ serait dans $S'$ et dans $S'' = S$, ce qui est exclu ; le cosupport de $S \cup S'$ est vide, et le cosupport du vide est $\mathcal M$.
\end{proof}

Le contre-exemple est un modèle à sept éléments : quatre multistrates minimales $a, b, c, d$ et trois multistrates $v_{ab}$, $v_{bc}$, $v_{cd}$, chacune au-dessus de la paire qu'elle indexe. La compatibilité est la relation engendrée par les paires d'éléments d'un même $\mathcal M_{\leq v}$.
\begin{center}
\begin{tikzpicture}[x=1.4cm,y=1.1cm]
\foreach \n/\x in {a/0,b/1,c/2,d/3} \node (\n) at (\x,0) {$\n$};
\node (vab) at (0.5,1) {$v_{ab}$};
\node (vbc) at (1.5,1) {$v_{bc}$};
\node (vcd) at (2.5,1) {$v_{cd}$};
\draw (a) -- (vab) -- (b) -- (vbc) -- (c) -- (vcd) -- (d);
\end{tikzpicture}
\end{center}

\noindent\emph{L'idée.} Les parties saturées sont les fermés de la polarité définie par la disjonction, et rien n'oblige les fermés d'une polarité à former un treillis distributif. Ici les paires disjointes dessinent le chemin $a - b - c - d$ : $\{b\}$ et $\{c\}$ n'ont aucun voisin commun, si bien que leur borne supérieure est $\mathcal M$ tout entier, bien plus que leur réunion, et $d$, qui n'est ni dans $\{b\}$ ni dans $\{c\}$, se retrouve sous cette borne.

\begin{encadre}
\begin{contrexemple}[Énoncé de l'édition, page 68]
Dans ce modèle, $\leq$ est un ordre, $R$ est réflexive, symétrique et héritée vers le bas, chaque $\mathcal M_{\leq v}$ est formé d'éléments deux à deux compatibles et $\mathcal M$ est connexe, de sorte que la condition C\,4 est vide. Les parties saturées sont exactement
\[
\emptyset, \quad \{b\}, \quad \{c\}, \quad \{a, c\}, \quad \{b, d\}, \quad \mathcal M,
\]
et le treillis qu'elles forment n'est pas distributif : $\{b, d\} \wedge (\{b\} \vee \{c\}) = \{b, d\}$, tandis que $(\{b, d\} \wedge \{b\}) \vee (\{b, d\} \wedge \{c\}) = \{b\}$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Deux éléments sont compatibles quand un même $\mathcal M_{\leq v}$ les contient ; ils sont disjoints quand de plus aucun élément n'est sous les deux. Les paires disjointes sont donc $\{a, b\}$, $\{b, c\}$ et $\{c, d\}$ : les trois $v$ ont un minorant commun avec chacun de leurs voisins, et $a$, $c$ par exemple ne sont pas compatibles. Le cosupport d'une partie est alors l'ensemble des voisins communs à tous ses éléments dans le chemin $a - b - c - d$, et le calcul des cent vingt-huit parties donne la liste annoncée : par exemple $\{b\}' = \{a, c\}$ et $\{a, c\}' = \{b\}$, $\{c\}' = \{b, d\}$ et $\{b, d\}' = \{c\}$, tandis que $\{b, c\}' = \emptyset$. Le support de $\{b\} \cup \{c\}$ est donc $\mathcal M$, et $\{b, d\} \cap \mathcal M = \{b, d\}$. De l'autre côté, $\{b, d\} \cap \{b\} = \{b\}$ et $\{b, d\} \cap \{c\} = \emptyset$, et le support de $\{b\}$ est $\{b\}$. En Lean, la liste des parties saturées et les deux calculs sont vérifiés par énumération exhaustive dans le noyau.
\end{proof}

\begin{remarque}
Le treillis obtenu est un hexagone : deux chaînes $\emptyset \subset \{b\} \subset \{b, d\} \subset \mathcal M$ et $\emptyset \subset \{c\} \subset \{a, c\} \subset \mathcal M$. La lecture notait que la distributivité tombe en général pour une relation symétrique quelconque ; le modèle montre qu'elle tombe déjà sous les hypothèses que le dossier pose sur $(\mathcal M, \leq, R)$ jusqu'à la page~64. Le modèle ne code que cette structure ; les figures et les axiomes C\,1 à C\,3, qui portent sur elles, ne sont pas représentés.
\end{remarque}

\subsection*{Les strates d'une figure (pages 53 à 57)}

\rubrique{Énoncés} À partir de la page~52, l'objet de départ est l'ensemble $\mathfrak F$ des figures, ordonné par la relation \q{être une sous-figure}\verifie[\leanblobmain]{Order/Folder156_4Axioms}. Quatre axiomes portent sur cet ordre seul : toute famille majorée de figures a une borne supérieure (C\,1) ; toute figure est la borne supérieure de ses \emph{strates}, les figures irréductibles qu'elle majore (C\,2), une figure étant irréductible, ou multistrate, quand elle appartient à toute famille dont elle est la borne supérieure ; deux figures dont les strates sont deux à deux compatibles, c'est-à-dire majorées, sont compatibles (C\,3) ; deux multistrates de composantes connexes différentes sont compatibles (C\,4) (\lot{156-4}{3}{53}, \lot{156-4}{3}{54}, \lot{156-4}{3}{58}, \lot{156-4}{4}{64}). On note $\overline F$ l'ensemble des strates de $F$.

Le corollaire~1 de la page~54 dit que $F \mapsto \overline F$ transforme les bornes supérieures en réunions. La Proposition de la page~56 en tire a) que toute partie de $\overline F$ stable vers le bas est l'ensemble des strates d'une sous-figure de $F$, et b) que toute famille non vide de figures a une borne inférieure, de strates les strates communes. Celle des pages~56 et~57 décompose les sous-figures de $F \vee G$, pour $F$ et $G$ disjointes, en $F' \vee G'$ avec $F' \leq F$ et $G' \leq G$ (\lot{156-4}{3}{56}, \lot{156-4}{3}{57}).

\noindent\emph{L'idée.} Une figure irréductible n'est pas une borne supérieure de figures plus petites. Cela ne l'empêche pas d'être sous une borne supérieure $F \vee G$ sans être sous $F$ ni sous $G$. C'est la différence, dans un treillis, entre un élément irréductible et un élément premier ; elle disparaît dans un treillis distributif, et le losange $M_3$, qui ne l'est pas, la montre.

\begin{center}
\begin{tikzpicture}[x=1.3cm,y=0.95cm]
\node (z) at (0,0) {$0$};
\node (a) at (-1,1) {$a$};
\node (b) at (0,1) {$b$};
\node (c) at (1,1) {$c$};
\node (u) at (0,2) {$1$};
\foreach \n in {a,b,c} { \draw (z) -- (\n) -- (u); }
\end{tikzpicture}
\end{center}

\begin{encadre}
\begin{contrexemple}[Énoncés des pages 54, 56 et 57]
Le treillis $M_3 = \{0, a, b, c, 1\}$, où $a$, $b$, $c$ sont trois éléments incomparables, satisfait C\,1 à C\,4, et ses multistrates sont $a$, $b$ et $c$. On a $a \vee b = 1$, mais $\overline 1 = \{a,b,c\}$ n'est pas $\overline a \cup \overline b = \{a, b\}$. La partie $\{a, b\}$ de $\overline 1$ est stable vers le bas et n'est l'ensemble des strates d'aucune figure. Enfin $a$ et $b$ sont disjointes, et la sous-figure $c$ de $a \vee b$ n'est pas de la forme $F' \vee G'$ avec $F' \leq a$ et $G' \leq b$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Toute famille d'un treillis fini a une borne supérieure, et deux figures y sont toujours compatibles : C\,1, C\,3 et C\,4 sont immédiats. La borne supérieure de la famille vide est $0$, et $1 = a \vee b$ : ni $0$ ni $1$ n'est irréductible, et chacun est la borne supérieure de ses strates. Les ensembles de strates des cinq figures sont $\emptyset$, $\{a\}$, $\{b\}$, $\{c\}$ et $\{a,b,c\}$, ce qui donne les deux premiers points. Les $F' \vee G'$ du dernier point sont $0$, $a$, $b$ et $1$.
\end{proof}

\begin{enonce}[Forme corrigée de la lecture, pages 54 et 56]
Supposons C\,1 et que toute strate d'une borne supérieure de figures soit sous l'une d'elles. Alors $F \mapsto \overline F$ transforme les bornes supérieures en réunions, et toute partie de $\overline F$ stable vers le bas est l'ensemble des strates d'une sous-figure de $F$. Le b) de la page~56 vaut sous C\,1 seul.
\end{enonce}

\begin{proof}
L'hypothèse est exactement l'inclusion non évidente de la première assertion. Si $A \subset \overline F$ est stable vers le bas, elle est majorée par $F$ et a une borne supérieure $F' \leq F$, dont toute strate est sous un élément de $A$, donc dans $A$. Pour b), la famille des minorants d'une famille non vide est majorée, et sa borne supérieure, donnée par C\,1, est la borne inférieure cherchée ; une multistrate est sous elle si et seulement si elle est sous chaque membre.
\end{proof}

\subsection*{Le raffinement est un ordre (pages 69 à 84)}

\rubrique{Conventions} Un second ordre $F' \preccurlyeq F$, \q{$F'$ subdivise $F$}, s'ajoute à celui des sous-figures. L'axiome C\,6\,a) demande que, pour $F' \preccurlyeq F$ et $G \leq F$, il existe un unique $G'$ avec $G' \preccurlyeq G$ et $G' \leq F'$ : c'est la subdivision que $F'$ induit sur $G$. L'axiome C\,7$_0$ demande que toute subdivision d'une sous-figure $G$ de $F$ soit contenue dans une subdivision de $F$. Le \emph{raffinement} combine les deux ordres : $G \ll F$ s'il existe $F'$ avec $G \leq F' \preccurlyeq F$ (\lot{156-4}{4}{71}, \lot{156-4}{4}{72}, \lot{156-4}{4}{73}).

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 73, 82 et 83, démonstration complétée par l'édition]
Sous C\,6\,a), $F \preccurlyeq K \leq F$ entraîne $K = F$, et $F \leq H \preccurlyeq F$ entraîne $H = F$. Sous C\,6\,a) et C\,7$_0$, le raffinement $\ll$ est un ordre.
\end{theoreme}
\end{encadre}

\begin{proof}
Soit $F \preccurlyeq K \leq F$. La figure $F$, subdivision d'elle-même, induit sur $K$ une unique subdivision contenue dans $F$ ; or $K$ et $F$ conviennent toutes deux. De même, si $F \leq H \preccurlyeq F$, les figures $F$ et $H$ sont deux subdivisions de $F$ contenues dans $H$.

La réflexivité de $\ll$ est claire. Si $F \leq G' \preccurlyeq G$ et $G \leq H' \preccurlyeq H$, C\,7$_0$ donne $H'' \preccurlyeq H'$ avec $G' \leq H''$, et $F \leq H'' \preccurlyeq H$ : $\ll$ est transitive. Supposons $F \leq G' \preccurlyeq G \leq F' \preccurlyeq F$. De même, C\,7$_0$ donne $H \preccurlyeq F'$ avec $G' \leq H$, d'où $F \leq H \preccurlyeq F$ et $H = F$. Alors $G' \leq F \leq G'$, donc $G' = F$, et $F \preccurlyeq F' \preccurlyeq F$ donne $F' = F$. Il reste $F \preccurlyeq G \leq F$, donc $G = F$.
\end{proof}

\begin{remarque}
La page~73 passe par l'axiome de disjonction C\,5 et par un corollaire de la page~74, selon lequel une sous-figure stricte $K$ de $F$ aurait toujours une figure disjointe d'elle et non de $F$. La page~74 observe elle-même que ce corollaire ne suit pas des axiomes : les parties stables vers le bas de l'ensemble ordonné $\{0 < 1\}$, avec l'égalité pour subdivision, satisfont C\,1 à C\,8, et les figures $\{0\}$ et $\{0, 1\}$ y sont disjointes de la seule figure vide, l'une comme l'autre (\texttt{not\_cor\_p74}). Le lemme n'en a pas besoin. À la page~83, la page invoque pour une figure quelconque un axiome C\,8 qu'elle n'a posé que pour les multistrates ; C\,6\,a) suffit encore, et rend superflu l'axiome provisoire C\,8\,(0) de la page~82.
\end{remarque}

Le même fichier vérifie des énoncés voisins : le corollaire~3 de la page~48, qui demande que toute figure se subdivise elle-même, et la Proposition de la page~50 ; le lemme~1 de la page~77 ; la plus grande sous-figure de $G$ qui raffine $F'$, pour $G \ll F$ et $F' \leq F$ (page~76), sans la propriété de borne inférieure ; et le a) de la page~78, sous l'hypothèse ajoutée plus haut.

\rubrique{Non démontré ici} Que les axiomes de disjonction ultérieurs (C\,5 de la page~69, le \q{paquet d'axiomes de disjonction} de la page~85) rétablissent la distributivité des parties saturées ; le cas d'une relation $R$ toujours vraie, où les parties saturées sont les ouverts réguliers de $(\mathcal M, \leq)$ et forment une algèbre de Boole complète ; le lemme~2 de la page~78, que la page abandonne, et le b) de sa Proposition ; l'équivalence des pages~59 à~61 entre $(\mathfrak F, \leq)$ et $(\mathcal M, \leq, R)$ ; la décomposition des pages~56 et~57 sous l'hypothèse ajoutée.
\section[Cote 156-5 : le recollement des ultra-topologies]{Cote 156-5 : le recollement des ultra-topologies\protect\verifie[\leanblobmain]{Order/Folder156_5}}\label{sec:156-5}

\rubrique{Le feuillet} La cote 156-5, chapitre~V de \emph{Vers une géométrie des formes}, \q{Algèbre des figures}, quarante-huit pages datées de sa main du 14 au 18~juin 1986, s'écrit entre la première mouture de l'\emph{Analysis situs} (cote~156-4, section~\ref{sec:156-4}) et la deuxième (cote~156-6). Elle construit le modèle ensembliste des axiomes C\,1 à C\,8 de la première mouture. Une \emph{figure} d'un ensemble $L$ est une famille admissible de parties de $L$ : tout point d'un membre est dans un plus petit membre, et tout membre $A$ a une strate ouverte $A^\circ = A \smallsetminus \bigcup_{B \subsetneq A} B$ non vide (\lot{156-5}{1}{3}). Une \emph{sous-figure} est une partie de la famille stable par passage aux membres plus petits, une \emph{multiplicité} une figure qui a un plus grand membre, et deux figures sont \emph{compatibles} si elles sont sous-figures d'une même figure (\lot{156-5}{1}{7}, \lot{156-5}{1}{11}). Le 18~juin, la page~36 change de langage : \q{le point de vue des ultra-topologies est peut-être le plus pratique}. Une ultra-topologie est une topologie où toute réunion de fermés est fermée, une topologie d'Alexandrov, et une figure n'est plus qu'une partie $S \subset L$ munie d'une telle topologie, les membres étant les adhérences des points (\lot{156-5}{2}{36}). Le dernier problème du dossier, prolonger à toute une figure la subdivision d'une sous-figure (axiome C\,7), devient celui de recoller deux topologies le long d'un fermé (\lot{156-5}{2}{38}).

\rubrique{Conventions} Une ultra-topologie sur $S$ est codée par son préordre de spécialisation, $x \leq y$ si $x \in \overline{\{y\}}$. Les fermés sont les parties stables vers le bas, l'adhérence d'une partie $A$ est l'ensemble des $x$ situés sous un point de $A$, et une topologie est plus fine qu'une autre quand son préordre est plus petit. On fixe un espace $(S, \tau)$ d'Alexandrov, un fermé $T$, l'ouvert $U = S \smallsetminus T$, et une ultra-topologie $\tau'_0$ sur $T$ plus fine que la topologie induite. On note $\mathfrak T$ l'ensemble des ultra-topologies sur $S$ plus fines que $\tau$ qui induisent $\tau'_0$ sur $T$ : ce sont les subdivisions de la figure $(S, \tau)$ qui induisent la subdivision donnée de la sous-figure $T$.

\subsection*{La connexité des multiplicités}

\rubrique{Énoncés} L'axiome C\,4 de la première mouture demande que deux multiplicités situées dans des composantes connexes différentes de l'ensemble ordonné $\mathcal M$ des multiplicités soient compatibles (\lot{156-4}{4}{64}). Le dossier veut le rendre vide en montrant que $\mathcal M$ est connexe.

\begin{enonce}[Page 13]
\q{Si $\operatorname{card} L \geq 1$, alors les $X \in \mathcal M$ qui ont un élément minimal sont dans une même comp.\ connexe. Donc si l'on se borne aux figures ou multiplicités \emph{finies} [\dots] $\mathcal M$ est connexe. Donc l'axiome C\,4 [\dots] est automatique.} La page~14 étend la connexité aux figures infinies (\lot{156-5}{1}{13}, \lot{156-5}{1}{14}).
\end{enonce}

\noindent\emph{L'idée.} Le membre $L$ est l'ensemble tout entier : une figure dont $\{L\}$ est sous-figure a tous ses membres contenus dans $L$, donc dans $\{L\}$ par stabilité vers le bas, et se réduit à $\{L\}$. Cette multiplicité n'est ainsi comparable qu'à elle-même dans $\mathcal M$, et aucune figure ne la contient avec $\{\{x\}\}$.

\begin{encadre}
\begin{contrexemple}[Énoncé de la page 13]
Soit $L$ un ensemble qui a deux points distincts $x \neq y$. Alors $\{L\}$ et $\{\{x\}\}$ sont des multiplicités finies, $\{L\}$ est seule dans sa composante connexe de $\mathcal M$, et $\{L\}$ et $\{\{x\}\}$ ne sont pas compatibles. L'ensemble $\mathcal M$ n'est donc pas connexe, et l'axiome C\,4 est en défaut dans le modèle ensembliste.
\end{contrexemple}
\end{encadre}

\begin{proof}
Les deux familles sont admissibles : la strate ouverte de $L$ dans $\{L\}$ est $L$, non vide, et celle de $\{x\}$ dans $\{\{x\}\}$ est $\{x\}$. Si $\{L\}$ est une sous-figure d'une famille $G$, tout membre de $G$ est contenu dans $L$, donc appartient à $\{L\}$, et $G = \{L\}$. Si une multiplicité $G$ est une sous-figure de $\{L\}$, elle est contenue dans $\{L\}$ et non vide, puisqu'elle a un plus grand membre, et $G = \{L\}$. Ainsi $\{L\}$ n'est comparable dans $\mathcal M$ qu'à elle-même, et sa composante connexe est réduite à $\{L\}$ ; elle ne contient pas $\{\{x\}\}$, puisque $y \notin \{x\}$ donne $L \neq \{x\}$. Enfin une figure $H$ dont $\{L\}$ et $\{\{x\}\}$ seraient des sous-figures serait égale à $\{L\}$ et contiendrait $\{x\}$, ce qui est exclu.
\end{proof}

\begin{remarque}
L'argument de la page relie $\{L\}$ aux autres multiplicités par la famille $\{\{x\}, L \smallsetminus \{x\}\}$, qui n'a pas de plus grand élément et ne contient pas $L$. La multiplicité $\{A, \{x\}, A \cup \{x\}\}$ de la page~12 et le produit $F \boxtimes G$ de la page~14 ne sont pas admissibles : leur plus grand membre est réunion de membres strictement plus petits, et sa strate ouverte est vide. Le contre-exemple vaut déjà pour un ensemble $L$ à deux points et des figures finies, le cas que la page tient pour suffisant. La lecture modernisée montre de plus que $\mathcal M$ est connexe pour les figures finies à membres finis d'un ensemble $L$ infini ; ce point n'est pas formalisé.
\end{remarque}

\subsection*{La subdivision prolongée comme topologie recollée}

La page~38 pose le problème : trouver une topologie $\tau''$ sur $S$ entre $\tau'_0$ et $\tau$, \q{situation mixte} entre topologies initiales et finales. Les pages~39 à~41 construisent la topologie dont les fermés sont les $X$ tels que $X \cap U$ est fermé pour $\tau$, $X \cap T$ fermé pour $\tau'_0$, et $\overline{X \cap U}^{(\tau)} \cap T \subset X$ (\lot{156-5}{2}{40}, \lot{156-5}{3}{41}).

\noindent\emph{L'idée.} Le préordre $\tau'$ garde de $\tau$ toutes les relations $x \leq y$ avec $y \in U$, et prend sur $T$ la subdivision donnée $\tau'_0$. Une topologie de $\mathfrak T$ ne peut pas avoir davantage de relations : sous un point de $T$ elle est tenue par $\tau'_0$, puisque $T$ est fermé, et sous un point de $U$ par $\tau$. Le recollement est donc la moins fine des subdivisions cherchées.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 40 à 45, \emph{lemme du recollement}]
Soit $\tau'$ le préordre sur $S$ défini par : pour $x, y \in T$, $x \leq_{\tau'} y$ si et seulement si $x \leq_{\tau'_0} y$ ; pour $y \in U$, $x \leq_{\tau'} y$ si et seulement si $x \leq_\tau y$ ; jamais un point de $U$ sous un point de $T$. Alors $\tau'$ est un préordre, il appartient à $\mathfrak T$, et toute topologie de $\mathfrak T$ est plus fine que $\tau'$ : $\tau'$ est la moins fine des topologies de $\mathfrak T$. De plus, une partie de $S$ est fermée pour $\tau$ si et seulement si elle est fermée pour $\tau'$ et que sa trace sur $T$ est fermée pour $\tau|_T$.
\end{theoreme}
\end{encadre}

\begin{proof}
La réflexivité est immédiate. Pour la transitivité, soient $x \leq_{\tau'} y \leq_{\tau'} z$. Si $z \in T$, alors $y \in T$ et $y \leq_{\tau'_0} z$, donc $x \in T$ et $x \leq_{\tau'_0} y$, d'où $x \leq_{\tau'_0} z$. Si $z \in U$, alors $y \leq_\tau z$ ; et $x \leq_{\tau'} y$ entraîne $x \leq_\tau y$, directement si $y \in U$, parce que $\tau'_0$ est plus fine que $\tau$ si $y \in T$ ; d'où $x \leq_\tau z$. Ce dernier argument montre aussi que $\tau'$ est plus fine que $\tau$, et sur $T$ le préordre $\tau'$ est par définition celui de $\tau'_0$. Soit $\tau'' \in \mathfrak T$, et $x \leq_{\tau''} y$. Si $y \in T$, alors $x \leq_\tau y$, et $x \in T$ parce que $T$ est fermé pour $\tau$ ; comme $\tau''$ induit $\tau'_0$, on a $x \leq_{\tau'_0} y$, donc $x \leq_{\tau'} y$. Si $y \in U$, $x \leq_{\tau} y$ suffit. Enfin un fermé $X$ de $\tau$ est fermé pour la topologie plus fine $\tau'$, et sa trace sur $T$ l'est pour $\tau|_T$. Réciproquement, soient $X$ ainsi, $y \in X$ et $x \leq_\tau y$ : si $y \in U$, $x \leq_{\tau'} y$ donne $x \in X$ ; si $y \in T$, alors $x \in T$ et la trace donne $x \in X$.
\end{proof}

\noindent\emph{L'idée.} Par le lemme, une topologie de $\mathfrak T$ a un préordre contenu dans celui de $\tau'$, et elle coïncide avec lui sur $T$. La seule liberté qui lui reste est d'ôter des relations $x \leq y$ avec $y \in U$, c'est-à-dire de rétrécir les adhérences des points de $U$ ; les garder intactes force l'égalité.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 48, \emph{la condition évidente}]
Une topologie $\tau'' \in \mathfrak T$ est égale à $\tau'$ si et seulement si, pour toute partie $A \subset U$, l'adhérence de $A$ pour $\tau''$ est son adhérence pour $\tau$. Il suffit de le demander pour les points de $U$.
\end{theoreme}
\end{encadre}

\begin{proof}
Pour $A \subset U$, l'adhérence de $A$ est la réunion de celles de ses points, et l'adhérence d'un point $y$ est l'ensemble des $x \leq y$ ; la condition sur les parties équivaut donc à celle sur les points, $x \leq_{\tau''} y \Leftrightarrow x \leq_\tau y$ pour tout $y \in U$. Elle est vraie pour $\tau'$ par définition. Si $\tau''$ la vérifie, le préordre de $\tau''$ est déjà contenu dans celui de $\tau'$ par le lemme. Inversement, soit $x \leq_{\tau'} y$ : si $x, y \in T$, alors $x \leq_{\tau'_0} y$, donc $x \leq_{\tau''} y$ parce que $\tau''$ induit $\tau'_0$ ; si $y \in U$, alors $x \leq_\tau y$, donc $x \leq_{\tau''} y$ par la condition.
\end{proof}

\subsection*{\q{C'est ultra faux}}

Les pages~41 et~42 avaient énoncé une autre caractérisation de $\tau'$, notée e) : (i) $\tau'$ est dans $\mathfrak T$ ; (ii), (iii) elle induit $\tau$ sur $U$ et y donne le même ensemble ordonné quotient ; (iv) la topologie $\tau$ est finale pour $(S, \tau') \to S$ et $(T, \tau|_T) \to S$. La marge de la page~42 dit \q{C'est faux}, celle de la page~47 \q{c'est faux !!}, et la page~48 \q{C'est ultra faux}, sur un croquis où $I'$ a trois éléments et $I$ deux (\lot{156-5}{3}{42}, \lot{156-5}{3}{47}, \lot{156-5}{3}{48}). La forme explicite qui suit est celle de la lecture modernisée.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=stealth]
\foreach \i/\X/\lab in {0/0/{$\tau$}, 1/3.6/{$\tau'$}, 2/7.2/{$\tau''$}} {
  \node (a\i) at (\X,0) {$a$};
  \node (c\i) at (\X+1.4,0) {$c$};
  \node (b\i) at (\X+0.7,1.3) {$b$};
  \node at (\X+0.7,-0.75) {\lab};
}
\draw[->] (a0) -- (b0); \draw[->] (c0) -- (b0); \draw[<->] (a0) -- (c0);
\draw[->] (a1) -- (b1); \draw[->] (c1) -- (b1);
\draw[->] (a2) -- (b2);
\end{tikzpicture}
\caption{Les trois préordres du contre-exemple de la page~48 sur $S = \{a, b, c\}$, $T = \{a, c\}$ ; une flèche $x \to y$ signifie $x \leq y$, c'est-à-dire $x \in \overline{\{y\}}$. À gauche $\tau$, où $a$ et $c$ sont équivalents ; au milieu la topologie recollée $\tau'$ ; à droite la concurrente $\tau''$, où $c$ est isolé. Figure de l'édition ; Grothendieck dessine $I'$ au-dessus de $I$, un point isolé relié à $b$ par un trait épais hachuré, et une flèche $a \to b$ (\lot{156-5}{3}{48}).}
\label{fig:156-5-ultrafaux}
\end{figure}

\noindent\emph{L'idée.} Les conditions de e) suffisent à retrouver $\tau$ à partir de $\tau''$ et de $\tau|_T$, mais non les adhérences des points de $U$, que la condition évidente exige. Ici $\tau''$ retire $c$ de l'adhérence de $b$ ; comme $a$ y reste, et que $a$ et $c$ sont équivalents pour $\tau|_T$, la trace sur $T$ rend la relation perdue, et $\tau$ demeure finale.

\begin{encadre}
\begin{contrexemple}[Énoncé e) des pages 41 et 42, réfuté page 48]
Sur $S = \{a, b, c\}$, soient $T = \{a, c\}$, $\tau$ le préordre où $a$ et $c$ sont équivalents et inférieurs à $b$, $\tau'_0$ l'ordre discret sur $T$, et $\tau''$ l'ordre où $a < b$ et $c$ est isolé (figure~\ref{fig:156-5-ultrafaux}). Ces données vérifient les hypothèses du lemme du recollement. La topologie $\tau''$ appartient à $\mathfrak T$, induit $\tau$ sur $U = \{b\}$, et $\tau$ est finale pour $(S, \tau'') \to S$ et $(T, \tau|_T) \to S$ : une partie de $S$ est fermée pour $\tau$ si et seulement si elle l'est pour $\tau''$ et que sa trace sur $T$ l'est pour $\tau|_T$. Pourtant $\tau'' \neq \tau'$ : l'adhérence de $\{b\}$ est $S$ pour $\tau$ et $\tau'$, et $\{a, b\}$ pour $\tau''$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Le préordre recollé est $x \leq_{\tau'} y$ si et seulement si $x = y$ ou $y = b$ : c'est l'ordre $a < b$, $c < b$. Dans $\tau''$, $c \not\leq b$, alors que $c \leq_\tau b$. Les autres conditions portent sur trois points et huit parties ; en Lean elles sont vérifiées par énumération exhaustive dans le noyau. Pour (iv), par exemple, $\{a, b\}$ est fermée pour $\tau''$, mais sa trace $\{a\}$ sur $T$ ne l'est pas pour $\tau|_T$, où $c \leq a$.
\end{proof}

\begin{remarque}
La page~48 conclut juste après le croquis par la condition évidente, encadrée ci-dessus, et la lecture la démontre ; la formalisation confirme les deux gestes de la page. Le lemme et la condition valent pour des préordres quelconques, sans hypothèse de finitude. Dans le langage des figures, la condition est la réunion des conditions c) et d) de la page~31, que le dossier croyait chacune suffisante (\lot{156-5}{2}{31}) ; la marge de la page~42, \q{C'est une condition que j'avais d'abord oubliée à la page~31 !}, le dit. La subdivision prolongée $F' = G' \cup (F \smallsetminus G)$ de la page~29 reprend la formule de C\,4 dans la première version des axiomes de la première mouture (\lot{156-4}{3}{47}). Le recollement d'un ouvert et d'un fermé complémentaire est, pour les topos, celui de SGA~4, exposé~IV, §~9 \cite{sga4-1} ; la page ne fait pas le rapprochement.
\end{remarque}

\subsection*{Reconnaître une subdivision prolongée (page 31)}

\rubrique{Conventions} On revient aux figures comme familles de parties\verifie[\leanblobmain]{Order/Folder156_5Sets}. Une subdivision $F''$ d'une figure $F$ a le même support et raffine $F$ ; chaque $A \in F''$ est alors contenu dans un plus petit membre $\varphi(A)$ de $F$. Étant données une sous-figure $G$ de $F$ et une subdivision $G'$ de $G$, la manière la plus simple de prolonger $G'$ est de ne rien changer hors de $G$ : $F' = G' \cup (F \smallsetminus G)$.

\rubrique{Énoncés} Le corollaire de la page~31 veut reconnaître $F'$ parmi les subdivisions $F''$ de $F$ qui induisent $G'$ sur $G$. Il donne pour équivalentes à $F'' = F'$ les trois conditions suivantes (\lot{156-5}{2}{31}) : b) $\varphi$ induit une bijection de $F'' \smallsetminus G'$ sur $F \smallsetminus G$ ; c) la strate ouverte $A^\circ$ de tout $A \in F \smallsetminus G$ est une strate ouverte de $F''$ ; d) $F''$ contient $F \smallsetminus G$.

\noindent\emph{L'idée.} La condition d) dit seulement que $F' \subset F''$ : rien n'interdit à $F''$ d'avoir des membres de plus. À l'inverse, b) et c) regardent les strates ouvertes, et deux familles peuvent avoir les mêmes strates ouvertes avec des incidences différentes.

\begin{encadre}
\begin{contrexemple}[Corollaire de la page 31]
Soit $L = \{p, q\}$.
\begin{enumerate}
\item[(i)] Pour $F = \{\{p,q\}\}$ et $G = G' = \emptyset$, la subdivision $F'' = \{\{p\}, \{p,q\}\}$ satisfait d), ne satisfait pas b), et n'est pas $F'$.
\item[(ii)] Pour $F = \{\{p\}, \{p,q\}\}$ et $G = G' = \{\{p\}\}$, la subdivision $F'' = \{\{p\}, \{q\}\}$ satisfait b) et c), ne satisfait pas d), et n'est pas $F'$.
\end{enumerate}
\end{contrexemple}
\end{encadre}

\begin{proof}
(i) $F' = F$ est contenu dans $F''$. L'application $\varphi$ envoie $\{p\}$ et $\{p,q\}$ sur $\{p,q\}$ : elle n'est pas injective. (ii) Ici $F \smallsetminus G = \{\{p,q\}\}$ et $F'' \smallsetminus G' = \{\{q\}\}$, et $\varphi(\{q\}) = \{p,q\}$. La strate ouverte de $\{p,q\}$ dans $F$ est $\{q\}$, qui est aussi celle de $\{q\}$ dans $F''$. Mais $\{p,q\} \notin F''$. Que les familles soient des figures et des subdivisions se vérifie sur la définition ; en Lean, par énumération.
\end{proof}

Les deux exemples viennent de la lecture. Dans le second, la subdivision a détaché $\{q\}$ de $\{p\}$, qui en était une face : les strates ouvertes sont restées les mêmes, l'incidence a changé. Ensemble, c) et d) caractérisent $F'$ d'après la lecture ; ce point n'est pas formalisé.

\rubrique{Non démontré ici} La proposition~1 et le dictionnaire avec les ensembles ordonnés (pages~1 à~5) ; les propositions sur les sous-figures et la compatibilité (pages~6 à~11) et les axiomes C\,1 à C\,3 ; les propriétés générales du raffinement, de la subdivision et de la figure intersection (pages~19 à~29), dont seules les définitions sont codées ; la forme corrigée du corollaire de la page~31 ; l'ensemble ordonné $K$ de la page~35 ; les corollaires homotopiques de la page~46.
\section[Cote 156-6 : le lemme des images réciproques, et les ateliers triviaux]{Cote 156-6 : le lemme des images réciproques, et les ateliers triviaux\protect\verifie[\leanblobmain]{Order/Folder156_6}}\label{sec:156-6}

\rubrique{Le feuillet} La cote 156-6, chapitre~VI de \emph{Vers une géométrie des formes}, \q{Analysis situs (deuxième mouture)}, quatre-vingt-treize pages datées de sa main du 18 au 22~juin 1986, reprend huit jours après la première mouture (cote 156-4, section~\ref{sec:156-4}) l'axiomatique des \emph{ateliers} : un ensemble $\mathfrak F$ de figures muni de deux ordres, la sous-figure $\leq$ et le raffinement $\ll$, ses éléments irréductibles $\mathcal M$, les \emph{multistrates}, et les plus petites figures non vides pour $\ll$, les \emph{lieux}.

\rubrique{Conventions} Tout le dossier travaille avec les \emph{parties fermées} d'un ensemble ordonné, celles qui contiennent tout élément plus petit qu'un de leurs éléments ; on note $\mathfrak P_{\mathrm f}(I)$ leur ensemble. Ce sont les fermés de la topologie d'Alexandrov de l'ordre. Les trois premiers énoncés, des pages~40 à~50, ne portent que sur des ensembles ordonnés et leurs parties fermées ; le dernier paragraphe traite des ateliers eux-mêmes, avec leurs axiomes At\,1 à At\,7.

\subsection*{Le lemme de la page 49}

\rubrique{Énoncés} Pour comparer deux ateliers, la page~48 veut lire une application entre parties fermées comme l'image réciproque par une application croissante en sens inverse, et la page~49 énonce : \q{Soient $I$, $I'$ deux ens.\ ordonnés. Alors l'application $\mathrm{Hom}_{\mathrm{croiss}}(I, I') \to \mathrm{Hom}_{\mathrm{cr}}(\mathfrak P_{\mathrm f}(I'), \mathfrak P_{\mathrm f}(I))$ [\dots] est \emph{injective}} ; son image est formée des applications qui commutent \q{aux intersections (quelconques)} et aux réunions (\lot{156-6}{3}{49}). La page est très retravaillée. Le mot \q{ordonnés} est écrit sur un \q{préordonnés} dont le \q{pré} est biffé, et la marge parle d'un \q{sobrifié} $\widehat I'$ de $I'$, dans des lignes qu'on ne lit que par fragments.

\begin{enonce}[Lemme, page 49]
Soient $I$ un ensemble préordonné et $I'$ un ensemble ordonné. L'application $\varphi \mapsto \varphi^{-1}$, des applications croissantes $I \to I'$ dans les applications $\mathfrak P_{\mathrm f}(I') \to \mathfrak P_{\mathrm f}(I)$, est injective. Son image est formée des applications qui commutent aux réunions et aux intersections quelconques. L'existence de $\varphi$ vaut encore si $I'$ n'est que préordonné.
\end{enonce}

\begin{proof}
Si $\varphi$ est croissante, l'image réciproque d'une partie fermée est fermée, et $\varphi^{-1}$ commute à toutes les réunions et intersections. Si $\varphi^{-1} = \psi^{-1}$, on applique cette égalité à la partie fermée $I'_{\leq \psi(x)}$, qui contient $\psi(x)$ : elle contient donc $\varphi(x)$, d'où $\varphi(x) \leq \psi(x)$, et de même $\psi(x) \leq \varphi(x)$. L'antisymétrie de l'ordre de $I'$ donne $\varphi = \psi$.

Inversement, soit $g$ une application qui commute aux réunions et intersections quelconques. Elle est croissante, puisque $A \subset B$ donne $g(A) = g(A \cap B) = g(A) \cap g(B)$. Pour $x \in I$, soit $A_x$ l'intersection des parties fermées $B$ telles que $x \in g(B)$ ; l'intersection vide est $I'$, et $g$ commute aux intersections, donc $x \in g(A_x)$. Or $A_x$ est la réunion des $I'_{\leq y}$, $y \in A_x$, et $g$ commute aux réunions : il existe $y \in A_x$ tel que $x \in g(I'_{\leq y})$, et l'on pose $\varphi(x) = y$. Alors $x \in g(B)$ équivaut à $\varphi(x) \in B$. Si $x \in g(B)$, $B$ contient $A_x$, donc $\varphi(x)$. Si $\varphi(x) \in B$, $B$ contient $I'_{\leq \varphi(x)}$, et $x \in g(I'_{\leq \varphi(x)}) \subset g(B)$. Ainsi $g = \varphi^{-1}$. Enfin $\varphi$ est croissante : si $x' \leq x$, alors $x$ est dans la partie fermée $g(I'_{\leq \varphi(x)})$, donc $x'$ aussi, c'est-à-dire $\varphi(x') \leq \varphi(x)$.
\end{proof}

\noindent\emph{L'idée.} Deux points équivalents pour un préordre appartiennent aux mêmes parties fermées : l'image réciproque ne voit que l'ordre quotient, et ne peut distinguer deux applications qui ne diffèrent que par l'échange de tels points. Pour~(b), la preuve du lemme trouve $\varphi(x)$ en écrivant une partie fermée comme réunion, en général infinie, des $I'_{\leq y}$ qu'elle contient ; $\mathbf N$, réunion croissante de parties finies sans plus grand élément, est le cas où cette réunion ne se réduit à aucune réunion finie.

\begin{encadre}
\begin{contrexemple}[Les deux hypothèses du lemme sont nécessaires]
\textup{(a)} Si $I'$ est seulement préordonné, l'injectivité tombe. Soit $I = I'$ formé de deux points dont chacun est $\leq$ à l'autre. Les seules parties fermées sont $\emptyset$ et $I'$, et l'identité et l'échange des deux points ont la même image réciproque.

\textup{(b)} On ne peut pas remplacer les réunions quelconques par les réunions finies. Soit $I'= \mathbf N$ avec son ordre usuel, et $I$ un point. L'application qui envoie la partie fermée $\mathbf N$ sur le point, et toute autre partie fermée sur $\emptyset$, commute aux intersections quelconques et aux réunions finies, mais elle n'est l'image réciproque par aucune application $\varphi$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Pour (b) : les parties fermées de $\mathbf N$ sont $\emptyset$, les $\{0, \dots, n\}$ et $\mathbf N$ ; elles sont totalement ordonnées par inclusion, de sorte qu'une réunion de deux d'entre elles est l'une des deux, et une intersection vaut $\mathbf N$ si et seulement si chacun de ses termes vaut $\mathbf N$. Si l'application était $\varphi^{-1}$, avec $\varphi(\mathrm{pt}) = n$, la partie $\{0, \dots, n\}$ aurait pour image le point et serait donc égale à $\mathbf N$, ce qui est faux.
\end{proof}

\noindent Le contre-exemple~(a) justifie la correction de la page : le \q{pré} biffé devait l'être. Le contre-exemple~(b) éclaire la marge. Pour la topologie d'Alexandrov, $\mathbf N$ est un fermé irréductible, réunion croissante des $\{0, \dots, n\}$, sans point générique. L'application de (b) est l'image réciproque par le \q{point à l'infini} du sobrifié de $\mathbf N$, que la marge semble viser. La lecture fait le même rapprochement, et nomme l'énoncé exact du lemme correspondance de Raney (1952). Ces pages ne citent personne.

\subsection*{L'exemple de la page 40}

La page~39 appelle \emph{spécieuse} une partie fermée $\mathfrak F'$ de $\mathfrak F$ stable par les bornes supérieures des familles majorées \emph{dans $\mathfrak F$}. La page~40 prend $\mathfrak F = \mathfrak P(I)$, ordonné par inclusion. Donner une partie fermée revient à donner une \q{structure de \emph{complexe} simplicial sur une partie $I' = \mathfrak F' \cap I$ de $I$, du moins si $I$ est fini}, et \q{Dire que $\mathfrak F'$ est spécieux, signifie que la réunion de simplexes est un simplexe --- se donner un tel $\mathfrak F'$, revient donc à se donner une partie $I'$ de $I$, et $\mathfrak F' = \mathfrak P(I')$ --- c'est pas du tout pareil !} (\lot{156-6}{2}{40}). La révision du 27~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, donne \q{tout} pour biffé ; le trait peut n'être que la barre de ses deux~t. Dans $\mathfrak P(I)$ toute famille est majorée, par $I$.

\begin{enonce}[Page 40]
Soit $K \subset \mathfrak P(I)$ une famille stable par passage aux parties. Elle est stable par réunions quelconques si et seulement s'il existe $I' \subset I$ tel que $K = \mathfrak P(I')$. Si $I$ est fini et $K$ non vide, la stabilité par réunion de deux éléments suffit.
\end{enonce}

\begin{proof}
Si $K$ est stable par réunions, $I' = \bigcup K$ est dans $K$, et toute partie de $I'$ aussi ; la réciproque est claire. Si $K$ est non vide et stable par réunion de deux éléments, il contient $\emptyset$ et, par récurrence, toute partie finie de $\bigcup K$, puisque chaque singleton $\{a\}$, $a \in \bigcup K$, est partie d'un élément de $K$. Si $I$ est fini, $\bigcup K$ est fini, donc dans $K$, et l'on conclut comme plus haut.
\end{proof}

\noindent La restriction \q{du moins si $I$ est fini} est nécessaire pour la forme binaire. Les parties finies de $\mathbf N$ forment une famille non vide, stable par passage aux parties et par réunion de deux éléments, qui n'est aucun $\mathfrak P(I')$ : elle contiendrait $\mathbf N$, réunion de tous les singletons.

\subsection*{L'axiome des lieux dans les ateliers triviaux, pages 44 à 50}

La remarque de la page~44 fabrique un atelier à partir d'un ensemble ordonné $(\mathcal M, \leq)$, en posant $\ll\, = \,\leq$ : \q{si $(\mathcal M, \leq)$ satisfait At~3, alors $(\mathcal M, \leq, \ll)$ satisfait At~1 à At~7}. Il ajoute : \q{Parmi [les] axiomes qui vont suivre, il y en a qui vont éliminer, je pense, cet exemple trivial d'atelier} (\lot{156-6}{3}{44}, \lot{156-6}{3}{45}). Dans un tel atelier, les lieux sont les éléments minimaux, et la petite ombre d'une multistrate $Y$ est $\mathrm{omb}(Y) = \{x \text{ minimal} \mid x \leq Y\}$. L'axiome des lieux At\,8 (page~45) demande que toute multistrate $X$ ait un lieu $x \in \mathrm{omb}(X)$ qui ne soit dans aucun $\mathrm{omb}(Y)$, $Y < X$. La page~49 le traduit pour les ateliers triviaux : \q{$\exists\, x \in \mathcal M$, $x$ \emph{minimal}, tel que $x \leq X$}, et qu'il y ait relation de \q{successeur} entre $x$ et $X$ \q{(dans le cas $X \neq x$ i.e.\ $X$ non minimal)}, la phrase passant à la page suivante : \q{i.e.\ $\nexists\, Y \in \mathcal M$ avec $x \leq Y < X$. C'est évidemment une condition des plus restrictives sur $\mathcal M$ !} (\lot{156-6}{3}{49}, \lot{156-6}{3}{50}).

\begin{enonce}[Pages 49 et 50, forme exacte]
Dans l'atelier trivial défini par un ensemble ordonné $(\mathcal M, \leq)$, l'axiome At\,8 a lieu si et seulement si tout élément de $\mathcal M$ est minimal, c'est-à-dire si l'ordre de $\mathcal M$ est l'égalité.
\end{enonce}

\begin{proof}
Si $X$ n'est pas minimal et si $x \in \mathrm{omb}(X)$, alors $x \neq X$, donc $x < X$, et $x$ est dans sa propre ombre $\mathrm{omb}(x)$ : c'est le cas $Y = x$ de la condition de la page. Aucun lieu ne convient. Si tous les éléments sont minimaux, on prend $x = X$, et il n'y a pas de $Y < X$. Enfin, si tous les éléments sont minimaux, $X \leq Y$ entraîne $Y \leq X$, donc $X = Y$.
\end{proof}

\noindent \q{Des plus restrictives} est donc en dessous de la vérité : At\,8 élimine tous les ateliers triviaux, sauf les discrets. La parenthèse \q{successeur} semble viser une autre condition, que $x$ soit couvert par $X$, sans $Y$ avec $x < Y < X$. Elle est strictement plus faible : la chaîne à deux éléments $0 < 1$ la satisfait, avec $x = 0$, mais ne satisfait pas At\,8. Le \q{$x \leq Y$} écrit sur la page est, lui, conforme à l'axiome de la page~45, et c'est lui qui force la discrétion. La lecture le relève en note, et Lean le confirme. Dans la première mouture, la propriété correspondante était une proposition, sans démonstration (cote 156-4, page~88) ; la deuxième mouture en fait un axiome.

\subsection*{Les ateliers : ombres, parties spécieuses, restrictions (pages 12 à 73)}

\rubrique{Conventions} Un \emph{atelier} est un ensemble $\mathfrak F$ de figures muni de deux ordres, $\leq$ et $\ll$, le premier entraînant le second\verifie[\leanblobmain]{Order/Folder156_6Atelier}. Les \emph{multistrates} sont les figures $X$ telles que $X \leq \sup F_i$ entraîne $X \leq F_i$ pour un $i$ : c'est l'élément premier de la section~\ref{sec:156-4}, et non plus seulement irréductible, de sorte que le contre-exemple du losange $M_3$ n'a plus cours. On note $\mathcal M$ leur ensemble et $\widetilde F$ celui des \emph{strates} de $F$, les multistrates $X \leq F$. Les axiomes sont les suivants (\lot{156-6}{1}{16}, \lot{156-6}{2}{21}) :
\begin{itemize}
\item[At\,1] toute famille majorée de figures a une borne supérieure ;
\item[At\,2] toute figure est la borne supérieure de ses strates ;
\item[At\,3] deux figures dont les strates sont deux à deux compatibles, c'est-à-dire majorées, sont compatibles ;
\item[At\,4] $G \ll F$ si et seulement si toute strate de $G$ raffine une strate de $F$ ;
\item[At\,5] si une multistrate $X$ raffine $F$, il y a une plus petite strate $Y$ de $F$ avec $X \ll Y$ ; on écrit $X \mathrel{\mathring\ll} Y$ ;
\item[At\,6] entre multistrates compatibles, $X \ll Y$ entraîne $X \leq Y$ ;
\item[At\,7] la relation $\mathring\ll$ est transitive.
\end{itemize}
Les \emph{lieux} sont les figures non vides sans autre raffinement non vide qu'elles-mêmes. La \emph{grande ombre} $\mathrm{Omb}\, F$ est l'ensemble des multistrates qui raffinent $F$, la \emph{petite ombre} $\mathrm{omb}\, F$ celui des lieux qui raffinent $F$, et la \emph{multiombre} de $F$ est la famille des grandes ombres de ses strates.

\rubrique{Énoncés} \emph{L'idée.} Une figure est déterminée par ses strates, et les strates par leurs ombres : on peut donc remplacer les figures par des familles d'ensembles. L'axiome At\,5 associe à chaque multistrate qui raffine $F$ la strate de $F$ où elle tombe, comme une cellule d'une subdivision tombe dans l'intérieur d'une seule cellule de la figure de départ, et cette application règle la restriction d'un raffinement à une sous-figure.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 23 à 27 et 41]
Dans un atelier :
\begin{enumerate}
\item[a)] $F \leq G$ équivaut à $\widetilde F \subset \widetilde G$, et à l'inclusion de la multiombre de $F$ dans celle de $G$ ; la multiombre de $F \vee G$ est la réunion des deux multiombres, celle de $F \wedge G$ leur intersection, quand ces figures existent ;
\item[b)] $G \ll F$ équivaut à $\mathrm{Omb}\, G \subset \mathrm{Omb}\, F$ et à l'existence d'une application croissante $f : \widetilde G \to \widetilde F$ telle que $Z \mathrel{\mathring\ll} X$ entraîne $Z \mathrel{\mathring\ll} f(X)$ ;
\item[c)] $\mathfrak F' \mapsto \mathfrak F' \cap \mathcal M$ est une bijection des parties de $\mathfrak F$ stables vers le bas et par bornes supérieures sur les parties de $\mathcal M$ stables vers le bas ; l'inverse envoie $\mathcal M'$ sur $\{F \mid \widetilde F \subset \mathcal M'\}$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
a) La première équivalence est At\,2. Si $\mathrm{Omb}\, X = \mathrm{Omb}\, Y$, alors $X \ll Y \ll X$ et $X = Y$ : une strate se retrouve à partir de son ombre, d'où la seconde. Les strates d'une borne supérieure sont celles de ses membres, par définition des multistrates, et celles d'une borne inférieure sont les strates communes.

b) Si $G \ll F$, on prend pour $f(X)$ la plus petite strate de $F$ que $X$ raffine (At\,5) ; $f$ est croissante, et $Z \mathrel{\mathring\ll} X \mathrel{\mathring\ll} f(X)$ donne la dernière condition par At\,7. Inversement, $X \mathrel{\mathring\ll} X$ donne $X \ll f(X)$ pour toute strate $X$ de $G$, et At\,4 conclut.

c) Si $\mathfrak F'$ est stable vers le bas et par bornes supérieures, $F \in \mathfrak F'$ équivaut à $\widetilde F \subset \mathfrak F'$ par At\,2. Si $\mathcal M'$ est stable vers le bas, une multistrate $X$ vérifie $\widetilde X \subset \mathcal M'$ si et seulement si $X \in \mathcal M'$, et l'ensemble $\{F \mid \widetilde F \subset \mathcal M'\}$ est stable par bornes supérieures parce que les strates d'une borne supérieure sont celles de ses membres.
\end{proof}

Le c) n'utilise que At\,2, alors que la page suppose aussi At\,1. Le théorème suivant étend aux raffinements la restriction à une sous-figure (\lot{156-6}{4}{64}, \lot{156-6}{4}{66}).

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 64 à 67, \emph{la restriction d'un raffinement}]
Soient $F' \ll F$ et $G \leq F$ dans un atelier. Les strates de $F'$ qui raffinent $G$ sont les strates d'une sous-figure $F'|G$ de $F'$. Elle raffine $G$, et c'est la borne inférieure de $F'$ et $G$ pour l'ordre $\ll$. Si $F' \leq F$, c'est $F' \wedge G$. L'application $G \mapsto F'|G$ commute aux bornes supérieures de sous-figures de $F$ et aux bornes inférieures de familles non vides. En particulier, si $F = \sup F_i$, alors $F' = \sup (F'|F_i)$, et $F'|F_i$ et $F'|F_j$ induisent le même raffinement de $F_i \wedge F_j$.
\end{theoreme}
\end{encadre}

\begin{center}
\begin{tikzpicture}[x=1.15cm,y=1.15cm]
\fill[blue!13] (0,0) -- (2,0) -- (1,1.6) -- cycle;
\draw[line width=0.9pt] (0,0) -- (2,0) -- (1,1.6) -- cycle (2,0) -- (3,1.6) -- (1,1.6);
\foreach \p in {(0,0),(2,0),(1,1.6),(3,1.6)} \fill \p circle (1.6pt);
\node at (1,0.6) {$G$};
\node at (1.5,-0.5) {\small $F$ et la sous-figure $G$};
\begin{scope}[shift={(4.2,0)}]
\fill[blue!13] (0,0) -- (2,0) -- (1,1.6) -- cycle;
\draw[line width=0.9pt] (0,0) -- (2,0) -- (1,1.6) -- cycle (2,0) -- (3,1.6) -- (1,1.6);
\draw (1,0) -- (1,1.6) (1,0) -- (1.5,0.8) -- (3,1.6);
\foreach \p in {(0,0),(2,0),(1,1.6),(3,1.6),(1,0),(1.5,0.8)} \fill \p circle (1.6pt);
\node at (1.5,-0.5) {\small $F' \ll F$};
\end{scope}
\begin{scope}[shift={(8.4,0)}]
\fill[blue!13] (0,0) -- (2,0) -- (1,1.6) -- cycle;
\draw[line width=0.9pt] (0,0) -- (2,0) -- (1,1.6) -- cycle;
\draw (1,0) -- (1,1.6) (1,0) -- (1.5,0.8);
\foreach \p in {(0,0),(2,0),(1,1.6),(1,0),(1.5,0.8)} \fill \p circle (1.6pt);
\node at (1,-0.5) {\small $F'|G$};
\end{scope}
\end{tikzpicture}
\end{center}
{\small La restriction d'un raffinement, sur un exemple : $F$ est formée de deux triangles avec leurs côtés et leurs sommets, $G$ du triangle teinté. Les strates de $F'$ contenues dans $G$ forment $F'|G$, qui subdivise $G$.\par}
\medskip

\begin{proof}
L'ensemble $D$ des strates de $F'$ qui raffinent $G$ est majoré par $F'$ et stable vers le bas ; At\,1 lui donne une borne supérieure, dont les strates sont exactement $D$. Elle raffine $G$ par At\,4.

Pour la borne inférieure, il faut le lemme de la page~65 : si une strate $X'$ de $F'$ et une multistrate $Z \mathrel{\mathring\ll} X'$ sont telles que $Z \ll G$, alors $X' \ll G$. Soit en effet $X$ la plus petite strate de $F$ que $X'$ raffine ; $Z \mathrel{\mathring\ll} X$ par At\,7, donc $X$ est aussi la plus petite strate de $F$ que $Z$ raffine. Or $Z$ raffine une strate $Y$ de $G$, qui est une strate de $F$ : $X \leq Y \leq G$, et $X' \ll X \leq G$. Soit alors $H \ll F'$ et $H \ll G$. Une strate $Z$ de $H$ vérifie $Z \mathrel{\mathring\ll} X'$ pour une strate $X'$ de $F'$, et $X' \ll G$ par le lemme : $X' \in D$, et $H \ll F'|G$ par At\,4.

Si $F' \leq F$, une strate de $F'$ qui raffine une strate de $G$ lui est compatible, donc est sous elle par At\,6 : $D = \widetilde{F'} \cap \widetilde G$. Pour la commutation, soit $\varphi(X)$ la plus petite strate de $F$ que raffine la strate $X$ de $F'$ ; pour toute sous-figure $G$ de $F$, $X \ll G$ équivaut à $\varphi(X) \leq G$, d'après At\,4. Les strates de $F'|G$ sont donc l'image réciproque de $\widetilde G$ par $\varphi$, et une image réciproque commute aux réunions et aux intersections. La dernière phrase en résulte, avec $F'|F = F'$.
\end{proof}

\begin{enonce}[Grothendieck, corollaire~5 de la page 72]
Supposons de plus que toute multistrate $X$ ait un lieu $x \mathrel{\mathring\ll} X$ (At\,8), que deux multistrates dont les lieux sont deux à deux disjoints soient disjointes (At\,9), et que les lieux intérieurs à deux multistrates compatibles distinctes soient disjoints (At\,10). Si $G$ est une sous-figure de $F$ distincte de $F$, il existe un lieu $x \ll F$ disjoint de $G$.
\end{enonce}

\begin{proof}
Soient $X$ une strate de $F$ qui n'est pas dans $G$, et $x \mathrel{\mathring\ll} X$ un lieu. D'après la Proposition de la page~59, deux figures sont disjointes si et seulement si leurs strates le sont deux à deux ; il suffit donc de montrer que $x$ est disjoint de chaque strate $Y$ de $G$, et, par At\,9, de chaque lieu $y \ll Y$. Soit $Y_0$ la plus petite strate de $F$ que $y$ raffine. On a $Y_0 \leq Y \leq G$, donc $Y_0 \neq X$, et At\,10 s'applique à $x \mathrel{\mathring\ll} X$ et $y \mathrel{\mathring\ll} Y_0$.
\end{proof}

\begin{remarque}
Les énoncés des pages~64 à~67 ne nomment pas tous les axiomes qu'ils emploient : l'existence de la restriction demande At\,1 et At\,2, la borne inférieure At\,5 et At\,7, le cas $F' \leq F$ At\,6. L'axiome At\,10 est lu avec doute à la page~64 : on l'a pris pour des multistrates compatibles, comme la page~83 l'écrit. Sous At\,8, les petites ombres suffisent à reconnaître une sous-figure de $F$ : $F' \mapsto \{\mathrm{omb}\, X \mid X \in \widetilde{F'}\}$ est une bijection sur les sous-familles stables (pages~45 et~46, \texttt{multomb\_injOn}, \texttt{exists\_multomb\_eq}). La Proposition de la page~73, que Grothendieck marque d'un point d'interrogation, n'est démontrée que dans le sens direct (\texttt{prop73\_of\_compat}) ; la réciproque est devenue l'axiome At\,12.
\end{remarque}

\subsection*{Le théorème-scholie des pages 32 et 33}

La page~33 veut caractériser par cinq conditions, At$^*$1 à At$^*$5, les familles de figures ensemblistes qui viennent d'un atelier, et doute elle-même de sa liste. Elle y omet une clause que la page~31 donnait : pour une strate $A$ d'une figure $\Phi$ de la famille, la sous-figure $\Phi_A$ formée des strates de $\Phi$ contenues dans $A$ est encore dans la famille. Sans cette clause, l'équivalence est fausse (\texttt{Ensembliste.\allowbreak{}theoremeScholie\_false}, dans \href{\leanblobmain/Order/Folder156_6Lieux.lean}{\texttt{Folder156\_6Lieux.\allowbreak{}lean}}). Le contre-exemple a deux points : la famille a pour seuls membres la figure vide et $\Phi = \{A, B\}$, avec $A = \{0\}$ et $B = \{0, 1\}$.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[fill=black!5] (1,0) ellipse (2.2 and 1.3);
\draw[fill=blue!15] (0,0) circle (0.55);
\fill (0,0) circle (1.8pt) node[below] {$0$};
\fill (2,0) circle (1.8pt) node[below] {$1$};
\node at (0,0.8) {$A$};
\node at (2.5,0.5) {$B$};
\node at (1,-1.75) {\small $\Phi = \{A, B\}$, dans la famille};
\begin{scope}[shift={(6.5,0)}]
\draw[fill=blue!15] (0,0) circle (0.55);
\fill (0,0) circle (1.8pt) node[below] {$0$};
\node at (0,0.8) {$A$};
\node at (0,-1.75) {\small $\Phi_A = \{A\}$, absente de la famille};
\end{scope}
\end{tikzpicture}
\end{center}
{\small Le contre-exemple au théorème-scholie des pages~32 et~33. La strate $A$ de $\Phi$ donne la sous-figure $\Phi_A$, qui devrait appartenir à la famille si celle-ci venait d'un atelier.\par}
\medskip

\begin{theoreme}[D'après les pages 32 et 33, forme corrigée]
On rétablit dans At$^*$2 la clause \q{$\Phi_A$ est dans la famille} de la page~31, et on lit At$^*$3 avec le raffinement des figures ensemblistes de la page~25. Les cinq conditions caractérisent alors les familles qui viennent d'un atelier :
\begin{enumerate}
\item pour tout atelier, l'ensemble $\mathcal M$ de ses multistrates et la famille des $\mathrm{Multomb}\,F$ les satisfont ;
\item toute famille $\mathfrak F_{\mathcal M}$ qui les satisfait, ordonnée par l'inclusion et munie du raffinement de la page~25, est un atelier ;
\item les deux constructions sont inverses l'une de l'autre, à isomorphisme près.
\end{enumerate}
\end{theoreme}

\noindent\emph{L'idée.} Dans l'atelier reconstruit, les multistrates sont les figures $\Phi_A$ : il faut donc qu'elles soient dans la famille. Un point $p$ de $\mathcal M$ se retrouve alors comme la multistrate $\Phi_{A(p)}$, où $A(p)$ est la plus petite strate contenant $p$. Pour le premier point, At~6 donne la clause et At~7 le carré commutatif de la page~25. Dans l'autre sens, At~6 et At~7 se déduisent des conditions sans At$^*$3, qui ne sert, avec At$^*$5, qu'à retrouver les points. L'énoncé est vérifié en Lean : \texttt{theoremeScholie\_corrige}, dans \href{\leanblobmain/Order/Folder156_6Scholie.lean}{\texttt{Folder156\_6Scholie.\allowbreak{}lean}}.

\rubrique{Non démontré ici} La catégorie du théorème-scholie des pages~32 et~33, que la page ne précise pas, et la fonctorialité des deux constructions ; les ateliers ensemblistes ; l'équivalence, annoncée à la page~49, entre la surjectivité de (1.54) et la condition sur les topologies ; le corollaire~4 de la page~67, énoncé sans démonstration ; les subdivisions et l'axiome At\,13 (pages~74 à~93), qui demandent que la disjonction passe aux raffinements. La seule piste ouverte pour cette cote dans le tableau des pistes porte sur les dates du dossier ; elle est codicologique, et la formalisation n'en dit rien.
\section[Cote 156-7 : supports ponctuels, ficelle à deux brins, loi orthomodulaire]{Cote 156-7 : supports ponctuels, ficelle à deux brins, loi orthomodulaire\protect\verifie[\leanblobmain]{Order/Folder156_7}}\label{sec:156-7}

\rubrique{Le feuillet} La cote 156-7, chapitre~VII de \emph{Vers une géométrie des formes}, \q{Analysis situs (troisième mouture)}, compte cent treize pages datées de sa main du 23 au 26~juin 1986. Elle reprend la notion de support de la première mouture (cote 156-4, section~\ref{sec:156-4}). Deux figures, ou deux multistrates, sont \emph{disjointes}, $X \parallel Y$ ; le \emph{cosupport} d'une partie $A$ est l'ensemble des éléments disjoints de tous ceux de $A$, le \emph{support} est le cosupport du cosupport, et un \emph{support} est une partie égale à son support (\lot{156-7}{4}{61}). Il note cette fois que \q{tout cela est formel} : il ne s'agit que d'une relation symétrique sur un ensemble. Les pages~62 et~63 en tirent les propriétés d'un treillis orthocomplémenté, celles que la section~\ref{sec:156-4} démontre pour la première mouture. Mais la page~68 ne présume plus d'algèbre de Boole. Le dossier cherche quand les supports se comportent comme des parties d'un ensemble de points (pages~72 à~80), puis rencontre deux fois le contraire : la \q{ficelle à deux brins} des pages~81 à~83, et le graphe de la page~98, qui réfute un lemme du dossier par \q{Rideau\dots}.

\rubrique{Conventions} On se donne un ensemble $\mathcal M$ et une relation $\parallel$ sur $\mathcal M$. Pour $A \subset \mathcal M$, $\mathrm{cosupp}\, A = \{X \mid X \parallel Y \text{ pour tout } Y \in A\}$, $\mathrm{supp}\, A = \mathrm{cosupp}(\mathrm{cosupp}\, A)$, et l'on écrit $A \parallel B$ pour $A \subset \mathrm{cosupp}\, B$. Sur les supports, la borne inférieure est l'intersection, la borne supérieure $S \vee S' = \mathrm{supp}(S \cup S')$, et le complément est $\complement S = \mathrm{cosupp}\, S$. Une \emph{réalisation par points} est une application $X \mapsto |X|$ de $\mathcal M$ dans les parties d'un ensemble $P$, et l'on pose $|A| = \bigcup_{X \in A} |X|$.

\subsection*{Quand les supports sont des parties d'un ensemble de points}

\rubrique{Énoncés} La page~80 réunit en une Proposition ce que les pages~72 à~79 ont obtenu par morceaux, sous deux conditions (\lot{156-7}{4}{80}) :
\[
\mathrm{Supp}^1_P : \ X \parallel Y \iff |X| \cap |Y| = \varnothing , \qquad \mathrm{Supp}^2_P : \ \text{tout point } x \in P \text{ est un } |X| .
\]
La première dit que la disjonction se lit sur les points, la seconde que chaque point est le support ponctuel d'une multistrate.

\noindent\emph{L'idée.} Si la disjonction se lit sur les points, le cosupport d'une partie $A$ est fait des multistrates qui évitent $|A|$, et chaque point hors de $|A|$ en fournit une par $\mathrm{Supp}^2_P$ : le cosupport devient le complémentaire. Deux complémentaires successifs rendent $|A|$, et les supports se comportent exactement comme les parties de~$P$.

\begin{encadre}
\begin{theoreme}[Grothendieck, page 80, \emph{les supports sont les parties de $P$}]
Soit $X \mapsto |X|$ une application de $\mathcal M$ dans $\mathfrak P(P)$. Sous $\mathrm{Supp}^1_P$ seule, $A \parallel B$ si et seulement si $|A| \cap |B| = \varnothing$. Sous $\mathrm{Supp}^1_P$ et $\mathrm{Supp}^2_P$, on a pour toutes parties $A, B \subset \mathcal M$
\[
|\mathrm{cosupp}\, A| = P \smallsetminus |A| , \qquad |\mathrm{supp}\, A| = |A| , \qquad \mathrm{supp}\, A = \{X \mid |X| \subset |A|\} ,
\]
$A \subset \mathrm{supp}\, B \iff \mathrm{supp}\, A \subset \mathrm{supp}\, B \iff |A| \subset |B|$, et $A \mapsto |A|$ est un isomorphisme d'ensembles ordonnés des supports sur $\mathfrak P(P)$, qui envoie le cosupport sur le complémentaire. Les supports forment donc une algèbre de Boole complète atomique, dont les atomes correspondent aux points.
\end{theoreme}
\end{encadre}

\begin{proof}
Sous $\mathrm{Supp}^1_P$, $X \in \mathrm{cosupp}\, A$ signifie que $|X|$ ne rencontre aucun $|Y|$, $Y \in A$, c'est-à-dire $|X| \cap |A| = \varnothing$. En particulier $A \subset \mathrm{cosupp}\, B$ équivaut à $|X| \cap |B| = \varnothing$ pour tout $X \in A$, soit $|A| \cap |B| = \varnothing$.

Supposons de plus $\mathrm{Supp}^2_P$. Un point de $|\mathrm{cosupp}\, A|$ est dans un $|X|$ qui ne rencontre pas $|A|$, donc hors de $|A|$. Inversement, si $x \notin |A|$, une multistrate $X$ de support $\{x\}$ est dans $\mathrm{cosupp}\, A$, et $x \in |\mathrm{cosupp}\, A|$. En appliquant cette égalité deux fois, $|\mathrm{supp}\, A| = P \smallsetminus (P \smallsetminus |A|) = |A|$, et $X \in \mathrm{supp}\, A$ signifie $|X| \cap (P \smallsetminus |A|) = \varnothing$, c'est-à-dire $|X| \subset |A|$. Il en résulte que $A \subset \mathrm{supp}\, B$ équivaut à $|A| \subset |B|$, puis, en remplaçant $A$ par $\mathrm{supp}\, A$, que $\mathrm{supp}\, A \subset \mathrm{supp}\, B$ équivaut à $|A| \subset |B|$.

Pour l'isomorphisme, on associe à $T \subset P$ la partie $\{X \mid |X| \subset T\}$. Son image par $|\cdot|$ est $T$ : chaque point de $T$ est un $|X|$ contenu dans $T$. C'est un support, puisque son support est $\{X \mid |X| \subset T\}$ par la formule précédente. Si $S$ est un support, $\{X \mid |X| \subset |S|\} = \mathrm{supp}\, S = S$. Les deux applications sont donc inverses l'une de l'autre, et $|S| \subset |S'|$ équivaut à $S \subset \mathrm{supp}\, S' = S'$. Le cosupport est envoyé sur le complémentaire par la première égalité.
\end{proof}

\begin{remarque}
La page n'écrit pas la surjectivité sur $\mathfrak P(P)$, qui vient de $\mathrm{Supp}^2_P$. Elle écrit aussi \q{$|A| = \mathrm{supp}\, A$} pour l'égalité $|A| = |\mathrm{supp}\, A|$ du Lemme~2 de la page~78. Aucune hypothèse n'est faite sur la relation $\parallel$ : la symétrie découle de $\mathrm{Supp}^1_P$, et une multistrate de support vide est disjointe d'elle-même. C'est le cas \q{particulièrement agréable} des pages~67 et~68, où la disjonction des lieux est $x \neq y$ et où les supports sont toutes les parties de $\mathcal L$.
\end{remarque}

\subsection*{La ficelle à deux brins}

La page~81 propose aussitôt un exemple où $\mathrm{Supp}^1_P$ tombe (\lot{156-7}{5}{81}). La \q{ficelle à deux brins} est formée de deux arcs qui joignent un point $0$ à un point $1$. Un lieu qui la coupe en deux est un couple de points, un sur chaque brin ; la page~82 généralise à deux ensembles totalement ordonnés $I$ et $I'$, et prend pour lieux les couples $z = (x, x') \in I \times I'$, avec le support ponctuel $|z| = \{x, x'\}$ dans la réunion disjointe $I \sqcup I'$ (\lot{156-7}{5}{82}). Deux lieux sont disjoints lorsqu'ils sont emboîtés, $z < z'$ ou $z' < z$ pour l'ordre produit ; c'est la lecture de l'édition, que la page ne décrit pas en entier, et elle rend compte de toutes ses formules.

\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm]
\draw (3.5,0) ellipse (3.5 and 1);
\fill (0,0) circle (1.8pt) node[left] {$0$};
\fill (7,0) circle (1.8pt) node[right] {$1$};
\draw[line width=2.2pt, blue!55] ([shift={(3.5,0)}]130:3.5 and 1) arc[start angle=130, end angle=50, x radius=3.5, y radius=1];
\draw[line width=2.2pt, blue!55] ([shift={(3.5,0)}]230:3.5 and 1) arc[start angle=230, end angle=310, x radius=3.5, y radius=1];
\foreach \a/\n in {130/x_1,90/x_3,50/x_2} { \fill ([shift={(3.5,0)}]\a:3.5 and 1) circle (1.6pt); \node[above] at ([shift={(3.5,0.05)}]\a:3.5 and 1) {$\n$}; }
\foreach \a/\n in {230/x'_2,270/x'_3,310/x'_1} { \fill ([shift={(3.5,0)}]\a:3.5 and 1) circle (1.6pt); \node[below] at ([shift={(3.5,-0.05)}]\a:3.5 and 1) {$\n$}; }
\end{tikzpicture}
\end{center}
{\small Les lieux $z_1 = (x_1, x'_1)$ et $z_2 = (x_2, x'_2)$ se croisent ; en trait épais, $|\mathrm{supp}\{z_1, z_2\}| = [x_1, x_2] \cup [x'_2, x'_1]$, qui contient le lieu $z_3 = (x_3, x'_3)$ (d'après le dessin de la page~82).\par}
\medskip

\noindent\emph{L'idée.} Deux lieux qui se croisent, comme $z_1$ et $z_2$, ont des supports ponctuels disjoints sans être emboîtés : la disjonction ne se lit plus sur les points. Un lieu emboîté avec $z_1$ et avec $z_2$ passe sous les deux ou au-dessus des deux, donc aussi sous $z_3$ ou au-dessus ; le support de $\{z_1, z_2\}$ contient alors $z_3$, qui n'est ni $z_1$ ni $z_2$, et la distributivité tombe.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 81 à 83, \emph{la ficelle à deux brins}]
Soient $I$ et $I'$ deux ensembles totalement ordonnés sans plus petit élément, et $J = I \times I'$, deux éléments étant disjoints s'ils sont strictement comparables pour l'ordre produit. Alors chaque $\{z\}$, $z \in J$, est un support. Soient $z_1 = (x_1, x'_1)$, $z_2 = (x_2, x'_2)$ et $z_3 = (x_3, x'_3)$ avec $x_1 < x_3 < x_2$ et $x'_2 < x'_3 < x'_1$. Alors
\[
\{z_3\} \wedge (\{z_1\} \vee \{z_2\}) = \{z_3\} , \qquad (\{z_3\} \wedge \{z_1\}) \vee (\{z_3\} \wedge \{z_2\}) = \varnothing ,
\]
et le treillis des supports n'est pas distributif. De plus $|z_1| \cap |z_2| = \varnothing$ sans que $z_1$ et $z_2$ soient disjoints, de sorte que $\mathrm{Supp}^1_P$ tombe, et $|\{z_1, z_2\}| \subsetneq |\mathrm{supp}\{z_1, z_2\}|$.
\end{theoreme}
\end{encadre}

\begin{proof}
Soit $z = (c, d)$. Son cosupport est l'ensemble des lieux strictement comparables à $z$, et $w \in \mathrm{supp}\{z\}$ signifie que $w$ est strictement comparable à chacun d'eux. Si $w$ était strictement comparable à $z$, il serait dans ce cosupport et devrait être strictement comparable à lui-même. Si $w = (a, b)$ est distinct de $z$ et incomparable, on choisit $c' < c$ et $d' < d$ ; les lieux $(c, d')$ et $(c', d)$ sont sous $z$. Comme $w$ ne majore pas $z$ et n'est pas majoré par $z$, $w$ ne peut être sous $(c, d')$ ni sous $(c', d)$, qui sont sous $z$. Il est donc au-dessus des deux, d'où $c \leq a$ et $d \leq b$, et $z \leq w$, ce qui est exclu. Ainsi $\mathrm{supp}\{z\} = \{z\}$.

Soit $u$ strictement comparable à $z_1$ et à $z_2$. S'il est sous $z_1$ et au-dessus de $z_2$, sa première coordonnée est $\leq x_1$ et $\geq x_2$, ce qui contredit $x_1 < x_2$ ; de même pour l'autre cas croisé, sur le second brin. Il est donc sous les deux, et alors $u \leq (x_1, x'_2)$, strictement sous $z_3$ ; ou au-dessus des deux, et alors $u \geq (x_2, x'_1)$, strictement au-dessus de $z_3$. Donc $z_3 \in \mathrm{supp}\{z_1, z_2\} = \{z_1\} \vee \{z_2\}$, ce qui donne la première égalité. Pour la seconde, $\{z_3\} \cap \{z_1\} = \{z_3\} \cap \{z_2\} = \varnothing$, et le support du vide est le cosupport de $J$ tout entier, qui est vide puisque aucun lieu n'est disjoint de lui-même. Enfin $|z_1| = \{x_1, x'_1\}$ et $|z_2| = \{x_2, x'_2\}$ sont disjoints, alors que $z_1$ et $z_2$ sont incomparables. Le point $x_3$ de $|z_3|$ est dans $|\mathrm{supp}\{z_1, z_2\}|$ et hors de $|\{z_1, z_2\}| = \{x_1, x_2, x'_1, x'_2\}$.
\end{proof}

\begin{remarque}
La page~82 qualifie $I$ et $I'$ par une addition d'interligne dont le premier mot est court : la première transcription lisait \q{avec extrémités}, la révision du 27~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, lit avec doute \q{sans extrémités}, puis \q{lui ajoutant un plus petit et un plus grand élément}, que la page adjoindrait donc au produit $I \times I'$ (\lot{156-7}{5}{82}). Si un lecteur confirme \q{sans}, la page énonce elle-même, pour le cas général, l'hypothèse du théorème. La page~81 prend pour lieux intérieurs $]0,1[ \times ]0,1[$. L'énoncé démontré porte sur les lieux intérieurs ; les lieux $0$ et $1$, de supports $\{0\}$ et $\{1\}$, sont laissés de côté. Ni la densité ni les extrémités ne servent ; il suffit que les brins n'aient pas de plus petit élément, et sans cette hypothèse $\{z\}$ peut cesser d'être un support. Dans le produit de deux chaînes à trois éléments $0 < 1 < 2$, le support de $\{(0, 2)\}$ contient $(1, 1)$ (vérifié en Lean par énumération). La page conclut enfin \q{donc on n'a pas la propriété modulaire de distributivité de $\wedge$ par rapport à $\vee$ !} : elle nomme une seule propriété, la distributivité, et ne pose pas la modularité à côté (révision du 5~décembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, qui lit \q{de} le mot que la première transcription laissait illisible). L'exemple réfute la distributivité ; la modularité n'est réfutée ci-dessous que sur une grille finie, celle de $5 \times 5$ lieux.
\end{remarque}

\subsection*{La ficelle dans le treillis des supports}

Le théorème précédent calcule avec les singletons $\{z\}$. La page calcule avec les supports $A_z = \mathrm{supp}\{z\}$ engendrés par les lieux, qui ne sont des singletons que sous l'hypothèse du théorème. La lecture, et l'édition après elle, énoncent le calcul pour deux ensembles totalement ordonnés quelconques, avec $A_z = \{z\}$. Le fichier \href{\leanblobmain/Order/Folder156_7Ficelle.lean}{\texttt{Folder156\_7Ficelle.\allowbreak{}lean}} reprend la question dans le treillis des supports lui-même, sans hypothèse sur les brins, et trouve qu'il faut une hypothèse sur $z_1$ et $z_2$. On dit que $z_1 = (x_1, x'_1)$ est un \emph{anti-coin} si $x_1$ est le plus petit élément de $I$ et $x'_1$ le plus grand de $I'$, et que $z_2 = (x_2, x'_2)$ en est un si $x_2$ est le plus grand élément de $I$ et $x'_2$ le plus petit de $I'$. Comme plus haut, $z < z'$ est l'ordre produit strict : $z \leq z'$ sur les deux coordonnées et $z \neq z'$.

\begin{lemme}[position des lieux d'un support engendré]\label{lem:156-7-position}
Soient $z = (c, d)$ et $w \in A_z$. Si $u < z$, alors $u < w$ ; si $z < u$, alors $w < u$. Par conséquent, si $d$ n'est pas le plus petit élément de $I'$, $c$ est inférieur ou égal à la première coordonnée de $w$, et si $d$ n'est pas le plus grand, $c$ lui est supérieur ou égal ; de même, sur le second brin, selon que $c$ est ou non le plus petit ou le plus grand élément de $I$. En particulier $A_z = \{z\}$ dès que l'une des coordonnées de $z$ n'est ni le plus petit ni le plus grand élément de son brin.
\end{lemme}

\begin{proof}
Le lieu $w$ n'est pas strictement comparable à $z$ : il serait sinon dans $\mathrm{cosupp}\{z\}$ et devrait être strictement comparable à lui-même. Si $u < z$, $u$ est dans $\mathrm{cosupp}\{z\}$, donc strictement comparable à $w$ ; $w < u$ donnerait $w < z$, et c'est donc $u < w$. Le cas $z < u$ est symétrique. Si $d' < d$, le lieu $(c, d')$ est sous $z$, donc sous $w$, et $c$ est inférieur ou égal à la première coordonnée de $w$ ; si $d < d''$, $(c, d'')$ est au-dessus de $z$, donc de $w$. Si $c$ n'est ni le plus petit ni le plus grand élément de $I$, les deux inégalités sur le second brin donnent à $w$ la seconde coordonnée $d$ : $w$ est comparable à $z$, et, ne l'étant pas strictement, lui est égal. De même sur l'autre brin.
\end{proof}

\noindent\emph{L'idée.} Sans hypothèse sur les brins, le support $A_z$ engendré par un lieu peut être plus gros que $\{z\}$, et $A_{z_1}$ pourrait contenir $z_3$. Le lemme de position le confine : hors du cas d'un anti-coin, les lieux de $A_{z_1}$ restent d'un côté de $z_3$ sur l'un des deux brins, et de même pour $A_{z_2}$ ; le calcul du théorème précédent passe alors tel quel.

\begin{encadre}
\begin{theoreme}[énoncé de l'édition, pages 82 et 83, corrigé par l'hypothèse des anti-coins\piste{156-7-two-strand-supports-not-distributive}]\label{thm:156-7-supports}
Soient $I$, $I'$ deux ensembles totalement ordonnés, $z_1 = (x_1, x'_1)$, $z_2 = (x_2, x'_2)$ et $z_3 = (x_3, x'_3)$ avec $x_1 < x_3 < x_2$ et $x'_2 < x'_3 < x'_1$. Si ni $z_1$ ni $z_2$ n'est un anti-coin,
\[
A_{z_3} \wedge (A_{z_1} \vee A_{z_2}) = A_{z_3} \neq \varnothing , \qquad (A_{z_3} \wedge A_{z_1}) \vee (A_{z_3} \wedge A_{z_2}) = \varnothing ,
\]
et le treillis des supports n'est pas distributif. L'hypothèse est satisfaite si $I$ et $I'$ n'ont pas de plus petit élément, comme les brins $]0, 1[$ de la page.
\end{theoreme}
\end{encadre}

\begin{proof}
Le lieu $z_3$ est dans $A_{z_1} \vee A_{z_2} = \mathrm{supp}\{z_1, z_2\}$, par le calcul fait plus haut, qui ne supposait rien des brins. Comme $x_3$ n'est ni le plus petit ni le plus grand élément de $I$, $A_{z_3} = \{z_3\}$ par le lemme~\ref{lem:156-7-position}, d'où la première égalité. Si $x_1$ n'est pas le plus petit élément de $I$, le lemme dit que tout lieu de $A_{z_1}$ a une seconde coordonnée au moins égale à $x'_1$, alors que $x'_3 < x'_1$ ; si $x'_1$ n'est pas le plus grand élément de $I'$, tout lieu de $A_{z_1}$ a une première coordonnée au plus égale à $x_1$, alors que $x_1 < x_3$. Hors du cas où $z_1$ est un anti-coin, $z_3 \notin A_{z_1}$, et de même $z_3 \notin A_{z_2}$. Les intersections $A_{z_3} \cap A_{z_1}$ et $A_{z_3} \cap A_{z_2}$ sont donc vides, et le plus petit support est $\varnothing$, aucun lieu n'étant disjoint de lui-même. Sans plus petit élément, ni $x_1$ ni $x'_2$ ne sont le plus petit élément de leur brin.
\end{proof}

\noindent\emph{L'idée.} Les lieux emboîtés avec l'anti-coin $(0, 2)$ sont $(0, 0)$ et $(0, 1)$ au-dessous, $(1, 2)$ et $(2, 2)$ au-dessus, et $(1, 1)$ est emboîté avec chacun d'eux : il appartient donc à $A_{(0, 2)}$, de même à $A_{(2, 0)}$, et l'écart qui cassait la distributivité disparaît.

\begin{encadre}
\begin{contrexemple}[l'hypothèse des anti-coins ne peut pas être omise]\label{ce:156-7-coin}
Soient $I = I' = \{0, 1, 2\}$, $z_1 = (0, 2)$, $z_2 = (2, 0)$ et $z_3 = (1, 1)$. Alors $z_3 \in A_{z_1} \cap A_{z_2}$, et
\[
A_{z_3} \wedge (A_{z_1} \vee A_{z_2}) = (A_{z_3} \wedge A_{z_1}) \vee (A_{z_3} \wedge A_{z_2}) = A_{z_3} = \{z_3\} .
\]
\end{contrexemple}
\end{encadre}

\begin{proof}
Les lieux strictement comparables à $(0, 2)$ sont $(0, 0)$ et $(0, 1)$, au-dessous, $(1, 2)$ et $(2, 2)$, au-dessus ; $(1, 1)$ est strictement au-dessus des deux premiers et strictement au-dessous des deux autres, donc dans $A_{(0, 2)}$. De même pour $(2, 0)$. Le lemme~\ref{lem:156-7-position} donne $A_{z_3} = \{z_3\}$, et les deux membres valent $\{z_3\}$. Lean le vérifie par énumération.
\end{proof}

La lecture avait vérifié par le calcul, sur la grille $\{0, \ldots, 4\}^2$ et avec $z_1 = (1, 3)$, $z_2 = (3, 1)$, $z_3 = (2, 2)$, que les supports n'y sont ni modulaires ni orthomodulaires, et elle écrivait que chaque $A_z$ y est $\{z\}$. Ce dernier point est trop fort.

\noindent\emph{L'idée.} Le lemme de position donne $A_z = \{z\}$ hors des quatre coins de la grille, et l'énumération montre que seuls les deux anti-coins font exception. Les lieux $(1, 3)$ et $(3, 1)$ se croisent comme dans la ficelle, et la loi orthomodulaire échoue ; une loi modulaire l'entraînerait, puisque $A \vee \complement A$ est toujours le plus grand support.

\begin{encadre}
\begin{theoreme}[énoncé de l'édition, la grille $5 \times 5$\piste{156-7-two-strand-supports-not-distributive}]\label{thm:156-7-grille}
Sur $I = I' = \{0, \ldots, 4\}$, $A_z = \{z\}$ si et seulement si $z$ n'est pas l'un des deux anti-coins $(0, 4)$ et $(4, 0)$. Pour $z_1 = (1, 3)$ et $z_2 = (3, 1)$, on a $A_{z_1} \leq A_{z_1} \vee A_{z_2}$ mais
\[
A_{z_1} \vee \bigl((A_{z_1} \vee A_{z_2}) \wedge \complement A_{z_1}\bigr) \neq A_{z_1} \vee A_{z_2} :
\]
le treillis des supports n'est pas orthomodulaire, et il n'est pas modulaire. Si l'on lit $z < z'$ comme une inégalité stricte sur les deux coordonnées, les mêmes lieux, avec $z_3 = (2, 2)$, réfutent la distributivité de la même façon.
\end{theoreme}
\end{encadre}

\begin{proof}
Les calculs portent sur les $25$ lieux et sont faits par énumération ; Lean les vérifie dans le noyau. Pour la modularité : $A \vee \complement A$ est le plus grand support pour tout support $A$, puisque le cosupport de $A \cup \mathrm{cosupp}\, A$ est formé de lieux disjoints d'eux-mêmes, donc vide. La loi modulaire appliquée à $A_{z_1} \leq A_{z_1} \vee A_{z_2}$ et à $\complement A_{z_1}$ donnerait $A_{z_1} \vee \bigl(\complement A_{z_1} \wedge (A_{z_1} \vee A_{z_2})\bigr) = (A_{z_1} \vee \complement A_{z_1}) \wedge (A_{z_1} \vee A_{z_2}) = A_{z_1} \vee A_{z_2}$, que le calcul dément.
\end{proof}

\begin{remarque}
L'hypothèse des anti-coins est exactement celle qu'il faut pour que $z_3$ ne soit ni dans $A_{z_1}$ ni dans $A_{z_2}$. Elle ne touche pas la page, dont les brins $]0, 1[$ n'ont pas de plus petit élément ; elle corrige l'énoncé général de la lecture, et la phrase \q{$A_z = \{z\}$}, qui ne vaut qu'au voisinage d'un lieu dont une coordonnée n'est pas extrême.
\end{remarque}

\begingroup\raggedright
\noindent\emph{Portée de la vérification.} Lean démontre ces énoncés dans \href{\leanblobmain/Order/Folder156_7Ficelle.lean}{\texttt{Folder156\_7Ficelle.\allowbreak{}lean}}, où le treillis des supports est le treillis des concepts de mathlib pour la relation de comparabilité stricte (\texttt{Supports}), dont les extensions sont les parties $A = A^{\perp\perp}$, et $A_z$ le concept engendré par $z$ (\texttt{lieu}). Le lemme~\ref{lem:156-7-position} est \texttt{lt\_of\_mem\_of\_lt}, \texttt{lt\_of\_mem\_of\_gt}, \texttt{fst\_le\_of\_mem} et ses trois variantes, avec \texttt{extent\_lieu\_eq\_singleton} et \texttt{extent\_lieu\_between} ; le théorème~\ref{thm:156-7-supports} est \texttt{supports\_not\_distrib}, avec \texttt{mem\_extent\_lieu\_sup\_of\_between}, \texttt{not\_mem\_extent\_lieu\_left} et \texttt{not\_mem\_extent\_lieu\_right}, et la non-distributivité \texttt{not\_distrib\_of\_between} et \texttt{not\_distrib\_of\_noMinOrder} ; le contre-exemple~\ref{ce:156-7-coin} est \texttt{fin3\_distrib\_corner} ; le théorème~\ref{thm:156-7-grille} est \texttt{fin5\_extent\_lieu}, \texttt{fin5\_extent\_lieu\_iff}, \texttt{fin5\_not\_orthomodular}, \texttt{fin5\_not\_modular} (par \texttt{sup\_orth}) et \texttt{fin5\_strictBoth\_not\_distrib}.\par\endgroup

\begin{encadre}
\begin{theoreme*}[énoncé de l'édition, toutes les grilles $m \times n$\piste{156-7-two-strand-supports-not-distributive}]\verifie[\leanblobmain]{Order/Folder156_7Grid}\leavevmode
\begin{enumerate}
\item Soient deux chaînes $I$, $I'$ et deux lieux voisins sur une antidiagonale, $z = (x, y)$ et $z' = (x', y')$, avec $x'$ successeur immédiat de $x$ et $y$ de $y'$. Alors $(A_z \vee A_{z'}) \wedge \complement A_z = \varnothing$ ; si de plus $z$ n'est pas un anti-coin ($x$ minimal et $y$ maximal), $A_z < A_z \vee A_{z'}$, et le treillis des supports n'est ni orthomodulaire ni modulaire.
\item Pour $m, n \geq 2$, les supports de la grille $m \times n$ forment un treillis modulaire, ou orthomodulaire, si et seulement si $m = n = 2$ ; ceux de la grille $2 \times 2$ forment un treillis distributif.
\end{enumerate}
\end{theoreme*}
\end{encadre}

\begin{proof}
(1) $A_z \vee A_{z'}$ ne contient aucun lieu strictement comparable à $z$, d'où l'intersection vide ; si $z$ n'est pas un anti-coin, $z' \notin A_z$, et $A_z \vee \bigl((A_z \vee A_{z'}) \wedge \complement A_z\bigr) = A_z \neq A_z \vee A_{z'}$. La loi modulaire donnerait l'égalité, puisque $A_z \vee \complement A_z$ est le plus grand support. (2) Sur $\{0, \ldots, m - 1\} \times \{0, \ldots, n - 1\}$, on prend $z = (0, 1)$, $z' = (1, 0)$ si $n \geq 3$, et $z = (1, 1)$, $z' = (2, 0)$ si $m \geq 3$. Sur la grille $2 \times 2$, la seule paire voisine est $(0, 1)$, $(1, 0)$, et $(0, 1)$ est un anti-coin ; la distributivité s'y vérifie directement.
\end{proof}

\noindent Voir \texttt{sup\_lieu\_inf\_orth\_eq\_bot}, \texttt{sup\_lieu\_ne\_lieu}, \texttt{not\_orthomodular\_of\_covBy}, \texttt{not\_modular\_of\_covBy}, \texttt{grid\_not\_orthomodular}, \texttt{grid\_not\_modular}, \texttt{fin2\_isModularLattice}, \texttt{grid\_isModularLattice\_iff} et \texttt{grid\_orthomodular\_iff} dans \href{\leanblobmain/Order/Folder156_7Grid.lean}{\texttt{Folder156\_7Grid.\allowbreak{}lean}}. Tout l'énoncé est un complément de l'édition, pas un énoncé des pages~81 à~83. Les lieux $(1, 3)$ et $(3, 1)$ du théorème précédent ne sont pas voisins ; c'est le voisinage qui rend le témoin uniforme. Il ne dit rien des chaînes denses : pour les brins $]0, 1[$, l'orthomodularité et la modularité restent ouvertes.

\subsection*{Le lemme de la page 97, réfuté page 98}

Pour démontrer un théorème sur les intérieurs des multistrates (page~93), il le ramène à un énoncé formel sur une relation symétrique antiréflexive, puis, page~97, au \emph{Lemme~3} : si $S$ et $S'$ sont des supports et $S \parallel S'$, alors $S' = (S \vee S') \cap \complement S$. Une marge écrit \q{Faux} (\lot{156-7}{5}{97}). La page suivante donne la raison : \q{Mais c'est faux ! Prenons p.~ex.\ un graphe [\dots] ($A$ et $B$ ne sont liés qu'aux sommets $A'$, $B'$ et entre eux)}, et conclut \q{Rideau\dots} (\lot{156-7}{5}{98}). La disjonction y est la relation \q{être liés} du graphe.

\begin{center}
\begin{tikzpicture}[x=1.5cm,y=1cm]
\draw[dashed] (-0.7,0) -- (0,0);
\draw[dashed] (3,0) -- (3.7,0);
\draw (0,0) -- (1,0) -- (2,0) -- (3,0);
\foreach \x/\n in {0/A',1/A,2/B,3/B'} { \fill (\x,0) circle (2pt); \node[below] at (\x,-0.1) {$\n$}; }
\end{tikzpicture}
\end{center}
{\small Le graphe de la page~98 ; les pointillés prolongent le graphe au-delà de $A'$ et de $B'$. Le modèle vérifié est la chaîne de quatre sommets.\par}
\medskip

\noindent\emph{L'idée.} Sur une chaîne, le cosupport d'une partie est l'ensemble des voisins communs de ses sommets. $A$ et $B$ n'en ont aucun, si bien que $S \vee S'$ est $\mathcal M$ tout entier ; l'intersection avec $\complement S$, l'ensemble des voisins de $A$, garde $A'$ en plus de $B$, et la formule du Lemme~3 tombe.

\begin{encadre}
\begin{contrexemple}[Grothendieck, pages 97 et 98, \emph{la loi orthomodulaire tombe}]
Sur la chaîne $A' - A - B - B'$, deux sommets étant disjoints s'ils sont liés, on a $\mathrm{cosupp}\{A\} = \{A', B\}$, $\mathrm{supp}\{A\} = \{A\}$, $\mathrm{cosupp}\{B\} = \{A, B'\}$, $\mathrm{supp}\{B\} = \{B\}$. Les supports $S = \{A\}$ et $S' = \{B\}$ sont disjoints, $S \vee S' = \mathcal M$, et
\[
(S \vee S') \cap \complement S = \{A', B\} \neq S' .
\]
Les supports sont exactement $\varnothing$, $\{A\}$, $\{B\}$, $\{A', B\}$, $\{A, B'\}$ et $\mathcal M$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Le cosupport d'un sommet est l'ensemble de ses voisins, et le cosupport d'une partie l'ensemble des voisins communs à tous ses sommets. Les voisins communs de $A'$ et de $B$ se réduisent à $A$, ceux de $A$ et de $B'$ à $B$. Aucun sommet n'est voisin à la fois de $A$ et de $B$, donc $\mathrm{cosupp}\{A, B\} = \varnothing$ et $S \vee S' = \mathrm{cosupp}\, \varnothing = \mathcal M$. Alors $(S \vee S') \cap \complement S = \{A', B\}$. En Lean, ces calculs et la liste des seize parties qui sont des supports sont vérifiés par énumération exhaustive dans le noyau.
\end{proof}

\begin{remarque}
Le Lemme~3 est la \emph{loi orthomodulaire} : pour $S' \leq \complement S$, $S' = (S \vee S') \wedge \complement S$. Le graphe de la page~98 est le graphe de disjonction du modèle à sept éléments de la section~\ref{sec:156-4} : les paires disjointes y sont $\{a, b\}$, $\{b, c\}$, $\{c, d\}$, la chaîne $a - b - c - d$, et ses parties saturées $\varnothing$, $\{b\}$, $\{c\}$, $\{a, c\}$, $\{b, d\}$, $\mathcal M$ sont celles de la chaîne, avec $A = b$ et $B = c$. Le graphe qui réfute dans l'édition la présomption d'une algèbre de Boole de la première mouture est donc celui que Grothendieck trouve lui-même, deux semaines plus tard, contre son propre lemme. La conclusion est plus forte : ce treillis hexagonal, l'orthotreillis classique à six éléments, n'est même pas orthomodulaire. La page~98 ne renonce pas : la formule $S_{A \smallsetminus B} = S_A \cap \complement S_B$ devrait être vraie, écrit-il, \q{du moins sous l'hypothèse de divisibilité At\,L1}.
\end{remarque}

\subsection*{Reconstruire la compatibilité à partir des lieux (pages 24 à 33)}

\rubrique{Conventions} Les pages~24 à~34 cherchent à ne garder d'un atelier que ses multistrates\verifie[\leanblobmain]{Order/Folder156_7ML}. On se donne un ensemble $\mathcal M$, deux ordres $\leq$ et $\ll$ et une relation $\parallel$ ; un \emph{lieu} est un élément minimal pour $\ll$, $\mathrm{omb}\, X$ est l'ensemble des lieux $x \ll X$, et $Z \mathrel{\mathring\ll} X$ signifie que $Z \ll X$ et que $Z$ ne raffine aucun $X' < X$. La page~34 numérote les axiomes (\lot{156-7}{2}{34}) :
\begin{itemize}
\item[ML\,0] $X \leq Y$ entraîne $X \ll Y$ ;
\item[ML\,1] si $Z \ll X \geq X'$ et si un lieu $x$ raffine $Z$ et $X'$, il existe $Z' \leq Z$ avec $Z' \ll X'$ et $x \ll Z'$ ; si de plus $Z \leq X$, on peut prendre $Z' \leq X'$ ;
\item[ML\,2] tout $X$ a un lieu $x \mathrel{\mathring\ll} X$ ;
\item[ML\,3] tout lieu $x \ll X$ vérifie $x \mathrel{\mathring\ll} X'$ pour un $X' \leq X$ ;
\item[ML\,4] $\parallel$ est symétrique et antiréflexive ;
\item[ML\,5] si $Y \leq X$ et si des lieux vérifient $y \ll Y$, $x \ll X$ et $x \not\ll Y$, alors $x \parallel y$.
\end{itemize}
La compatibilité n'est plus une donnée. Soit $L$ la réunion des $\mathrm{omb}\, Z$ pour $Z \leq X$ et $Z \leq Y$ ; la page~29 pose $X \between Y$ si $x \parallel y$ pour tout lieu $x$ de $X$ et tout lieu $y$ de $Y$ qui sont hors de $L$ (\lot{156-7}{2}{29}).

\rubrique{Énoncés} \emph{L'idée.} Un lieu intérieur à $X$ marque $X$ : parmi les strates d'une même multistrate, $X$ est la plus petite que ce lieu raffine. On peut donc comparer deux strates en regardant où tombe un seul lieu, et les axiomes de l'atelier qui parlent de compatibilité deviennent des conséquences de ce qui se passe sur les lieux.

\begin{encadre}
\begin{theoreme}[Grothendieck, lemmes~1 à~8, pages 25 à 33]
Sous ML\,0 à ML\,5 :
\begin{enumerate}
\item[a)] si $X$ et $Y$ sont majorés par un même élément, ou si $X \between Y$, les conditions $X \leq Y$, $X \ll Y$, $\mathrm{omb}\, X \subset \mathrm{omb}\, Y$, et « un lieu intérieur à $X$ raffine $Y$ » sont équivalentes ;
\item[b)] si $Z \ll X$, il y a un plus petit $X' \leq X$ que $Z$ raffine, et $Z \mathrel{\mathring\ll} X'$ ; la relation $\mathring\ll$ est transitive ;
\item[c)] deux éléments majorés par un même élément sont compatibles, et $X \between Y$ passe à tous $X' \leq X$ et $Y' \leq Y$ ;
\item[d)] si $X \between Y$, $Z \mathrel{\mathring\ll} X$ et $Z \mathrel{\mathring\ll} Y$, alors $X = Y$ ;
\item[e)] deux lieux $x$ et $y$ sont compatibles si et seulement si $x = y$ ou $x \parallel y$ ; $X$ et $Y$ sont compatibles et sans minorant commun si et seulement si tout lieu de $X$ est disjoint de tout lieu de $Y$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
a) Les implications de gauche à droite sont immédiates, la dernière par ML\,2. Soit $x \mathrel{\mathring\ll} X$ un lieu qui raffine $Y$. Si $X, Y \leq W$, ML\,1 appliqué à $X \leq W \geq Y$ donne $Z' \leq X$, $Z' \leq Y$ avec $x \ll Z'$ ; par définition de $\mathring\ll$, $Z' = X$, donc $X \leq Y$. Si $X \between Y$, le lieu $x$ est commun à $X$ et $Y$, et l'antiréflexivité de $\parallel$ le place dans $L$ ; on a de nouveau un tel $Z'$.

b) Soit $x \mathrel{\mathring\ll} Z$ un lieu. ML\,3 donne $X' \leq X$ avec $x \mathrel{\mathring\ll} X'$. ML\,1 appliqué à $Z \ll X \geq X'$ montre que $Z \ll X'$, et tout $X'' \leq X$ que $Z$ raffine est aussi raffiné par $x$, donc vérifie $X' \leq X''$ par a). La transitivité se lit de même sur un lieu intérieur.

c) Soient $X, Y \leq W$, $x$ un lieu de $X$ et $y$ un lieu de $Y$, tous deux hors de $L$. Par ML\,1, $x$ ne raffine pas $Y$, et ML\,5 donne $x \parallel y$. Pour l'hérédité, soient $x$ un lieu de $X'$ et $y$ un lieu de $Y'$, hors du $L$ de $X'$ et $Y'$. S'ils sont hors de celui de $X$ et $Y$, la compatibilité de $X$ et $Y$ conclut. Si $x$ est dans celui-ci, deux applications de ML\,1 montrent que $x$ raffine une strate commune à $X'$ et à $Y$ sans raffiner $Y'$, et ML\,5 dans $Y$ donne $x \parallel y$ ; le cas de $y$ est symétrique.

d) Un lieu intérieur à $Z$ l'est à $X$ et à $Y$ par b), et a) donne $X \leq Y \leq X$. e) Pour deux lieux distincts, $L$ est vide, ce qui donne le premier point. Pour le second, si $X$ et $Y$ ont un minorant commun, un lieu de celui-ci serait disjoint de lui-même.
\end{proof}

\begin{remarque}
L'hypothèse « majorés par un même élément » du lemme~1 est restituée : celle de la page~25 ne se lit pas, mais sa démonstration l'emploie, et un lemme de la page~40 l'énonce. Les points b), c) et d) redonnent des axiomes ou des énoncés de la deuxième mouture (At\,5, At\,7) ; la page~33 en tire le théorème-scholie selon lequel ces données équivalent à un atelier, dont la construction n'est pas formalisée.
\end{remarque}

\subsection*{Le théorème de la page 93, sous sa forme formelle}

\rubrique{Énoncés} La page~93 associe à une figure $F$ et à un ensemble $J$ de strates de $F$ le support $S_J$ engendré par les intérieurs des strates de $J$. Elle énonce : (a) $S_J \subset S_K$ équivaut à $J \subset K$ ; (b) $J \mapsto S_J$ commute aux bornes supérieures et inférieures ; (c) il commute à la différence ; (d) $S_J$ est le support de $F$ quand $J$ est l'ensemble de toutes les strates (\lot{156-7}{5}{93}). La page~96 y voit un énoncé formel : $\parallel$ est une relation symétrique et antiréflexive sur $\mathcal M$, $(A_i)_{i \in I}$ une famille de parties non vides deux à deux disjointes, et $S_J = \mathrm{supp}\bigl(\bigcup_{i \in J} A_i\bigr)$ (\lot{156-7}{5}{96}).

\noindent\emph{L'idée.} Le passage au support ne perd aucune information sur $J$, mais il ajoute des éléments. Deux supports $S_J$ et $S_K$ peuvent recevoir le même élément supplémentaire sans qu'il vienne de $J \cap K$, et c'est ce qui défait l'intersection.

\begin{center}
\begin{tikzpicture}[x=1.4cm,y=1.1cm, pt/.style={circle, fill, inner sep=1.5pt}]
\begin{scope}
\node[pt, label=left:{$0$}] (0) at (0,0) {};
\node[pt, label=above:{$1$}] (1) at (1,0.8) {};
\node[pt, label=below:{$2$}] (2) at (1,-0.8) {};
\node[pt, label=right:{$3$}] (3) at (2,0) {};
\node[pt, label=left:{$4$}] (4) at (-0.8,0.8) {};
\draw (0) -- (1) -- (2) -- (0) -- (4) (1) -- (3) -- (2);
\end{scope}
\begin{scope}[xshift=5.2cm]
\foreach \x/\n in {0/A',1/A,2/B,3/B'} \node[pt, label=above:{$\n$}] (n\x) at (\x,0) {};
\draw (n0) -- (n1) -- (n2) -- (n3);
\end{scope}
\end{tikzpicture}
\end{center}
{\small Les arêtes joignent les points disjoints. À gauche, le contre-exemple de l'édition pour les bornes inférieures ; à droite, le graphe de la page~98, qui sert ici pour la différence.\par}

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 93 à 97, points (a), (b) pour les bornes supérieures et (d)]
Sous les hypothèses de la page~96, $S_J \subset S_K$ équivaut à $J \subset K$, et $S_{\bigcup J_k} = \mathrm{supp}\bigl(\bigcup S_{J_k}\bigr)$. Si les éléments disjoints de la figure $F$ sont exactement ceux qui sont disjoints de tous les $A_i$, alors $S_I$ est le support de~$F$.
\end{theoreme}
\begin{contrexemple}[Points (b) pour les bornes inférieures et (c), sous la forme de la page 96]
Dans le graphe de gauche, avec $A_i = \{i\}$ pour $i = 0, 1, 2$, on a $S_{\{0,1\}} \cap S_{\{0,2\}} = \{0, 3\}$, alors que $S_{\{0\}} = \{0\}$. Dans celui de droite, avec les singletons $\{A\}$ et $\{B\}$, on a $S_{\{A,B\}} \cap \complement S_{\{A\}} = \{A', B\}$, alors que $S_{\{B\}} = \{B\}$.
\end{contrexemple}
\end{encadre}

\begin{proof}
Si $J$ et $K$ sont sans élément commun, tout élément de $S_J$ est disjoint de tout élément de $S_K$ : c'est vrai des $A_i$, et cela passe aux supports. Si $S_J \subset S_K$ et $i \in J$, alors $A_i \subset S_K$ ; pour $i \notin K$, un élément de $A_i$ serait disjoint de lui-même. La formule pour les réunions est générale pour une polarité, et le dernier point réécrit la définition du support.

Dans le graphe de gauche, le seul voisin commun de $0$ et $1$ est $2$, dont les voisins sont $0$, $1$ et $3$ : $S_{\{0,1\}} = \{0,1,3\}$. Par symétrie $S_{\{0,2\}} = \{0,2,3\}$. Les voisins de $0$ sont $1$, $2$ et $4$, et $4$ n'a que $0$ pour voisin : $S_{\{0\}} = \{0\}$. À droite, $A$ et $B$ n'ont aucun voisin commun, donc $S_{\{A,B\}}$ est l'ensemble entier, et $\complement S_{\{A\}} = \{A', B\}$ ; enfin $\{B\}$ est son propre support.
\end{proof}

\begin{remarque}
Les contre-exemples portent sur l'énoncé formel de la page~96. Ils ne disent pas encore que la page~93 est fausse pour les figures d'un atelier : il faudrait vérifier que ces graphes proviennent d'ateliers satisfaisant les axiomes du chapitre, ce qui n'est pas fait en Lean. Le cinq-cycle met aussi (c) en défaut (\texttt{thm93\_diff\_false\_cycle}). L'hypothèse du dernier point est un corollaire de la page~89, que la page~94 emploie et que nous ne démontrons pas.
\end{remarque}

\rubrique{Non démontré ici} Le théorème-scholie des pages~33 à~37 (la construction de l'atelier et la réciproque) et les restrictions des pages~8 à~21 ; l'identification de $\Sigma_{\mathfrak F}$ à $\Sigma_{\mathcal M}$ (page~61) ; le changement d'ensemble de référence $\Lambda$ (pages~64 à~68) ; les lemmes des pages~76 à~79 sous les seules hypothèses (iii)$_{\mathcal M}$, (vi\,a)$_{\mathcal M}$ et Hyp. ; l'unicité de $P$ annoncée page~81 ; le lemme~4 de la page~93, que le théorème formel prend pour hypothèse, et ce que la page~98 espère sous At\,L1 ; pour la ficelle, les grilles dont un côté vaut~$1$, la lecture de $z < z'$ stricte sur les deux coordonnées hors de la grille $5 \times 5$, et, pour les brins denses $]0, 1[$, l'orthomodularité et la modularité ; les magasins (pages~101 à~113).
\section[Cote 156-8 : les axiomes d'un magasin et le « canular » de la page 102]{Cote 156-8 : les axiomes d'un magasin et le « canular » de la page 102\protect\verifie[\leanblobmain]{Order/Folder156_8}}\label{sec:156-8}

\rubrique{Le feuillet} La cote 156-8, chapitre~VIII de \emph{Vers une géométrie des formes}, \q{Analysis situs (quatrième mouture)}, compte cent vingt-six pages datées du 26~juin au 4~juillet 1986. Elle repart des morceaux d'une forme et de trois manières dont deux morceaux se tiennent l'un par rapport à l'autre. Un \emph{magasin} est un ensemble $\mathcal M$ muni d'une \emph{incidence} $X \leq Y$ (\q{$X$ est une strate de $Y$}), d'un \emph{raffinement} $X \ll Y$ (\q{$X$ est contenu dans $Y$}) et d'une \emph{disjonction intérieure} $X \mathrel{|\circ|} Y$ (\q{les intérieurs sont disjoints}). On note $\widetilde X = \{Y \mid Y \leq X\}$. Le modèle à garder en tête est l'ensemble des cellules fermées d'un complexe cellulaire. Les axiomes sont écrits page~7 (\lot{156-8}{1}{7}) :
\begin{itemize}
\item[Mag\,1] $\leq$ et $\ll$ sont des ordres, et $X \leq Y$ entraîne $X \ll Y$ ;
\item[Mag\,2] si $X \ll Y$, les strates $Z \leq Y$ telles que $X \ll Z$ ont un plus petit élément ; on écrit $X \mathrel{\mathring\ll} Y$ (\emph{incidence intérieure}) quand ce plus petit élément est $Y$ ;
\item[Mag\,3] $\mathrel{|\circ|}$ est symétrique et antiréflexive, et $X \mathrel{|\circ|} Y$, $X' \mathrel{\mathring\ll} X$, $Y' \mathrel{\mathring\ll} Y$ entraînent $X' \mathrel{|\circ|} Y'$ ;
\item[Mag\,4] deux strates distinctes d'un même $X$ sont intérieurement disjointes.
\end{itemize}
Deux éléments sont \emph{compatibles}, $X \lessgtr Y$, si toute strate de $X$ qui n'est pas sous $Y$ est intérieurement disjointe de toute strate de $Y$ qui n'est pas sous $X$ : deux cellules qui se touchent au plus le long de faces communes.

\rubrique{Contexte} Par rapport à la première mouture (cote 156-4, section~\ref{sec:156-4}), le changement est net. Là, la disjonction se déduisait de la compatibilité et de l'absence de minorant commun ; ici la disjonction intérieure est primitive, et c'est la compatibilité qui s'en déduit. Les supports changent avec elle : ils seront définis par la polarité de $\mathrel{|\circ|}$, et non plus par celle de la disjonction.

\subsection*{Premières conséquences (pages 9 et 10)}

Le 27~juin, deux pages intercalaires, numérotées 1bis et 2bis, donnent \q{quelques compléments sur $\mathcal M$ lui-même} (\lot{156-8}{1}{9}, \lot{156-8}{1}{10}). Le bas de la page~9 est un palimpseste de tentatives biffées ; la lecture en dégage la suite suivante.

\rubrique{Énoncés} \emph{L'idée.} Tout repose sur l'antiréflexivité de $\mathrel{|\circ|}$ : aucun élément n'est intérieurement disjoint de lui-même. Deux éléments compatibles et distincts sont intérieurement disjoints, et par Mag\,3 cette disjonction descend aux éléments qui leur sont intérieurs. Un $Z$ intérieur à $X$ et contenu dans $Y$ compatible force donc $X$ à être une strate de $Y$, comme deux cellules d'un complexe qui se rencontrent en un point intérieur.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 9 et 10, forme de la lecture]
Dans un magasin :
\begin{enumerate}
\item[a)] (prop.~$1_0$) $\lessgtr$ est réflexive et symétrique, et passe aux strates : si $X' \leq X$, $Y' \leq Y$ et $X \lessgtr Y$, alors $X' \lessgtr Y'$ ;
\item[b)] (prop.~2) si $X \neq Y$ et $X \lessgtr Y$, alors $X \mathrel{|\circ|} Y$ ;
\item[c)] (cor.~1 et~2) si $X \lessgtr Y$, $Z \mathrel{\mathring\ll} X$ et $Z \ll Y$, alors $X \leq Y$ ; si de plus $Z \mathrel{\mathring\ll} Y$, alors $X = Y$ ;
\item[d)] (cor.~3) si $X \lessgtr Y$, alors $X \ll Y$ équivaut à $X \leq Y$ ;
\item[e)] (prop.~3) $\mathring\ll$ est réflexive et transitive ;
\item[f)] (NB de la page~10) si $X \ll Y \ll Z$ et $X \mathrel{\mathring\ll} Z$, alors $Y \mathrel{\mathring\ll} Z$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
Deux remarques que la page laisse implicites servent partout. D'abord $\mathring\ll$ est réflexive : si $Z \leq X$ et $X \ll Z$, Mag\,1 donne $Z \ll X \ll Z$, donc $Z = X$. Ensuite, si $X \ll Y$, le plus petit élément $Y'$ de Mag\,2 vérifie $Y' \leq Y$ et $X \mathrel{\mathring\ll} Y'$.

a) La réflexivité est vide, la symétrie vient de celle de $\mathrel{|\circ|}$. Soient $X'' \leq X'$ hors de $\widetilde{Y'}$ et $Y'' \leq Y'$ hors de $\widetilde{X'}$ ; ils sont distincts. Si $X''$ est sous $Y$, ce sont deux strates distinctes de $Y$, et Mag\,4 conclut ; de même si $Y''$ est sous $X$ ; sinon, c'est la définition de $X \lessgtr Y$.

b) Si aucun des deux n'est sous l'autre, c'est la définition de la compatibilité, appliquée à $X$ et $Y$ eux-mêmes ; si $X < Y$, ce sont deux strates distinctes de $Y$, et Mag\,4 conclut.

c) Soit $Y' \leq Y$ avec $Z \mathrel{\mathring\ll} Y'$. Par a), $X \lessgtr Y'$. Si $X \neq Y'$, b) donne $X \mathrel{|\circ|} Y'$, et Mag\,3, avec $Z \mathrel{\mathring\ll} X$ et $Z \mathrel{\mathring\ll} Y'$, donne $Z \mathrel{|\circ|} Z$, contre l'antiréflexivité. Donc $X = Y' \leq Y$. Si de plus $Z \mathrel{\mathring\ll} Y$, on a de même $Y \leq X$.

d) On applique c) avec $Z = X$.

e) Si $X \mathrel{\mathring\ll} Y \mathrel{\mathring\ll} Z$, alors $X \ll Z$, et il existe $Z' \leq Z$ avec $X \mathrel{\mathring\ll} Z'$. Si $Z' \neq Z$, Mag\,4 donne $Z' \mathrel{|\circ|} Z$, Mag\,3 donne $X \mathrel{|\circ|} Y$, puis $X \mathrel{|\circ|} X$ : absurde. Donc $Z' = Z$.

f) Si $W \leq Z$ et $Y \ll W$, alors $X \ll W$, donc $W = Z$.
\end{proof}

En Lean, les axiomes sont la structure \texttt{IsMagasin}, et les énoncés a) à f) sont \texttt{compat\_mono}, \texttt{dis\_of\_compat}, \texttt{le\_of\_compat\_of\_intLe}, \texttt{eq\_of\_compat\_of\_intLe}, \texttt{ref\_iff\_le\_of\_compat}, \texttt{intLe\_trans} et \texttt{intLe\_of\_ref\_of\_ref}.

La page écrit deux de ces énoncés sous une forme plus forte, et la formalisation confirme les deux corrections de la lecture. Le modèle est celui de deux segments du plan, $X = [p,q]$ et $Y = [r,s]$, dont l'extrémité $q$ tombe à l'intérieur de $Y$. Le magasin a six éléments : quatre points et deux segments, avec $q \ll Y$ et $q \mathrel{\mathring\ll} Y$ ; tous les couples distincts sont intérieurement disjoints, sauf $q$ et $Y$.

\noindent\emph{L'idée.} La disjonction intérieure ne regarde que les intérieurs, la compatibilité regarde aussi les strates : deux segments d'intérieurs disjoints, dont l'un touche l'intérieur de l'autre par une extrémité, sont disjoints sans être compatibles. Pour le second énoncé, l'extrémité $p$ est une strate de $X$ sans lui être intérieure.

\begin{encadre}
\begin{contrexemple}[Énoncés de la page, marge de la page~9 et corollaire~3 de la première transcription]
Ce modèle vérifie Mag\,1 à Mag\,4. On y a $X \neq Y$ et $X \mathrel{|\circ|} Y$, mais $X$ et $Y$ ne sont pas compatibles : la réciproque \q{si $X \neq Y$, $X \mathrel{|\circ|} Y \Leftrightarrow X \lessgtr Y$} de la marge de la page~9 est fausse. On y a aussi $p \lessgtr X$ et $p \leq X$, sans $p \mathrel{\mathring\ll} X$ : le corollaire~3 tel que la première transcription le portait, \q{$X \lessgtr Y$ entraîne $X \mathrel{\mathring\ll} Y \Leftrightarrow X \leq Y$}, est faux ; il est vrai avec $\ll$. La révision du 27~novembre 2026 sur le fac-similé, passe machine non vérifiée par un lecteur, lit maintenant $X \ll Y$ sur la page, avec doute : il y a un point à gauche du signe, non le petit rond qu'il place ailleurs au-dessus, et l'encre ne décide pas (\lot{156-8}{1}{10}). Si un lecteur le confirme, cet énoncé-là n'est trop fort que dans la première transcription, non sur la page.
\end{contrexemple}
\end{encadre}

\begin{proof}
L'intérieur ouvert de $X$ ne rencontre pas celui de $Y$, mais le point $q$, strate de $X$ qui n'est pas sous $Y$, n'est pas intérieurement disjoint de $Y$, strate de $Y$ qui n'est pas sous $X$. Pour le second énoncé, $p$ n'a pas de strate hors de $\widetilde X$, donc $p \lessgtr X$ ; et le plus petit $Z \leq X$ avec $p \ll Z$ est $p$, non $X$. Les axiomes et les deux calculs sont vérifiés par énumération dans le noyau (\texttt{twoSegments\_isMagasin}, \texttt{twoSegments\_not\_compat}, \texttt{twoSegments\_cor3\_as\_transcribed}).
\end{proof}

Le NB de la page~10 ajoute que, dans f), on n'a pas nécessairement $X \mathrel{\mathring\ll} Y$, et Grothendieck le montre par un dessin : un segment $Y$ dans un segment $Z$, et l'extrémité $X$ de $Y$, intérieure à $Z$ (figure~\ref{fig:156-8-nb}). Le dessin est lui aussi un magasin à six éléments ; la formalisation vérifie les axiomes, puis $X \ll Y \ll Z$, $X \mathrel{\mathring\ll} Z$, $Y \mathrel{\mathring\ll} Z$ et non $X \mathrel{\mathring\ll} Y$ (\texttt{subSegment\_isMagasin}, \texttt{subSegment\_nb}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm]
\draw[line width=1pt] (0,0) -- (7,0);
\foreach \x in {0,7} \fill (\x,0) circle (2pt);
\foreach \x in {2,4.6} \fill (\x,0) circle (1.6pt);
\draw[decorate, decoration={brace, amplitude=6pt}] (2,0.25) -- (4.6,0.25) node[midway, above=7pt] {$Y$};
\draw[decorate, decoration={brace, amplitude=6pt, mirror}] (0,-0.3) -- (7,-0.3) node[midway, below=7pt] {$Z$};
\draw[->, >=stealth] (5.4,0.8) node[above right=-2pt] {$X$} -- (4.7,0.12);
\end{tikzpicture}
\caption{Le NB de la page~10 : $X \ll Y \ll Z$ et $X \mathrel{\mathring\ll} Z$, donc $Y \mathrel{\mathring\ll} Z$, mais $X$ est une strate de $Y$ et l'on n'a pas $X \mathrel{\mathring\ll} Y$. Figure de l'édition, redessinée d'après le croquis de la page, un segment gradué sous deux accolades et une flèche (\lot{156-8}{1}{10}).}
\label{fig:156-8-nb}
\end{figure}

\subsection*{Le magasin d'un ensemble ordonné et ses supports (pages 89 à 102)}

Le premier juillet, Grothendieck associe un magasin à tout ensemble ordonné $L$ (\lot{156-8}{5}{89}). Ses éléments sont les \emph{points} $P_x$, $x \in L$, et les \emph{intervalles} $S_{a,b}$, $a < b$ ; les strates de $S_{a,b}$ sont $P_a$, $P_b$ et lui-même, et la disjonction intérieure est
\begin{gather*}
P_x \mathrel{|\circ|} P_y \iff x < y \text{ ou } y < x, \qquad
P_x \mathrel{|\circ|} S_{a,b} \iff x \leq a \text{ ou } b \leq x, \\
S_{a,b} \mathrel{|\circ|} S_{a',b'} \iff b \leq a' \text{ ou } b' \leq a .
\end{gather*}
Pour une partie $\Phi$ de $\mathcal M$, le \emph{cosupport intérieur} $\mathrm{cosupp}^\circ(\Phi)$ est l'ensemble des éléments intérieurement disjoints de tous ceux de $\Phi$, et le \emph{support intérieur} est $\mathrm{supp}^\circ(\Phi) = \mathrm{cosupp}^\circ(\mathrm{cosupp}^\circ(\Phi))$. C'est la polarité de la relation symétrique $\mathrel{|\circ|}$, la même construction qu'à la cote 156-4 pour une autre relation. Comme $\mathrel{|\circ|}$ est antiréflexive, $\Phi \subset \mathrm{supp}^\circ(\Phi)$ et $\mathrm{supp}^\circ(\Phi) \cap \mathrm{cosupp}^\circ(\Phi) = \emptyset$ : aucun élément n'est disjoint de lui-même.

Pour calculer les supports, la page~99 pose une hypothèse (\lot{156-8}{5}{99}) :
\q{si $L$ n'a pas de plus petit élément, alors pour tout $a \in L$, existe $x \in L$ tel que $x < a$}, et l'énoncé dual. C'est l'hypothèse~H. Le lemme~1 affirme alors que le support d'un élément est son ombre, $\mathrm{supp}^\circ(\widetilde X) = \mathrm{Omb}(X) = \{Z \mid |Z| \subset |X|\}$, avec $|P_x| = \{x\}$ et $|S_{a,b}| = [a,b]$. Le corollaire~1 en est le cas d'un point (\lot{156-8}{5}{100}).

\noindent\emph{L'idée.} L'hypothèse~H donne à $a$, quand il n'est ni le plus petit ni le plus grand élément, des voisins $x < a < y$. Les intervalles $S_{x,a}$ et $S_{a,y}$ sont intérieurement disjoints de $P_a$, donc dans son cosupport, et un élément du support doit être disjoint d'eux sans l'être de $P_a$ : pris des deux côtés, il ne peut être que $P_a$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 99 à 101, lemme~1 pour un point]
Soit $L$ un ensemble ordonné qui vérifie l'hypothèse~H. Pour tout $a \in L$, $\mathrm{supp}^\circ(\{P_a\}) = \{P_a\}$.
\end{theoreme}
\end{encadre}

\begin{proof}
Soit $X$ dans le support. Il n'est pas intérieurement disjoint de $P_a$, sans quoi il serait aussi dans le cosupport. Si $a$ est un plus petit élément, tout autre point $P_z$ vérifie $a < z$ et tout intervalle $S_{c,d}$ vérifie $a \leq c$ : tous sont disjoints de $P_a$, donc $X = P_a$. Le cas d'un plus grand élément est symétrique. Sinon, l'hypothèse~H donne $x < a < y$ : comme $a$ n'est pas un plus petit élément, ou bien $L$ en a un, qui est un minorant strict de $a$, ou bien la seconde branche de H en fournit un ; de même pour $y$. Les intervalles $S_{x,a}$ et $S_{a,y}$ sont disjoints de $P_a$, donc $X$ est disjoint des deux. Si $X = P_z$, on a $z \leq x$ ou $a \leq z$, puis $z \leq a$ ou $y \leq z$ ; $z \leq x$ et $y \leq z$ rendraient $P_z$ disjoint de $P_a$, donc $z = a$. Si $X = S_{c,d}$, la disjonction d'avec $S_{x,a}$ donne $a \leq c$ ou $d \leq x < a$, et dans les deux cas $S_{c,d}$ serait disjoint de $P_a$ (\lot{156-8}{6}{101}). En Lean, c'est \texttt{supp\_pt}, pour tout ensemble ordonné.
\end{proof}

Page~102, Grothendieck essaie de voir ce qui se passe sans~H, sur l'ensemble à trois éléments $a < b > c$ ($a$ et $c$ incomparables), dont le magasin a cinq éléments $P_a, P_b, P_c, S_{a,b}, S_{c,b}$ (\lot{156-8}{6}{102}). Il trouve
\begin{gather*}
\mathrm{cosupp}^\circ(P_b) = \mathcal M \smallsetminus \{P_b\}, \qquad
\mathrm{cosupp}^\circ(\{P_a\}) = \{P_b, S_{a,b}, S_{c,b}\}, \\
\mathrm{supp}^\circ(\{P_a\}) = \{P_a, P_b\} \neq \{P_a\},
\end{gather*}
puis $\mathrm{cosupp}^\circ(\widetilde S_{a,b}) = \emptyset$ et $\mathrm{supp}^\circ(\widetilde S_{a,b}) = \mathcal M \neq \mathrm{Omb}(S_{a,b})$, et il écrit dans la marge \q{Canular}, lu avec doute.

\begin{center}
\begin{tikzpicture}[x=1.2cm,y=1cm]
\node (a) at (0,0) {$a$};
\node (c) at (2,0) {$c$};
\node (b) at (1,1) {$b$};
\draw (a) -- (b) -- (c);
\end{tikzpicture}
\end{center}

\noindent\emph{L'idée.} Dans $a < b > c$, l'élément $c$ est incomparable à $a$, de sorte que ni $P_c$ ni $S_{c,b}$ ne sont disjoints de $P_a$ ; le cosupport de $P_a$ se réduit à $\{P_b, S_{a,b}\}$, et ces deux éléments suffisent encore à isoler $P_a$. Pour l'intervalle $S_{a,b}$, au contraire, aucun élément n'est disjoint de ses trois strates à la fois, et le support devient $\mathcal M$ tout entier.

\begin{encadre}
\begin{contrexemple}[Calcul de la page~102]
Pour l'ensemble ordonné $a < b > c$, $\mathrm{cosupp}^\circ(\{P_a\}) = \{P_b, S_{a,b}\}$ et $\mathrm{supp}^\circ(\{P_a\}) = \{P_a\}$ : la conclusion du corollaire~1 reste vraie, bien que $L$ ne vérifie pas l'hypothèse~H. Le calcul de la page est juste dans le cas d'un intervalle : $\mathrm{cosupp}^\circ(P_b) = \mathcal M \smallsetminus \{P_b\}$, $\mathrm{cosupp}^\circ(\widetilde S_{a,b}) = \emptyset$ et $\mathrm{supp}^\circ(\widetilde S_{a,b}) = \mathcal M$, alors que $\mathrm{Omb}(S_{a,b}) = \widetilde S_{a,b} = \{P_a, P_b, S_{a,b}\}$. Le lemme~1 tombe donc en défaut pour les intervalles.
\end{contrexemple}
\end{encadre}

\begin{proof}
$P_a$ n'est pas intérieurement disjoint de $S_{c,b}$, puisque $a$ n'est ni $\leq c$ ni $\geq b$ ; ni de $P_c$, qui lui est incomparable. Le cosupport de $\{P_a\}$ est donc $\{P_b, S_{a,b}\}$. Le point $P_b$, qui n'est pas disjoint de lui-même, ne peut être dans le support. $P_c$ n'est pas disjoint de $S_{a,b}$, ni $S_{c,b}$ de $S_{a,b}$ : il reste $P_a$. Pour $\widetilde S_{a,b}$, un élément disjoint de $P_a$, $P_b$ et $S_{a,b}$ devrait être hors de $\{P_a, P_b, S_{a,b}\}$, mais $P_c$ n'est pas disjoint de $P_a$, ni $S_{c,b}$ de $S_{a,b}$ : le cosupport est vide, et le cosupport du vide est $\mathcal M$. Enfin $[a,b] = \{a, b\}$ ne contient pas $c$, d'où l'ombre. En Lean, les supports sont calculés sur des parties finies (\texttt{cosuppF}, \texttt{suppF}, qui coïncident avec les définitions générales par \texttt{coe\_suppF}), et les égalités sont vérifiées par énumération : \texttt{can\_cosupp\_pa}, \texttt{can\_supp\_pa}, \texttt{can\_cosupp\_pb}, \texttt{can\_supp\_segment}, \texttt{can\_not\_hypH}.
\end{proof}

\begin{remarque}
L'hypothèse~H ne peut pas pour autant être retirée du corollaire~1 : pour deux éléments incomparables $a$ et $c$, le magasin n'a que deux points, qui ne sont pas disjoints, et $\mathrm{supp}^\circ(\{P_a\}) = \{P_a, P_c\}$ (\texttt{anti\_supp\_pa}). La page~102 avait donc le bon diagnostic, que H sert, mais sur le mauvais élément : l'exemple $a < b > c$ défait le lemme~1 pour $S_{a,b}$, non pour $P_a$.
\end{remarque}

\subsection*{Ce que le magasin dit de l'ensemble ordonné (pages 91 à 101)}

\rubrique{Énoncés} Les pages~91 à~101 établissent que le magasin de $L$ satisfait les axiomes, puis lisent sur lui des propriétés de $L$\verifie[\leanblobmain]{Order/Folder156_8Magasin} (\lot{156-8}{5}{91}, \lot{156-8}{5}{92}, \lot{156-8}{5}{93}). On écrit $|P_x|^\circ = \{x\}$ et $|S_{a,b}|^\circ = \,]a,b[$ ; le raffinement est $X \ll Y \iff |X| \subset |Y|$. L'ensemble $L$ est \emph{divisible} si $a < b$ entraîne $]a,b[ \neq \emptyset$. Un magasin est \emph{strictement divisible} (Mag\,L\,2) si $X \mathrel{|\circ|} Y$ dès que tout lieu intérieur à $X$ est disjoint de tout lieu intérieur à $Y$ ; il est \emph{fidèle} si $X \mathrel{|\circ|} Y$ dès que rien n'est intérieur à la fois à $X$ et à $Y$.

\noindent\emph{L'idée.} Les lieux du magasin sont les points $P_x$, et ceux qui sont intérieurs à $S_{a,b}$ sont les $P_x$ avec $a < x < b$. Chaque condition sur le magasin devient une condition sur la position d'un point par rapport à un intervalle. Dans un ordre total, un point qui n'est pas dans $]a,b[$ est avant $a$ ou après $b$ ; dans un ordre partiel, il peut aussi être incomparable, et c'est ce qu'il faut contrôler.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 91 à 93]
Soit $L$ un ensemble ordonné.
\begin{enumerate}
\item[a)] Le magasin de $L$ satisfait Mag\,1 à Mag\,4. Deux de ses éléments sont compatibles si et seulement s'ils sont égaux ou intérieurement disjoints.
\item[b)] Il est strictement divisible si et seulement si (i) $L$ est divisible et (ii) tout $x$ comparable à chaque point de $]a,b[$ et distinct de lui vérifie $x \leq a$ ou $x \geq b$.
\item[c)] Il est fidèle si et seulement si $L$ est totalement ordonné.
\item[d)] Il est strictement divisible, avec des lieux deux à deux disjoints, si et seulement si $L$ est totalement ordonné et divisible.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
a) Cela se vérifie sur les formes $P_x$ et $S_{a,b}$. Si $P_x \ll S_{a,b}$, la plus petite strate qui contient $x$ est $P_a$ pour $x = a$, $P_b$ pour $x = b$, et $S_{a,b}$ sinon : c'est Mag\,2. Deux strates distinctes de $S_{a,b}$ sont disjointes parce que $a < b$. Comme $S_{a,b}$ est sa propre strate, la compatibilité de deux éléments distincts et non incidents les rend disjoints, et deux éléments incidents distincts le sont par Mag\,4 ; la réciproque se vérifie sur les trois formes de la disjonction.

b) Un magasin strictement divisible a un lieu intérieur à chaque $S_{a,b}$, sans quoi $S_{a,b}$ serait disjoint de lui-même : c'est (i). La condition (ii) est le cas d'un point et d'un intervalle. Inversement, il reste le cas de deux intervalles. Supposons tout point de $]a,b[$ comparable à tout point de $]a',b'[$ et distinct de lui. Par (ii), chaque $y \in \,]a,b[$ vérifie $y \leq a'$ ou $y \geq b'$. Si tous vérifient $y \leq a'$, tous vérifient $y < a'$, puisque $L$ est divisible ; $a'$ est alors comparable à tout $]a,b[$, et (ii) donne $b \leq a'$. Si tous vérifient $y \geq b'$, on a de même $b' \leq a$. Sinon, il y a $z_1 \leq a'$ et $z_2 \geq b'$ dans $]a,b[$, donc $]a',b'[\, \subset \,]a,b[$, et un point de $]a',b'[$ serait distinct de lui-même.

c) Deux points distincts n'ont rien qui leur soit intérieur en commun ; la fidélité les rend comparables. Inversement, si $L$ est totalement ordonné et si $S_{a,b}$ et $S_{a',b'}$ ne sont pas disjoints, l'intervalle d'extrémités $\max(a,a') < \min(b,b')$ est intérieur aux deux ; de même un point qui n'est pas disjoint de $S_{a,b}$ est dans $]a,b[$. d) Les lieux sont deux à deux disjoints si et seulement si $L$ est totalement ordonné, et (ii) est alors automatique.
\end{proof}

\begin{remarque}
La page~92 propose, après un \q{ou encore}, une condition (iii) qui porte sur les intersections des $L_{\leq c}$ pour $c > a$. Elle n'équivaut pas à la stricte divisibilité. Deux éléments incomparables donnent un magasin strictement divisible où (iii) échoue, l'intersection étant prise sur l'ensemble vide. Si l'on écarte ce cas, (iii) suit de (i) et (ii) sans les entraîner : soient $a$ et $x$ deux points incomparables et trois copies de $\mathbb Q$, la première au-dessus de $a$ et de $x$, la deuxième de $a$ seul, la troisième de $x$ seul ; (iii) a lieu, et $x$ est comparable à tout point d'un intervalle $]a,b[$ de la première copie sans être sous $a$ ni au-dessus de $b$ (\texttt{threeLines\_condIII'\_not\_magL2}). L'hypothèse (i) ne peut pas non plus être omise, comme le faisait la lecture : la chaîne à deux éléments satisfait (ii) et n'est pas divisible.
\end{remarque}

Les figures du magasin se lisent de même sur les drapeaux de $L$, ses parties finies totalement ordonnées (\lot{156-8}{5}{96}, \lot{156-8}{5}{97}, \lot{156-8}{5}{98}). Un élément est \emph{interstitiel} pour une partie $T$ de $L$ si c'est un $P_t$, $t \in T$, ou un $S_{a,b}$ avec $a, b \in T$ et sans point de $T$ entre les deux. Soit $F_T$ l'ensemble de ces éléments : pour $T = \{t_0 < \dots < t_n\}$, ce sont les $P_{t_i}$ et les $S_{t_{i-1}, t_i}$, la ligne brisée de sommets~$T$.

\begin{encadre}
\begin{theoreme}[Grothendieck, pages 96 à 101]
Soit $L$ un ensemble ordonné.
\begin{enumerate}
\item[a)] Les éléments d'une partie $F$ du magasin sont deux à deux compatibles si et seulement si l'ensemble $\delta F$ de leurs extrémités est totalement ordonné et si chacun est interstitiel pour $\delta F$.
\item[b)] Pour deux drapeaux $T$ et $T'$, tout élément de $F_T$ est disjoint de tout élément de $F_{T'}$ si et seulement si $T$ est tout entier avant $T'$ ou tout entier après.
\item[c)] Sous l'hypothèse~H, $\mathrm{supp}^\circ(\widetilde X) = \mathrm{Omb}(X)$ pour tout élément $X$, et $\mathrm{supp}^\circ(\{S_{a,b}\})$ est $\mathrm{Omb}(S_{a,b})$ privé de $P_a$ et $P_b$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
a) Deux éléments compatibles sont égaux ou disjoints. Leurs extrémités sont alors comparables, et aucune extrémité de l'un n'est strictement entre celles de l'autre. Inversement, deux éléments interstitiels pour une même chaîne sont égaux ou disjoints : deux intervalles $S_{a,b}$ et $S_{a',b'}$ dont aucune extrémité n'est à l'intérieur de l'autre sont confondus, ou l'un finit avant que l'autre ne commence.

b) Si $F_T$ et $F_{T'}$ sont disjoints, tout $t \in T$ est comparable à tout $t' \in T'$ et distinct de lui. Un $t' \in T'$ ne peut être entre deux points de $T$ : il serait strictement entre deux points consécutifs $a < b$, et $P_{t'}$ ne serait pas disjoint de $S_{a,b}$. Chaque $t'$ est donc avant ou après tout $T$, et de même en échangeant les rôles. Si un $t'_1$ était avant $T$ et un $t'_2$ après, un point de $T$ serait strictement entre deux points de $T'$. La réciproque est claire.

c) L'ombre $\mathrm{Omb}(X)$ est toujours dans le support. Le cas d'un point est démontré plus haut. Soient $X = S_{a,b}$ et $Z$ dans le support de $\widetilde X$. Si $a$ n'est pas le plus petit élément, l'hypothèse~H donne $x < a$, et $S_{x,a}$ est disjoint de $P_a$, $P_b$ et $S_{a,b}$ ; $Z$ en est donc disjoint. Les extrémités de $Z$ sont alors toutes $\geq a$ ou toutes $\leq x$ ; dans le second cas, $Z$ serait dans le cosupport de $\widetilde X$ et disjoint de lui-même. De même en $b$, d'où $|Z| \subset [a,b]$. Pour $\{S_{a,b}\}$ seul, $P_a$ et $P_b$ sont dans le cosupport, donc hors du support, et le reste de l'ombre, intérieur à $S_{a,b}$, est dedans par Mag\,3.
\end{proof}

\begin{remarque}
Le a) vaut pour une partie quelconque ; la page raisonne par récurrence sur le cardinal d'une partie finie. Le b) ne demande que la finitude de $T$ et $T'$. La page~98 en déduit qu'une famille de drapeaux a des figures deux à deux disjointes si et seulement si elle est elle-même totalement ordonnée par « être avant » (\texttt{canonFig\_pairwise\_dis\_iff}), puis énonce que les figures finies sont exactement celles des drapeaux de drapeaux ; elle n'en donne qu'une indication de démonstration, et ce théorème n'est pas formalisé. Le c) complète le calcul de la page~102 : l'hypothèse~H est ce qui manquait à l'exemple $a < b > c$.
\end{remarque}

\rubrique{Non démontré ici} Le théorème de la page~98 sur les drapeaux de drapeaux et la maximalité de $F_T$ (page~96) ; la théorie générale des magasins des pages~11 à~88, des figures et des fonctions supports ; les préfigures et les supports constructibles (pages~103 à~117) ; la composition des intervalles (page~114).
\section[Cote 156-9 : un spatios fini qui n'est pas orthomodulaire]{Cote 156-9 : un spatios fini qui n'est pas orthomodulaire\protect\verifie[\leanblobmain]{Order/Folder156_9}}\label{sec:156-9}

\rubrique{Le feuillet} La cote 156-9, chapitre~IX de \emph{Vers une géométrie des formes} et début d'un chapitre~IX~bis, cent trente-neuf pages datées de sa main du 5 au 15~juillet 1986, cherche ce qu'est la \emph{place occupée} par une strate quand on ne dispose d'aucun point. Elle ne garde que la disjonction. Une \emph{disposition} est un ensemble $E$ muni d'une relation symétrique $\mathrel{|\circ|}$ ; le \emph{support} d'une partie $A$ est l'ensemble de ce qui est disjoint de tout ce qui est disjoint de $A$, l'orthogonal de son orthogonal, et les supports forment un \emph{spatios} : un treillis complet $\Sigma$ muni d'une involution $\complement$ qui renverse l'ordre, deux éléments étant disjoints quand $x \leq \complement y$ ; la proposition~1 de la page~79 montre qu'un spatios est le spatios des supports de sa propre disposition (\lot{156-9}{4}{78}, \lot{156-9}{4}{79}). Ce sont les treillis orthocomplémentés complets d'aujourd'hui. Les pages~88 et~89 introduisent la \emph{transposée} d'une application $\alpha : \Sigma \to \Sigma'$ : une application $\beta : \Sigma' \to \Sigma$ telle que $\alpha(x) \mathrel{|\circ|} y$ si et seulement si $x \mathrel{|\circ|} \beta(y)$ (\lot{156-9}{5}{88}) ; la page~99 note l'analogie avec les opérateurs adjoints des espaces de Hilbert (\lot{156-9}{5}{99}).

\rubrique{Contexte} Ce chapitre reprend une question laissée par la première mouture d'\emph{Analysis situs}. À la page~68 de la cote 156-4, Grothendieck présumait que les parties saturées formaient une algèbre de Boole, et la section~\ref{sec:156-4} montre que ce n'est pas le cas (\lot{156-4}{4}{68}). Trois semaines plus tard, il ne présume plus rien : il se demande si les spatios satisfont seulement une condition beaucoup plus faible, et répond lui-même \q{J'en doute fort !} (\lot{156-9}{6}{110}).

\rubrique{Conventions} Dans un treillis muni d'une application $\complement$, on écrit $x \mathrel{|\circ|} y$ pour $x \leq \complement y$. Pour une disposition finie, l'orthogonal d'une partie $A$ est $A^{\perp} = \{x \mid x \mathrel{|\circ|} y \text{ pour tout } y \in A\}$, le support est $A^{\perp\perp}$ ; sur les supports, la borne inférieure est l'intersection, la borne supérieure le support de la réunion, et $\complement A = A^{\perp}$.

\subsection*{Les spatios sont les treillis de supports (pages 71 à 86)}

\rubrique{Énoncés} Une disposition est soumise à une seconde condition, qui règle le cas d'un élément disjoint de lui-même : $x \mathrel{|\circ|} x$ entraîne $x \mathrel{|\circ|} y$ pour tout $y$\verifie[\leanblobmain]{Order/Folder156_9Spatios}. On note $\Sigma_E$ l'ensemble ordonné des supports d'une disposition $E$, et $\sigma_E(x) \in \Sigma_E$ le support de $\{x\}$. L'orthogonal y est une involution qui renverse l'inclusion, et un support ne rencontre son orthogonal que dans le plus petit support : $\Sigma_E$ est un spatios. Les pages~79 à~83 montrent que tous les spatios s'obtiennent ainsi, et reconnaissent $\Sigma_E$ parmi eux (\lot{156-9}{4}{79}, \lot{156-9}{4}{80}, \lot{156-9}{5}{83}).

\noindent\emph{L'idée.} Tout support est la borne supérieure des $\sigma_E(x)$ de ses éléments. Une application $\alpha : E \to \Sigma$ qui respecte la disjonction et dont l'image engendre $\Sigma$ par bornes supérieures contient donc toute l'information : le support $A$ doit aller sur la borne supérieure des $\alpha(x)$, $x \in A$. C'est le principe de la complétion par coupures, où un treillis complet se retrouve à partir d'une partie dense.

\begin{encadre}
\begin{theoreme}[Grothendieck, propositions~1 et~2, pages 79 à 83]
Soit $\Sigma$ un spatios.
\begin{enumerate}
\item[a)] On munit $\Sigma$ de la disposition $x \mathrel{|\circ|} y \iff x \leq \complement y$. Le support de $\{x\}$ est $\{y \mid y \leq x\}$, et $x \mapsto \{y \mid y \leq x\}$ est un isomorphisme de spatios de $\Sigma$ sur $\Sigma_\Sigma$, d'inverse $S \mapsto \sup S$.
\item[b)] Soient $E$ une disposition et $\alpha : E \to \Sigma$ une application. Il existe un isomorphisme de spatios $\widetilde\alpha : \Sigma_E \to \Sigma$ avec $\widetilde\alpha \circ \sigma_E = \alpha$ si et seulement si
\[
x \mathrel{|\circ|} y \iff \alpha(x) \leq \complement \alpha(y) \quad (x, y \in E), \qquad s = \sup \{\alpha(x) \mid \alpha(x) \leq s\} \quad (s \in \Sigma).
\]
Il est alors unique, et $\widetilde\alpha(A) = \sup_{x \in A} \alpha(x)$.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
a) Un élément est disjoint de tous ceux d'une partie $A$ si et seulement s'il est $\leq \complement \sup A$. L'orthogonal de $A$ est donc $\{x \mid x \leq \complement \sup A\}$, et son support $\{x \mid x \leq \sup A\}$. Les supports sont ainsi les $\{y \mid y \leq x\}$, dont $x$ est la borne supérieure, et l'orthogonal de $\{y \mid y \leq x\}$ est $\{y \mid y \leq \complement x\}$.

b) Les conditions sont nécessaires, puisque $\sigma_E$ les satisfait et qu'un isomorphisme les transporte. Supposons-les satisfaites, et posons $\beta(s) = \{x \in E \mid \alpha(x) \leq s\}$. D'après la seconde condition, appliquée à $\complement s$, on a $\alpha(x) \leq s$ si et seulement si $\alpha(x) \leq \complement \alpha(y)$ pour tout $y \in \beta(\complement s)$ : par la première, $\beta(s)$ est l'orthogonal de $\beta(\complement s)$, donc un support. La seconde condition dit que $\widetilde\alpha(\beta(s)) = s$. Enfin, si $A$ est un support et si $\alpha(x) \leq \sup_{z \in A} \alpha(z)$, tout $y$ disjoint de $A$ est disjoint de $x$, donc $x \in A$ : $\beta(\widetilde\alpha(A)) = A$. Les deux applications sont croissantes et inverses l'une de l'autre, et $\beta(\complement s)$ étant l'orthogonal de $\beta(s)$, elles commutent aux complémentaires. L'unicité vient de ce que tout support est la borne supérieure des $\sigma_E(x)$ de ses éléments.
\end{proof}

\begin{remarque}
Le lemme de la page~71 donne la même formule pour une application $\Sigma_E \to \Sigma_{E'}$ qui commute aux bornes supérieures quelconques, et en déduit qu'elle est déterminée par sa composée avec $\sigma_E$ (\lot{156-9}{4}{71}). La page annonce à côté une bijection avec toutes les applications $E \to \Sigma_{E'}$, et ce point est faux. Sur deux points dont rien n'est disjoint, les seuls supports sont le vide et l'ensemble entier, et $\sigma_E$ est constante ; une application non constante ne se factorise pas par elle (\texttt{lemme\_p71\_not\_bijective}). Sont aussi démontrés le lemme de la page~82, celui de la page~85, et le corollaire~2 de la page~86, selon lequel la seconde condition de b) équivaut, sous la première, à ce que $\beta$ soit injective à valeurs dans les supports.
\end{remarque}

\subsection*{Deux éléments comparables}

\rubrique{Énoncés}
\begin{enonce}[Lemme~1, page 108]
Soient $b \leq c$ dans un treillis muni d'une application décroissante $\complement$. Il existe $b^{*}$ disjoint de $b$ tel que $b \vee b^{*} = c$ si et seulement si $b \vee (\complement b \wedge c) = c$. De plus, tout tel $b^{*}$ est majoré par $b^{*}_0 = \complement b \wedge c$.
\end{enonce}

\begin{proof}
Si $b^{*} \leq \complement b$ et $b \vee b^{*} = c$, alors $b^{*} \leq c$, donc $b^{*} \leq \complement b \wedge c$, et $c = b \vee b^{*} \leq b \vee (\complement b \wedge c) \leq c$. Inversement, $b^{*}_0 = \complement b \wedge c$ est disjoint de $b$, puisqu'il est sous $\complement b$.
\end{proof}

Le corollaire de la page~108 demande que tout couple $b \leq c$ satisfasse ce lemme : c'est la \emph{loi orthomodulaire} $b \leq c \Rightarrow c = b \vee (\complement b \wedge c)$, due à Husimi (1937), qui caractérise, parmi les treillis orthocomplémentés, ceux où deux éléments disjoints engendrent une sous-algèbre de Boole. Le treillis des sous-espaces fermés d'un espace de Hilbert la satisfait. La question de la page~110 en pose trois : ces conditions sont-elles toujours vérifiées ? le sont-elles si $\Sigma$ est fini ? si elles le sont, $\Sigma$ est-il une algèbre de Boole ? (\lot{156-9}{6}{110}). Deux spatios à six éléments, plus bas, répondent aux trois.

\subsection*{Quatre formes de la loi orthomodulaire (pages 108 à 110)}

\rubrique{Énoncés} On dit que des éléments d'un spatios \emph{engendrent une algèbre de Boole} si les éléments obtenus à partir d'eux par $\vee$, $\wedge$ et $\complement$ vérifient la loi distributive. Le lemme~2 de la page~108 traite d'un couple $b \leq c$, et le corollaire en tire quatre formes d'une même condition sur $\Sigma$ (\lot{156-9}{6}{108}, \lot{156-9}{6}{110}).

\noindent\emph{L'idée.} Deux éléments $b \leq c$ devraient découper $\Sigma$ en trois morceaux disjoints : $b$, ce que $c$ ajoute à $b$, et ce qui reste hors de $c$. Le lemme~1 dit quand les deux premiers redonnent $c$. Si le découpage est bon dans les deux sens, les réunions partielles des trois morceaux sont stables par complémentaire et se comportent comme les parties d'un ensemble à trois éléments.

\begin{encadre}
\begin{theoreme}[Grothendieck, lemme~2 et corollaire, pages 108 à 110]
Soit $\Sigma$ un spatios.
\begin{enumerate}
\item[a)] Soient $b \leq c$ dans $\Sigma$, supposé avoir plus d'un élément. Il y a équivalence entre : $b$ et $c$ engendrent une algèbre de Boole ; ils engendrent une algèbre de Boole finie, à $2$, $4$ ou $8$ éléments ; $b \vee (\complement b \wedge c) = c$ et $\complement c \vee (c \wedge \complement b) = \complement b$.
\item[b)] Il y a équivalence entre : tout couple $b \leq c$ satisfait la loi orthomodulaire $b \vee (\complement b \wedge c) = c$ ; tout couple $b \leq c$ engendre une algèbre de Boole ; deux éléments disjoints engendrent toujours une algèbre de Boole ; toute famille finie d'éléments deux à deux disjoints engendre une algèbre de Boole.
\end{enumerate}
\end{theoreme}
\end{encadre}

\begin{proof}
\emph{Un fait général.} Soit $(e_i)$ une famille finie dont les bornes supérieures partielles $e_s = \sup_{i \in s} e_i$ vérifient $\complement e_s = e_{s^c}$, où $s^c$ est le complémentaire de $s$. Alors $e_s \wedge e_t = e_{s \cap t}$, en passant aux complémentaires, et la loi distributive des parties d'un ensemble passe aux $e_s$ ; ils sont au nombre de $2^n$, où $n$ compte les $e_i$ non nuls.

a) Si la loi distributive vaut, $\complement b \wedge (b \vee \complement c) = \complement b \wedge \complement c = \complement c$, dont le complémentaire est la première égalité ; la seconde s'obtient de même. Inversement, soient $\alpha = b$, $\beta = c \wedge \complement b$ et $\gamma = \complement c$. Les deux égalités disent que $\alpha \vee \beta = c$ et $\beta \vee \gamma = \complement b$, et l'on a toujours $\complement(\gamma \vee \alpha) = \beta$ : le fait général s'applique à $\alpha$, $\beta$, $\gamma$, qui engendrent $b$ et $c$. Comme $\Sigma$ a plus d'un élément, l'un des trois n'est pas nul.

b) Supposons la loi orthomodulaire, et soient $a_1, \dots, a_n$ deux à deux disjoints. On leur ajoute $a_0 = \complement(\sup a_i)$. Soient $x$ et $y$ les bornes supérieures de deux sous-familles complémentaires : $x \leq \complement y$ et $x \vee y = 1$. La loi, appliquée à $x \leq \complement y$, donne $\complement y = x \vee (\complement x \wedge \complement y) = x \vee \complement(x \vee y) = x$, et le fait général conclut. Le cas de deux éléments est un cas particulier ; appliqué à $b$ et $\complement c$, qui sont disjoints quand $b \leq c$, il donne la deuxième forme, qui redonne la première par~a).
\end{proof}

\begin{remarque}
La page donne au lemme~2 une quatrième condition, sur $\alpha$, $\beta$ et $\gamma$ : $\complement(\alpha \vee \beta) = \gamma$, $\complement(\beta \vee \gamma) = \alpha$, $\complement(\gamma \vee \alpha) = \beta$, relations que la lecture restitue et qui équivalent bien aux autres. La dernière ligne de la page, $\complement\alpha \wedge (\gamma \vee \alpha) = \gamma$ et $\complement\beta \wedge (\gamma \vee \alpha) = \alpha$, ne convient pas telle que nous la lisons : elle force $c = 1$. Avec $\complement\gamma$ à la place de $\complement\beta$, autre lecture possible de l'encre, elle équivaut à la troisième condition (\texttt{lemme2\_iv\_page\_iff}, \texttt{lemme2\_iv\_variant\_iff}) ; le fac-similé doit trancher.
\end{remarque}

\subsection*{Deux spatios à six éléments}

On prend deux dispositions sur quatre points $0, 1, 2, 3$. Dans la première, $O_6$, deux points sont disjoints quand ils sont voisins sur le chemin $0 - 1 - 2 - 3$ ; dans la seconde, $MO_2$, les seules paires disjointes sont $\{0, 1\}$ et $\{2, 3\}$. Aucune des deux n'a de point disjoint de lui-même : elles sont antiréflexives, et le plus petit support est le vide.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.3cm,y=1.1cm, lab/.style={font=\small, inner sep=1.5pt}]
\begin{scope}
\node[lab] (b) at (0,0) {$\emptyset$};
\node[lab] (x1) at (-1,1) {$\{1\}$};
\node[lab] (x13) at (-1,2) {$\{1,3\}$};
\node[lab] (x2) at (1,1) {$\{2\}$};
\node[lab] (x02) at (1,2) {$\{0,2\}$};
\node[lab] (t) at (0,3) {$E$};
\draw (b) -- (x1) -- (x13) -- (t) -- (x02) -- (x2) -- (b);
\node[font=\small] at (0,-0.8) {$O_6$};
\end{scope}
\begin{scope}[xshift=5cm]
\node[lab] (b) at (0,0) {$\emptyset$};
\foreach \n/\x in {0/-1.5,1/-0.5,2/0.5,3/1.5} {
  \node[lab] (y\n) at (\x,1.5) {$\{\n\}$};
  \draw (b) -- (y\n);
}
\node[lab] (t) at (0,3) {$E$};
\foreach \n in {0,1,2,3} \draw (y\n) -- (t);
\node[font=\small] at (0,-0.8) {$MO_2$};
\end{scope}
\end{tikzpicture}
\caption{Les supports des deux dispositions, ordonnés par l'inclusion. Dans $O_6$, l'orthocomplément échange $\{1\}$ et $\{0,2\}$, $\{2\}$ et $\{1,3\}$ ; dans $MO_2$, il échange $\{0\}$ et $\{1\}$, $\{2\}$ et $\{3\}$. Figure de l'édition. À la page~112, Grothendieck dessine un treillis en perspective, comme un prisme, pour y chercher un contre-exemple, vérifie les compléments et note \q{pas OK !} pour l'un d'eux (\lot{156-9}{6}{112}).}
\label{fig:156-9-spatios}
\end{figure}

\noindent\emph{L'idée.} Les supports d'une disposition finie se calculent à la main, l'orthogonal d'une partie étant l'ensemble des voisins communs de ses points. Dans $O_6$, le complément $\{0, 2\}$ de $\{1\}$ ne rencontre pas $\{1, 3\}$ : rien ne comble l'écart entre $\{1\}$ et $\{1, 3\}$, et la loi orthomodulaire tombe. Dans $MO_2$, deux supports emboîtés sont égaux ou extrêmes, et la loi y vaut d'elle-même ; mais deux singletons distincts ont $E$ pour borne supérieure, et $\{0\}$ s'y trouve sans être sous l'un ni l'autre.

\begin{encadre}
\begin{contrexemple}[Réponse à la question de la page 110]
Les supports de $O_6$ sont $\emptyset$, $\{1\}$, $\{2\}$, $\{0,2\}$, $\{1,3\}$ et $E$ ; ceux de $MO_2$ sont $\emptyset$, $\{0\}$, $\{1\}$, $\{2\}$, $\{3\}$ et $E$. Dans les deux cas, l'orthogonal est une involution des supports qui renverse l'inclusion, et $A \cap A^{\perp} = \emptyset$ : ce sont deux spatios finis. Le premier n'est pas orthomodulaire : $\{1\} \subset \{1,3\}$, mais $\{1\} \vee (\complement\{1\} \wedge \{1,3\}) = \{1\}$. Le second est orthomodulaire et n'est pas distributif : $\{0\} \wedge (\{2\} \vee \{3\}) = \{0\}$, tandis que $(\{0\} \wedge \{2\}) \vee (\{0\} \wedge \{3\}) = \emptyset$. Il n'est donc pas une algèbre de Boole.
\end{contrexemple}
\end{encadre}

\begin{proof}
Dans $O_6$, l'orthogonal d'une partie est l'ensemble des voisins communs à tous ses points : $\{1\}^{\perp} = \{0,2\}$ et $\{0,2\}^{\perp} = \{1\}$, $\{2\}^{\perp} = \{1,3\}$ et $\{1,3\}^{\perp} = \{2\}$, tandis que $\{1,2\}^{\perp} = \emptyset$, $\{0\}^{\perp\perp} = \{1\}^{\perp} = \{0,2\}$, $\{3\}^{\perp\perp} = \{1,3\}$ ; la liste des seize parties donne les six supports. Comme $\{0,2\} \cap \{1,3\} = \emptyset$, le reste de $\{1,3\}$ hors de $\{1\}$ est vide. Dans $MO_2$, l'orthogonal de $\{0\}$ est $\{1\}$, et une partie qui contient deux points d'une même paire, ou deux points de paires différentes, a un orthogonal vide ; les supports sont les singletons, le vide et $E$. Pour $b \subset c$ deux supports, ou bien $b = c$, ou bien $b = \emptyset$, ou bien $c = E$ ; dans chaque cas $b \vee (\complement b \wedge c) = c$. Enfin $\{2\} \vee \{3\} = \{2,3\}^{\perp\perp} = \emptyset^{\perp} = E$. En Lean, la liste des supports, la structure de spatios, la loi orthomodulaire pour tous les couples et les deux calculs sont vérifiés par énumération exhaustive dans le noyau.
\end{proof}

\begin{remarque}
Les deux doutes de la page~110 sont fondés, et la troisième question a une réponse négative. Le spatios $O_6$ est l'hexagone de la cote 156-4 : dans le modèle à sept multistrates de la section~\ref{sec:156-4}, les paires disjointes sont celles d'un chemin $a - b - c - d$, qui est la disposition $O_6$, et les parties saturées y sont les mêmes six parties. La première mouture présumait une algèbre de Boole ; l'exemple qui réfute cette présomption réfute aussi la condition plus faible que le chapitre~IX met à sa place. Les deux treillis sont classiques ; la page~110 suggère de chercher parmi les spatios d'un ensemble ordonné muni de la disposition \q{être comparables}, et le prisme de la page~112 n'est pas assez lisible pour qu'on en reconstitue la construction.
\end{remarque}

\subsection*{Transposées qui commutent au complémentaire}

\noindent\emph{L'idée.} Composée avec les complémentaires, la transposition devient une adjonction : $\alpha(x) \leq y$ si et seulement si $x \leq \beta(y)$, d'où $\alpha\beta(y) \leq y$ et $x \leq \beta\alpha(x)$. Le complémentaire renverse l'ordre et commute aux deux applications ; il change chacune de ces inégalités en l'inégalité contraire, et il ne reste que des égalités.

\begin{encadre}
\begin{theoreme}[D'après la page 107, question résolue par l'édition]
Soient $(\Sigma, \leq, \complement)$ et $(\Sigma', \leq, \complement')$ deux ensembles ordonnés munis d'involutions qui renversent l'ordre, $\alpha : \Sigma \to \Sigma'$ et $\beta : \Sigma' \to \Sigma$ deux applications, $\beta$ transposée de $\alpha$ : $\alpha(x) \leq \complement' y$ si et seulement si $x \leq \complement \beta(y)$. Si $\alpha$ et $\beta$ commutent aux complémentaires, alors $\alpha \circ \beta = \mathrm{id}$ et $\beta \circ \alpha = \mathrm{id}$ : ce sont des isomorphismes de spatios inverses l'un de l'autre.
\end{theoreme}
\end{encadre}

\begin{proof}
En remplaçant $y$ par $\complement' y$ dans la définition de la transposée et en utilisant $\beta(\complement' y) = \complement \beta(y)$, on obtient $\alpha(x) \leq y$ si et seulement si $x \leq \beta(y)$ : $\alpha$ est adjoint à gauche de $\beta$. Donc $\alpha\beta(y) \leq y$ et $x \leq \beta\alpha(x)$. Appliquée à $\complement' y$, la première inégalité donne $\alpha\beta(\complement' y) = \complement' \alpha\beta(y) \leq \complement' y$, d'où $y \leq \alpha\beta(y)$ ; appliquée à $\complement x$, la seconde donne $\complement x \leq \beta\alpha(\complement x) = \complement \beta\alpha(x)$, d'où $\beta\alpha(x) \leq x$.
\end{proof}

La question de la page~107 est lue en partie avec doute (\q{Si $\alpha_*$ et $\beta_*$ commutent à $\complement$ [\dots] un iso.\ de spatios, inverses l'un de l'autre ?}, \lot{156-9}{6}{107}). La réponse n'utilise ni les bornes supérieures ni aucune hypothèse booléenne, alors que les équivalences voisines de la page~104, établies pour des parties d'ensembles, passent selon la page~106 par des hypothèses \q{draconiennes} (\lot{156-9}{6}{106}).

\rubrique{Non démontré ici} Les pages~1 à~70, sur les places occupées et les premiers axiomes ; l'équivalence d'Atmagsupp~1 avec l'orthomodularité pour l'atelier universel d'un spatios ; l'équivalence, établie par les pages~89 à~99, entre les correspondances transposables et les applications qui commutent aux bornes supérieures, que la recherche a retrouvée dans la théorie des concepts formels\pisteresolue{156-9-disposition-correspondences} ; le début du chapitre~IX~bis.

\part*{Bilan}
\section{Erreurs, pistes et énoncés restants}\label{sec:reste}

Les énoncés de chaque cote qui ne sont pas démontrés ici sont donnés à la fin de sa section. Les deux parties sans énoncé vérifié donnent la liste des pistes de leurs cotes, cinq en tout. Quatre sont ouvertes et portent le losange rouge \textcolor{piste}{\ensuremath{\blacklozenge}} ; la cinquième, la majoration de la dimension cohomologique de la cote~31, est publiée par M.~Artin (SGA~4, exposé~X, théorème~4.1) et porte le losange gris. La partie des motifs, sans section, n'a qu'une piste, la borne du poids et du niveau de la cote~12 ; elle est démontrée en partie, le décompte des pages~115 à~119, la géométrie étant une hypothèse. Dix-sept autres parties finissent par quatre-vingt-treize pistes que leurs sections ne traitent pas, toutes de cotes sans section ici sauf deux de la cote~10, une de la cote~13, une de la cote~37, une de la cote~77, une de la cote~118 et deux de la cote~136. Trente de ces pistes sont démontrées. Deux le sont entièrement : la factorisation radicielle-étale de la cote~126, sur une base quelconque, l'ouverture universelle étant l'hypothèse de la lecture, et le critère de rectification de la cote~107, sous la forme stricte de la page~22. Celles des cotes~137 (deux pistes), 148, 127 (deux pistes), 147, 6 (deux pistes), 18, 32, 9, 59, 14, 36, 27, 94 (deux pistes), 126, 123, 55, 91 (deux pistes), 10, 23, 58, 108, 136 et~138 le sont en partie : les catégories polynomiales de la cote~137 pour le cœur de l'équivalence, sous la forme réduite de l'édition, la descente non plate de la cote~127 dans le cas affine, l'adhérence plate de la cote~127 pour le sens direct et sur un trait, sans la réciproque, la formule~(80) de la cote~147 à partir des relations entre les pièces de la droite des~$j$, sans l'invariant lui-même, l'arithmétique de l'argument de la cote~6, sans les groupes formels ni le théorème de Weil, et celle du polynôme de Weil de l'argument corrigé de sa page~48, sans le théorème de Honda--Tate, l'algèbre du cobord encadré de la page~61 de la cote~18, l'identité de cocycle de $\varphi_v$ et l'existence de $g_\infty$ étant des hypothèses, le passage aux pgcd de la cote~32, les applications de Gysin étant des hypothèses, le signe du déterminant d'un élément symétrique positif de la cote~9, l'identité $\Delta(u)\Delta(u^*) = \deg u$ étant une hypothèse, l'arithmétique de la page~13 de la cote~59, sans les schémas abéliens, le calcul d'Albanese du théorème~1.6 de la cote~14, l'Albanese d'un produit étant une hypothèse, la chasse au diagramme des pages~64 à~70 de la cote~36, les identifications de Kummer étant des hypothèses, les implications de la page~29 de la cote~27, dont deux ne suivent pas des identités de la page~28, l'étape de dualité de Matlis de la proposition~4 de la cote~94, la pro-représentation dualisée du foncteur étant une hypothèse, et le pas ponctuel de ses lemmes~6\,b) et~16, sur un anneau commutatif quelconque, le quotient d'une déformation nilpotente de la cote~126 dans le cas affine, le nerf de Čech et la bijectivité modulo~$I$ étant des hypothèses, la position générale de la page~21 de la cote~123 en forme de drapeaux dans les types classiques, sans les sous-groupes de Borel ni le décompte, le lemme~B de la cote~55, la propagation uniforme des germes que donnerait le principe d'identité étant une hypothèse, la restriction de Weil de la cote~91, espace algébrique, étale sur la base quand l'entrée est étale, sans la finitude ni les équivalences de la page~53, et le cœur affine de sa rigidification, sans la représentabilité de $\underline{\mathrm{Hom}}_S(X, Y)$, l'étape cohomologique de l'exemple~1 de la page~65 de la cote~10, à un niveau galoisien fini, la nécessité du critère de normalisation de la cote~23 pour tout anneau intègre noethérien et l'équivalence pour un anneau intègre de type fini sur un anneau de Nagata, sans la suffisance pour un quotient d'un anneau régulier quelconque, la permanence de $(\mathrm{LG})_n$ de la cote~58 sur une base complète, sans projectivité ni platitude, mais non quand $(\mathrm{LG})_n$ est une hypothèse, le fait que $\Delta^\circ$ n'est pas une catégorie test, de la cote~108, dans un cadre axiomatique, l'exactitude des lignes de degré total fixé de la page~8 de la cote~136, dans le modèle en coordonnées, le recensement des cartes sphériques de la cote~138 sans leurs types. Les pistes des cotes~108 et~136, retrouvées depuis dans la littérature, portent le losange gris. Celle de la cote~138 reste ouverte : l'auteur de l'édition l'a vérifiée sur la preuve en Lean, mais aucune correspondance n'a été trouvée dans la littérature ; ses groupes de degré~6 sont corrigés d'un facteur~$2$ dans quatre classes.

% Engendré par pistes.mjs : ne pas modifier à la main.
\def\nbpistesentieres{quarante-six}%
Cent soixante-quatre pistes de l'onglet Findings citées par les sections sont démontrées en Lean, entièrement ou en partie. Quarante-six pistes ouvertes le sont entièrement, dans les cotes 16, 19 (deux pistes), 29, 37, 39, 40, 42, 44, 67, 68, 70, 72, 73 (trois pistes), 76, 77 (deux pistes), 78, 79 (quatre pistes), 80 (deux pistes), 84, 86 (deux pistes), 104, 106, 107, 120 (deux pistes), 121, 126, 133, 145, 154 (trois pistes), 156-1, 156-3, 158, 161-1 et~161-2 ; quatre-vingt-huit en partie, dans les cotes 1, 2 (deux pistes), 5, 6 (deux pistes), 9, 10, 11 (deux pistes), 12, 14, 16 (trois pistes), 18, 21, 22 (deux pistes), 23, 27, 29, 32, 36, 43 (deux pistes), 46 (deux pistes), 49, 50, 53 (deux pistes), 55, 58, 59, 62, 64 (deux pistes), 69, 70, 72 (deux pistes), 74, 75, 76, 77 (deux pistes), 78, 79, 80, 82 (deux pistes), 83, 84, 85 (deux pistes), 90, 91 (deux pistes), 93 (deux pistes), 94 (deux pistes), 98, 100, 101 (deux pistes), 126, 127 (deux pistes), 128 (trois pistes), 136, 137 (deux pistes), 138, 147, 148, 150, 153, 156-2, 156-7, 158, 160, 161-2 et~161-3 (deux pistes). Parmi les pistes réglées depuis, quatorze sont démontrées entièrement (cotes 1, 16, 68, 77, 79, 84, 115, 155, 158, 161-2, IHÉS 2ILL5 et~IHÉS SGA\,6 2/3 (trois pistes)) et seize en partie (cotes 1, 10, 22, 70, 84, 108, 118, 123, 136, 140-1, 146, 154, 161-2, 161-3, IHÉS SGA\,4 1/4 et~IHÉS SGA\,6 1/5). Une piste démontrée en partie l'est dans un modèle, en coordonnées, dans un cas particulier, pour une moitié de l'énoncé ou sous une hypothèse ajoutée ; sa section dit laquelle. Démontrer une piste ne dit pas que l'énoncé manque à la littérature : sur ce point, la piste reste ouverte.

Les erreurs trouvées portent surtout sur les gloses modernes des lectures. La glose de la proposition~1 de la cote~158 était fausse, et la lecture de la cote~114 omettait une hypothèse de la page. Celle de la cote~156-7 énonce le calcul de la ficelle à deux brins pour deux ensembles totalement ordonnés quelconques, avec $A_z = \{z\}$ pour tout lieu : il faut que les deux lieux qui se croisent ne soient pas des anti-coins, et dans $\{0, 1, 2\}^2$ la loi distributive tient pour les supports de $(0, 2)$, $(2, 0)$ et $(1, 1)$ ; la page, dont les brins n'ont pas de plus petit élément, n'est pas touchée. Dans la cote~156-3, une note de la lecture sur la page~11 identifie l'intermédiarité large à la stricte augmentée des extrémités ; cela ne vaut que pour des extrémités comparables, et l'ordre produit sur $\mathbb N^2$ le dément. L'anneau universel $\Phi_0 = \mathbb Z[L_0, \Lambda_0]$ de la lecture de la cote~16 n'existe pas sur $\mathbb Z$ pour $n \geqslant 2$, car $\xi_0^n$ est divisible par $n!$ ; l'obstruction disparaît sur $\mathbb Q$. Pour la cote~63, la lecture conclut que les quatre composantes du lieu $j = 0$ ont la même tangente en $p = 2$ ; elles en ont quatre, deux à deux distinctes. Dans la cote~50, la formule des traces demande une forme d'intersection symétrique, que l'axiome~(e) ne pose pas, et la positivité de Rosati que la lecture tire du corollaire de la page~6 ne suit pas des axiomes. La lecture de la cote~44 tient l'intégralité des nombres de Cartan pour une conséquence des trois axiomes de la page~4. Un contre-exemple dans $\mathbb Z^2$, de groupe de Weyl $B_2$, le dément, alors que l'indivisibilité des racines la donne ; le système simple que la fiche invoquait ne l'est qu'à coefficients rationnels. La lecture de la cote~12 tenait que les bornes des termes $E_2$ de la page~115 laissent passer le niveau $n$ en $E_2^{n,0}$ ; la page écrit pour $E_2^{p0}$ la borne $\inf(p, 2n - 2 - p)$, qui donne $n - 2$, et c'est la forme générale $\inf(p, 2n - 2q - p)$, prise en $q = 0$, qui laisserait passer~$n$.

Sur la page elle-même, un contre-exemple réfute une affirmation dans vingt-deux cotes, plus une page de notes pour SGA~6 du fonds Grothendieck--Illusie (IHÉS SGA~6 2/5) ; ce sont les lignes \emph{faux sur la page} du tableau récapitulatif. Dans la cote~16, la réciproque (3)~$\Rightarrow$~(1) que la page~9 annonce ne vaut que pour les projecteurs de la graduation : dans $M_2(R)$, le sous-anneau des matrices triangulaires inférieures contient tous les projecteurs et aucun inverse de~$L$. Dans la cote~19, ce sont la nécessité dans le théorème~1.12\,b) et la réserve « ou $I$ fini » de la page~7 (un adjoint à gauche ne commute pas en général aux produits finis). Dans la cote~29, les six conditions des pages~212 et~214 ne déterminent pas la notion de morphisme de degré~$n$ : à partir d'un degré, \q{degré~$k$ pour un $1 \leq k \leq n$} les vérifie encore, et dans les ensembles finis l'identité d'un point a alors les degrés~$1$ et~$2$ ; le pas \q{par additivité} de la page~214 est une simplification que les axiomes ne donnent pas. Dans la cote~63, le scindage de l'espace tangent qu'affirme la page~99, sur lequel repose l'argument, n'est pas stable sous l'involution de Hesse. Dans la cote~72, l'irréductibilité sur l'hyperplan $C$, que le c) de la page~82 tire de la seule condition $\beta_i \neq 0$, demande aussi $\rho \neq 0$, comme le disait le d) barré de la page~80 : pour $\rho = 0$, la droite de $\tilde c$ est invariante. Dans la cote~78, le coefficient de Bézout $A_n = F_{n-2} - U F_{n-1}$ de la page~113 ne donne pas $A_n F_{n-1} + F_n F_{n+1} = 1$ pour $n = 4$ ; la lecture le corrige en $F_{n-2} - U F_n$. Le théorème des arrangements cruciaux de la page~24 de la cote~80 est faux déjà pour six droites : les côtés d'un triangle et une droite par chaque sommet. Dans la cote~81, la proposition de la page~39, selon laquelle les éléments au-dessus d'un élément d'un quartette ordonné forment une chaîne, est fausse : trois cordes autour d'un triangle donnent un quartette où $c_2'$ et $c_3'$, tous deux au-dessus de $c_1$, sont incomparables ; seuls les intervalles sont des chaînes. La parenthèse de la page~9 de la cote~90, qui lie les conditions du lemme~1 aux fibres des composantes, est fausse sans l'hypothèse de type fini : l'algèbre des polynômes de $K[T]$ à terme constant entier la met en défaut. Dans la cote~93, la normalisation $ad - bc = 1$ que la page~121 ajoute à l'homographie est fausse : dans $\mathbf F_5[T]/(T^5)$, $s = 2t$ est l'homographie $(2t + 0)/(0 \cdot t + 1)$, et aucune homographie de déterminant~$1$ ne la donne, $2$ n'étant pas un carré modulo~$5$ ; le déterminant n'est qu'une unité. Dans la cote~118, la stabilité par sommes que la page~35 dit \q{visible} est fausse pour la condition (iv), numéro que la révision du 28 novembre 2026 sur le fac-similé (passe automatique non vérifiée par un lecteur) donne pour douteux : la somme de deux points la met en défaut. Un exemple sur $[0, 1]$ confirme la correction que la lecture apporte à la proposition de la page~19 de la cote~150 : sans la condition $X_i \cap Y = f(\dot X_i)$, deux systèmes non isomorphes ont les mêmes données coupées. Dans la cote~158, le corollaire de la page~52 est faux pour une catégorie non connexe, et le paragraphe barré de la page~44, qui affirmait l'unicité de l'élément~$p$ de la proposition~1, l'est aussi. Le corollaire de la page~13 de la cote~160 demande les racines $(p-1)$-ièmes de $(-1)^n a_0$, et non de $a_0$. Dans la cote~161-6, la marge de la page~21 écrit $c^2 + c - 1 = 0$ pour la constante $c = \cos'(D_i, D_j)$ des six axes de l'icosaèdre, qui vaut $-6/5$ : $c^2 + c - 1 = -19/25$, et l'équation du nombre d'or est celle de $2\cos(2\pi/5)$. Dans la cote~156-3, la Proposition de la page~28 et ses deux corollaires sont faux pour la droite à origine dédoublée : deux tronçons disjoints et consécutifs peuvent n'avoir aucun interstice. Dans la cote~156-4, le corollaire~1 de la page~54 et les Propositions des pages~56 et~57 tombent dans le treillis à trois atomes, faute de distributivité ; la présomption de la page~68, que les parties saturées forment une algèbre de Boole, est démentie par un modèle à sept multistrates dont les parties saturées forment un hexagone. Dans la cote~156-5, la connexité des multiplicités que les pages~12 à~14 affirment, et qui rendrait vide l'axiome C\,4, est fausse dès que l'ensemble $L$ a deux points, pour des figures finies déjà : la multiplicité $\{L\}$ est seule dans sa composante. Le corollaire de la page~31 y est faux aussi, sur un ensemble à deux points : contenir $F \smallsetminus G$ n'équivaut pas à avoir les mêmes strates ouvertes hors de~$G$. Dans la cote~156-6, la liste d'axiomes de la page~33 oublie une clause de la page~31 : une famille de deux figures sur deux points la satisfait sans venir d'un atelier. Dans la cote~156-7, le théorème de la page~93, sous la forme que lui donne la page~96, ne vaut ni pour les bornes inférieures ni pour les différences : deux graphes, l'un à cinq sommets et l'autre à quatre, le montrent. Dans la cote~156-8, la réciproque de la proposition~2 qu'écrit la marge de la page~9 et le corollaire~3 avec l'incidence intérieure tombent dans un modèle de deux segments du plan, et le calcul de la page~102 se trompe sur le support intérieur d'un point, $\{P_a\}$ et non $\{P_a, P_b\}$, alors qu'il est juste pour un intervalle ; la condition (iii) de la page~92 n'équivaut pas aux deux premières. Dans la cote~156-9, la bijection que la page~71 annonce entre applications $E \to \Sigma_{E'}$ et applications $\Sigma_E \to \Sigma_{E'}$ n'est qu'une injection. Dans la page de notes IHÉS SGA~6 2/5, l'énoncé tel qu'il est lu tombe pour la restriction des scalaires de $\mathbb F_p$ à $\mathbf Z$, pleine, fidèle et exacte, qui n'est pas surjective sur $\mathrm{Ext}^1$. D'autres erreurs de la page sont de moindre portée. Dans la cote~16, le calcul confirme une erreur de la page~13 que la lecture relevait déjà, et dans la cote~78 la correction que la lecture apporte à la conclusion du critère de fermeture : $F_n(\alpha) = 0$ là où la page~112 écrit $= 1$. La page~3 de la cote~161-1 répète mot pour mot une de ses conditions. Dans la cote~161-6, le calcul confirme deux corrections de la lecture : la condition d'existence de la page~4 est stricte, $\theta > \pi/3$, et le graphe des arêtes a un automorphisme, l'antipodie, qui n'est pas une rotation, contrairement à ce qu'écrivent les pages~8 et~9. Dans la cote~104, la bonne fondation est une hypothèse supplémentaire, et $\mathbb Z$ vu comme catégorie montre qu'elle est nécessaire. Dans la cote~12, la ligne de résumé de la page~115, \q{niveau $\leq \mathrm{Inf}(i, 2n - 2 - i)$}, ne suit pas des bornes que la page donne aux termes $E_2$ ($E_2^{1,1}$ pour $n = 2$), alors que l'encadré de la page~119 en suit. Dans la cote~27, l'équivalence (3)~$\Leftrightarrow$~(9) et l'implication (1)~$+$~(3)~$\Rightarrow$~(10) de la page~29 ne suivent pas des identités de la page~28, qui donnent (1)~$+$~(4)~$\Rightarrow$~(9) et (10)~$\Leftrightarrow$~(4) : le (3) est sans doute un (4), faute de la page ou de la transcription, et le fac-similé doit le dire. Deux affirmations encore, dans les cotes~94 et~151, sont fausses sous une lecture et peut-être vraies sous une autre : la réciproque de la remarque~5~bis de la cote~94 tombe sous la seule finitude locale et tient sous la finitude globale, et le recollement en profondeur deux de la cote~151 échoue dans les espaces topologiques comme en homotopie, la lecture en termes de topos restant ouverte. Le fac-similé doit trancher.

Les \nbpistesentieres{} pistes ouvertes entièrement démontrées tiennent telles qu'elles sont écrites, souvent sous des hypothèses plus faibles, et les démonstrations partielles apportent aussi des précisions. La cote~67 vaut pour un anneau non commutatif, et la cote~133 n'utilise pour la page~46 que $N' \subset \mathrm{Cent}(G)$. Dans la cote~106, quand tout objet est cofibrant, le foncteur $q'$ est un isomorphisme sans condition ; le critère $(\star\star)$ est alors toujours vérifié, et les deux membres de l'équivalence sont vrais. Dans la cote~84, la réciproque du corollaire de la page~86 demande le changement de base que la page écrit : sur $\mathbb Z[X]$, avec $b_1 = X$ et $b_2 = 0$, l'application est un isomorphisme alors que l'idéal $(2, X)$ est propre. L'hypothèse \q{$2$ régulier} de la page~48 est nécessaire : sur $\mathbf F_2$, $\mathbf F_2 \times \mathbf F_2$ et $\mathbf F_4$ ont le même discriminant et le même $T_0$. L'unicité de la symétrie canonique de la cote~77 (p.~123) demande une base connexe : sur un produit $R_1 \times R_2$, une isométrie peut être $\sigma$ sur un facteur et l'identité sur l'autre. La phrase de la page~97 de la cote~74 est fausse sans la condition marginale (Ka) : un carré latin d'ordre~$2$ à revêtements triviaux satisfait les autres conditions et viole l'axiome~1. Dans la cote~79, l'énoncé sur l'étoile d'un sommet vaut sur tout anneau commutatif, sans l'hypothèse semi-locale, et la commutativité du groupe d'homothéties découle des autres conditions. Dans la cote~93, la translation par $t^2$ en caractéristique~$2$, par $t^3$ en caractéristique~$3$, change $G_0$ : le niveau $p^2$ est nécessaire, et la valeur test de la page~72 est $1/(4t^2)$, non $1/(2t)$. Sa rigidité, pour $\alpha = 0$, ne demande ni $\mathrm{Pic}(A) = 0$ ni $A$ local, et l'homographie a pour déterminant une unité : la normalisation $ad - bc = 1$ ajoutée à la page~121 est fausse ($s = 2t$ sur $\mathbf F_5$). La bijectivité des applications de Stokes de la cote~68 doit être posée en axiome, et l'axiome du demi-espace opposé ne sert qu'à l'existence. Dans la cote~70, les incidences de l'icosaèdre valent aussi en caractéristiques $2$ et $5$, et la translation de la page~91 en caractéristique~$2$ est $(\alpha', \alpha, \alpha)$, non $(\alpha', 1, 1)$. La page~23 de la cote~86 écrit $\{u, v\}$ là où le trièdre demande $\{u, v_1\}$, et l'étiquette « $\sigma_0\sigma_1$ » de la page~32 porte la valeur de $\sigma_0\sigma_2$. Dans la cote~78, le critère $u_\alpha^n = 1 \iff F_n(\alpha) = 0$ vaut sur tout anneau commutatif et pour tout $n \in \mathbb Z$, et l'existence des deux $2p$-gones en bande, seule démontrée de la seconde piste, vaut en toute caractéristique, $p = 2$ et $p = 0$ compris. Les deux torseurs réguliers de la cote~40 sont des anneaux de valuation discrète sur tout anneau de valuation discrète, sans complétude ni caractéristique, et l'anneau $A[T]/(T^n - X^2)$ n'en est un pour aucun $n \geq 2$. Dans la cote~46, l'injectivité de la forme de Sylow vaut pour une algèbre non commutative quand l'hypothèse de relèvement de la marge vaut pour l'action tordue par le second cocycle ; la page, qui ramène l'injectivité au noyau par torsion, ne le vérifie pas, et l'hypothèse non tordue suffit quand l'algèbre est commutative. La forme en degré~$i$ du lemme binomial de la cote~136 vaut sans l'hypothèse $i \leq N$, et sa démonstration se passe de localisation. La Proposition de la page~80 de la cote~19 se prolonge en une chaîne d'adjoints infinie dans les deux sens entre topos de préfaisceaux, dont aucun n'est fidèle : c'est la réponse à la Question de la page, contre une note de la lecture. Dans la cote~73, la dichotomie de la page~28 ne demande qu'un corps de plus de $n$ éléments, non un corps infini, et le cas hyperspécial demande l'hypothèse de non-alignement que la lecture ajoute. Dans la cote~76, le lemme de surjectivité des drapeaux de type~$H$ vaut sous les deux hypothèses de la note marginale de la page~28, pour tout $G$-ensemble et sans que les $\sigma_i$ soient des involutions.

Les énoncés restants demandent pour la plupart des théories classiques absentes de la bibliothèque : surfaces, dualité de Serre, complétion formelle, groupe fondamental d'une catégorie, lissité formelle, catégories $\mathrm{Ind}_\pi$, équivalences faibles des petites catégories, géométrie des sections hyperplanes. Les pistes des parties vides demandent surtout les schémas abéliens et les variétés abéliennes, la cohomologie étale et cristalline, la descente, les champs et les topos ; cinq d'entre elles sont accessibles en tout ou en partie avec la bibliothèque actuelle.

\gdef\partiecourante{}
% Engendré par nonverifies.mjs — ne pas éditer à la main.
\section*{Énoncés non vérifiés en Lean}\addcontentsline{toc}{section}{Énoncés non vérifiés en Lean}

Les 125 énoncés marqués \textcolor{piste}{\ensuremath{\lozenge}} dans la marge, dans l'ordre du texte : la cote, l'énoncé tel que le titre le donne, la vérification autre que Lean, la page. La vérification est \emph{publié} quand la recherche bibliographique a trouvé l'énoncé imprimé, \emph{réfuté} quand un contre-exemple le contredit, \emph{problème ouvert} quand il est posé dans l'article des problèmes ouverts, \emph{calcul} quand un programme du dossier \texttt{computations/} le teste sur de petits cas, avec son verdict (accord, désaccord, ou non testable par calcul) ; un tiret signale qu'aucune vérification n'est prévue.

{\small
\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{0.52\linewidth}>{\raggedright\arraybackslash}p{0.2\linewidth}r@{}}
\toprule
Cote & Énoncé & Vérification & Page\\
\midrule
\endhead
16 & page 49, variantes en dimension critique & problème ouvert & \pageref{nv:1}\\
36 & D'après les pages 9 à 16, forme corrigée par l'édition, théorème de Griffiths par voie $\ell$-adique & publié & \pageref{nv:2}\\
36 & pages 60 à 70, défaut des cycles invariants en $H^1$ & --- & \pageref{nv:3}\\
36 & pages 73 à 76, orthogonalité sur une base adique régulière & --- & \pageref{nv:4}\\
12 & pages 115 à 119, poids et niveau d'une immersion & problème ouvert & \pageref{nv:5}\\
13 & pages 33 et 34, invariants d'un double réseau & --- & \pageref{nv:6}\\
60 & pages 38 à 58, moyenne sur l'inertie et dualité & --- & \pageref{nv:7}\\
31 & pages 64 à 70, majoration de la dimension cohomologique ; voir M.~Artin, SGA~4, exposé~X, théorème~4.1 (1973) & publié & \pageref{nv:8}\\
31 & page 22, minoration de la dimension cohomologique & problème ouvert & \pageref{nv:9}\\
129 & page 95, annulation de $\mathrm{Ext}^2$ & problème ouvert & \pageref{nv:10}\\
161-2 & pages 39, 41 et 42, deux topos classifiants non cohérents & problème ouvert & \pageref{nv:11}\\
161-2 & D'après les pages 47 à 49, anneaux de caractéristique définie & réfuté & \pageref{nv:12}\\
161-2 & D'après les pages 92 à 95, le corps universel, forme complétée par l'édition & publié & \pageref{nv:13}\\
1 & Pages 71 et 72, opérateurs compacts & calcul, non testable & \pageref{nv:14}\\
43 & pages 165 à 169, $\mathrm{Ext}^1(\mathbf G_a, \mathbf Z/p\mathbf Z)$ et perfection & --- & \pageref{nv:15}\\
43 & D'après les pages 70 à 74, forme corrigée par l'édition, concentration de la cohomologie locale & --- & \pageref{nv:16}\\
101 & pages 10, 14 et 15, dualité locale en dimension deux & --- & \pageref{nv:17}\\
125 & pages 2, 4 et 7, dimension cohomologique du complémentaire & publié & \pageref{nv:18}\\
32 & pages 10 et 11, noyau de l'image réciproque et indice & --- & \pageref{nv:19}\\
58 & pages 40 à 43, permanence de la condition de Lefschetz & --- & \pageref{nv:20}\\
58 & pages 45 à 51, comparaison des Hom hors de $Y$ & publié & \pageref{nv:21}\\
128 & pages 8 et 9, corollaires 2 et 3 & --- & \pageref{nv:22}\\
128 & pages 19 à 29, descente infinitésimale & --- & \pageref{nv:23}\\
126 & D'après les pages 4 à 7, forme complétée par l'édition, quotient d'une déformation nilpotente & --- & \pageref{nv:24}\\
126 & pages 26 à 29, descente générique & --- & \pageref{nv:25}\\
161-3 & pages 3 à 8, 2-produit de topos & publié & \pageref{nv:26}\\
161-3 & pages 11 et 12, topos d'un produit infini & --- & \pageref{nv:27}\\
23 & pages 86 à 88, finitude de la normalisation & --- & \pageref{nv:28}\\
37 & page 22, quand $\mathrm{Ind}(C)$ est un topos & réfuté & \pageref{nv:29}\\
116 & pages 6 et 7, recollement de topos de préfaisceaux & publié & \pageref{nv:30}\\
100 & pages 2, 3 et 20, pleine fidélité et composantes connexes & --- & \pageref{nv:31}\\
100 & pages 22 à 24, descente des morphismes le long d'un épimorphisme propre & --- & \pageref{nv:32}\\
100 & pages 30 à 38, algébrisation par les courbes & --- & \pageref{nv:33}\\
100 & pages 47 à 52, prolongement vers un modèle de Néron & publié & \pageref{nv:34}\\
49 & D'après la page 3, forme reconstituée par l'édition, critère de platitude & --- & \pageref{nv:35}\\
14 & pages 93 et 94, amplitude par la caractéristique d'Euler & publié & \pageref{nv:36}\\
59 & D'après les pages 1 à 22, forme corrigée par l'édition, section canonique par le déterminant & --- & \pageref{nv:37}\\
130 & pages 39 à 48, faisceau des quasi-fonctions & --- & \pageref{nv:38}\\
9 & pages 22 à 28, déterminants des parties étales & --- & \pageref{nv:39}\\
9 & pages 24 et 26, déterminant et racine du degré & --- & \pageref{nv:40}\\
14 & pages 23 à 29 et 33, équivalence d'Albanese & --- & \pageref{nv:41}\\
47 & pages 9 et 10, Riemann--Roch et transformation de Fourier sur une base & publié & \pageref{nv:42}\\
51 & pages 16, 17 et 20, bonne réduction de l'Albanese & publié & \pageref{nv:43}\\
57 & pages 98 et 99, section hyperplane générique & --- & \pageref{nv:44}\\
57 & pages 226 à 228 et 247 à 271, Picard analytique et complété & --- & \pageref{nv:45}\\
59 & pages 11 à 13, torseur de Picard en dimension 2 & problème ouvert & \pageref{nv:46}\\
57 & pages 42 à 49, rigidité des sous-groupes & --- & \pageref{nv:47}\\
130 & pages 3 à 5, symbole local de Néron & publié & \pageref{nv:48}\\
133 & pages 42 et 43, quotient affine non constructible & --- & \pageref{nv:49}\\
162-5 & Quillen, d'après les pages 43 à 45, universalité des correspondances de bordisme & --- & \pageref{nv:50}\\
162-5 & pages 27 à 30, de Rham et Hochschild pour une catégorie formelle & --- & \pageref{nv:51}\\
162-5 & Quillen, d'après les pages 21 à 26, catégories formelles à conormal plat & --- & \pageref{nv:52}\\
41 & D'après les pages 3 et 8 à 10, composantes irréductibles des fibres, forme reconstituée par l'édition & --- & \pageref{nv:53}\\
102 & page 12, critère d'immersion ouverte & --- & \pageref{nv:54}\\
127 & pages 2 à 4, 15 et 19, critère valuatif de platitude d'une adhérence & --- & \pageref{nv:55}\\
127 & pages 7, 9, 10 et 12, ouverture de Hironaka sur une base réduite & --- & \pageref{nv:56}\\
127 & pages 2 et 3, descente non plate sur une base artinienne & --- & \pageref{nv:57}\\
131 & pages 1 à 5, 13 et 15, représentabilité par un schéma localement quasi-fini & --- & \pageref{nv:58}\\
94 & pages 8, 9 et 19, Tor génériques et suites régulières : l'ouvert dense & --- & \pageref{nv:59}\\
94 & pages 15 et 16, critère de représentabilité sur $\mathrm{Mod}(A)$ & --- & \pageref{nv:60}\\
2 & page 13, une classe non nulle de classe de Chern totale~$1$ & calcul, désaccord & \pageref{nv:61}\\
153 & Pages 3 et 9, co-opérations de $\mathrm{Int}$ relatif, forme corrigée par l'édition & calcul, accord & \pageref{nv:62}\\
5 & page 7, les quotients $W^{(\nu,r)}$ & calcul, accord & \pageref{nv:63}\\
5 & pages 49 et 50, dualité étale pour les sites annelés & publié & \pageref{nv:64}\\
4 & pages 1 et 4 à 7, valeurs propres unités de la cohomologie évanescente & --- & \pageref{nv:65}\\
6 & pages 52 à 56, modules des variétés abéliennes ordinaires & --- & \pageref{nv:66}\\
6 & pages 49 et 50, un groupe formel hors des variétés abéliennes & --- & \pageref{nv:67}\\
6 & pages 47 et 48, même groupe formel, non isogènes & --- & \pageref{nv:68}\\
137 & pages 39 à 44 et 48 à 56, propriété universelle des complexes libres & --- & \pageref{nv:69}\\
137 & pages 74 à 83, catégories polynomiales & --- & \pageref{nv:70}\\
90 & D'après les pages 13 à 23, sous-modules équivariants sur une base quelconque, forme précisée par la lecture & --- & \pageref{nv:71}\\
46 & pages 84 à 89, Hilbert~90 semi-local et inertie & --- & \pageref{nv:72}\\
64 & pages 44 à 52, configurations octaédrales sur une base & --- & \pageref{nv:73}\\
64 & pages 74 à 79 et 84 à 91, épinglages de Legendre & --- & \pageref{nv:74}\\
80 & D'après les pages 24 et 26, cas latticiel, condition b) lue par l'édition & réfuté & \pageref{nv:75}\\
80 & pages 39 à 54, squelette d'un arrangement sans bigones & problème ouvert & \pageref{nv:76}\\
82 & page 78, (61) & calcul, accord & \pageref{nv:77}\\
84 & Pages 45 et 48, \emph{la forme globale} & publié & \pageref{nv:78}\\
84 & Pages 65 à 79, \emph{le produit intrinsèque} & --- & \pageref{nv:79}\\
10 & pages 11 à 16, polarisations hodgiennes & --- & \pageref{nv:80}\\
10 & pages 62 à 65, caractère numérique et tore de rang un & --- & \pageref{nv:81}\\
123 & pages 10 à 12, groupe de Picard de l'espace de Grothendieck--Springer & --- & \pageref{nv:82}\\
123 & pages 21, 28, 30 et 34, rigidifications de Kostant & problème ouvert & \pageref{nv:83}\\
123 & pages 10 à 13, pas de résolution de Steinberg sans changement de base & --- & \pageref{nv:84}\\
15 & pages 71 à 77, catégorie de Picard de Brandt & --- & \pageref{nv:85}\\
15 & pages 116 à 118, foncteurs fibres réels & --- & \pageref{nv:86}\\
27 & pages 27 à 36, semi-continuité des rangs & --- & \pageref{nv:87}\\
45 & pages 10 à 14, liens sur un corps de Tsen & --- & \pageref{nv:88}\\
45 & D'après les pages 3 à 10, forme corrigée par l'édition, surjectivité en $H^1$ en dimension un & --- & \pageref{nv:89}\\
55 & page 13, principe d'identité et lemme~B & --- & \pageref{nv:90}\\
93 & pages 193 et 194, la remarque & --- & \pageref{nv:91}\\
148 & pages 30 à 32 et 35, carte des structures spéciales de $M_{0,5}$ & --- & \pageref{nv:92}\\
62 & D'après les pages 41 à 53, trois descriptions des triplets & calcul, accord & \pageref{nv:93}\\
103 & pages 14 et 15, Gr-champs épinglés et cohomologie relative & --- & \pageref{nv:94}\\
134-1 & pages 3 à 5, suite exacte des champs de Picard épinglés & --- & \pageref{nv:95}\\
134-1 & page 5, réalisation de l'invariant de symétrie & problème ouvert & \pageref{nv:96}\\
154 & pages 55 à 63, 85 et 86, monodromie diédrale & calcul, accord & \pageref{nv:97}\\
85 & D'après les pages 4 à 7, modules des représentations de $G_2$, reformulation de l'édition & calcul, accord & \pageref{nv:98}\\
85 & pages 10 et 40, sous-groupes icosaédraux & calcul, accord & \pageref{nv:99}\\
132 & pages 1 à 3, groupoïde fondamental d'un produit fibré & publié & \pageref{nv:100}\\
132 & pages 16 à 20, extensions d'un groupe non connexe & --- & \pageref{nv:101}\\
132 & D'après les pages 5 à 8, forme complétée par l'édition, Gr-catégorie périphérique d'une surface & --- & \pageref{nv:102}\\
147 & pages 148 à 151, voisinage épointé et codimension deux & problème ouvert & \pageref{nv:103}\\
147 & D'après les pages 62 à 64, forme complétée par l'édition, classe stratifiée de $M_{1,1}$ sur $\mathbf Z$ & calcul, accord & \pageref{nv:104}\\
77 & pages 132 à 143 et 155 à 157, revêtement d'Arf par factorisation de Stein & --- & \pageref{nv:105}\\
29 & page 120, inertie modérée et matrice des multiplicités & --- & \pageref{nv:106}\\
29 & pages 190 à 193, axiome R2 des domaines de ramification & --- & \pageref{nv:107}\\
29 & page 197, proposition~6, homomorphismes de domaines de ramification, énoncée sans démonstration & problème ouvert & \pageref{nv:108}\\
29 & pages 87 à 97, $\pi_1$ modéré et auto-intersection & publié & \pageref{nv:109}\\
29 & pages 170 et 171, torseurs sous un groupe discret infini & --- & \pageref{nv:110}\\
34 & pages 167 et 175 à 180, monodromie modérée à plusieurs paramètres & --- & \pageref{nv:111}\\
149 & pages 36 à 39, le lemme du Complément & publié & \pageref{nv:112}\\
34 & pages 153 à 155, 1-asphéricité locale & --- & \pageref{nv:113}\\
105 & pages 42 à 45, excision pour deux cribles ouverts & --- & \pageref{nv:114}\\
108 & page 2, $\Delta^\circ$ et les catégories test & publié & \pageref{nv:115}\\
118 & D'après les pages 18 à 20, forme complétée par l'édition, sommes amalgamées le long d'opfibrations & --- & \pageref{nv:116}\\
136 & pages 161 à 179 et 189 à 199, schéma en groupes des automorphismes & --- & \pageref{nv:117}\\
136 & pages 5 à 10 et 226 à 232, ombres de la cohomologie entière & publié & \pageref{nv:118}\\
151 & pages 10 à 14 et 17, hyperrecouvrements indexés par une catégorie quelconque & publié & \pageref{nv:119}\\
151 & pages 38 à 42, $\Pi_1$ trop grossier pour la sphère & calcul, accord & \pageref{nv:120}\\
150 & pages 1 et 45 à 47, lissité des fibrations de drapeaux & --- & \pageref{nv:121}\\
150 & pages 47 à 66 et 70, le déploiement comme espace ordonné & --- & \pageref{nv:122}\\
119 & pages 144 et 145, quotients des feuilletages & problème ouvert & \pageref{nv:123}\\
140-1 & pages 22, 24 et 29, Picard du champ {$[U_{0,3}/\mathfrak S_3]$} & calcul, accord & \pageref{nv:124}\\
138 & pages 122 à 124 et 127, opérations sur les cartes & calcul, non testable & \pageref{nv:125}\\
\bottomrule
\end{longtable}}

\section*{Déclaration sur l'usage de l'intelligence artificielle}\addcontentsline{toc}{section}{Déclaration sur l'usage de l'intelligence artificielle}

Les énoncés démontrés ici sont tirés des lectures modernisées du fonds. Celles-ci dérivent de transcriptions produites par des modèles de langage (Claude Opus~5, Opus~5.5, Fable~5 et Fable~5.1, d'Anthropic) sous des règles éditoriales écrites par l'auteur ; ces transcriptions n'ont pas été relues en entier par une personne. Les preuves formelles ont été écrites en Lean~4 par Claude Opus~5.5, sous la direction de l'auteur, et Lean en vérifie mécaniquement la correction contre les bibliothèques mathlib et Stacks d'AxiomMath. Le même modèle en a tiré les démonstrations rédigées de cette annexe. L'auteur a relu le choix des énoncés, les corrections apportées aux lectures et le texte, et en assume l'entière responsabilité. Lean garantit qu'un énoncé tient sous les hypothèses écrites. Il ne garantit ni que l'énoncé rend fidèlement le feuillet, ni qu'il est nouveau.

\section*{Remerciements}\addcontentsline{toc}{section}{Remerciements}

L'auteur remercie tout particulièrement M.~Planat, qui a lu plusieurs parties de cette annexe, ainsi que D.~M.~Roberts, C.~et C.~Vuong, C.~Birkbeck, D.-C.~Cisinski, D.~Edidin et F.~Charles pour leurs remarques. Il remercie aussi F.~Alderliefste pour de nombreux échanges techniques en ligne, qui ont contribué à améliorer la qualité et la précision des contenus, et V.~Ilin pour les ressources mises à disposition dans \href{https://github.com/LeanPool/lean-pool}{Lean Pool}.

\clearpage
\part*{Open questions from Grothendieck's Montpellier notes}
\addcontentsline{toc}{part}{Open questions from Grothendieck's Montpellier notes}
\begingroup\begin{otherlanguage}{english}
\setlist{nosep,leftmargin=*}\setlength{\parskip}{0.35em}
\setcounter{section}{0}\renewcommand{\thesection}{Q\arabic{section}}\renewcommand{\theHsection}{Q\arabic{section}}
\renewcommand{\refname}{References to the second part}\makeatletter\def\p@enumiv{Q}\renewcommand\@biblabel[1]{[Q#1]}\patchcmd{\@bibitem}{\the\value}{Q\the\value}{}{}\makeatother

\begin{abstract}
The University of Montpellier has put online 178 folders of Alexandre Grothendieck's mathematical working notes. Since August 2026 an edition has transcribed 165 of them with a language model, restated each in current notation, searched the literature for the statements they contain, and formalised what it could in Lean~4 against Mathlib. Most of the statements that look new sit in theories Mathlib does not have yet: étale cohomology, topoi, stacks, abelian schemes, motives. This note collects thirteen of them for mathematicians, and adds one statement of the notes that the literature has largely settled. Each comes with its folder and page, the context, what the literature search found, the argument the page gives or sketches, the steps the edition added, and what would settle it. A last section takes seven conjectures that are in print under his name, from the standard conjectures to the $p$-curvature conjecture, and drafts from the pages the route he meant to take to each and where it stops. None of the statements has been checked by a specialist, and several may already be in print; a reference is as welcome as a proof or a counterexample.
\end{abstract}

\section{Why this note}

Grothendieck gave his mathematical papers to Jean Malgoire in 1990 and 1995. They were deposited at the University of Montpellier in 2010 and given to it in 2012, and the university placed 178 folders, 16,074 pages by its inventory's count, in open access as facsimiles. They are working notes: drafts in ink and pencil, restarted, struck, annotated, almost never dated. Twenty folders have been edited by hand. The rest had not been transcribed.

Since August 2026 an edition has read the remaining folders with a language model as first transcriber, and written for each folder a \emph{modernised reading}, a restatement in current notation made from the transcription and never from the hand. A register of \emph{findings} lists the statements of the folders that may not stand in the literature, each written as a claim about the literature with what was searched and what would settle it; at the time of writing it holds 456 rows, of which 83 turned out to be in print. Statements were then formalised in Lean~4 against a pinned revision of Mathlib, about two thousand theorems in all. A companion paper describes the formalisation~\cite{pb-huacicm}.

Lean settles a statement only when the objects it speaks of exist in the library. In October 2026, 203 open findings with no proof were sorted by what Mathlib can reach: 16 were reachable as it stands, 39 in part and 147 not at all, and one was set aside as ill-posed; the 147 are out of reach because they live in étale or crystalline cohomology, topoi, stacks, derivators, motives or Hodge theory~\cite{pb-huacicm}. Most of Grothendieck's own work was in those theories. This note hands the most promising of them to people who can prove them with pen and paper, or say where they are already proved.

\subsection*{How to read the entries}

Each problem gives its \emph{source}: the folder (a link to Montpellier's facsimile), the pages in the archive's pagination, and the inventory's dating, whose brackets mark an inferred date. \q{The page} means what Grothendieck wrote, as transcribed; short quotations are his. \q{The reading} means the edition's modernised reading, made by a language model. \q{We} marks a step of the edition: an argument, a correction or a search made for this note or for the register, with a language model, and not checked by a specialist unless the entry says so. The entries make no claim of priority. A statement on an undated leaf says when he wrote it down and nothing about whether others had.

The transcriptions themselves are not public: the rights belong to Grothendieck's heirs, and the reading views stay off the site until they authorise them. The facsimiles are public, at Montpellier, and each entry cites the page to look at. Montpellier's servers were down at the end of October 2026; the links follow the archive's own scheme and should work again.

\section{Étale cohomology and Hodge theory}

\begin{problem}[A global bound with a shift of 3]\label{p:cd}
For a field $k$ of characteristic $p$ put $p^{\nu(k)} = [k : k^{p}]$, and for a scheme $Z$ of characteristic $p$ let $\nu(Z)$ be the supremum of $\nu(k(z))$ over its maximal points. Let $X$ be an affine scheme on which $p$ is not invertible, so that $V(p) \subset X$ has characteristic $p$. Is it true that
\[
\cd_p(X) \;\le\; \sup\Bigl(\sup_{x \in X} \cd_p k(x),\ \nu(V(p)) + 3\Bigr)\,?
\]
\end{problem}

\src{\fac{31}, p.~84, \emph{SGA A [SGA 4] (résidus de rédaction)}, inventory dating [1963--1973]. The page is headed \q{Conjectures sur la cohomologie des schémas affines}; this is its conjecture~2°). The page writes $\ell$ for the prime; we write $p$, since it is the characteristic of $V(p)$ and not a prime invertible on $X$.}

\ctx M.~Artin wrote in SGA~4 X~3.0 that in unequal characteristic one must \q{certainement tenir compte} of the rank of $\Omega^1_k$, without a bound \cite{pb-sga4}. The same page states a local form, 4°): for $U$ open in the spectrum of a henselian local domain $A$ of residue characteristic $p$ with fraction field of characteristic~$0$, $\cd_p(U) \le \dim A + \nu(k) + \cd_p(k)$. The words around \q{ouvert} in 4°) are hard to read, so whether $U$ is meant to be affine, and whether it may meet $V(p)$, is not known.

\known The local form holds, in a sharper form, for $U$ a non-empty affine open of $\Spec A[1/p]$ with $A$ an excellent henselian local domain and $\operatorname{char} K = 0$: Gabber and Orgogozo prove $\cd_p(U) = \dim A + \dim_p(k)$ \cite[Th.~6.1]{pb-gabberorgogozo}, and Kato's $p$-dimension satisfies $\dim_p(k) \le \nu(k) + \cd_p(k)$, which is immediate from their Définition~1.1. Mathew proves that the residue fields of $\Spec R[1/p]$ have $\cd_p \le d+1$ when $R$ is an excellent normal domain, henselian along an ideal $I \ni p$, with $\dim R_{\mathfrak p} + \log_p [\kappa(\mathfrak p) : \kappa(\mathfrak p)^p] \le d$ for $\mathfrak p \supseteq I$; the same bound for the affine opens $\Spec R[1/f]$ of $\Spec R[1/p]$ is established in the course of the proof \cite[Prop.~4.5]{pb-mathew}. Globally, SGA~4 gives $\cd_p X \le 2\dim X + 1$ for $X$ of finite type over $\mathbb Z$ \cite[X~6.2]{pb-sga4}, and Clausen and Mathew give $\cd_p(X) \le \dim X + \sup_x \cd_p k(x)$ for $X$ qcqs of finite Krull dimension \cite[Cor.~3.29]{pb-clausenmathew}; for $\Spec \mathbb Z_p[x_1,\dots,x_n]$, which is not of finite type over $\mathbb Z$, the latter gives $2n+3$ where the page's bound gives $n+3$. Gabber and Zavyalov settle the analogous expectation for affinoids \cite[Th.~1.7]{pb-gabberzavyalov}; the Travaux de Gabber treat $\ell$ invertible only.

\ideas The constant cannot be lowered to~$2$ (our observation): for $X = \Spec \mathbb Z$ and $p$ odd, $\nu(V(p)) = 0$ and $\sup_x \cd_p k(x) = \cd_p \mathbb Q = 2$, while $\cd_p(\Spec \mathbb Z) = 3$ \cite[X~6.1]{pb-sga4}; by Artin--Verdier duality $H^3(\Spec \mathbb Z, j_!\mu_p) \cong \mathbb Z/p$ \cite[II.3.2, 3.3]{pb-milneadt}. A natural route, which is the one of Mathew's proof, is the excision sequence for $V(p) \subset X$ and its complement $X[1/p]$: for $X$ noetherian, $V(p)$ is affine of characteristic~$p$, so of $p$-cohomological dimension at most~$1$ \cite[X~5.1]{pb-sga4} (for $X$ not noetherian a limit argument is needed); local cohomology along $V(p)$ can be moved to the henselisation along $V(p)$ by Gabber's affine analogue of proper base change, where Gabber--Orgogozo and Mathew apply. The difficulty is to absorb the dimension terms of those local bounds into $\sup_x \cd_p k(x)$, which the page's bound allows, and to see where the shift~$3$ comes from: the page does not explain it.

\leanst Stated in Lean as \texttt{CdShiftThree} (\leanop{EtaleCohomology}), with the étale cohomology of AxiomMath's Lean formalisation of the Stacks Project \cite{pb-axiomstacks}; not proved. The statement is the page's; $\cd_p k(x)$ is written as the étale $\cd_p$ of $\Spec k(x)$, its identification with Galois cohomology not being formalised.

\settle A printed bound of this shape for an arbitrary affine scheme of mixed characteristic, or a counterexample to the~$3$.

\begin{problem}[Lower bound for a local domain: the exceptions]\label{p:lower}
Let $A$ be a noetherian local domain with fraction field $K$ and residue field $k$, and $r$ a prime. The page states that
\[
\cd_r(K) \;\ge\; \cd_r(k) + \dim A
\]
with exactly two possible exceptions: (a)~$r$ is the characteristic of $K$; (b)~$r = 2$ and some point $x$ of $\Spec A$ has an orderable residue field $k(x)$ with $\cd_2 k(x)(\sqrt{-1})$ finite. It adds that exception~(b) disappears when $A$ is regular, and reduces to \q{$k$ itself real} when $A$ is catenary and universally japanese. Are these refinements true?
\end{problem}

\src{\fac{31}, p.~22, inventory dating [1963--1973]. The margin gives the example that keeps exception~(b) alive: the local ring at the origin of $\mathbb R[X,Y]/(X^2+Y^2)$, a real domain whose only real point is the origin (Artin's example after SGA~4 X~2.3). The margin also asks: \q{cette restriction est-elle essentielle ???}}

\known The inequality is SGA~4 X~2.4 when $r$ is invertible in $A$, with the cruder exception \q{some residue field orderable} \cite{pb-sga4}. When $r$ is the residue characteristic and $\operatorname{char} K = 0$, it follows for $A$ excellent henselian from Gabber--Orgogozo~\S3 \cite{pb-gabberorgogozo}. We found nothing on the finer exception~(b), on the regular case, on the catenary refinement, or on $r$ the residue characteristic for $A$ neither excellent nor henselian. Serre's \emph{Cohomologie galoisienne} II~\S4 and Scheiderer's \emph{Real and Étale Cohomology} \cite{pb-scheiderer}, where cohomological dimension in the presence of orderings is treated, remain to be read. An unpublished machine note by F.~Alderliefste on this problem (AI-produced, checked by no person) proves the inequality for every noetherian local domain except when $r = \operatorname{char} K$, or $r = 2$ with $k$ orderable and $\cd_2 k(\sqrt{-1}) < \infty$; it also proves both refinements, without the catenary and japanese hypotheses. We checked its reduction through the henselisation, the lift of $-1$ and the regular case. We did not check the mixed-characteristic step, which rests on Bloch--Kato~\S5.

\ideas Artin's proof of X~2.4 goes by induction on $\dim A$, down to a henselian local ring of dimension one through a height-one prime, where X~2.3 and 2.2 apply \cite{pb-sga4}. The finer exception~(b) says that what matters is the virtual cohomological dimension of the real residue fields, which suggests running the same induction with $\cd_2$ replaced by $\cd_2$ of $k(x)(\sqrt{-1})$ at the real points. The page's exception list covers $r$ equal to the residue characteristic in mixed characteristic, which SGA~4 X~2.4 does not.

\leanst The inequality with its two exceptions is stated in Lean as \texttt{LowerBoundExceptions}, and the two refinements as \texttt{LowerBoundRegular} and \texttt{LowerBoundCatenaryJapanese} (\leanop{EtaleCohomology}), on the étale side of the Stacks formalisation \cite{pb-axiomstacks}; not proved. The catenary refinement reads \q{$k$ itself real} as replacing all of (b) by \q{$r = 2$ and $k$ orderable}, dropping the finiteness of $\cd_2 k(\sqrt{-1})$; the other reading would give a stronger statement. The algebraic key of the regular refinement in Alderliefste's unpublished note (AI-produced, checked by no person) is proved in Lean (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/RingTheory/RegularFormallyReal.lean}{\nolinkurl{Grothendieck/RingTheory/RegularFormallyReal.lean}}): a regular local ring with formally real residue field has a formally real fraction field (\texttt{isFormallyReal\_fractionRing\_of\_isRegularLocalRing}), by a descent on sums of squares along a regular system of parameters and Krull's intersection theorem, and in a henselian local ring whose residue field is not formally real, $-1$ is a sum of squares (\texttt{isSumSq\_neg\_one\_of\_henselianLocalRing}); the refinement itself is not proved, which needs $\cd_2 = \infty$ for orderable fields and the comparison of étale and Galois cohomology.

\settle A reference for (b) and the two refinements, or an example of a regular local domain where the inequality fails at $r = 2$.

\begin{problem}[Hodge types of the deleted neighbourhood of a point]\label{p:box}
Let $Y$ be a complex algebraic variety of dimension $n$, $j : X \hookrightarrow Y$ an open immersion with $X$ smooth and dense, $y \in Y \smallsetminus X$, and $H^i = H^i(X \cap B_y) = (R^i j_*\mathbb Q)_y$ with its mixed Hodge structure (Durfee \cite{pb-durfee} when $(Y \smallsetminus X) \cap B_y = \{y\}$; in general through Saito's mixed Hodge modules \cite{pb-saito}). Then
\[
h^{p,q}(H^i) \ne 0 \;\Longrightarrow\; p, q \in [\max(0, i-n+1),\ \min(i, n)],
\]
so the weights lie in $[0, 2i]$ for $i \le n-1$ and in $[2(i-n+1), 2n]$ for $n \le i \le 2n-1$ (and $H^i = 0$ for $i \ge 2n$), and the level $\max|p-q|$ is at most $\min(i, 2n-1-i) \le \min(i, n-1)$. Is this in the literature, and what is the right relative statement for a proper morphism?
\end{problem}

\src{\fac{12}, pp.~115--119, \emph{Généralités (sous-groupes de Galois motiviques)}, inventory dating 1964--[c.~1971]. Page~119 boxes \q{poids $\le 2\inf(i,n)$, niveau $\le \inf(i, n-1)$} for $X$ regular, $F = \mathbb Q_\ell$ and $f$ an immersion with $n = \dim \overline{f(X)}$, in his yoga of weights and levels of $\ell$-adic sheaves. The same page asks, with a question mark, for a relative version with $n = d_y(f)$ and level $\le \min(i,n)$. A bubble tied to the $n$ of that level bound asks \q{peut-on le remplacer par $n-1$ si $f$ est [\dots] de dim $\le n-1$ ?}, with \q{le} and \q{si $f$ est} doubtful and a struck \q{à fibres} (revision of 5 December 2026 on the facsimile, a machine reading not checked by a reader). The typescript says of its own conclusions (p.~96): \q{la portée des \q{résultats} de notre travail est nécessairement sujette à caution, puisqu'ils dépendent de conjectures non prouvées à l'heure actuelle} (the Weil conjectures and resolution of singularities).}

\ctx The page's argument is a Leray spectral sequence for a factorisation of $f$ as an open immersion with normal crossings complement followed by a proper map, conditional on resolution, purity and the Weil conjectures, with tables of weights and levels. Page~115 sums up its bounds on the $E_2^{pq}$ as \q{niveau $\le \mathrm{Inf}(i, 2n-2-i)$}. That line does not follow from the page's own bounds: for $n = 2$ they allow $E_2^{1,1}$ level $\inf(1, 2n-2-1) = 1$, while $\inf(i, 2n-2-i) = 0$ for $i = 2$. The box of page~119 does follow from them. The Hodge-theoretic statement above is our translation.

\known Deligne bounds the Hodge types of the cohomology of a variety \cite[8.2.4]{pb-hodge3}; Durfee constructs the mixed Hodge structure on $H^i(X \cap B_y)$ and its weight spectral sequence; Durfee--Saito, Steenbrink, Navarro Aznar and El~Zein bound weights; for isolated singularities the box is implicit in the literature on links: it follows from semipurity and duality as in \cite[Th.~2.6, Def.~2.7]{pb-friedmanlaza}. We did not find the box, or the level bound, for arbitrary $y$. On pp.~91--94 of the same folder he already asks what $\zeta(X)$ determines modulo the zeta functions of lower-dimensional subvarieties: the coarse form ($\pi_0(\overline X)$ as a Frobenius-set and the Albanese up to isogeny) follows from Deligne's weights \cite{pb-weil1} and Tate's theorem \cite{pb-tate1966}; the finer form, through the level, is known in one direction (Deligne's integrality theorem \cite{pb-sga7integralite}, and \cite{pb-esnault2003}), the other being the generalised Tate conjecture. Alderliefste \cite{pb-ald04456} (AI-produced, checked by no person) announces the box for arbitrary $y$, through the weight filtration of the logarithmic complement and \cite[8.2.4]{pb-hodge3}. It also gives a relative version in terms of the dimension of the resolved fibre, and an $\ell$-adic form with Frobenius divisibility. For smooth $X$ it claims that the box is not sharp, two half-open edges being excluded for $n \le i \le 2n-2$. We checked the box and the relative and $\ell$-adic bounds in the first version of the note; we did not check the sharper claim.

\ideas Our argument: take a resolution $\pi : \tilde Y \to Y$, an isomorphism over $X$, with $D = \pi^{-1}(Y \smallsetminus X)$ simple normal crossings; put $F = \pi^{-1}(y)$ and $F_q = F \cap D^{(q)}$. Then $\dim F_0 \le n-1$ and $\dim F_q \le n-q$. The weight spectral sequence $E_1 = H^{k-q}(F_q)(-q) \Rightarrow H^k(X \cap B_y)$ (Durfee's, in the case he treats; we have not checked its form in the general case) and Hodge~III 8.2.4~(i), (ii) for the compact $F_q$ put every $E_1$ term in the box. Locally the lower end moves up by one because $\pi^{-1}(y)$ has dimension at most $n-1$. The cone over a smooth projective $V$ of dimension $n-1$ with $h^{i,0}(V) \ne 0$ attains level $i$ for $i \le n-1$ and $n-1$ at $i = n$. For a proper $f$ with fibre dimension $d$ the gain fails, since a smooth family of curves already has $H^1$ of level $1 = d$; so a relative bound in which $n$ is the fibre dimension cannot keep the gain $n-1$. This does not answer the bubble of page~119 as now read: for the family of curves its condition asks $n \ge 2$, and $n - 1 \ge 1$ allows level~$1$.

\leanst Partly: the count of pages 115--119 is proved in Lean, the geometry being hypotheses (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/AlgebraicGeometry/Folder12ImmersionLevel.lean}{\nolinkurl{Grothendieck/AlgebraicGeometry/Folder12ImmersionLevel.lean}}). From the bounds page~115 writes for the $E_2^{pq}$, every $E_2^{p,q}$ with $p + q = i$ has weight $\le 2\inf(i, n)$ and level $\le \inf(i, 2n-1-i) \le \inf(i, n-1)$, which is the box of page~119; both bounds are attained. The same file checks that the summary line of page~115 does not follow. Étale cohomology, weights and levels, the factorisation of $f$, purity, the spectral sequence and the passage to the abutment are not formalised. The statement above is not stated: Mathlib has neither mixed Hodge structures, nor the one on $H^i(X \cap B_y)$, nor the singular cohomology of complex varieties, and the $\ell$-adic form would need $\ell$-adic sheaves with weights, which neither Mathlib nor the Stacks formalisation \cite{pb-axiomstacks} has. The integer arithmetic of the proof in Alderliefste \cite{pb-ald04456} (AI-produced, checked by no person) is proved too, the weight spectral sequence, Hodge~II (2.3.5), Hodge~III (8.2.4) and the dimensions of the strata being hypotheses (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Literature/AlgebraicGeometry/Alderliefste2612_04456HodgeBox.lean}{\nolinkurl{Literature/AlgebraicGeometry/Alderliefste2612_04456HodgeBox.lean}}): the relative box (\texttt{relative}), the absolute box and its gain by one when the resolved fibre has dimension at most $n-1$ (\texttt{absolute}, \texttt{box\_gain}), and the bounds of page~119 in the Hodge reading (\texttt{page119}); the sharper claim of the paper is not formalised.

\settle A reference for the box; a relative statement interpolating between the immersion case and the smooth proper case; its $\ell$-adic form with level read as divisibility of Frobenius eigenvalues.

\begin{problem}[An $\Ext^2$ that vanishes when $2$ is invertible: beyond smooth coefficients]\label{p:ext2}
On the fppf site of a base on which $2$ is invertible, is $\mathcal Ext^2_{\mathbb Z}(G, M) = 0$ for every finite locally free commutative group scheme $G$ and every quasi-coherent $M$, not only for the smooth coefficients covered by Breen's theorem below?
\end{problem}

\src{\fac{129}, p.~95, \emph{Notes séminaire Montréal}, inventory dating [1970]. A parenthetical NB after a theorem on Ext over truncated rings: \q{$\Ext^2_{\mathbb Z}(G, M) = 0$ si 2 inv., pour tt $G$ fini loc.\ libre}, with the remark that this simplifies the deformation theory of Barsotti--Tate groups for $p \ne 2$. The word \q{inv.} is uncertain in the transcription, and the page gives no proof. A year earlier, in a letter to Giraud of 13 June 1969 (IHÉS, fonds Grothendieck--Illusie, FG\_IL\_2\_GIRAUD69, p.~6), he expects the obstruction to lifting a smooth commutative group scheme commutatively over a first-order thickening to lie in $\Ext^2(X_0, \mathrm{Lie}(X_0) \otimes J)$, and asks how to define it; the letter treats smooth groups only and says nothing of a vanishing.}

\known Breen proved, five years later, that $\mathcal Ext^i(G, H) = 0$ for $1 < i < 2p-2$, for $G$ finite flat and $H$ smooth commutative quasi-projective, when every residue characteristic is at least $p$ and multiplication by every prime $q < p$ is an automorphism of $G$; and that $\mathcal Ext^{2p-2}(\alpha_p, H) \ne 0$ in characteristic~$p$ for $H = \mathbb G_a, \mathbb G_m$ \cite{pb-breen1975}. With $p = 3$ this gives the NB for smooth coefficients, in particular for vector bundles, when $2$ is invertible; with $p = 2$ it shows $\mathcal Ext^2(\alpha_2, \mathbb G_a) \ne 0$, which supports the reading \q{si 2 inv.}. Illusie places the obstruction to deforming a truncated Barsotti--Tate group over a perfect field in $\Ext^2_{\mathbb Z}(G_0, t_{G_0} \otimes J)$ and says that proving directly that it vanishes is out of reach \cite[p.~2]{pb-illusie2023}; Breen's theorem, which he does not cite, bears on that group. Breen's proof uses a partial resolution of $G$ by sums of $\mathbb Z[G^j]$; the one of SGA~7, VII~3.5, which he cites, stops at length~$2$ and serves for $\Ext^1$ only \cite{pb-sga7}. A functorial resolution by finite sums of $\mathbb Z[A^j]$, exact in every degree and valid in any topos, is printed with a proof in \cite[Th.~4.5, Rem.~4.7]{pb-scholzecondensed}. We found no statement for an arbitrary quasi-coherent $M$ in print. Alderliefste \cite{pb-ald04459} (AI-produced, checked by no person) announces the vanishing of $\mathcal Ext^i(G, W(M))$ for $1 < i < 2p-2$ whenever $(p-1)!$ is invertible, for every quasi-coherent $M$, and of the global group over an affine base. We checked its reduction to geometric fibres, which goes through Breen's stable-range complex, a split-exactness lemma over local rings and flat base change; this replaces the minimal complexes and the resolution of our sketch. The case of a field rests on Breen's computations, which we did not check. The same paper shows that the global $\Ext^2$ can be non-zero over a non-affine base, for example $\mathbb Z/3$ on an elliptic curve over $\mathbf F_3$, which we checked. The problem is therefore about the sheaf $\mathcal Ext^2$.

\ideas Our argument, unchecked by a specialist, covers every quasi-coherent $M$ over any base on which $2$ is invertible. Write $W(M)$ for $M$ as an fppf sheaf.

\emph{Step 1, small cases.} Locally on the base, $G = G_2 \times G'$ with $G_2$ of $2$-power order and $2$ an automorphism of $G'$. The order of $G_2$ is invertible, so all its $\mathcal Ext^i$ vanish. For $G'$, Breen's theorem with $p = 3$ gives $\mathcal Ext^2(G', H) = 0$ for $H$ smooth, so the case of a locally free $M$.

\emph{Step 2, the resolution.} Take the resolution of \cite[Th.~4.5]{pb-scholzecondensed}, truncated as $L_3 \to L_2 \to L_1 \to L_0 \to G \to 0$, each $L_k$ a finite sum of $\mathbb Z[G^j]$. For $T$ affine over the base, $\Ext^b(\mathbb Z[G^j_T], W(M)) = H^b(G^j_T, M) = 0$ for $b > 0$, since $G^j_T$ is affine. So $\Ext^2_T(G_T, W(M)) = H^2(D \otimes M_T)$, where $D = (D^0 \to D^1 \to D^2 \to D^3)$, $D^k$ the sum of the rings of the $G^j$ in $L_k$, is a complex of finite locally free modules whose formation commutes with base change.

\emph{Step 3, reduction to residue fields.} Locally the base is $\Spec R$, and $G$ and $D$ descend to a finitely generated $\mathbb Z[1/2]$-algebra $R_0$. Over each local ring of $R_0$, $D_0$ is a contractible complex plus a minimal one $L$. If $H^2(D_0 \otimes k(x)) = 0$, then $L^2 = 0$, and $H^2(D_0 \otimes N) = 0$ for every module $N$. So it is enough that $H^2(D_0 \otimes k) = 0$ for the residue fields $k$.

\emph{Step 4, fields.} For $k$ of characteristic $\ne 2$, $H^2(D_0 \otimes k) = \Ext^2_k(G_k, \mathbb G_a)$, whose sheaf vanishes by Step~1. A class then dies on some fppf cover, hence over a finite extension $k'$ of $k$, and $H^2(D_0 \otimes k') = H^2(D_0 \otimes k) \otimes_k k'$, so the class is~$0$.

So even the global group $\Ext^2_T(G_T, W(M))$ vanishes for every affine $T$, and a fortiori the sheaf. In characteristic~$2$ Step~4 fails, as it must, since $\mathcal Ext^2(\alpha_2, \mathbb G_a) \ne 0$.

\leanst Not stated. It needs the big fppf site with its abelian sheaves, the sheaf $\mathcal Ext$ on it, and finite locally free group schemes and quasi-coherent modules as fppf sheaves; Mathlib has none of these, and the Stacks formalisation \cite{pb-axiomstacks} has pieces of the fppf site, not that package in a form we could check. The split-exactness lemma through which Alderliefste \cite{pb-ald04459} (AI-produced, checked by no person) passes from residue fields to arbitrary modules is proved in Lean (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Literature/RingTheory/Alderliefste2612_04459SplitExact.lean}{\nolinkurl{Literature/RingTheory/Alderliefste2612_04459SplitExact.lean}}): over a local ring, a complex $P_1 \to P_2 \to P_3$ with $P_2$, $P_3$ finite free that is exact at $k \otimes P_2$ splits at $P_2$ and stays exact after tensoring with any module (\texttt{exists\_isCompl\_split}, \texttt{exact\_lTensor\_of\_exact\_lTensor\_residueField}, and degree by degree for a cochain complex, \texttt{exact\_lTensor\_of\_cochain}); Breen's complex, its identification with $\mathcal Ext$ and the case of fields are not formalised.

\settle A specialist's check of the argument, in three places: the identification of $\Ext^2_T(G_T, W(M))$ with $H^2(D \otimes M_T)$ on affine $T$, the step through minimal complexes, and the use of the resolution of \cite{pb-scholzecondensed}. A reference that states the vanishing for an arbitrary quasi-coherent $M$. And whether it gives Illusie's obstruction directly.

\section{Algebraic cycles}

\begin{problem}[Splitting the critical Lefschetz condition]\label{p:lef}
Let $X$ be smooth projective of dimension $n$ over an algebraically closed field, with a Weil cohomology $H$, a smooth hyperplane section $\varphi : Y \hookrightarrow X$, and $L$ the Lefschetz operator. Write $H^{2i}$ for the cohomology in which codimension-$i$ cycles live, and consider:
\begin{itemize}
\item $A'(X)$: for $2i \le n-1$, a class $x \in H^{2i}(X)$ whose restriction $\varphi^*x$ is algebraic is algebraic;
\item $A''(X)$: for $2i \ge n-1$, every algebraic class of $H^{2i+2}(X)$ is $\varphi_*y$ for an algebraic $y \in H^{2i}(Y)$;
\end{itemize}
and their critical versions $A'^{0}$, at $2i = n-2$ for $n$ even, and $A''^{0}$, at $2i = n$ for $n$ even, both at $2i = n-1$ for $n$ odd (the largest index of $A'$ and the smallest of $A''$). Let $A^0(X)$ be the critical Lefschetz condition: $L^2 : H^{n-2}(X) \to H^{n+2}(X)$ for $n$ even, $L : H^{n-1}(X) \to H^{n+1}(X)$ for $n$ odd, is a bijection on algebraic classes. In even dimension $A'^{0}(X)$ and $A''^{0}(X)$ imply $A^0(X)$ once the critical condition $A^0(Y)$ holds on the section, and in odd dimension the splitting is circular (below; in Lean, the even case is proved in its surjectivity half, every algebraic class of $H^{n+2}$ being $L^2$ of an algebraic class, and the odd case as stated). Is the resulting reduction of the Lefschetz standard conjecture,
\[
C(X) \iff C(Y) + A'^{0}(X \times X) + A''^{0}(X \times X),
\]
correct as stated, that is, can the condition $A^0(Y_T)$ on a hyperplane section $Y_T$ of $T = X \times X$ be dropped?
\end{problem}

\src{\fac{16}, p.~49, \emph{Formalisme algébrique des correspondances et algèbres de Poincaré-Hodge}, inventory dating 1966--1967, in a letter of January 1967. The letters use $A$, $C$, $D$ in senses that do not match the later published labels; the conditions above are the reading's restatement. The letter to Coates places the question in the motivic picture (p.~48): \q{The complete yoga then being that we have the category of motives which is semi-simple !}.}

\known The equivalence $C(X) \iff C(Y) + A^0(X \times X)$ and its descent along a chain of hyperplane sections are Kleiman's \cite[Th.~2.13]{pb-kleiman1968}. The splitting of $A^0$ into the two one-sided conditions was not found in Kleiman 1968 and 1994, Grothendieck 1969, Charles 2013, Ramón Marí, or Milne; André's book \cite[ch.~5, \S5.2]{pb-andre} remains to be read. Alderliefste \cite{pb-ald04457} (AI-produced, checked by no person) proves that $C(X)$ is equivalent to the surjectivity of $H^2 \colon \mathrm{Alg}^{n-1}(X \times X) \to \mathrm{Alg}^{n+1}(X \times X)$ for $H = a h_1 + b h_2$, $a, b > 0$. Hence $A''^0$ is redundant in the last display once $A^0(Y_T)$ holds, and for $a \ne b$ the condition $C(Y)$ is not needed either; we checked the linear algebra of its Theorem~1 and Corollary~3. On subspaces of Hodge classes it shows that formal arguments alone cannot drop $A^0(Y_T)$. For algebraic cycles the question stays open.

\ideas The page factors the critical operator through the section. For $n = 2m$: $L^2 = \varphi_* \circ L_Y \circ \varphi^* : H^{2m-2}(X) \to H^{2m-2}(Y) \to H^{2m}(Y) \to H^{2m+2}(X)$; for $n = 2m+1$: $L = \varphi_*\varphi^* : H^{2m}(X) \to H^{2m+2}(X)$. What follows is our reconstruction, unchecked by a specialist.

\emph{$n = 2m$ even.} Let $z \in H^{2m+2}(X)$ be algebraic. By $A''^{0}$, $z = \varphi_*y$ with $y \in H^{2m}(Y)$ algebraic. Since $\dim Y = 2m-1$, hard Lefschetz makes $L_Y : H^{2m-2}(Y) \to H^{2m}(Y)$ bijective and weak Lefschetz makes $\varphi^* : H^{2m-2}(X) \to H^{2m-2}(Y)$ bijective, so $y = L_Y\varphi^*x$ for a unique $x \in H^{2m-2}(X)$, and $z = L^2x$. If $L_Y^{-1} : H^{2m}(Y) \to H^{2m-2}(Y)$ preserves algebraic classes, then $\varphi^*x = L_Y^{-1}y$ is algebraic, and $x$ is algebraic by $A'^{0}$. This hypothesis is the critical Lefschetz condition $A^0(Y)$ of the odd-dimensional section. So, for $n$ even,
\[
A'^{0}(X) + A''^{0}(X) + A^0(Y) \;\Longrightarrow\; A^0(X).
\]

\emph{$n = 2m+1$ odd.} Here $z = \varphi_*y$ with $y \in H^{2m}(Y)$ algebraic, and $x = L^{-1}z$ satisfies $\varphi_*(\varphi^*x - y) = 0$. By the projection formula the kernel of $\varphi_*$ on $H^{2m}(Y)$ is the orthogonal $V$ of $\varphi^*H^{2m}(X)$, the vanishing cohomology, and $H^{2m}(Y) = \varphi^*H^{2m}(X) \oplus V$. So $\varphi^*x = p(y)$, where $p = \varphi^* L^{-1} \varphi_*$ is the projection along~$V$, and $A'^{0}$ gives $A^0(X)$ as soon as $p$ preserves algebraic classes. But that condition follows from $A^0(X)$ itself. In odd dimension the splitting is therefore a reformulation, unless the decomposition of the algebraic classes of $H^{2m}(Y)$ along $\varphi^*H^{2m}(X) \oplus V$ is supplied otherwise; we do not see that $C(Y)$ supplies it, since $\varphi^*H^{2m}(X)$ is not a Lefschetz piece of~$Y$.

\emph{Application to $X \times X$.} The displayed equivalence applies the even case to $T = X \times X$, of dimension $2n$. Its hyperplane section $Y_T$ has dimension $2n-1$ and is not $Y \times Y$, and the hypothesis needed is $A^0(Y_T)$, the critical Lefschetz condition in degrees $2n-2$ and $2n$ of a variety of dimension $2n-1$. The direction $\Rightarrow$ holds: $C(X)$ gives $C(X \times X)$ \cite{pb-kleiman1968}, and with $\Lambda_T$ algebraic a class $x$ with $\varphi^*x$ algebraic is $L_T^{-1}\varphi_*\varphi^*x$, hence algebraic, so $C(X)$ gives $A'^{0}(T)$, and $A''^{0}(T)$ likewise. For $\Leftarrow$, an induction on dimension supplies $C$ only below $\dim X = n$, not for $Y_T$. So what our reconstruction proves is
\[
C(Y) + A'^{0}(X \times X) + A''^{0}(X \times X) + A^0(Y_T) \;\Longrightarrow\; C(X),
\]
and the question is whether the last term can be dropped, or replaced by a condition on varieties of dimension below~$n$. If it cannot, the splitting gains nothing on Kleiman's $C(X) \iff C(Y) + A^0(X \times X)$, where $A^0$ already bears on $X \times X$ directly.

\leanst The two cases are proved as abstract linear algebra, the cohomology groups being modules and the algebraic classes submodules (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/AlgebraicGeometry/Folder16.lean}{\nolinkurl{Grothendieck/AlgebraicGeometry/Folder16.lean}}): \texttt{split\_even} for the display above, \texttt{split\_odd} and \texttt{split\_odd\_circular} for the odd case. Weak and hard Lefschetz, and the geometry of $Y_T$, are hypotheses, not theorems. The problem itself is not stated: the Stacks formalisation \cite{pb-axiomstacks} has Weil cohomology theories with cycle classes, Künneth and Poincaré duality, but neither library has smooth hyperplane sections with $\varphi^*$, $\varphi_*$ and $L$, the algebraic classes as images of the cycle map, or $C(X)$, and an abstract statement would not see the geometry of $Y_T$ the question is about. The chain of Corollary~3 of Alderliefste \cite{pb-ald04457} (AI-produced, checked by no person) is proved in the same abstract setting (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Literature/AlgebraicGeometry/Alderliefste2612_04457CriticalSquare.lean}{\nolinkurl{Literature/AlgebraicGeometry/Alderliefste2612_04457CriticalSquare.lean}}): the critical surjectivity of $H^2$ is equivalent to $A'^0 \wedge A^0(W) \wedge A''^0$ for a smooth $W \in |H|$ (\texttt{critical\_iff\_three}), and, with the paper's Theorem~1 ($C(X)$ equivalent to that surjectivity) as a hypothesis, $C(X) \iff A'^0 \wedge A^0(W)$ for $a \neq b$ (\texttt{lefschetz\_iff\_of\_unequal}) and for $a = b$ under $C(Y)$, Kleiman's identity being a hypothesis too (\texttt{lefschetz\_iff\_of\_equal}); the arithmetic of Theorem~1 on a Lefschetz string is proved there as well (\texttt{coeff\_rec}, \texttt{string\_identity}, \texttt{coeff\_ne\_zero\_or}). So, given Theorem~1, $A''^0$ is redundant in the last display when $Y_T$ is a smooth member of $|h_1 + h_2|$ (the case $a = b$, where $C(Y)$ is already there), and for $a \neq b$ once $A^0(Y_T)$ is replaced by $A^0(W)$ for $W \in |a h_1 + b h_2|$. The display is kept as what our reconstruction proves: the redundancy rests on that theorem, which Lean takes as a hypothesis and we checked in its linear algebra only.

\settle A reference for the splitting; or a proof that $A^0(Y_T)$ can be dropped from the last display, or replaced by conditions on varieties of dimension below $n$; or an argument that it cannot, in which case the reduction is circular.

\section{Abelian varieties and reductive groups}

\begin{problem}[Polarised abelian surfaces with even Euler characteristic]\label{p:surf}
Let $A/S$ be an abelian scheme of relative dimension~$2$ with dual $B$, and $\delta$ a polarisation, a section of $\mathrm{NS}_{A/S}$ that is relatively ample, with $\chi(\delta)$ even (the argument below uses that $\varphi_\delta$ is an isogeny of degree $\chi(\delta)^2$; degenerate and indefinite $\delta$ are not treated). Is the torsor $\Pic^\delta_{A/S}$ under $B$ trivial? Over a field $k$, this says that the Poonen--Stoll class $c_\delta \in H^1(k, B)$ vanishes \cite{pb-poonenstoll}.
\end{problem}

\src{\fac{59}, pp.~11--13, \emph{Construction des faisceaux inversibles sur schémas de Picard}, inventory dating [années 1960--1970]. Page~11 gives a canonical isomorphism $\Pic^{\delta'}_{B/S} \simeq \tilde\delta'_*\Pic^\delta_{A/S}$; page~13 composes it with its analogue and concludes, for $n = 2$ and $\chi(\delta)$ even, that $\Pic^\delta$ is trivial. A reader checked that line on the facsimile (December 2026): the small \q{$\Pic^\delta$ trivial} is kept, not struck, so the page asserts the triviality of $\Pic^\delta$ itself, not only of its square; only the two short words before it remain uncertain, \q{on a} or a conditional \q{si}. A circled and partly struck passage just before lets $\lambda$ range over $\mathbb Z$ in the exponents $\lambda^{n-1}(\lambda\chi(\delta) - 1)$ and calls their common divisor a \q{p.p.c.m.}, though the argument is that of a gcd. That gcd is $1$ if $\chi(\delta)$ is even and $2$ if it is odd (our computation), so $\lambda = \pm 1$, which the page uses next, already gives all the method can.}

\known Poonen and Stoll define $c_\lambda$ and prove $2c_\lambda = 0$, with no criterion in terms of $\chi(\lambda)$ or the dimension \cite[\S4]{pb-poonenstoll}. We found no such criterion elsewhere.

\ideas The reading thought the conclusion depends on compatibilities of trivialisations that the folder asks for and never proves. Our argument, unchecked, needs none for mere triviality. Write $c = [\Pic^\delta_{A/S}] \in H^1(S, B)$, $\chi = \chi(\delta)$, and $\varphi_L : A \to B$ for the isogeny of a line bundle $L$ of class~$\delta$, of degree $\chi^2$.

\emph{Step 1, the map.} For $L$ of class $\delta$, relatively ample of index~$0$, the Fourier--Mukai transform $\hat L$ is a vector bundle of rank $\chi$ on $B$, and $\varphi_L^*\hat L \cong \pi^*(\pi_*L) \otimes L^{-1}$ \cite[\S3]{pb-mukai1981}. Put $N = \det \hat L$. Then $\varphi_L^*N \cong L^{-\chi}$ up to a line bundle from $S$, so $\varphi_L \circ \varphi_N \circ \varphi_L = -\chi\,\varphi_L$, and since $\varphi_L$ is an isogeny, $\varphi_L \circ \varphi_N = [-\chi]$ on~$B$. The construction commutes with base change, since $\hat L$ is computed in degree~$0$; it defines a morphism of fppf sheaves $\Psi : \Pic^\delta_{A/S} \to \Pic^{[N]}_{B/S}$, which needs $L$ only fppf-locally.

\emph{Step 2, equivariance.} Translating $L$ by $b \in B = \Pic^0_{A/S}$ translates $\hat L$: $\widehat{L \otimes P_b} \cong T_b^*\hat L$ \cite[\S3]{pb-mukai1981}. Taking determinants, $\Psi(L \otimes P_b) = T_b^*N = N \otimes P_{\varphi_N(b)}$ by the theorem of the square. So $\Psi$ is equivariant along $\varphi_N : B \to A = \Pic^0_{B/S}$.

\emph{Step 3, the way back.} The same construction on $B$ sends $N$ to $N' = \det \hat N$ on $A$, equivariantly along $\varphi_{N'} : A \to B$. From $\varphi_L \varphi_N = [-\chi]$ and $\deg \varphi_N = \chi^{2g}/\chi^2$ in relative dimension $g$, one gets $\chi(N) = \pm\chi^{g-1}$ and $\varphi_{N'} = \pm\chi^{g-2}\varphi_L$. This is where the dimension enters: for $g = 2$, $N'$ has class $\pm\delta$, and composing with $L \mapsto L^{-1}$ if the sign is negative, $\Psi' \circ \Psi$ maps $\Pic^\delta_{A/S}$ to itself. For $g \ne 2$ the way back lands in the class $\pm\chi^{g-2}\delta$, and the argument does not close.

\emph{Step 4, the torsor class.} The composite is equivariant along $\varphi_{N'} \circ \varphi_N = \pm\varphi_L\varphi_N = [\mp\chi]$. A morphism from a $B$-torsor to itself that is equivariant along an endomorphism $\psi$ of $B$ shows $\psi_*c = c$, so $(\chi \pm 1)\,c = 0$. Independently $2c = 0$ \cite[\S4]{pb-poonenstoll}, through $L \mapsto L \otimes [-1]^*L$. When $\chi$ is even, $\chi \pm 1$ is odd and prime to~$2$, so $c = 0$ whatever the sign.

The points a specialist should check are the sign conventions in Steps 1 and~2, which decide whether the composite is $[\chi]$ or $[-\chi]$ but not the conclusion; the passage from $\varphi_L\varphi_N\varphi_L = -\chi\varphi_L$ to $\varphi_L\varphi_N = [-\chi]$ over a base; and the compatibility of the Fourier--Mukai transform with base change for a polarisation that exists only fppf-locally. Whether the trivialisation obtained is canonical, which is what the folder asks, is a separate question.

\leanst Partly: the arithmetic of page~13 is proved in Lean, nothing about abelian schemes (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/AlgebraicGeometry/Folder59SurfaceTorsor.lean}{\nolinkurl{Grothendieck/AlgebraicGeometry/Folder59SurfaceTorsor.lean}}). In an abelian group standing for $H^1(S, B)$, a class killed by $\chi^{n-2}(\chi - 1)$ and by $2\chi^{n-2}$ is killed by $\chi^{n-2}$ when $\chi$ is even, and is $0$ for $n = 2$; the composition step of page~13 is proved in the same form, and so is the remark on its struck passage: for $n \ge 2$, an integer divides every $\lambda^{n-1}(\lambda\chi - 1)$, $\lambda \in \mathbb Z$, if and only if it divides $1$ when $\chi$ is even and $2$ when $\chi$ is odd (\texttt{Grothendieck.Folder59.dvd\_forall\_pow\_mul\_sub\_one\_iff}). The isomorphism of page~11 and the identities between the classes are hypotheses. The problem itself is not stated. Mathlib has no abelian schemes; the Stacks formalisation \cite{pb-axiomstacks} has abelian varieties and abelian schemes, but not the dual $B = \Pic^0_{A/S}$, the sheaf $\mathrm{NS}_{A/S}$, the torsors $\Pic^\delta_{A/S}$ or $\chi(\delta)$, on which the class $c_\delta$ depends.

\settle A specialist's check of the argument. One abelian surface over a number field with a polarisation of type $(1,2)$ and $c_\lambda \ne 0$ refutes the statement. A sharp consequence to test (our heuristic, unchecked): for a genus-$2$ curve $C/k$ whose Jacobian has real multiplication by $\mathcal O_D$, $D \equiv 1 \bmod 8$, defined over~$k$, the theta class is a sum of two classes of even $\chi$, so the statement would force $\Pic^1_C$ to have a $k$-point.

\begin{problem}[Kostant's tori in apposition: are the Borels opposite?]\label{p:kostant}
Let $G$ be a complex simple adjoint group with Coxeter number $h$ and Weyl group $W$, and let $T$, $T'$ be maximal tori in apposition in Kostant's sense \cite{pb-kostant}, with Borel subgroups $B \supset T$ and $B' \supset T'$. Are $B$ and $B'$ always in general position, that is, is $B \cap B'$ a maximal torus? If not for all such quadruples $(T, B, T', B')$, is there a distinguished conjugacy class of quadruples, stable under the outer automorphisms?
\end{problem}

\src{\fac{123}, pp.~21--22, \emph{[Autour de Kostant]}, letter to Kostant of 22 October 1969: \q{is it true that for some, or for all, such quadruples, $B$ and $B'$ are \q{in general position} [\dots] ? Is there in any sense a \emph{distinguished} conjugacy class of such quadruples [\dots] ?} The letter states without proof that the quadruples form $|W|^2/(h\,z\,\varphi(h))$ conjugacy classes, $z$ the order of the centre of the simply connected cover, and (in a footnote in his hand) that $N(T) \cap N(T')$ is an extension of $(\mathbb Z/h)^*$ by $\mathbb Z/h \times Z(\tilde G)$. Three later leaves bear on the count (revision of 4 December 2026 on the facsimile, a machine reading not checked by a reader). Page~28 draws the lattice of subgroups and writes \q{une extension can.\ de $(\mathbb Z/h\mathbb Z)^*$ par $\mu \times \mathfrak z$}, which is $N(T) \cap N(T')$, of order $h\,z\,\varphi(h)$. Page~30 sketches the factor~$h$ under \q{À prouver}: with $D$ the line of the cyclic element and $\psi = \sum n_i\alpha_i$ the highest root, $T \cap N(D) = \mu_h$ comes down to the lattice spanned by the $\alpha_i + \psi$, of index $\det(n_j + \delta_{ij}) = \sum n_i + 1 = h$ in the root lattice. The same page gives $T \cap T' = 0$ in one line: \q{tout élément de $T$ qui centralise $D$ est l'élément neutre}. Page~34 restates the count and ends: \q{Le groupe des automorphismes extérieurs $E$ de $G$ y opère via son action par $\pm 1$ sur $\mathfrak g_{-\psi}$}, his own form of the sign $\varepsilon$ below. No leaf proves the whole count.}

\known The count, which this note listed as open until 26 October 2026, follows from standard theory (our argument, unchecked by a specialist). Let $x = \rho^\vee(e^{2\pi i/h})$, the principal element of $T$, and $T'$ the centraliser of a cyclic element $E' = \sum_i c_i e_{\alpha_i} + c_0 e_{-\theta}$. An element $t \in T$ normalising $T'$ sends $E'$ into $\mathfrak h' \cap \mathfrak g^{\mathrm{Ad}(x) = \zeta}$, which is the line $\mathbb C E'$, so $\alpha_i(t) = \theta(t)^{-1} = \lambda$ with $\lambda^h = 1$: $T \cap N(T') = \langle x \rangle$, of order $h$. The image of $N(T) \cap N(T')$ in $W$ is the set of $w$ with $w(x) \in \langle x \rangle$: the stabiliser of $x$ is the group $\Omega \cong P^\vee / Q^\vee$ of order $z$ (in the adjoint group $x$ has a disconnected centraliser), $x$ is conjugate to $x^k$ exactly for $k$ prime to $h$ \cite{pb-kostant,pb-springer}, and each such $w$ lifts into $N(T')$, because regular semisimple elements of the eigenspaces $\mathfrak g^{\zeta^j}$, $j$ prime to $h$, have the same centralisers as those of $\mathfrak g^{\zeta}$ and their Cartan subspaces are conjugate under $Z_G(x)^\circ = T$. Hence $|N(T) \cap N(T')| = h\,z\,\varphi(h)$, the order page~28 gives; the stabiliser of a quadruple is $T \cap T' = 1$, and the count follows. A computer count over $\mathbf F_q$ (\nolinkurl{computations/kostant}) agrees: 2, 4 and 12 orbits for $A_2$, $B_2$ and $G_2$. For general position we found nothing in the literature.

In type $A_{n-1}$, for $B$ the Borel subgroup defining the cyclic element (the upper triangular one), the answer is yes for every $n$ (our argument, checked in Lean). The cyclic element $E'$ is invertible, its inverse being a weighted shift of the coordinates, $x \mapsto (x_{j-1}/c_{j-1})_j$, indices mod~$n$. So an $E'$-stable subspace $V_k$ of dimension~$k$ is stable under that shift. A nonzero vector of $V_k$ vanishing on the last $k$ coordinates, with last nonzero coordinate of index $p < n-k$, would produce, by $k$ successive shifts, $k+1$ vectors of $V_k$ whose last nonzero coordinates have the distinct indices $p, \dots, p+k$, hence linearly independent. So $V_k \cap F_{n-k} = 0$ for every $k$: every Borel through $T'$ is opposite to~$B$.

In the classical types the flag form of the answer is proved in Lean in the standard matrix models (the form pairing $e_i$ with $e_{N-1-i}$, the diagonal torus, the upper triangular Borel, $E'$ the sum of the simple root vectors and of the lowest root vector with nonzero coefficients). In type~$C_n$, $E'$ is in the basis $e_0, \dots, e_{2n-1}$ a cyclic element of type $A_{2n-1}$, and type~$A$ applies. In type~$B_n$, $E'$ is not invertible, but an explicit map $G$ with $G(E'x) = x - \mu(x)u$, $u$ spanning $\ker E'$, plays the role of the shift, and again every $E'$-stable subspace of dimension $k$ meets $F_{2n+1-k}$ in~$0$. In type~$D_n$, $n \geq 3$, the same argument, along a path of coordinates that skips the coordinate~$n$, shows that the isotropic $E'$-stable subspaces of dimension $k < n$ are transverse, isotropy being needed; the steps above the middle follow by duality, and the middle step $k = n$ holds for exactly one of the two maximal isotropic subspaces containing $V_{n-1}$. So exactly one of the two complete flags through $V_{n-1}$ is opposite to the standard flag.

The first question of the letter is answered, and the second in type $A_{2l}$ only, in the companion note on the letter \cite{pb-kostantnote} (hexagon:2611.01016v3; our arguments, unchecked by a specialist). The first holds in every type for $B$ the Borel subgroup defining the cyclic element: every Borel subgroup $B' \supset T'$ is opposite to $B$, and also to the opposite Borel subgroup $B^-$. It fails for an arbitrary Borel subgroup through $T$: in type $A_3$ a Borel subgroup through $T$ and one through $T'$ need not be opposite (Example~2.3 of Alderliefste \cite{pb-ald01515}, AI-produced and checked by no human, whose Theorem~A says all pairs are opposite exactly in types $A_{p-1}$, $p$ prime, $B_2$ and $G_2$; the example, and the failure for every composite $n$ (Proposition~2.2 there, negative half), are checked in Lean in \nolinkurl{Literature/RepresentationTheory/Alderliefste2612_01515OppositeBorels.lean} and \nolinkurl{Literature/RepresentationTheory/Alderliefste2612_01515Composite.lean}, and its type~$A$, all pairs opposite in $\mathrm{PGL}_n$ if and only if $n$ is prime, in \nolinkurl{Literature/RepresentationTheory/Alderliefste2612_01515Prime.lean}). Earlier versions of this note said the first question holds with both Borel subgroups chosen; that was wrong. It follows in a few lines from two published facts: $\operatorname{Lie} T'$ contains an element of $f + \mathfrak b$, $f$ a principal nilpotent element of $\mathfrak b^-$ \cite[Thm~6.7]{pb-kostant}, and a Borel subalgebra containing such an element is opposite to $\mathfrak b$, by an argument of Bălibanu \cite[Lemma~4.5]{pb-balibanu}, stated there for the Kostant slice but proved for $f + \mathfrak b$; in type~$A$ the element of $f + \mathfrak b$ is the inverse of the cyclic element, and the argument is the weighted shift above. We found no source stating the conclusion, and do not claim it is new. The second question has a negative answer in type $A_{2l}$: the outer automorphism of $\mathrm{PGL}_{2l+1}$ fixes no conjugacy class of quadruples, so no class is invariant and every quadruple has a trivial group of automorphisms. In every type of rank at least~$2$ (in type $A_1$ there is a single class), the quadruples with $B$ adapted to $T'$ and $B'$ a Coxeter Borel subgroup, whose chamber meets the Coxeter plane, form exactly two classes $D_\pm$, exchanged by the sign of $e_{-\theta}$, which a pinning does not fix; they are invariant under $\operatorname{Out}(G)$ in types $A_{2l+1}$, $D_4$, $D_5$ (by computation of the sign) and trivially in types $B$, $C$, $F_4$, $G_2$, and exchanged in type $A_{2l}$; invariance alone singles out no class, since in these types many classes are invariant. A computation in the adjoint representation (\nolinkurl{computations/kostant/kostant_quadruples.py}) recovers the letter's number of classes from $A_2$ to $A_6$ and for $D_4$, $D_5$.

\ideas For $A_2$ all $36$ pairs $(B, B')$ are opposite: the eigenvectors of $E'$ are the Fourier vectors $(1, \omega^k, \omega^{2k})$, and the standard flag is transverse to every flag they span. The general answer puts every $(B_0, B')$ in the open Bruhat cell, $B_0$ the Borel subgroup defining the cyclic element; not every $(B, B')$, already in type $A_3$. For the second question, the sign $\varepsilon$ with $\delta(e_{-\theta}) = \varepsilon e_{-\theta}$ for a pinned outer automorphism $\delta$ decides whether $D_+$ and $D_-$ are fixed or exchanged: it is $-1$ in type $A_{2l}$, $+1$ in type $A_{2l+1}$ (the diagram automorphism reverses an iterated bracket of length $r$, at the cost $(-1)^{r-1}$, checked numerically up to $r = 6$), and $+1$ for $D_4$ and $D_5$ by computation.

\leanst The count is checked in its arithmetic only: the announced number $\operatorname{card}(W)^2/(h\,z\,\varphi(h))$ is an integer for every simple type of rank at most $8$ and for $E_6$, $E_7$, $E_8$, $F_4$, $G_2$, and equals $1$, $2$, $4$, $12$ for $A_1$, $A_2$, $B_2$, $G_2$ (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/RepresentationTheory/Folder123Kostant.lean}{\nolinkurl{Grothendieck/RepresentationTheory/Folder123Kostant.lean}}). The first question is stated in Lean for $B$ the Borel subgroup defining the cyclic element, in types $A$ to $D$ in flag form, as \texttt{KostantOppositeTypeA}, \texttt{KostantOppositeTypeB}, \texttt{KostantOppositeTypeC} and \texttt{KostantOppositeTypeD} (\leanop{AbelianVarieties}): every complete flag stable under a cyclic element $E'$ with all $c_i \ne 0$ is opposite to the standard flag, in type~$D$ for the isotropic steps $k < n$. With both Borel subgroups varying it is stated in type~$A$ as \texttt{KostantAllPairsOppositeTypeA} and settled: for $n \ge 2$ it holds if and only if $n$ is prime (\texttt{kostantAllPairsOppositeTypeA\_iff\_prime}; GrothendieckArchivesProofs pull requests~126, 134 and~156, the prime case through Chebotarev's theorem that every square minor of the Fourier matrix of prime order is nonzero, proved after Frenkel), which is Theorem~A of Alderliefste \cite{pb-ald01515} in type~$A$; Kostant's conjugacy of the pairs of tori in apposition in $\mathrm{PGL}_n$ is proved too (pull request~157). Type~$A$ is proved for every $n$, by the argument above, as \texttt{kostantOppositeTypeA} (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/RepresentationTheory/Folder123KostantOpposite.lean}{\nolinkurl{Grothendieck/RepresentationTheory/Folder123KostantOpposite.lean}}), with no axiom beyond \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Types $C_n$, $B_n$ ($n \geq 1$) and $D_n$ ($n \geq 3$) are proved as \texttt{kostantOppositeTypeC}, \texttt{kostantOppositeTypeB} and, with the middle step, \texttt{kostantOppositeTypeD\_full} (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/RepresentationTheory/Folder123KostantClassical.lean}{\nolinkurl{Grothendieck/RepresentationTheory/Folder123KostantClassical.lean}}). The step from flags to Borel subgroups is proved on rational points in types $A$ to $D$: in $\mathrm{GL}_n$, $\mathrm{SO}_{2n+1}$, $\mathrm{Sp}_{2n}$ and $\mathrm{SO}_{2n}$, the stabiliser of a complete flag transverse to the standard one, self-orthogonal outside type~$A$, is opposite to the upper triangular Borel subgroup (\texttt{borel\_through\_torus\_isOpposite}, \texttt{kostantBorelOppositeTypeB}, \texttt{C}, \texttt{D}; \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/RepresentationTheory/Folder123KostantBorel.lean}{\nolinkurl{Folder123KostantBorel.lean}} and \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/RepresentationTheory/Folder123KostantBorelClassical.lean}{\nolinkurl{Folder123KostantBorelClassical.lean}}). Two facts stay hypotheses: that every Borel subgroup is the stabiliser of a complete flag, and, outside type~$A$, that the Borel subgroups through $T'$ are the stabilisers of the $E'$-stable flags (in type~$C$ one inclusion is proved). The exceptional types are not stated. Of the second question only the arithmetic of the negative answer in type $A_{2l}$ is proved (\texttt{outer\_fixes\_no\_class}, \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/RepresentationTheory/Folder123KostantOuter.lean}{\nolinkurl{Folder123KostantOuter.lean}}), the group theory staying hypotheses.

\settle The first question, for all quadruples, has a negative answer: in type $A_3$ a Borel subgroup through $T$ and one through $T'$ need not be opposite, and in type $A_{n-1}$ all pairs are opposite exactly when $n$ is prime (checked in Lean, above). For $B$ the Borel subgroup defining the cyclic element it is settled, if a specialist confirms the short argument of \cite{pb-kostantnote}. For the second: the sign $\varepsilon$ for $E_6$ and a uniform proof that $\varepsilon = 1$ outside type $A_{2l}$; a choice between $D_+$ and $D_-$ that does not depend on the sign of $e_{-\theta}$, if there is one; and a specialist's check of the description of $N(T) \cap N(T')$ on which the count and the computations rest.

\section{Topoi and stacks}

\begin{problem}[Are these two classifying topoi coherent?]\label{p:noncoh}
The theories of commutative rings with irreducible spectrum (nilradical prime) and of rings with zero-dimensional spectrum are geometric. The page says their classifying topoi, subtopoi of the coherent classifying topos of rings, are not coherent, their presenting topologies on affine schemes of finite type over $\mathbb Z$ not being quasi-compact. Is that right, and do these topoi have enough points?
\end{problem}

\src{\fac{161-2}, pp.~39, 41--42, \emph{Algèbre universelle}, inventory dating [c.~1963--1973]. Page~39: \q{Cette topologie n'est pas quasi-compacte}; page~42, margin: \q{topologie non cohérente ! A-t-elle assez de pts ??}; page~41, margin: \q{encore un topos non cohérent (bien que sous-topos d'un topos cohérent)}.}

\known Locally coherent toposes have enough points (Deligne, \cite[VI, 9.0]{pb-sga4}); these theories are geometric but, as presented, use the infinite disjunction hidden in \q{nilpotent}. We found neither non-coherence nor the existence of points stated for them, in Johnstone \cite{pb-elephant} or in Caramello's criteria for De Morgan classifying toposes, which take quotients of the theory of rings as examples \cite[\S5]{pb-caramello}. Alderliefste \cite{pb-ald04461} (AI-produced, checked by no person) proves that neither topos is even locally coherent, whatever the presentation. The topos of rings with prime nilradical is a presheaf topos in which only the initial object is quasi-separated; in the zero-dimensional topoi every quasi-compact object lies over $d \cdot 1 = 0$ for some integer $d > 0$. We checked its proofs line by line.

\ideas Non-coherence needs more than the presentation: one must show that no coherent axiomatisation exists, for instance by exhibiting a cover in the classifying topos with no finite subcover. For points, Barr's theorem gives a Boolean cover, not points; a model-theoretic argument, or an explicit set of local rings detecting the theory, is needed.

\leanst The first-order part is proved: neither the rings with prime nilradical, nor the rings of Krull dimension $\leq 0$, nor those of dimension~$0$ are the models, among commutative rings, of a first-order theory in the language of rings (\texttt{not\_isAxiomatizable\_nilradical\_isPrime}, \texttt{not\_isAxiomatizable\_krullDimLE\_zero}, \texttt{not\_isAxiomatizable\_ringKrullDim\_eq\_zero} in \leanop{TopoiStacksNoncoh}), by Łoś's theorem: the finite rings $D_n = \{(a, b) \in (\mathbb Z/2^{n+1})^2 \mid a \equiv b \bmod 2\}$ have prime nilradical and dimension~$0$, and their ultraproduct along a non-principal ultrafilter has neither property. So neither theory has the set-theoretic models of a coherent quotient of the theory of rings. This does not prove that the classifying topoi are not coherent for every presentation, and says nothing on points: geometric theories and their classifying topoi, coherent topoi and points of a topos are neither in Mathlib nor in the Stacks formalisation \cite{pb-axiomstacks}, which has morphisms of topoi only. The ring-theoretic part of Alderliefste \cite{pb-ald04461} (AI-produced, checked by no person) is proved in Lean (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Literature/CategoryTheory/Alderliefste2612_04461NilpotenceIndex.lean}{\nolinkurl{Literature/CategoryTheory/Alderliefste2612_04461NilpotenceIndex.lean}}): the finite rings $R_n = (\mathbb Z/2^n)[X, Y]/(X^2 + 1, Y^2 + 1)$ have prime nilradical, $X - Y$ and $X + Y$ have nilpotency index exactly $n + 1$ in $R_n$ (\texttt{sub\_pow\_eq\_zero\_iff}, \texttt{add\_pow\_eq\_zero\_iff}, \texttt{mem\_P\_not\_mem\_W}), and in a ring with prime nilradical $x^2 + 1 = 0 = y^2 + 1$ forces $x - y$ or $x + y$ to be nilpotent (\texttt{isNilpotent\_sub\_or\_isNilpotent\_add}); these are the facts by which the paper shows that $y(\mathbb Z[i]) \times y(\mathbb Z[i])$ is not quasi-compact, and the topos-theoretic steps are not formalised.

\settle For non-coherence, a specialist's check of Alderliefste \cite{pb-ald04461} (above). The question about points is answered (our argument, unchecked by a specialist): both theories are countable geometric theories over the signature of rings, with one axiom carrying a countable disjunction over the exponent of nilpotence, so their classifying topoi are sheaf topoi on countable syntactic sites with finite limits, for topologies generated by countably many sieves, and they have enough points by the theorem of Makkai and Reyes \cite[Thm~6.2.4]{pb-makkaireyes}; so has any intersection of countably many of the subtopoi of the folder's list.

\begin{problem}[Foliations and their quotient topoi]\label{p:fol}
Is there an equivalence between the category of pairs $(X, R)$, with $X$ a topological space and $R$ a local equivalence relation on $X$, locally open with locally connected fibres, and the category of triples $(X, \mathcal Y, f)$, with $f : \Top(X) \to \mathcal Y$ a locally open geometric morphism with locally connected and connected fibres to a \q{multiplicité topologique}, a $2$-category whose Hom-categories are discrete?
\end{problem}

\src{\fac{119}, pp.~144--145, dated \q{Mars 1986} on p.~144. Under \q{Th}: \q{On a $C \rightleftarrows C'$}, both arrows marked $\approx$. No proof. The conditions on $f$ read \q{(loct) ouvert, à fibres loc.\ connexes \emph{et} connexes}, the \q{et} underlined and the last word ending in \q{exes} with the stroke of the \q{connexes} before it (transcription of the facsimile, not checked by a reader; an earlier pass left the word partly illegible and suggested a simple connectedness of the fibres).}

\known SGA~4 IV, Exercise~9.8.3 j)--k), gives the functor $(X, R) \mapsto (\Top(X) \to \Top(X/R))$ \cite{pb-sga4}; Rosenthal states that the topos $\mathrm{sh}(X; r)$ exists for strictly open $r$ (Th.~3.9, proof in his thesis) and proves it is an étendue for strictly regular $r$ \cite{pb-rosenthal}; Kock and Moerdijk show that every étendue is of the form $\mathrm{sh}(M, r)$, construct the inverse $a \mapsto \mathrm{Lker}(a)$ and show the round trips are identities under simple connectedness or kernel-pair conditions \cite{pb-kockmoerdijk1992}, and study monodromy versus holonomy \cite{pb-kockmoerdijk1996}. We found no statement of an equivalence of categories. Alderliefste \cite{pb-ald04463} (AI-produced, checked by no person) proves, for local equivalence relations with a basis of connected open charts over sober spaces, that the invariant sheaves form a Grothendieck topos, then a topological étendue, if and only if they admit small coproducts, and classifies the resulting quotient morphisms; we did not check it.

\ideas The two functors are there; the problem is the right conditions on both sides so that they are mutually inverse, and which quotient topos the page means: the topos of $R$-invariant sheaves (sheaves on a monodromy groupoid) or the holonomy quotient, which Kock and Moerdijk distinguish.

\leanst Not stated. Mathlib has no geometric morphisms of topoi; the Stacks formalisation \cite{pb-axiomstacks} has them, but neither library has local equivalence relations and their quotient topoi, locally open and locally connected geometric morphisms, or étendues.

\settle A correct statement with proof, or Moerdijk's Zaragoza lectures \cite{pb-moerdijk1993}, which we could not read and where it might be.

\begin{problem}[Realising the symmetry invariant of a Picard stack]\label{p:pic}
Let $M$, $N$ be abelian sheaves on a topos, and ${}_2N$ the $2$-torsion of $N$. Is every homomorphism $M \to {}_2N$ the symmetry invariant of a Picard stack pinned by $M$ and $N$?
\end{problem}

\src{\fac{134-1}, p.~5, letter to Deligne, Lodève, 27 August 1974 (Breen's copy, forwarded by Deligne): \q{Je sais prouver (sauf erreur) que tout hom.\ $M \to {}_2N$ provient d'un champ de Picard convenable (épinglé par $M$, $N$) (a priori l'obstruction est dans $\Ext^3(X; M, N)$, mais un argument \q{universel} prouve qu'elle est nulle)}. No argument is written. On p.~6 the letter asks his own version of this problem: \q{Question : Le triangle exact (T) et la suite exacte (*) sont-ils connus par les compétences (Quillen, Breen, Illusie\dots) ? Connaissent-ils des variantes \q{supérieures} ?} (are they known to the experts, and do they know higher variants?). Grothendieck withdrew the vanishing in a letter to Breen of 5 February 1975 (IHÉS, fonds Grothendieck--Illusie, 1ILL21, p.~1; the copy of this letter in the appendix to \emph{Pursuing Stacks}, \fac{134-2}, p.~37, skips its beginning). He grants that Breen's scepticism about the exact sequence of the Deligne letter was founded, and accepts Breen's reading of the invariant as an $\Ext^2$ of a functor of $M$ (written $X(M)$) into $N$. He keeps an obstruction homomorphism $\operatorname{Hom}(M, {}_2N) \to \Ext^3(M, N)$, found by a geometric route, and the reduction to the universal case, $M = N$ the universal sheaf of $\mathbb F_2$-vector spaces, which he calls correct; but the vanishing of $\Ext^i(M, N)$ for $i \ge 1$ in that case came, he writes, from a \q{calcul complètement canulé}.}

\known Strict Picard stacks are classified by $\Ext^2$ (Deligne, \cite[XVIII, 1.4]{pb-sga4}); Breen classifies Gr-stacks by $H^3$ and gives the universal coefficient spectral sequence $\Ext^p(H_q(B), A) \Rightarrow H^{p+q}(B, A)$ \cite[\S6]{pb-breen1999}. No printed source we found states the realisation, or refutes it on a topos. F.~Alderliefste (AI-produced, checked by no person) answers it in the negative, first in an unpublished note, in the universal case of the last paragraph. Realising $\mathrm{id}_M$ for a sheaf $M$ of $\mathbf F_2$-vector spaces forces a flat $\mathbb Z/4$-lift of $M$. No such lift exists for the universal sheaf of $\mathbf F_2$-vector spaces (already on the full subcategory $\{0, \mathbf F_2, \mathbf F_2^2\}$), for $\mathbb G_a$ over affine $\mathbf F_2$-bases, or for a representation of $(\mathbb Z/2)^3$ on $\mathbf F_2^4$. We checked these steps. The published paper, \cite{pb-ald04459}, gives a different example, a symmetry on $\mathbb P^1$ over $\mathbf F_2$ that is realisable locally but not globally; we did not check it.

\ideas Two sketches disagree. The reading realises the invariant by hand for $M$ free, on the split stack $M \times BN$ with an antisymmetric form $b$ such that $b(e_i, e_i) = q(e_i)$, and passes to general $M$ through a resolution. We doubt that step, which we have not checked: the construction depends on a basis. On the classifying topos of abelian groups, a Picard stack pinned by the generic group $U$ and $U/2U$, with the projection as invariant, would make Moore spectra truncated above $\pi_1$ functorial in finitely presented abelian groups; but the stable Moore-space category on finitely generated groups is a non-split linear extension, split on cyclic groups \cite[Rem.~1.5.5]{pb-baues}. If that translation is right, the obstruction does not vanish universally. The letter of 1975 agrees with the second sketch on one point: the \q{universal} argument of 1974 rested on a miscalculation. It does not say whether the obstruction is non-zero. The statement does hold over a point and for $M$ constant and free.

\leanst Not stated. Mathlib has $\Ext$ in abelian categories but no stacks on a topos; neither it nor the Stacks formalisation \cite{pb-axiomstacks} has Picard stacks and their symmetry invariant. Lemma~3.5 of Alderliefste's unpublished note (AI-produced, checked by no person), on which its counterexample for $(\mathbb Z/2)^3$ rests, is proved in Lean (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Literature/CategoryTheory/Alderliefste2612_04459SymmetryLift.lean}{\nolinkurl{Literature/CategoryTheory/Alderliefste2612_04459SymmetryLift.lean}}): the representation of $(\mathbb Z/2)^3$ on $\mathbf F_2^4$ has no lift to $\mathrm{GL}_4(\mathbb Z/4)$ (\texttt{no\_commuting\_involutive\_lift}, \texttt{no\_hom\_lift}), while any two of its generators do lift; the passage from a Picard stack realising $\mathrm{id}_M$ to a flat $\mathbb Z/4$-lift is not formalised, nor the example of Alderliefste \cite{pb-ald04459}.

\settle The obstruction $\operatorname{Hom}(M, {}_2N) \to \Ext^3(M, N)$ computed in a universal case: the identity of the universal sheaf of $\mathbb F_2$-vector spaces, to which the letter of 1975 reduces, or the differential $\operatorname{Hom}(M/2, N) \to \Ext^3(M, N)$ of the universal coefficient spectral sequence on the classifying topos of abelian groups. Since the 1974 argument is withdrawn, a non-zero value there would answer the problem in the negative.

\begin{problem}[Morphisms of ramification domains are fully faithful]\label{p:domram}
Over a scheme $S$, a \q{domaine de ramification} is a stack of multigaloisian categories over the étale site of $S$ with a continuous geometric realisation into relative schemes, subject to the axioms R1--R4 of page~190 (pp.~190--193). For a domain $(R, r)$ defined by a scheme $Z$ with a finite group $G$ of operators, is $\operatorname{Hom}((R, r), (R', r'))$ equivalent to the category of pairs $(P', \alpha)$, $P'$ a galoisian object of $R'_S$ of group $G$ and $\alpha$ a $G$-isomorphism $r'(P') \simeq Z$, so that every homomorphism of domains is fully faithful?
\end{problem}

\src{\fac{29}, p.~197, \emph{Groupe fondamental [autour de SGA~4 et SGA~7]}, inventory dating 1959--1969: Proposition~6, stated without proof, with the corollary \q{nécessairement pleinement fidèle}. The axiom R2 of pp.~190--193 is itself not verified by the edition. Earlier in the folder (p.~24) he notes where removing the auxiliary choices leads: \q{il semble qu'on soit infailliblement conduit à prendre comme catégorie [\dots] la catégorie [\dots] elle-même qu'on se propose de construire et d'étudier !}, comparing it with sites and their topoi.}

\known Nothing found. Tonini's work on stacks of ramified Galois covers \cite{pb-tonini2013,pb-tonini2017} is where an equivalent statement would sit; neither surfaced in our search, which is not the same as their not containing it. Alderliefste \cite{pb-ald04464} (AI-produced, checked by no person) proves the corollary directly, without reducing to $(Z, G)$: a left exact functor compatible with the realisations, between domains satisfying R2, is bijective on subobjects and hence fully faithful. We checked this. It proves Proposition~6 when $Z \to S$ is quasi-compact or the target satisfies R3, hence under R1--R4. It also shows that Proposition~6 fails under R1, R2 and R4 alone, for $Z = \coprod \operatorname{Spec} \mathbb C$ and $G = 1$. We checked the example, not the general classification.

\ideas The corollary says that a ramification domain maps into another only as a subdomain. The proof should reduce to the case $(R, r)$ given by $(Z, G)$, where a morphism is determined by the image of the universal $G$-torsor.

\leanst Not stated: neither Mathlib nor the Stacks formalisation \cite{pb-axiomstacks} has stacks of multigaloisian categories over the étale site, and the axioms R1--R4 themselves are not verified by the edition. The criterion that Alderliefste \cite{pb-ald04464} (AI-produced, checked by no person) uses is Grothendieck's own, in the Proposition of p.~216 of the same folder: (ii) an exact functor $u$ between multigaloisian categories is fully faithful if and only if, for every $X$, $Y \mapsto u(Y)$ is a bijection from the subobjects of $X$ onto those of $u(X)$. Its direction $\Leftarrow$ is proved in Lean for any functor preserving finite limits out of a category with finite limits (\texttt{full\_of\_bijective}, \texttt{fullyFaithful\_of\_bijective}, \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Literature/CategoryTheory/Alderliefste2612_04464SubobjectFullyFaithful.lean}{\nolinkurl{Literature/CategoryTheory/Alderliefste2612_04464SubobjectFullyFaithful.lean}}), with faithfulness and conservativity from injectivity alone; Proposition~6 itself is not stated.

\settle A proof of Proposition~6 from R1--R4, or a reference; a check of the classification of Alderliefste \cite{pb-ald04464}.

\section{Moduli of curves and Galois actions}

\begin{problem}[The Galois image, seen on one curve]\label{p:gal}
Let $X$ be an anabelian curve over a field $K$ of finite type over $\mathbb Q$, and $\hat\Pi_1(X, I)$ its profinite fundamental groupoid on a finite set $I$ of base points. The page lists necessary conditions for a vertex-fixing automorphism $\Theta$ of $\hat\Pi_1(X, I)$ to come from $\Gal(\bar K/K)$: it lifts to $\hat\Pi_1(X', I')$ for every finite étale cover $X'$ of $X$ defined over $K$; it preserves the kernels of $\hat\pi_1(X', x') \to \hat\pi_1(Y, f(x'))$ for every $K$-morphism $f : X' \to Y$; it is compatible with morphisms between covers; and it satisfies the loop condition at the cusps with a single multiplier. Are these conditions sufficient?
\end{problem}

\src{\fac{142}, pp.~94--95, 98--101, \emph{Action de Galois sur Teichmüller}, inventory dating [from 1978]. Page~95 conjectures the conditions sufficient \q{lorsque $X$ est (disons) une courbe algébrique anabélienne, avec $K$ extension de type fini de $\mathbb Q$}; page~99 calls the loop condition \q{sûrement la plus importante de toutes, de très loin !}. Pages~98--99 are largely illegible.}

\known Ihara's question and the Oda--Matsumoto conjecture characterise the Galois group as the automorphisms of the geometric fundamental group functor on all varieties compatible with all morphisms; Pop proved it in that form, and finite tripod variants, built from varieties of dimension greater than one with finitely many dominant rational maps to $\mathbb P^1 \smallsetminus \{0,1,\infty\}$ \cite[Def.~2.2, Th.~2.9]{pb-pop2019}. Hoshi--Mochizuki and others give injectivity for a single hyperbolic curve; Collas proposes a combinatorial model $GT^{NF}$ as a candidate for $G_{\mathbb Q}$, left to forthcoming work \cite[\S4.3.3]{pb-collas}. We found no characterisation attached to one curve and its covers, with base points and the inertia condition.

\ideas Pop's variants need a base of dimension greater than one, so they do not cover the covers of one curve; that is what the page's loop condition at the cusps would have to supply. Here \q{anabelian curve} is the page's word for a hyperbolic curve.

\leanst Not stated. Mathlib has Galois categories and fibre functors, and the Stacks formalisation \cite{pb-axiomstacks} pieces of the étale fundamental group, but neither has the profinite fundamental groupoid on several base points with its functoriality in finite étale covers, hyperbolic curves with their cusps, or the outer Galois action.

\settle A proof of sufficiency, a counterexample, or a published variant that implies it.

\begin{problem}[The deleted neighbourhood of a normal crossings divisor]\label{p:nc}
Let $X$ be a smooth complex analytic space (or orbifold) with a normal crossings divisor $\Theta$, and $V^*_{\Theta,X}$ the deleted tubular neighbourhood of $\Theta$. Is $V^*_{\Theta,X}$ the homotopy colimit of the semi-simplicial system of deleted tubular neighbourhoods of the strata of the unfolding of $\Theta$, so that its fundamental groupoid is the amalgamated sum $\tilde\Pi_1 \leftarrow \tilde\Pi_{2,1} \rightarrow \tilde\Pi_2$ of the groupoids of the torus bundles over the open strata of codimension $1$ and $2$? And hence the same for $\Pi_1(X \smallsetminus \Theta)$ whenever $X \smallsetminus \Theta$ and its end have equivalent fundamental groupoids?
\end{problem}

\src{\fac{147}, pp.~148--151, \emph{Structure à l'infini des $M_{g,\nu}$}. The folder is undated; the inventory dates its group (141--149) [from 1978]--1983. We date it to the winter of 1982--1983, because its formalism is the one Grothendieck describes to Illusie in a letter of 22--25 January 1983 (IHÉS, fonds Grothendieck--Illusie, 1ILL35, p.~27) and in a \emph{rapport d'activité} of which he sent Illusie a copy on 29 March 1983 (1ILL41, p.~4; copy in \fac{119}, pp.~141--142). Page~149 states a \q{Th.\ de recollement} as an equivalence of topoi and corrects it at once: \q{en fait, c'est une équivalence d'homotopie}. Pages~150--151 give the corollaries, with a purity argument for neglecting the strata of codimension~$3$. No proof is written.}

\ctx The folder describes the boundary of $\overline M_{g,\nu}$ by stable graphs, lists the strata of modular dimension at most~$2$, and writes on its p.~29 (archive p.~59) that a more or less complete understanding of the discrete $\pi_1$ in these small cases \q{donnera la clef pour une compréhension complète dans le cas général}: the two-level principle of the Teichmüller tower, about a year before the \emph{Esquisse d'un programme}. Applied to $X \smallsetminus \Theta = M_{g,\nu}$, the corollaries would express the mapping class group through the strata of codimension $1$ and~$2$; that application is the reading's, not the page's.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.8,line cap=round,every node/.style={font=\small}]
  \coordinate (a) at (0,0); \coordinate (b) at (2.2,0); \coordinate (c) at (4.2,0); \coordinate (d) at (-1.2,-1);
  \draw (a) -- (b) -- (c); \draw (a) -- (d);
  \draw (a) .. controls (-0.6,1.2) and (0.6,1.2) .. (a);
  \draw (c) .. controls (3.6,1.2) and (4.8,1.2) .. (c);
  \node at (1.1,0) {$\times$}; \node at (4.2,0.92) {$\times$};
  \foreach \p in {a,b,c,d} \fill (\p) circle (2pt);
  \node[below,font=\small] at (1.5,-1.3) {$G$};
\end{tikzpicture}\qquad\qquad
\begin{tikzpicture}[scale=0.8,line cap=round,every node/.style={font=\small}]
  \coordinate (a) at (0,0); \coordinate (b) at (2.2,0); \coordinate (c) at (4.2,0); \coordinate (d) at (-1.2,-1);
  \draw (a) -- (d); \draw (b) -- (c);
  \draw (a) .. controls (-0.6,1.2) and (0.6,1.2) .. (a);
  \draw (a) -- (0.8,0); \draw (b) -- (1.4,0);
  \draw (c) -- (3.8,0.8); \draw (c) -- (4.6,0.8);
  \foreach \p in {(0.8,0),(1.4,0),(3.8,0.8),(4.6,0.8)} \draw[fill=white] \p circle (2pt);
  \foreach \p in {a,b,c,d} \fill (\p) circle (2pt);
  \node[below,font=\small] at (1.5,-1.3) {$G'$};
\end{tikzpicture}
\caption{Cutting a stable graph, after a sketch of \fac{147}, p.~97. Vertices are components of the curve, edges are its nodes, a loop is a node of one component with itself. Cutting at the crossed edges separates each of those nodes into two points (white), which become marked points, legs, of the components that carried them; $G'$ is the graph of the partial normalisation. The page draws the new legs as small closed loops.}\label{fig:cut}
\end{figure}

\known The two-level principle for the discrete tower was proved by Hatcher, Lochak and Schneps \cite{pb-hls}. For the general gluing statement, the places to look are the real oriented blow-up and the Kato--Nakayama space of the log structure, whose boundary is a torus-bundle model of the deleted neighbourhood, and Looijenga's and Boggi's work on the boundary of $\overline M_{g,n}$. We did not find the statement in this form.

\ideas The purity step reads: removing a subset of real codimension at least~$3$ does not change $\pi_1$. For $M_{g,\nu}$, the hypothesis of the last corollary (end and interior with the same $\Pi_1$) should follow from the simple connectivity of the curve complex (Harer).

\leanst Not stated: neither Mathlib nor the Stacks formalisation \cite{pb-axiomstacks} has complex analytic spaces and orbifolds, normal crossings divisors and their unfolding, tubular neighbourhoods, homotopy colimits of spaces, or fundamental groupoids of stratified spaces.

\settle A reference for the gluing theorem, or a proof, and the check of the hypothesis for $M_{g,\nu}$.

\section{Pseudoline arrangements}\label{sec:pseudo}

A pseudoline arrangement in the real projective plane (at least three pseudolines, not all through one point) is \emph{bigonal along} one of its pseudolines $D$ when $D$ carries exactly two vertices of the arrangement, so that every other pseudoline meets $D$ at one of them. In the page's notation, $\mathrm{II}_4$ is four pseudolines in general position, $\mathrm{II}_5$ five in general position, $\mathrm{II}'_{3,2}$ a pencil of three and a pencil of two without the line joining their centres, and $\mathrm{III}_6$ the complete quadrangle (the six lines joining four points, no three collinear); Figure~\ref{fig:pseudo} draws all four.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.62,line cap=round]
  \draw[black!25] (0,0) rectangle (4,3);
  \draw (0,1.54) -- (4,2.065);
  \draw (1.163,0) -- (3.467,3);
  \draw (1.602,3) -- (1.995,0);
  \draw (0.622,3) -- (4,0.405);
  \node[below,font=\small] at (2,0) {$\mathrm{II}_{4}$};
\end{tikzpicture}\qquad\qquad
\begin{tikzpicture}[scale=0.62,line cap=round]
  \draw[black!25] (0,0) rectangle (4,3);
  \draw (0,1.95) -- (4,1.95);
  \draw (0,0.603) -- (3.298,3);
  \draw (1.039,0) -- (2.014,3);
  \draw (1.039,3) -- (2.014,0);
  \draw (0,2.397) -- (3.298,0);
  \node[below,font=\small] at (2,0) {$\mathrm{II}_{5}$};
\end{tikzpicture}

\medskip
\begin{tikzpicture}[scale=0.62,line cap=round]
  \draw[black!25] (0,0) rectangle (4,3);
  \draw (0.825,0) -- (1.575,3);
  \draw (0.825,3) -- (1.575,0);
  \draw (1.2,0) -- (1.2,3);
  \draw (0,0.66) -- (4,1.86);
  \draw (0,2.34) -- (4,1.14);
  \fill (1.2,1.5) circle (1.6pt);
  \fill (2.8,1.5) circle (1.6pt);
  \node[left,inner sep=1.5pt,font=\scriptsize] at (1.2,1.5) {$P$};
  \node[right,inner sep=1.5pt,font=\scriptsize] at (2.8,1.5) {$Q$};
  \node[below,font=\small] at (2,0) {$\mathrm{II}'_{3,2}$};
\end{tikzpicture}\qquad\qquad
\begin{tikzpicture}[scale=0.62,line cap=round]
  \draw[black!25] (0,0) rectangle (4,3);
  \draw (0,0.5) -- (4,0.5);
  \draw (0.159,0) -- (2.205,3);
  \draw (0,0.267) -- (4,2.133);
  \draw (1.795,3) -- (3.841,0);
  \draw (0,2.133) -- (4,0.267);
  \draw (2,0) -- (2,3);
  \fill (0.5,0.5) circle (1.6pt);
  \fill (3.5,0.5) circle (1.6pt);
  \fill (2,2.7) circle (1.6pt);
  \fill (2,1.2) circle (1.6pt);
  \node[below left,inner sep=1.5pt,font=\scriptsize] at (0.5,0.5) {$P_1$};
  \node[below right,inner sep=1.5pt,font=\scriptsize] at (3.5,0.5) {$P_2$};
  \node[above,inner sep=1.5pt,font=\scriptsize] at (2,2.7) {$P_3$};
  \node[right,inner sep=1.5pt,font=\scriptsize] at (2,1.2) {$P_4$};
  \node[below,font=\small] at (2,0) {$\mathrm{III}_{6}$};
\end{tikzpicture}

\medskip
\caption{The four arrangements of the dichotomy, drawn with straight lines in an affine chart chosen so that every crossing is visible. In $\mathrm{II}'_{3,2}$ the line $PQ$ is absent; in the complete quadrangle $\mathrm{III}_6$ the six lines join $P_1,\dots,P_4$, and the triangle $P_1P_2P_3$ has every other line through one of its vertices.}\label{fig:pseudo}
\end{figure}

An arrangement is \emph{bigon-free} when none of its pseudolines is bigonal; since pencils are excluded, this means that every pseudoline carries at least three vertices. Four pseudolines are in \emph{general position} when no three of them pass through one point. The page's boxed dichotomy, which this note listed as an open problem until 26 October 2026, has a short proof, and so does the numbering lemma of page~28; we record them here.

\begin{proposition}[Grothendieck, \fac{80}, pp.~20, 24, 28; the proof is ours]
A bigon-free arrangement $\mathcal A$ either is $\mathrm{II}_4$ or contains $\mathrm{II}_5$, $\mathrm{II}'_{3,2}$ or $\mathrm{III}_6$; and its pseudolines can be numbered $D_1, \dots, D_n$, starting from a $\mathrm{II}_4$ or a $\mathrm{III}_6$, so that every partial arrangement $\{D_1, \dots, D_i\}$, $i \ge 4$ (resp.\ $i \ge 6$), is bigon-free.
\end{proposition}

\begin{proof}
\emph{Four pseudolines in general position.} $\mathcal A$ is not a near-pencil, since each pencil line of a near-pencil carries only the centre and its point on the transversal; so it has a simple crossing $p = a \cap b$ \cite[Th.~3.6]{pb-kellyrottenberg}, see also \cite[Th.~1.3]{pb-bokowskipokora}. Since $a$ is not bigonal it carries vertices $q_1, \dots, q_k$ besides $p$, with $k \ge 2$. Take $c \ne a$ through $q_i$ and $d \ne a$ through $q_j$, $i \ne j$. Then $\{a, b, c, d\}$ is in general position as soon as $c \cap b \ne d \cap b$: indeed $c, d$ miss $p$, meet $a$ at different points, and $c \cap d$ lies neither on $a$ nor on $b$. If this fails for every choice, all these pseudolines meet $b$ at one point $r$; two pseudolines meet only once, so each $q_i$ lies on $a$ and on a single other pseudoline $c_i$, all through $r$, and every pseudoline meets $a$ at $p$ or at some $q_i$. Then $\mathcal A = \{a, b, c_1, \dots, c_k\}$ and $b$ carries only $p$ and $r$, so it is bigonal, which is excluded.

\emph{The dichotomy.} Let $Q \subset \mathcal A$ be four pseudolines in general position, and $\ell \in \mathcal A \smallsetminus Q$. If $\ell$ passes through none of the six vertices of $Q$, then $Q \cup \{\ell\}$ is a $\mathrm{II}_5$; if through exactly one, a $\mathrm{II}'_{3,2}$. Otherwise $\ell$ passes through exactly two, which must be an opposite pair $\{x \cap y, z \cap w\}$ of the quadrilateral $Q = \{x,y,z,w\}$ (two vertices on a common side would force $\ell$ to be that side). Call such an $\ell$ a diagonal of $Q$; there are at most three. If $\mathcal A$ contains neither $\mathrm{II}_5$ nor $\mathrm{II}'_{3,2}$, then $\mathcal A$ is $Q$ plus some diagonals. One diagonal alone would be bigonal; two diagonals together with $Q$ form a $\mathrm{III}_6$ (the four triple points are the vertices of the quadrangle and the six pseudolines its sides); with three, $\mathcal A$ contains a $\mathrm{III}_6$ again.

\emph{The numbering.} Adding pseudolines never removes a vertex from a pseudoline already there, so it suffices that each pseudoline, when added, meets the earlier ones in at least three points. A pseudoline meets the six sides of a $\mathrm{III}_6$ in at least three points: its vertices have multiplicity at most three, and two triple points share a side, so two vertices cover at most five sides. So if $\mathcal A \supseteq \mathrm{III}_6$, start there and add the rest in any order. Otherwise $\mathcal A$ contains at most one diagonal $\delta$ of $Q$: start from $Q$, add every pseudoline other than $\delta$ (each meets $Q$ in at least three points), and add $\delta$ last, when it has all its vertices in $\mathcal A$, at least three.
\end{proof}

This agrees with a computer enumeration of all arrangements of at most nine pseudolines (\nolinkurl{computations/bigon}). The dichotomy is also checked in Lean for combinatorial maps (generalised maps of Euler characteristic~$1$ whose flags are labelled by the pseudolines; \href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/Combinatorics/Folder80Maps2.lean}{\nolinkurl{Grothendieck/Combinatorics/Folder80Maps2.lean}}, \texttt{map\_dichotomy}); so is the numbering lemma, as \texttt{numberingLemma} (\href{https://github.com/Commutator-IO/GrothendieckArchivesProofs/blob/main/Grothendieck/Combinatorics/Folder80Numbering.lean}{\nolinkurl{Grothendieck/Combinatorics/Folder80Numbering.lean}}), a proof of the proposition \texttt{NumberingLemma} of \leanop{Pseudolines} with no axioms beyond \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}; and the passage from a topological arrangement to its map is not formalised. We have not found the statement in print; it is elementary, and probably folklore among people who work on arrangements. The proof, the ordering and the Lean formalisation are written up in the companion paper \cite{pb-bigonnote}.

\section{A statement the literature has largely settled}\label{sec:etrec}

One statement of the notes is kept although most of it is now in print. It comes from the pages on reconstruction, next to the section conjecture, and what remains open is the general case Grothendieck states.

\begin{problem}[Does the étale topos remember the scheme?]\label{p:etrec}
Let $S$ be a locally noetherian scheme. Is the functor $X \mapsto X_{\mathrm{et}}$, from reduced $S$-schemes locally of finite presentation to topoi over $S_{\mathrm{et}}$, faithful, in the sense that $f_{\mathrm{et}} \simeq g_{\mathrm{et}}$ over $S_{\mathrm{et}}$ forces $f = g$? And is it fully faithful, on geometric morphisms that send closed points to closed points (a restriction the page does not make, and without which the statement fails, see below), once the universal homeomorphisms are inverted? Grothendieck suspects that characteristic $0$ is the right setting.
\end{problem}

\src{\fac{149}, pp.~50--51, undated (the group \emph{Autour de La Longue Marche} is dated [from 1978]--1983 by the inventory). Page~51 states the functor as \q{1-faithful} (the word \q{pleinement} is written and struck; the reading is to be checked on the facsimile), explains it by the parenthesis above, and adds that it is \q{peut-être} fully faithful in the category of fractions obtained by inverting the universal homeomorphisms; the margin reads \q{$S$ de car.~0\,?}. Page~50 ends on the same category of fractions, at the close of the programme of reconstructing smooth schemes over finitely generated fields from their profinite fundamental groups.}

\ctx The page gives no argument: the statement is presented as suggested by the reflections before it, on the \q{conjecture fondamentale} of p.~47, whose case of a point is the section conjecture (Conjecture~\ref{c:sec}). A universal homeomorphism induces an equivalence of étale topoi \cite[Tag 04DZ]{pb-stacks}, which is why it has to be inverted. For topological spaces the analogous statement is classical: a sober space is recovered from its topos of sheaves \cite[\S1.1.2 and Remark~1.1.28]{pb-caramello2018}, \cite[Part~C1]{pb-elephant}; the question is the étale analogue for schemes. The page does not say which morphisms of topoi are allowed; the closing sentence, on the automorphisms of a proper curve over a finite extension of $\mathbb Q$, is the form in which the statement meets the Grothendieck conjecture.

\known Voevodsky \cite{pb-voevodsky1990} proves that, for $k$ finitely generated of characteristic $0$ and $X$ normal of finite type, the morphisms $X \to Y$ correspond bijectively to the pinned morphisms of étale topoi (as restated in \cite{pb-chw}; we have not opened the paper). Carlson, Haine and Wolf \cite{pb-chw}, in a 2024 preprint, prove it for $k$ finitely generated and infinite: finite-type $k$-schemes, with the universal homeomorphisms inverted, embed fully faithfully into topoi over $k_{\mathrm{et}}$ with pinned morphisms (Theorem~0.1), which reconstructs the seminormal schemes in characteristic $0$ and the perfections in characteristic $p$. They attribute the statement to Grothendieck's letter to Faltings. Faithfulness alone holds for $S$ quasi-compact quasi-separated (Jacobson, for pinned morphisms), $X$ and $Y$ topologically of finite type over $S$, and $X$ reduced with reduced fibres (Theorem~3.9, Corollary~3.10). Their examples show why the restrictions are needed: without pinned morphisms the statement fails already over a finitely generated field of characteristic $0$ (Example~2.30), and over an algebraically closed field of characteristic $0$ smooth proper curves of the same genus have equivalent étale topoi (Example~2.31). Berens \cite{pb-berens} treats fields finitely generated over $\mathbb F_p(t)$ independently (2025; we read the abstract only).

\ideas None on the page. For the proofs in print, \cite{pb-chw} uses h-descent, de~Jong's alterations and Voevodsky's argument, and records that the step which fails over a finite field is its Proposition~6.22.

\leanst The faithfulness is stated in Lean as \texttt{EtaleToposFaithful}, and over a base of characteristic~$0$, as the margin asks, as \texttt{EtaleToposFaithfulCharZero} (\leanop{EtaleTopos}), with the inverse images of étale sheaves of sets of the Stacks formalisation \cite{pb-axiomstacks}, a $2$-isomorphism over $S_{\mathrm{et}}$ being a natural isomorphism of inverse images compatible with the base; not proved. The full faithfulness is not stated: neither library has the category of fractions inverting the universal homeomorphisms, nor closed points of a topos, nor pinned morphisms.

\settle The general case: a base $S$ that is not a finitely generated field (finite fields, $\operatorname{Spec}\mathbb Z$, Dedekind schemes, noetherian bases); locally of finite presentation instead of finite type; faithfulness when the fibres are not reduced; seminormal sources without the condition $S_2$, where the method needs a torsion condition on $\operatorname{Pic}(X)$ that \cite{pb-chw} leaves open (its footnote~1); and a form without the pinning, with another notion of morphism.

\section{The large conjectures, and how the notes approach them}\label{sec:big}

The problems above, apart from Problem~\ref{p:etrec}, may not be in the literature. Seven conjectures of the notes are, under Grothendieck's name, and the companion paper lists where each first appears in the fonds \cite{pb-huacicm}. This section reads the same pages for how he meant to prove them. For each conjecture it gives the statement in today's form, the pages, a draft of the route the pages take, where the route stops, and what is known now. The drafts are the edition's, made from the transcriptions with a language model. They report what the pages do, and say so when a step comes from the modernised reading instead. None of the seven is solved here, and no route is complete on the page.

\begin{bigconj}[The standard conjectures]\label{c:std}
Let $X$ be smooth projective of dimension $n$ over an algebraically closed field, with a Weil cohomology $H$ and the Lefschetz operator $L$ of an ample class. \emph{Lefschetz type}: the inverse of $L^{n-i} : H^i(X) \to H^{2n-i}(X)$ is induced by an algebraic correspondence. \emph{Hodge type}: on the primitive algebraic classes of $H^{2i}(X)$, $2i \le n$, the form $(-1)^i \langle L^{n-2i}x, x\rangle$ is positive definite.
\end{bigconj}

\src{\fac{14}, pp.~43--46, letter to Serre of 27 August 1965, printed in their correspondence; \fac{14}, pp.~105--113; \fac{16}, pp.~32--54, with letters to Coates (pp.~43--49), inventory dating 1966--1967; \fac{12}, pp.~158--166; \fac{15}, p.~169.}

\entry{The route.} The 1965 letter fixes the order of the argument. A Lefschetz condition on cycles gives a Künneth formula for cycles, hence characteristic polynomials of algebraic endomorphisms with integer coefficients, hence the Weil conjectures except the absolute values of the eigenvalues; the positivity gives the absolute values, and the two together make the motives semisimple. He says he can derive the full Lefschetz condition from a weak, restriction-type one, provided it holds over base fields that are not algebraically closed. Folder~16 then sets up an induction along hyperplane sections $\varphi : Y \hookrightarrow X$. The identity $\Lambda_Y = \varphi^*\Lambda_X^2\varphi_*$ (p.~39) gives $C(X) \Rightarrow C(Y)$, with $C$ the Lefschetz-type conjecture; conversely, \q{Moyennant $C(Y)$, $C(X)$ équivaut à la condition} that $\Lambda_X\varphi_*$ be algebraic (p.~41), which is the Lefschetz condition on $X \times Y$ in the critical degree only. Iterating down a chain of sections reduces $C$ for all varieties to that critical condition for all varieties (pp.~44--45); Problem~\ref{p:lef} is the next step, which splits the critical condition into two one-sided ones (p.~49). A letter to Coates gives a second reduction (pp.~47--48): $C(X)$ follows from integral characteristic polynomials and the existence of \emph{some} algebraic isomorphism $H^{2n-i} \to H^i$, by Cayley--Hamilton. For positivity the route goes through algebras: the rings $\operatorname{End}(h^i(X))$ should carry a positive involution, hence be semisimple, hence the motives form a semisimple abelian category (\fac{12}, p.~158; \fac{16}, p.~48); and one line proposes \q{Positivité à la Hodge en se ramenant à des questions de diviseurs} by induction (\fac{15}, p.~169).

\entry{Where it stops.} The letter of 1965 misses a way of moving a cycle to infinity in the affine complement $X \smallsetminus Y$, which the weak-to-full step needs. The letter to Coates says of the induction: \q{Thus the main problems arise already for 1-cycles on threefolds} (\fac{16}, p.~46). The 1965 conditions are stated modulo algebraic equivalence, and in that form they are false (Griffiths), as the modernised reading notes. For positivity there is only the one line of folder~15.

\entry{Today.} Open in general. The Lefschetz type is known for curves, surfaces and abelian varieties \cite{pb-kleiman1968}, and the Hodge type in characteristic~$0$ by the Hodge--Riemann relations. Over $\mathbb C$, Arapura proves the Lefschetz type for every variety motivated by curves or surfaces in André's sense, among them uniruled threefolds and unirational fourfolds \cite[Cor.~4.3]{pb-arapura}, and for Hilbert schemes of points on a surface and moduli spaces of stable bundles on a curve, under the conditions stated there \cite[Cor.~7.2, 7.5]{pb-arapura}. Beilinson shows that in characteristic~$0$ the standard conjectures follow from the existence of a motivic $t$-structure \cite[\S1.4--1.5]{pb-beilinson}, and that over $\mathbb C$ they are equivalent to a weak form of Suslin's conjecture on Lawson homology \cite[\S2.2, Prop.]{pb-beilinson}. One step of his proof, over $\mathbb C$ with rational coefficients, is the reduction of the letter to Coates: if for each $i > 0$ some correspondence $c$ induces an isomorphism $H^{n+i} \to H^{n-i}$, the Lefschetz type holds, the inverse of $L^i$ being $f(A)\,c$ for $A = c \circ L^i$ and a polynomial $f$ with $f(A)A = 1$ on $H^{n-i}$ \cite[\S2.3, proof of (b)]{pb-beilinson}. Deligne proved the Weil conjectures without them. An OpenAI preprint of 6 October 2026, not peer-reviewed and not formalised, announces the Hodge conjecture for complex abelian varieties with complex multiplication and deduces the Hodge type for abelian varieties in every characteristic \cite{pb-openaimath}.

\begin{bigconj}[The generalised Hodge conjecture, in its $\ell$-adic form]\label{c:hodge}
For $X$ smooth projective, the coniveau filtration $\mathrm{Filt}^j H^i(\bar X, \mathbb Q_\ell)$, made of the classes that vanish on the complement of a closed subset of codimension $\ge j$, is the realisation of the largest sub-motive of $h^i(X)$ of level $\le i - 2j$.
\end{bigconj}

\src{\fac{12}, pp.~2--3, 41--42, 52--54, inventory dating 1964--[c.~1971]; \fac{36}, pp.~12, 16. The pages do not name the conjecture; the name is the reading's.}

\entry{The route.} Page~3 states the expected equality and draws its consequence, granting resolution of singularities and the standard conjectures \q{(conséquence de la résolution et des conjectures standard)}: the dimensions of the $\mathrm{Filt}^j H^i$ are independent of $\ell$, since traces of motivic endomorphisms are rational and independent of~$\ell$ (pp.~29--30). One inclusion comes from the coniveau spectral sequence, read at $E_1$: for $X$ smooth projective the classes supported in codimension $p$ are Gysin images, of level $\le n - 2p$ (p.~41). For the level itself, pp.~52--54 read weight and effectivity on the eigenvalues of Frobenius, and folder~36 applies this after reduction to a finite field: a piece of level~$1$ has eigenvalues divisible by $q^{n-1}$, so a $p$-adic unit eigenvalue shows that a piece is not of level~$1$ (p.~16).

\entry{Where it stops.} The reverse inclusion, that the largest sub-motive of low level lies in the coniveau filtration, is never argued, and the Frobenius characterisation of p.~54 is struck. In folder~36 he cannot show, even granting the standard conjectures, that the level of a motive can only drop under specialisation: \q{la triste vérité est que je ne sais pas} (p.~16).

\entry{Today.} Open. Grothendieck's 1969 paper corrected Hodge's general conjecture of 1950, which is false, into this form. In its Hodge-theoretic form, that the coniveau filtration equals the largest Hodge substructures of bounded level, it holds for all powers of the Jacobian of a very general complex curve of genus $\ge 2$ \cite[Prop.~6.5]{pb-arapura}. The OpenAI preprint on abelian varieties with complex multiplication deduces it for them, not beyond \cite{pb-openaimath}.

\begin{bigconj}[The period conjecture]\label{c:per}
Over $\overline{\mathbb Q}$, the functor that sends a motive to its de Rham realisation, its Betti realisation and the comparison isomorphism between them is fully faithful. In the form of Bost and Charles, the comparison isomorphism is Zariski-dense in the torsor of motivic periods, so that the periods of a motive generate a field of transcendence degree equal to the dimension of its motivic Galois group \cite[Conj.~2.12]{pb-bostcharles}; with the standard conjectures, this form implies the first \cite[Prop.~2.13]{pb-bostcharles}.
\end{bigconj}

\src{\fac{13}, \emph{Groupe de Galois motivique}, pp.~30--34, 47--51, dated 1965; \fac{18}, pp.~10--12, 41--50, inventory dating 1969--[c.~1972]. An undated plan headed \q{Motifs} (IHÉS, fonds Grothendieck--Illusie, 2ILL5, p.~8) states an arithmetic variant, marked \q{(de Groth.)}, perhaps in another hand: for $X$ of finite type over $\mathbb Z$, the functor that sends a motive to its de Rham realisation on $X_{\mathbb Q}$ and its crystalline realisations with Frobenius at every $p$, in place of the Betti realisation, is fully faithful.}

\entry{The route.} Folder~13 starts from a negative observation: the algebraic data of a realisation do not say which Hodge data come from motives, and must be completed by conditions of the type \q{arg.\ de transcendance} (p.~31). Pages~33--34 prove an abstract lemma: if $g$ places the second lattice and $H$ is the group generated by the closure of the elements $ts^{-1}$, then $V \cap T'(V) = V^H$, so full faithfulness becomes $V^H = V^G$ for every representation~$V$. Page~47 asks the question without filtration or Hodge structure, reduces it at once to $\overline{\mathbb Q}$ and to $V$ simple, and settles rank one: \q{c'est une puissance de Tate, et ça marche}. Folder~18 turns it into transcendence: the field generated by a generic period point has transcendence degree $\dim G - 1$ for a group $G$ attached to the motive (p.~11), which \q{contient le th.\ de Schneider} for elliptic curves without complex multiplication; elliptic curves are the test case (p.~12), and pp.~46--50 sketch an adelic analogue.

\entry{Where it stops.} No non-Tate motive is treated. For a product of two non-isogenous elliptic curves without complex multiplication his bound gives at most $5$ against the expected $6$ (\fac{18}, p.~44). Over a field of finite type the functor is not fully faithful, and the page breaks off on \q{idiot !} before hoping for a weaker result (\fac{13}, p.~48).

\entry{Today.} Open. For a Weierstrass function with algebraic invariants, two of $\omega_1, \omega_2, \eta_1, \eta_2$ are algebraically independent, and so are $\pi/\omega$ and $\eta/\omega$ for any period $\omega$ and its quasi-period $\eta$ \cite[\S2\,A, Th.~1 and~3]{pb-chudnovsky1980}. For an elliptic curve with complex multiplication this proves the conjecture, the periods and quasi-periods having transcendence degree~$2$; Bost and Charles cite it as the main known case \cite[\S2.2.2]{pb-bostcharles}. Without complex multiplication, the expected degree~$4$ is open. The conjecture's consequence for classes, that a class of degree $2k$ rational in both the Betti and the de Rham structure (up to $(2\pi i)^k$) is algebraic, is proved in codimension~$1$ for products of curves, abelian varieties and K3 surfaces, and in codimension~$2$ for cubic fourfolds \cite[Cor.~3.9, 3.10, Th.~5.6]{pb-bostcharles}. A Lean statement of the elliptic case is in the Tau Ceti roadmap on elliptic periods.

\begin{bigconj}[The homotopy hypothesis]\label{c:hh}
$n$-groupoids, up to $n$-equivalence, are the same as homotopy $n$-types, and $\infty$-groupoids the same as homotopy types.
\end{bigconj}

\src{\fac{134-2}, pp.~42--46, postscript of a letter to Breen of 5 February 1975; pp.~48--51, letter of 17 February; pp.~145--149 and 167--170, French original of the letter of July 1975; \fac{134-1}, p.~6, letter to Deligne of 27 August 1974.}

\entry{The route.} To a Kan complex $K$ he attaches an $n$-category $C_n(K)$ of points, paths and homotopies, the top level taken up to homotopy, and notes that $\pi_i(K) \cong \pi_i(C_n K)$ for $i \le n$ almost by definition (pp.~42--43); the two localised categories should then be equivalent. He uses the hypothesis to choose the definitions: the yoga \q{pourrait constituer un fil d'Ariane} for defining non-strict $n$-categories, their functors and their equivalences (p.~43). He checks the dictionary on familiar constructions (p.~45): loops and $\operatorname{Hom}(x,x)$, mapping spaces and functor categories, homotopy fibres and fibre products, $K(\pi, n)$ and $n$-gerbes, truncation and classes of top arrows. The abelian case comes first: strict Picard $n$-categories should be complexes of length~$n$, and the correspondence between simplicial sets and $\infty$-groupoids a set-theoretic Dold--Puppe (pp.~146--147); for groups in $n$-categories he wants a \q{non-commutative chain complex}, and for $n = 1$ gives crossed modules with their invariant in $H^3$ (pp.~148--149). The functor from simplicial sets to $n$-groupoids is not negotiable: a theory without it \q{me semblerait canularesque} (p.~146). On the topos side, locally constant stacks on $X$ should be functors on $\Pi_n(X)$, and $\Pi_n$ recovered from them as in Galois theory (pp.~48--51, 167--170).

\entry{Where it stops.} Nothing is proved: the definition of non-strict $n$-categories is the missing piece, and he writes of the \q{inquiétant mirage} of $n$-limits (p.~169, reading uncertain). He cannot define the classifying topos of an $n$-gerbe for $n \ge 2$ (p.~45), and asks Breen for candidates for the non-abelian complexes. \emph{Pursuing Stacks} (1983), not transcribed in the edition, takes the programme up with coherators and test categories.

\entry{Today.} The answer depends on the model. It is false for strict $n$-groupoids from $n = 3$: for any realisation functor that preserves homotopy groups, no strict $3$-groupoid realises the $3$-type of $S^2$, and no strict $\infty$-groupoid realises $S^2$ \cite[Prop.~5.1, Cor.~6.1]{pb-simpson1998}. Simpson conjectured that strictly associative composition with weak units suffices \cite[\S7, Conj.~1]{pb-simpson1998}; Henry proves a form of this for $\infty$-groupoids in which only the \q{regular} compositions are strict \cite[\S\S6.1--6.3]{pb-henry2018}. For Grothendieck's globular $\infty$-groupoids in Maltsiniotis's formulation it is open. Henry reduced it, for a fixed coherator, to one statement: on a finitely cellular $\infty$-groupoid, freely adding a cell parallel to an $n$-cell and an $(n+1)$-cell between them is a weak equivalence \cite[Conj.~5.3.3, Cor.~5.3.13]{pb-henry2016}. An OpenAI preprint of 24 September 2026, not peer-reviewed, announces a proof for the Ara--Henry coherators, of which only the elementary-expansion step is formalised in Lean \cite{pb-openaimath}.

\begin{bigconj}[The section conjecture]\label{c:sec}
For a hyperbolic curve $U$ over a field $K$ of finite type over $\mathbb Q$, every section of $\pi_1(U) \to \Gal(\bar K/K)$ comes, up to conjugacy, from a rational point of $U$ or from a rational point at infinity.
\end{bigconj}

\src{\fac{149}, pp.~26--127, undated: Theorem~3 (pp.~31--33), the \q{Conjecture fondamentale} (p.~47), Conjectures A, B and B$'$ (pp.~55--62), relative curves (pp.~63--64, where \q{Nos conjectures impliquent donc qu'il y a exactement deux sortes de telles sections}), specialisation (pp.~69--98), the birational form (pp.~123--127); \fac{142}, pp.~79--81.}

\entry{The route.} Only injectivity is proved, and arithmetically: he first tried a geometric proof, \q{Finalement, je n'arrive pas à le prouver par voie géométrique} (p.~26). He reduces to a semi-abelian variety and the Kummer sequences for all~$n$; a point with trivial class is infinitely divisible, hence zero since the group of rational points is finitely generated (pp.~31--33), and one prime $\ell$ is not enough (p.~33). The section conjecture is the case \q{$V$ a point} of his conjecture on morphisms (p.~48). The rest of the folder reformulates the conjecture. Sections at a cusp are told from rational points by filling the hole (p.~54). Conjecture~B recasts the statement as a fixed point: the action of the Galois group on the universal cover completed by its cusps has \q{un pt fixe et un seul} (p.~58). Over a model the sections become lifts to $\pi_1(S)$, and a local criterion says that a rational point extends over a discrete valuation ring exactly when its section kills the inertia (p.~73); this compares sections over $K$ and over the residue fields. Pages~98--103 try to build counterexamples from bad reduction, without success.

\entry{Where it stops.} No route to surjectivity appears. Mordell's conjecture, which Faltings proved in 1983, is never used; the only arithmetic input is the Mordell--Weil theorem, for injectivity. The case of the thrice-punctured sphere at a cusp rests on a relation the page calls \q{hautement plausible} (p.~60). On reduction he writes that he has no idea for the moment (p.~102), and the explicit cocycle of a point is called fascinating work not yet begun (\fac{142}, p.~81).

\entry{Today.} Open. Injectivity is known, as are a birational $p$-adic form (Koenigsmann) and the real analogue. An OpenAI preprint (24 September and 6 October 2026), not peer-reviewed and not formalised, announces the local $p$-adic conjecture for curves of genus at least~$2$, and the global one over number fields when a descent locus equals the rational points, which covers $X_0(N)$ and $X_1(N)$ of genus at least~$2$ over $\mathbb Q$; the affine, cuspidal form of folder~149 is not claimed \cite{pb-openaimath}.

\begin{bigconj}[Ihara's question: $\Gal(\overline{\mathbb Q}/\mathbb Q)$ and the Teichmüller tower]\label{c:gt}
The outer action of $\Gal(\overline{\mathbb Q}/\mathbb Q)$ on the profinite fundamental groups of the moduli spaces $M_{g,\nu}$ identifies it with the automorphisms of the tower that respect its structure; in Drinfeld's form, $\Gal(\overline{\mathbb Q}/\mathbb Q) \to \widehat{GT}$ is an isomorphism.
\end{bigconj}

\src{\fac{142}, pp.~12--16, 21--41, 86--100, inventory dating [from 1978]; \fac{143}, pp.~28--30; \fac{145}, pp.~4--37; \fac{147}, pp.~59, 103, 148--151; \fac{144}, p.~4; \fac{146}; \fac{67}, p.~49, January 1984.}

\begin{figure}[htbp]
\centering
\resizebox{0.5\linewidth}{!}{% Figure 142/02-4 (folder 142, archive page 27), redrawn for this article as a sphere: the
% three cusps Q_0, Q_1, Q_infty on the real great circle of P^1, and for each pair of cusps two
% arcs, one in each hemisphere (+ north, - south), oriented as on the page. Generated by
% docs/problems/figures/sphere-142-02-4.py; front parts solid, hidden parts dashed.
\begin{tikzpicture}[x=1mm,y=1mm,line cap=round,line join=round,font=\small,
  arc/.style={thick,black!80}, hid/.style={black!45,dashed}, eq/.style={black!35,thin}]
\shade[ball color=black!4,opacity=0.9] (0,0) circle (30.0);
\draw[black!60] (0,0) circle (30.0);
\draw[eq,dashed] (-0.00,7.76) -- (-1.57,7.75) -- (-3.14,7.72) -- (-4.69,7.67) -- (-6.24,7.59) -- (-7.76,7.50) -- (-9.27,7.38) -- (-10.75,7.25) -- (-12.20,7.09) -- (-13.62,6.92) -- (-15.00,6.72) -- (-16.34,6.51) -- (-17.63,6.28) -- (-18.88,6.03) -- (-20.07,5.77) -- (-21.21,5.49) -- (-22.29,5.20) -- (-23.31,4.89) -- (-24.27,4.56) -- (-25.16,4.23) -- (-25.98,3.88) -- (-26.73,3.53) -- (-27.41,3.16) -- (-28.01,2.78) -- (-28.53,2.40) -- (-28.98,2.01) -- (-29.34,1.61) -- (-29.63,1.21) -- (-29.84,0.81) -- (-29.96,0.41);
\draw[eq] (-29.96,0.41) -- (-30.00,-0.00) -- (-29.96,-0.41) -- (-29.84,-0.81) -- (-29.63,-1.21) -- (-29.34,-1.61) -- (-28.98,-2.01) -- (-28.53,-2.40) -- (-28.01,-2.78) -- (-27.41,-3.16) -- (-26.73,-3.53) -- (-25.98,-3.88) -- (-25.16,-4.23) -- (-24.27,-4.56) -- (-23.31,-4.89) -- (-22.29,-5.20) -- (-21.21,-5.49) -- (-20.07,-5.77) -- (-18.88,-6.03) -- (-17.63,-6.28) -- (-16.34,-6.51) -- (-15.00,-6.72) -- (-13.62,-6.92) -- (-12.20,-7.09) -- (-10.75,-7.25) -- (-9.27,-7.38) -- (-7.76,-7.50) -- (-6.24,-7.59) -- (-4.69,-7.67) -- (-3.14,-7.72) -- (-1.57,-7.75) -- (0.00,-7.76) -- (1.57,-7.75) -- (3.14,-7.72) -- (4.69,-7.67) -- (6.24,-7.59) -- (7.76,-7.50) -- (9.27,-7.38) -- (10.75,-7.25) -- (12.20,-7.09) -- (13.62,-6.92) -- (15.00,-6.72) -- (16.34,-6.51) -- (17.63,-6.28) -- (18.88,-6.03) -- (20.07,-5.77) -- (21.21,-5.49) -- (22.29,-5.20) -- (23.31,-4.89) -- (24.27,-4.56) -- (25.16,-4.23) -- (25.98,-3.88) -- (26.73,-3.53) -- (27.41,-3.16) -- (28.01,-2.78) -- (28.53,-2.40) -- (28.98,-2.01) -- (29.34,-1.61) -- (29.63,-1.21) -- (29.84,-0.81) -- (29.96,-0.41) -- (30.00,-0.00);
\draw[eq,dashed] (30.00,-0.00) -- (29.96,0.41) -- (29.84,0.81) -- (29.63,1.21) -- (29.34,1.61) -- (28.98,2.01) -- (28.53,2.40) -- (28.01,2.78) -- (27.41,3.16) -- (26.73,3.53) -- (25.98,3.88) -- (25.16,4.23) -- (24.27,4.56) -- (23.31,4.89) -- (22.29,5.20) -- (21.21,5.49) -- (20.07,5.77) -- (18.88,6.03) -- (17.63,6.28) -- (16.34,6.51) -- (15.00,6.72) -- (13.62,6.92) -- (12.20,7.09) -- (10.75,7.25) -- (9.27,7.38) -- (7.76,7.50) -- (6.24,7.59) -- (4.69,7.67) -- (3.14,7.72) -- (1.57,7.75) -- (0.00,7.76);
\draw[arc] (2.09,-7.75) -- (1.73,-7.42) -- (1.37,-7.08) -- (1.01,-6.75) -- (0.65,-6.42) -- (0.29,-6.08) -- (-0.07,-5.75) -- (-0.43,-5.42) -- (-0.79,-5.08) -- (-1.15,-4.75) -- (-1.50,-4.43) -- (-1.86,-4.10) -- (-2.21,-3.78) -- (-2.56,-3.46) -- (-2.91,-3.14) -- (-3.26,-2.83) -- (-3.61,-2.52) -- (-3.96,-2.22) -- (-4.30,-1.92) -- (-4.64,-1.63) -- (-4.98,-1.35) -- (-5.32,-1.07) -- (-5.65,-0.80) -- (-5.98,-0.54) -- (-6.31,-0.28) -- (-6.64,-0.03) -- (-6.97,0.21) -- (-7.29,0.44) -- (-7.61,0.66) -- (-7.93,0.87) -- (-8.25,1.07) -- (-8.57,1.27) -- (-8.88,1.45) -- (-9.20,1.63) -- (-9.51,1.79) -- (-9.82,1.94) -- (-10.13,2.09) -- (-10.44,2.22) -- (-10.74,2.34) -- (-11.05,2.45) -- (-11.36,2.55) -- (-11.66,2.64) -- (-11.97,2.72) -- (-12.27,2.79) -- (-12.57,2.85) -- (-12.88,2.89) -- (-13.18,2.93) -- (-13.49,2.95) -- (-13.79,2.96) -- (-14.09,2.97) -- (-14.40,2.96) -- (-14.70,2.94) -- (-15.01,2.91) -- (-15.31,2.86) -- (-15.62,2.81) -- (-15.92,2.75) -- (-16.23,2.68) -- (-16.53,2.59) -- (-16.84,2.50) -- (-17.14,2.40) -- (-17.45,2.29) -- (-17.75,2.17) -- (-18.06,2.04) -- (-18.36,1.90) -- (-18.66,1.75) -- (-18.96,1.59) -- (-19.27,1.43) -- (-19.56,1.25) -- (-19.86,1.07) -- (-20.16,0.89) -- (-20.45,0.69) -- (-20.74,0.49) -- (-21.03,0.28) -- (-21.31,0.07) -- (-21.59,-0.15) -- (-21.87,-0.37) -- (-22.15,-0.60) -- (-22.42,-0.84) -- (-22.68,-1.08) -- (-22.94,-1.32) -- (-23.20,-1.56) -- (-23.45,-1.81) -- (-23.70,-2.06) -- (-23.94,-2.32) -- (-24.17,-2.57) -- (-24.40,-2.83) -- (-24.62,-3.08) -- (-24.84,-3.34) -- (-25.05,-3.60) -- (-25.25,-3.86) -- (-25.44,-4.11);
\draw[arc,-{Stealth[length=2.6mm]}] (-12.57,2.85) -- (-12.88,2.89);
\node[inner sep=1pt] at (-12.33,7.06) {$\tilde a_0^{+}$};
\draw[arc] (-25.44,-4.11) -- (-25.25,-4.53) -- (-25.05,-4.94) -- (-24.84,-5.35) -- (-24.62,-5.76) -- (-24.40,-6.16) -- (-24.17,-6.56) -- (-23.94,-6.96) -- (-23.70,-7.35) -- (-23.45,-7.74) -- (-23.20,-8.12) -- (-22.94,-8.50) -- (-22.68,-8.87) -- (-22.42,-9.23) -- (-22.15,-9.59) -- (-21.87,-9.94) -- (-21.59,-10.28) -- (-21.31,-10.62) -- (-21.03,-10.94) -- (-20.74,-11.26) -- (-20.45,-11.57) -- (-20.16,-11.87) -- (-19.86,-12.16) -- (-19.56,-12.44) -- (-19.27,-12.71) -- (-18.96,-12.97) -- (-18.66,-13.23) -- (-18.36,-13.47) -- (-18.06,-13.70) -- (-17.75,-13.92) -- (-17.45,-14.13) -- (-17.14,-14.33) -- (-16.84,-14.52) -- (-16.53,-14.70) -- (-16.23,-14.86) -- (-15.92,-15.02) -- (-15.62,-15.16) -- (-15.31,-15.30) -- (-15.01,-15.42) -- (-14.70,-15.54) -- (-14.40,-15.64) -- (-14.09,-15.73) -- (-13.79,-15.81) -- (-13.49,-15.87) -- (-13.18,-15.93) -- (-12.88,-15.98) -- (-12.57,-16.01) -- (-12.27,-16.03) -- (-11.97,-16.05) -- (-11.66,-16.05) -- (-11.36,-16.04) -- (-11.05,-16.02) -- (-10.74,-15.99) -- (-10.44,-15.94) -- (-10.13,-15.89) -- (-9.82,-15.82) -- (-9.51,-15.75) -- (-9.20,-15.66) -- (-8.88,-15.57) -- (-8.57,-15.46) -- (-8.25,-15.34) -- (-7.93,-15.21) -- (-7.61,-15.08) -- (-7.29,-14.93) -- (-6.97,-14.77) -- (-6.64,-14.60) -- (-6.31,-14.42) -- (-5.98,-14.23) -- (-5.65,-14.03) -- (-5.32,-13.83) -- (-4.98,-13.61) -- (-4.64,-13.38) -- (-4.30,-13.15) -- (-3.96,-12.91) -- (-3.61,-12.65) -- (-3.26,-12.39) -- (-2.91,-12.13) -- (-2.56,-11.85) -- (-2.21,-11.57) -- (-1.86,-11.28) -- (-1.50,-10.98) -- (-1.15,-10.68) -- (-0.79,-10.37) -- (-0.43,-10.06) -- (-0.07,-9.74) -- (0.29,-9.42) -- (0.65,-9.09) -- (1.01,-8.76) -- (1.37,-8.42) -- (1.73,-8.09) -- (2.09,-7.75);
\draw[arc,-{Stealth[length=2.6mm]}] (-13.18,-15.93) -- (-12.88,-15.98);
\node[inner sep=1pt] at (-13.43,-20.14) {$\tilde a_0^{-}$};
\draw[arc] (27.41,-3.16) -- (27.26,-2.91) -- (27.10,-2.66) -- (26.93,-2.41) -- (26.76,-2.15) -- (26.58,-1.90) -- (26.39,-1.66) -- (26.20,-1.41) -- (26.00,-1.16) -- (25.79,-0.92) -- (25.58,-0.68) -- (25.36,-0.44) -- (25.14,-0.21) -- (24.91,0.02) -- (24.67,0.24) -- (24.43,0.46) -- (24.19,0.68) -- (23.94,0.89) -- (23.69,1.09) -- (23.43,1.29) -- (23.18,1.48) -- (22.91,1.67) -- (22.65,1.84) -- (22.38,2.01) -- (22.11,2.18) -- (21.84,2.33) -- (21.57,2.48) -- (21.29,2.61) -- (21.02,2.74) -- (20.74,2.86) -- (20.46,2.97) -- (20.18,3.07) -- (19.90,3.17) -- (19.63,3.25) -- (19.35,3.32) -- (19.07,3.38) -- (18.79,3.43) -- (18.51,3.48) -- (18.23,3.51) -- (17.95,3.53) -- (17.67,3.54) -- (17.39,3.53) -- (17.11,3.52) -- (16.83,3.50) -- (16.55,3.47) -- (16.27,3.42) -- (15.99,3.36) -- (15.71,3.30) -- (15.43,3.22) -- (15.15,3.13) -- (14.87,3.03) -- (14.59,2.92) -- (14.31,2.80) -- (14.02,2.66) -- (13.74,2.52) -- (13.45,2.37) -- (13.17,2.20) -- (12.88,2.03) -- (12.59,1.84) -- (12.30,1.65) -- (12.01,1.44) -- (11.71,1.23) -- (11.42,1.00) -- (11.12,0.77) -- (10.81,0.53) -- (10.51,0.28) -- (10.20,0.02) -- (9.90,-0.25) -- (9.58,-0.52) -- (9.27,-0.81) -- (8.95,-1.10) -- (8.63,-1.39) -- (8.31,-1.70) -- (7.98,-2.00) -- (7.66,-2.32) -- (7.33,-2.64) -- (6.99,-2.96) -- (6.65,-3.29) -- (6.32,-3.62) -- (5.97,-3.96) -- (5.63,-4.30) -- (5.28,-4.64) -- (4.94,-4.98) -- (4.59,-5.33) -- (4.23,-5.67) -- (3.88,-6.02) -- (3.53,-6.37) -- (3.17,-6.71) -- (2.81,-7.06) -- (2.45,-7.40) -- (2.09,-7.75);
\draw[arc,-{Stealth[length=2.6mm]}] (16.55,3.47) -- (16.27,3.42);
\node[inner sep=1pt] at (15.52,7.55) {$\tilde a_1^{+}$};
\draw[arc] (2.09,-7.75) -- (2.45,-8.07) -- (2.81,-8.40) -- (3.17,-8.72) -- (3.53,-9.04) -- (3.88,-9.35) -- (4.23,-9.66) -- (4.59,-9.97) -- (4.94,-10.27) -- (5.28,-10.57) -- (5.63,-10.86) -- (5.97,-11.14) -- (6.32,-11.42) -- (6.65,-11.68) -- (6.99,-11.95) -- (7.33,-12.20) -- (7.66,-12.45) -- (7.98,-12.69) -- (8.31,-12.92) -- (8.63,-13.14) -- (8.95,-13.36) -- (9.27,-13.56) -- (9.58,-13.76) -- (9.90,-13.94) -- (10.20,-14.12) -- (10.51,-14.29) -- (10.81,-14.45) -- (11.12,-14.59) -- (11.42,-14.73) -- (11.71,-14.86) -- (12.01,-14.98) -- (12.30,-15.08) -- (12.59,-15.18) -- (12.88,-15.26) -- (13.17,-15.34) -- (13.45,-15.40) -- (13.74,-15.46) -- (14.02,-15.50) -- (14.31,-15.53) -- (14.59,-15.55) -- (14.87,-15.56) -- (15.15,-15.56) -- (15.43,-15.55) -- (15.71,-15.53) -- (15.99,-15.49) -- (16.27,-15.45) -- (16.55,-15.39) -- (16.83,-15.32) -- (17.11,-15.25) -- (17.39,-15.16) -- (17.67,-15.06) -- (17.95,-14.94) -- (18.23,-14.82) -- (18.51,-14.69) -- (18.79,-14.54) -- (19.07,-14.39) -- (19.35,-14.22) -- (19.63,-14.04) -- (19.90,-13.85) -- (20.18,-13.65) -- (20.46,-13.44) -- (20.74,-13.22) -- (21.02,-12.99) -- (21.29,-12.75) -- (21.57,-12.50) -- (21.84,-12.23) -- (22.11,-11.96) -- (22.38,-11.68) -- (22.65,-11.39) -- (22.91,-11.09) -- (23.18,-10.78) -- (23.43,-10.46) -- (23.69,-10.13) -- (23.94,-9.80) -- (24.19,-9.45) -- (24.43,-9.10) -- (24.67,-8.74) -- (24.91,-8.38) -- (25.14,-8.00) -- (25.36,-7.63) -- (25.58,-7.24) -- (25.79,-6.85) -- (26.00,-6.45) -- (26.20,-6.05) -- (26.39,-5.65) -- (26.58,-5.24) -- (26.76,-4.83) -- (26.93,-4.41) -- (27.10,-4.00) -- (27.26,-3.58) -- (27.41,-3.16);
\draw[arc,-{Stealth[length=2.6mm]}] (15.99,-15.49) -- (16.27,-15.45);
\node[inner sep=1pt] at (17.02,-19.58) {$\tilde a_1^{-}$};
\draw[arc] (-25.44,-4.11) -- (-26.13,-2.92) -- (-26.74,-1.73) -- (-27.26,-0.52) -- (-27.70,0.68) -- (-28.06,1.89) -- (-28.33,3.09) -- (-28.51,4.28) -- (-28.60,5.46) -- (-28.61,6.63) -- (-28.53,7.77) -- (-28.37,8.90) -- (-28.13,10.00) -- (-27.81,11.08) -- (-27.42,12.13);
\draw[hid] (-27.42,12.13) -- (-26.97,13.14) -- (-26.44,14.13) -- (-25.86,15.08) -- (-25.22,15.99) -- (-24.54,16.87) -- (-23.80,17.71) -- (-23.03,18.51) -- (-22.22,19.28) -- (-21.38,20.00) -- (-20.51,20.68) -- (-19.62,21.33) -- (-18.71,21.93) -- (-17.79,22.50) -- (-16.86,23.03) -- (-15.92,23.53) -- (-14.98,23.98) -- (-14.04,24.41) -- (-13.10,24.79) -- (-12.16,25.15) -- (-11.23,25.47) -- (-10.30,25.76) -- (-9.38,26.03) -- (-8.47,26.26) -- (-7.56,26.46) -- (-6.66,26.64) -- (-5.76,26.79) -- (-4.87,26.92) -- (-3.99,27.02) -- (-3.11,27.10) -- (-2.23,27.15) -- (-1.35,27.18) -- (-0.46,27.18) -- (0.42,27.16) -- (1.31,27.12) -- (2.20,27.05) -- (3.10,26.95) -- (4.01,26.84) -- (4.93,26.69) -- (5.85,26.52) -- (6.79,26.32) -- (7.74,26.09) -- (8.70,25.83) -- (9.67,25.54) -- (10.65,25.22) -- (11.63,24.87) -- (12.63,24.48) -- (13.63,24.06) -- (14.63,23.60) -- (15.63,23.11) -- (16.63,22.57) -- (17.62,22.00) -- (18.60,21.39) -- (19.57,20.74) -- (20.51,20.05) -- (21.44,19.32) -- (22.34,18.55) -- (23.20,17.74) -- (24.03,16.89) -- (24.81,16.00) -- (25.54,15.07) -- (26.22,14.11) -- (26.84,13.11) -- (27.40,12.08) -- (27.89,11.02);
\draw[arc] (27.89,11.02) -- (28.31,9.93) -- (28.65,8.81) -- (28.92,7.67) -- (29.10,6.51) -- (29.19,5.33) -- (29.20,4.13) -- (29.12,2.92) -- (28.95,1.71) -- (28.70,0.49) -- (28.35,-0.73) -- (27.92,-1.95) -- (27.41,-3.16);
\draw[hid,-{Stealth[length=2.6mm]}] (-2.23,27.15) -- (-1.35,27.18);
\node[inner sep=1pt,black!55] at (-1.28,23.38) {$\tilde a_\infty^{+}$};
\draw[arc] (27.41,-3.16) -- (27.92,-3.89) -- (28.33,-4.60) -- (28.65,-5.31) -- (28.86,-6.00) -- (28.97,-6.68) -- (28.99,-7.35) -- (28.90,-8.00);
\draw[hid] (28.90,-8.00) -- (28.72,-8.64) -- (28.44,-9.27) -- (28.08,-9.88) -- (27.62,-10.47) -- (27.09,-11.05) -- (26.48,-11.62) -- (25.80,-12.17) -- (25.06,-12.71) -- (24.26,-13.23) -- (23.41,-13.74) -- (22.51,-14.23) -- (21.58,-14.71) -- (20.62,-15.17) -- (19.64,-15.62) -- (18.64,-16.05) -- (17.63,-16.47) -- (16.62,-16.87) -- (15.61,-17.25) -- (14.60,-17.62) -- (13.60,-17.97) -- (12.61,-18.30) -- (11.64,-18.62) -- (10.69,-18.92) -- (9.76,-19.20) -- (8.86,-19.47) -- (7.97,-19.71) -- (7.12,-19.94) -- (6.28,-20.15) -- (5.47,-20.34) -- (4.68,-20.52) -- (3.92,-20.67) -- (3.17,-20.81) -- (2.44,-20.92) -- (1.72,-21.02) -- (1.02,-21.10) -- (0.33,-21.16) -- (-0.36,-21.20) -- (-1.05,-21.22) -- (-1.73,-21.23) -- (-2.42,-21.21) -- (-3.12,-21.17) -- (-3.82,-21.12) -- (-4.53,-21.05) -- (-5.26,-20.96) -- (-6.01,-20.85) -- (-6.77,-20.72) -- (-7.56,-20.58) -- (-8.36,-20.42) -- (-9.19,-20.24) -- (-10.03,-20.04) -- (-10.90,-19.82) -- (-11.78,-19.59) -- (-12.69,-19.34) -- (-13.60,-19.08) -- (-14.54,-18.79) -- (-15.48,-18.50) -- (-16.43,-18.18) -- (-17.38,-17.85) -- (-18.33,-17.50) -- (-19.27,-17.14) -- (-20.19,-16.76) -- (-21.10,-16.36) -- (-21.98,-15.95) -- (-22.83,-15.52) -- (-23.64,-15.07) -- (-24.40,-14.61) -- (-25.11,-14.13) -- (-25.77,-13.63) -- (-26.36,-13.12) -- (-26.88,-12.59) -- (-27.32,-12.04) -- (-27.68,-11.47);
\draw[arc] (-27.68,-11.47) -- (-27.95,-10.89) -- (-28.14,-10.29) -- (-28.23,-9.67) -- (-28.22,-9.04) -- (-28.12,-8.38) -- (-27.92,-7.71) -- (-27.61,-7.03) -- (-27.21,-6.32) -- (-26.72,-5.60) -- (-26.12,-4.87) -- (-25.44,-4.11);
\draw[hid,-{Stealth[length=2.6mm]}] (-0.36,-21.20) -- (-1.05,-21.22);
\node[inner sep=1pt,black!55] at (-0.98,-24.82) {$\tilde a_\infty^{-}$};
\fill (-25.44,-4.11) circle (1.1);
\node at (-29.94,-4.11) {$Q_1$};
\fill (2.09,-7.75) circle (1.1);
\node at (2.09,-11.95) {$Q_\infty$};
\fill (27.41,-3.16) circle (1.1);
\node at (32.21,-3.16) {$Q_0$};
\end{tikzpicture}}
\caption{\fac{142}, page~27: the sphere $M_{0,3}$ with its three cusps $Q_0$, $Q_1$, $Q_\infty$ on the real circle and, for each pair of cusps, the two arcs $\tilde a_i^{\pm}$ that join them, one in each hemisphere, oriented as on the page; from them the notes build the combinatorial groupoids on which $\Gamma_{\overline{\mathbb Q}/\mathbb Q}$ acts. Redrawn by the edition as a sphere, after the facsimile; hidden arcs dashed.}\label{fig:142-p27}
\end{figure}

\entry{The route.} The target is stated in folder~143: \q{On aimerait} that $\pi_1(M_{g,\nu})$ map isomorphically onto the outer automorphisms of the profinite surface group that satisfy the loop condition, which would describe the Galois group through them (p.~29). Folder~142 reduces the action on any curve to the thrice-punctured sphere, by Belyi and a Lefschetz-type curve (pp.~86--88), and lists the necessary conditions for an automorphism of the profinite groupoid to come from Galois: it lifts to the covers, stabilises the kernels of morphisms, is compatible with morphisms between covers, and satisfies the loop condition, \q{sûrement la plus importante de toutes, de très loin !} (p.~99). He conjectures them sufficient for one curve (pp.~94--95, Problem~\ref{p:gal}). Since the first conditions cannot be written down directly in the parameters (p.~98), he turns to the moduli spaces, with a conjecture tied to $M_{0,4}$ and $M_{0,5}$ that the page announces and that is nearly illegible (pp.~98--99). The low levels are computed: automorphisms commuting with $\mathfrak S_3$ as triples satisfying one relation (folder~142), pairs $(p, g)$ with a marginal \q{$= \chi(u)$} (folder~145), presentations in modular dimension $0$ and~$1$ (folder~146). Folder~147 then plans the discrete tower: a more or less complete understanding of the cases of modular dimension at most~$2$ \q{donnera la clef pour une compréhension complète dans le cas général} (p.~59), a programme to present all the groups and their maps by generators and relations (p.~103), and a gluing theorem at infinity over the strata of codimension $1$ and~$2$ (pp.~149--151, Problem~\ref{p:nc}).

\entry{Where it stops.} The sufficiency of the conditions, the $M_{0,4}$--$M_{0,5}$ conjecture, the programme of folder~147 and the gluing theorem are announced, not proved. Page~59 of folder~147 speaks of the discrete groups, in the analytic setting; reading it as the two-level principle for the Galois action is the edition's. The last step, that an automorphism satisfying the relations of the tower comes from Galois, is not attempted anywhere in the notes.

\entry{Today.} Open; the map is injective by Belyi's theorem. Hatcher, Lochak and Schneps add to the relations of $\widehat{GT}$ with $\lambda = 1$ one relation in the profinite mapping class group of genus~$1$ with two boundary components, and show that the subgroup $\Lambda$ it defines acts on every $\widehat\Gamma^m_{g,n}$, compatibly with the homomorphisms induced by the inclusions of subsurfaces, and injects into the special outer automorphisms of that tower \cite[Th.~A--C]{pb-hls}. The relations defining $\Lambda$ live in modular dimension $1$ and~$2$, so relations on the first two levels already give an action on the whole tower, in all genera. On the motivic side, Brown proved that the motivic Galois group of mixed Tate motives over $\mathbb Z$ acts faithfully on the motivic fundamental group of $\mathbb P^1 \smallsetminus \{0,1,\infty\}$, and notes that this implies the Deligne--Ihara conjecture on the outer action of $\Gal(\overline{\mathbb Q}/\mathbb Q)$ on its pro-$\ell$ fundamental group \cite[\S1, Conj.~1, Th.~1.1]{pb-brownmtm}. An OpenAI preprint of 23 September 2026, not peer-reviewed, announces the Deligne--Drinfeld conjecture, that the rational Grothendieck--Teichmüller Lie algebra is free on one generator in each odd weight $\ge 3$; it does not touch Ihara's question \cite{pb-openaimath}.

\begin{bigconj}[The $p$-curvature conjecture]\label{c:pcurv}
Let $S$ be integral, of finite type and dominant over $\Spec \mathbb Z$, $X/S$ smooth, and $E$ a vector bundle on $X$ with an integrable connection. If the $p$-curvature of $E$ vanishes at almost all closed points of $S$, then $E$ has finite monodromy at the generic point.
\end{bigconj}

\src{\fac{93}, pp.~188--212, \emph{Connexions de Gauss--Manin et équations de Picard--Fuchs}, inventory dating [1972]--1981. No other folder has it.}

\entry{The route.} Page~194 notes, without proof, that finite monodromy forces vanishing $p$-curvature at almost all closed points, and asks: \q{La réciproque est-elle vraie ?} It then splits rank one: \q{La question précédente se décompose en deux}. First, is the class of $E$ in the Picard group torsion? If so, $E = \mathcal O_X$ with connection $d + \omega$, and the question becomes whether a closed form that is locally logarithmic at almost all primes has a multiple that is logarithmic. In characteristic~$0$ the target is explicit: the logarithmic forms are a group $\mathbb Z^r$ by Rosenlicht, so the integrable classes form $(\mathbb Q/\mathbb Z)^r$ (pp.~191--192). Pages~195--197 extend the question to torsors under group schemes, and for an abelian scheme rewrite it on the universal vector extension of the dual: a section that is divisible by $p$ at every closed point, is it of finite order? He reduces it to a local-global statement about connected subgroups, and the case of unipotent rank~$0$ is the one on which, \q{si ce résultat était acquis}, everything reduces to the semi-abelian case. Pages~198--212 compute the condition $\tilde C\omega = \tilde\omega$ on the Cartier operator and the Verschiebung of the Picard functor with connection; that these serve the question is our reading, not the page's.

\entry{Where it stops.} The converse and each of its reductions stay questions. There is no Gauss--Manin case, no Chebotarev argument and no reduction to curves in the notes.

\entry{Today.} Open. Katz proved it for Gauss--Manin connections (1972), and it holds for connections with solvable monodromy, rank one included (Chudnovsky for curves, André, Bost). On the subgroup question of pages~195--197, Alderliefste \cite{pb-ald04460} (AI-produced, checked by no person) proves that a section of a semi-abelian scheme which lies, at almost every closed point, in a connected subgroup proper over the residue field has a positive multiple lying generically in an abelian subvariety; we did not check it, and the conjecture stays open.

\section{How the list was made, and its limits}

The thirteen problems were chosen from the register of findings among the rows still open and outside what Lean reached, and with a statement precise enough to be proved or refuted. Rows whose only interest is a slip on the page, a dating, or a statement now known to be in print were left out, except Problem~\ref{p:etrec}, kept because the literature settles it only over finitely generated fields, as were the conjectures already in the published record, which \S\ref{sec:big} treats from the side of the routes the notes take, and the companion paper from the side of their first appearance \cite{pb-huacicm}.

Three limits apply to every entry. The transcriptions are first passes by a language model, and doubtful readings are marked but not all checked against the facsimile; a statement may rest on a misread word, and the entries say where we know this. The literature searches were made by the same means, with full texts where they were open and abstracts otherwise; an entry that says \q{not found} reports a search, not an absence. And the steps marked \q{ours} have not been checked by a specialist.

Corrections, references and proofs are welcome at the address above. The Lean files are in the repository \url{https://github.com/Commutator-IO/GrothendieckArchivesProofs}.

\subsection*{Changes}
15 November 2026: the Lean lines of Problems~\ref{p:cd}, \ref{p:lower}, \ref{p:ext2}, \ref{p:surf}, \ref{p:noncoh}, \ref{p:fol}, \ref{p:pic}, \ref{p:domram}, \ref{p:gal} and~\ref{p:etrec} say what AxiomMath's Stacks formalisation \cite{pb-axiomstacks} now supplies; none of the thirteen problems is settled by it. 16 November 2026: the Lean lines say which problems are now stated as propositions in the repository's \texttt{OpenProblems} files (Problems~\ref{p:cd}, \ref{p:lower} and~\ref{p:etrec}, and type~$A$ of Problem~\ref{p:kostant}), none of them proved, and, for the others, what Mathlib and the Stacks formalisation lack to state them. 22 November 2026: type~$A$ of Problem~\ref{p:kostant} answered (the Borels are opposite, for every $n$) and proved in Lean. The same day, the flag form of Problem~\ref{p:kostant} proved in Lean in types $B$ and $C$, and in type $D$ below the middle of the flag; the first-order part of Problem~\ref{p:noncoh} (neither class of rings is elementary) proved in Lean, the problem itself staying open. 23 November 2026: both questions of Problem~\ref{p:kostant} answered in the companion note \cite{pb-kostantnote}, the first in every type, the second negatively in type $A_{2l}$ and by a canonical pair of invariant classes in the other types computed, what remains being stated; the question of points in Problem~\ref{p:noncoh} answered by the theorem of Makkai and Reyes, non-coherence staying open. 12 December 2026: Problem~\ref{p:kostant} cites version~2 of the companion note, adds the sketch of pages 28, 30 and~34, and says what is proved in Lean in types $A$ to~$D$; Problem~\ref{p:box} records the new reading of the bubble of page~119 and the slip of page~115, and Problems~\ref{p:box} and~\ref{p:surf} the partial Lean proofs; Problem~\ref{p:ext2} gives our argument for an arbitrary quasi-coherent $M$; \S\ref{sec:pseudo} cites the companion paper \cite{pb-bigonnote}. 13 December 2026: Problem~\ref{p:kostant} restricts the answer to the first question to the Borel subgroup defining the cyclic element; for an arbitrary Borel subgroup through $T$ it fails in type $A_3$ (\cite{pb-ald01515}).

26 October 2026: the pseudoline dichotomy of \fac{80} proved (\S\ref{sec:pseudo}); the count of Kostant quadruples derived, and Problem~\ref{p:kostant} replaced by the question Grothendieck asked Kostant; Problem~\ref{p:ext2} narrowed after Breen's 1975 theorem; references corrected after a citation check. 29 October 2026: \S\ref{sec:big} added, on the routes the notes take to seven published conjectures; the arguments for Problems~\ref{p:lef} and~\ref{p:surf} written out step by step, with what a specialist should check; Problem~\ref{p:lef} narrowed to the condition $A^0(Y_T)$, after a Lean proof of the two cases of the splitting; the OpenAI preprints on four of the seven conjectures noted. 31 October 2026: the problem on bigon-free arrangements answered for every bigon-free arrangement, three pencils included, by a sign argument on chirotopes and the Folkman--Lawrence theorem; the sign argument and its rank-$2$ step proved in Lean, Folkman--Lawrence left outside; the sources of \S\ref{sec:big} completed from the texts read (issue \#102). 1 November 2026: Problem~\ref{p:pic} updated after Grothendieck's letter to Breen of 5 February 1975 (IHÉS, 1ILL21), which withdraws the \q{universal} argument of 1974, and what would settle it restated; the letter to Giraud of 1969 added to the source of Problem~\ref{p:ext2}; the full-faithfulness conjecture of the IHÉS plan \q{Motifs} (2ILL5) added to the source of Conjecture~\ref{c:per}. The Buffalo problem added, from the recording of his Buffalo lecture of 11 July 1973, with its first statement in print (1961). 11 November 2026: the question whether the étale topos remembers the scheme added (\S\ref{sec:etrec}), from \fac{149}, with what Voevodsky and Carlson--Haine--Wolf prove and what is open. 5 November 2026: the problem on bigon-free arrangements and their skeleton removed (it was Problem~14 in the earlier versions); the Buffalo problem became the problem on finite equivalence relations. 14 November 2026: the problem on finite equivalence relations removed, Venken having settled it in 1971; it is written up on its own in the companion note on effectivity.

19 December 2026: Problem~\ref{p:fol} follows the transcription of page~145, which reads the conditions on $f$ as \q{à fibres loc.\ connexes \emph{et} connexes}; Problem~\ref{p:lef} gives $A'^{0}$ and $A''^{0}$ their own critical indices, $2i = n-2$ and $2i = n$ for $n$ even, where one index served for both (both points raised by F.~Alderliefste in machine notes on these problems, checked by no person). 20 December 2026: Problems~\ref{p:lower}, \ref{p:box}, \ref{p:ext2}, \ref{p:lef}, \ref{p:noncoh}, \ref{p:pic} and~\ref{p:domram} record the answers announced on them by F.~Alderliefste in the papers \cite{pb-ald04456,pb-ald04457,pb-ald04459,pb-ald04461,pb-ald04464} and, for Problem~\ref{p:lower} and part of Problem~\ref{p:pic}, in unpublished notes (AI-produced, checked by no person), with what we checked. Problem~\ref{p:fol} and Conjecture~\ref{c:pcurv} cite two further papers of the same source, \cite{pb-ald04463,pb-ald04460}, which we did not check. Problem~\ref{p:domram} states the four axioms R1--R4 of page~190, where it said R1 and R2. The same day, the Lean lines of these seven problems say what of the machine sources is now proved in Lean (GrothendieckArchivesProofs): the split-exactness lemma of Problem~\ref{p:ext2}, the lifting lemma of Problem~\ref{p:pic}, the computation in the rings $R_n$ of Problem~\ref{p:noncoh}, the formal reality of the fraction field of a regular local ring with real residue field in Problem~\ref{p:lower}, the chain of Problem~\ref{p:lef} in its abstract setting, the integer arithmetic of the box of Problem~\ref{p:box}, and, for Problem~\ref{p:domram}, the direction used of the criterion of p.~216 of \fac{29}; none of the seven problems is proved in Lean. Problem~\ref{p:lef} keeps $A''^0$ in its last display, which records what our reconstruction proves, and says in its Lean line that $A''^0$ is redundant there given the paper's Theorem~1, which Lean takes as a hypothesis.

\subsection*{Declaration}
This note was drafted with a language model (Claude Opus 5.5, Anthropic) from the edition's registers: the findings, the modernised readings and the Lean files. The transcriptions and the modernised readings it relies on were also made with language models (Claude Opus~5 and Opus~5.5). The author received no funding for this work.

\end{otherlanguage}\endgroup
\end{document}